\documentclass[11pt,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,left=29mm,right=29mm,top=30mm,bottom=30mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,booktabs,enumitem,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[hyphens]{url}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,pdfauthor={Santiago Pineda Montoya},bookmarksnumbered=true]{hyperref}
\newcommand{\namedref}[2]{\hyperref[#2]{#1~\ref*{#2}}}
\newtheorem{central}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\W}{\mathrm W}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\fall}[2]{(#1)_{\underline{#2}}}
\DeclareMathOperator{\rk}{rank}
\allowdisplaybreaks[3]
\newcommand{\ZenodoDOI}{10.5281/zenodo.25207055}
\newcommand{\releaseversion}{1.0.0}
\newcommand{\releasehash}{1de507e35b26ba0dea9dfd358798ba973ce3e08045ae9b7b43265782a60eb407}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\date{December 14, 2026}

\title[Witt auxiliary forms for the abc method]{Witt auxiliary forms for the \(abc\) method\\ Directional orders, powers and ranks}
\hypersetup{pdftitle={Witt auxiliary forms for the abc method. Directional orders, powers and ranks},bookmarksdepth=2}
\numberwithin{equation}{section}
\begin{document}
\begin{abstract}
For two truncated Witt vectors we impose weighted vanishing along the
two inputs and their sum. We determine the first nonzero weight and
the first weight allowing evaluation at every ordinary point. At length
two we compute the optimal common order divided by weight for the
first six primes. At length \(s\ge2\) its distance from \(1/2\) is
at least \(1/(10s)\). For all power substitutions, a reflected rank
estimate gives the sufficient condition
\(\varepsilon(\log s+1.83)\ge0.40189\) for odd primes at large length.
We characterize the multiplicity profiles for which a simplex dimension
test admits polynomial length. A family supported on two exponents
requires exponential length even for an enlarged test that adds the
three single-chart ranks. Polynomial length for unrestricted
multiplicities remains open. Using specified results of OpenAI on
generic span, packets and tensor prices, we derive a fourfold bound
for coprime sums with a prescribed logarithmic radical deficit.
A three-colour construction and control of energy at a prescribed point
give a leading coefficient \(31\cdot2.53584/\log 2\) in the fourth
argument. The modified transfer has not been formally verified.
\end{abstract}
\maketitle
\raggedbottom
\setlength{\abovedisplayskip}{7.75pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7.75pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 2pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}
\setlength{\jot}{3pt}
\setlist[enumerate]{topsep=4pt,itemsep=3pt,parsep=0pt,partopsep=0pt}
\setcounter{tocdepth}{1}
\begingroup\small
\tableofcontents
\endgroup
\par\bigskip
\begingroup\small
\begin{center}
\textsc{Main results in the introduction}\par\medskip
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}lr@{\hspace{5mm}}lr@{}}
\toprule
\multicolumn{1}{l}{Result}&Page&\multicolumn{1}{l}{Result}&Page\\
\midrule
\hyperref[main:height]{A.\ Ordinary radical}&\pageref{main:height}&
\hyperref[main:profile]{F.\ Arithmetic profiles}&\pageref{main:profile}\\
\hyperref[thm:dimension]{B.\ First weights}&\pageref{thm:dimension}&
\hyperref[main:length]{G.\ Simplex criterion}&\pageref{main:length}\\
\hyperref[thm:summary]{C.\ Fixed length}&\pageref{thm:summary}&
\hyperref[main:barrier]{H.\ Chart ranks}&\pageref{main:barrier}\\
\hyperref[thm:bridge]{D.\ Power conditions}&\pageref{thm:bridge}&
\hyperref[main:ring]{I.\ Length-three ring}&\pageref{main:ring}\\
\hyperref[main:reflected]{E.\ Energy and evaluation}&\pageref{main:reflected}&
\hyperref[main:weighted]{J.\ Weighted orders}&\pageref{main:weighted}\\
\bottomrule
\end{tabular*}
\par\medskip
\hyperref[fig:local]{Directional orders} \(\cdot\)
\hyperref[fig:powers]{Powers} \(\cdot\)
\hyperref[fig:global]{Height transfer} \(\cdot\)
\hyperref[fig:profile]{Profile tests}
\end{center}
\endgroup

\clearpage

\section{Introduction}\label{sec:intro}
\subsection{A height question and its local cost}
Let \(a_0=a\) and \(a_1=b\) be coprime positive integers and put
\(a_2=c=a+b\). Write \(v_\ell\) for the exponent of a prime \(\ell\)
in a nonzero integer. Define
\[
 e_\ell=v_\ell(abc),\quad
 \operatorname{rad}(abc)=\prod_{\ell\mid abc}\ell,\quad
 H=\log c,\qquad W=\log\operatorname{rad}(abc).
\]
All logarithms are natural unless a base is indicated. Put
\(T_0(x)=x\) and \(T_{j+1}(x)=2^{T_j(x)}\) for integers \(j\ge0\).
We ask how large \(c\) can be when \(W/H\le1-\delta\). The method of
OpenAI \cite[Proposition~3.1 and \S4]{OpenAI} assigns local vanishing
conditions to prime powers. The cost of the construction depends on
the number of Witt coordinates used and on the number of coefficients
needed to pass to an integer matrix. These give two distinct
optimization problems. Yao's explicit bound
\cite[Theorem~1.2, row J of (1.3), p.~3]{Yao} provides a comparison for the same
ordinary radical.

\paragraph{Inputs and scope.}
We use the generic span statement recorded in
\namedref{Lemma}{lem:generic-span}, and the polarization, packet,
transport and price statements of \namedref{Section}{sec:r5scale},
including the normal-form packet. The source for the declarations
is the fixed revision of \cite{OAICode}. The precise interfaces are
given in Sections~\ref{sec:r6decoder} and~\ref{sec:r6transport} and
\namedref{Lemma}{lem:r6-prices}. The original-scale applications use the
separate obstruction of \namedref{Lemma}{lem:r4obstruction}.
The checks reported by Sutherland \cite[verification status and effective \(abc\) challenge]{MIT} concern the external
development. Our changes of scale, the three-colour construction and
the deductions below require their own mathematical review.
The local dimension, rank and length bounds can be read independently
of those arithmetic inputs. Wherever we use generic span to impose
a prescribed value we say so explicitly.

\begin{central}[Ordinary radical, relative to the stated inputs]\label{main:height}
Assume the generic span, polarization, packet, transport and price inputs just
specified. For \(0<\delta<1\) set
\[
 s_\delta=\min\left\{
 \begin{array}{l}
 \lceil\max\{10^5,\exp(2.5362/\delta-1.28)\}\rceil,\\
 \lceil\max\{10^{10},\exp(2.53584/\delta-1.28)\}\rceil
 \end{array}\right\},
\]
\[
 B_{\rm ord}(s)=48\cdot10^{68}s^{31}(\log s+2.70)^6\log s .
\]
Then \(W\le(1-\delta)H\) implies \(c<T_3(B_{\rm ord}(s_\delta))\).
In particular, given \(\epsilon>0\), taking
\(\delta=\epsilon/(1+\epsilon)\) gives
\(c\le T_3(B_{\rm ord}(s_\delta))\operatorname{rad}(abc)^{1+\epsilon}\).
\end{central}
\noindent
The proof is \namedref{Theorem}{thm:best6}. For the last assertion the
complementary case gives \(H<(1+\epsilon)W\) directly.
The fourth argument is \(\log_2 B_{\rm ord}(s_\delta)\), since
\(T_4(\log_2 x)=T_3(x)\) for \(x>0\). As \(\delta\downarrow0\), the
second branch eventually wins and rounding changes its logarithm
by \(o(1)\). Thus
\begin{align*}
 \log_2 B_{\rm ord}(s_\delta)
 &=\log_2(48\cdot10^{68})+31\log_2s_\delta
   +6\log_2(\log s_\delta+2.70)+\log_2\log s_\delta\\
 &=\frac{31\cdot2.53584}{\delta\log 2}
       +7\log_2(1/\delta)+O(1).
\end{align*}
The leading coefficient is about \(113.412\), compared with
\(404.589\) to three decimals in the row J comparison.
\namedref{Section}{sec:best6} gives the finite comparison. The order
of the tower is unchanged. The comparison concerns general sums
and does not compare a specialized bound for a particular signature.

\subsection{Three directions and the first weight}
Fix a prime \(p\), a field \(\Bbbk\) of characteristic \(p\) and a positive
integer \(s\). The \(p\)-typical Witt scheme \(\W_s\) of length \(s\)
has coordinates \(Z_0,\dots,Z_{s-1}\). Its integral addition polynomials
are defined by additivity of the ghost polynomials below.
Multiplication is defined by multiplicativity of the same polynomials.
We use the classical integrality theorem for these operations
\cite[arXiv version, Theorem~5.2, proof in \S5.6]{Hazewinkel}. The ghost polynomials are
\[
  \mathsf w_i(Z)=\sum_{a=0}^i p^a Z_a^{p^{i-a}}\qquad (0\le i<s).
\]
We use the reductions to \(\Bbbk\) of these integral addition polynomials. Assign weight \(p^a\) to
slot \(Z_a\). The addition and negation polynomials in slot \(i\) have
weight \(p^i\), as follows recursively from the ghost polynomials over
\(\Z\). Their slot \(i\) uses only slots \(0,\ldots,i\).
We write \(X,Y\) for independent Witt variables and \(S=X+Y\) for their
Witt sum. The pairs \((X,Y),(Y,X),(S,Y)\) are homogeneous polynomial
coordinates on the same affine scheme. In particular, the inverse of the
last change uses Witt subtraction \(X=S-Y\).

For a monomial in a pair \((U,V)\) of Witt variables its \(U\)-weight
is \(\sum_{a=0}^{s-1}p^a e_a\), where \(e_a\) is its exponent in \(U_a\).
Its total weight includes the exponents in both variables.
For a nonzero polynomial its directional order in \(U\) is the
least \(U\)-weight of its monomials with nonzero coefficient after
collection in the indicated coordinates. We assign the zero polynomial
order \(+\infty\). All polynomials below are formal coordinate
polynomials, including when \(\Bbbk\) is finite.

\begin{definition}
For integers \(D,t\ge0\) let \(E_{s,\Bbbk}(D,t)\) be the
\(\Bbbk\)-vector space of polynomials homogeneous of total weight \(D\)
and of first-variable order at least \(t\) in each of
\((X,Y),(Y,X),(S,Y)\). Let \(D_{\min}(s,\Bbbk)\) be the least positive
\(D\) for which this space is nonzero for some \(t>D/3\), with value
\(+\infty\) if there is no such weight.
\end{definition}

For \(s=1\), writing \(x=X_0,y=Y_0\), the three conditions require
divisibility by \(x^t,y^t,(x+y)^t\). These forms are pairwise coprime.
Their product has degree \(3t\), explaining the ordinary bound
\(D\ge3t\). Our question is what happens on the other side of that bound.

\begin{central}[Dimension in the first range of orders]\label{thm:dimension}
For every \(s\ge2\), \(1\le t\le p\) and \(0\le D<3t\),
\[
             \dim_{\Bbbk} E_{s,\Bbbk}(D,t)=\max\{0,\,2D-2p-3t+2\}.
\]
When this dimension is positive, a binary interpolation problem
of degrees at most \(D-2p\) and \(D-2t\), described in
\namedref{Lemma}{lem:interpolation}, explicitly constructs every element.
\end{central}

\begin{corollary}[First weight and multiplicity]\label{cor:first}
For all \(s\ge2\), the first weight, the largest attainable common order
there, and the dimension at that order are
\[
\begin{array}{c|c|c|c}
 p &D_{\min}(s,\Bbbk)&t&\dim_{\Bbbk} E_{s,\Bbbk}(D_{\min}(s,\Bbbk),t)\\ \hline
 p\equiv1\pmod3&2p&(2p+1)/3&1\\
 p\equiv2\pmod3&2p+1&(2p+2)/3&2\\
 p=3&7&3&1 .
\end{array}
\]
In particular the row \(p\equiv2\pmod3\) includes \(p=2\).
\end{corollary}

Call a pair \emph{ordinary} if \(X_0Y_0(X_0+Y_0)\ne0\).
For each positive weight put \(t_D=\lfloor D/3\rfloor+1\).
The first weight at which the space of order \(t_D\) has a form
nonzero at each specified ordinary pair over the algebraic closure, for \(s\ge2\) (the form may depend on the
pair) is \(8\) for \(p=3\), \(2p+2\) for \(p\equiv1\pmod3\), and
\(2p+1\) for \(p\equiv2\pmod3\), by
\namedref{Theorem}{thm:pointwise}. Evaluation therefore imposes a genuine
additional cost in two of the three cases.

\subsection{Antecedents and scope}
The use of three directional conditions in Witt coordinates in the
arithmetic tensor geometry approach to the \(abc\) conjecture is due to
OpenAI \cite[Proposition~3.1]{OpenAI}. Its auxiliary polynomials also
satisfy conditions after power substitution and at selected evaluation
points. Our problem fixes the first three directions and studies their
finite-degree intersection. Eto \cite[Example~4.1 and its discussion]{Eto}
exhibited the weight-seven, order-three example in length two over
\(\F_3\), and explicitly reported minimality and multiplicity one
by finite-field linear algebra. The present formula recovers that
case. Classical work on the syzygies of three powers of binary linear
forms includes Han's description recorded by Monsky
\cite[Corollary~23]{Monsky} and explained by Brenner and Kaid
\cite[arXiv version, Theorem~2.3]{BK}. Such syzygies occur in our reduction, followed
by an additional lifting condition imposed by the Witt carry.
These calculations use only Witt arithmetic and linear algebra.
For background on the Witt functor see Borger \cite[arXiv version, Introduction, p.~1]{Borger}. The
comparison with \cite[Proposition~3.1]{OpenAI} uses the conditions of its auxiliary
polynomial problem. The directional analysis assumes no theorem on arithmetic
periods or on \(abc\). The precise later external inputs for
prescribed points and for heights are given separately in
Lemmas~\ref{lem:generic-span} and~\ref{lem:r4obstruction}.
All results invoking them are relative to those statements.

\subsection{What changes when the length is fixed}
For a nonzero polynomial \(F\) write \(\ord_X F,\ord_Y F,\ord_S F\)
for the three directional orders just defined. For \(s\ge1\) set
\[
 \rho_s(p)=\sup_{D\ge1}\ \sup_{0\ne F}
 \frac{\min\{\ord_X F,\ord_Y F,\ord_S F\}}{D},
\]
where the inner supremum runs over the forms of weight \(D\).
The linear constraints are defined over the prime field, so extending
the coefficient field does not affect existence, as proved in
\namedref{Corollary}{cor:base}. The input orders add to at most \(D\).
The issue is whether the third constraint forces a strict loss even
as the available weight tends to infinity.

Define \(\kappa>0\) by
\(\int_{-\kappa}^{\kappa}e^{-4x^2}\,dx
=\tfrac13\int_{\mathbb R}e^{-4x^2}\,dx\).
Let \(\vartheta_s\) denote the unique number for which the part of
the unit \(s\)-cube with coordinate average less than \(\vartheta_s\)
has volume \(1/3\). Both definitions give unique numbers by
continuity and strict monotonicity on the respective ranges.

\begin{central}[Principal bounds]\label{thm:summary}
For \(s\ge2\), writing
\(\eta_s(p)=\max\{p^{1-s},2^{1-s}-(1-2^{1-s})/p\}\), one has
\[
 \max\left\{\frac12-\frac{\kappa}{\sqrt{s-1}},\vartheta_s\right\}
 \le \rho_s(p)\le\frac{2-\eta_s(p)}{4-\eta_s(p)}
 \le\frac12-\frac{2^{-s(s-1)}}8 .
\]
For \(s=2\) the sharper estimates are
\[
 0\le\rho_2(p)-\frac1{\sqrt6}\le
          \frac{10^{1/3}}{4\sqrt6\,p^{4/3}},\qquad
 \sup_{p\ \mathrm{prime}}\rho_2(p)=\frac37 .
\]
The exact values for the first six primes are
\[
\begin{array}{c|rrrrrr}
p&2&3&5&7&11&13\\ \hline
\rho_2(p)&5/12&3/7&5/12&7/17&9/22&65/159
\end{array}
\]
\end{central}

The descent of \namedref{Theorem}{thm:r5descent} also gives, for
\(\delta_j(p)=1/2-\rho_j(p)\),
\[
 \delta_s(p)\ge\frac{1}{10s},\qquad
 \lim_{s\to\infty}s\delta_s(p)=
       \sup_{j\ge2}(j-1)\delta_j(p)\in[1/10,+\infty].
\]
At length two let \(\sigma_{\rm full}(p)\) be the supremum of
\(t/D\) for \(D>0\) such that the space of order \(t\) detects
every ordinary pair over the algebraic closure. For \(m=\lfloor p/2\rfloor\),
\namedref{Theorem}{thm:full-detection} gives
\(\sigma_{\rm full}(p)\le(p+m)/(3p+m)\) and
\(\sigma_{\rm full}(3)=2/5<3/7=\rho_2(3)\).

\subsection{From directional orders to the conditions for a sum}
Our second problem is to retain the high orders under nonlinear
substitutions and still have a nonzero value at a prescribed point.
Write \(\log\) for the natural logarithm, \(K=\overline{\mathbb F}_p\)
and \(\Pi=p^{s-1}\). In each of \((X,Y),(Y,X),(X+Y,Y)\) in this
order, indexed by \(i=0,1,2\), write \(F_i(U,V)\) for the expression of a polynomial \(F\). Fix
\(0<\varepsilon\le1/22\) and put
\[
 P=(1/2-0.992\varepsilon)D,\qquad
 Q_n=((n-1)/2-1.242n\varepsilon)D .
\]
Given a set \(\mathcal A\) of positive integers, require
\[
 \ord_U F_i\ge P,\qquad
 G_0^{\max(0,\lceil Q_n\rceil)}\mid F_i(G^n,V)
 \quad(n\in\mathcal A)
\]
in the polynomial ring over \(K\) in independent Witt vectors \(G,V\).
Powers are Witt powers. Energy is the sum of \(jp^j\) times the
exponent in each slot \(j\) of both vectors. For an energy budget \(L\ge0\), let \(I\) be the
dimension of the span of all monomials of weight \(D\) and
energy at most \(L\).

\begin{central}[Power conditions and ranks]\label{thm:bridge}
Suppose \(s\ge2048\) and \(D\ge s^6\Pi\) are integers.
\begin{enumerate}
\item There exists a nonzero homogeneous form of weight \(D\) meeting the tests
in all three directions for all powers if
\(\varepsilon(\log s+1.85)\ge0.40225\).
\item For \(\mathcal A=\{1\}\cup\{n:n\ge\lceil2s/\varepsilon\rceil\}\)
there exists such a form for the indicated set of powers if \(s\varepsilon^2\ge0.0238\).
\item For odd primes, as \(s\to\infty\) with
\(\limsup\varepsilon\log s\le0.00846\), the codimension of the
first order and the square test together in any one direction
inside the space of dimension \(I\) at cutoff \(L\) is at least \((0.35-o(1))I\), uniformly in \(0\le L\le(s-1)D\).
If \(\varepsilon\log s\to0\), this lower bound increases to
\((1/2-o(1))I\), and the two input directions together leave
dimension \(o(I)\).
\end{enumerate}
\end{central}

In the first two cases any prescribed finite subset of the indicated
powers admits a further conclusion. For fixed \(s,\varepsilon\),
integer \(T\ge s^6+2\) and all sufficiently large primes one can
require nonvanishing at any one prescribed pair of Witt vectors
with \(X_0Y_0(X_0+Y_0)\ne0\). The resulting polynomial has weight
at most \(T\Pi\), and the directional coefficient becomes
\(1/2-\varepsilon\). The coefficients after a further Witt translation
through the increment weights of \namedref{Corollary}{cor:active-jet}
retain the power bounds with \(1.242001\) in place of \(1.242\).
This assertion uses the generic span result of OpenAI,
stated as \namedref{Lemma}{lem:generic-span}. The exceptional-set version
in \namedref{Corollary}{cor:joint-sharp} has a different quantifier
order and treats infinitely many powers simultaneously.

The count of possible equations in \namedref{Section}{sec:count} has
a sharp asymptotic threshold \(\gamma_*\) between \(0.40385\)
and \(0.40386\). The precise statement is
\namedref{Theorem}{th:main}. Along sequences with \(s\to\infty\) and
\(\varepsilon\to0\) the common count succeeds eventually when
\(\liminf\varepsilon\log s>\gamma_*\). Even the relaxed count
with the number of tested powers tending to infinity fails
eventually when \(\limsup\varepsilon\log s<\gamma_*\). Part (1) goes below that threshold by imposing
information from the other directions before charging for higher
powers. Part (3) explains why replacing that count by three
separate ranks still cannot prove a polynomial length for all
powers. The estimate \(o(I)\) permits a nonzero space.

\subsection{All powers, energy and evaluation}
In the next statement a chart is an invertible Witt-linear change
of the pair of variables, with the new first coordinate giving
a line after reduction. Use three such charts, with pairwise
distinct reduced first rows up to scaling. We take orders in the
new variables, so expressing the form uses the inverse change.
Write \(v_{G_0}\) for the largest integer \(h\ge0\) for which \(G_0^h\) divides a
polynomial, with \(+\infty\) for zero. The energy of a polynomial
is the maximum energy of its nonzero monomials. To distinguish a
logarithmic denominator from an energy budget write
\(\Lambda_\beta=\log s+\beta\).

\begin{central}[Reflected estimate and specialization]\label{main:reflected}
Let \(s\ge10^{10}\), let \(p\) be odd and work over \(K\).
For either row below set \(g=0.40189\),
\[
\begin{array}{c|cccc}
 &\beta& a_*& r_* & t_*\\\hline
 \mathrm{III}&2.70&1.0635&1.26792&1.26792\\
 \mathrm{IV}&1.83&1.984g&2.484g&0
\end{array}
\qquad
\begin{aligned}
 u&=\tfrac12-\tfrac{a_*}{2\Lambda_\beta},\\
 b_n&=\tfrac{n-1}2-\tfrac{nr_*-t_*}{2\Lambda_\beta}.
\end{aligned}
\]
At every integer weight \(d\ge s^6\Pi\) there is a nonzero
homogeneous form \(F\) of energy at most \(1.019sd/\Lambda_\beta\)
with \(\ord_U F_i\ge ud\) and \(v_{G_0}F_i(G^n,V)\ge b_nd\)
for all three charts and all \(n\ge2\).

Assume also \namedref{Lemma}{lem:generic-span}. Fix an integer
\(T\ge s^6+2\). For all sufficiently large primes depending
on \(s,T\), take any list \(\mathcal A\subseteq\{2,\ldots,p-1\}\)
and a pair at which the new first
base coordinate of every chart is nonzero. There is a polynomial \(f\) nonzero at this pair, of weight
at most \(D=T\Pi\) and energy at most \(1.02sD/\Lambda_\beta\),
such that in each chart
\[
 \ord_U f_i\ge (u-6/T)D,\qquad
 v_{G_0}f_i(G^n,V)\ge (b_n-6ns/T)D\quad(n\in\mathcal A).
\]
\end{central}
\noindent
Apply \namedref{Theorem}{thm:reflected6} and the first assertion of
\namedref{Lemma}{lem:r6energy}. For the specialization start at
\(d=(T-2)\Pi\), so \(d\ge s^6\Pi\). Write \(z=(z_0,z_1)\) for the target
and \(z_{i0}\) for its base entries. The base pair is nonzero.
If \(z_{10}=0\), interchange the ambient vectors and compose every
map from chart coordinates to ambient coordinates with this swap.
This permutes slots of equal weight and energy. It preserves the
three expressions in chart coordinates after pulling back the
form by the same swap. Hence we may suppose \(z_{10}\ne0\).
If \(C\) is one of those maps, the first base coordinate in
its chart is, by the two-by-two inverse formula,
\[
 (C^{-1}z)_{00}=
 -\frac{z_{10}}{(\det C)_0}
 \left((C_{01})_0-\frac{z_{00}}{z_{10}}(C_{11})_0\right).
\]
Its nonvanishing is precisely admissibility in
\namedref{Section}{sec:active-target}. We have \(u\le1/2\) and
\(b_n\le n/2\), hence \namedref{Theorem}{thm:one-target} applies.
Divide the losses \(6\Pi,6ns\Pi\) by \(D=T\Pi\) and use the
second assertion of \namedref{Lemma}{lem:r6energy}. Undo the swap if used.
Row III loses only a multiple of \(n-1\). Row IV has
\(a_*/2=0.992g\) and \(r_*/2=1.242g\), so it gives the orders
of \namedref{Theorem}{thm:bridge} for
\(\varepsilon(\log s+1.83)\ge0.40189\) before specialization.

There is a simultaneous restriction even without a directional order.
For odd \(p\), \(D\ge s^6p^{s-1}\) and
\(\varepsilon\to0\) as \(s\to\infty\), the proportion of dimension
in the full weight space satisfying just the two input square
conditions of \namedref{Theorem}{thm:bridge} is at most
\(\exp(-(\tfrac23\log(9/8)-o(1))(s-1))\)
by \namedref{Theorem}{thm:full-sh}. In the regime
\(\varepsilon\log s\to0\), impose also the two input orders
and all their power tests up to a fixed integer \(R\ge2\).
The largest surviving fraction over all energy budgets is then
of order
\[
       D^{-1}\#([P,D-P]\cap\mathbb Z)\log(s-1)
\]
by \namedref{Theorem}{thm:joint-density}, with zero fraction for an
empty band. This explains the difference between a dimension
estimate and the existence of a single witness.

\subsection{Arithmetic consequences of the multiplicity distribution}
Return to \(a_0+a_1=a_2\). For \(i=0,1,2\), \(n\ge1\), set
\[
 \alpha_{i,n}=\frac1H
   \sum_{\substack{\ell\mid a_i\\e_\ell=n}} n\log\ell .
\]
Coprimality gives \(\sum_n\alpha_{i,n}=\log(a_i)/H\le1\)
and \(\sum_{i,n}\alpha_{i,n}/n=W/H\). Let \(R_i\) take the value
\(1/n\) with mass \(\alpha_{i,n}\) and zero with the remaining mass.
For an independent copy \(R_i'\) define
\[
 G_{\rm disp}=\tfrac12\sum_i\mathbb E|R_i-R_i'|,\qquad
 \mathcal H(s)=T_3(20001s^{300}),\qquad
 B_M=\sum_{2\le e_\ell<M}(e_\ell-1)\log\ell .
\]

\begin{central}[Profile bounds]\label{main:profile}
Assume the original obstruction of \namedref{Lemma}{lem:r4obstruction}
for the first two assertions.
\begin{enumerate}
\item If each prime \(\ell\mid a_i\) satisfies \(v_\ell(a_i)\ge d_i\) for integers
\(d_i\ge2\) and \(\sum_i1/d_i<1\), then
\(c<T_3(20001\cdot10^{3000})\).
\item If \(0<\omega\le1-W/H-G_{\rm disp}\), then
\(c<\mathcal H(\max\{10^{10},\lceil4/\omega\rceil+3\})\).
\item Under the inputs of \namedref{Theorem}{main:height}, take
\(0<\eta\le1/2\), \(s=\lceil800/\eta^2\rceil\) and
\(M=\lceil80s/\eta\rceil\). If \(W+B_M\le(1-\eta/2)H\), then
\[
               c<T_3(15\cdot32\cdot10^{67}s^{37}\log s).
\]
\end{enumerate}
\end{central}
\noindent
For (1) relabel the summands and their exponents so that
\(a_0\le a_1\). In \namedref{Corollary}{cor:hyperbolic-height} take
\(r_i=1/d_i\). Every summand involving the positive part of
\(1-e_\ell r_i\) vanishes, since \(e_\ell\ge d_i\) on that block.
The reciprocal sum is at most \(41/42\), so the saving is at least
\(1/42\). In \namedref{Theorem}{thm:median-height} the length is
\(\max\{10^{10},\lceil8.01\cdot42\rceil\}=10^{10}\) and
\((10^{10})^{300}=10^{3000}\). For (2) apply
\namedref{Theorem}{thm:gini-height}; the random variables there have
the laws just specified. For (3) take \(\varepsilon=\eta/20\)
in \namedref{Proposition}{prop:restricted-transfer}. Then
\(4s/\varepsilon=80s/\eta\). \namedref{Corollary}{cor:r6ur37} with
\(f=2\) gives \(27+5f=37\).
For a second restricted bound take \(0<\delta\le1/2\) and set
\[
 m=\max\{2048,\lceil0.09406(2+\delta)^2/\delta^2\rceil\},
 \qquad s=\max\{10^{10},m,\lceil10000/\delta\rceil\}.
\]
Assuming Lemmas~\ref{lem:generic-span} and~\ref{lem:r4obstruction},
\namedref{Theorem}{thm:trunc-height} gives
\[
 \sum_{\ell\mid abc}\min(e_\ell,m-1)\log\ell\le(1-\delta)H
 \quad\Longrightarrow\quad c<\mathcal H(s).
\]
\namedref{Theorem}{thm:optimized-charge} minimizes the cost of grouping
individual prime powers. The transfer with unequal quotas is
\namedref{Theorem}{thm:quota}.

\subsection{Which profiles permit polynomial length?}
We now allow arbitrary nonnegative masses with each block sum at
most one. Retain \(R_i,G_{\rm disp}\) and put
\(\eta=1-\sum_{i,n}\alpha_{i,n}/n\). For \(k\ge2\) write
\(h_k=\sum_{j=1}^{k-1}1/j\). Let \((t_1,\ldots,t_{k-1})\)
be uniform on \(t_j\ge0,\ \sum_jt_j\le1\), put
\(Z=\sum_{j=1}^{k-1}t_j/j\) and \(\mu_k=\mathbb EZ=h_k/k\).
Choose \(q_k(x)\) so that \(\Pr(Z\ge q_k(x))=x\), \(0\le x\le1\).
The distribution is continuous and strictly increasing on its
support \([0,1]\). Define the normalized upper integral
\[
 \Psi_k(x)=\frac{\mathbb E[Z\mathbf1_{\{Z\ge q_k(x)\}}]}{\mu_k},
 \qquad \Delta_k=1-\sum_{i,n}\frac{\Psi_k(\alpha_{i,n})}{n}.
\]
The simplex test succeeds when \(\Delta_k>0\).
For arithmetic masses this yields \(c<\mathcal H(s)\) with
\(s=\max\{10^{10},k,\lceil11/(\mu_k\Delta_k)\rceil\}\)
under the two external lemmas in \namedref{Theorem}{thm:simplex-quota}.
Let \(\gamma_{\rm E}\) denote Euler's constant and put
\[
 g_{\rm lim}(x)=\int_0^x[-\log(-\log(1-u))-\gamma_{\rm E}]\,du,
 \qquad \mathcal D=\sum_{i,n}\frac{g_{\rm lim}(\alpha_{i,n})}{n}.
\]
We allow a mass \(m\) at exponent \(e\) to be replaced in its
block by masses \(me_j/e\) at positive integer exponents \(e_j\)
with \(\sum_j e_j=e\), and allow mixtures of these operations.

\begin{central}[Length of the simplex test]\label{main:length}
Along any family with \(\eta\downarrow0\), the least successful
length \(k_{\min}\), with or without these partitions, satisfies
\[
 \log k_{\min}=\mathcal D/\eta+O(\log(1/\eta)).
\]
Thus polynomial length in \(1/\eta\) is possible for this test
exactly when \(\mathcal D=O(\eta\log(1/\eta))\).
\end{central}
\noindent
See \namedref{Theorem}{thm:gap-law} and \namedref{Corollary}{cor:split}.
In particular the criterion concerns a sufficient test for forms.

\subsection{What joint ranks within a chart can change}
Fix \(p>k\ge2\) and \(1\le N<p\), with the original or partitioned
masses supported on \(n\le N\). Put \(U=(1,u_1,\ldots,u_{k-1})\)
and let \([x]=(x,0,\ldots,0)\) be the Teichm\"uller representative.
Let \(M_0\) be an \(r\)-dimensional space of polynomials in the
\(u_j\) over \(K\), containing a nonconstant member and stable under
\[
 U\mapsto U^{-1},\qquad U\mapsto [(z-1)^{-1}]([z]U-1),
 \qquad U\mapsto U^2
\]
with indeterminate \(z\) in the middle substitution.
Use weight \(p^j\) on \(u_j\) and require maximum weight at most
\(D/2\) for an integer \(D\ge1\). Take a basis of \(M_0\) and
multiply its elements by independent homogeneous binary coefficients
of degree \(D\), evaluating \(U=[Y_0/X_0]X/Y\) on \(X_0Y_0\ne0\).
The rational input space has dimension \(r(D+1)\).

In chart \(i\) expand with respect to the first base coordinate
at fixed second base coordinate and the corresponding principal
unit \(U'\), as in \namedref{Section}{sec:chart-rank6}. Write \(f_m\)
for the coefficient of index \(m\) after the binary factor is
removed. For quotas \(0\le t_i,b_{i,n}\le D/2\), let \(c_i\) be
the joint codimension in that space of the conditions
\[
 f_m=0\ \ (m<t_i),\qquad
 \deg_w f_m((U')^n)\le n(m-b_{i,n})
 \quad(0\le m\le D,\ 1\le n\le N),
\]
where \(\deg_w\) is maximum positive-slot weight and
\(\deg_w0=-\infty\). Set
\[
 B_*=\sum_i\left(\sum_n\alpha_{i,n}b_{i,n}
             +(1-\sum_n\alpha_{i,n})t_i\right)-D.
\]
\begin{central}[Obstruction for the sum of three ranks]\label{main:barrier}
If \(B_*\ge1\) and \(\sum_i c_i<r(D+1)\), then
\(\eta h_k>G_{\rm disp}\). After partitioning, compute \(B_*\)
and the ranks for the new profile. The necessary inequality
continues to hold for the original profile. For masses
\(1/2-\eta,1/2+\eta\) at \(2,6\) respectively in each block,
\[
             \liminf_{\eta\downarrow0}\eta\log k\ge1/4 .
\]
\end{central}
\noindent
This is \namedref{Theorem}{thm:joint-obstruction6}. For the same family
the simplex test requires a lower limit at least
\(2g_{\rm lim}(1/2)\ge1/2\) by \namedref{Example}{ex:26}.
For \(57^2+1624^2=1625^2\), the exact minimum simplex length
is \(909131792\) (\namedref{Proposition}{prop:finite5}).
The first length allowed by the continuous joint inequality is
\(475548\), while the dispersion inequality alone requires
\(k\ge624\) (\namedref{Example}{ex:joint-six}). These integers answer
three different tests. None gives the minimum length of an
arbitrary auxiliary form. Dependencies between distinct charts
remain a possible source of improvement.

\subsection{Two structural calculations used in the local arguments}
The following results specify what can be done before passing to a
prescribed point. A principal unit is a Witt vector with slot zero
equal to one. Invariance under simultaneous multiplication by
principal units always means a polynomial identity in the remaining
slots of the multiplier. Write \(x=X_0,\ y=Y_0\) and
\(L_1=y^p X_1-x^p Y_1\).

\begin{central}[Invariant ring and powers in length three]\label{main:ring}
At \(s=3\) put \(P_2=p^2\) and let \(\chi_p=1\) for \(p=2\)
and \(0\) otherwise. The expressions
\[
 A_3=y^{3P_2}(X/Y)_2,\qquad B_3=x^{3P_2}(Y/X)_2
\]
defined initially on \(xy\ne0\) extend to polynomials. The invariant
ring over \(\Bbbk\) is generated by \(x,y,L_1,A_3,B_3\) with the sole relation
\[
 x^{P_2}A_3+y^{P_2}B_3=L_1^{2p}+\chi_p x^{P_2}y^{P_2}L_1^p.
\]
For odd \(p\), over \(K\), take any three invertible Witt-linear charts.
In chart \(i\) use independent vectors \(G,Z,V\) and put
\(v_{i,e}(F)=v_{G_0}F_i(G^e Z,V)\).
For all sufficiently large \(D/P_2\), uniformly in the prime and
the charts, there are nonzero homogeneous forms of weight \(D\) with
the following lower bounds in each chart. A different form is allowed
for each row.
\[
\begin{array}{c|ccc}
 &\ord_U F_i/D&v_{i,2}(F)/D& v_{i,e}(F)/D,\ e\ge3\\\hline
 \text{first form}&0.41&0.41&0.41(e-1)\\
 \text{second form}&0.42418&0.197159&0.42418e-2/3
\end{array}
\]
\end{central}
\noindent
The presentation is \namedref{Theorem}{thm:triple-ring}.
\namedref{Theorem}{thm:joint3} proves the two rows, including the independent
multiplier \(Z\). At general length let \(J_s(u)\) be the volume of the
part of the unit cube with coordinate average less than \(u\).
If \(0<u_X,u_Y,u_S<1\) and \(\sum_{i\in\{X,Y,S\}}J_s(u_i)<1\), then every
sufficiently large weight \(D\) admits a nonzero form with the three
orders at least \(\lfloor u_iD\rfloor\), by \namedref{Theorem}{thm:tower}.
The uniform large-weight quantifier here concerns the weights for
fixed \(s,p\) and fixed thresholds.

\begin{central}[Weighted orders in length two]\label{main:weighted}
Take \(s=2\) and the standard three charts. For \(1\le e<p\) set
\[
 \nu_{i,1-1/e}(F)=e^{-1}v_{G_0}F_i(G^e,V),\qquad
 \nu_{i,1}(F)=\ord_U F_i .
\]
For each \(i\) give \(\lambda_i\) any probability distribution on
\(\{1\}\cup\{1-1/e:1\le e<p\}\), and take an independent copy
\(\lambda_i'\). Put \(M_\lambda=\sum_i\mathbb E\min(\lambda_i,\lambda_i')\).
Over all nonzero homogeneous two-slot forms of weight \(D>0\) define
\(\mathcal P_p=\sup_{D,F}D^{-1}\sum_i\mathbb E\nu_{i,\lambda_i}(F)\).
Then
\[
 \max\{1,\sqrt{M_\lambda/2}\}\le\mathcal P_p\le
 \max\{1,\sqrt{(1/2+1/(4p))M_\lambda}\}.
\]
\end{central}
\noindent
The proof is \namedref{Theorem}{thm:gini-support}. When the positive
exponents in the arithmetic profile are less than \(p\), take
\(\lambda_i=1-R_i\). Using
\(2\min(x,y)=x+y-|x-y|\) gives
\[
 M_\lambda
   =\sum_i(1-\mathbb E R_i-\tfrac12\mathbb E|R_i-R_i'|)
   =3-W/H-G_{\rm disp}.
\]
Thus \(M_\lambda>2\) is precisely the strict saving in the
second assertion of \namedref{Theorem}{main:profile}. In an application
to unbounded exponents the partition and target argument in
\namedref{Section}{sec:gini} is still necessary.

\subsection{Proof strategy and dependencies}
The first finite weights in Sections~\ref{sec:eliminate} and~\ref{sec:linear-interp} are governed by a
linear syzygy and a translated interpolation condition. The latter
has maximal rank by a change to a basis of falling factorials.
Section~4 explains the allowable changes of direction over arbitrary
coefficient algebras. Sections~5 and~6 treat evaluation and the first
jet estimates in this range.

For unbounded weights at length two, \namedref{Section}{sec:global-witt}
reduces existence to invariants of a formal translation. A primitive
linear equation in the invariant variable gives the sharp uniform
upper bound. In \namedref{Section}{sec:region} a differential sends each
nonbinary irreducible to a coprime form with controlled orders.
Elimination against this form bounds all three orders together.
\namedref{Section}{sec:extremal} uses the same intersection bound between
distinct components. This forces a unique orbit above the volume
threshold, which explains why a finite certificate can settle all
weights. The sharpened error estimate uses the integer steps of
the local orders. The geometric precedent for studying curves above
a volume threshold includes \cite[arXiv version, \S2, Proposition~2.22]{DHKRS}. Here the three centres
are prescribed by the Witt carry.

Sections~\ref{sec:invariant-detection} and~\ref{sec:full-detection}
separate the existence of a form from nonvanishing at a prescribed
point. The lower bound for detection by invariants uses the surface
intersection formulas and the Nakai--Moishezon criterion in
\cite[Ch.~V, \S\S1--3, in particular Theorem~1.10]{Hartshorne}. The fixed-length upper bound in
\namedref{Section}{sec:fixedlength} uses neither the surface argument nor
the computations. It follows by constructing rational families with
two prescribed contacts. A divided ghost differential and the Cartier
operator control their degrees. \namedref{Section}{sec:length-lower}
counts monomials with a single last-slot determinant. The presentation
at length three in \namedref{Section}{sec:triple} strengthens that count.
\namedref{Section}{sec:tower} gives a second lower bound. The tower of
projective lines uses the geometry of successive Witt lattice
modifications \cite[\S1.3 and Appendix~B]{TowerZhu}, \cite[\S8.2]{TowerBS}. Its equivariant Euler
characteristic gives a product of finite sums. Fujita vanishing
controls the discrepancy with global sections. A boundary argument
then identifies the sections with all principal-unit invariants in
weights divisible by \(sp^{s-1}\), giving the cube distribution in
all large weights. \namedref{Section}{sec:multi-interpolation} gives a dimension algorithm
when the first-range formula no longer applies.

\clearpage
\subsection{Dependencies of the main results}
Each arrow records a use of the preceding result or construction.
Boxes with a dashed outline mark arithmetic inputs from the external
development. The diagrams separate distinct proof routes. A common
destination can collect separate assertions of a theorem.
\begingroup
\tikzset{
  result/.style={draw=citeblue!70!black,fill=citeblue!4,rounded corners=2pt,
     align=center,text width=61mm,inner sep=3pt,minimum height=11mm,
     font=\small},
  focus/.style={result,draw=urlgreen,fill=urlgreen!6},
  source/.style={result,dashed,draw=black!80,fill=black!3},
  arrow/.style={-{Stealth[length=2mm]},draw=black!70,semithick},
  chart/.style={x=1cm,y=1cm}}
\newcommand{\depbox}[5]{\node[#1] (#2) at (#3,#4) {#5};}
\newcommand{\deparr}[2]{\draw[arrow] (#1) -- (#2);}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[chart]
\depbox{result}{a}{-3.55}{0}{Elimination and interpolation\\
Lemmas~\ref{lem:normal}, \ref{lem:interpolation} and~\ref{lem:rank}}
\depbox{result}{b}{3.55}{0}{Contacts and invariant sections\\
Sections~\ref{sec:fixedlength}--\ref{sec:tower}}
\depbox{focus}{c}{-3.55}{-1.70}{\namedref{Theorem}{thm:dimension}\\
First range and \namedref{Corollary}{cor:first}}
\depbox{result}{d}{3.55}{-1.70}{Bounds for general length\\
Theorems~\ref{thm:fixed-length}, \ref{thm:length-lower} and~\ref{thm:tower}}
\depbox{result}{e}{-3.55}{-3.40}{Length two and extremal curves\\
Sections~\ref{sec:global-witt}--\ref{sec:extremal}}
\depbox{focus}{f}{3.55}{-3.40}{\namedref{Theorem}{thm:summary}\\
Uniform and exact bounds}
\depbox{result}{g}{-3.55}{-5.10}{Detection at length two\\
\namedref{Theorem}{thm:full-detection}}
\depbox{result}{h}{3.55}{-5.10}{Descent of the gap\\
\namedref{Theorem}{thm:r5descent}}
\depbox{result}{i}{-3.55}{-6.80}{Invariant presentation at length three\\
\namedref{Theorem}{thm:triple-ring}}
\depbox{focus}{j}{3.55}{-6.80}{\namedref{Theorem}{main:ring}\\
All powers in \namedref{Theorem}{thm:joint3}}
\deparr{i}{j}
\deparr{a}{c}\deparr{b}{d}\deparr{c}{e}\deparr{d}{f}
\deparr{e}{f}\deparr{e}{g}\deparr{f}{h}
\end{tikzpicture}
\caption{Fixed lengths. The equality cases enter through the left
branch. The right branch treats varying length. The bottom row gives a separate length-three construction.}\label{fig:local}
\end{figure}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[chart]
\depbox{result}{a}{-3.55}{0}{Order and power equations\\
Sections~\ref{sec:count}--\ref{sec:cert}}
\depbox{result}{b}{3.55}{0}{Square substitution and reflection\\
Sections~\ref{sec:square-rank}--\ref{sec:bridge}}
\depbox{result}{c}{-3.55}{-1.70}{Complementary order and collisions\\
Sections~\ref{sec:window}--\ref{sec:optimized}}
\depbox{focus}{d}{3.55}{-1.70}{\namedref{Theorem}{thm:bridge}\\
Sufficient tests and rank losses}
\depbox{result}{e}{-3.55}{-3.40}{Excess multiplicity and reflection\\
Theorems~\ref{thm:overlap} and~\ref{thm:reflected6}}
\depbox{source}{f}{3.55}{-3.40}{Generic span\\
\namedref{Lemma}{lem:generic-span}}
\depbox{result}{g}{-3.55}{-5.10}{Truncation of the energy tail\\
\namedref{Lemma}{lem:r6energy}}
\depbox{result}{h}{3.55}{-5.10}{One prescribed point\\
\namedref{Theorem}{thm:one-target}}
\depbox{focus}{i}{0}{-6.80}{\namedref{Theorem}{main:reflected}\\
Orders, energy and specialization}
\deparr{a}{c}\deparr{b}{d}\deparr{c}{d}\deparr{c}{e}\deparr{e}{g}
\deparr{f}{h}\deparr{g}{i}\deparr{h}{i}
\end{tikzpicture}
\caption{Power tests. Generic span enters the prescribed-point
conclusion. The all-power assertion precedes that step.}\label{fig:powers}
\end{figure}
\clearpage

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[chart]
\depbox{source}{a}{-3.55}{0}{Polarization, orbits and packets\\
\namedref{Section}{sec:r6decoder}}
\depbox{source}{b}{3.55}{0}{Line and tensor price inputs\\
\namedref{Section}{sec:r6transport}, \namedref{Lemma}{lem:r6-prices}}
\depbox{result}{c}{-3.55}{-1.70}{Decoding and transport\\
Theorems~\ref{thm:r5scale} and~\ref{thm:r6transport}}
\depbox{result}{d}{3.55}{-1.70}{Three-colour mask construction\\
\namedref{Theorem}{thm:r6periodic}}
\depbox{result}{e}{-3.55}{-3.40}{Variable ratios and quotas\\
Theorems~\ref{thm:r6obstruction} and~\ref{thm:r6quota}}
\depbox{result}{f}{3.55}{-3.40}{Smaller mask and energy budgets\\
\namedref{Corollary}{cor:r6extra}}
\depbox{result}{g}{-3.55}{-5.10}{Local orders at a prescribed point\\
\namedref{Theorem}{main:reflected}, \namedref{Lemma}{lem:r6floor}}
\depbox{focus}{h}{3.55}{-5.10}{\namedref{Theorem}{main:height}\\
\namedref{Theorem}{thm:best6}, \namedref{Corollary}{cor:best6}}
\deparr{a}{c}\deparr{b}{d}\deparr{c}{d}\deparr{c}{e}
\deparr{d}{f}\deparr{e}{f}\deparr{f}{h}\deparr{g}{h}
\end{tikzpicture}
\caption{Ordinary radical. The exponent \(31\) uses both the
periodic construction and the energy bound. For generic span see \namedref{Figure}{fig:powers}.}\label{fig:global}
\end{figure}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[chart]
\depbox{source}{a}{-3.55}{0}{Original obstruction\\
\namedref{Lemma}{lem:r4obstruction}}
\depbox{result}{b}{3.55}{0}{Quotas and weighted power orders\\
Theorems~\ref{thm:quota} and~\ref{main:weighted}}
\depbox{focus}{c}{-3.55}{-1.70}{\namedref{Theorem}{main:profile}, parts (1)--(2)\\
Sections~\ref{sec:consequences} and~\ref{sec:gini}}
\depbox{focus}{d}{3.55}{-1.70}{\namedref{Theorem}{main:profile}, part (3)\\
\namedref{Proposition}{prop:restricted-transfer}, \namedref{Corollary}{cor:r6ur37}}
\depbox{result}{e}{-3.55}{-3.55}{Simplex upper integrals\\
\namedref{Section}{sec:simplex-quota}}
\depbox{result}{f}{3.55}{-3.55}{Stable spaces and chart ranks\\
\namedref{Theorem}{thm:space6}, \namedref{Lemma}{lem:chart-rank6}}
\depbox{focus}{g}{-3.55}{-5.25}{\namedref{Theorem}{main:length}\\
\namedref{Theorem}{thm:gap-law}, \namedref{Corollary}{cor:split}}
\depbox{focus}{h}{3.55}{-5.25}{\namedref{Theorem}{main:barrier}\\
\namedref{Theorem}{thm:joint-obstruction6}}
\deparr{a}{c}\deparr{b}{c}\deparr{e}{g}\deparr{f}{h}
\end{tikzpicture}
\caption{Multiplicity profiles. Part (3) uses the restricted
transfer with the smaller budgets of \namedref{Figure}{fig:global}.
The bottom branches concern dimension tests only.}\label{fig:profile}
\end{figure}

\noindent
In particular the arithmetic deductions do not assume that the simplex
criterion is necessary for existence. The three-chart obstruction uses
additivity of the budget for codimensions. It does not give equality
between that sum and the codimension of the intersection.
\endgroup
\clearpage

\section{Eliminating higher slots}\label{sec:eliminate}
Write \(k=\Bbbk\) for the coefficient field in the directional
calculations.
Assume throughout this section that \(s\ge2\), \(1\le t\le p\) and
\(D<3t\). Put \(x=X_0, u=X_1, y=Y_0, v=Y_1\).
If \(p\ge3\), the next possible weight is \(p^2\ge3p>D\).
If \(p=2\), a slot of index two could occur only for \(D=4\) or \(5\),
and then \(t=2\). Any monomial using \(X_2\) has remaining weight
at most one, hence has \(Y\)-weight less than two. The \(Y\)-order
condition kills it. The same argument applies to \(Y_2\).
No higher slot occurs. Conversely a polynomial in the first two slots
has the same orders in any length because the first two addition and
subtraction coordinates use only these slots.

Define the integral carry polynomial
\[
 B_p(x,y)=\frac{(x+y)^p-x^p-y^p}{p}\in\Z[x,y].
\]
Binomial divisibility makes this an integral polynomial. Below the same
letter denotes its reduction to \(k\). In the coordinates
\(z=S_0,w=S_1\), the change and its inverse are
\[
 z=x+y,\quad w=u+v-B_p(x,y),\qquad
 x=z-y,\quad u=w-v+B_p(z-y,y).
\tag{2.1}\label{eq:carry}
\]
For the sign, the ghost equation in slot one over the integers reads
\[
 (x+y)^p+p w=(x^p+p u)+(y^p+p v).
\]
Subtracting \((x+y)^p\) and dividing by \(p\) over the integers gives
\(w=u+v-B_p(x,y)\). The integral identity then reduces to \(k\),
also for \(p=2\). A binary form below means a homogeneous
polynomial in \(x,y\) alone, with the ordinary grading.

\begin{lemma}[Normal form]\label{lem:normal}
If \(D<2p\), then \(E_{s,k}(D,t)=0\). If \(D\ge2p\), each of its
elements has a unique presentation
\[
 F=x^ty^t Q(x,y)+m(x,y)(y^pu-x^pv),
 \tag{2.2}\label{eq:normal}
\]
where \(Q,m\) are binary homogeneous forms of respective degrees
\(D-2t,D-2p\). For given \(m\), there is at most one admissible \(Q\).
\end{lemma}

\begin{proof}
Since \(D<3p\), the degree in \(u,v\) is at most two. For \(D\ge 2p\)
all coefficients of the quadratic part have ordinary degree \(D-2p<t\),
because \(D<3t\) and \(t\le p\). The coefficients of \(u^2,v^2\)
must be divisible by \(y^t,x^t\), respectively, and are therefore
zero. If \(G(x,y)uv\) remains, its coefficient of \(v^2\) after
\eqref{eq:carry} is \(-G(z-y,y)\). It must be divisible by \(z^t\),
which forces \(G=0\). For \(D<2p\) there is no quadratic part.

Write the polynomial as \(P(x,y)+A(x,y)u+B(x,y)v\), where a
negative coefficient degree means the coefficient is zero. The first
two directional conditions give
\[
 x^ty^t\mid P,\qquad y^t\mid A,\qquad x^t\mid B .
\]
By \eqref{eq:carry}, the coefficient of \(v\) in the third coordinates
gives \((x+y)^t\mid B-A\). Consider the polynomial
\(J=x^p A+y^p B\). Both \(x^t\) and \(y^t\) divide it since
\(t\le p\). Modulo \((x+y)^t\) it is congruent to
\((x^p+y^p)A=(x+y)^p A\), so that \((x+y)^t\) also divides \(J\).
Thus \(J\) is either zero or has degree at least \(3t\).
Its degree when nonzero would be \(D\). Therefore \(J=0\).
Coprimality of \(x^p,y^p\) gives
\[
              A=y^p m,\qquad B=-x^p m .
\]
Here \(m\) has degree \(D-2p\), so it vanishes if \(D<2p\).
A purely binary polynomial satisfying all three conditions is divisible
by \(x^t y^t(x+y)^t\) and vanishes in our degree range. This proves
the first assertion, and also uniqueness for fixed \(m\) by subtraction.
\end{proof}

\section{Interpolation and the rank computation}\label{sec:linear-interp}
Retain \(s\ge2\) and \(1\le t\le p\). Assume now \(2p\le D<3t\)
and define integers
\[
 d=D-2p,\quad n=p-t,\quad q=D-2t=2n+d,\quad
 h=t-1-q=3t-D-1.
\tag{3.1}\label{eq:parameters}
\]
Thus \(d,n,q,h\ge0\), \(q\le t-1\), and \(d+3n=D+p-3t<p\).
In particular the integers \(0,\ldots,d\) are distinct in \(k\).
Dehomogenizing a binary form of degree \(e\ge0\) by \(x=z-1,y=1\)
identifies it with a polynomial in \(z\) of degree at most \(e\).
The inverse sends \(A(z)\) to \(y^e A((x+y)/y)\), which is a polynomial.
Divisibility by \((x+y)^t\) of a homogeneous binary form is detected
by divisibility by \(z^t\) after dehomogenization, since in the binary
coordinates \(z=x+y,y\) the power of \(y\) in each term is fixed by
its power of \(z\).

Define \(\mathcal L(z)=-\sum_{j=1}^{p-1} z^j/j\in k[z]\) and
\(H(z)=(1-z)^n \mathcal L(z)\). All denominators in \(\mathcal L\) are units in \(k\).
For a polynomial or a series \(A\), the notation \([z^i]A\) denotes
its coefficient of \(z^i\).

\begin{lemma}[Interpolation criterion]\label{lem:interpolation}
The normal form \eqref{eq:normal} identifies \(E_{s,k}(D,t)\) with
the space of \(M(z)=m(z-1,1)\) of degree at most \(d\) satisfying
\[
           [z^i]M(z)H(z)=0\qquad(q+1\le i\le t-1).
\tag{3.2}\label{eq:jets}
\]
The correcting polynomial is recovered from the unique remainder of
degree less than \(t\) of
\(-M(z) B_p(z-1,1)/(z-1)^t\) modulo \(z^t\). This remainder is
\(Q(z-1,1)\).
\end{lemma}

\begin{proof}
The first two directions are already satisfied in \eqref{eq:normal}.
In the third coordinates the terms involving \(w,v\) are
\(m(y^p w-z^p v)\), which have \(S\)-weight at least \(t\).
The remaining condition upon dehomogenization is
\[
    (z-1)^t Q(z-1,1)+ M(z)B_p(z-1,1)\equiv0\pmod {z^t}.
\]
The factor of \(Q\) is a unit modulo \(z^t\), and its degree bound is
\(q\). This gives the stated construction. To obtain \eqref{eq:jets}
we compute the carry. Before reduction,
\[
 B_p(z-1,1)=\frac{z^p-(z-1)^p-1}{p}.
\]
For odd \(p\) its constant term is zero. Its coefficient for
\(1\le j<p\) is congruent to \(-1/j\) modulo \(p\), since
\(\binom pj/p=\binom{p-1}{j-1}/j\) and
\(\binom{p-1}{j-1}\equiv(-1)^{j-1}\pmod p\).
For \(p=2\), \(B_2(z-1,1)=z-1\) instead has the additional constant
\(1\) modulo two and the same coefficient of \(z\).
As \(t\le p\), the identity \((1-z)^p=1-z^p\) gives
\((1-z)^{-t}\equiv(1-z)^n\pmod{z^t}\). Up to a nonzero sign
the remainder used for \(Q\) is therefore the remainder of \(MH\),
with an additional polynomial of degree at most \(d+n\) for \(p=2\).
Because \(d+n\le q\), the additional polynomial contributes no
condition in \eqref{eq:jets}. Vanishing of these coefficients is
equivalent to the degree bound on the remainder.
\end{proof}

\begin{lemma}[Maximal rank]\label{lem:rank}
The \(h\) conditions in \eqref{eq:jets} on the \(d+1\) coefficients of
\(M\) have rank \(\min(h,d+1)\).
\end{lemma}
\begin{proof}
There is nothing to prove if \(h=0\). For an indeterminate \(T\)
and an integer \(b\ge0\), write
\(\fall{T}{b}=\prod_{a=0}^{b-1}(T-a)\), with empty product one.
For \(n<a<p\), one has in \(k\)
\[
                  [z^a]H(z)=
       \frac{(-1)^{n+1}n!}{\fall{a}{n+1}} .
\tag{3.3}\label{eq:finite-log}
\]
Indeed, over \(\mathbb Q[T]\) the coefficient \([z^a](1-z)^T\) is
\((-1)^a\fall{T}{a}/a!\). Differentiating this coefficient at \(T=n\)
differentiates the factor \(T-n\), since all the other product-rule
terms vanish there. This gives
\((-1)^{n+1}n!(a-n-1)!/a!\).
On the series side the derivative is
\([z^a](1-z)^n\log(1-z)\). Up to degree \(a<p\) the coefficients
of the logarithm are \(p\)-integral and reduce to those of \(\mathcal L\).
This proves \eqref{eq:finite-log}.

Use \(1,z,\ldots,z^d\) as the column basis and
\(i=q+1,\ldots,t-1\) as row indices. The matrix entry in column \(j\)
is \([z^{i-j}]H\). Its index satisfies
\[
       n<i-j\quad\text{since }i-j\ge2n+1,\qquad i-j<p.
\]
By \eqref{eq:finite-log} all entries are a common nonzero scalar times
\(1/\fall{i-j}{n+1}\). Every row denominator \(\fall{i}{n+d+1}\)
is nonzero, since \(i\ge2n+d+1>n+d\) and \(i<p\).
After multiplication of the rows by these denominators the matrix is
the evaluation matrix of the polynomials
\[
      V_j(T)=\fall{T}{j}\fall{T-j-n-1}{d-j},
                 \qquad 0\le j\le d .
\]
To see that these form a basis in degrees at most \(d\), evaluate
them at \(T=0,\ldots,d\). For \(T<j\) in this list the first factor
vanishes. The diagonal is
\(V_j(j)=j!\fall{-n-1}{d-j}\), nonzero in \(k\) because
\(n+d<p\). Thus the evaluation matrix is triangular and invertible.
Finally put \(I=\{q+1,\ldots,t-1\}\), the set of row indices.
These are \(h\) distinct elements of \(k\).
Suppose \(1\le h\le d+1\). For each \(i\in I\) the polynomial
\[
        \prod_{\substack{r\in I\\r\ne i}}\frac{T-r}{i-r}
\]
has degree \(h-1\le d\) and evaluates to the \(i\)th coordinate
vector on \(I\). All denominators are units. Hence evaluation is
surjective. If \(h>d+1\), a polynomial of degree at most \(d\)
vanishing on \(I\) has more roots than its degree and is zero.
Thus evaluation is injective in this case.
In all cases the rank is \(\min(h,d+1)\).
\end{proof}

\begin{proof}[Proof of \namedref{Theorem}{thm:dimension}]
For \(D<2p\), \namedref{Lemma}{lem:normal} gives zero and
\(2D-2p-3t+2=(D-2p)+(D-3t)+2\le0\).
For \(D\ge2p\), Lemmas~\ref{lem:interpolation} and~\ref{lem:rank}
give the dimension \(\max(0,d+1-h)\).
Substitution from \eqref{eq:parameters} yields the formula.
\end{proof}

\begin{proof}[Proof of \namedref{Corollary}{cor:first}]
At each weight it is enough to test \(t=\lfloor D/3\rfloor+1\),
since the admissible spaces decrease with \(t\). Up to \(D=2p+1\)
this value of \(t\) satisfies \(t\le p\), including \(p=2\).
All \(D<2p\) fail by \namedref{Lemma}{lem:normal}. If \(p=3a+1\),
then \(D=2p=6a+2\) gives \(t=2a+1\) and the dimension formula gives
one. If \(p=3a+2\), the weights \(2p=6a+4\) and \(2p+1=6a+5\)
both give \(t=2a+2\), and the dimensions are zero and two.
If \(p=3\), weights six and seven have \(t=3\), with dimensions zero
and one. Increasing \(t\) by one lowers the expression in the dimension
formula by three provided \(t+1\le p\). In the remaining cases
\(t=p\) (namely \(p=2,3\)), the inequality \(2(t+1)>D\) at the first
weight excludes any larger common order because the sum of the two input
weights of every individual monomial is \(D\).
\end{proof}

\subsection{A direct check of the boundary obstruction}
The boundary \(p\equiv2\pmod3\), \(D=2p\) illustrates why the carry
matters. Suppose first that \(p\) is odd, and put \(t=(2p+2)/3\).
Here \(d=0\), \(q=t-2\).
For a nonzero constant \(m\), the only obstruction is the coefficient
of \(z^{t-1}\) in \((1-z)^{-t}\log(1-z)\). Up to its sign it equals
\[
  \binom{2t-2}{t-1}\sum_{j=t}^{2t-2}\frac1j .
\tag{3.4}\label{eq:harmonic}
\]
Indeed \([z^b](1-z)^{-T}=
\prod_{j=0}^{b-1}(T+j)/b!\). Differentiating in \(T\), substituting
\(T=t,b=t-1\), and comparing the coefficient of the logarithm proves
\eqref{eq:harmonic}. Now \(t-1<p\le2t-2<2p\) and \(t\le p\).
The binomial coefficient contains exactly one factor of \(p\) and
the sum contains precisely one term with denominator divisible by
\(p\), namely \(1/p\). The product has \(p\)-adic valuation zero.
Its nonzero reduction prevents interpolation. For \(p=2\), the
parameters at weight four are \(t=2,q=0\). The actual carry is
\(z+1\) and \((z-1)^2\equiv1\pmod {z^2}\), so the linear coefficient
cannot be corrected by a constant. For \(p=3,D=6,t=3\), the
correction also has degree zero and \((z-1)^3\) is constant modulo
\(z^3\), whereas the coefficient of \(z\) in the carry is \(-1\).
These checks exhibit the obstruction before imposing any pointwise
nonvanishing conditions.

\subsection{Three independently prescribed orders}
For nonnegative integers \(a,b,c\), let \(E_{s,k}(D;a,b,c)\) be
the space of homogeneous forms of weight \(D\) having order at least
\(a\) in the chart \((X,Y)\), at least \(b\) in \((Y,X)\) and at
least \(c\) in \((S,Y)\), where \(S=X+Y\).

\begin{theorem}[Unequal orders]\label{thm:unequal}
Let \(s\ge2\), \(0\le a,b,c\le p\), and \(T=a+b+c\). For \(0\le D<T\),
\[
       \dim_k E_{s,k}(D;a,b,c)=\max\{0,\,2D-2p-T+2\}.
\]
In particular, within this range the dimension depends on the three
orders only through their sum.
\end{theorem}

\begin{proof}
If an order is zero, the two remaining directions are independent Witt
coordinates. To justify this directly for the pair \((X,S)\), its
inverse is \((X,Y)=(X,S-X)\). For \((Y,S)\) use \(X=S-Y\).
In measuring order in either coordinate, changing its complement from
the original one to the other coordinate preserves the inequality because
substituting a new complement by its expression in the old pair never
decreases first-variable weight, and the inverse has the same
property. Thus the two required orders already sum to \(T>D\), so
there is no admissible monomial. Since \(T\le 2p\) and \(D<T\), the
stated expression is zero in this case.

Suppose \(a,b,c>0\). Any monomial with an \(X\)-slot of index two or
higher has remaining weight at most \(D-p^2<T-p^2\le b\), since
\(a+c\le2p\le p^2\). This violates the input order in \(Y\). Exchanging
inputs excludes higher \(Y\)-slots. In addition \(D<3p\) and
\(D-2p<T-2p\le\min(a,b,c)\). Thus the proof of
\namedref{Lemma}{lem:normal} excludes \(u^2,v^2,uv\), using respectively
orders \(b,a,c\). In its notation the first two input conditions give
\(x^a y^b\mid P,\ y^b\mid A,\ x^a\mid B\). The third condition gives
\((x+y)^c\mid B-A\). Consequently
\(x^a y^b(x+y)^c\mid x^pA+y^pB\), and the right side must vanish
by its degree. We obtain
\[
            F=x^a y^b Q + m(y^p u-x^p v).
\]
As before, the polynomial \(Q\) is unique for fixed \(m\). For \(D<2p\)
this already proves the assertion, since \(D-T\le-1\) and
\(D-2p\le-1\).

For \(D\ge2p\) set
\[
 d=D-2p,\qquad q=D-a-b,\qquad n=p-a,\qquad h=c-1-q.
\]
Now \(d,q,n,h\ge0\), \(q<c\), and \(n+d=D-a-p<b+c-p\le p\).
In the third chart with \(y=1\), the scalar congruence is
\((z-1)^a Q(z-1,1)+M(z)B_p(z-1,1)\equiv0\pmod{z^c}\).
Here \(\deg Q=q\) as a binary form, and
\(M(z)=m(z-1,1)\) has degree at most \(d\).
The proof of \namedref{Lemma}{lem:interpolation} applies because
\((1-z)^{-a}\equiv(1-z)^n\pmod{z^c}\) and
\(n+d\le q\) follows from \(b\le p\). The rows of the obstruction
matrix are now \(q+1\le i<c\) and its columns are \(0\le j\le d\).
The inequalities
\[
 i-j\ge 2p-a-b+1>n,\qquad i<c\le p,\qquad n+d<p
\]
are precisely those used in \namedref{Lemma}{lem:rank}. They give the
entry formula, nonzero row denominators, and the invertible
triangular change of basis. Its rank is therefore \(\min(h,d+1)\).
Since \(h=T-D-1\), subtracting this rank from \(d+1\) proves the
formula.
\end{proof}

\section{Base change and the choice of directions}
Let \(R\) be a nonzero commutative \(\F_p\)-algebra. Over \(R\)
we impose a directional order bound by requiring membership in
the \(R\)-span of the permitted monomials in that chart. A linear Witt form
\(A=a X+bY\) for \(a,b\in\W_s(R)\) uses Witt multiplication by the
constant coefficients and Witt addition. Its row is \((a,b)\).
A coordinate system is an invertible pair of rows over \(\W_s(R)\).
For a form that is the first coordinate of such a pair,
directional order at least \(t\) means the first-coordinate condition
in that pair. We first show that it is independent of the complement.

\begin{lemma}[Coordinate changes]\label{lem:directions}
Changing the complement of a direction inside an invertible row
system, or multiplying the direction by a Witt unit, preserves
the submodule defined by its directional order. If the three
pairwise row determinants of three Witt forms are units, an invertible
coordinate change and unit scalings identify their three directional
conditions with those for \(X,Y,X+Y\).
\end{lemma}
\begin{proof}
The Witt multiplication polynomial in slot \(a\) is homogeneous of
weight \(p^a\) separately in the two input vectors. To verify this,
work first over \(\Z\) and induct on \(a\) in the ghost equation for
the product. Every term in the numerator for that slot has bidegree
\((p^a,p^a)\), and division by the integer \(p^a\) does not change bidegree.
Specializing one vector to constants preserves homogeneity in the
other. The same ghost induction for addition shows homogeneity in
the combined variables. Thus an invertible Witt-linear substitution
and its inverse preserve total weight. Replacing coordinates
\((A,B)\) by \((eA,cA+fB)\), with \(e,f\) units, replaces slots
of the first vector by polynomials of the same first weight, and
slots of the second by polynomials with nonnegative first weight.
Every permitted monomial remains a sum of permitted monomials.
The inverse substitution proves equality. Finally the first two
rows of the triple give a basis. Writing the third as
\(aA+bB\), the two remaining unit determinant assumptions imply that
\(a,b\) are units. Use \(aA,bB\) as coordinates.
\end{proof}

\begin{corollary}[Scalar extension]\label{cor:base}
For the standard triple the natural map
\[
 E_{s,\F_p}(D,t)\otimes_{\F_p} R\longrightarrow E_{s,R}(D,t)
\]
is an isomorphism for every \(D,t\). For any triple with pairwise unit
determinants the resulting module is isomorphic to this free
\(R\)-module. In the range of \namedref{Theorem}{thm:dimension}, its rank is
the dimension asserted there.
\end{corollary}
\begin{proof}
In a fixed total weight, form the linear map from all homogeneous
polynomials to the direct sum of three coefficient lists of forbidden
monomials in the three charts. Its scalar extension to \(R\) is
exactly the corresponding list map over \(R\), since all substitution
polynomials are defined over \(\F_p\). The desired space is its
kernel. To see exactly what happens to this kernel, choose a basis
of it over \(\F_p\) and extend that basis to the source. The images
of the added vectors are independent and extend to a basis of the
target. In these two bases the only nonzero block is an identity
matrix. The same basis changes are invertible over \(R\), so the
initial kernel basis extends to a free \(R\)-basis of the new kernel
even if \(R\) has zero divisors. Apply \namedref{Lemma}{lem:directions} to change
a given triple to the standard one.
\end{proof}

\begin{proposition}[Repeated residual directions over a field]
For any three primitive Witt forms over \(k\) (at least one coefficient
of each row is a unit), let \(b\) be the number of distinct projective
rows over \(k\) obtained by taking slot zero of their two coefficients.
If \(b=3\), \namedref{Corollary}{cor:first} holds for \(s\ge2\) and the
first weight is infinite for \(s=1\). If \(b=1\) or \(2\), the first
weight is \(b\), the common order there is one, and its extremal space
has dimension one.
\end{proposition}
\begin{proof}
A Witt vector over a field of characteristic \(p\) is a unit precisely
when slot zero is nonzero. Indeed the kernel of the projection to
slot zero contains no unit. If \(a_0\ne0\), solve \(ac=1\) first by
setting \(c_0=a_0^{-1}\). In slot \(j>0\) the ghost product equation
gives coefficient \(\mathsf w_j(a)\) on \(c_j\) after division by \(p^j\)
over the integers, since all earlier product slots are independent
of \(c_j\). After reduction this coefficient is \(a_0^{p^j}\ne0\),
so the previously determined slots give a unique \(c_j\). Thus \(b=3\) gives three unit
determinants. If \(b\le2\), multiply the \(b\) distinct residual linear
forms, taking one representative of each. The resulting binary form
has weight \(b\) and order at least one for every row, as proportional
first slots differ by a nonzero scalar. For \(b=1\) a weight-one
polynomial is an ordinary linear form and must be a scalar multiple
of that row. For \(b=2\), weight one would require a linear form
proportional to two independent ones, which is impossible. In weight
two use distinct rows as coordinates. Positive weight in each vector
with total weight two forces every monomial to be the product of
the two first slots. The residual product already exhibited spans
the space. A nonzero polynomial cannot have input order two in both
distinct directions at weight two. For \(b=1\) an order greater than
one is impossible in weight one.
\end{proof}

\section{The first weight detecting every ordinary target}
\label{sec:detector}

Let $k$ be a field of characteristic $p$ and $s\ge2$ the Witt length.
Put $x=X_0$, $u=X_1$, $y=Y_0$, $v=Y_1$. Write $z=x+y$ and $U=\{xyz\ne0\}$ in the space of pairs of Witt vectors.
For weight $D$ put $t_D=\lfloor D/3\rfloor+1$ and let $E_D$ be the
$k$-space of homogeneous forms of weight $D$ with all three directional
orders at least $t_D$. The first detecting weight $D_{\rm det}(p,s)$ is
the least $D$ such that, for every $P\in U(\overline{k})$, some $F\in E_D$
satisfies $F(P)\ne0$. The form may depend on $P$. Testing a $k$-basis
suffices, including after extending the field. The condition is pointwise. Prescribed higher jets and divisibility after power substitutions require
additional conditions.

\begin{theorem}\label{thm:pointwise}
The first detecting weight is independent of $s\ge2$. The table also
records the first nonzero weight and the required directional order at
the detecting weight.
\[
\begin{array}{c|c|c|c}
p & D_{\min}&D_{\rm det}(p,s)&t_{D_{\rm det}}\\ \hline
3&7&8&3\\
p\equiv1\bmod3&2p&2p+2&(2p+4)/3\\
p\equiv2\bmod3\quad(\text{including }p=2)&2p+1&2p+1&(2p+2)/3
\end{array}
\]
\end{theorem}

\begin{proof}
At all weights up to the proposed detecting weight, a monomial involving
a slot of index at least two would have weight at least $p^2+t_D$, because
the other Witt variable contributes at least $t_D$. This exceeds $D$,
including $p=2$ where $D\le5$. Witt addition in the first two slots
commutes with truncation. It therefore suffices to work at length two.

Put $L=y^pu-x^pv$. By \eqref{eq:normal}, each form in the weights used
below has the shape $F_m=mL+P_m$ with $m,P_m$ binary forms in $x,y$ and
$\deg m=D-2p$. The coefficient map $F_m\mapsto m$ is injective because a purely
binary form satisfying the three conditions is divisible by $(xyz)^{t_D}$
and $D<3t_D$.

Suppose first that $p\equiv2\bmod3$. Put $D=2p+1$, $t=t_D$, so that
$D=3t-1$. The dimension is two. Thus every linear $m$ occurs.
Choose $F_x,F_y$ with coefficients $x,y$. In $W=xF_y-yF_x$ the terms
in $L$ cancel. The remaining binary form has degree $3t$ and its three
orders are at least $t$, since multiplication by a polynomial cannot
lower those orders. Consequently $W=\xi_0(xyz)^t$ for some $\xi_0\in k$.
If $\xi_0=0$, coprimality gives $F_x=xH$ and $F_y=yH$ for a homogeneous
$H$ of weight $D-1$. In the $X$ direction $y$ has order zero, hence $H$
has order at least $t$. The $Y$ and $S$ cases follow using $xH$ and
$yH$, respectively. Here directional orders are additive in products
since products of nonzero lowest-weight components are nonzero.
The dimension formula gives dimension zero at $(D-1,t)$, a contradiction.
The resulting identity with $\xi_0\ne0$ implies that at least one of
$F_x,F_y$ detects each point of $U$. Smaller weights have no solutions.

Now suppose $p\equiv1\bmod3$. At the first weight $2p$ a single form
$L+P$ spans the space. For fixed $x,y$ with $xyz\ne0$ its coefficient
of $u$ is nonzero, so after choosing $v$ we can solve for $u$ to
obtain a geometric base point. At $2p+1$ the dimension at $t_{2p+1}$
is zero. Put $D=2p+2$ and $t=(2p+4)/3$, so that $D=3t-2$.
The dimension at $(D,t)$ is two. Choose a basis $F_1,F_2$ with independent
quadratic coefficients $m_1,m_2$. Eliminating $L$ and using ordinary
divisibility as above yields
\[
             m_1 F_2-m_2 F_1=\xi_0(xyz)^t,
\]
since the binary form has degree $D+2=3t$. Write $m_i=g\ell_i$, with
$g$ a greatest common divisor. The coprime $\ell_1,\ell_2$ have equal
positive degree because $m_1,m_2$ are independent. If $\xi_0=0$ then
$F_i=\ell_i H$ for some homogeneous $H$ of weight at most $D-1$.
For each of $x,y,z$ at least one $\ell_i$ is not divisible by that linear
form, hence it has order zero in the corresponding direction. Thus $H$
has all three orders at least $t$. The dimension formula gives zero for
all weights at most $D-1$ and this fixed $t$. This contradiction proves
$\xi_0\ne0$, which proves detection on $U$.

Finally take $p=3$. At $D=7$ the unique line of solutions is generated
by the form of Eto \cite[Example~4.1]{Eto},
\[
     F_*=(y-x)L+x^3y^3(x+y).
\]
For completeness the displayed form has weight seven, and substitution
of $x=z-y$, $u=w-v+z^2y-zy^2$ expresses it as
$z^3y^3(z-y)+(z+y)(z^3v-wy^3)$. This gives the third order directly.
For a choice of $x,y$ with $xyz(y-x)\ne0$ over $\overline k$, the equation
$F_*=0$ has a solution for $u$ since its coefficient is $(y-x)y^3$.
Thus weight seven fails detection. At $D=8$, $t=3$, all quadratics occur
as $m$ by the dimension formula and injectivity of the coefficient map.
Write $m_*=y-x$ and take $m=x^2$. Then elimination in degree nine gives
\[
          m F_* -m_*F_m=\xi_0(xyz)^3.
\]
At $x=y=1$ the left side is $2$ in characteristic three, so $\xi_0\ne0$.
For the test at weight eight use $yF_*$ and $F_m$. Both have orders at
least three, and $y$ is nonzero on $U$. At least one therefore detects
any given point of $U$, as required.
\end{proof}

\subsection{A worked pair in characteristic five}
In characteristic five the first detecting weight is eleven. Put
\(L=y^5u-x^5v\), and write the two extremal forms as
\[
 F_x=xL+x^4y^4Q_x,\qquad F_y=yL+x^4y^4Q_y.
\]
Applying the remainder construction of \namedref{Lemma}{lem:interpolation}
to \(m=x\) and \(m=y\) gives, respectively,
\begin{align*}
 Q_x&=-2x^3-2x^2y+xy^2+y^3,\\
 Q_y&=-x^3-x^2y+2xy^2+2y^3.
\end{align*}
Indeed at \(y=1\), in the coordinate \(z=x+1\), we have
\[
 B_5(z-1,1)=-z+2z^2-2z^3+z^4,\qquad
 (z-1)^{-4}\equiv 1-z\pmod {z^4}.
\]
The second identity follows from \((1-z)^5=1-z^5\). Hence
\begin{align*}
 Q_y(z-1,1)&\equiv(1-z)(z-2z^2+2z^3)
                  \equiv z+2z^2-z^3\pmod{z^4},\\
 Q_x(z-1,1)&\equiv(z-1)(z+2z^2-z^3)
                  \equiv-z-z^2-2z^3\pmod{z^4}.
\end{align*}
Both remainders have degree at most three. Substituting \(z=x+1\)
and homogenizing to degree three gives the displayed pair. Now
\begin{align*}
 xQ_y-yQ_x&=-x^4+x^3y+4x^2y^2+xy^3-y^4=-(x+y)^4,\\
 xF_y-yF_x&=(xy-yx)L+x^4y^4(xQ_y-yQ_x)=-x^4y^4(x+y)^4 .
\end{align*}
Thus one of these two fixed forms suffices at every prescribed
geometric point with \(xy(x+y)\ne0\), for all its higher Witt coordinates.

\section{Power substitution and divisibility of the first jets}
\label{sec:witt-power-jets}

Fix a field $k$ of characteristic $p>0$ and a length $s\geq2$.
Work on the Witt vector scheme $\W_s$ over $k$, so the slots of different
vector variables are independent indeterminates. A jet of weight $r$ is a
coefficient of a monomial $\prod_{j=0}^{s-1}\delta_j^{a_j}$ with
$\sum_{j=0}^{s-1}p^ja_j=r$ in a Witt increment
$\Delta=(\delta_0,\ldots,\delta_{s-1})$. We increment the selected
direction and hold its complementary Witt variable $Y$ fixed.

\begin{theorem}\label{thm:witt-power-jets}
Write $X=(x,u,\ldots)$ for the selected direction. Suppose a polynomial
$H(X,Y)$ depends on $X$ only through $x,u$, has degree at most one in $u$,
and has directional order at least $t$, where $1\leq t\leq p$.
Take independent Witt variables $G=(g_0,g_1,\ldots)$ and
$Z=(z_0,z_1,\ldots)$. For an integer $e\geq1$, substitute
\[
                      X=G^e Z+\Delta
\]
using Witt multiplication, exponentiation and addition.
For $0\leq r<t$, every jet of weight $r$ in $H(G^e Z+\Delta,Y)$
is divisible in the scalar polynomial ring over $k$ by
\[
 g_0^{\min\{e(t-r),\,p(e-1)\}}.
\]
When $p\mid e$, every such coefficient is divisible by
$g_0^{e(t-r)}$.
\end{theorem}

\begin{proof}
Put $T=G^eZ$ and write $T_0,T_1$ for its first two slots.
Over the integers the first slot of the product of $(a,b)$ and
$(c,d)$ is $ac$. Its next slot $r_1$ satisfies
\[
 p r_1=(a^p+p b)(c^p+p d)-(ac)^p=p(a^p d+c^p b+p b d).
\]
Cancel $p$ before reducing into $k$. Thus if $b_e$ is the second
slot of $G^e$, the recurrence is $b_1=g_1$ and
\[
 b_{e+1}=g_0^{pe}g_1+g_0^p b_e.
\]
Substituting $b_e=e g_0^{p(e-1)}g_1$ gives
$b_{e+1}=(e+1)g_0^{pe}g_1$, proving the formula by induction.
One more multiplication by $Z$ gives
\[
 T_0=g_0^e z_0,\qquad
 T_1=g_0^{pe}z_1+ e\,z_0^p g_0^{p(e-1)}g_1.
\]
The integer $e$ in the coefficient is read in $k$. Writing
$X=T+\Delta$, the addition law gives
\[
 x=T_0+\delta_0,\qquad
 u=T_1+\delta_1-
       \sum_{j=1}^{p-1}c_jT_0^{p-j}\delta_0^j,
 \qquad c_j=\left(\frac{1}{p}\binom pj\right)\bmod p .
\]
Each $c_j$ is obtained by division in $\mathbb Z$ before reduction.
These identities hold also when $p=2$, when the carry consists of the
single term $T_0\delta_0$ in $k$.

Since $r<t\leq p$, the only possible increment monomial of weight $r$
is $\delta_0^r$. The coefficients involving $Y$ are independent of
$G,Z,\Delta$. Thus it suffices to consider the monomials $x^a$ and
$x^a u$. For $x^a$, the directional hypothesis gives $a\geq t$.
The coefficient of $\delta_0^r$ contains $T_0^{a-r}$, hence is divisible
by $g_0^{e(t-r)}$.

For $x^a u$, the contribution from $T_1$ vanishes unless $r\leq a$.
When it occurs, it contains $T_0^{a-r}T_1$ and is divisible by
$g_0^{p(e-1)}$. If $p\mid e$, the displayed formula for $T_1$
raises this bound to $e(a+p-r)\geq e(t-r)$.
The $\delta_1$ term has weight $p$ and cannot contribute. The $j$th
carry term contributes only when $0\leq r-j\leq a$. Its $T_0$-power
is $(a-r+j)+(p-j)=a+p-r$, giving divisibility by $g_0^{e(t-r)}$.
Adding these contributions proves both assertions.
\end{proof}

At the first successful weight of a transverse triple, every extremal
polynomial depends only on the first two slots of each input and is
linear in the slots of weight $p$ jointly, by \eqref{eq:normal}.
In each of the three coordinate systems this property persists, since
the second slots of a Witt-linear substitution are linear in the original
second slots with an additional polynomial in the first slots. The theorem
therefore applies in all three directions to the same extremal polynomial.

There is also a degree-scaled version for powers. Set
$b_e=\min\{et,p(e-1)\}$ if $p\nmid e$, and $b_e=et$ if $p\mid e$.
For $N\geq1$, every jet of weight $r\geq0$ in
$H(G^e Z+\Delta,Y)^N$ is divisible by
\[
                         g_0^{\max\{0,Nb_e-er\}} .
\]
Indeed, in one factor a jet of weight $i<t$ has exponent at least
$b_e-ei$ by \namedref{Theorem}{thm:witt-power-jets}. For $i\geq t$ the
latter quantity is nonpositive. Every contribution to a coefficient of
weight $r$ in the product has weights $i_1+\cdots+i_N=r$. Summing
the individual lower bounds yields $Nb_e-er$.

For an extremal polynomial of weight $D$ at a prime $p\geq5$, its
order $t$ satisfies $3t\geq2p$. Thus for $e=2,3$ one may take
$b_e=p(e-1)$. At weight zero the resulting exponent per unit of
polynomial weight is at least $(e-1)p/D$. This equals $(e-1)/2$
in the case $D=2p$ and equals
$(e-1)/2-(e-1)/(2D)$ in the case $D=2p+1$.
This comparison concerns the divisibility estimate for these two powers.
The simultaneous near-half directional order and the estimates for
general powers in \cite[Proposition~3.1]{OpenAI} require separate
arguments.

\section{A uniform gap at Witt length two}
\label{sec:global-witt}

Here the length is two, the field \(k\) has characteristic \(p\), and the
three directions are \(X=(x,u)\), \(Y=(y,v)\) and their Witt sum
\(S=(z,w)\), with \(z=x+y\) and \(w=u+v-B_p(x,y)\).
For \(F\ne0\) put
\[
  t(F)=\min\{\ord_X F,\ord_Y F,\ord_S F\}.
\]
For \(D\ge1\) define \(t_{\max,2}(D)\) to be the maximum of \(t(F)\) over
nonzero homogeneous forms of weight \(D\) in the four slots, and set
\[
  \rho_2(p)=\sup_{D\ge1}\frac{t_{\max,2}(D)}{D}.
\]
Each order is the least first-variable weight in its own chart.
The two input orders add to at most \(D\), by taking any monomial of
\(F\) in the input chart. This bounds \(t_{\max,2}(D)\) by \(D/2\).
Extension of the coefficient field preserves the dimension of each
admissible space, by \namedref{Corollary}{cor:base}. In particular both
quantities are independent of the field of characteristic \(p\).
We will occasionally extend scalars to an algebraic closure.

\begin{theorem}[Unrestricted common order at length two]
\label{thm:global-ratio}
The extremal ratios at the four smallest primes are
\[
 \rho_2(2)=\frac{5}{12},\qquad
 \rho_2(3)=\frac{3}{7},\qquad
 \rho_2(5)=\frac{5}{12},\qquad
 \rho_2(7)=\frac{7}{17}.
\]
Each of these values is attained by a form of finite weight.
For every prime \(p\ge11\),
\[
       \frac{1}{\sqrt{6}}\le \rho_2(p)
       \le\frac{5p-1}{12p}<\frac{5}{12}.
\]
Hence \(\sup_p\rho_2(p)=3/7\), with equality only at \(p=3\).
For each fixed prime the limit of \(t_{\max,2}(D)/D\) as \(D\to\infty\)
exists and equals \(\rho_2(p)\).
\end{theorem}

The bounds concern all positive weights, including orders larger than
\(p\). We first use a translation in the two upper slots to reduce the
existence problem to three variables. The lower estimate follows by
counting constraints. The upper estimate follows by substitution into
a form linear in the third variable.

\subsection{An invariant polynomial of the same weight}

Set
\[
    L=y^p u-x^p v,\qquad R=k[x,y,L],\qquad \mathrm{wt}(L)=2p.
\]
The displayed generators are algebraically independent. Indeed the
leading coefficient in \(u\) of a degree-\(m\) polynomial in \(L\)
with leading coefficient \(h(x,y)\ne0\) is \(y^{pm}h(x,y)\).

\begin{lemma}[Reduction by formal translations]\label{lem:global-invariants}
For any weight and any three nonnegative order thresholds, the full
space contains a nonzero admissible polynomial if and only if it
contains one in \(R\).
\end{lemma}
\begin{proof}
For an indeterminate \(\lambda\), let \(\tau_\lambda\) fix \(x,y\)
and send
\[
           u\longmapsto u+\lambda x^p,\qquad
           v\longmapsto v+\lambda y^p .
\]
Then \(w\) goes to \(w+\lambda z^p\), since
\(x^p+y^p=(x+y)^p\) in characteristic \(p\).
Thus in each chart the two upper slots separately acquire multiples
of the \(p\)-th powers of their respective first slots. In each
monomial the weight in either vector is preserved term by term.
Consequently all coefficients \(F_j\) of
\(\tau_\lambda F=\sum_{j=0}^M F_j\lambda^j\) satisfy the same order
inequalities and have the original total weight whenever nonzero.
Take \(F_M\ne0\). Using an independent indeterminate \(\mu\), compare
the coefficients of \(\lambda^M\) in
\(\tau_\mu\tau_\lambda F=\tau_{\lambda+\mu}F\). We obtain
\(\tau_\mu F_M=F_M\).

To compute the invariant ring, invert \(x\). In the resulting
polynomial ring one can use \(L,u/x^p\) in place of \(u,v\) by solving
for \(v=(y^pu-L)/x^p\). The action fixes \(L\) and translates
\(u/x^p\) by \(\mu\). A polynomial involving that last variable to
positive degree \(j\) would contribute its nonzero leading coefficient
to \(\mu^j\). Hence every invariant is in \(k[x,x^{-1},y,L]\).
Similarly, after inverting \(y\), the invariant belongs to
\(k[x,y,y^{-1},L]\). The intersection of these two rings consists
of \(k[x,y,L]\) since each coefficient in \(L\) can have denominators only
in powers of \(x\) and also only in powers of \(y\), which are coprime.
Conversely all three generators are fixed. Applying this description to
\(F_M\) proves the assertion. Using indeterminates throughout allows
arbitrary finite fields as well.
\end{proof}

\begin{lemma}[The three valuations]\label{lem:global-orders}
For \(i=X,Y,S\) define \(\ell_i=x,y,z\), respectively, and
\[
    C_X=C_Y=0,\qquad C_S=y^p B_p(x,y),\qquad L_i=L-C_i.
\]
Write \(H\in R\) in the unique form
\(H=\sum_{j=0}^m h_{i,j}(x,y)L_i^j\) in each chart. If
\(v_\ell(h)\) is the exponent of the linear form \(\ell\) in the
binary polynomial \(h\), with \(v_\ell(0)=+\infty\), then
\[
         \ord_i H=\min_j\{v_{\ell_i}(h_{i,j})+pj\}.
\]
\end{lemma}
\begin{proof}
In the input chart, \(L\) is homogeneous of weight \(p\) in each
vector separately. In the sum chart
\[
 L=y^p(w-v+B_p(x,y))-x^p v
  =y^p w-z^p v+C_S .
\]
Hence \(L_S\) has weight exactly \(p\) in \(S\).
For a nonzero coefficient the order of \(h_{i,j}\) is its
\(\ell_i\)-adic valuation, by expanding it in the indicated two
ordinary first slots. Orders add under multiplication because products
of nonzero lowest-weight terms in a polynomial ring over a field are
nonzero. Terms for different \(j\) cannot cancel at the least weight because
their degrees in the pair of upper slots of the chosen chart are
distinct, being exactly \(j\). This proves the formula.
\end{proof}

\subsection{A lower estimate by counting coefficients}

\begin{lemma}[Counting invariant solutions]\label{lem:global-volume}
Put \(m_D=\lfloor D/(2p)\rfloor\) and
\[
 A_p(D)=(m_D+1)(D+1-pm_D),\qquad
 N_p(t)=\sum_{j\ge0}\max\{t-pj,0\}.
\]
For every \(D\ge0\) and every positive integer \(t\),
\[
       \dim_k(E_{2,k}(D,t)\cap R)\ge A_p(D)-3N_p(t).
\]
In particular, \(\rho_2(p)\ge1/\sqrt6\) for every prime, and
\(\rho_2(2)\ge5/12\).
\end{lemma}
\begin{proof}
The coefficient of \(L^j\) in an invariant form of weight \(D\)
is a binary form of degree \(D-2pj\). Adding the numbers
\(D-2pj+1\) for \(0\le j\le m_D\) gives \(A_p(D)\).
The change to \(L_i\) preserves weighted homogeneity, so
\(h_{i,j}\) also has degree \(D-2pj\) when nonzero.
By \namedref{Lemma}{lem:global-orders}, each requirement on this coefficient
asks for divisibility by \(\ell_i^{\max(t-pj,0)}\).
For a binary form divisibility by a linear form to exponent \(q\)
requires at most \(q\) scalar conditions, by inspecting its first
\(q\) coefficients in a chart using the linear form as one variable.
Thus each direction costs at most \(N_p(t)\) linear
conditions. Subtracting their total proves the estimate.

For fixed \(p\), the count is
\[
 A_p(D)=\frac{D^2}{4p}+O_p(D+1),\qquad
 N_p(t)=\frac{t^2}{2p}+O_p(t+1).
\]
The first equality follows by writing \(m_D=D/(2p)+O(1)\)
in the product above. For the second, there are
\(r=\lceil t/p\rceil\) positive terms and their sum is
\(rt-pr(r-1)/2\). Fix \(0<\alpha<1/\sqrt6\), and put
\(t=\lfloor\alpha D\rfloor\). The lower bound is
\((1-6\alpha^2)D^2/(4p)+O_p(D+1)\), with positive leading
coefficient. For all sufficiently large \(D\), there
is a nonzero form of common order at least \(t\). Taking
\(D\to\infty\) and then \(\alpha\uparrow1/\sqrt6\) yields the claim.
For \(p=2,D=12,t=5\), the ambient dimension is
\(13+9+5+1=28\) while the three conditions cost at most
\(3(5+3+1)=27\), which gives the stated finite witness.
\end{proof}

\subsection{Restriction to a distinguished linear equation}

Write \(A=\lfloor5p/2\rfloor\), so that
\(A=(5p-1)/2\) for odd \(p\) and \(A=5\) for \(p=2\).
For this subsection extend \(k\) to an algebraic closure.

\begin{lemma}[A primitive test form]\label{lem:global-test}
There is a form
\[
 U=a(x,y)L+b(x,y),\qquad \deg a=A-2p,\quad \deg b=A,
\]
with \(a\ne0\), with \(a,b\) coprime, and with
\(\ord_X U=\ord_Y U=\ord_S U=p\). Its weight is \(A\).
For odd \(p\) the space of forms of weight \(A\) and common order
at least \(p\) is spanned by \(U\). For \(p=2\) there are infinitely
many pairwise nonproportional choices of \(U\).
\end{lemma}
\begin{proof}
We have \(2p\le A<3p\), so \namedref{Theorem}{thm:dimension} gives
dimension \(2A-5p+2\), equal to one for odd \(p\) and two for \(p=2\).
The normal form of \namedref{Lemma}{lem:normal} shows that every element
is \(aL+b\) and is uniquely determined by \(a\).
For each direction put \(b_i=b+aC_i\). Since
\(U=aL_i+b_i\), \namedref{Lemma}{lem:global-orders} gives
\(\ell_i^p\mid b_i\).

Suppose \(p\) is odd. If \(a,b\) had a common nonconstant factor,
they would share a linear factor \(h\) over the algebraically closed
field. The quotient \(U/h\) has weight \(A-1\).
The order of \(h\) is one in direction \(i\) if \(h\) is proportional
to \(\ell_i\), and zero otherwise. Thus \(U/h\) has three orders
bounded below, after a permutation, by \(p-1,p,p\).
By \namedref{Theorem}{thm:unequal}, as \(A-1<3p-1\), the space with those
thresholds has dimension
\[
 \max\{0,2(A-1)-2p-(3p-1)+2\}=\max\{0,2A-5p+1\}=0,
\]
a contradiction.

For \(p=2\), the coefficient map to binary linear forms \(a\)
is an isomorphism by injectivity and dimension two. Choose \(a\)
outside the three lines generated by \(x,y,z\). The algebraic closure
is infinite, so there are infinitely many projectively distinct choices.
Any common factor would be proportional to \(a\) and have order zero
in all three directions. Dividing would then give a nonzero form of
weight four and common order at least two, contradicting
\namedref{Theorem}{thm:dimension}.

In both cases \(\ell_i\mid a\) would imply
\(\ell_i\mid b_i-aC_i=b\), contrary to coprimality.
Thus \(v_{\ell_i}(a)=0\). Applying \namedref{Lemma}{lem:global-orders}
to \(aL_i+b_i\) now gives exact order \(p\) at each direction.
\end{proof}

\begin{lemma}[Restriction estimate]\label{lem:global-eval}
Let \(U=aL+b\) be as in \namedref{Lemma}{lem:global-test}, and let
\(H\in R\) be nonzero, homogeneous of weight \(D\), and of degree
\(m\) in \(L\). If \(U\) does not divide \(H\) in \(R\), then
\[
  \ord_X H+\ord_Y H+\ord_S H
       \le D+m(A-2p)\le \frac{AD}{2p}.
\]
\end{lemma}
\begin{proof}
Clear denominators after setting \(L=-b/a\) and put
\[
      J_H(x,y)=a^m H(x,y,-b/a).
\]
This is nonzero. Indeed, if \(H(-b/a)=0\), multiplying by \(a^m\)
shows that \(a\) divides \(h_m b^m\), where \(h_m\) is the leading
coefficient of \(H\) in \(L\). Since \(a,b\) are coprime,
\(a\mid h_m\). For \(m>0\) subtract
\((h_m/a)L^{m-1}U\) from \(H\). The remainder still evaluates to
zero and has smaller \(L\)-degree. Iterating proves divisibility by
\(U\), since a constant in \(L\) evaluating to zero must vanish.
This contradicts the hypothesis.

Each term of \(J_H\) coming from the power \(L^j\) has binary degree
\[
       D-2pj+jA+(m-j)(A-2p)=D+m(A-2p).
\]
In the \(i\)-th chart the same substitution is \(L_i=-b_i/a\).
Consequently
\[
      J_H=\sum_{j=0}^m h_{i,j}(-b_i)^j a^{m-j}.
\]
Each summand is divisible by \(\ell_i^{\ord_i H}\), since
\(v_{\ell_i}(b_i)\ge p\) and
\(v_{\ell_i}(h_{i,j})+pj\ge\ord_i H\).
As \(x,y,z\) are pairwise coprime, the product of the three required
powers divides \(J_H\). Its degree proves the first inequality.
Finally \(m\le D/(2p)\) and \(A-2p\ge0\), so
\[
 D+m(A-2p)\le D+\frac{D}{2p}(A-2p)=\frac{AD}{2p}.
\]
\end{proof}

\begin{proof}[Proof of \namedref{Theorem}{thm:global-ratio}]
Take a nonzero form of weight \(D\ge1\) with the three orders at
least \(t\). By \namedref{Lemma}{lem:global-invariants}, we may choose such
a form \(H\) in \(R\). For odd \(p\), take \(U\) as above and write
\(H=U^j H_0\) with \(j\) maximal. The quotient is homogeneous of
weight \(D-jA\) because different weight components stay distinct
after multiplication by a nonzero homogeneous form.
The orders add in each chart, so \namedref{Lemma}{lem:global-eval} gives
\[
  3t\le 3jp+\sum_{i\in\{X,Y,S\}}\ord_i H_0
       \le 3jp+\frac{A}{2p}(D-jA).
\]
Dividing by \(3D\) gives
\[
 \frac{t}{D}\le
 \frac{jA}{D}\frac{p}{A}
 +\left(1-\frac{jA}{D}\right)\frac{A}{6p}
 \le\max\left\{\frac{p}{A},\frac{A}{6p}\right\}.
\]
The test form itself realizes \(p/A\), and \namedref{Lemma}{lem:global-volume}
gives the other lower bound \(1/\sqrt6\).
For \(p=3,5,7\) we have \(A^2<6p^2\), so the upper bound equals
\(p/A\). For \(p\ge11\), the identity
\(4(A^2-6p^2)=p^2-10p+1>0\) gives the asserted upper bound \(A/(6p)\).

When \(p=2\), the test forms in \namedref{Lemma}{lem:global-test} give
infinitely many distinct roots \(-b/a\) in \(k(x,y)\) since
equality of two such fractions in lowest terms implies proportionality
of the two polynomial pairs. A nonzero polynomial \(H\) of degree
\(m\) in \(L\) has at most \(m\) roots. Choose a test form whose root
is not among them. \namedref{Lemma}{lem:global-eval} then gives
\(t/D\le 5/12\). The witness from \namedref{Lemma}{lem:global-volume}
attains equality.

For the limit assertion, fix any positive weight \(d\) and a form
\(F\) attaining \(t_{\max,2}(d)\). Write \(D=nd+r\) with \(0\le r<d\).
Then \(x^r F^n\) has weight \(D\) and common order at least
\(nt_{\max,2}(d)\). Consequently
\(\liminf_{D\to\infty} t_{\max,2}(D)/D\ge t_{\max,2}(d)/d\).
Taking the supremum over \(d\) gives a lower bound of \(\rho_2(p)\)
for the lower limit. The definition bounds the upper limit by
\(\rho_2(p)\), proving convergence.
\end{proof}

\begin{corollary}[A length-two obstruction]\label{cor:global-gap}
For any three Witt directions at length two with pairwise independent
reductions, a nonzero homogeneous polynomial of weight \(D>0\)
cannot have order at least \((1/2-\varepsilon)D\) in all three
directions if \(0<\varepsilon<1/14\). For \(p\ge5\) the same
conclusion holds for \(0<\varepsilon<1/12\).
The assertion holds as well for nonzero polynomials of weight at most
\(D\) subject to the same absolute thresholds.
\end{corollary}
\begin{proof}
Use \namedref{Lemma}{lem:directions} to normalize the directions.
In characteristic \(p\ge5\) the bound in \namedref{Theorem}{thm:global-ratio}
is at most \(5/12\), and for all primes it is at most \(3/7\).
These equal \(1/2-1/12\) and \(1/2-1/14\), respectively.
All coordinate changes preserve weight, so the constraints on a
polynomial of weight at most \(D\) hold separately in every homogeneous
component. A constant component must vanish because the required order
is positive. Any nonzero component of weight \(d\le D\) would therefore
have order-to-weight ratio at least \((1/2-\varepsilon)D/d
\ge 1/2-\varepsilon\), contradicting the bounds.
\end{proof}

In particular the near-half directional requirement of
\cite[Proposition~3.1]{OpenAI} for three transverse directions cannot
be achieved at length two in its stated range \(0<\varepsilon<1/100\).
This obstruction is present before imposing any further requirement
on power substitutions, jets or values at prescribed points.

\section{A differential obstruction and the region of three orders}
\label{sec:region}
Continue at length two. Write \(\nu_x=\ord_X,\nu_y=\ord_Y,\nu_z=\ord_S\)
and \(\boldsymbol{\nu}=(\nu_x,\nu_y,\nu_z)\), with the order
formula of \namedref{Lemma}{lem:global-orders} on \(R\). We use \(x,y,z\)
as subscripts on \(L_i\) in place of \(X,Y,S\), respectively.
A binary form is a form in \(x,y\) alone. A polynomial in \(R\)
is called primitive in \(L\) if its binary coefficients have no
nonconstant common divisor. A nonbinary irreducible polynomial
is primitive. We use the Euclidean norm on \(\mathbb R^3\).
\subsection{Elimination in the fibre}
\begin{lemma}[Weighted resultant bound]\label{lem:weighted-resultant}
Let \(G,H\in k[x,y,L]\) be nonzero relatively prime homogeneous forms
of weights \(D,E\) and respective degrees \(n,m\) in \(L\). Assume
that \(n>0\) and that the coefficients of \(G\) in \(k[x,y]\) have
no nonconstant common divisor. The other form \(H\) may have binary
factors, and \(m=0\) is allowed. Then
\[
  2\sum_{\ell\in\{x,y,z\}}\nu_\ell(G)\nu_\ell(H)
  \ \le\ 2p(mD+nE-2pmn)
  \ =\ DE-(D-2pn)(E-2pm)\ \le\ DE .
\]
\end{lemma}
\begin{proof}
Use coefficients in increasing powers of \(L\) and form the square
matrix whose rows are the coefficients of
\[
 L^rG\quad(0\le r<m),\qquad L^sH\quad(0\le s<n)
\]
in columns \(0,\ldots,n+m-1\). Denote its determinant by \(\mathcal R\).
This is the Sylvester resultant up to sign. It is nonzero. Indeed,
after passing to \(k(x,y)\), Gauss's lemma preserves coprimality in
the variable \(L\). A row dependence would give \(UG+VH=0\) with
\(\deg_L U<m\), \(\deg_L V<n\). Then \(G\mid V\), so \(V=0\)
and \(U=0\). The same argument works for \(m=0\), with \(U=0\)
from the outset.

In a nonzero determinant term the sum of coefficient indices equals
the sum of all column indices minus the sum of the shifts of the rows.
This difference is
\[
   \binom{m+n}{2}-\binom m2-\binom n2=mn.
\]
An entry of coefficient index \(i\) from \(G\) has ordinary binary
degree \(D-2pi\), and an entry from \(H\) has degree \(E-2pi\).
Thus \(\mathcal R\in k[x,y]\) is homogeneous of degree \(mD+nE-2pmn\).
Replacing \(L\) by \(L_\ell\) gives the same determinant. In fact,
on the space of polynomials of degree below any fixed bound,
translating an indeterminate by an element of \(k[x,y]\) changes the
power basis by a triangular matrix with all diagonal entries one.
This applies both to the multiplier spaces of dimensions \(m,n\)
and to the output space of dimension \(m+n\).

Fix \(\ell\) and set \(\alpha=\nu_\ell(G)\), \(\beta=\nu_\ell(H)\).
The translation is invertible over \(k[x,y]\), so the coefficients
of \(G\) in \(L_\ell\) still have no common factor. Some coefficient
is a unit at \(\ell\), whence \(\alpha\le pn\).
We prove
\[
                    p\,v_\ell(\mathcal R)\ge\alpha\beta .
\]
To avoid rounding in the row estimates, form the Sylvester matrix
for \(G^p,H^p\) in \(L_\ell\), of degrees \(N=pn,M=pm\). Its
determinant is \(\pm\mathcal R^{p^2}\). To see this directly, each of the
two powers has coefficient indices divisible by \(p\), and its
coefficient of index \(pi\) is the \(p\)th power of the original
coefficient of index \(i\). Group the row shifts and column indices
by their residue modulo \(p\). There are \(p\) diagonal blocks,
each obtained by taking entrywise \(p\)th powers of the original
matrix. Each block has determinant \(\mathcal R^p\), by the Frobenius identity.

Write \(b_+=\max(b,0)\) for a real \(b\). An entry in column \(j\)
and row shift \(r\) from \(G^p\) has valuation at least
\(p(\alpha+r-j)_+\). Indeed, for a nonzero entry one has \(j-r=pi\)
and the original coefficient had valuation at least
\((\alpha-pi)_+\). The corresponding lower bound for shift \(s\)
from \(H^p\) is \(p(\beta+s-j)_+\).
Put \(q=\alpha+\beta\). For any real \(a\) the elementary inequality
\[
                (a-j)_+\ge(q-j)_+-(q-a)_+
\]
follows by subadditivity of the positive part. Apply it to every
entry of an arbitrary nonzero determinant term. Every column occurs
once and all the row shifts occur with their stated multiplicities.
Dividing the resulting valuation bound by \(p\) gives
\[
 \sum_{j=0}^{M+N-1}(q-j)_+
   -\sum_{r=0}^{M-1}(\beta-r)_+
   -\sum_{s=0}^{N-1}(\alpha-s)_+ .
\]
For an integer \(b\) set \(J(b)=b_+(b_++1)/2\). The sum of
\((b-j)_+\) for \(0\le j<h\) is \(J(b)-J(b-h)\).
Substituting and using \(J(q)-J(\beta)-J(\alpha)=\alpha\beta\)
transforms the last display into
\[
  \alpha\beta+J(\beta-M)+J(\alpha-N)-J(q-M-N).
\]
Since \(\alpha\le N\), we have \(q-M-N\le\beta-M\), so this is
at least \(\alpha\beta\). Thus every nonzero term has valuation
at least \(p\alpha\beta\), and so does the determinant. As the
determinant equals \(\pm\mathcal R^{p^2}\), the claimed estimate follows.

Finally \(x,y,z\) are pairwise relatively prime in \(k[x,y]\).
The sum of their valuations on \(\mathcal R\) is at most its ordinary degree.
Summing the three local estimates and multiplying by two proves the
first inequality. Expanding the product gives
\[
 DE-(D-2pn)(E-2pm)=2pmD+2pnE-4p^2mn
                 =2p(mD+nE-2pmn).
\]
The leading coefficients in \(L\) have nonnegative degrees
\(D-2pn\) and \(E-2pm\), so the subtracted product is nonnegative.
\end{proof}

\namedref{Appendix}{sec:cover} gives a second proof using local intersection
numbers that also permits arbitrary integral weights at distinct
points of the base.

\subsection{Permuting the orders}
The three Witt vectors \(X,Y,-S\) add to zero. Permuting this triple
and keeping the first two components gives a polynomial automorphism
for each permutation, since the third component is determined by the
first two. These six maps are homogeneous and act on the three
orders by permutation. This uses the independence of the complement
in \namedref{Lemma}{lem:directions}, and the fact that negation is an
invertible homogeneous transformation of a single vector.
They commute with \(\tau_\lambda\) of
\namedref{Lemma}{lem:global-invariants}. In fact the map on a single vector
\((x,u)\mapsto(x,u+\lambda x^p)\) is additive for Witt addition
because \(x^p+y^p=z^p\), hence it commutes with negation.
Consequently the maps restrict to automorphisms of \(R\). They
preserve binary forms in both directions. All these statements
hold in characteristic two, where the second coordinate of Witt
negation must still be taken into account.

\begin{theorem}[An inequality for a single component]\label{thm:vector}
Suppose \(k\) is algebraically closed. If \(G\in R\) is nonbinary,
irreducible and homogeneous of weight \(D\), set
\((a,b,c)=\boldsymbol{\nu}(G)\) and \(T=a+b+c\). Then
\[
  2(a^2+b^2+c^2)\le D(D+1),\qquad
  (T-1)^2\le 1+\tfrac32 D(D-1).
\]
\end{theorem}
\begin{proof}
In the three independent variables of \(R\) use the derivation
\[
  \partial=\frac{\partial}{\partial x}
            -x^{p-1}y^p\frac{\partial}{\partial L}.
\]
It lowers weight by one, since the second coefficient has weight
\(2p-1\). Differentiation of the integral formula for \(B_p\)
before reduction gives \(\partial_x B_p=z^{p-1}-x^{p-1}\).
Thus
\[
 \partial x=\partial z=1,\quad\partial y=0,\qquad
 \partial L=-x^{p-1}y^p,\quad
 \partial L_z=-z^{p-1}y^p .
\]
In the \(x\) chart, differentiating the coefficient of \(L^j\)
lowers its \(x\)-valuation by at most one. Differentiating \(L^j\)
itself loses \(p\) units and gains at least \(p-1\).
The same argument in variables \(z,y,L_z\) applies to \(z\).
In the \(y\) chart the coefficient derivative preserves divisibility
by \(y^b\) for every \(b\), and the \(L\)-derivative gains \(p\)
to offset the loss of \(p\). Hence, componentwise,
\[
 \boldsymbol{\nu}(\partial G)\ge(a-1,b,c-1).
\]

We check that the derivative cannot vanish. The iterated Leibniz
rule gives, for \(U,V\in R\),
\[
 \partial^p(UV)=\sum_{j=0}^p\binom pj(\partial^j U)(\partial^{p-j}V)
           =(\partial^p U)V+U(\partial^p V),
\]
since each intermediate binomial coefficient vanishes. This derivation
annihilates \(x,y\). For \(1\le j\le p\), repeated ordinary
differentiation of \(-x^{p-1}y^p\) gives
\[
   \partial^j L=-\frac{(p-1)!}{(p-j)!}x^{p-j}y^p.
\]
In particular \(\partial^p L=-(p-1)!\,y^p\ne0\). Derivations of a
polynomial ring are determined by their values on the generators.
Thus \(\partial^p=-(p-1)!\,y^p\partial/\partial L\).
If \(\partial G=0\), applying \(\partial^{p-1}\) gives
\(\partial G/\partial L=0\), and the defining formula then gives
\(\partial G/\partial x=0\). In each monomial of \(G\) the exponents of
\(x,L\) would both be divisible by \(p\), and the exponent of \(y\)
would be congruent to \(D\) modulo \(p\). If \(p\nmid D\), then
\(y\mid G\). If \(p\mid D\), then all exponents are divisible by
\(p\) and \(G\) is a \(p\)th power because \(k\) is perfect. Each
case contradicts nonbinary irreducibility.

Now \(\partial G\) has smaller weight than \(G\), so is relatively
prime to it. Put \(\delta=xz\partial\). The form \(\delta G\) is
also relatively prime to \(G\), has weight \(D+1\), and its three
orders dominate those of \(G\). \namedref{Lemma}{lem:weighted-resultant}
gives the first inequality. Applying that lemma directly to
\(\partial G\) gives
\[
 D(D-1)\ge 2(a^2+b^2+c^2)-2(a+c).
\]
Apply the same argument after each of the two cyclic permutations.
The average of the three right sides is
\(2(a^2+b^2+c^2)-4T/3\), at least \(2(T^2-2T)/3\) by
Cauchy--Schwarz. Multiplication by \(3/2\) and addition of one
now give
\[
       (T-1)^2=T^2-2T+1\le \tfrac32D(D-1)+1.
\]
\end{proof}

\subsection{The limiting convex region}
For a vector \(v\) in the nonnegative octant, write
\([0,v]=\prod_{i=1}^3[0,v_i]\). Define
\[
 \mathcal C_p=\overline{\bigcup_{D\ge1}\ \bigcup_{F}
               [0,\boldsymbol{\nu}(F)/D]},
\]
where \(F\) runs over all nonzero forms of weight \(D\) in the
four slots. For \(r>0\) let \(K(r)\) be the convex hull of the three
coordinate unit vectors and the part of the closed Euclidean ball
of radius \(r\) about zero in the nonnegative octant.

\begin{theorem}[All three thresholds]\label{thm:region}
The region \(\mathcal C_p\) is compact, convex and independent of
the coefficient field of characteristic \(p\). It satisfies
\[
 K(1/\sqrt2)\subseteq\mathcal C_p\subseteq
 K\left(\sqrt{\frac{1+1/(2p)}{2}}\right).
\]
Its Hausdorff distance to \(K(1/\sqrt2)\) is at most the difference
of the two displayed radii.
\end{theorem}
\begin{proof}
Each order is at most the weight. The closure is therefore compact.
The inequalities on coefficients are linear over the prime field.
For any three integral thresholds, a nonzero kernel after extension
exists exactly when it does before extension. This proves independence,
since the box belonging to a form over the extension is contained
in one belonging to a form over the original field. For weights
\(D,E\) and associated forms \(F,H\), use
\(F^{jE}H^{lD}\), where \(j,l\) are positive integers. Its normalized
order vector is the convex combination with coefficients
\(j/(j+l),l/(j+l)\). The same combination of two points dominated
by the given vectors is still dominated by that of the product.
Rational approximation and passage to the closure prove convexity.

The forms \(x,y,z\) give the three unit vectors. Given a nonnegative
vector \(q\) with \(2\|q\|^2<1\), apply the count in
\namedref{Lemma}{lem:global-volume} separately with \(t_i=\lfloor Dq_i\rfloor\)
in each direction, allowing \(N_p(0)=0\). The dimension is at least
\[
 A_p(D)-\sum_i N_p(t_i)=
 \frac{D^2}{4p}(1-2\|q\|^2)+O_p(D+1).
\]
This is positive for all sufficiently large \(D\). Taking limits
gives the ball, including its boundary, and convexity gives the
inner inclusion.

For the outer inclusion use \namedref{Lemma}{lem:global-invariants} with
the actual orders as thresholds, and factor the resulting invariant
over the algebraic closure. All factors are homogeneous. Indeed the
least and greatest weights of a product are sums of the corresponding
weights of its factors, since the ring is a domain. A zero difference
of these weights forces a zero difference on every factor.
An irreducible binary form is linear and gives a unit vector or zero.
For a nonbinary irreducible factor of weight \(d\) we have \(d\ge2p\).
\namedref{Theorem}{thm:vector} bounds its squared normalized norm by
\((1+1/d)/2\). The normalized vector of the product is the average
of the factor vectors with coefficients equal to the weight fractions.
Each \(K(r)\) is closed under coordinatewise decrease in the octant.
Indeed any diagonal linear contraction with diagonal in \([0,1]^3\)
maps the generating ball into itself and each unit vector into
its segment from zero. This proves the outer bound, including all
dominated vectors. Replacing ball points by their radial contractions
to the smaller ball moves each by at most the difference of radii.
The same holds for convex combinations, proving the distance claim.
\end{proof}

\section{The extremal ratio and finite certificates}
\label{sec:extremal}
Write \(\gamma=1/\sqrt6\). For a nonzero homogeneous form \(G\)
of positive weight \(D\) define its mean ratio by
\[
 \sigma(G)=\frac{\nu_x(G)+\nu_y(G)+\nu_z(G)}{3D}.
\]
For \(N\ge1\) let \(M_p(N)\) be the maximum of \(\gamma\) and all
mean ratios of nonzero homogeneous invariants of weights \(1,\ldots,N\).
There are only finitely many possible triples of orders at these
weights, even over an infinite field.

\begin{theorem}[Effective approximation and attainment]\label{thm:procedure}
The number \(\rho_2(p)\) is the supremum of the mean ratios of the
homogeneous irreducibles of positive weight in \(\overline k[x,y,L]\).
Every such irreducible with mean ratio greater than \(\gamma\)
realizes this supremum in mean. All such irreducibles, if any, form
one orbit up to scalars under permutations of \(X,Y,-S\).
In particular either \(\rho_2(p)=\gamma\) and no finite weight attains
it, or \(\rho_2(p)\) is rational and attained at finite weight.
For every \(N\ge1\),
\[
 M_p(N)\le \rho_2(p)\le
 \max\left\{M_p(N),\sqrt{\frac{1+1/(N+1)}6}\right\}.
\]
If \(M_p(N)>\gamma\), then \(\rho_2(p)=M_p(N)\).
\end{theorem}
\begin{proof}
Given a homogeneous invariant \(G\), let \(P_G\) be the product of
its six transforms under the permutations considered above, with
repetitions. Each coordinate order of \(P_G\) is twice the sum of the
three orders of \(G\), and its weight is \(6D\). Its common ratio
is therefore \(\sigma(G)\). Existence of a form with these lower bounds
descends by scalar extension of linear equations.

Conversely, any common lower bound in the full ring is realized at
the same weight in \(R\) by \namedref{Lemma}{lem:global-invariants}. The
common ratio is at most the mean ratio, which is a weighted average
of the irreducible factor ratios. This proves the supremum assertion.

Suppose two irreducibles \(G,H\) have mean ratios greater than
\(\gamma\). Neither is binary. If \(H\) is outside the orbit of
\(G\) up to scalars, \(H\) and \(P_G\) are coprime. Let \(E\) be
the weight of \(H\). \namedref{Lemma}{lem:weighted-resultant} would give
\[
 2\,(6D\sigma(G))\,(3E\sigma(H))\le6DE,
 \qquad\text{hence}\qquad 6\sigma(G)\sigma(H)\le1.
\]
This contradicts \(6\gamma^2=1\). The orbit assertion follows, and
all members of an orbit have equal mean. If the supremum exceeds
\(\gamma\), a factor with mean greater than \(\gamma\) exists, and the product of its
six transforms attains the supremum in common order. Otherwise
\namedref{Lemma}{lem:global-volume} gives equality with \(\gamma\), which
is irrational and cannot be the ratio of two integers.

To compute \(M_p(N)\), test every \(1\le D\le N\) and each triple of
integer thresholds in \(\{0,\ldots,D\}^3\). By \namedref{Lemma}{lem:global-orders}
one needs only the rank of the matrix of the forbidden coefficients.
The highest feasible sum of thresholds equals the highest actual sum,
since all actual orders are among the thresholds tested. In particular
the maximum is the same over any field extension.

If \(M_p(N)>\gamma\), a maximizing form has an irreducible factor of
weight at most \(N\) with mean greater than \(\gamma\). Its mean is
\(\rho_2(p)\) by the orbit argument, so the maximum already equals
\(\rho_2(p)\). In all cases a nonbinary irreducible of weight \(D>N\)
satisfies
\[
 \sigma(G)^2\le\frac{\|\boldsymbol{\nu}(G)\|^2}{3D^2}
 \le \frac{1+1/D}{6}\le\frac{1+1/(N+1)}6
\]
by Cauchy--Schwarz and \namedref{Theorem}{thm:vector}. The binary ratio
is at most \(1/3\). These estimates give the stated interval.
\end{proof}

The interval shrinks to zero width uniformly in \(p\) as \(N\) grows.
This supplies approximations to any prescribed precision. It gives
no stopping rule for certifying equality with the irrational endpoint.
Since a nonbinary factor always has weight at least \(2p\), the
same argument gives \(\rho_2(p)\le\sqrt{(1+1/(2p))/6}\). We next
improve the rate by retaining the integral steps of the valuations.

\subsection{Finite approximation of every order vector}
For \(N\ge1\), take all integer triples of admissible lower bounds
at weights \(1\le D\le N\), normalize them by their respective
weights and call this finite set \(B_{p,N}\). Put
\[
 \mathcal K_{p,N}=\operatorname{conv}\bigl(K(1/\sqrt2)\cup B_{p,N}\bigr).
\]
The ranks in \namedref{Lemma}{lem:global-orders} compute this set of
generators using the invariant ring. The resulting approximation
works simultaneously in all directions.

\begin{corollary}\label{cor:finite-region}
For every \(p,N\), the set \(\mathcal K_{p,N}\) is contained in
\(\mathcal C_p\) and their Hausdorff distance is at most
\[
    \sqrt{\frac{1+1/(N+1)}2}-\frac1{\sqrt2}.
\]
\end{corollary}
\begin{proof}
The inclusion follows from \namedref{Theorem}{thm:region} and convexity.
In its upper-bound argument retain each factor of weight at most
\(N\) exactly. Its normalized order vector is in \(B_{p,N}\),
even if the factor is defined only over the algebraic closure, by
the scalar-extension argument. For each remaining nonbinary factor
use the ball of radius \(\sqrt{(1+1/(N+1))/2}\) by
\namedref{Theorem}{thm:vector}. Binary factors are already covered by
the unit vectors and zero. Each box under a point of \(B_{p,N}\)
is in its convex hull since its vertices have the same integral
threshold description. Thus coordinatewise decrease preserves
the larger convex hull too. Contracting the larger ball as in
\namedref{Theorem}{thm:region} proves the estimate.
\end{proof}

\subsection{An integral refinement and the rate in the prime}
\label{sec:integral-refinement}
For a real \(u\ge0\), put \(r=u-p\lfloor u/p\rfloor\) and define
\[
            \Psi_p(u)=u^2+r(p-r).
\]
This is the piecewise linear interpolation of the square function
at \(0,p,2p,\ldots\). Indeed on \([jp,(j+1)p]\) its formula is
\(p(2j+1)u-p^2j(j+1)\), with slopes positive and increasing in
\(j\). In particular \(\Psi_p\) is strictly increasing and convex.

\begin{lemma}[Equal fibre degrees]\label{lem:integral-refinement}
Let \(G,H\) satisfy \namedref{Lemma}{lem:weighted-resultant} with \(m=n\).
If both forms have orders at least \(a_i\ge0\) in direction
\(i\in\{X,Y,S\}\), where \(a_i\) are integers, then
\[
                  \sum_i\Psi_p(a_i)\le pn(D+E-2pn).
\]
\end{lemma}
\begin{proof}
Use the original Sylvester matrix of size \(2n\) from
\namedref{Lemma}{lem:weighted-resultant}. Fix a direction \(i\), set \(a=a_i\)
and translate the fibre variable as in that lemma. A row of shift
\(b\) has entries in column \(j\) with valuation at least
\((a+pb-pj)_+\), for either of the two forms. In choosing a determinant
term, the multiset of shifts is \(0,0,1,1,\ldots,n-1,n-1\) and each
column from 0 to \(2n-1\) is chosen once.

The sum of the indicated lower bounds is minimized by assigning columns
in increasing order to the rows sorted by shift. In fact, for \(b\le b'\)
the function
\[
      j\longmapsto (a+pb'-pj)_+-(a+pb-pj)_+
\]
is nonincreasing because it is constant up to the first breakpoint, then decreases linearly and finally vanishes.
Thus exchanging two assigned columns in inverted order never increases
the sum. Sorting gives the lower bound
\[
       \sum_{b=0}^{n-1}\bigl((a-pb)_++(a-p(b+1))_+\bigr).
\]
This argument minimizes a numerical bound over all permutations, so
it is harmless if the sorted assignment uses a zero entry.
Primitivity of \(G\) yields \(a\le pn\) as before. Write \(a=jp+r\),
\(0\le r<p\). The sum then equals
\[
    a+2\sum_{b=1}^{j}(a-pb)
     =(2j+1)a-pj(j+1)=\Psi_p(a)/p.
\]
For \(j=n\) the last summand in the middle sum is zero, as required.
Summing the three valuation bounds and using the resultant degree
\(n(D+E-2pn)\) proves the claim.
\end{proof}

\begin{theorem}[Quantitative convergence]\label{thm:diophantine-rate}
For every prime \(p\) one has
\[
 0\le \rho_2(p)-\frac1{\sqrt6}
      \le \frac{10^{1/3}}{4\sqrt6}\,p^{-4/3}.
\]
More precisely, let \(G\in\overline{k}[x,y,L]\) be irreducible,
homogeneous of weight \(D>0\), and put \(n=\deg_L G\) and
\(A_G=\ord_X G+\ord_Y G+\ord_S G\). If \(A_G/(3D)>1/\sqrt6\), then
\[
 \operatorname{dist}\bigl(\sqrt{2/3}\,n,\mathbb Z\bigr)^2
              <\frac{n}{3p},\qquad n^3>p/10 .
\]
Here the distance is the minimum absolute difference from an integer.
\end{theorem}
\begin{proof}
A purely binary factor has \(A_G\le D\), so the strict hypothesis
requires \(n>0\). In particular \(G\) is primitive. Use the derivation
\(\delta\) above, which preserves the three lower order bounds, raises
weight by one, and does not increase the degree in \(L\). We proved
above that \(G\) and \(\delta G\) are relatively prime. Choose
\(\lambda\in\overline{k}\) so that
\(H=\delta G+\lambda xG\) has \(L\)-degree \(n\), since at most one
scalar cancels the leading coefficient. This change preserves
coprimality with \(G\) and every required lower order bound.
\namedref{Lemma}{lem:integral-refinement} with \(E=D+1\) and convexity give
\[
    6\Psi_p(A_G/3)\le 2pn(2D+1-2pn)=D^2-d^2+2pn,
          \qquad d=D-2pn.
\]
The hypothesis and strict increase of \(\Psi_p\) allow us to replace
\(A_G/3\) by \(D/\sqrt6\) on the left and make the inequality strict.
Put
\[
      \eta=\sqrt{2/3}\,n,\qquad
      \xi=D/(p\sqrt6),\qquad
      j=\lfloor\xi\rfloor,\qquad \theta=\xi-j .
\]
Then \(d=\sqrt6 p(\xi-\eta)\) and
\(\Psi_p(D/\sqrt6)=D^2/6+p^2\theta(1-\theta)\). Cancelling \(D^2\)
and dividing by \(6p^2\) yields
\[
    (\xi-\eta)^2+\theta(1-\theta)<\frac{n}{3p}.
\]
Since \(\xi=j+\theta\), expansion gives
\begin{align*}
 (\xi-\eta)^2+\theta(1-\theta)
   &=(j-\eta)^2+2\theta(j-\eta)+\theta\\
   &=(1-\theta)(j-\eta)^2+\theta(j+1-\eta)^2 .
\end{align*}
Each square in this convex combination is at least the square of
the distance from \(\eta\) to the nearest integer. For a nearest
integer \(h\) to \(\eta\) we have \(0\le h\le n\). The integer
\(3h^2-2n^2\) is nonzero, since \(\sqrt{2/3}\) is irrational and \(n>0\).
Thus
\[
    |h-\eta|=\frac{|3h^2-2n^2|}{3(h+\eta)}
         \ge\frac{1}{(3+\sqrt6)n}.
\]
Squaring and comparing with \(n/(3p)\) gives
\[
  \frac{1}{(3+\sqrt6)^2 n^2}<\frac{n}{3p},
   \qquad n^3>\frac{3p}{(3+\sqrt6)^2}>\frac p{10},
\]
where \((3+\sqrt6)^2=15+6\sqrt6<30\).

Finally, \(\Psi_p(u)\ge u^2\) and \(2pn\le D\) give
\[
 \frac{A_G}{3D}
   \le \frac{1}{\sqrt6}\sqrt{1+\frac1D}
   \le \frac1{\sqrt6}+\frac1{2\sqrt6 D}
   \le \frac1{\sqrt6}+\frac1{4\sqrt6 pn}.
\]
Use \(n^3>p/10\) for the strict case. The other irreducible factors
already have ratio at most \(1/\sqrt6\). The common order of a product
is at most the average of its three orders. Since orders and weights
add under multiplication, the ratio formed with the average order of
a product is a weighted mean of the corresponding factor ratios.
All factors of a homogeneous polynomial in a positively graded
polynomial ring are homogeneous, as follows by taking its lowest and
highest weight terms in a factorization. The result for every
homogeneous polynomial now follows by \namedref{Lemma}{lem:global-invariants}.
The lower bound is \namedref{Lemma}{lem:global-volume}.
\end{proof}

\subsection{First strict crossings and exact values through characteristic thirteen}
\label{sec:exact-crossing}

Write \(V_p(D,t)=E_{2,k}(D,t)\cap R\) and call \((D,t)\), with
\(D,t\) positive integers, a strict crossing if \(D^2<6t^2\) and
\(V_p(D,t)\ne0\). We first justify why a finite test can determine the supremum over
all weights.

\begin{lemma}[A first crossing is a line]\label{lem:cross-line}
If \((D,t)\) is a strict crossing of least weight, then
\(\dim V_p(D,t)=1\).
\end{lemma}
\begin{proof}
Over the algebraic closure write \(V=V_p(D,t)\). Take the
greatest common divisor \(B\) of a basis of \(V\), defined up to
nonzero scalar. It divides every member of \(V\), and conversely
every common factor divides it. It is homogeneous by the extreme
weight argument of \namedref{Theorem}{thm:region}. Since permutations
preserve \(V\), they fix \(B\) up to scalars. Write \(b\) for
its weight and \(a\) for each of its three equal orders.
If \(0<b<D\) then \(a/b\le\gamma\) by minimality, and every
nonzero quotient \(H/B\) with \(H\in V\) has common order at least
\(t-a>\gamma(D-b)\). This is a smaller crossing, a contradiction.

It remains to rule out \(b=0\). There is an irreducible factor
\(G\) of some nonzero member of \(V\) with \(\sigma(G)>\gamma\),
by taking a weighted mean of factor ratios. If the greatest common
divisor were constant, another member \(H\) would be coprime to \(G\).
Writing \(d\) for the weight of \(G\), the resultant bound would
give \(dD\ge 2t\cdot 3d\sigma(G)>6\gamma^2 dD=dD\).
Thus \(b=D\), and all quotients are constants. The rank criterion
descends this conclusion to \(k\).
\end{proof}

\begin{lemma}[Orbit of a first crossing]\label{lem:first-crossing}
Suppose that \((D_0,t_0)\) is a strict crossing of least weight and
\(\dim_k V_p(D_0,t_0)=1\). Let \(F\) span this space. If
\(\ord_X F=t_0\), then
\[
                    \rho_2(p)=t_0/D_0 .
\]
Over an algebraic closure, \(F\) is, up to scalar, the product of the
distinct members of one orbit of irreducible factors under permutations
of the three directions.
\end{lemma}
\begin{proof}
Extend scalars to an algebraic closure. The dimensions are unchanged
by the rank criterion for a system of linear equations. Consider the
triple of Witt vectors \((X,Y,-S)\), whose Witt sum is zero. Its
first two entries determine the third. Thus permutation of this
triple acts by polynomial automorphisms on the ring in the four
slots. In particular, the transposition of the first two entries
and the cyclic permutation are realized on pairs by
\[
                 (X,Y)\longmapsto(Y,X),\qquad
                 (X,Y)\longmapsto(Y,-S).
\]
The minus sign denotes Witt inversion, including when \(p=2\).
Inversion sends \((x,u)\) to
\((-x,-u+B_p(x,-x))\), by solving the Witt addition equations.
It is homogeneous in the slot weights and is its own inverse.

As proved above, the permutations preserve total weight and the ring
\(R\) and permute the three orders. Hence \(V_p(D_0,t_0)\) is
stable. As it has dimension one, every permutation sends \(F\)
to a scalar multiple of itself. Transitivity now gives
\(\ord_X F=\ord_Y F=\ord_S F=t_0\).

Factor \(F\) in the polynomial ring in \(x,y,L\). Each factor is
homogeneous, since the least and greatest weights in a product are
the sums of the respective extreme weights of its factors.
Unique factorization implies that the irreducible factors, considered
up to scalars, occur in whole orbits, with constant multiplicity
within each orbit. For each orbit \(\mathcal O\) let \(P_{\mathcal O}\)
be the product of one representative of every member, let
\(d_{\mathcal O}\) be its weight and \(e_{\mathcal O}\) its
multiplicity in \(F\). Each \(P_{\mathcal O}\) is fixed up to
scalar, hence has the same order \(s_{\mathcal O}\) in each
direction. Additivity gives
\[
     \frac{t_0}{D_0}=\sum_{\mathcal O}
        \frac{e_{\mathcal O}d_{\mathcal O}}{D_0}
        \frac{s_{\mathcal O}}{d_{\mathcal O}},\qquad
     \sum_{\mathcal O}e_{\mathcal O}d_{\mathcal O}=D_0 .
\]
Some orbit thus has \(s_{\mathcal O}/d_{\mathcal O}\ge t_0/D_0\).
Its product gives a strict crossing, so the least-weight hypothesis
implies \(d_{\mathcal O}\ge D_0\). The second equality forces a
single orbit of multiplicity one.

All its irreducible members have the same weight and the same sum
of orders. Thus each such \(G\) has
\(\sigma(G)=\sigma(F)=t_0/D_0>1/\sqrt6\). A binary form of weight
\(d\) has sum of orders at most \(d\), since \(x,y,x+y\) are
pairwise coprime. It follows that \(G\) is nonbinary.
\namedref{Theorem}{thm:procedure} applies to \(G\), giving the claimed
global value.
\end{proof}

\begin{theorem}[Six finite certificates]\label{thm:six-crossings}
The values of \(\rho_2(p)\), as \(p\)
runs through the first six primes in increasing order, are
\[
     \frac5{12},\quad \frac37,\quad \frac5{12},\quad
     \frac7{17},\quad \frac9{22},\quad \frac{65}{159}.
\]
\end{theorem}
\begin{proof}
We give the matrices, the finite verification algorithm and the
numerical certificates. All matrix operations are over
\(\mathbb F_p\). For each \(h=0,\ldots,\lfloor D/(2p)\rfloor\)
put \(r_h=\max(t-ph,0)\). Take the columns in increasing order of
\(h\), then of \(i\), corresponding to
\[
 x^i y^j L^h,\qquad i+j=D-2ph,\qquad i,j\ge r_h .
\]
Indeed \namedref{Lemma}{lem:global-orders} requires the coefficient of
\(L^h\) to be divisible by \(x^{r_h}y^{r_h}\) for the two input
orders, which gives exactly this basis.

In the sum chart set \(y=1\), \(x=z-1\), and use \(W=w-z^p v\).
Then \(L=W+C(z)\), where
\[
        C(z)=\left(\frac{z^p-(z-1)^p-1}{p}\right)\bmod p .
\]
The division is in \(\mathbb Z[z]\) before reduction. In
particular the constant term is \(-1\) when \(p=2\).
For a homogeneous coefficient of \(L_S^b\), the binary degree
is \(D-2pb\). In its expansion in \(z,y\), the exponent of \(y\)
is therefore determined by the exponent of \(z\), so setting
\(y=1\) preserves the \(z\)-adic valuation. The third order
condition from \namedref{Lemma}{lem:global-orders} is that the coefficient
of \(W^b\) have no term \(z^a\) for \(a+pb<t\).
Order the rows by increasing \(b\), then \(a\), with \(a,b\)
nonnegative and \(a+pb<t\). The matrix is
\[
 M_{(b,a),(h,i)}=
 \begin{cases}
 \displaystyle\binom hb [z^a](z-1)^i C(z)^{h-b},&b\le h,\\
 0,&b>h .
 \end{cases}
\]
This follows by expanding \((W+C(z))^h\). Its kernel represents
\(V_p(D,t)\) in the displayed basis, also after any field extension.

The following table gives the crossing data. The number \(q\)
counts all matrices tested at the indicated prime. The columns
\(m,n,r\) give the row count, column count and rank at
\((D_0,t_0)\). The last column gives one term
\(c x^i y^j L^h\) of the kernel vector, encoded as \((i,j,h,c)\).
\[
\begin{array}{c|rr|r|rrr|l}
p&t_0&D_0&q&m&n&r&(i,j,h,c)\\ \hline
2&5&12&6&9&10&9&(3,5,1,1)\\
3&3&7&4&3&4&3&(3,4,0,2)\\
5&5&12&6&5&6&5&(5,7,0,2)\\
7&7&17&8&7&8&7&(7,10,0,6)\\
11&45&110&46&115&106&105&(45,65,0,4)\\
13&65&159&66&195&184&183&(65,94,0,11)
\end{array}
\]
For reproducibility, the following is the full verification procedure.
Use zero-based indices, multiplication modulo \(z^t\) when forming
entries and least nonnegative residues for field elements.
\begin{enumerate}
\item For each row of the table, check \(D_0^2<6t_0^2\).
Form the list of tests
\[
 (D,t)=(\lfloor\sqrt{6t^2}\rfloor,t)
       \quad(1\le t<t_0),\qquad
 (D_0-1,t_0),\quad(D_0,t_0).
\]
An integer square root suffices. For each pair construct \(M\)
as above. Set \(A=M\), initialize a list of row labels in their
original order, an empty pivot list \(J\) and a counter \(s=0\).
\item Scan column indices \(j\) from left to right. Take the least
\(i\ge s\) with \(A_{ij}\ne0\), skipping the column if none exists.
Swap rows \(i,s\) and their labels. Divide row \(s\) by \(A_{sj}\).
For each \(i>s\), replace row \(i\) by row \(i\) minus \(A_{ij}\)
times row \(s\). Append \(j\) to \(J\) and increase \(s\) by one.
Each pivot is a unit, and the entries below it vanish. At the end
all remaining rows vanish because every column was scanned. Hence
the rank equals \(s\).
\item Check that \(s\) is the number of columns for every test
except the last at each prime. At the last test check that it is
one less. Set all entries of a vector \(v_0\) to zero except the
unique nonpivot entry, which is set to one. For \(i=s-1,\ldots,0\)
in descending order put
\[
       (v_0)_{J_i}=-\sum_{j>J_i} A_{ij}(v_0)_j.
\]
Verify \(Mv_0=0\) by multiplication and check the indicated term
in the table. The six vectors have respectively
\(8,4,5,8,95,168\) nonzero entries.
\end{enumerate}
The companion files \texttt{certify\_records.py} and
\texttt{certificates.jsonl} implement the calculation and give the
original pivot row labels for all \(136\) tests, the pivot columns
at each crossing and every nonzero vector entry. For an alternative
rank check, take the specified original rows and pivot columns.
The minor is nonsingular since the successive row operations on
these rows give an upper triangular minor with unit diagonal.
For the other \(130\) tests all columns are pivot columns.
The vector check supplies the matching upper bound on rank at
each crossing.

It remains to justify the scope of the finite verification.
If a strict crossing had weight \(D<D_0\) and \(t<t_0\), then
\(D\le\lfloor\sqrt{6t^2}\rfloor\). Multiplication by a power
of \(y\) would raise the weight to that tested value without
decreasing any order. For \(t\ge t_0\), weaken the order bound
to \(t_0\) and raise the weight to \(D_0-1\) in the same way.
Either case contradicts a full-column-rank test. Thus the
displayed crossing has least weight. The last column of the table
has \(i+ph=t_0\) and \(c\ne0\) in each case. The input valuation
formula then gives \(\ord_X F=t_0\) for the corresponding kernel
form. \namedref{Lemma}{lem:first-crossing} proves all six values.
\end{proof}

\paragraph{Independent finite searches.}
As a check on the reduction, exact modular elimination on an NVIDIA
GeForce RTX 3050 Laptop GPU tested all \(1\le t\le4p\) and
\(2t\le D<3t\) for the six primes above. In the four-slot ring,
the input conditions select \(x^i y^j u^h v^e\) with
\(i+ph,j+pe\ge t\) of weight \(D\). Substituting
\(y=1,\ x=z-1,\ u=w-v+C(z)\) gives rows indexed by
\(z^a w^b v^c\) with \(a+pb<t\). The invariant computation
instead used the binary basis
\[
       (xy)^{r_h}z^a y^{D-2ph-2r_h-a}L^h,
       \qquad 0\le a\le D-2ph-2r_h .
\]
The two tests agreed on nonzero existence in all \(3{,}098\)
cases. Their kernel dimensions need not agree. The invariant
search continued through \(t=14p\), for \(3{,}510\) tests in all.
After \(4p\), for a running best ratio \(a/b\), it began each order
at \(D=\lfloor(bt-1)/a\rfloor\), the largest weight improving
that ratio, and descended on success until failure or \(D=2t\).
Padding by \(y\) justifies stopping at the first failure.
The six exact values above rely only on the finite certificates
and the orbit argument.

For \(p=17,19,23\) a separate invariant search tested
\(D=\lfloor\sqrt{6t^2}\rfloor\) at every \(1\le t\le10p\).
All \(590\) matrices had full column rank. This excludes strict
crossings in those ranges by the same padding argument. It leaves
larger orders open.

\subsection{Factorization and rigidity at the optimum}
\label{sec:orbit-rigidity}
Let \(F_p\) denote the form specified by the kernel vector in
\namedref{Theorem}{thm:six-crossings}. Here \(F_p\) is a polynomial,
and \(\mathbb F_p\) denotes the prime field.

\begin{theorem}[The extremal invariant algebra]\label{thm:orbit-rigidity}
For \(p=3,5,7,11,13\), the polynomial \(F_p\) is absolutely
irreducible in \(k[x,y,L]\). In characteristic two it is
\[
        F_2=(L+xy^3)(L+x^2y^2)(L+x^3y).
\]
For all six primes, any nonzero homogeneous invariant of positive
weight attaining the optimal common ratio is a scalar multiple
of a positive power of \(F_p\).
\end{theorem}
\begin{proof}
Work over an algebraic closure. By \namedref{Lemma}{lem:first-crossing},
the factors of \(F_p\) form one orbit without repetitions. Let \(q\)
be its size. The orbit-stabilizer formula gives \(q\mid6\).
All members have the same weight and the same sum of orders, so
\(q\mid D_0\) and \(q\mid3t_0\). The greatest common divisor
of these three integers is one for \(p=3,7,11\). For \(p=5\)
it is three. An orbit of size three would have factors of
weight four, smaller than the weight ten of \(L\), contrary to
the nonbinary conclusion of \namedref{Lemma}{lem:first-crossing}.
For \(p=2\), multiplying the three displayed factors gives
\[
   L^3+xy(x^2+xy+y^2)L^2+(xy)^3(x^2+xy+y^2)L+(xy)^6,
\]
precisely the eight terms of the certificate. Each factor is
monic and linear in \(L\), hence irreducible.

For \(p=13\), only \(q=3\) needs exclusion. Suppose it occurs.
Each factor has weight \(159/3=53\) and sum of orders \(65\).
Its stabilizer has order two, hence contains a transposition.
After permuting directions its order triple has the form
\((b,b,a)\), with \(a=65-2b\). \namedref{Theorem}{thm:vector} gives
\[
              2\bigl(2b^2+(65-2b)^2\bigr)\le 53\cdot54 .
\]
Equivalently \(3b^2-130b+1397\le0\), which gives
\(20\le b\le23\) for integral \(b\). For each possibility use
the matrix in \namedref{Theorem}{thm:six-crossings} with \(D=53\).
Take \(r_h=\max(b-13h,0)\) in the column rule and impose
\(k+13j<a\) in the row rule, with rows ordered by \(j\), then
\(k\). Here the row represents \(z^k W^j\). The following
minors use all columns and the indicated rows in increasing
order, indexed from zero. The last column is the determinant
modulo thirteen.
\[
 \begin{array}{cc|r|l|r}
 a&b&\text{size}&\text{rows}&\det\\ \hline
 25&20&30&0,\ldots,29&10\\
 23&21&26&0,\ldots,25&9\\
 21&22&22&0,\ldots,20,22&10\\
 19&23&18&0,\ldots,17&2
 \end{array}
\]
For instance, to reproduce these integers, in column \(i\)
swap row \(i\) with the first row at or below it having a nonzero
entry in column \(i\). Subtract the pivot row times the ratio
of the entry to the pivot from each lower row. Multiply the
resulting diagonal entries and change the sign for each swap.
The companion script \texttt{verify\_orbits.py} gives this
calculation. Every determinant is nonzero, excluding each proposed
factor and proving absolute irreducibility.

Finally, let \(H\) be an invariant attaining the optimum in
common order. Its mean ratio is at least its common ratio and
at most \(\rho_2(p)\) by \namedref{Theorem}{thm:procedure}. Thus its
three orders are equal. Its mean ratio is a weighted average
of the irreducible factor ratios, all at most \(\rho_2(p)\),
so every factor attains this value in mean. By the same theorem,
all factors are associates of factors of \(F_p\). This finishes
the argument for odd \(p\). In characteristic two, the three
displayed factors, in their displayed order, have order triples
\[
                 (1,2,2),\qquad (2,2,1),\qquad (2,1,2).
\]
Indeed the input orders follow from the monomials. In the sum
chart \(C(z)=z-1\), and the binary terms after \(y=1\) are
\(z-1,(z-1)^2,(z-1)^3\). Adding \(C(z)\) gives respectively
zero, \(z^2+z\) and \(z^3+z^2\) in characteristic two. Taking
the minimum with the order two of \(W\) gives the third entries.
With multiplicities \(e_1,e_2,e_3\) and \(e=e_1+e_2+e_3\), the
orders of \(H\) are therefore \(2e-e_1,2e-e_3,2e-e_2\).
Equality forces \(e_1=e_2=e_3\). In all cases the scalar multiple
descends to the original field by comparing one nonzero coefficient.
\end{proof}

\section{The exact detection threshold for invariants}
\label{sec:invariant-detection}

Continue at Witt length two. For integers \(D,t\ge1\) set
\[
    V_p(D,t)=E_{2,k}(D,t)\cap k[x,y,L],\qquad
    \mathcal U = \{(x,u,y,v):xy(x+y)\ne0\}.
\]
We say that \(V_p(D,t)\) detects \(\mathcal U\) if for each \(P\in\mathcal U(\overline k)\)
there is a form \(H\in V_p(D,t)\) with \(H(P)\ne0\). Define
\[
 \sigma_{\rm inv}(p)
     =\sup\{t/D: V_p(D,t)\text{ detects }\mathcal U\}.
\]
The coefficients of the linear conditions on \(V_p(D,t)\) lie in
\(\mathbb F_p\), by \namedref{Lemma}{lem:global-orders}. A basis over the
prime field remains a basis after scalar extension. If a linear
combination has nonzero value at \(P\), at least one basis element
has nonzero value there. We can therefore work over \(K=\overline k\)
throughout the proof.

\begin{theorem}[Detection and common order]\label{thm:invariant-detection}
For every prime \(p\),
\[
                   \sigma_{\rm inv}(p)\rho_2(p)=\frac16 .
\]
Every positive rational number strictly below \(\sigma_{\rm inv}(p)\)
occurs as \(t/D\) for a detecting space \(V_p(D,t)\).
In particular,
\[
 \begin{array}{c|rrrrrr}
 p & 2 & 3 & 5 & 7 & 11 & 13\\ \hline
 \sigma_{\rm inv}(p)&2/5&7/18&2/5&17/42&11/27&53/130
 \end{array}
\]
\end{theorem}

\subsection{A necessary inequality}

Write \(\rho=\rho_2(p)\). For a form \(G\) of positive weight \(d\)
in \(K[x,y,L]\), put
\(A_G=\ord_X G+\ord_Y G+\ord_S G\). We use the identity
\begin{equation}\label{eq:average-detection}
 \rho=\sup_G \frac{A_G}{3d},
\end{equation}
where \(G\) ranges over irreducible homogeneous forms of positive
weight. This is the mean ratio characterization proved in
\namedref{Theorem}{thm:procedure}.

Suppose \(V_p(D,t)\) detects \(\mathcal U\). Then \(t/D\le1/2\) by the two
input orders. If \(t/D>1/(6\rho)\), choose an irreducible \(G\)
of weight \(d\) satisfying \(A_G/d>D/(2t)\) by
\eqref{eq:average-detection}. A binary form has \(A_G\le d\), and
\(D/(2t)\ge1\). Thus \(G\) has positive degree in \(L\) and is
primitive over \(K[x,y]\). If \(G\) fails to divide a nonzero
\(H\in V_p(D,t)\), \namedref{Lemma}{lem:weighted-resultant} gives
\[
                 dD\ge 2\sum_{i\in\{X,Y,S\}}\ord_i G\,\ord_i H
                    \ge 2tA_G>dD,
\]
a contradiction. All forms in \(V_p(D,t)\) consequently vanish on
\(G=0\). Choose \(x,y\in K\) with \(xy(x+y)\ne0\) and with the leading
coefficient of \(G\) in \(L\) nonzero. This is possible since \(K\)
is infinite. Take a root \(L_0\) of \(G(x,y,L)\) in \(K\). Setting
\(u=L_0/y^p\) and \(v=0\) gives a common zero in \(\mathcal U\), again a
contradiction. Hence \(\sigma_{\rm inv}(p)\le 1/(6\rho)\).

\subsection{A smooth surface for the three orders}

For the converse we use the intersection theory of ruled surfaces
and ordinary point blowups from \cite[Chapter V, \S\S1--3]{Hartshorne}.
We give the coordinates and multiplicities of the particular model.

Let \(M\) be the ruled surface obtained by adjoining a section at
infinity \(C_\infty\) to the total space of
\(\mathcal O_{\mathbb P^1_K}(2p)\). The base has coordinates \([x:y]\).
On the two affine charts the fibre coordinates are
\(T_y=L/y^{2p}\) and \(T_x=L/x^{2p}\), respectively, with
\(T_x=(y/x)^{2p}T_y\) on the overlap. Write \(f\) for the class of
a fibre of the projection. Then
\[
           f^2=0,\qquad f\cdot C_\infty=1,\qquad C_\infty^2=-2p.
\]
Indeed two distinct fibres are disjoint and linearly equivalent, a
section meets each fibre once transversely, and the reciprocal fibre
coordinates give normal bundle \(\mathcal O_{\mathbb P^1_K}(-2p)\)
along \(C_\infty\).

For integers \(n,d\ge0\), sections of
\(\mathcal O_M(nC_\infty+df)\) identify with expressions
\begin{equation}\label{eq:surface-sections}
      G=\sum_{j=0}^n h_j(x,y)L^j,\qquad
              h_j\in K[x,y]_{d-2pj},
\end{equation}
where a negative subscript denotes the zero space. In fact the allowed
pole of order \(n\) at infinity bounds the fibre degree by \(n\).
In the \(y\)-chart one writes \(\sum h_j(x/y,1)T_y^j\).
Passing to the \(x\)-chart multiplies the expression by \((y/x)^d\)
and replaces \(T_y\) by \((x/y)^{2p}T_x\). Regularity there says
precisely that the coefficient of \(T_y^j\) is a polynomial in
\(x/y\) of degree at most \(d-2pj\). Homogenizing these coefficients
gives \eqref{eq:surface-sections}.

Every irreducible curve of \(M\) other than \(C_\infty\) is the
zero divisor of such a section with \(n=\deg_L G\) and \(d>0\).
A fibre is given by a linear binary equation. Any other such curve
meets the affine plane with coordinates \(x/y,T_y\) in an irreducible
curve. Take its irreducible polynomial equation there and homogenize
to its largest monomial weight \(d\), using weights \(1,2p\) and
the homogenizing variable \(y\) of weight one. A term of weight \(d\)
survives on \(y=0\), so this fibre is not a component. The coefficient
of the top power \(T_y^n\) is nonzero, so the section does not vanish
identically on \(C_\infty\). These are the only possible extra
components. The resulting curve has class \(nC_\infty+df\) and
\(d\ge 2pn\).

For \(i=X,Y,S\) take \(\ell_i,L_i\) from
\namedref{Lemma}{lem:global-orders}. Put \(q_X=q_S=y\), \(q_Y=x\).
Near the fibre above \(\ell_i=0\) use the two coordinates
\[
                       b=\ell_i/q_i,\qquad T=L_i/q_i^{2p}.
\]
Start by blowing up \(b=T=0\). After \(j\) blowups the chart containing
the strict transform of the graph \(T=0\) above \(b=0\) has coordinates
\((b,T/b^j)\). If \(j<p\), blow up the origin in this chart.
Indeed, blowing up replaces the second coordinate by its quotient
by \(b\) in the chart that follows the graph. The strict transform
of the preceding exceptional curve lies in the other direction,
since before this step it was \(b=0\) and transverse to the graph.
Thus each new centre after the first lies on exactly one exceptional
curve. The three chains have disjoint images on the base and avoid
\(C_\infty\). Denote the resulting smooth projective surface by
\(\widetilde M\) and the map to \(M\) by \(\pi\).

Let \(E_{ij}\) denote the total transform on \(\widetilde M\) of the
exceptional divisor created at step \(j\) over direction \(i\).
Use the same symbols \(C_\infty,f\) for pullbacks from \(M\).
At each blowup the new exceptional curve has self-intersection
\(-1\), is orthogonal to pullbacks, and pullback preserves intersection
numbers. Induction gives
\[
 E_{ij}^2=-1,\qquad E_{ij}\cdot E_{i'j'}=0
   \quad\text{for }(i,j)\ne(i',j'),\qquad
 E_{ij}\cdot C_\infty=E_{ij}\cdot f=0 .
\]
The irreducible exceptional curves have classes \(E_{ij}-E_{i,j+1}\)
for \(j<p\), and \(E_{ip}\) at the last step.

Let \(\Gamma\) be an irreducible curve of \(M\) given by \(G\)
as above. Let \(m_{ij}\) be the multiplicity of its successive strict
transform at the \(j\)th centre of chain \(i\), with value zero if
the centre is missed. The strict transform \(\widetilde\Gamma\) has
class
\[
      nC_\infty+df-\sum_i\sum_{j=1}^p m_{ij} E_{ij},
              \qquad \sum_{j=1}^p m_{ij}=\ord_i G.
\]
For the class formula, each blowup subtracts the multiplicity times
the new exceptional divisor from the total pullback. For the equality
of orders, each \(E_{ij}\) contains the last exceptional curve of
its chain with coefficient one, since only the latest component
contains the next centre. Thus the coefficient of the last exceptional
curve in \(\pi^*\Gamma\) is the sum of the multiplicities. In its
chart \(T=b^p V\), the local expression \(G/q_i^d\) becomes
\[
            \sum_j \frac{h_{i,j}(x,y)}{q_i^{d-2pj}}\ b^{pj} V^j,
                  \qquad G=\sum_j h_{i,j}L_i^j.
\]
The \(b\)-order of the coefficient before \(b^{pj}\) is
\(v_{\ell_i}(h_{i,j})\). Distinct powers of \(V\) prevent cancellation
at the generic point of \(b=0\). \namedref{Lemma}{lem:global-orders} now
gives the equality. This local calculation also computes the order
of the pullback of any section in \eqref{eq:surface-sections},
including one whose zero divisor is reducible.

\subsection{Sufficiency by ampleness}

Fix a rational number \(0<\lambda<1/(6\rho)\). For a small positive
rational number \(\epsilon\), consider the rational divisor class
\[
  Q_\epsilon=f+\left(\frac1{2p}-\epsilon\right)C_\infty
       -\sum_i\sum_{j=1}^p
          \left(\frac{\lambda}{p}+(p-j)\epsilon\right)E_{ij}.
\]
Write \(a_\epsilon=1/(2p)-\epsilon\) and
\(b_{j,\epsilon}=\lambda/p+(p-j)\epsilon\). By orthogonality
and the three chains of \(p\) centres,
\begin{align*}
 Q_\epsilon^2&=2a_\epsilon-2p a_\epsilon^2
                    -3\sum_{j=1}^p b_{j,\epsilon}^2,\\
 Q_0^2&=\frac1p-\frac1{2p}-3p\frac{\lambda^2}{p^2}
       =\frac{1-6\lambda^2}{2p}>0 .
\end{align*}
Here \(\lambda<1/(6\rho)\le1/\sqrt6\) by
\namedref{Lemma}{lem:global-volume}. By continuity \(Q_\epsilon^2>0\)
for sufficiently small \(\epsilon\). The individual intersections are
\begin{align*}
 Q_\epsilon\cdot C_\infty &=1-2p a_\epsilon=2p\epsilon,\\
 Q_\epsilon\cdot(E_{ij}-E_{i,j+1})&=b_{j,\epsilon}-b_{j+1,\epsilon}
                  =\epsilon\qquad(j<p),\\
 Q_\epsilon\cdot E_{ip}&=b_{p,\epsilon}=\lambda/p.
\end{align*}
All three expressions are positive. For any remaining
irreducible curve we have
\begin{align*}
 Q_\epsilon\cdot\widetilde\Gamma
 &= \frac{d}{2p}-\epsilon(d-2pn)
       -\frac{\lambda}{p}A_G
       -\epsilon\sum_i\sum_{j=1}^p (p-j)m_{ij}\\
 &\ge d\left(\frac1{2p}-\frac{3\rho\lambda}{p}
                  -\epsilon\bigl(1+3\rho(p-1)\bigr)\right).
\end{align*}
Here \(A_G\le3\rho d\) follows from \eqref{eq:average-detection}
and factorization. The constant term inside the parentheses is
strictly positive. A single choice of \(0<\epsilon<1/(2p)\) therefore
makes every intersection positive and keeps the square positive.

After clearing denominators, the Nakai--Moishezon criterion on a
smooth projective surface \cite[Chapter V, Theorem 1.10]{Hartshorne}
gives an ample integral divisor. Take a sufficiently divisible positive
integer \(N\) so that \(NQ_\epsilon\) is very ample and
\[
 n_N=N(1/(2p)-\epsilon),\quad t=N\lambda,\quad
 c_j=N\bigl(\lambda/p+(p-j)\epsilon\bigr)
\]
are integers. Given \(P\in\mathcal U(K)\), use its base point \([x:y]\) and
fibre coordinate \(L/y^{2p}\) to obtain a point of \(M\) away from
the centres. At its unique lift to \(\widetilde M\), choose a section
of \(\mathcal O_{\widetilde M}(NQ_\epsilon)\) nonzero there.
Multiplying by the canonical section of the effective divisor
\(\sum_{i,j} c_j E_{ij}\) gives a section of
\(\pi^*\mathcal O_M(n_N C_\infty+Nf)\) still nonzero at that point.
It descends to \(M\). Indeed, off the three original centres the map
is an isomorphism, and a regular section there extends across each
centre. In a local trivialization its coefficient is a rational
function in two affine coordinates regular off the centre. Any
uncancelled denominator factor through the centre would give a
pole along a curve, which is impossible.

By \eqref{eq:surface-sections} the descended section gives a weight
\(N\) invariant \(H\) nonzero at \(P\). Its pullback vanishes along
each last exceptional curve to order at least
\(\sum_{j=1}^p c_j\ge N\lambda=t\). The local calculation above
identifies this order with \(\ord_i H\). Thus \(V_p(N,t)\) detects
\(\mathcal U\) at ratio \(\lambda\). This proves the converse inequality and
the assertion for every rational ratio strictly below the threshold.
The six numerical values follow by inserting the values of
\(\rho_2(p)\) from \namedref{Theorem}{thm:six-crossings}.
\hfill\(\square\)

The upper bound concerns the invariant subspace. The translation
argument of \namedref{Lemma}{lem:global-invariants} preserves existence,
but its highest coefficient can vanish at a prescribed point.
The construction proving sufficiency gives detectors in the full
space as well.

\subsection{The whole region for invariant detection}
\label{sec:polar-detection}

Write \(e_X,e_Y,e_S\) for the three coordinate unit vectors. For
\(D\ge1\) and an integer vector \(t=(t_X,t_Y,t_S)\ge0\), write
\(V_p(D;t)\) for the weight-\(D\) invariant space with the indicated
three lower bounds. Let \(\mathcal D_p\) be the closure of all
\(t/D\) for which \(V_p(D;t)\) detects every ordinary target. Use
\(\mathcal C_p\) and \(K(r)\) from \namedref{Theorem}{thm:region}, and put
\[
 \mathcal P_p=
  \{q\in\mathbb R_{\ge0}^3:
    q\cdot c\le1/2\text{ for every }c\in\mathcal C_p\}.
\]
Thus \(\mathcal P_p\) is the nonnegative part of the polar of
\(\mathcal C_p\), scaled by \(1/2\).

\begin{theorem}[Three detection thresholds]\label{thm:polar-detection}
The invariant detection region satisfies
\[
 \mathcal D_p=\operatorname{conv}
   \bigl(\mathcal P_p\cup\{e_X,e_Y,e_S\}\bigr).
\]
If \(r_p=(2+1/p)^{-1/2}\) and \(r_0=1/\sqrt2\), then
\[
            K(r_p)\subseteq\mathcal D_p\subseteq K(r_0).
\]
The Hausdorff distance from \(\mathcal D_p\) to \(K(r_0)\) is at
most \(r_0-r_p\).
\end{theorem}
\begin{proof}
The region is convex. For two detecting spaces of weights \(D,E\)
and a fixed ordinary point choose forms \(F,H\) nonzero there.
For positive integers \(j,l\) the product \(F^{jE}H^{lD}\) gives
the convex combination with coefficients \(j/(j+l),l/(j+l)\)
of the two normalized thresholds, at weight \((j+l)DE\).
This works at each point, and the closure gives all real convex
combinations. The binary forms \(x,y,z\) give the three unit vectors.

First let \(q=t/D\) be a detecting triple with \(q_i\le1/2\)
for every \(i\). For each irreducible nonbinary homogeneous \(G\)
of weight \(d\) over \(\overline k\), choose an ordinary zero of
\(G\) and a detector nonzero at that point. The two forms are
coprime, so \namedref{Lemma}{lem:weighted-resultant} gives
\(q\cdot\boldsymbol{\nu}(G)/d\le1/2\). This inequality holds also
for every binary linear form by the coordinate bounds on \(q\).
By factorization it holds for every invariant. By
\namedref{Lemma}{lem:global-invariants} each normalized vector in the
defining union for \(\mathcal C_p\) is dominated by such an
invariant vector. Taking closures yields \(q\in\mathcal P_p\).

If \(t_i>D/2\), every \(H\in V_p(D;t)\) has a binary factor
\(\ell_i^{2t_i-D}\). Indeed, write \(H=\sum_j h_j L_i^j\).
For each nonzero coefficient one has
\[
             D-2pj\ge v_{\ell_i}(h_j)\ge t_i-pj .
\]
It follows that \(pj\le D-t_i\) and \(v_{\ell_i}(h_j)\ge 2t_i-D\).
Any two order bounds sum to at most \(D\), by taking the corresponding
pair of directions as input chart. If \(t_i=D\) the given vector is
\(e_i\). Otherwise set \(b=2t_i-D\) and divide every detector by
\(\ell_i^b\), which is nonzero on the ordinary locus. The new weight
is \(D-b=2(D-t_i)>0\). The new thresholds are \(t-be_i\), each at
most \(D-t_i\). The preceding case gives
\[
  q=\frac bD e_i+\frac{D-b}{D}\frac{t-be_i}{D-b}
       \in\operatorname{conv}\bigl(\mathcal P_p\cup\{e_X,e_Y,e_S\}\bigr).
\]
This convex hull is closed since \(\mathcal P_p\) is compact, being
closed and contained in \([0,1/2]^3\). This proves one inclusion.

For the converse, take a positive rational vector \(\lambda\) with
\(\eta=1/2-\max_{c\in\mathcal C_p}\lambda\cdot c>0\).
Such vectors are dense in \(\mathcal P_p\). Indeed one may first
multiply a given vector by a number slightly smaller than one,
then approximate by positive rationals, using compactness of
\(\mathcal C_p\) to keep a strict gap. The ball inclusion in
\namedref{Theorem}{thm:region} gives \(\|\lambda\|<1/\sqrt2\) by testing
\(c=\lambda/(\sqrt2\|\lambda\|)\).
On the surface \(\widetilde M\) replace the coefficient
\(\lambda/p+(p-j)\epsilon\) in chain \(i\) of \(Q_\epsilon\) by
\(\lambda_i/p+(p-j)\epsilon\). At \(\epsilon=0\) the square becomes
\((1/2-\|\lambda\|^2)/p>0\). The intersection with the last
exceptional curve is now \(\lambda_i/p>0\), while the intersections
with the other exceptional curves and \(C_\infty\) are unchanged.
For any remaining curve of weight \(d\), the intersection is at least
\[
     \frac d{2p}-\frac{\lambda\cdot\boldsymbol{\nu}(G)}p
             -\epsilon\bigl(d+(p-1)A_G\bigr)
     \ \ge\ d\bigl(\eta/p-\epsilon(1+3(p-1))\bigr),
\]
since each order is at most \(d\). A single sufficiently small
positive rational \(\epsilon\) makes this strictly positive for all
these curves and preserves positivity of the square. The ampleness
and descent argument of \namedref{Theorem}{thm:invariant-detection} now
gives a detecting space of weight \(N\) with orders at least
\(N\lambda_i\) in the three directions. Indeed in each chain the
sum of the \(p\) integral coefficients subtracted from the pullback
is at least \(N\lambda_i\). Thus \(\lambda\in\mathcal D_p\), and
closure and convexity prove the formula.

Finally, \namedref{Theorem}{thm:region} gives
\[
 \{q\in[0,1/2]^3:\|q\|\le r_p\}
       \subseteq\mathcal P_p\subseteq
 \{q\in[0,1/2]^3:\|q\|\le r_0\}.
\]
Indeed testing against the three unit vectors gives the cube, and
testing against a nonnegative ball of radius \(R\) gives the norm
bound \(1/(2R)\). To see that adjoining the unit vectors to the
rightmost set and taking the convex hull gives \(K(r_0)\), consider
a nonnegative \(q\) of norm at most \(r_0\) with \(q_i=a>1/2\).
Put \(q'=(q-(2a-1)e_i)/(2(1-a))\). Its \(i\)th coordinate is \(1/2\)
and
\[
 \sum_{j\ne i}(q'_j)^2\le\frac{1/2-a^2}{4(1-a)^2}\le\frac14,
\]
where the last inequality is equivalent to \(2(a-1/2)^2\ge0\).
Thus \(q'\) belongs to the rightmost set and
\(q=(2a-1)e_i+2(1-a)q'\). This proves the upper inclusion.
Scaling this entire convex hull by \(r_p/r_0\) sends its truncated
ball into the leftmost set and each unit vector into its segment
from zero. The image is therefore in \(\mathcal D_p\). It contains
the nonnegative ball of radius \(r_p\), and adjoining the unit
vectors gives the lower inclusion. Contracting only ball points
in the defining convex combinations for \(K(r_0)\) moves each
point by at most \(r_0-r_p\), proving the distance estimate.
\end{proof}

\begin{corollary}[Attainment at rational boundary points]
\label{cor:semiample-detection}
Every rational \(q\in\mathcal P_p\) with \(2\|q\|^2<1\) occurs as
a detecting triple \(t/D\), even if \(q\) is a boundary point of
\(\mathcal P_p\). The number \(\sigma_{\rm inv}(p)\) is attained
at a finite weight if and only if \(\rho_2(p)>1/\sqrt6\).
In particular all six values in
\namedref{Theorem}{thm:invariant-detection} are attained.
\end{corollary}
\begin{proof}
We use the surface case of Keel's semiampleness result
\cite[Definition-Lemma 0.0 and Corollary 0.3]{Keel}.
Keel credits Artin for the surface criterion in the discussion
following his Theorem 0.2. Over the algebraic closure of a finite
field, a line bundle on a smooth projective surface with nonnegative
degree on every irreducible curve and positive self-intersection
is nef and big, and has a positive tensor power generated by global
sections.

Construct the surface over \(\overline{\mathbb F}_p\), which is
possible since the graphs and all the blowup centres are defined
over the prime field. Use the rational divisor class
\[
      Q=f+\frac{C_\infty}{2p}
          -\sum_{i\in\{X,Y,S\}}\frac{q_i}{p}\sum_{j=1}^p E_{ij}.
\]
Its square is \((1/2-\|q\|^2)/p>0\). Its intersections with infinity
and with the earlier exceptional curves vanish, while those with
the last exceptional curves are \(q_i/p\ge0\). On every other
irreducible curve, represented by \(G\) of weight \(d\), the
intersection is \((d/2-q\cdot\boldsymbol{\nu}(G))/p\ge0\) by
the definition of \(\mathcal P_p\). After clearing denominators
the stated theorem applies. It yields a positive integer \(N\)
divisible by \(2p\) and clearing the denominators of all \(q_i/p\)
such that \(NQ\) is generated by global sections. This property
persists under scalar extension, since the pullback of a surjection
onto a line bundle is still surjective.

The descent argument in \namedref{Theorem}{thm:invariant-detection}
requires only a section nonzero at the selected lift. It therefore
applies to \(NQ\), with fibre degree bound \(N/(2p)\) and order
at least \(\sum_{j=1}^p Nq_i/p=Nq_i\) in direction \(i\).
This proves the first assertion, including over any coefficient
field of characteristic \(p\) by the basis argument.

Finally, if \(\rho_2(p)>1/\sqrt6\), then \(\rho_2(p)\) is rational
by \namedref{Theorem}{thm:procedure}. Write \(\lambda=1/(6\rho_2(p))\).
The maximum coordinate sum on \(\mathcal C_p\) is \(3\rho_2(p)\)
by the mean ratio formula and the reduction to invariants.
Hence \(q=(\lambda,\lambda,\lambda)\) belongs to \(\mathcal P_p\)
and \(2\|q\|^2=6\lambda^2<1\). The preceding argument gives
attainment. If \(\rho_2(p)=1/\sqrt6\), then
\(\sigma_{\rm inv}(p)=1/\sqrt6\) is irrational and cannot equal
the ratio of two integers. This exhausts the alternatives.
\end{proof}

\section{Detection by the full space at length two}
\label{sec:full-detection}

For \(D>0\) and \(t\ge0\) we say that the full space
\(E_{2,k}(D,t)\) detects every ordinary target if at each geometric
point with \(xyz\ne0\) some form in that space is nonzero.
Write \(\sigma_{\rm full}(p)\) for the supremum of \(t/D\) over these
pairs. Extension of the coefficient field does not affect this test.
Indeed one can evaluate a basis over the original field, as in
\namedref{Theorem}{thm:pointwise}. We have
\[
   \sigma_{\rm inv}(p)\le \sigma_{\rm full}(p)\le \rho_2(p).
\]
The first inequality can be strict.

\begin{theorem}\label{thm:full-detection}
Set \(m=\lfloor p/2\rfloor\). Every detecting pair satisfies
\[
  3t\le D+m\left\lfloor\frac{D-t}{p}\right\rfloor,
  \qquad \sigma_{\rm full}(p)\le\frac{p+m}{3p+m}.
\]
In particular
\[
  \sigma_{\rm full}(3)=\frac25,\qquad
  \frac{11}{27}\le\sigma_{\rm full}(5)\le\frac7{17},\qquad
  \frac{11}{27}\le\sigma_{\rm full}(7)\le\frac7{17}.
\]
For \(p=3,5,7\) the full space detects all ordinary targets
at a ratio strictly larger than \(\sigma_{\rm inv}(p)\).
\end{theorem}
\begin{proof}
Take the form \(U=aL+b\) of \namedref{Lemma}{lem:global-test}, over the
algebraic closure. Its first two orders imply
\(b=x^py^p q\), where \(a,q\) are homogeneous of degree \(m\).
The polynomial \(a\) is coprime to \(xyz\). On the open set
\(axyz\ne0\), the points of \(U=0\) are exactly
\[
             u=x^p(\lambda-q/a),\qquad v=y^p\lambda.
\]
Indeed \(\lambda=v/y^p\), and solving the equation for \(u\) gives
the first expression. This open part is nonempty since one may take
any \((x,y)\) avoiding finitely many lines, and any \(\lambda\).
Conversely every ordinary point of \(U=0\) lies in this open part,
since \(a\) and \(b\) are coprime binary forms and cannot vanish
simultaneously off the origin.

Take \(H\in E_{2,k}(D,t)\) with nonzero restriction to this open part.
Such an \(H\) exists for a detecting pair. For every monomial
\(x^i u^j y^h v^l\) of \(H\), the inequality \(h+pl\ge t\)
gives \(pj\le D-t\). Put \(M=\lfloor(D-t)/p\rfloor\). Then
\[
 J_H(x,y,\lambda)=
 a^M H\bigl(x,x^p(\lambda-q/a),y,y^p\lambda\bigr)
\]
is a nonzero polynomial of binary degree \(D+mM\), where \(\lambda\)
has degree zero. At \(x=0\) and \(y=0\) the substitutions for
\(u,v\) have valuations at least \(p\) in \(x,y\), respectively.
To check the third direction, write
\(L=y^p w-z^p v+C_S\), with \(C_S=y^p B_p(x,y)\).
The order of \(U\) gives \(z^p\mid b+a C_S\). On the displayed
parametrization,
\[
                y^p w=z^p v-(b+aC_S)/a.
\]
Both \(a,y\) are units at the prime \((z)\). Hence \(w\) has
\(z\)-adic valuation at least \(p\). Applying the three order
conditions to \(H\), in its three respective charts, proves
\((xyz)^t\mid J_H\). Comparing degrees gives the first inequality.
Since \(pM\le D-t\), we obtain
\[
 3pt\le pD+mpM\le (p+m)D-mt,
 \qquad (3p+m)t\le(p+m)D .
\]
Divide by \((3p+m)D>0\) and take the supremum. At \(p=3,5\) this
gives \(4/10=2/5\) and \(7/17\), respectively. At \(p=7\) it gives
\(10/24=5/12\), so for the sharper bound in the statement we use
\(\sigma_{\rm full}(7)\le\rho_2(7)=7/17\) from
\namedref{Theorem}{thm:global-ratio}.

For \(p=3\) take \(a=x-y\) and \(U=aL-x^3y^3z\).
This is the degree-seven form up to scalar. In the third chart
\(B_3=xyz\), and \(b+aC_S=xy^3z((x-y)y-x^2)=-xy^3z^3\).
Thus all three orders are at least three. Set
\[
 H=u^2y^4-uv(x^3y+xy^3)-u(x^2y^5+xy^6)
       +v^2x^4-v(x^6y+x^5y^2).
\]
It has weight ten and the input orders are at least four.
Replacing \(x\) by \(z-y\) and \(u\) by \(w-v+(z-y)yz\) gives
\[
 H=v^2z^4-vw(y^3z+yz^3)+v(y^2z^5-yz^6)
       +w^2y^4-wy^6z+wy^5z^2.
\]
Every term has \((z,w)\)-weight at least four. Multiplication gives
\[
 a^2 H-(xyz)^4=U(uxy-uy^2-vx^2+vxy+x^4y+xy^4).
\]
Thus \(H\) is nonzero on the ordinary part of \(U=0\).
The form \(xyzU\) has the same weight and order bounds and detects
every ordinary point off that divisor. This proves attainment at
\((D,t)=(10,4)\), giving equality in the upper bound.
Indeed \(3t=12\) and \(D+\lfloor(D-t)/3\rfloor=10+2=12\).

For the remaining two lower bounds we give finite coefficient
certificates below. For both \(p=5\) and \(p=7\) take
\[
 (D,t)=(54,22),\qquad A=2p+m,\qquad
 M=\lfloor(D-t)/p\rfloor.
\]
Thus \(M=6\) at \(p=5\) and \(M=4\) at \(p=7\). The certificates exhibit forms \(H\) of these
weights and orders with \(J_H\ne0\). In each case \(D+mM=3t\).
The divisibility already proved implies
\(J_H=(xyz)^t c(\lambda)\) for a nonzero polynomial \(c\).
Write \(d=\deg c\) and use an independent indeterminate \(h\).
Let \(H_*\) be the coefficient of \(h^d\) in
\(H(x,u+h x^p,y,v+h y^p)\).
It has the same weight and order bounds by
\namedref{Lemma}{lem:global-invariants} and its proof. On our parametrization
the translation replaces \(\lambda\) by \(\lambda+h\), so
\(J_{H_*}=(xyz)^t [\lambda^d]c\). Thus \(H_*\) detects the entire
ordinary part of \(U=0\). To cover its complement at the same ratio
use \(H_*^A\) and \(U^D\). Both have weight \(AD\) and order at least
\(At\), as \(pD\ge At\) in both cases. This proves the asserted
lower bounds. Finally \namedref{Theorem}{thm:invariant-detection} gives
the respective invariant values \(7/18,2/5,17/42\) for \(p=3,5,7\).
\end{proof}

\begin{corollary}[Bounded target exclusions]\label{cor:bounded-targets}
Suppose that for some nonnegative integer \(N\), every finite list
of ordinary geometric points with pairwise distinct \(x/y\) contains
at most \(N\) points where every polynomial of weight at most \(D\)
and common order at least \(t\) vanishes. Here \(D,t\) are integers
with \(D>0\) and \(t\ge0\). Then the same necessary inequality
\[
                 3t\le D+m\lfloor(D-t)/p\rfloor
\]
holds, with \(m=\lfloor p/2\rfloor\). In particular the optimal
ratio at \(p=3\) remains \(2/5\) with these exclusions.
\end{corollary}
\begin{proof}
Work over the algebraic closure. Take \(y=1\) and pick \(N+1\)
distinct values of \(x\) avoiding \(0,-1\) and all roots of
\(a(x,1)\). The parametrization above with \(\lambda=0\) gives a
list on \(U=0\). At least one of the points has a polynomial that
does not vanish there. Since each chart preserves weight, each
homogeneous component satisfies the same order conditions. At least
one component of weight \(d\le D\) is nonzero at the chosen point.
Multiply it by \(x^{D-d}\) to obtain a form of weight \(D\)
with nonzero restriction to \(U=0\). The proof of
\namedref{Theorem}{thm:full-detection} now applies. The two weight-ten
forms in that proof already work without exclusions at \(p=3\).
\end{proof}

\subsection{Two finite certificates}
\label{sec:full-cert}
For the choices of \(U=aL+x^py^p q\) we use
\[
\begin{array}{c|l|l}
p&a&q\\ \hline
5&x^2+xy+y^2&2(y^2-x^2)\\
7&x^3-2x^2y+2xy^2-y^3&-x^3-2x^2y-2xy^2-y^3.
\end{array}
\]
Here is the entire coefficient list for the two forms \(H\).
In a column labelled \((b,c)\) a digit string \(c=c_0\cdots c_n\)
beginning at \(b\) contributes
\[
   u^j v^l\sum_{r=0}^n c_r x^{b+r} y^{D-p(j+l)-b-r}.
\]
For \(j<l\) also include the image of this expression under
\((x,u)\leftrightarrow(y,v)\), and for \(j=l\) use the row only once.
An empty entry contributes zero. Each digit represents its residue
in the prime field.
\[
\begin{array}{cc|rl|rl}
 & & \multicolumn{2}{c|}{p=5,\ D=54}&\multicolumn{2}{c}{p=7,\ D=54}\\
 j&l&b&c&b&c\\ \hline
 0&0&22&32442124423&25&14641\\
 0&1&22&2403124031&23&5260220625\\
 0&2&22&3302201204&22&24060512403\\
 0&3&24&234432&23&3536005231\\
 0&4&24&102332323&22&24315\\
 0&5&22&4141021&&\\
 0&6&22&114&&\\
 1&1&17&30234243203&15&23366466332\\
 1&2&17&34431122412&15&14662060145\\
 1&3&17&143130124&15&12546026435\\
 1&4&17&11302402012&&\\
 1&5&17&1140101&&\\
 2&2&12&14401410441&8&65231013256\\
 2&3&12&3124344311&&\\
 2&4&12&11401010411&&\\
 3&3&7&11401010411&&\\
\end{array}
\]
We give the modular arithmetic check explicitly. For each of the four
forms \(P=U,H\) of weight \(d_P\), let \(t_P=p,t\), respectively.
The first and last indices of every row give
\(i+pj\ge t_P\) and \(d_P-i-pj\ge t_P\) for every nonzero
coefficient of \(x^iu^jv^l\) at \(y=1\). Recovering the power of
\(y\) by homogeneity shows that these are precisely the two input
conditions. For the third chart we can again set \(y=1\), since the
missing exponent is determined by the other three and the total
weight. For each \(h\) with \(0\le ph<t_P\) work modulo
\(z^{t_P-ph}\) over \(\mathbb F_p[v]\), and put
\[
   B=\sum_{i=1}^{p-1}
           \left(\binom pi/p\right)(z-1)^i.
\]
For each form write
\(c_{ijl}=[x^i u^j v^l]P(x,u,1,v)\) and define
\[
   R_h(P)=\sum_{i,j,l:\,j\ge h}
    c_{ijl}\binom jh(z-1)^i v^l(B-v)^{j-h}
                      \pmod {z^{t_P-ph}} .
\]
Indeed this is the coefficient of \(w^h\) after substituting
\(x=z-1\) and \(u=w-v+B\). Successive multiplication and reduction
give
\[
\begin{array}{c|c|ccccc|cc}
p&R_0(U)&R_0(H)&R_1(H)&R_2(H)&R_3(H)&R_4(H)&x_*&H(x_*,0,1,0)\\ \hline
5&0&0&0&0&0&0&1&1\\
7&0&0&0&0&0&-&2&1
\end{array}
\]
The dash means that \(4p\ge t\) at \(p=7\).
For a direct check of every column, fix \(0\le ph<t_P\) and an
exponent \(a\ge0\) of \(v\). Work in
\(\mathbb F_p[z]/(z^{t_P-ph})\). Expanding \((B-v)^{j-h}\),
the summand with coefficient \(c_{ijl}\) contributes to \(v^a\)
only for \(b=a-l\) in the range \(0\le b\le j-h\). Thus
\[
 [v^a]R_h(P)=
 \sum_{\substack{i,j,l:\,j\ge h\\0\le a-l\le j-h}}
 c_{ijl}\binom jh\binom{j-h}{a-l}
 (-1)^{a-l}(z-1)^i B^{j-h-a+l}.
\]
Start with the zero residue and add these terms for the nonzero
\(c_{ijl}\), reducing after each multiplication and addition. It
suffices to check \(a\le\max_{c_{ijl}\ne0}(l+j-h)\). If there are
no terms with \(j\ge h\), then \(R_h(P)=0\).
Thus the checks entail only finite identities in the indicated
prime fields. They show in particular that each \(U\) is the nonzero
form of \namedref{Lemma}{lem:global-test} up to scalar, by uniqueness.
In both rows \(q(x_*,1)=0\), \(a(x_*,1)\ne0\) and
\(x_*(x_*+1)\ne0\). Taking \(\lambda=0\) now gives
\(J_H(x_*,1,0)=a(x_*,1)^M H(x_*,0,1,0)\ne0\), as required.

\begin{proposition}[A stronger certificate at seven]\label{prop:seven-full}
One has
\[
              \frac1{\sqrt6}<\frac{49}{120}
                    \le \sigma_{\rm full}(7)\le \frac7{17}.
\]
\end{proposition}
\begin{proof}
Use the characteristic-seven \(U,a,q\) from
\namedref{Section}{sec:full-cert}. Set \(D=120\) and \(t=49\).
We use the digit convention of that section with one change.
For \(j<l\), subtract the exchanged expression instead of adding it.
For \(j=l\) take the row once. The two blocks below form one list
of coefficients of a form \(H\).
\begingroup
\small
\setlength{\arraycolsep}{2.4pt}
\[
\begin{array}{ccrl|ccrl}
j&l&b&c&j&l&b&c\\ \hline
0&0&49&31654600466011300132164&1&5&42&35054236600353320263001\\
0&1&51&525212364544421202326&1&6&44&323543012230155065355\\
0&2&51&20532623351302130511&1&7&42&63646344343520346456631\\
0&3&50&1425344022613635015624&1&8&49&162141261\\
0&4&49&35546043652350000545306&2&2&36&604443064000310433301\\
0&5&50&630225614326522130403&2&3&35&35355300123624366516463\\
0&6&49&56263306432125661356551&2&4&36&6355111006505134106402\\
0&7&49&11016455441350162546&2&5&35&66624450451424526605644\\
0&8&50&653403452352214&2&6&35&63646340221065503413141\\
0&9&49&142662522&2&7&49&225266241\\
1&1&42&54463500241063500241332&3&3&28&32466015036014026011354\\
1&2&42&20612551432132524165465&3&4&28&55225364120611260515233\\
1&3&42&3050163621512302350304&3&5&28&63646340221065503413141\\
1&4&42&66026325302404030054216&4&4&21&63646340221065503413141\\
\end{array}
\]
\endgroup
The first and last exponents in each row give
\(49\le i+7j\le71\), which also gives the bounds for the exchanged
terms since their first weight is \(120-i-7j\). Applying the
coefficient loop in \namedref{Section}{sec:full-cert} with \(t_P=49\)
gives
\[
  (R_0(H),R_1(H),R_2(H),R_3(H),R_4(H),R_5(H),R_6(H))
             =(0,0,0,0,0,0,0).
\]
The first row evaluated at \(x=2,y=1\) gives \(H(2,0,1,0)=1\).
Here \(q(2,1)=0\) and \(a(2,1)\ne0\). Thus the restriction to
\(U=0\) is nonzero. In clearing denominators we can use
\(M=\deg_u H=9\), since the argument of
\namedref{Theorem}{thm:full-detection} needs only an upper bound on that
degree. Now \(D+3M=147=3t\). The same extraction of a translation
coefficient gives \(K\) of weight \(120\) and order at least \(49\)
nonzero everywhere on the ordinary part of \(U=0\).
The pair \(K^{17},U^{120}\) works since \(17\cdot49=833\le840\).
The left strict inequality follows from \(6\cdot49^2=14406>120^2\),
and the upper bound was proved in \namedref{Theorem}{thm:full-detection}.
\end{proof}

\subsection{An obstruction from every invariant curve}
\label{sec:all-curves-full}

The parametrization in \namedref{Theorem}{thm:full-detection} used a single
linear equation in \(L\). The next estimate applies also in positive
fibre degree greater than one. Two choices of origin for the translation
parameter remove the denominator at the second input.

\begin{theorem}\label{thm:all-curves-full}
Suppose the full space \(E_{2,k}(D,t)\) detects every ordinary target.
Set \(M=\lfloor(D-t)/p\rfloor\). Let \(G\in\overline k[x,y,L]\) be an
irreducible homogeneous form of weight \(d\), with \(n=\deg_L G>0\)
and \(A_G=\ord_X G+\ord_Y G+\ord_S G\). Then
\[
        t A_G\le pnD+pM(d-2pn),\qquad
        \sigma_{\rm full}(p)\le\frac{d-pn}{A_G+d-2pn}
\]
where the second bound applies when \(A_G+d-2pn>0\).
If \(G\) attains \(A_G/(3d)=\rho_2(p)\) with \(d=2pn\), then
\(\sigma_{\rm full}(p)=\sigma_{\rm inv}(p)\).
\end{theorem}
\begin{proof}
Work over \(K=\overline k\). Choose an ordinary zero of \(G\), as in
\namedref{Section}{sec:invariant-detection}, and a form \(H\) of weight \(D\)
and common order at least \(t\) nonzero at that zero. The bounds on the
two input orders imply \(\deg_u H,\deg_v H\le M\). Indeed \(u^j\)
uses weight \(pj\), leaving at most \(D-pj\) for the second input,
and the analogous statement holds for \(v\). With an indeterminate
\(\lambda\) define
\begin{align*}
  P_y(\lambda)&=y^{pM}
     H(x,x^p\lambda+L/y^p,y,y^p\lambda),\\
  P_x(\lambda)&=x^{pM}
     H(x,x^p\lambda,y,y^p\lambda-L/x^p).
\end{align*}
These are polynomials in \(\lambda\) whose coefficients are invariant
forms of weight \(D+pM\) and \(L\)-degree at most \(M\). On inverting
\(xy\) the two expressions satisfy
\[
  y^{-pM}P_y(\lambda)
      =x^{-pM}P_x\bigl(\lambda+L/(xy)^p\bigr).
\]
In \(K(x,y)[L]/(G)\) this is still an identity of polynomials in
\(\lambda\). This quotient is a field by primitivity and Gauss's lemma.
The polynomials are nonzero there, since otherwise \(G\) would divide
every coefficient of \(P_y\) already in \(K[x,y,L]\), contradicting
the chosen evaluation with \(\lambda=v/y^p\).

Let \(j\) be their common degree in \(\lambda\) over this quotient
field, and let \(H_y,H_x\) be the coefficients of \(\lambda^j\)
in the original \(P_y,P_x\). They are coprime to \(G\), and comparison
of the leading coefficients gives
\[
                   H_y\equiv (y/x)^{pM}H_x\pmod G
                          \quad\text{over }K(x,y).
\]
The three estimates we will use are
\[
           \ord_X H_y\ge t,\qquad \ord_S H_y\ge t,\qquad
           \ord_Y H_x\ge t.
\]
For the first, the substituted \(u=x^p\lambda+L/y^p\) has \(X\)-order
at least \(p\), and \(y\) is a unit for this valuation. For the second,
the substituted Witt sum has upper coordinate
\(w=z^p\lambda+L_S/y^p\), of \(S\)-order at least \(p\).
For the third, \(v=y^p\lambda-L/x^p\) has \(Y\)-order at least \(p\).
In each case the complementary variables have nonnegative order
and taking a coefficient of \(\lambda\) preserves the bound.

To compare the resultants with a common degree convention, write
\(a\) for the leading coefficient of \(G\) in \(L\). For \(B=H_x,H_y\)
put \(m_B=\deg_L B\) and
\[
       R_B=a^{M-m_B}\operatorname{Res}_L(G,B).
\]
Use the convention
\(\operatorname{Res}_L(G,B)=a^{m_B}\prod_{\alpha} B(\alpha)\),
where \(\alpha\) runs over the roots of \(G\) in an algebraic closure
of \(K(x,y)\), counted with multiplicity. To verify the formula, in
the Sylvester determinant replace the output power basis by
\(1,\ldots,L^{n-1},G,\ldots,L^{m_B-1}G\), of determinant \(a^{m_B}\).
Up to sign the remaining block is multiplication by \(B\) modulo
\(G\). Over a splitting field this multiplication is triangular in
the basis \(1,L-\alpha_1,\ldots,\prod_{r=1}^{n-1}(L-\alpha_r)\) because
subtracting \(B(\alpha_{h+1})\) on the vector with \(h\) factors
makes the result divisible by the first \(h+1\) factors. This argument
also covers repeated roots.

By the degree calculation of \namedref{Lemma}{lem:weighted-resultant},
\(R_B\) is a nonzero binary form of degree
\[
    (M-m_B)(d-2pn)+m_Bd+n(D+pM)-2pnm_B
        =M(d-2pn)+n(D+pM).
\]
The root formula and the congruence between \(H_y,H_x\) yield
\(R_{H_y}=(y/x)^{pMn}R_{H_x}\).
Apply the local resultant estimate in the proof of
\namedref{Lemma}{lem:weighted-resultant} at \(x,z\) to \(H_y\) and at
\(y\) to \(H_x\). The extra factors of \(a\) have nonnegative
valuation. At \(y\) the comparison gives
\(v_y(R_{H_y})=pMn+v_y(R_{H_x})\). Therefore
\[
    pMn+\frac{t}{p}A_G
        \le \sum_{\ell=x,y,z}v_\ell(R_{H_y})
        \le M(d-2pn)+n(D+pM).
\]
Cancelling \(pMn\) and multiplying by \(p\) gives the claimed integer
bound. Since \(d-2pn\ge0\) and \(pM\le D-t\), we have
\begin{align*}
 tA_G &\le pnD+(D-t)(d-2pn)\\
      &=D(d-pn)-t(d-2pn).
\end{align*}
Moving the last term to the left, dividing by \(D(A_G+d-2pn)\)
when positive, and taking the supremum gives the second bound. When \(d=2pn\) and \(A_G=3d\rho_2(p)\), it becomes
\(1/(6\rho_2(p))\), which is attained as a supremum already by the
invariant space by \namedref{Theorem}{thm:invariant-detection}.
\end{proof}

\begin{corollary}\label{cor:full-two}
One has \(\sigma_{\rm full}(2)=2/5\), attained at \((D,t)=(5,2)\).
\end{corollary}
\begin{proof}
At \(p=2\), the form \(G=L_S=L-xy^3\) is monic linear in \(L\).
Its three orders are \(1,2,2\) by \namedref{Lemma}{lem:global-orders}.
Thus \(d=4=2pn\) and the first bound gives \(5t\le2D\).
\namedref{Theorem}{thm:pointwise} gives detection at weight five and
order two.
\end{proof}

\begin{remark}\label{rem:smaller-M}
For a single form \(H\) nonzero somewhere on the ordinary part of
\(G=0\), the proof gives
\[
             tA_G\le pnD+pm(d-2pn)
\]
for any integer \(m\ge\max\{\deg_L H_x,\deg_L H_y\}\), using the two
coefficients of the highest surviving power of \(\lambda\) just
defined. Indeed retain \(M\) to clear denominators in \(P_x,P_y\)
and replace only the exponent \(M-m_B\) in the definition of \(R_B\)
by \(m-m_B\). Then the binary degree becomes
\(m(d-2pn)+n(D+pM)\), while the comparison factor remains
\((y/x)^{pMn}\). The same cancellation yields the stated refinement.
\end{remark}

\begin{corollary}\label{cor:full-eleven}
One has
\[
         \sigma_{\rm full}(11)=\frac{11}{27},\qquad
     \frac{53}{130}\le\sigma_{\rm full}(13)\le\frac{65}{159}.
\]
\end{corollary}
\begin{proof}
Use the irreducibles \(G=F_p\) from
Theorems~\ref{thm:six-crossings} and~\ref{thm:orbit-rigidity}.
For \(p=11\) the weight is \(d=110\) and each order is \(45\).
Primitivity implies \(45\le11n\), since some coefficient in the
\(X\)-chart is a unit at \(x\). Also \(22n\le110\). Thus \(n=5\)
and \(d=2pn\). Theorems~\ref{thm:all-curves-full}
and~\ref{thm:invariant-detection} give the equality.

For \(p=13\) the weight is \(159\) and each order is \(65\), so
\(65\le13n\) and \(26n\le159\). If \(n=5\), the polynomial
\(\delta G\) of \namedref{Theorem}{thm:vector} has weight \(160\) and
\(L\)-degree \(m\le5\). It is coprime to \(G\) and its orders are
at least \(65\). \namedref{Lemma}{lem:weighted-resultant} would imply
\[
    25350=6\cdot65^2
     \le159\cdot160-(159-130)(160-26m)
     \le 25440-29\cdot30=24570.
\]
Hence \(n=6\). The upper bound of
\namedref{Theorem}{thm:all-curves-full} becomes
\((159-78)/(195+159-156)=9/22\). The stronger upper bound in the statement follows from \(\sigma_{\rm full}(13)\le\rho_2(13)=65/159\). The invariant lower bound
follows from \namedref{Theorem}{thm:invariant-detection}.
\end{proof}

\subsection{Rigidity in the full four-slot ring}
\label{sec:full-rigidity}
We now remove the invariance hypothesis in
\namedref{Theorem}{thm:orbit-rigidity}. The degree of an additive
polynomial controls the two choices of origin in
\namedref{Theorem}{thm:all-curves-full}.

\begin{corollary}[All extremizers through characteristic thirteen]
\label{cor:full-rigidity}
For any of the first six primes, use \(F_p,D_0,t_0\) from
\namedref{Theorem}{thm:six-crossings}. A nonzero homogeneous form \(H\)
of positive weight \(D\) in the full polynomial ring attains the
optimal common ratio if and only if
\[
               H=c F_p^N,\qquad c\in k^\times,\quad N\ge1 .
\]
In particular a positive weight attains the ratio precisely when it
is divisible by \(D_0\), and at each such weight the space of forms
of common order at least \(D\rho_2(p)\) has dimension one.
\end{corollary}
\begin{proof}
Extend scalars to an algebraic closure \(K\) and write \(F=F_p\).
Powers of \(F\) attain the ratio by additivity. Suppose a
non-invariant extremizer exists. Choose one of least weight \(D\),
and among those choose \(H\) of least positive degree \(\ell\) in the
formal translation parameter, so
\[
          \tau_\lambda H=H+\sum_{j=1}^{\ell} H_j\lambda^j,
          \qquad H_\ell\ne0.
\]
Put \(t=D\rho_2(p)\). Each nonzero \(H_j\) has weight \(D\) and
orders at least \(t\), by the proof of
\namedref{Lemma}{lem:global-invariants}. It too attains the optimal ratio.
Taking the coefficient of \(\lambda^j\) in
\(\tau_\mu\tau_\lambda H=\tau_{\mu+\lambda}H\) shows that
\(\deg_\mu(\tau_\mu H_j)\le \ell-j\). Hence every \(H_j\) with
\(j>0\) is invariant by minimality of \(\ell\).
\namedref{Theorem}{thm:orbit-rigidity} gives an integer \(N\ge1\) with
\[
        D=ND_0,\qquad t=Nt_0,\qquad
        \tau_\lambda H=H+P(\lambda)F^N ,
\]
where \(P\in K[\lambda]\) has degree \(\ell\). The translation identity
and invariance of \(F\) imply \(P(\lambda+\mu)=P(\lambda)+P(\mu)\).
In particular \(\ell\) is a power of \(p\). Indeed write \(\ell=p^r b\)
with \(p\nmid b\). If \(b>1\), the top homogeneous part of
\(P(\lambda+\mu)\) contains \(\lambda^{p^r}\mu^{\ell-p^r}\) with
coefficient \(b\) times the nonzero leading coefficient, a
contradiction.

The polynomial \(F\) does not divide \(H\) in the four-slot ring.
Otherwise the quotient is homogeneous of weight \(D-D_0\) with
all three orders at least \(t-t_0\), since each order of \(F\)
equals \(t_0\). It is a constant or an extremizer of smaller weight.
Either way it is invariant, contradicting the choice of \(H\).

Each irreducible factor \(G\) of \(F\) in \(K[x,y,L]\) remains
irreducible in the four-slot ring. Indeed after inverting \(y\)
we have the polynomial extension with new variable \(v/y^p\)
of \(K[x,y,y^{-1},L]\), where \(G\) remains irreducible. Moreover
\(G(x,0,-x^p v)\ne0\), because \(G\) is primitive over \(K[x,y]\)
and \(-x^p v\) is transcendental over \(K(x)\). Thus \(G\) has no
factor \(y\), which proves irreducibility before localization.
Distinct factors remain nonassociate by algebraic independence of
\(x,y,L\). Since \(F\) is squarefree by
\namedref{Theorem}{thm:orbit-rigidity}, choose a factor \(G\) that does
not divide \(H\). For odd \(p\) we have \(G=F\). There is an
ordinary zero of \(G\) where \(H\ne0\). Indeed \(G\) divides none
of \(x,y,z,H\), so their product is nonzero in the domain modulo
\(G\). If it vanished at every zero of \(G\), the
Nullstellensatz \cite[Chapter I, Theorem~1.3A]{Hartshorne}
would imply \(xyzH\in\sqrt{(G)}=(G)\), since \((G)\) is prime.
This contradicts the choice of \(G\).

Write \(n=\deg_L G\), \(d=\mathrm{wt}(G)\) and
\(A_G=\ord_X G+\ord_Y G+\ord_S G\). Using the two origins in
\namedref{Theorem}{thm:all-curves-full}, put
\[
 h_y=H(x,L/y^p,y,0),\qquad
 h_x=H(x,0,y,-L/x^p).
\]
They have weight \(D\), with possible denominators only in \(y\)
and \(x\), respectively. Translation from the two origins and
additivity of \(P\) give
\[
 H=h_y+P(v/y^p)F^N=h_x+P(u/x^p)F^N,\qquad
 h_y-h_x=P\bigl(L/(xy)^p\bigr)F^N .
\]
Modulo \(G\) the positive powers of the translation parameter vanish
because \(G\mid F\). The constant terms survive by the chosen
evaluation. Thus the coefficients used in \namedref{Remark}{rem:smaller-M}
are \(h_y,h_x\) multiplied by powers of \(y,x\), which preserve
their fibre degrees. Setting \(m=\max(\deg_L h_y,\deg_L h_x)\),
that remark gives
\begin{equation}\label{eq:rigidity-resultant}
                tA_G\le pnD+pm(d-2pn).
\end{equation}
For \(p=2\) one has \((d,n,A_G)=(4,1,5)\), so the inequality would
give \(5t\le2D\), contrary to \(t/D=5/12\). For \(p=11\) one has
\((d,n,A_G)=(110,5,135)\), giving \(135t\le55D\), contrary to
\(t/D=9/22\).

In the remaining cases \(G=F\), so \(d=D_0\) and \(A_G=3t_0\).
Put \(\delta=d-2pn>0\), and let \(A=[L^n]F\), a binary form of
degree \(\delta\). The difference \(h_y-h_x\) has fibre degree
\(nN+\ell\). For each higher index \(j\) the coefficients agree in
the two charts, hence are polynomials since their possible
denominators are coprime. Their binary degree is \(D-2pj\), so they
vanish if this number is negative. It follows that
\[
       m\le\max\{\lfloor D/(2p)\rfloor,nN+\ell\}.
\]
At the index \(j=nN+\ell\) itself the difference of the coefficients
is \(c_\ell A^N/(xy)^{p\ell}\), with \(c_\ell\) the leading coefficient of
\(P\). Multiplication by \((xy)^{p\ell}\) makes both coefficients
polynomials. Indeed the first can have a pole only at \(y=0\),
the second only at \(x=0\), and their difference has become
polynomial. The first product is divisible by \(x^{p\ell}\), the
second by \(y^{p\ell}\). We have proved
\begin{equation}\label{eq:rigidity-ideal}
                        A^N\in(x^{p\ell},y^{p\ell}).
\end{equation}

Dividing \eqref{eq:rigidity-resultant} by \(p\delta N\) and using
\(D=dN\), \(t=t_0N\) gives
\[
 \frac mN\ge\frac{3t_0^2-pnd}{p\delta}>\frac d{2p},
\]
where the strict inequality is \(6t_0^2>d^2\). Thus \(m\le nN+\ell\).
The numeric lower bounds are
\[
\begin{array}{c|rrr|cc}
 p&d&n&\delta&m/N\ \text{at least}&\ell/N\ \text{at least}\\ \hline
 3&7&1&1&2&1\\
 5&12&1&2&3/2&1/2\\
 7&17&1&3&4/3&1/3\\
 13&159&6&3&7&1
\end{array}
\]
For \(p=3,5,13\) the degree \(\delta N\) of the nonzero form \(A^N\)
is strictly below \(p\ell\), contradicting \eqref{eq:rigidity-ideal}.
For \(p=7\), the certificate gives
\(A=x^3+5x^2y+2xy^2+6y^3\). Since \(N\le3\ell\), the ideal would
contain \(A^{3\ell}\). The coefficient of \(x^4y^5\) in \(A^3\)
modulo seven is
\[
       6\cdot1\cdot2\cdot6+3\cdot5^2\cdot6+
       3\cdot5\cdot2^2\equiv1\pmod7 .
\]
As \(\ell\) is a power of seven, \(A^{3\ell}=(A^3)^\ell\) contains the
term \(x^{4\ell}y^{5\ell}\), impossible in \((x^{7\ell},y^{7\ell})\).
This excludes every non-invariant extremizer. The invariant
classification now proves the assertion, with descent of the scalar
as in \namedref{Theorem}{thm:orbit-rigidity}.
\end{proof}

\subsection{Comparing the three optimization problems}
Let \(\mathcal D_p^{\rm full}\) be the closed detection region
defined as in \namedref{Section}{sec:polar-detection}, using all forms.
The current results give the following comparison. Intervals
indicate bounds for the supremum, without an assertion that its
upper endpoint is realized.
\[
 \begin{array}{c|ccc}
 p &\rho_2(p)&\sigma_{\rm full}(p)&\sigma_{\rm inv}(p)\\ \hline
 2&5/12&2/5&2/5\\
 3&3/7&2/5&7/18\\
 5&5/12&[11/27,7/17]&2/5\\
 7&7/17&[49/120,7/17]&17/42\\
 11&9/22&11/27&11/27\\
 13&65/159&[53/130,65/159]&53/130
 \end{array}
\]
The existence column is \namedref{Theorem}{thm:six-crossings}, and the
invariant column follows from \namedref{Theorem}{thm:invariant-detection}.
The middle column combines \namedref{Theorem}{thm:full-detection},
\namedref{Proposition}{prop:seven-full} and
Corollaries~\ref{cor:full-two} and~\ref{cor:full-eleven}.
At seven and thirteen a detecting pair cannot attain the upper
endpoint. Indeed by \namedref{Corollary}{cor:full-rigidity} the full space
at that endpoint, if nonzero, consists of multiples of a single
power of \(F_p\). This form has an ordinary zero by the root
argument of \namedref{Section}{sec:invariant-detection}. A sequence
of ratios approaching the endpoint is not excluded.

\begin{corollary}[The same limit for all three problems]\label{cor:joint}
The regions \(\mathcal D_p,\mathcal D_p^{\rm full},\mathcal C_p\)
converge in Hausdorff distance to \(K(1/\sqrt2)\). Both detection
suprema differ from \(1/\sqrt6\) in absolute value by at most
\(10^{1/3}p^{-4/3}/(4\sqrt6)\).
\end{corollary}
\begin{proof}
A detecting space is nonzero, and every invariant form belongs to
the full space. Consequently
\[
 K((2+1/p)^{-1/2})\subseteq\mathcal D_p\subseteq
 \mathcal D_p^{\rm full}\subseteq\mathcal C_p
 \subseteq K\left(\sqrt{(1+1/(2p))/2}\right)
\]
by Theorems~\ref{thm:polar-detection} and~\ref{thm:region}.
Both outer radii tend to \(1/\sqrt2\), and contraction of ball
points bounds the distances as in those theorems. Write
\(\gamma=1/\sqrt6\). Then
\[
 0\le\gamma-\sigma_{\rm inv}(p)
   =\frac{\gamma}{\rho_2(p)}(\rho_2(p)-\gamma)
   \le\rho_2(p)-\gamma .
\]
Since the full detection supremum lies between the other two,
\namedref{Theorem}{thm:diophantine-rate} proves the numerical assertion.
\end{proof}

\section{Exact jet valuations and finite power tests}
\label{sec:full-jets}
Use the notation of \namedref{Section}{sec:witt-power-jets} at length two.
The following calculation allows arbitrary exponents in both slots
of the selected direction. Fix an arbitrary polynomial \(H(X,Y)\)
in the four slots. Let \(T=(T_0,T_1)\) and
\(\Delta=(\delta_0,\delta_1)\) be independent Witt variables.
For \(\alpha=(\alpha_0,\alpha_1)\in\mathbb Z_{\ge0}^2\) put
\(r(\alpha)=\alpha_0+p\alpha_1\) and
\(\Delta^\alpha=\delta_0^{\alpha_0}\delta_1^{\alpha_1}\).
Define the polynomials \(H_\alpha\) and their coefficients by
\[
 H(T+\Delta,Y)=\sum_\alpha H_\alpha(T,Y)\Delta^\alpha,
 \qquad H_\alpha(T,Y)=\sum_{i,j} c_{\alpha,i,j}(Y)T_0^i T_1^j,
\]
using Witt addition. Let \(I_\alpha\) denote the pairs \((i,j)\)
with \(c_{\alpha,i,j}\ne0\). Use \(+\infty\) for the valuation and
order of zero and for the minimum of the empty set.

\begin{theorem}[Exact power substitution]\label{thm:exact-jets}
For every \(e\ge1\), let \(v_e(\alpha)\) be the exponent of \(g_0\)
in the coefficient of \(\Delta^\alpha\) in
\(H(G^e Z+\Delta,Y)\). Then
\[
 v_e(\alpha)=
 \begin{cases}
 e\,\ord_T H_\alpha,&p\mid e,\\
 \displaystyle\min_{(i,j)\in I_\alpha}
           \bigl(ei+p(e-1)j\bigr),&p\nmid e .
 \end{cases}
\]
For any real \(\varepsilon\ge0\), positive \(D\), and jet bound
\(R_0\ge0\), the following two conditions are equivalent.
\begin{enumerate}
\item For all \(e\ge1\) and all \(r(\alpha)\le R_0\),
\[
       v_e(\alpha)\ge \left((e-1)/2-2e\varepsilon\right)D.
\]
\item For all \(r(\alpha)\le R_0\),
\(\ord_T H_\alpha\ge(1/2-2\varepsilon)D\).
\end{enumerate}
\end{theorem}
\begin{proof}
The coefficient in question is \(H_\alpha(G^eZ,Y)\).
For \(p\mid e\), the formulas for the first two slots in the proof
of \namedref{Theorem}{thm:witt-power-jets} give
\(T_0=g_0^e z_0\) and \(T_1=g_0^{pe}z_1\).
The terms have distinct monomials \(z_0^i z_1^j\). Their least
\(g_0\)-exponent is exactly \(e\min(i+pj)\) over \(I_\alpha\).
For \(p\nmid e\), the least \(g_0\)-power in \(T_0^i T_1^j\)
is \(ei+p(e-1)j\), with coefficient
\(e^j z_0^{i+pj}g_1^j\), since choosing even one copy of
\(g_0^{pe}z_1\) in \(T_1^j\) raises the exponent by at least \(p\).
The pairs \((i+pj,j)\) are distinct, so even the terms with equal
least exponent cannot cancel. This proves both formulas.

For necessity divide the first requirement by \(e\) and let \(e\)
tend to infinity through multiples of \(p\). For sufficiency ignore
zero coefficients and use \(v_e(\alpha)\ge(e-1)\ord_T H_\alpha\).
The difference between \((e-1)(1/2-2\varepsilon)\) and
\((e-1)/2-2e\varepsilon\) is \(2\varepsilon\ge0\).
\end{proof}

\begin{corollary}\label{cor:jet-gap}
At length two, an order of at least \((1/2-\varepsilon)D\) in a
given direction implies the first requirement of
\namedref{Theorem}{thm:exact-jets} for \(R_0\le\varepsilon D\).
Conversely, even just the weight-zero jet requirement for all \(e\)
in three transverse directions forces
\[
 \varepsilon\ge\tfrac12(1/2-\rho_2(p))\ge1/28
\]
for every nonzero polynomial of weight at most \(D\).
If the space of such polynomials detects every ordinary target
in normalized coordinates, then
\(\varepsilon\ge\tfrac12(1/2-\sigma_{\rm full}(p))\),
which gives \(\varepsilon\ge1/20\) at \(p=3\).
\end{corollary}
\begin{proof}
Every monomial of selected weight \(b\) acquires under \(T+\Delta\)
only terms of joint weight \(b\) in \(T,\Delta\) by homogeneity of
Witt addition. Therefore
\(\ord_T H_\alpha\ge\ord_X H-r(\alpha)\).
The stated bound implies the second condition of
\namedref{Theorem}{thm:exact-jets}. Conversely \(H_{(0,0)}=H\).
The same theorem forces all three orders to be at least
\((1/2-2\varepsilon)D\). Normalize by \namedref{Lemma}{lem:directions}.
The case of a nonpositive threshold is immediate. Otherwise every
nonzero homogeneous component has the same order bounds, as in
\namedref{Corollary}{cor:global-gap}. This gives the bound with \(\rho_2\).
For detection, at any point some homogeneous component of weight
\(d\le D\) is nonzero there. For integral \(D\), multiply it by
\(x^{D-d}\) to obtain a form of weight \(D\), keeping the same
order bounds and nonvanishing. For nonintegral \(D\), use
\(\lfloor D\rfloor\) as the common weight instead, which only
increases the resulting ratio. This proves the detection assertion.
\end{proof}

The exponent in \namedref{Theorem}{thm:exact-jets} is the numerical
requirement of \cite[Proposition~3.1(ii)]{OpenAI}. The comparison
here holds at length two. That proposition allows the length to
grow with the requested accuracy and includes further hypotheses
on the targets. Our universal detection requirement quantifies over
every ordinary geometric point without any additional exceptional set.

\subsection{A finite test for all exponents at arbitrary length}
\label{sec:finite-jets}

We now let \(s\ge2\) be arbitrary. Use the same expansion
\(H(T+\Delta,Y)=\sum_\alpha H_\alpha(T,Y)\Delta^\alpha\),
where \(\alpha\) has \(s\) entries and
\(r(\alpha)=\sum_{i=0}^{s-1}p^i\alpha_i\). Denote by
\(H_{\alpha,b}\) the homogeneous component of \(T\)-weight \(b\)
in \(H_\alpha\). For each nonzero component set
\[
     V_e(\alpha,b)=v_{g_0}\bigl(H_{\alpha,b}(G^eZ,Y)\bigr)
                      \qquad (e\ge0).
\]
In particular \(V_0(\alpha,b)=0\). The variables \(G,Z,Y\) are
independent. For any \(e\), specializing \(G\) to the Witt unit
recovers \(H_{\alpha,b}(Z,Y)\), so every displayed valuation is finite.

\begin{proposition}[Periodicity after subtracting the weight]
\label{prop:finite-jets}
Let \(Q=p^{s-1}\). For every nonzero component and every \(e\ge0\),
\[
         V_{e+Q}(\alpha,b)=V_e(\alpha,b)+Qb .
\]
Fix real numbers \(c\) and \(B\ge0\). Then the requirements
\[
 v_{g_0}\bigl(H_\alpha(G^e Z,Y)\bigr)\ge ec-B
       \quad(e\ge1,\ r(\alpha)\le R_0)
\]
are equivalent to the following finite conditions.
\begin{enumerate}
\item Every nonzero component in the indicated jets has \(b\ge c\).
\item The displayed inequalities hold for \(1\le e<Q\).
\end{enumerate}
\end{proposition}
\begin{proof}
For a scalar \(a\) write \([a]=(a,0,\ldots,0)\).
Multiplication by \([a]\) scales slot \(i\) by \(a^{p^i}\), since
these proposed slots multiply the \(i\)-th ghost coordinate by
\(a^{p^i}\). One checks the ghost identity over the integral
polynomial ring, where equality of ghosts implies equality of slots
by induction, and reduces to characteristic \(p\).

For completeness we recall the nilpotence used in
\cite[Section~2 and Lemma~3.3, p.~15]{OpenAI}. In the Witt ring over a
characteristic-\(p\) algebra let \(I\) be the ideal of vectors of
base slot zero. Two vectors zero in their first \(i\) and \(j\)
slots, respectively, have product zero in their first
\(\min(i+j,s)\) slots. Indeed set these input slots to zero over
the integral polynomial ring. All ghost products are divisible by
\(p^{i+j}\). For \(n<i+j\) the \(n\)-th product slot \(a_n\) is
divisible by \(p^{i+j-n}\). To see this inductively, each earlier
term \(p^h a_h^{p^{n-h}}\) of its ghost polynomial is divisible by
\(p^{h+(i+j-h)p^{n-h}}\), hence by \(p^{i+j}\). Subtract the earlier
terms and divide by \(p^n\). This proves the slot assertion after
reduction and gives \(I^s=0\). Also the Witt integer \(p\) lies
in \(I\) since its base is zero.

Write \(G=[g_0]+N\), with \(N\in I\). In the binomial expansion
of \(G^Q\) every term with \(j\ge1\) copies of \(N\) vanishes.
In fact \(j\binom Qj=Q\binom{Q-1}{j-1}\) implies
\(v_p(\binom Qj)\ge s-1-v_p(j)\), where \(v_p\) denotes the
ordinary integer valuation. The term lies in
\(I^{j+s-1-v_p(j)}\subseteq I^s\) since \(j-v_p(j)\ge1\).
Consequently \(G^Q=[g_0]^Q\), and the Teichm\"uller scaling rule
gives
\[
 H_{\alpha,b}(G^{e+Q}Z,Y)
   =H_{\alpha,b}([g_0]^Q(G^e Z),Y)
   =g_0^{Qb} H_{\alpha,b}(G^eZ,Y).
\]
The last equality holds term by term since the sum of the slot
weights of each \(T\)-monomial is \(b\). Taking \(g_0\)-valuations
proves the recurrence.

For fixed \(G\) the substitution \(Z\mapsto G^eZ\) preserves slot
weight in \(Z\) by the separate homogeneity of Witt multiplication.
Hence the different components have distinct \(Z\)-weights, even
after extracting a coefficient in \(g_0\). In particular the
valuation of their sum is the minimum of their valuations.
At \(e=kQ\) the recurrence gives \(V_e(\alpha,b)=kQb\).
Letting \(k\to\infty\) proves necessity of the first condition,
and the second is immediate. Conversely write \(e=kQ+h\) with
\(0\le h<Q\). For \(h=0\) the bound follows from \(b\ge c\)
and \(B\ge0\). Otherwise the second condition gives
\[
    V_e(\alpha,b)=V_h(\alpha,b)+kQb\ge hc-B+kQc=ec-B.
\]
Taking the minimum proves sufficiency.
\end{proof}

\begin{corollary}\label{cor:finite-jets-short}
Suppose \(0\le\theta<\varepsilon<1/4\),
\(\ord_X H\ge(1/2-\varepsilon)D\) and \(D>0\).
For \(r(\alpha)\le\theta D\), the divisibilities in
\cite[Proposition~3.1(ii)]{OpenAI} with this jet cutoff need only
be checked at the positive integers \(e\) satisfying both
\[
 e<Q,\qquad
 e(\varepsilon-\theta)<
         (s-1)(1/2-\varepsilon-\theta)-1/2.
\]
\end{corollary}
\begin{proof}
Take \(c=(1/2-2\varepsilon)D\), \(B=D/2\) and
\(R_0=\theta D\) in \namedref{Proposition}{prop:finite-jets}.
By joint homogeneity of Witt addition each nonzero component has
\(b\ge (1/2-\varepsilon-\theta)D\ge c\).
In the expansion of \(G^e=([g_0]+N)^e\) the terms with at least
\(s\) copies of \(N\) vanish, so every remaining term has a
common Witt factor \([g_0]^{\max(0,e-s+1)}\). Scaling yields
\[
 V_e(\alpha,b)\ge (e-s+1)b
 \quad\text{and hence}\quad
 V_e(\alpha,b)\ge(e-s+1)(1/2-\varepsilon-\theta)D,
\]
where for \(e<s-1\) both bounds follow from nonnegativity.
To compare with \(ec-B\), subtract it and divide by \(D>0\).
The difference after division is
\[
 (e-s+1)(1/2-\varepsilon-\theta)-e(1/2-2\varepsilon)+1/2
 =e(\varepsilon-\theta)-(s-1)(1/2-\varepsilon-\theta)+1/2 .
\]
This is nonnegative precisely when the strict inequality in the
statement fails. The recurrence covers all exponents \(e\ge Q\).
\end{proof}

The large-exponent step in the proof of
\cite[Proposition~3.1]{OpenAI} uses a bound on the total weight in
the positive slots for \(p\mid e\). The finite test above applies
to all primes and all exponents. At length two its short list is empty.
Already at length three the directional condition in one chart alone
need not suffice. Indeed take \(H(X,Y)=X_2\), where the subscript
denotes slot two of the selected direction, and take \(D=2p^2\).
The order is \(D/2\). Specialize \(G=(0,a,0)\) and \(Z=1\).
Over the integer polynomial ring the first three slots of \(G^2\)
are \(0,pa^2,(1-p^{p-1})a^{2p}\), as follows by squaring the three
ghost coordinates \(0,pa,pa^p\) and solving successively. Thus
\(H(G^2 Z,Y)\) is nonzero at \(g_0=0\) in characteristic \(p\).
The weight-zero jet at \(e=2\) violates the required positive
exponent when \(\varepsilon<1/8\). This example tests only one
direction and asserts no simultaneous orders in the other charts.

\section{A uniform obstruction at every fixed Witt length}
\label{sec:fixedlength}

Here we allow all orders and all positive weights. The upper bound
comes from interpolation between two Witt points. It applies even
when the only requirements are the three directional conditions.
For an integer \(s\ge1\) define
\[
 \eta_s(p)=\max\left\{p^{1-s},\,
             2^{1-s}-\frac{1-2^{1-s}}{p}\right\}.
\]
This number lies in \((0,1]\).

\begin{theorem}[Fixed length]\label{thm:fixed-length}
Over any field of characteristic \(p\), let \(F\ne0\) be homogeneous
of weight \(D>0\) in two Witt vectors of length \(s\). Write \(a,b,c\)
for lower bounds on its respective orders in \(X,Y,X+Y\). Then
\[
              a+b\le (2-\eta_s(p))(D-c)
\]
and both cyclic permutations hold. In particular, if all three orders
are at least \(t\), then
\[
 \frac{t}{D}\le\frac{2-\eta_s(p)}{4-\eta_s(p)}<\frac12 .
\]
At fixed \(s\) the upper limit of the attainable ratios as
\(p\to\infty\) is at most \((2^s-1)/(2^{s+1}-1)\).
\end{theorem}

\subsection{The two-point reduction}
For a Witt point \(A\), the weighted order of a polynomial \(H\) at
\(A\) means the least weight in the increment \(Z\) of \(H(A+Z)\).
We shall prove that for \(H\) of weighted degree at most \(d\) in one
Witt vector, nonzero and of orders at least \(a,b\) at \(0,1\),
respectively, one has
\begin{equation}\label{eq:two-points}
                a+b\le (2-\eta_s(p))d.
\end{equation}
The point \(1\) here is the Witt multiplicative identity
\((1,0,\ldots,0)\).

To deduce \namedref{Theorem}{thm:fixed-length}, take an independent generic
Witt vector \(S\) and work over the field of rational functions in its
slots. In particular \(S\) is a unit. Set
\[
             H(Z)=F(SZ,S(1-Z)).
\]
The change from \((X,Y)\) to \((X,S=X+Y)\) is invertible and scalar
multiplication by \(S\) is invertible over this field. Hence \(H\ne0\).
In the chart \((X,S)\) every monomial has \(S\)-weight at least \(c\)
and total weight \(D\). The weighted degree in \(Z\) is therefore at
most \(D-c\). At \(Z=0\), the first argument has in slot \(j\)
a homogeneous polynomial of weight \(p^j\) in the increment, so the
order is at least \(a\). At \(Z=1\) use the second argument
\(-S(Z-1)\) to get order at least \(b\). This proves the first
inequality from \eqref{eq:two-points}. For cyclic permutations use
the pair of inputs \(Y,-S\) or \(-S,X\), whose sums are \(-X\)
and \(-Y\), respectively. Negation is an invertible homogeneous
Witt change and a change of complement preserves directional order.
Solving \(2t\le(2-\eta_s(p))(D-t)\) proves the ratio bound.
Taking the limit of its right side proves the last assertion.

\subsection{A differential that cannot vanish}
Use the variable \(r\) on the rational line. For coordinates
\(Q_0,\ldots,Q_i\) in a rational function field \(K(r)\) over a
coefficient field \(K\) of characteristic \(p\), put
\[
       \omega_i(Q)=\sum_{j=0}^i Q_j^{p^{i-j}-1}\,dQ_j,
\]
where \(d\) differentiates with respect to \(r\) and the final summand
is \(dQ_i\). The following calculation uses the Cartier operator
\cite[pp.~426--428]{WittCartier}. We include its elementary rational-function
verification to allow arbitrary coefficient fields.

\begin{lemma}\label{lem:witt-differential}
The form \(\omega_i\) is additive for Witt addition. If \(Q_0=r\),
then \(\omega_i(Q)\ne0\) for every \(i\).
\end{lemma}
\begin{proof}
Over the universal integral polynomial ring, differentiating the
\(i\)th ghost polynomial gives \(p^i\omega_i\). Differentiate the
ghost identity for addition, cancel \(p^i\) over the integers and
then reduce modulo \(p\). This proves additivity.

Extend \(K\) to its algebraic closure. On formal Laurent differentials
at \(0\) define
\[
   C\left(\sum_j c_jr^j\,dr\right)=
          \sum_{n} c_{pn+p-1}^{1/p}r^n\,dr .
\]
For \(f=\sum_j a_j r^j\), the coefficient selected in \(df\)
is \((pn+p)a_{pn+p}=0\). Thus \(C(df)=0\). If
\(\omega=\sum_j c_j r^j\,dr\), the coefficient of \(r^n\,dr\)
in \(C(f^p\omega)\) is
\[
 \left(\sum_j a_j^p c_{p(n-j)+p-1}\right)^{1/p}
   =\sum_j a_j c_{p(n-j)+p-1}^{1/p}.
\]
These sums are finite for each \(n\) because both Laurent expansions
are bounded below. This proves \(C(f^p\omega)=f C(\omega)\). For a nonzero rational function
\(f\), factorization reduces \(C(df/f)=df/f\) to the forms
\(dr/(r-\alpha)\) with integer multiplicities. For \(\alpha=0\)
the exponent is \(-1\). For \(\alpha\ne0\) use
\(1/(r-\alpha)=-\sum_{j\ge0}r^j/\alpha^{j+1}\) in the formula
for \(C\). Both cases give the stated identity.
For \(j<i\) with \(Q_j\ne0\), write its summand as
\((Q_j^{p^{i-1-j}})^p\,dQ_j/Q_j\). Hence
\(C(\omega_i)=\omega_{i-1}\) for \(i\ge1\), with zero summands
omitted. Iteration yields \(\omega_0=dr\ne0\).
\end{proof}

\subsection{Interpolating the Witt coordinates}
Put \(P_j=p^j\). We construct rational functions
\(Q_0=r,Q_1,\ldots,Q_{s-1}\) in \(r\) with additional independent
parameters. We require
\begin{equation}\label{eq:contacts}
   \operatorname{ord}_{r=0} Q_j\ge P_j,\qquad
   \operatorname{ord}_{r=1} (Q-1)_j\ge P_j ,
\end{equation}
where \(Q-1\) denotes Witt subtraction and these are ordinary orders
of rational functions. In the construction, all denominators are
units at \(0,1\).

Set \(A_0=1,n_0=0\). For \(i\ge1\) we choose an integer \(m_i\ge0\)
and polynomials \(M_i,N_i\) in \(r\), with
\begin{equation}\label{eq:denom-rec}
 A_i=A_{i-1}^p M_i,\quad n_i=pn_{i-1}+m_i,\quad
 Q_i=\frac{r^{P_i}N_i}{A_i},\quad
 \deg M_i\le m_i,\quad \deg N_i\le n_i .
\end{equation}
In particular \(\deg A_i\le n_i\).
All choices use only parameters introduced up to step \(i\).
At that step \(Q_i\) will vary nontrivially in a fresh parameter,
so the \(Q_j\) will be algebraically independent over the initial
field. Indeed, a nonconstant rational function of a new indeterminate
is transcendental over the previous field, which includes \(r\)
and every earlier parameter.

We describe the interpolation required at an individual step.
Write \(P=P_i\), \(l=pn_{i-1}\), \(h=r-1\).
Given the earlier slots, Witt subtraction has the triangular form
\((Q-1)_i=Q_i-B\), with \(B\) a rational function determined by
those slots, regular at \(0,1\). Write \(J\) for the polynomial
remainder of \(A_{i-1}^p B/r^P\) modulo \(h^P\). This is well
defined since the rational function is regular at \(1\). The
conditions on a pair \((N,M)\) giving slot \(i\) are
\begin{equation}\label{eq:pade-pair}
  N\equiv JM\pmod{h^P},\quad \deg N\le l+m,\quad \deg M\le m,
  \quad M(0)M(1)\ne0.
\end{equation}
Indeed this congruence gives the second condition
of \eqref{eq:contacts} after division by \(A_{i-1}^pM\),
and the first follows from the factor \(r^P\).

\subsection{A construction for every characteristic}
Take \(m_i=p-1\), so that \(n_i=P_i-1\) by induction. With an
independent parameter \(\lambda_i\), let
\[
 M_i=(1-\lambda_i r)^{p-1},\qquad
 N_i= JM_i\bmod h^P ,
\]
where the remainder has degree less than \(P\). The degree condition
holds since \(l+m_i=P-1\). The values of \(M_i\) at \(0,1\) are
nonzero in the parameter field.

We verify that \(Q_i\) depends on \(\lambda_i\). The specialization
\(\lambda_1=\cdots=\lambda_i=0\) is regular at every step, since all
denominators at the interpolation point \(1\) then take value \(1\).
At this specialization \(Q_j\) is a polynomial of degree at most
\(2P_j-1\) for \(0\le j\le i\). In the coefficient of \(dr\) in
\(\omega_i\), the \(j\)th summand consequently has degree at most
\[
               (2P_j-1)p^{i-j}-1=2P-p^{i-j}-1 .
\]
A zero summand is allowed, with degree \(-\infty\).
At \(0\) the order of the coefficient is at least \(P-1\), since
each factor \(Q_j\) has order at least \(P_j\) and differentiation
reduces order by at most one. At \(1\) the same argument applies to
\(Q-1\), which has the same differential by additivity. By
\namedref{Lemma}{lem:witt-differential}, the coefficient is nonzero, so its
degree is at least \(2P-2\). Every summand with \(j<i\) has smaller
degree. Thus \(dQ_i/dr\) has degree \(2P-2\) and \(Q_i\) has degree
exactly \(2P-1\).

Now leave only \(\lambda_i\) free. The numerator of \(Q_i\) has
degree at most \(2P-1\) and the denominator has degree \(p-1\).
The pole order at infinity is at most \(2P-p\), strictly smaller
than the value \(2P-1\) at \(\lambda_i=0\). This proves variation
already after specialization of all earlier parameters. Any identity
asserting independence of \(\lambda_i\) before that specialization
would survive it, by comparison with the regular value at
\(\lambda_i=0\). Hence this construction gives algebraically
independent coordinates and
\begin{equation}\label{eq:first-deficit}
             1-n_{s-1}/P_{s-1}=p^{1-s}.
\end{equation}

\subsection{A second construction by rational interpolation}
We now use a Pad\'e interpolation argument and bound the smallest
possible degree of a solution by a differential. We maintain
\(n_i\le P_i\), starting with \(n_0=0\). At a given step, use the
field \(K\) obtained by adjoining the previous parameters to the
initial coefficient field, and put \(g=P-l\ge0\). For an integer
\(m\ge0\) let \(V_m\) consist of pairs \((N,M)\in K[r]^2\) satisfying
the congruence and the two degree bounds of \eqref{eq:pade-pair}.
We omit the condition on the values of \(M\) for this vector space.
There are \(l+2m+2\) coefficients and at most \(P\) independent
linear equations. Hence
\[
           \dim_K V_m\ge 2m+2-g.
\]
Let \(\mu\) be the least \(m\ge0\) with \(V_m\ne0\), and put
\(\nu=g-\mu\). The dimension bound at \(m=\lfloor g/2\rfloor\)
gives \(\mu\le\lfloor g/2\rfloor\), so \(\nu\ge\mu\).

Choose \((N_0^*,M_0^*)\ne(0,0)\) in \(V_\mu\) with \(M_0^*\ne0\).
For \(g>0\) this is automatic since \(l+\mu<P\) and \(h^P\) cannot
divide a nonzero polynomial of smaller degree. For \(g=0\) we may
take \((J,1)\). We claim that the subspace of \(V_\nu\) proportional
over \(K(r)\) to this pair has dimension \(\nu-\mu+1\).
Divide the pair by its greatest common divisor to obtain a coprime
pair \((U,V)\). Every polynomial pair in its rational span equals
\(T(U,V)\) for a polynomial \(T\), as follows by applying a
B\'ezout relation for \(U,V\). The congruence requires exactly that
\(T\) be divisible by \(h^e\), where
\[
 e=\max\{0,P-\operatorname{ord}_{r=1}(U-JV)\}.
\]
Here \(e=0\) when \(U-JV=0\). The maximum of the two numbers
\(\deg(h^eU)-l\) and \(\deg(h^eV)\) equals \(\mu\). Indeed it is
nonnegative since \(V\ne0\), it is at most \(\mu\) by the choice
of the original pair, and any smaller value contradicts minimality.
Thus the remaining multiplier \(T/h^e\) can be an arbitrary polynomial
of degree at most \(\nu-\mu\), proving the claim.

Since \(\dim_K V_\nu\ge\nu-\mu+2\), choose a second pair
\((N_1^*,M_1^*)\in V_\nu\) outside this span. The determinant is
nonzero, is divisible by \(h^P\), and has degree at most
\(l+\mu+\nu=P\). It follows that
\[
      N_0^* M_1^*-N_1^* M_0^*=\xi_* h^P,\qquad
      \xi_*\in K^\times .
\]
At \(0\) this excludes simultaneous vanishing of \(M_0^*,M_1^*\).
At \(1\), write \(N_j^*=JM_j^*+h^P B_j^*\) for \(j=0,1\). Dividing
the identity by \(h^P\) gives
\(\xi_*=B_0^*M_1^*-B_1^*M_0^*\), excluding simultaneous vanishing
there as well. Take
\[
 m_i=\nu,\qquad (N_i,M_i)=(N_0^*,M_0^*)+
                           \lambda_i(N_1^*,M_1^*)
\]
with \(\lambda_i\) transcendental over \(K(r)\).
Then \(M_i(0)M_i(1)\ne0\), and \(N_i/M_i\) varies with
\(\lambda_i\) by the determinant identity. The construction
satisfies \eqref{eq:contacts} and \eqref{eq:denom-rec}, with
\(n_i=l+\nu=P-\mu\le P\).

\subsection{Degree of the minimal interpolation pair}
Let \(R_*=\sum_{1\le j<i}m_j\), so that \(R_*\le n_{i-1}\).
We prove
\begin{equation}\label{eq:mu-lower}
                   2\mu\ge P-l-R_*-1 .
\end{equation}
For \(l=P\) the right side is negative. Suppose \(l<P\), and take
the minimal pair \((N,M)=(N_0^*,M_0^*)\) above. Set
\(\beta_0=\operatorname{ord}_{r=0}M\), \(\beta_1=\operatorname{ord}_{r=1}M\).
Then \(\beta_0+\beta_1\le\mu<P\). The congruence forces \(h^{\beta_1}\mid N\).
Write \(M=r^{\beta_0} h^{\beta_1} M_{\rm red}\) and \(N=h^{\beta_1} N_{\rm red}\), and temporarily replace
the top slot by
\[
            Q_i^*=\frac{r^{P-\beta_0}N_{\rm red}}{A_{i-1}^pM_{\rm red}}.
\]
Keep \(Q_j^*=Q_j\) for \(j<i\). Since \(M_{\rm red}(0)M_{\rm red}(1)\ne0\), the
new top slot has order at least \(P-\beta_0\) at \(0\). At \(1\), the
difference \(Q_i^*-B\) has order at least \(P-\beta_1\), since in
\[
      Q_i^*-B=\frac{r^P N-A_{i-1}^p BM}{A_{i-1}^pM}
\]
the numerator has order at least \(P\) and the denominator has order
\(\beta_1\). Additivity and the earlier contacts now give lower bounds
\(P-\beta_0-1\) and \(P-\beta_1-1\) on the respective orders of the coefficient
of \(dr\) in \(\omega_i(Q^*)\) at \(0,1\).

We clear denominators in this coefficient with
\[
             E=A_{i-1}^p(M_{\rm red})^2\prod_{1\le j<i}M_j .
\]
We check that the resulting polynomial has degree at most
\begin{equation}\label{eq:omega-degree}
                  P-1+l+2(\mu-\beta_0-\beta_1)+R_*.
\end{equation}
For the top term, the derivative of \(A_{i-1}^p\) vanishes.
Consequently the denominator of \(dQ_i^*/dr\) divides
\(A_{i-1}^p(M_{\rm red})^2\). With this denominator the numerator degree
is bounded by
\[
      (P-\beta_0+l+\mu-\beta_1)+(\mu-\beta_0-\beta_1)-1,
\]
using \(\deg N_{\rm red}\le l+\mu-\beta_1\), \(\deg M_{\rm red}\le\mu-\beta_0-\beta_1\). The remaining
product adds at most \(R_*\). For \(1\le j<i\), let \(q=p^{i-j}\).
The term \(Q_j^{q-1}dQ_j/dr\) has denominator dividing \(A_j^qM_j\).
Indeed the derivative acts on \(r^{P_j}N_j\) and \(M_j\), while
\(A_{j-1}^p\) has zero derivative. Its numerator with this denominator
has degree at most
\[
                q(P_j+n_j)+m_j-1=P-1+qn_j+m_j.
\]
By \eqref{eq:denom-rec},
\[
       A_{i-1}^p=A_j^q \prod_{j<k<i}M_k^{p^{i-k}},\qquad
       l=qn_j+\sum_{j<k<i}p^{i-k}m_k .
\]
Thus \(E/(A_j^qM_j)\) is a polynomial of degree at most
\(l-qn_j+2(\mu-\beta_0-\beta_1)+R_*-m_j\). Adding these two bounds gives
\eqref{eq:omega-degree}. The remaining term is \(r^{P-1}E\)
after multiplication, and satisfies the same bound directly.

\namedref{Lemma}{lem:witt-differential} ensures that the resulting polynomial
is nonzero, and \(E\) is a unit at both endpoints. Its two orders
therefore give
\[
        2P-\beta_0-\beta_1-2\le P-1+l+2(\mu-\beta_0-\beta_1)+R_*.
\]
Rearranging yields \(2\mu\ge P-l-R_*-1+\beta_0+\beta_1\), which proves
\eqref{eq:mu-lower}. Put \(\Delta_i=1-n_i/P_i\). If \(l<P\),
then \(R_*+1\le n_{i-1}+1\le P_{i-1}\), so
\[
 \Delta_i=\frac{\mu}{P}\ge
           \frac{\Delta_{i-1}}2-\frac{1}{2p}.
\]
When \(l=P\) the inequality follows from \(\Delta_{i-1}=0\).
Starting from \(\Delta_0=1\), substitution of the previous bound
at each step gives, for \(i\ge1\),
\[
 \Delta_i\ge2^{-i}-\frac{1}{2p}\sum_{j=0}^{i-1}2^{-j}
             =2^{-i}-\frac{1-2^{-i}}p .
\]
In particular
\begin{equation}\label{eq:second-deficit}
     1-n_{s-1}/P_{s-1}\ge 2^{1-s}-(1-2^{1-s})/p .
\end{equation}

\subsection{Counting zeros on the interpolating curves}
For either construction the rational function \(H(Q)\) is nonzero
by algebraic independence. The contacts \eqref{eq:contacts} show
that its orders at \(0,1\) are at least \(a,b\). Indeed in the
expansion at each point, every monomial of increment weight \(u\)
has order at least \(u\). A common denominator is
\[
             L_d=\prod_{j=1}^{s-1}M_j^{\lfloor d/P_j\rfloor}.
\]
To see this, a monomial with exponents \(e_k\) and weight
\(\sum_k P_ke_k\le d\) uses the exponent
\(u_j=\sum_{k\ge j}p^{k-j} e_k\le\lfloor d/P_j\rfloor\)
of \(M_j\) in its denominator. Once multiplied by \(L_d\), its degree
is bounded by
\[
 \begin{aligned}
    \sum_{k=0}^{s-1}(P_k+n_k)e_k
       +\sum_{j=1}^{s-1}m_j(\lfloor d/P_j\rfloor-u_j)
     &=\sum_{k=0}^{s-1}P_ke_k+
                     \sum_{j=1}^{s-1}m_j\lfloor d/P_j\rfloor\\
     &\le d\left(1+\frac{n_{s-1}}{P_{s-1}}\right).
 \end{aligned}
\]
The equality uses \(n_k=\sum_{1\le j\le k}p^{k-j}m_j\).
The polynomial \(L_dH(Q)\) has the same orders at \(0,1\) as
\(H(Q)\). Counting these zeros bounds \(a+b\) by the last display.
Use \eqref{eq:first-deficit} and \eqref{eq:second-deficit} separately
and take the smaller bound to obtain \eqref{eq:two-points}.
For \(s=1\) both constructions reduce to \(Q_0=r\), with empty
products equal to \(1\). This completes the proof of
\namedref{Theorem}{thm:fixed-length}.\qed

For clarity, the strict gap can be made independent of the prime.
If \(s\ge2\) and \(p\ge2^s\), then \(\eta_s(p)\ge2^{-s}\).
For \(p<2^s\) the term \(p^{1-s}\) gives
\(\eta_s(p)\ge 2^{-s(s-1)}\). Since
\[
   \frac12-\frac{2-\eta_s(p)}{4-\eta_s(p)}
         =\frac{\eta_s(p)}{2(4-\eta_s(p))},
\]
the gap at every fixed \(s\ge2\) is at least \(2^{-s(s-1)}/8\).

\section{Lower bounds as the length varies}
\label{sec:length-lower}
For any \(s\) put
\[
 \rho_s(p)=\sup\{t/D:D\ge1,\ t\ge1,\ E_{s,k}(D,t)\ne0\}.
\]
This agrees with the definition at length two. The ratios are
nondecreasing in \(s\) since truncation preserves the order tests on
the earlier slots. The ordinary calculation gives \(\rho_1(p)=1/3\).

We adapt the dimension count on a simplex used for directional
constraints in \cite[Lemma~3.2, p.~13]{OpenAI}. Here we keep only the
directional constraints, take homogeneous pieces, and replace the
two last slots by one determinant. This gives an explicit integral
for every length. We also allow more than three coordinate systems.

\subsection{Replacing the last two slots by one coordinate}

For \(s\ge2\) put \(m=s-1\), \(P=p^m\) and
\[
 \mathcal{T}_s=Y_0^P X_m-X_0^P Y_m,\qquad
 \mathcal R_s=k[X_j,Y_j\ (0\le j<m),\mathcal{T}_s].
\]
The generators are algebraically independent by comparison of the
top powers of \(X_m\). The last generator has total weight \(2P\)
and weight \(P\) in each input.
\begin{lemma}\label{lem:last-ring}
Every invertible linear Witt change of the two variables preserves
\(\mathcal R_s\). In each changed chart the monomials in its displayed
generators, written in that chart, form a basis with the same ordered
list of weights in the first variable, counted with multiplicities.
\end{lemma}
\begin{proof}
Let \(B\) be the matrix of first slots of the four coefficients of
the change. The first slots transform by \(B\). In the last slots
the change is multiplication by the entrywise \(P\)th power of
\(B\), followed by addition of two polynomials in earlier slots.
For addition this follows from the triangular ghost equations.
For multiplication by a fixed Witt vector \(a\), the coefficient
of \(X_m\) in slot \(m\) before reduction is \(\mathsf w_m(a)\), since
the earlier product slots are independent of \(X_m\) and the ghost
equation divides the coefficient \(p^m \mathsf w_m(a)\) by \(p^m\).
Its reduction is \(a_0^P\). Taking the determinant with the
\(P\)th powers of the new first slots now sends \(\mathcal{T}_s\)
to \((\det B)^P\mathcal{T}_s\) plus an earlier-slot polynomial.
The inverse change has the same property. The claimed basis in
each weight follows by applying the automorphism to the original
basis. Components of different first weights are independent, since
the generators in each chart are separately homogeneous in the two
vectors and no nonzero linear combination of basis monomials vanishes.
\end{proof}

For \(0\le q\le1\) set
\[
 \mathcal B_m(q)=\frac{(2m)!}{((m-1)!)^2}
 \iint_{\substack{a,h\ge0,\ a+h\le1\\a+h/2<q}}
        a^{m-1}(1-a-h)^{m-1}\,da\,dh .
\]
Let \(\kappa>0\) be the unique number satisfying
\[
   \int_{-\kappa}^{\kappa} e^{-4u^2}\,du
       =\frac13\int_{\mathbb R}e^{-4u^2}\,du .
\]
Existence and uniqueness follow by continuity and strict increase
of the left side from zero to the full integral.

\begin{theorem}[Any finite list of directions]\label{thm:length-lower}
Fix \(s=m+1\ge2\), and finitely many invertible linear Witt coordinate
systems indexed by \(i\). If real numbers \(q_i\in[0,1]\) satisfy
\(\sum_i\mathcal B_m(q_i)<1\), then at every sufficiently large
weight \(D\) there is a nonzero homogeneous polynomial with order
at least \(\lceil Dq_i\rceil\) in the first variable of each system.
The weight threshold may depend on \(p\). For three directions let
\(b_s\) be the unique root of \(\mathcal B_{s-1}(b_s)=1/3\). Then
\[
 \rho_s(p)\ge b_s>
       \frac12-\frac{\kappa}{\sqrt{s-1}},\qquad
 \lim_{s\to\infty}\sqrt{s-1}\,(1/2-b_s)=\kappa.
\]
In particular \(\rho_s(p)\to1/2\) uniformly in \(p\).
\end{theorem}
\begin{proof}
In a given chart take all monomials in the generators of
\(\mathcal R_s\) of total weight \(D\). Multiply each exponent by
its generator weight and divide by \(D\). These numbers are
nonnegative with sum one. Deleting the coordinate for \(Y_0\)
leaves the rectangular lattice of mesh sizes \(w/D\) for the
remaining generator weights \(w\), restricted to the standard
\(2m\)-simplex. Indeed the omitted exponent is the unique
nonnegative integer remaining since \(Y_0\) has weight one.
For fixed \(p,s\) the largest mesh size tends to zero. The cell volume is the product of the \(2m\) mesh sizes. Multiplying
point counts by this volume gives Riemann sums for the simplex
and for its intersection with any half-space. Indeed only cells
meeting a boundary hyperplane can give an error. For each such
hyperplane their union lies in a slab of thickness at most twice
the cell diameter inside a fixed bounded box. Integrating in a
coordinate with nonzero normal component bounds its volume by a
constant times that thickness. There are finitely many faces.

Let \(a\) be the sum contributed by the \(m\) earlier first-vector
slots, and \(h\) the coordinate of \(\mathcal{T}_s\). The remaining
\(m\) coordinates sum to \(1-a-h\). The normalized order is
\(a+h/2\). For fixed \(a,h\), omit one coordinate in each group
of \(m\). This affine substitution has absolute determinant one,
since \(a\) replaces the omitted first-group coordinate with
coefficient one. The fibre volume is
\[
 \frac{a^{m-1}}{(m-1)!}\frac{(1-a-h)^{m-1}}{(m-1)!}.
\]
Here the volume of the nonnegative \(j\)-simplex with sum at most
\(u\) is \(u^j/j!\), by integrating the \((j-1)\)-dimensional
formula from \(0\) to \(u\), starting at volume one in dimension
zero. Dividing by the total volume \(1/(2m)!\) proves that the
fraction of forbidden monomials tends to \(\mathcal B_m(q_i)\).
The integer test that the order be smaller than \(\lceil Dq_i\rceil\)
is exactly the strict real inequality on the normalized order.

By \namedref{Lemma}{lem:last-ring}, in each chart killing these coefficients
imposes that many linear equations on the same homogeneous piece.
Their combined number is eventually less than its dimension, proving
the first assertion. Symmetry interchanges \(a\) and \(1-a-h\).
The distribution has no atoms because each level set has volume zero,
and it gives positive mass to every open interval in \((0,1)\).
Thus \(\mathcal B_m\) increases continuously from zero to one, with
value \(1/2\) at \(1/2\). Taking three equal \(q_i\uparrow b_s\)
gives the lower bound on the supremum.

We now determine the best constant for the deficit of this
volume threshold. We prove
\begin{equation}\label{eq:beta-optimal}
 0<\sqrt{s-1}\,(1/2-b_s)<\kappa,\qquad
 \lim_{s\to\infty}\sqrt{s-1}\,(1/2-b_s)=\kappa.
\end{equation}
These assertions concern the threshold from the dimension count.
They do not require that the count be sharp for the Witt problem.

Put \(Z=a+h/2-1/2\) and \(v=1-h\) in the simplex integral.
Then \(a=v/2+Z\), \(1-a-h=v/2-Z\), and the absolute Jacobian
is one. For \(Z=x\) we have \(2|x|\le v\le1\). Hence a density
of \(Z\), up to a positive normalizing factor, is
\[
 g_m(x)=\int_{2|x|}^1(v^2-4x^2)^{m-1}\,dv
          \quad (|x|<1/2),
\]
extended by zero elsewhere. Substituting
\(v^2=4x^2+(1-4x^2)u\) gives
\[
 g_m(x)=\frac{(1-4x^2)^m}{2} I_m(4x^2),\quad
 I_m(z)=\int_0^1 \frac{u^{m-1}}{\sqrt{u+z(1-u)}}\,du
           \quad (0\le z\le1).
\]
The integral decreases in \(z\) and satisfies
\(1/m\le I_m(z)\le I_m(0)=1/(m-1/2)\), by bounding the
denominator between \(\sqrt u\) and one.

For \(y\in\mathbb R\) put
\(q_m(y)=g_m(y/\sqrt m)/g_m(0)\) and \(q(y)=e^{-4y^2}\).
On \(0\le y<\sqrt m/2\), with \(z=4y^2/m\), their ratio is
\[
          \frac{q_m(y)}{q(y)}
        =\big((1-z)e^z\big)^m\frac{I_m(z)}{I_m(0)} .
\]
Both factors decrease, the first strictly for \(z>0\), since
\(\frac{d}{dz}((1-z)e^z)=-ze^z\). Beyond the support the ratio
is zero. In particular \(0\le q_m\le q\).

Let \(A_d=[-d,d]\) for \(d>0\). For \(y\in A_d\) and
\(w\notin A_d\) the ratio comparison gives
\(q_m(y)q(w)\ge q(y)q_m(w)\), with strict inequality on a set
of positive area, for instance near \(y=0\) and for
\(w>\max(d,\sqrt m/2)\). Integrating over both variables and
adding the common product of the integrals over \(A_d\) yields
\[
    \Pr(|\sqrt m Z|\le d)
      =\frac{\int_{A_d}q_m}{\int_{\mathbb R}q_m}
      >\frac{\int_{A_d}q}{\int_{\mathbb R}q}.
\]
At \(d=\kappa\) the right side equals \(1/3\). To identify the
corresponding radius on the left, take \(d_m=\sqrt m(1/2-b_s)\).
By symmetry and continuity,
\[
 \Pr(|\sqrt m Z|\le d_m)
  =1-2\Pr(Z<b_s-1/2)=1-2\mathcal B_m(b_s)=1/3 .
\]
The density is positive throughout the interior of its support,
so this radius is unique. This proves the strict
upper bound in \eqref{eq:beta-optimal}.

For fixed \(y\), the factor \((1-4y^2/m)^m\) tends to
\(e^{-4y^2}\). The bounds for \(I_m\) squeeze the ratio
\(I_m(4y^2/m)/I_m(0)\) between \(1-1/(2m)\) and one for all
large \(m\). Thus \(q_m(y)\to q(y)\). Dominated convergence
gives convergence of both integrals in the probability quotient
for each fixed \(d\). For any \(0<d<\kappa\), the limiting
probability is strictly less than \(1/3\), so eventually
\(\sqrt m(1/2-b_s)>d\). Letting \(d\uparrow\kappa\) proves
the limit. Finally \(b_s\le\rho_s(p)\le1/2\), where the last
inequality follows by adding the two input weights of any nonzero
monomial. The bounds are independent of \(p\), proving uniform
convergence.
\end{proof}

\begin{corollary}[An explicit sufficient weight]\label{cor:explicit-weight}
In \namedref{Theorem}{thm:length-lower} let \(r\) be the number of
coordinate systems and put
\[
 A=\sum_{j=0}^{m}p^j,\qquad W=2A-1,\qquad
 \varepsilon=1-\sum_{i=1}^r\mathcal B_m(q_i)>0 .
\]
Every positive integer \(D\) satisfying
\[
                   D>\frac{2m(W+rA)}{\varepsilon}
\]
admits the asserted nonzero form.
\end{corollary}
\begin{proof}
Work in unnormalized weight coordinates on the simplex of
\namedref{Theorem}{thm:length-lower}, omitting the exponent of \(Y_0\).
Write \(w_j\) for the total weights of the remaining \(2m\)
generators in a given chart and \(c_j\) for the contributions to
the first-vector weight of a single copy of each. Then
\(\sum_j w_j=W\) and \(\sum_j c_j=A\), since the last determinant
contributes \(2p^m\) to the first sum and \(p^m\) to the second.
For a point with exponent vector \((n_j)\), take its half-open cell
\(\prod_j [w_j n_j,w_j(n_j+1))\) of volume \(V=\prod_j w_j\).
The cells of the admissible lattice points with
\(\sum_j w_jn_j\le D\) cover the nonnegative simplex of coordinate
sum at most \(D\). Indeed rounding down coordinatewise to the
lattice can only decrease the sum. Thus if \(N\) denotes the
total number of weight-\(D\) monomials, then
\[
                        NV\ge D^{2m}/(2m)! .
\]

Let \(N_i\) count the forbidden lattice points for chart \(i\).
Each cell of such a point lies in the simplex of size \(D+W\).
Throughout that cell the linear function
\(\sum_j(c_j/w_j)x_j\) is less than \(Dq_i+A\). This follows
from \(\sum_j c_j n_j<Dq_i\) and the side lengths of the cell.
The cells are disjoint, so
\[
 N_i V\le\frac{(D+W)^{2m}}{(2m)!}
     \mathcal B_m\left(\min\left\{1,\frac{Dq_i+A}{D+W}\right\}\right).
\]
The density for \(a+h/2\) is bounded by \(2m\). Indeed on a
slice with fixed \(h\), the inequality
\(a(1-a-h)\le (1-h)^2/4\) gives the density bound
\[
 \frac{(2m)!}{((m-1)!)^2}\int_0^1\frac{(1-h)^{2m-2}}{4^{m-1}}\,dh
    =2m\,\frac{\binom{2m-2}{m-1}}{4^{m-1}}\le2m .
\]
The argument of \(\mathcal B_m\) above is at most \(q_i+A/D\).
Its value is therefore at most \(\mathcal B_m(q_i)+2mA/D\).
Summing, applying the assumed bound on \(D\), and using Bernoulli's
inequality gives
\[
 \frac{(2m)!V\sum_i N_i}{(D+W)^{2m}}
    \le 1-\varepsilon+\frac{2mrA}{D}
    <1-\frac{2mW}{D}
    \le \left(\frac{D}{D+W}\right)^{2m}
    \le \frac{(2m)!VN}{(D+W)^{2m}} .
\]
Consequently \(\sum_iN_i<N\). Killing all forbidden coefficients
leaves a nonzero solution, as claimed.
\end{proof}

\begin{corollary}[A growing number of directions]\label{cor:growing}
Let \(m=s-1\ge1\) and take any \(r\ge3\) invertible linear
Witt coordinate systems. Put
\[
       q_{m,r}=\frac{1-\sqrt{1-(2/r)^{1/m}}}{2}.
\]
For all sufficiently large \(D\) there is a nonzero form of
weight \(D\) with each prescribed directional order at least
\(\lceil D q_{m,r}\rceil\). In particular the guaranteed ratio
tends to \(1/2\) whenever \(\log r=o(m)\), uniformly in \(p\).

For a sequence \(r_m\ge3\), let \(u_m\) solve
\(\mathcal B_m(u_m)=1/r_m\). If
\(\log r_m/m\to\lambda\in[0,\infty)\), then
\[
     \lim_{m\to\infty}u_m=\frac{1-\sqrt{1-e^{-\lambda}}}{2}.
\]
This limit is for the threshold supplied by the dimension count.
\end{corollary}
\begin{proof}
Use the density \(g_m\) of the preceding proof. For
\(0<d<1/2\) and \(0<x<1/2-d\) we have
\[
 1-4(x+d)^2<(1-4x^2)(1-4d^2).
\]
Since \(I_m\) is decreasing, this gives
\(g_m(x+d)<(1-4d^2)^m g_m(x)\).
Integrating in \(x\) and using symmetry gives
\[
  \mathcal B_m(1/2-d)
      =\frac{\int_d^{1/2}g_m(x)\,dx}
             {\int_{-1/2}^{1/2}g_m(x)\,dx}
      <\tfrac12(1-4d^2)^m .
\]
Taking \(d=1/2-q_{m,r}\) makes the right side \(1/r\).
The strict inequality permits the endpoint \(q_{m,r}\) in
\namedref{Theorem}{thm:length-lower}. If \(\log r=o(m)\), then
\((2/r)^{1/m}\to1\).

For the converse estimate on the threshold, fix \(0<d<e<1/2\).
On \([d,e]\) we have
\[
   g_m(x)\ge g_m(0)\big(1-1/(2m)\big)(1-4e^2)^m
\]
by the two bounds for \(I_m\). The full integral in the denominator
is at most \(g_m(0)\), since the support has length one and the
maximum occurs at zero. Thus
\[
 \mathcal B_m(1/2-d)\ge(e-d)\big(1-1/(2m)\big)(1-4e^2)^m .
\]
Taking \(m\)th roots in both estimates, passing to lower and upper
limits, and letting \(e\downarrow d\) gives
\(\mathcal B_m(1/2-d)^{1/m}\to1-4d^2\).
The lower bound \(u_m>q_{m,r_m}\) already yields the desired
lower limit. For \(\lambda=0\), use \(u_m<1/2\) to conclude.
For \(\lambda>0\) take \(0<d<\sqrt{1-e^{-\lambda}}/2\).
Then \(1-4d^2>e^{-\lambda}=\lim r_m^{-1/m}\).
Hence eventually \(\mathcal B_m(1/2-d)>1/r_m\) and
\(u_m<1/2-d\). Letting \(d\) increase to the endpoint gives
the required upper limit.
\end{proof}

\section{The ring of invariants at length three}
\label{sec:triple}
We compute the ring fixed by simultaneous multiplication by principal
Witt units. Its presentation gives an exact count of the conditions
for each individual order and a lower bound for the three orders
together. Throughout this section \(s=3\), \(P=p^2\),
\(x=X_0,\ y=Y_0\), and \(L=y^pX_1-x^pY_1\). Put
\[
 \epsilon=B_p(-1,1)=
 \begin{cases}0&\text{if }p\text{ is odd},\\ 1&\text{if }p=2.\end{cases}
\]
A principal Witt unit means a vector \(U=(1,\alpha,\beta)\). Use
indeterminates \(\alpha,\beta\) over \(k\). Write \(\mathcal I\) for
the ring of polynomials \(F\) in the six slots such that
\(F(UX,UY)=F(X,Y)\) identically.

\begin{theorem}\label{thm:triple-ring}
Use Witt division in the localization where \(xy\) is invertible,
and use a subscript \(j\) for slot \(j\) of the resulting vector.
The rational expressions
\[
              A=y^{3P}(X/Y)_2,\qquad B=x^{3P}(Y/X)_2
\]
are polynomials. The ring \(\mathcal I\) has generators \(x,y,L,A,B\)
and the single defining relation
\begin{equation}\label{eq:triple-relation}
          x^P A+y^P B=L^{2p}+\epsilon x^P y^P L^p.
\end{equation}
The bidegrees, in order of the two input weights, are
\[
     (1,0),\quad(0,1),\quad(p,p),\quad(P,2P),\quad(2P,P).
\]
For any prescribed three order bounds and total weight, a nonzero
solution exists if and only if it exists in \(\mathcal I\).
\end{theorem}

\begin{proof}
\emph{The multiplication law.}
For \(V=(a,u,d)\), \(V'=(b,v,e)\) the product has coordinates
\begin{equation}\label{eq:triple-product}
 ab,\quad a^p v+b^p u,\quad
 a^P e+b^P d+u^p v^p-B_p(a^p v,b^p u).
\end{equation}
Indeed over the integers its first upper slot is
\(a^p v+b^p u+p uv\) by the ghost identity at index one. In
the ghost identity at index two, the \(p\)th power of this slot
is multiplied by \(p\), so we may replace it by
\((a^p v+b^p u)^p\) modulo \(p^3\). This follows from
\((f+pg)^p\equiv f^p\pmod{p^2}\), including \(p=2\).
The product of the second ghost polynomials modulo \(p^3\) is
\[
      (ab)^P+p(a^P v^p+b^P u^p)+
                   p^2(a^P e+b^P d+u^p v^p).
\]
Subtracting the terms of indices zero and one on the product side,
dividing by \(p^2\) and reducing modulo \(p\) gives the last formula
of \eqref{eq:triple-product}.

\emph{The two charts.}
Use the localization at \(xy\) and put \(Q=X/Y\), \(r=x/y\).
The first two entries of \(QY=X\) give \(Q_0=r,\ Q_1=L/y^{2p}\).
Write \(\widetilde Q=Y/X\). From \(Q\widetilde Q=1\) one gets
\[
    \widetilde Q_0=r^{-1},\qquad
    \widetilde Q_1=-Q_1/r^{2p},\qquad
    \widetilde Q_2=-Q_2/r^{2P}+Q_1^{2p}/r^{3P}
                                    +\epsilon Q_1^p/r^{2P}.
\]
For the last identity the mixed product in \eqref{eq:triple-product}
is \(-Q_1^{2p}/r^{2P}\), while the two arguments of \(B_p\) are
\(-Q_1/r^p,Q_1/r^p\). Multiplying the last identity by \(x^{3P}y^P\)
proves \eqref{eq:triple-relation}. The formula defining \(A\) is
regular after inverting \(y\), and the relation expresses \(A\)
using \(B\) after inverting \(x\). Thus \(A\) lies in both localizations
of the six-variable polynomial ring. Their intersection is the ring
itself, because \(x,y\) are relatively prime. The same argument gives
polynomiality of \(B\).

The quotient \(Q\) is fixed by multiplication of both inputs by \(U\).
This proves invariance of \(L,A,B\), and \(x,y\) are fixed directly.
For independent invertible scalars \(c,d\) multiply the inputs by
\((c,0,0)\), \((d,0,0)\), respectively. By \eqref{eq:triple-product}
the slots are scaled by their corresponding powers of \(c,d\), and
\(Q\) is multiplied by \((c/d,0,0)\). Reading off the exponents gives
the asserted bidegrees.

\emph{Completeness of the presentation.}
Let \(T\) be the abstract algebra on the five displayed generators
subject only to \eqref{eq:triple-relation}. The relation is monic
of degree \(2p\) in \(L\) after rearrangement. Consequently \(T\)
is free over the polynomial ring \(k[x,y,A,B]\) with basis
\(1,L,\ldots,L^{2p-1}\). In particular localization at \(y\) is
injective. After this localization, eliminating \(B\) yields
\(T_y=k[x,y,y^{-1},L,A]\). In the ambient ring after inverting \(y\)
the entries \(x,y,Q_1,Q_2,Y_1,Y_2\) are independent coordinates,
with \(y\) invertible. Indeed \(Q_0=x/y\) and the inverse change is
\(X=QY\). As \(L=y^{2p}Q_1\), \(A=y^{3P}Q_2\), the induced map on
\(T_y\) is injective. Thus \(T\) embeds in the ambient ring.

For any invariant after inverting \(y\), substitute \(U=(y,0,0)/Y\)
in the invariance identity. This is a permitted substitution because
its first slot is \(1\). The new pair is \(((y,0,0)Q,(y,0,0))\).
It follows that the invariant lies in \(T_y\). Swapping the two inputs
gives the corresponding statement for \(T_x\), using
\((Y/X)_1=-L/x^{2p}\). Inside \(T_{xy}\) the intersection
\(T_x\cap T_y\) is \(T\). Indeed expand in the free basis of powers
of \(L\) and intersect the coefficient rings using coprimality of
\(x,y\) in \(k[x,y,A,B]\). This proves \(\mathcal I=T\).

\emph{Preservation of existence.}
The product \(UX\) in slot \(j\) is homogeneous of \(X\)-weight
\(p^j\) with \(\alpha,\beta\) treated as parameters. The same holds
for \(Y\) and \(S\), by distributivity. Hence each coefficient of
\(F(UX,UY)\) in the parameters preserves all three lower bounds and
the total weight. The polynomial is nonzero when \(F\ne0\), as seen
by setting both parameters to zero. For a second principal unit
\(U'=(1,\gamma_1,\delta)\), formula \eqref{eq:triple-product} gives
\[
          UU'=(1,\alpha+\gamma_1,
              \beta+\delta+\alpha^p\gamma_1^p-B_p(\alpha,\gamma_1)).
\]
Write \(F(UX,UY)=\sum_j\beta^j f_j(\alpha;X,Y)\), with maximal
index \(m\) having \(f_m\ne0\). Compare the coefficients of \(\beta^m\)
in \(F(UU'X,UU'Y)\) computed by the two successive actions and by
the displayed product. The result is
\[
        f_m(\alpha;U'X,U'Y)= f_m(\alpha+\gamma_1;X,Y).
\]
Comparing the highest powers of \(\alpha\) gives a nonzero invariant
coefficient with the desired bounds. The reverse implication is
inclusion of the invariant subspace.
\end{proof}

\subsection{Counting the three conditions}
Let \(\vartheta_3\) be the unique root in \([1/3,1/2]\) of
\begin{equation}\label{eq:triple-root}
                  27u^3-81(u-1/3)^3=2 .
\end{equation}
The left side is \(1\) at the lower endpoint and \(3\) at the
upper endpoint. Its derivative \(81(u^2-3(u-1/3)^2)\) is positive
there and throughout the interval since \(0\le u-1/3\le u/3\).
An exact decimal enclosure is
\(0.4241826514<\vartheta_3<0.4241826515\).
Indeed for \(u=a/b\) with \(b>0\) the sign of the difference
between the left and right sides is the sign of
\(27a^3-3(3a-b)^3-2b^3\). At \(b=10^{10}\) this integer is
negative for \(a=4241826514\) and positive for \(a=4241826515\).

\begin{theorem}\label{thm:triple-lower}
For each prime \(p\), each field \(k\) of characteristic \(p\), and
each \(0<u<\vartheta_3\), the space \(E_{3,k}(D,\lfloor uD\rfloor)\)
is nonzero for all sufficiently large \(D\). The same assertion holds
at every length \(s\ge3\) by truncation to the first three slots.
\end{theorem}
\begin{proof}
By the free basis in \namedref{Theorem}{thm:triple-ring}, a basis of
the weight \(D\) piece \(\mathcal I_D\) consists of
\[
        x^a y^b A^i B^j L^e,\qquad
        a+b=D-3P(i+j)-2pe,\qquad 0\le e<2p ,
\]
with all exponents nonnegative integers. Its \(X\)-weight is
\(a+Pi+2Pj+pe\). Thus, writing \(d_{ije}=D-3P(i+j)-2pe\), one has
\[
\begin{aligned}
   \dim_k\mathcal I_D &=\sum_{i,j,e} (d_{ije}+1)_+,\\
   C_D(t)&=\sum_{i,j,e}\min\{(d_{ije}+1)_+,(t-Pi-2Pj-pe)_+\},
\end{aligned}
\]
where \(v_+=\max(v,0)\) and \(C_D(t)\) denotes the codimension in
\(\mathcal I_D\) of order at least \(t\) in \(X\). Indeed each
summand counts the allowable \(a\) in the interval beginning at
zero, with the second count requiring \(a<t-Pi-2Pj-pe\).
Independence of the monomials and their separate homogeneity justify
the codimension count. The changes of variables exchanging the two
inputs or replacing \((X,Y)\) by \((X+Y,Y)\) commute with simultaneous
multiplication by \(U\). Their inverses have the same property.
Consequently the other two conditions have the same codimension in
\(\mathcal I_D\). The intersection therefore has dimension at least
\(\dim_k\mathcal I_D-3C_D(t)\).

It suffices to take \(1/3\le u<\vartheta_3\), since a decrease in
\(u\) relaxes the conditions. Put \(t=\lfloor uD\rfloor\),
\(v=Pi/D,\ w=Pj/D\) and let
\(\mathcal T=\{(v,w)\in\mathbb R_{\ge0}^2:v+w\le1/3\}\).
On this triangle the summands divided by \(D\) approximate
\(1-3v-3w\) and
\(\min\{1-3v-3w,(u-v-2w)_+\}\), respectively, with errors bounded
by a constant depending on \(p\) times \(1/D\). Outside the triangle
the integer summands vanish. The mesh is \(P/D\) in each variable
and there are \(2p\) possible values of \(e\). Riemann summation
therefore gives
\[
 \begin{aligned}
 \lim_{D\to\infty}\frac{P^2}{2pD^3}\dim_k\mathcal I_D
     &=\int_{\mathcal T}(1-3v-3w)\,dv\,dw=\frac1{54},\\
 \lim_{D\to\infty}\frac{P^2}{2pD^3}C_D(t)
     &=\int_{\mathcal T}\big((u-v-2w)_+
                         -(u-1+2v+w)_+\big)\,dv\,dw .
 \end{aligned}
\]
For the latter equality use \(\min\{a,b_+\}=b_+-(b-a)_+\) when
\(a\ge0\).

For \(c\ge0\), \(m,n>0\), integration first in \(w\) gives
\[
   \int_{v,w\ge0}(c-mv-nw)_+\,dv\,dw
        =\int_0^{c/m}\frac{(c-mv)^2}{2n}\,dv=\frac{c^3}{6mn}.
\]
The first positive part in the integral over \(\mathcal T\) gives
\(u^3/12\) on the full quadrant. For the omitted region put
\(q=v+w-1/3\). Its contribution is the integral of
\((u-1/3-q-w)_+\) over \(q,w\ge0\), equal to \((u-1/3)^3/6\).
The support forces \(w\le u-1/3\le1/6\), so \(v\ge0\) is automatic.
For the second positive part put \(q=1/3-v-w\). The integrand is
\((u-1/3-2q-w)_+\), and on its positive set \(q+w\le1/6\) ensures
\(v\ge0\). Thus the second term contributes \((u-1/3)^3/12\).
Both changes have absolute Jacobian one. The codimension limit is
therefore \(u^3/12-(u-1/3)^3/4\).

It follows that the normalized lower bound for the dimension of the
intersection tends to
\[
       \frac1{54}-\frac{u^3}{4}+\frac{3(u-1/3)^3}{4}>0
\]
by \eqref{eq:triple-root}. This proves existence at length three.
The projection to the first three coordinates commutes with Witt
addition and subtraction. Thus a polynomial in these slots keeps
all three orders when regarded as a polynomial at greater length.
\end{proof}

\section{A projective tower and a lower bound at every length}
\label{sec:tower}
We use the rank-two case of the geometry of successive lattice
modifications. The Demazure resolution for Witt lattices is due to
Zhu \cite[\S1.3 and Appendix B]{TowerZhu}. See also Bhatt and
Scholze \cite[\S8.2]{TowerBS} for the resolution and determinant
construction, and L\"owit \cite[\S\S5.1--5.2]{TowerLowit} for
equivariant \(K\)-theory in this setting. We give finite-type charts,
a nefness argument, and the comparison with the three polynomial
filtrations explicitly. In particular the proof uses ordinary coherent
cohomology on smooth projective varieties. No identification of global
sections before and after perfection is required.

For an integer \(s\ge1\), define
\[
     J_s(u)=\operatorname{vol}
     \left\{(v_1,\ldots,v_s)\in[0,1]^s:
                    \sum_{i=1}^s v_i<su\right\}.
\]
The volume is continuous in \(u\), since each bounding hyperplane
has measure zero. It is strictly increasing for \(0\le u\le1\),
since every nonempty open subinterval of \((0,1)\) contains the
averages of all points in a small open cube. Reflection in the center
of the cube gives \(J_s(1/2)=1/2\). Let \(\vartheta_s\in(0,1/2)\)
be the unique number with \(J_s(\vartheta_s)=1/3\).

\begin{theorem}[The cube bound]\label{thm:tower}
Fix \(s\ge1\), a prime \(p\), and a field \(k\) of characteristic
\(p\). For \(0<u_X,u_Y,u_S<1\), suppose that
\begin{equation}\label{eq:tower-criterion}
                  J_s(u_X)+J_s(u_Y)+J_s(u_S)<1.
\end{equation}
For every sufficiently large \(D\) there exists a nonzero homogeneous
polynomial of weight \(D\) with orders at least \(\lfloor u_iD\rfloor\)
in all three directions \(i=X,Y,S\). In particular every common
ratio strictly below \(\vartheta_s\) is attainable as a lower bound
for all sufficiently large weights.
\end{theorem}

For numerical use, inclusion-exclusion in the simplex gives
\begin{equation}\label{eq:tower-vol}
       J_s(u)=\frac1{s!}\sum_{j=0}^s
                   (-1)^j\binom{s}{j}(su-j)_+^s,\qquad
       v_+=\max(v,0).
\end{equation}
Indeed, translating any chosen \(j\) coordinates by one removes
their lower bounds of one and reduces the bound on the sum by \(j\).
The ordinary nonnegative simplex of side \(b>0\) has volume \(b^s/s!\)
by iterated integration. In particular
\(\vartheta_1=1/3,\ \vartheta_2=1/\sqrt6\), and the equation for
\(\vartheta_3\) is \eqref{eq:triple-root}.
Also \(\vartheta_s\to1/2\). The average of \(s\) independent uniform
variables on \([0,1]\) has mean \(1/2\) and variance \(1/(12s)\).
Chebyshev's inequality gives \(J_s(1/2-\delta)\le1/(12s\delta^2)\)
for every \(\delta>0\).

\subsection{The projective bundles}
We may prove existence over \(k=\overline{\mathbb F}_p\), since the
directional conditions form a linear system over \(\mathbb F_p\) whose
rank is unchanged by field extension. Use infinite Witt vectors
\(\W(R)\) over reduced \(k\)-algebras \(R\) for the transition
matrices. Denote componentwise \(p\)th power by \(\Phi\), insertion
of an initial zero by \(V\), and \((a,0,\ldots)\) by \([a]\).
The identities used below are
\[
       p b=V\Phi(b)=\Phi V(b),\qquad
       b=\sum_{j\ge0}V^j[b_j].
\]
The second identity follows on ghost coordinates over the universal
integral polynomial ring. For the first, the Witt Frobenius shifts
the ghost coordinates by one and its composite with \(V\) is
multiplication by \(p\). Its coordinates reduce to \(p\)th powers
modulo \(p\). To check this last assertion recursively, the ghost
of index \(i+1\) of \(b\) differs from the ghost of index \(i\) of
\((b_j^p)_j\) by \(p^{i+1}b_{i+1}\). Inductively, earlier slots
congruent modulo \(p\) have \(p^{i-j}\)th powers congruent modulo
\(p^{i-j+1}\), by successive binomial expansions. Subtraction of
their contributions and division by \(p^i\) gives integral slot
\(i\) congruent to \(b_i^p\). This also constructs the Frobenius
polynomials. The ghost identities over a torsion-free universal ring
give their compatibility with addition and multiplication. After
reduction \(\Phi\) commutes with the shift \(V\). Since \(R\) is
reduced, multiplication by \(p\) on \(\W(R)\) is injective.
We write \(V^{-1}b\) for deletion of the initial zero when \(b_0=0\).

Start with \(B_0=\operatorname{Spec}k\) and a trivial rank-two
bundle \(\mathcal P_0\) over \(\W(\mathcal O_{B_0})\) with basis
\(e_x,e_y\). At each stage \(\mathcal P_i\) means a system of local
frames with invertible Witt transition matrices. Write \(E_i\) for
the ordinary vector bundle obtained by taking slot zero of these
matrices. Given \(\mathcal P_{i-1}\), define
\[
       \pi_i:B_i=\mathbb P(E_{i-1})\longrightarrow B_{i-1},
       \qquad
       0\longrightarrow K_i\longrightarrow\pi_i^*E_{i-1}
                       \longrightarrow \mathcal L_i\longrightarrow0
\]
using the convention of one-dimensional quotients. Thus \(B_i\)
is smooth projective, irreducible and of dimension \(i\).
We suppress pullbacks to subsequent stages.

Choose local frames for the pulled-back Witt bundle whose reductions
are adapted to the quotient, with the first vector mapping to a
generator and the second spanning the kernel. Such frames exist on
the usual projective charts, since a change of basis modulo slot zero
lifts by taking Teichm\"uller representatives of its entries. Its
determinant is a Witt unit since slot zero is invertible.
For frames written as rows of basis vectors, the change on the right
has the shape
\[
       g=\begin{pmatrix}a&b\\ c&d\end{pmatrix},\qquad b_0=0 .
\]
With \(C=\operatorname{diag}(p,1)\), define the transition of
\(\mathcal P_i\) by
\begin{equation}\label{eq:tower-transition}
       g'=C^{-1}\Phi(g)C
             =\begin{pmatrix}\Phi(a)&V^{-1}b\\
                               p\Phi(c)&\Phi(d)\end{pmatrix}.
\end{equation}
The first expression can be computed after inverting \(p\).
For its upper-right entry set \(b'=V^{-1}b\), so \(b=V(b')\).
Then \(p^{-1}\Phi(b)=p^{-1}\Phi V(b')=b'\).
The other entries require no division, so the second expression
is integral. Inverses and products
obey the same rule, since adapted changes are closed under both
operations and localization is injective. This proves the cocycle
condition and independence of adapted frames. In particular the rule
commutes with pullback on reduced schemes and with isomorphisms of
initial data. Reduction to slot zero gives an exact sequence
\begin{equation}\label{eq:tower-filtration}
       0\longrightarrow\mathcal L_i^{\otimes p}
           \longrightarrow E_i\longrightarrow K_i^{\otimes p}
           \longrightarrow0 .
\end{equation}
Here the first column of the reduced transition has lower entry
zero. Its upper entry is \(a_0^p\), while the lower diagonal entry
is \(d_0^p\).

The group \(\mathrm{GL}_2(\W(k))\) acts by changes of the initial
basis. A quotient is transported by precomposition with the inverse
change. The construction lifts the action to every subsequent bundle,
as follows by applying \eqref{eq:tower-transition} to the matrices
relating the transported and the chosen adapted frames. In particular
\(T=\mathbb G_m^2\) acts via
\(\operatorname{diag}([\alpha],[\beta])\). This is an algebraic
torus action on the finite stages, since the rule for each slot
uses regular operations in finitely many entries, including deletion
of a zero slot. The preceding exact sequences are equivariant.

\subsection{The nef line bundle}
Write \(h_i\) for the divisor class of \(\mathcal L_i\) in additive
notation. For \(1\le i<s\), let \(D_i\) be the zero locus of
\[
          \mathcal L_i^{\otimes p}
                      \longrightarrow E_i\longrightarrow\mathcal L_{i+1}
\]
and also use \(D_i\) for its inverse image on \(B_s\).
On \(B_{i+1}\) this is the section given by the quotient \(K_i^{\otimes p}\),
cut out by one linear coordinate in each projective fibre. Thus it
is an effective Cartier divisor of class \(h_{i+1}-ph_i\).
Set \(H_0=0\) and
\[
       H_s=\sum_{i=1}^s\frac{h_i}{p^{i-1}}
           =s h_1+\sum_{i=1}^{s-1}\frac{s-i}{p^i}D_i .
\]
A rational divisor class is nef if its degree on every integral
projective curve is nonnegative.

\begin{lemma}\label{lem:tower-nef}
The class \(H_s\) is nef.
\end{lemma}
\begin{proof}
Induct on \(s\). For \(s=1\) this is the class of
\(\mathcal O_{\mathbb P^1}(1)\). For a curve contained in none
of the \(D_i\), the displayed expansion gives nonnegative degree,
since \(h_1\) is pulled back from the first projective line.

Suppose the curve lies in \(D_i\). There
\(\mathcal L_{i+1}=K_i^{\otimes p}\). Every \(E_j\) has trivial
ordinary determinant by induction using \eqref{eq:tower-filtration}
and \(\mathcal L_j\otimes K_j=\det E_{j-1}\).
Consequently the terms with indices \(i,i+1\) in \(H_s\) cancel
on \(D_i\). We verify that the remaining class is the pullback of
\(H_{s-2}/p^2\).

At step \(i+1\) on this divisor use the reversed adapted frame from
step \(i\), since the quotient is the second coordinate. Let \(J\)
interchange the two basis vectors. Starting from \(g\) as in
\eqref{eq:tower-transition}, the resulting two-step transition is
\[
 C^{-1}\Phi\bigl(J C^{-1}\Phi(g)C J\bigr)C
                      =J\Phi^2(g)J ,
\]
using \(CJC=pJ\). Reversing the final frames identifies
\(\mathcal P_{i+1}\) there with the pullback of
\(\mathcal P_{i-1}\) by the square of Frobenius on the first
\(i-1\) stages. More precisely all charts are defined over
\(\mathbb F_p\), so we use the base change to \(k\) of the square
of the Frobenius morphism of that model. On transition entries
defined over \(\mathbb F_p\) this raises every slot to the power
\(p^2\). To spell out the dependence on the chosen adapted frames,
write \(g=P_a^{-1}g_{ab}P_b\), where \(g_{ab}\) is the transition
in the original frames and \(P_a,P_b\) are the adaptations.
Then \(\Phi^2(g)=\Phi^2(P_a)^{-1}\Phi^2(g_{ab})\Phi^2(P_b)\).
The two outside matrices are precisely a change of frames.
The same two-step matrix computation for a change of adapted frame
gives the claimed identification with the pulled-back bundle,
independent of these choices.

Project to the first \(i-1\) stages, apply that Frobenius square,
and retain the subsequent quotients after step \(i+1\) by the just
constructed identification. Functoriality of the successive
projective bundles defines a morphism \(f:D_i\to B_{s-2}\).
For \(j<i\), \(f^*h_j=p^2 h_j\), and for \(j\ge i\),
\(f^*h_j=h_{j+2}\). These equalities and the cancellation of the
two middle terms give \(H_s|_{D_i}=f^*H_{s-2}/p^2\).
This has nonnegative degree by induction, also when the curve
is contracted. The zero class on \(B_0\) covers the case \(s=2\).
\end{proof}

\subsection{The cyclic open set and comparison of filtrations}
Let \(B_s^\circ=B_s\setminus\bigcup_{i<s}D_i\). On this open set
the successive nonvanishing maps give canonical equivariant
identifications \(\mathcal L_i\simeq\mathcal L_1^{\otimes p^{i-1}}\).
For a positive integer \(m\) divisible by \(p^{s-1}\), put
\[
        \mathcal N_m=\bigotimes_{i=1}^s
                    \mathcal L_i^{\otimes m/p^{i-1}},
         \qquad D=sm .
\]
Thus \(\mathcal N_m\) has class \(mH_s\), and its restriction to
\(B_s^\circ\) is \(\mathcal L_1^{\otimes D}\).

\begin{lemma}\label{lem:tower-embed}
Restriction defines an injective linear map from
\(H^0(B_s,\mathcal N_m)\) to the homogeneous polynomials of weight
\(D\) in \(X,Y\). Its image is stable under invertible Witt-linear
changes of the two inputs with constant coefficients. The space
of torus character \(\alpha^a\beta^{D-a}\) corresponds exactly
to the part of the image bihomogeneous of weights \((a,D-a)\).
\end{lemma}
\begin{proof}
First consider the chart where the first quotient is nonzero on
\(e_y\). Normalize its value there to one and denote its value on
\(e_x\) by \(q_0\). An adapted frame is
\((e_y,e_x-[q_0]e_y)\). At each next step the first vector of the
induced frame maps to a nonzero value by exclusion of the preceding
\(D_i\). Normalize that value to one and call the value on the
second vector \(q_i\) at step \(i+1\). To adapt the frame, subtract
\([q_i]\) times its first vector from its second. This gives an affine
chart with independent coordinates \(q_0,\ldots,q_{s-1}\).
Interchanging \(x,y\) gives a second chart with coordinates
\(\widetilde q_0,\ldots,\widetilde q_{s-1}\).

We verify the transition and the action by calculation on \(k\)-points.
This suffices for identities of regular maps on these reduced charts
over the algebraically closed field \(k\).
At a point, embed the successive Witt frames in \(\W(k)^2\) by
applying \(\Phi\) to an adapted frame and then multiplying its first
vector by \(p\). Two adapted frames related by \(g\) then give frames
related by \eqref{eq:tower-transition}. Untwisting the embedded frame
after step \(i\) by \(\Phi^{-i}\) gives a basis of a lattice
\(\Lambda_i\) inside \(\Lambda_{i-1}\), with
\(\Lambda_0=\W(k)^2\). This uses the perfectness of \(k\) at points.
On the first chart the basis at stage \(i\) is
\[
      p^i e_y,\qquad
      e_x-\left(\sum_{j=0}^{i-1}
                   p^j[q_j^{1/p^j}]\right)e_y .
\]
For \(i=1\) this follows from the initial frame. In the induction
step the subtraction of \([q_i]\) times the first vector becomes
subtraction of \(p^i[q_i^{1/p^i}]e_y\) after untwisting, and the
first vector acquires another factor \(p\).

Since \(p^j[q_j^{1/p^j}]=V^j[q_j]\), the lattice \(\Lambda_i\) is
the kernel of the surjection to \(\W_i(k)\) sending \(e_y\) to
\(1\) and \(e_x\) to the truncation of \(Q=(q_0,\ldots,q_{s-1})\).
Indeed \(\W(k)/p^i=\W_i(k)\) by the shift formula over the perfect
field. On the overlap the second chart gives the same lattice
with \(e_x\) normalized to one, so \(\widetilde Q=Q^{-1}\).
The entire chain is recovered by truncating the last quotient.
Moreover a change of the initial basis acts on the untwisted
lattices by that same change, since the \(i\) successive Frobenius
twists have been undone. Thus a point of this open set can be
represented by a surjective row \((X,Y)\) over \(\W_s(k)\), up to
a common Witt unit. The first chart has \(Q=X/Y\) and the second
has \(\widetilde Q=Y/X\). On the first quotient the normalization
is just evaluation at the row \((X_0,Y_0)\).

Write \(x=X_0,\ y=Y_0\). Evaluate the restriction of a global section
using this first quotient, raised to its \(D\)th power. In the two
charts the resulting function has the respective expressions
\[
            y^D f(X/Y),\qquad x^D\widetilde f(Y/X)
\]
for ordinary polynomials \(f,\widetilde f\) on the two affine
charts. They agree on the overlap, since both evaluate the same
section using the same row. The first expression is regular upon
inverting \(y\), and the second upon inverting \(x\). Coprimality
in the polynomial ring in all \(2s\) slots gives a polynomial on
the whole space. It has weight \(D\), since scaling both inputs
by \([c]\) fixes their ratio and multiplies the first slots by \(c\).
The map is injective, since setting \(Y=1\) recovers the section
on a dense open chart.

For \(g\in\mathrm{GL}_2(\W(k))\), the action on quotients is by
precomposition with \(g^{-1}\). On sections, one first evaluates at
the inverse translate of the point and then transports the value.
With the row evaluation just used, the resulting polynomial is
\(F((X,Y)g)\). The twist-free description at the first quotient
shows that no extra scalar appears. All the maps defining the
identifications of the line bundles on \(B_s^\circ\) are equivariant.
For the diagonal torus this formula multiplies slot \(j\) of the
first input by \(\alpha^{p^j}\) and of the second by \(\beta^{p^j}\).
Distinct exponent pairs give distinct algebraic characters, so the
character spaces are precisely the indicated bihomogeneous pieces.
\end{proof}

Write \(V_m=H^0(B_s,\mathcal N_m)\) and use the embedding of
\namedref{Lemma}{lem:tower-embed}. Let \(c_m(t)\) be the codimension in
\(V_m\) of the order condition \(\ord_X\ge t\). The decomposition
into character spaces is a direct sum, so
\begin{equation}\label{eq:tower-cost}
         c_m(t)=\sum_{a<t}\dim(V_m)_{(a,D-a)}.
\end{equation}
The swap and the substitution \(X=S-Y\) in the pair \((S,Y)\)
are invertible Witt-linear changes and lift to integral Witt
matrices. On \(V_m\) they are automorphisms, so the same formula
counts the codimension of either of the other orders. This step
uses stability of the subspace under the changes of chart.
It requires no surjectivity onto the whole space of invariant forms.

\subsection{An equivariant Euler characteristic}
For a \(T\)-equivariant bundle \(\mathcal E\) on a projective
variety, write \(\chi_T(\mathcal E)\) for the alternating sum of the
characters of its coherent cohomology. Use formal variables
\(\alpha,\beta\) for the two standard characters.
\begin{lemma}\label{lem:tower-character}
One has
\[
 \chi_T(\mathcal N_m)=
   \prod_{i=1}^s
   \left(\sum_{b=0}^{m/p^{i-1}}
                 \alpha^{p^{i-1}b}\beta^{m-p^{i-1}b}\right).
\]
\end{lemma}
\begin{proof}
In the Grothendieck ring of equivariant bundles, write a bundle
inside brackets for its class. The relation for a short exact
sequence is additivity, and multiplication is tensor product.
On \(B_i\), the two exact sequences defining \(K_i,\mathcal L_i\)
and \(E_i\) imply inductively that
\[
       [E_i]=\alpha^{p^i}+\beta^{p^i},\qquad
       [\det E_i]=(\alpha\beta)^{p^i}.
\]
Indeed the claim is true initially. With \(u=[\mathcal L_i]\),
\(v=[K_i]\), we have \(u+v=[E_{i-1}]\), \(uv=[\det E_{i-1}]\).
The new classes are \(u^p+v^p,(uv)^p\). Power sums are polynomials
over \(\mathbb Z\) in the sum and product, by the recursion
\(P_n=(u+v)P_{n-1}-uvP_{n-2}\), \(P_0=2,\ P_1=u+v\).
This proves the asserted induction without division.

Similarly \([\operatorname{Sym}^n E_i]\) is the complete homogeneous
polynomial of degree \(n\) in \(\alpha^{p^i},\beta^{p^i}\).
For \(E_0\) this is immediate. For \(i>0\) the filtration of the
symmetric power from \eqref{eq:tower-filtration} has successive
line factors with classes \(u^{pb}v^{p(n-b)}\), \(0\le b\le n\).
In adapted bases, the span of monomials with at least \(b\)
factors from the subline is preserved under upper triangular
changes, proving the filtration in all characteristics. The sum
of the classes is again a polynomial in the sum and product of
\(u^p,v^p\), by the same recurrence with initial terms
\(1,u^p+v^p\).

For \(n\ge0\), the direct image of \(\mathcal L_i^{\otimes n}\)
by \(\pi_i\) is \(\operatorname{Sym}^n E_{i-1}\), and higher direct
images vanish. Locally this is the monomial basis on a projective
line and the vanishing of \(H^1(\mathbb P^1,\mathcal O(n))\),
with transition given by the symmetric power because we use
quotients. The formula holds after tensoring by pullbacks from
the base by local trivialization. Thus taking cohomology one
stage at a time, each exponent \(n=m/p^{i-1}\) contributes the
character of \(\operatorname{Sym}^n E_{i-1}\). The calculation of
its class above is sufficient because equivariant Euler characteristic
is additive by the cohomology exact sequence, and a constant
representation factors out of cohomology. This gives the product.
\end{proof}

\subsection{From Euler characteristic to dimensions}
We recall the precise vanishing input. Fujita's theorem
\cite[Theorem 5.1]{TowerFujita}, also stated in
\cite[Theorem 1]{TowerFujino}, says that on a projective scheme over
a field, for an ample line bundle \(\mathcal A\) and a coherent sheaf
\(\mathcal F\), there is an integer \(b_0\) such that
\[
 H^j(\mathcal F\otimes\mathcal A^{\otimes b}\otimes\mathcal M)=0
 \quad(j>0,\ b\ge b_0)
\]
for every nef line bundle \(\mathcal M\).
Here we apply it to control the discrepancy between the signed
character and the space of actual sections.

\begin{lemma}\label{lem:tower-error}
For \(j>0\), one has
\(\dim H^j(B_s,\mathcal N_m)=O_{s,p}(m^{s-1})\) along the indicated
multiples of \(p^{s-1}\).
\end{lemma}
\begin{proof}
We give the deduction for a fixed nef line bundle \(\mathcal N\)
on a smooth projective variety of dimension \(d\) over \(k\).
For every fixed line bundle \(\mathcal F\), the dimensions of
cohomology of \(\mathcal F\otimes\mathcal N^{\otimes n}\) are
\(O(n^d)\) for \(j=0\) and \(O(n^{d-1})\) for \(j>0\).
We prove both bounds by induction on \(d\), allowing a finite
disjoint union of smooth components. In dimension zero the space is
a finite set of reduced points. The dimension of global sections
is the number of points and all higher cohomology vanishes.
For \(d>0\) fix a very ample \(\mathcal A\) and choose a smooth
hyperplane divisor \(Z\) in its linear system by Bertini over the
algebraically closed field \(k\)
\cite[Chapter II, Theorem~8.18]{Hartshorne}. The general hyperplane
can be chosen simultaneously on all components since the intersection
of finitely many nonempty open sets of the dual projective space is
nonempty.

For degree zero, Serre's global generation theorem
\cite[Chapter II, Theorem~5.17]{Hartshorne} applied to
\(\mathcal N^{-1}\) provides an integer \(c>0\) such that
\(\mathcal A^{\otimes c}\otimes\mathcal N^{-1}\) is generated by
global sections. Choose one nonzero on each component, which is
possible by choosing a section nonzero at one point of each disjoint
component. Its \(n\)th power injects
\(\mathcal F\otimes\mathcal N^{\otimes n}\) into
\(\mathcal F\otimes\mathcal A^{\otimes cn}\), since multiplication by
a nonzero section on an integral component is injective. Write
\(h^j\) for the dimension of the \(j\)th cohomology group. For
\(r\ge1\) the restriction sequence of \(Z\) gives
\[
 h^0(\mathcal F\otimes\mathcal A^{\otimes r})
 -h^0(\mathcal F\otimes\mathcal A^{\otimes(r-1)})
 \le h^0(Z,(\mathcal F\otimes\mathcal A^{\otimes r})|_Z).
\]
Since \(\mathcal A|_Z\) is nef, the right side is \(O(r^{d-1})\)
by induction. Summing for \(1\le r\le cn\) gives
\(h^0(\mathcal F)+O(n^d)\) as an upper bound.

For positive cohomological degree use the same divisor \(Z\).
Write \(\mathcal F_b=\mathcal F\otimes\mathcal N^{\otimes n}
\otimes\mathcal A^{\otimes b}\). Fujita vanishing gives a fixed
\(b_0\ge1\) with \(H^j(\mathcal F_{b_0})=0\) for \(j>0\),
uniformly in \(n\ge0\). The exact sequence
\(0\to\mathcal F_{b-1}\to\mathcal F_b\to\mathcal F_b|_Z\to0\)
gives the cohomology segment
\[
 H^{j-1}(Z,\mathcal F_b|_Z)\longrightarrow H^j(\mathcal F_{b-1})
       \longrightarrow H^j(\mathcal F_b).
\]
The middle dimension is at most the sum of the outer dimensions.
Summing the resulting inequalities and cancelling intermediate terms gives
\[
       \dim H^j(\mathcal F_0)
          \le\sum_{b=1}^{b_0}\dim H^{j-1}(Z,\mathcal F_b|_Z).
\]
Each summand is \(O(n^{d-1})\) by induction, since nefness is
preserved by restriction. This proves the estimate.
Apply it to \(\mathcal N=\mathcal N_{p^{s-1}}\), which is nef
by \namedref{Lemma}{lem:tower-nef}, and take \(n=m/p^{s-1}\).
\end{proof}

\begin{proof}[Proof of \namedref{Theorem}{thm:tower}]
Use \(m\) divisible by \(p^{s-1}\), and first take \(D=sm\).
Define
\[
       R_m=\prod_{i=1}^s(1+m/p^{i-1}).
\]
\namedref{Lemma}{lem:tower-character} evaluated at \(\alpha=\beta=1\)
and \namedref{Lemma}{lem:tower-error} give
\(\dim V_m=R_m+O_{s,p}(m^{s-1})\). For any subset of characters,
the absolute discrepancy between their total multiplicities in
\(V_m\) and their coefficients in the equivariant Euler characteristic
is bounded by the sum of all higher cohomology dimensions. This is
because each cohomology representation splits into torus weight
spaces with nonnegative integer dimensions.

By \eqref{eq:tower-cost}, the ratio
\(c_m(\lfloor uD\rfloor)/R_m\) therefore differs by \(O_{s,p}(1/m)\)
from the proportion of grid points
\[
   v_i=\frac{p^{i-1}b_i}{m},\qquad
       b_i\in\{0,1,\ldots,m/p^{i-1}\},\qquad 1\le i\le s,
\]
with \(\sum_i v_i<\lfloor usm\rfloor/m\). Each tuple is counted
with its multiplicity in the character product. The mesh in every
coordinate tends to zero, and the boundary hyperplane has measure
zero. The proportion tends to \(J_s(u)\), as follows by bounding
the moving threshold between \(su-\epsilon\) and \(su+\epsilon\)
and then sending \(\epsilon\) to zero.

The dimension of the simultaneous solution space in \(V_m\) is at
least \(\dim V_m-\sum_i c_m(\lfloor u_iD\rfloor)\), where \(i\)
runs over the three directions. Dividing by \(R_m\), the lower
bound tends to \(1-\sum_i J_s(u_i)>0\). This proves the assertion
at multiples of \(sp^{s-1}\).

Finally choose \(u_i'>u_i\) sufficiently close that
\eqref{eq:tower-criterion} still holds, by continuity. For arbitrary
large \(D\), let \(D'\le D\) be the greatest multiple of
\(sp^{s-1}\). The difference \(D-D'\) is bounded, so
\(\lfloor u_i'D'\rfloor\ge\lfloor u_iD\rfloor\) for every
sufficiently large \(D\) and every direction. Take a form of weight
\(D'\) for the enlarged ratios and multiply it by
\(X_0^{D-D'}\). This preserves nonvanishing and cannot decrease any
directional order. For a common ratio \(u<\vartheta_s\), a second
choice strictly between \(u\) and \(\vartheta_s\) absorbs integer
rounding and gives actual ratios at least \(u\).
\end{proof}

\subsection{All principal-unit invariants and their weights}
\label{sec:all-invariants}
For every \(s\), a principal unit is a Witt vector
\(U=(1,c_1,\ldots,c_{s-1})\) with independent parameters.
Let \(\mathcal I_{s,D}\) be the homogeneous piece of weight \(D\)
of the polynomials satisfying \(F(UX,UY)=F(X,Y)\) formally.
This agrees with the ring computed at length three.
At length two it is the translation invariant space.

\begin{proposition}[Reduction in arbitrary length]\label{prop:all-reduction}
Given a finite family of invertible linear Witt charts and a lower
order in the first variable of each chart, a nonzero homogeneous
solution of weight \(D\) exists precisely when one exists in
\(\mathcal I_{s,D}\).
\end{proposition}
\begin{proof}
Each coefficient of \(F(UX,UY)\) in the \(c_i\) has the same
lower bounds and total weight if nonzero. Indeed scalar multiplication
commutes with the charts and is homogeneous separately in the slots
of each of their two vectors. At \(c_i=0\) for all \(i\), the
polynomial specializes to \(F\), so the expansion is nonzero.
Take its leading coefficient in lexicographic order, starting with
\(c_{s-1}\), then \(c_{s-2}\), down to \(c_1\).
For another principal unit \(U'=(1,c'_1,\ldots,c'_{s-1})\)
the \(j\)th positive slot of \(UU'\) is
\[
     c_j+c'_j+P_j(c_1,\ldots,c_{j-1},c'_1,\ldots,c'_{j-1}).
\]
Indeed the coefficient of either new slot is the opposite first
slot raised to \(p^j\), as in \namedref{Lemma}{lem:last-ring}, and all
other terms use only earlier slots.
This triangular substitution is monic in each successive variable.
The leading coefficient in the unprimed variables is unchanged.
Computing \(F(UU'X,UU'Y)\) instead by applying \(U'\) to the inputs
of \(F(UX,UY)\) shows that the selected coefficient is invariant.
For \(s=1\) this is the empty operation. The converse is immediate.
\end{proof}

\begin{theorem}[Sections and invariants]\label{thm:all-sections}
Over \(\overline{\mathbb F}_p\), for \(D=sm\) and \(p^{s-1}\mid m\),
the image in \namedref{Lemma}{lem:tower-embed} equals \(\mathcal I_{s,D}\).
\end{theorem}
\begin{proof}
The displayed expressions in the two affine charts in that lemma
are invariant, since a principal unit fixes the first slots and the
ratio. Conversely let \(F\) be a nonzero principal-unit invariant of
weight \(D\). Wherever a common multiplier \(W\) is a unit,
\[
 F(WX,WY)=W_0^D F(X,Y).
\]
Indeed write \(W=[W_0]U\) and apply the formal invariance identity
and weighted homogeneity. Applying this identity with \(W=Y^{-1}\)
or \(X^{-1}\) gives
\[
  F(X,Y)=y^D F(X/Y,1)=x^D F(1,Y/X)
\]
on the overlap. These expressions define a section of
\(\mathcal N_m\) on \(B_s^\circ\) by the chart descriptions.
We show that it has no pole on the boundary.

The boundary consists of the prime divisors \(D_i\) for \(1\le i<s\).
Each is irreducible, being a section at its defining stage followed
by projective bundles. Let \(a_i\ge0\) be the pole multiplicities,
taking zero at a divisor where the section is regular. Put
\(A=\sum_i a_iD_i\).
The rational section becomes regular in \(\mathcal N_m(A)\)
and does not vanish identically along any \(D_i\) with \(a_i>0\).
This uses the codimension-one regularity criterion on a normal
variety. In this model it follows directly by trivializing on
the iterated affine charts of the projective bundles, where a
nonconstant uncancelled denominator gives a pole at a prime divisor.

Set \(b_i=p^i a_i\) and \(b_0=b_s=0\). If any pole is present, let
\(i\) be the first index maximizing \(b_i\). Choose a closed point
of \(D_i\) where the twisted section is nonzero. Through it we have
a projective line on which the degrees of the \(h_j\) are zero
except for
\[
              \deg h_i=1,\qquad \deg h_{i+1}=-p.
\]
Indeed fix all stages before \(i\), vary the \(i\)th quotient on its
projective line and take the prescribed quotient \(K_i^{\otimes p}\)
at step \(i+1\). By the two-step identification in
\namedref{Lemma}{lem:tower-nef}, the next Witt bundle is pulled back from
a fixed point along this line. Take all later quotients constant
under that identification, with the values at the chosen point.
This constructs a morphism from the reduced projective line, whose
projection to the \(i\)th fibre is the identity. Its degree statements
follow from the tautological quotient and the kernel of a quotient
of a constant rank-two bundle.

In particular \(H_s\) has degree zero on this line. The formula
\(D_j=h_{j+1}-ph_j\) now gives
\[
  p^{i-1}\deg(\mathcal N_m(A)|_{\mathbb P^1})
          =b_{i-1}-2b_i+b_{i+1}<0,
\]
since \(b_{i-1}<b_i\) and \(b_{i+1}\le b_i\).
This contradicts nonvanishing at the chosen point, since a line
bundle of negative degree on a projective line has no nonzero
section. The pole divisor is zero, proving surjectivity.
\end{proof}

\begin{corollary}[The distribution in the entire invariant space]
\label{cor:all-distribution}
Over any field of characteristic \(p\), put \(c_{s,D}(t)\) equal
to the codimension of the order condition \(\ord_X\ge t\) in
\(\mathcal I_{s,D}\). For \(D\to\infty\),
\[
 \begin{aligned}
 \dim \mathcal I_{s,D}
    &=\frac{D^s}{s^s p^{s(s-1)/2}}+O_{s,p}(D^{s-1}),\\
 c_{s,D}(t)
    &=\frac{D^s J_s(t/D)}{s^s p^{s(s-1)/2}}+O_{s,p}(D^{s-1}),
 \end{aligned}
\]
uniformly in nonnegative integer \(t\). In particular
\namedref{Theorem}{thm:tower} extends to every finite family of invertible
linear Witt charts by summing \(J_s(u_i)\) over that family.
\end{corollary}
\begin{proof}
Formal invariance is imposed by equating the coefficients of the
unit parameters, a linear system over the prime field. The dimensions
and codimensions thus descend. First take \(D=sm\) with
\(p^{s-1}\mid m\). By \namedref{Theorem}{thm:all-sections} and the proof
of \namedref{Theorem}{thm:tower}, the character count has error
\(O_{s,p}(m^{s-1})\), uniformly in the subset of characters.
Expanding the product \(R_m\) gives the first estimate.
For the second let \(n_i=m/p^{i-1}\). The grid has
\(\prod_i(n_i+1)-\prod_i n_i=O_{s,p}(m^{s-1})\) points with
some coordinate equal to one.
Attach to each remaining point the cell of side lengths
\(1/n_i\) having that point as lower corner. A cell cut by the
bounding hyperplane lies within
\(\left|\sum_i v_i-st/D\right|\le\sum_i1/n_i\).
The volume of this slab in the cube is at most \(2\sum_i1/n_i\)
by integrating first in the last coordinate. This proves the
second estimate along the multiples.

For arbitrary \(D\), multiplication by \(y\) injects each invariant
space into the next one. Since it preserves the exact \(X\)-order,
it also induces injections on the quotients by order at least \(t\).
Both counts therefore lie between the counts at the nearest
multiples of \(sp^{s-1}\) on either side. Since \(J_s\) is constant
outside \([0,1]\) on each side and is Lipschitz with constant \(s\)
by the same slab argument, changing \(D\) by a bounded amount
changes \(D^s J_s(t/D)\) by \(O_{s,p}(D^{s-1})\) uniformly in \(t\).
Indeed one need only consider \(t\) at most the larger weight,
as otherwise both volumes equal one. This proves the estimates.

Finally each invertible linear Witt change preserves the whole
invariant space, by commutation with scalar multiplication.
The sum of the codimensions for any fixed finite family with
\(\sum_i J_s(u_i)<1\) is eventually strictly less than its
dimension. This proves the last assertion.
\end{proof}

\subsection{Consequences for the length}
\begin{proof}[Proof of \namedref{Theorem}{thm:summary}]
The first lower bound involving \(\kappa\) follows from
\namedref{Theorem}{thm:length-lower}. The second follows from
\namedref{Theorem}{thm:tower}, by letting a common threshold increase
to \(\vartheta_s\). The two upper bounds are
\namedref{Theorem}{thm:fixed-length} and its final gap estimate.
At length two \namedref{Theorem}{thm:diophantine-rate} gives the error
bound, and \namedref{Theorem}{thm:global-ratio} gives the supremum over
the primes. \namedref{Theorem}{thm:six-crossings} proves the six values.
The only cases of this statement requiring a machine calculation
in these proofs are the two exact values at \(p=11,13\).
\end{proof}

\begin{corollary}[Separating lengths]\label{cor:length-separation}
For \(p\ne3\) one has \(\rho_3(p)>\rho_2(p)\). For every prime
\(\rho_4(p)>\sup_{\ell\ \mathrm{prime}}\rho_2(\ell)\).
\end{corollary}
\begin{proof}
At \(p\ne3\), \namedref{Theorem}{thm:global-ratio} gives
\(\rho_2(p)\le5/12\). The left side of \eqref{eq:triple-root} at
\(5/12\) is \((125-3)/64=61/32<2\), so the assertion follows
from \namedref{Theorem}{thm:triple-lower}. By \eqref{eq:tower-vol},
\[
 J_4(3/7)=\frac{(12/7)^4-4(5/7)^4}{24}
         =\frac{4559}{14406}<\frac13 .
\]
Thus \(\vartheta_4>3/7\), giving the second assertion.
\end{proof}

Here is a quantitative consequence for the auxiliary-polynomial
question. If a nonzero polynomial of weight at most \(D\) meets
three transverse directional orders at least
\((1/2-\varepsilon)D\), where \(0<\varepsilon<1/2\), then
\[
             \eta_s(p)\le \frac{8\varepsilon}{1+2\varepsilon}.
\]
Indeed any nonzero homogeneous component has the same absolute order
bounds. Apply \namedref{Theorem}{thm:fixed-length} to that component and
solve \(\varepsilon\ge \eta_s(p)/(2(4-\eta_s(p)))\).
If this is possible for unbounded primes at fixed \(s\), the limit
of the second term defining \(\eta_s\) gives the necessary condition
\[
              s\ge 1+\log_2\left(\frac{1+2\varepsilon}
                                             {8\varepsilon}\right).
\]
Conversely \(s>1+(\kappa/\varepsilon)^2\) is sufficient for the
three directional conditions alone for every prime and all sufficiently
large weights, by \namedref{Theorem}{thm:length-lower}. The threshold on
the weight is made explicit in \namedref{Corollary}{cor:explicit-weight}.
These bounds address the order requirement of
\cite[Proposition~3.1(i)]{OpenAI}. The prescribed-point and
power-substitution requirements of that proposition are additional
constraints. In particular the sufficient length just obtained does
not replace the length in that proposition.

\section{Simultaneous interpolation at arbitrary orders}
\label{sec:multi-interpolation}

We give an exact dimension algorithm for several directions at once.
It works on the full space of polynomials at any Witt length. It also
works on the smaller invariant ring at length two. The distinction
matters because passage to invariants preserves existence but can
change the dimension. The method is the classical polynomial module
approach to interpolation of Van Barel and Bultheel \cite[pp.~451--461]{VBB}.
For minimal interpolation bases with degree shifts and fast
algorithms see Jeannerod, Neiger, Schost and Villard \cite[Problem~1 and Theorems~1.4--1.5]{JNSV}.
We give the elementary successive updates and prove how to encode
the Witt conditions.

\subsection{A polynomial module with prescribed local coordinates}

Let \(k\) be any field, let \(r\) be an indeterminate, and fix
\(m\ge1\) and nonnegative integers \(w_1\le\cdots\le w_m\).
For a polynomial column \(f=(f_1,\ldots,f_m)^{\mathsf T}\), put
\[
   \deg_{\boldsymbol w} f=\max_j(\deg f_j+w_j),
   \qquad \deg 0=-\infty .
\]
Choose distinct \(\lambda_1,\ldots,\lambda_b\in k\).
For each \(i\) choose an \(m\)-by-\(m\) polynomial matrix
\(A_i(r)\) with \(\det A_i(\lambda_i)\ne0\), and nonnegative
integers \(e_{ij}\) for \(1\le j\le m\). Define
\[
 \mathcal M=\{ f\in k[r]^m:
       (r-\lambda_i)^{e_{ij}}\mid (A_if)_j\text{ for all }i,j\},
 \qquad \mathcal M_D=\{f\in\mathcal M:\deg_{\boldsymbol w} f\le D\}.
\]
Write \(U=\sum_i\max_j e_{ij}\), \(V=\sum_{i,j} e_{ij}\), and
\(a_+=\max(a,0)\) for real \(a\).

\begin{proposition}[Shifted interpolation degrees]\label{prop:interp-degrees}
There is a basis \(f^{(1)},\ldots,f^{(m)}\) of \(\mathcal M\)
over \(k[r]\) with degrees
\(\delta_j=\deg_{\boldsymbol w}f^{(j)}\) in nondecreasing order
such that, for all integers \(D\),
\begin{equation}\label{eq:interp-dimension}
 \dim_k\mathcal M_D=\sum_{j=1}^m(D+1-\delta_j)_+,
 \qquad
 \sum_{j=1}^m\delta_j=\sum_{j=1}^m w_j+V .
\end{equation}
The ordered degrees are uniquely determined by the dimensions and
satisfy \(w_j\le\delta_j\le w_j+U\). In particular
\(\dim_k\mathcal M_D=m(D+1)-\sum_j w_j-V\) for
\(D\ge w_m+U-1\).
\end{proposition}

\begin{proof}
For a nonzero column \(v\) of shifted degree \(a\), let its
leading column have entry \([r^{a-w_j}]v_j\) at index \(j\),
with negative powers interpreted as zero. Start with the standard
basis of \(k[r]^m\). Its leading columns are independent. We impose
the conditions one power at a time, maintaining a basis of the
current solution module with independent leading columns.

Suppose the exponent at \((i,j)\) is currently \(h<e_{ij}\).
For a current solution \(v\), define
\[
   \Lambda(v)=
   \left.\frac{(A_iv)_j}{(r-\lambda_i)^h}\right|_{r=\lambda_i}.
\]
The next condition is \(\Lambda(v)=0\), and for any polynomial
\(a\) we have \(\Lambda(av)=a(\lambda_i)\Lambda(v)\).
The functional is nonzero on the current module. Indeed, if
\(\varepsilon_j\) is the \(j\)th standard column, the column
\[
 (r-\lambda_i)^h\operatorname{adj}(A_i)\varepsilon_j
           \prod_{l\ne i}(r-\lambda_l)^{\max_c e_{lc}}
\]
satisfies every current condition. At \(i\) this follows from
\(A_i\operatorname{adj}(A_i)=(\det A_i)I_m\), and at other
points it follows from the product. Its image under \(\Lambda\)
is nonzero by the determinant assumption and distinctness.

Write \(v_1,\ldots,v_m\) for the current basis. Among indices with
\(\Lambda(v_a)\ne0\), choose \(a\) of least shifted degree.
Replace the other columns by
\[
   v'_l=v_l-\frac{\Lambda(v_l)}{\Lambda(v_a)}v_a
       \quad(l\ne a),
   \qquad v'_a=(r-\lambda_i)v_a .
\]
All these columns satisfy the new condition. To see that they form a
basis, first keep \(v_a\) unchanged and perform the subtractions.
This is an invertible change of basis. In these coordinates an element
satisfies the new condition precisely when the coefficient of
\(v_a\) vanishes at \(\lambda_i\), which is equivalent to its
divisibility by \(r-\lambda_i\). This proves both spanning and
independence after the final multiplication.

If \(v_l\) has smaller shifted degree than \(v_a\), its discrepancy
\(\Lambda(v_l)\) was zero. A larger degree leaves its leading
column unchanged under subtraction. For equal degrees the leading
columns undergo an elementary subtraction. Multiplication of \(v_a\)
increases its degree by one and preserves its leading column.
Consequently leading columns stay independent and the degree sum
increases by exactly one. After \(V\) updates, reorder by degree.
This proves the degree sum in \eqref{eq:interp-dimension}.

For polynomial coefficients \(a_j\), not all zero, put
\(B=\max_j(\deg a_j+\delta_j)\). The leading column at degree
\(B\) of \(\sum_j a_jf^{(j)}\) is a linear combination of the
leading columns of the maximizing indices, with their nonzero
leading scalar coefficients. Independence prevents cancellation.
Hence the degree is exactly \(B\). It follows that the allowed
\(a_j\) at degree bound \(D\) have independent degree bounds
\(D-\delta_j\), giving the dimension formula. Its first difference
at \(D\) counts the \(\delta_j\le D\). More explicitly, for
\(h_D=\dim_k\mathcal M_D\) we get
\[
 h_D-h_{D-1}=\#\{j:\delta_j\le D\},\qquad
 h_D-2h_{D-1}+h_{D-2}=\#\{j:\delta_j=D\}.
\]
This recovers the multiplicity of every degree, proving uniqueness.

Finally every column of shifted degree at most \(D\) is supported
on the indices with \(w_j\le D\). Taking \(D=\delta_j\) and the
first \(j\) basis columns gives \(w_j\le\delta_j\) by linear
independence over \(k(r)\). In the other direction let
\(P=\prod_i(r-\lambda_i)^{\max_c e_{ic}}\).
The \(j\) independent columns \(P\varepsilon_l\), \(1\le l\le j\),
belong to \(\mathcal M\) and have shifted degree at most \(w_j+U\).
By the degree identity just proved they are combinations of basis
columns of degree at most \(w_j+U\). There must be at least \(j\)
such columns, giving \(\delta_j\le w_j+U\). The asserted stable
formula follows by removing the positive parts.
\end{proof}

\subsection{All upper coordinates at any Witt length}

Let \(s\ge1\) and let the field have characteristic \(p\).
Take finitely many invertible homogeneous polynomial changes from
\((X,Y)\) to pairs \((U_i,V_i)\) of length \(s\), with homogeneous
polynomial inverses. Here each slot of index \(a\) has weight
\(p^a\) in either direction of the change. Suppose the nonzero
linear forms \((U_i)_0\) in \(x=X_0,y=Y_0\) are pairwise
nonproportional. This includes the three charts of the Witt sum.
Prescribe arbitrary nonnegative orders \(t_i\) in the \(U_i\).
Fix a nonnegative integer \(C\). The upper weight of a monomial is
the contribution to its weight from slots with index at least one.

\begin{corollary}[The full space with a fixed upper weight bound]
\label{cor:interp-full}
List all monomials in the upper slots of the two vectors of upper
weight at most \(C\), including the constant monomial, in order of
nondecreasing weight \(w_j\). In the corresponding list for the
\(i\)th chart let \(h_{ij}\) be the contribution to \(w_j\)
from upper slots of \(U_i\). There are interpolation matrices as
above with exponents
\[
                e_{ij}=(t_i-h_{ij})_+ .
\]
With these data, \eqref{eq:interp-dimension} gives the dimension of
the full space of weight \(D\) and upper weight at most \(C\)
satisfying the prescribed orders. Taking \(C=D\) removes the upper
weight restriction. For fixed \(C\) a single list of degrees
works simultaneously for every \(D\ge0\).
\end{corollary}

\begin{proof}
Choose a linear form \(H(x,y)\) not proportional to any
\((U_i)_0\) and another linear form \(J\) independent of \(H\).
If necessary, choose these after a field extension. Every dimension
in question is unchanged because the original coefficient conditions
are homogeneous linear equations over \(k\), whose matrix rank is
preserved under extension by the minor criterion.

On setting \(H=1\), put \(r=J/H\) and use upper slots divided
by \(H^{p^a}\) at index \(a\). A polynomial of weight \(D\)
divided by \(H^D\) has a unique expansion in the listed normalized
monomials with polynomial coefficients \(f_j(r)\) of degrees at
most \(D-w_j\). Conversely the homogeneous binary coefficient of
monomial \(j\) is recovered as \(H^{D-w_j}f_j(J/H)\) when
\(w_j\le D\). Higher weights have zero coefficient.

Rewrite each listed monomial in normalized coordinates of chart
\(i\) by its polynomial inverse change. Since each slot of weight
\(p^a\) is replaced by terms of that same total weight, their upper
weight is at most \(p^a\). Thus all expansions stay in the list.
Their coefficient columns form the matrix \(A_i(r)\). The forward
change gives its polynomial inverse by the same argument. In
particular its determinant is a unit.

Write \((U_i)_0/H=c_i(r-\lambda_i)\) with \(c_i\ne0\).
The \(\lambda_i\) are distinct by assumption. In the \(i\)th
chart the upper monomial of index \(j\) already contributes
\(h_{ij}\) to the order. Its homogeneous binary coefficient must
therefore be divisible by \((U_i)_0^{(t_i-h_{ij})_+}\).
Indeed, expansion in the two independent first slots tests precisely
the exponent of \((U_i)_0\) term by term. Since \(H\) is coprime
to this linear form, division by the power of \(H\) used in
normalization preserves that divisibility test. It becomes the
congruence at \(\lambda_i\) on \((A_i f)_j\), as required.
\end{proof}

\subsection{Interpolation in a single fibre variable}

Let \(x,y,L\) have weights \(1,1,d\) with \(d\ge1\).
Choose \(H,J\) as above and put \(r=J/H\), \(T=L/H^d\).
Fix \(n\ge0\) and write a normalized form of degree at most \(n\)
in \(T\) as \(\sum_{j=0}^n f_j(r)T^j\). The shifts are now
\(w_j=dj\), indexed from zero. At each distinct \(\lambda_i\)
choose a polynomial \(b_i(r)\), a positive integer \(q_i\)
and a nonnegative order \(t_i\). Give \(r-\lambda_i\) weight one
and \(T-b_i(r)\) weight \(q_i\) for the local order. The full list
of tests for this order is
\begin{equation}\label{eq:interp-single}
 \sum_{j=h}^n\binom jh b_i(r)^{j-h}f_j(r)
    \equiv0\pmod{(r-\lambda_i)^{(t_i-q_i h)_+}},
       \qquad 0\le h\le n .
\end{equation}
Indeed, expanding \(T^j=((T-b_i)+b_i)^j\) gives the displayed
coefficient of \((T-b_i)^h\). These triangular matrices have
diagonal one, so \namedref{Proposition}{prop:interp-degrees} applies with
\[
       V=\sum_i\sum_{h=0}^n(t_i-q_i h)_+ .
\]
This computation uses binomial coefficients in the field and remains
valid when ordinary derivatives lose information. For length two
take \(d=2p\), \(q_i=p\) and use the fibre translations
\(0,0,y^p B_p(x,y)/H^{2p}\) in the charts of \(X,Y,S\),
respectively, by \namedref{Lemma}{lem:global-orders}.

\begin{example}[The two degrees at the first example of Eto]
\label{ex:interp-three}
Take \(p=3\), \(n=1\), \(t_i=3\), \(H=x-y\), \(J=x\).
Then \(y/H=r-1\) and the three centres are \(0,1,-1\).
The tests at the first two points give
\[
      f_0=R A,\qquad R=r^3(r-1)^3,\qquad f_1=B
\]
for polynomials \(A,B\). Put \(h=r+1\).
Since \(B_3(x,y)=xy(x+y)\), the third translation is
\(b_3=(r-1)^4r(2r-1)\). Modulo \(h^3\) we have
\[
    b_3/R=(r-1)(2r-1)/r^2
        =(1+h)(-h)/(1-h)^2\equiv-h .
\]
Here \((1-h)^{-2}\equiv1+2h+3h^2\) modulo \(h^3\).
The third equation is therefore \(A\equiv hB\pmod{h^3}\).
Writing \(A=hB+h^3 C'\), we obtain
\[
 (f_0,f_1)^{\mathsf T}=
 (B+h^2C')(Rh,1)^{\mathsf T}-C'(0,h^2)^{\mathsf T}.
\]
Both displayed generators satisfy the equations and are independent.
For shifts \((0,6)\) their degrees are \(7,8\) with independent
leading columns. The dimension is \((D-6)_++(D-7)_+\) in this
fibre degree range. The first generator recovers the weight-seven
line of \cite[Example~4.1]{Eto}. In fact, with \(z=x+y\), we have
\(r+1=(2x-y)/H=-z/H\) and \(R=x^3y^3/H^6\). Hence
\[
 H^7\bigl(R(r+1)+T\bigr)=-x^3y^3z+(x-y)L=-F_*,
\]
where \(F_*\) is the form in the proof of
\namedref{Theorem}{thm:pointwise}. For \(D\ge12\) the restriction
\(n=1\) excludes possible higher powers of \(L\).
\end{example}

\section{Directions with the same first slot}
\label{sec:coincident}

Several Witt directions can reduce to the same line in the first
slots. We first explain how to retain all constraints in that case.
We then give a closed dimension formula for last-slot translations
and a sharp criterion for a family of lifts to force divisibility
by an ordinary power.

\subsection{Repeated centres in the interpolation algorithm}

Keep the notation of \namedref{Proposition}{prop:interp-degrees} but allow
coincidences among the \(\lambda_i\). For each distinct centre
\(\lambda\), put
\[
 h_\lambda=\max_{i:\lambda_i=\lambda}\max_j e_{ij},
 \qquad R_{\lambda,a}=k[r]/(r-\lambda)^a
\]
with \(R_{\lambda,0}=0\). Define the \(k\)-linear map
\[
 \Phi_\lambda:R_{\lambda,h_\lambda}^m
  \longrightarrow
  \bigoplus_{i:\lambda_i=\lambda}\ \bigoplus_{j=1}^m R_{\lambda,e_{ij}},
 \qquad
 f\longmapsto\big((A_i f)_j\bmod (r-\lambda)^{e_{ij}}\big)_{i,j}.
\]
It is well defined since each exponent is at most \(h_\lambda\).

\begin{corollary}\label{cor:interp-repeat}
The conclusions of \namedref{Proposition}{prop:interp-degrees} and
\namedref{Corollary}{cor:interp-full} extend to repeated centres with
\[
      U=\sum_\lambda h_\lambda,\qquad
      V=\sum_\lambda\dim_k\operatorname{im}\Phi_\lambda.
\]
\end{corollary}
\begin{proof}
At each step, if all basis discrepancies vanish, the functional
vanishes on the whole current module by the evaluation identity
for polynomial multiples. In that case skip the basis update.
Every other step increases the degree sum by one and has codimension
one in the current module, since it is the kernel of a nonzero
scalar functional. Thus the number of updates is the codimension
of the final module in \(k[r]^m\). Reduction modulo the powers
\((r-\lambda)^{h_\lambda}\) maps the ambient module onto the
direct sum of the source spaces by the Chinese remainder theorem.
Explicitly, for \(h_\lambda>0\) the polynomial
\(P_\lambda=\prod_{\mu\ne\lambda}(r-\mu)^{h_\mu}\) is a unit
modulo \((r-\lambda)^{h_\lambda}\). Multiplying by a polynomial
representative of its inverse gives a polynomial congruent to one
at this factor and zero at every other factor. Weighting arbitrary
lifts of residue columns by these polynomials and adding gives a
simultaneous lift. Factors with \(h_\lambda=0\) impose no condition.
Postcomposing with the maps \(\Phi_\lambda\) gives kernel
\(\mathcal M\) and image of dimension \(V\). This proves the
degree sum. The degree bounds follow using
\(P=\prod_\lambda(r-\lambda)^{h_\lambda}\). All remaining
arguments use only independence of leading columns and the
normalization by a linear form avoiding the distinct centres.
\end{proof}

\subsection{An exact dimension formula for translations in the last slot}

Fix a Witt length \(s\ge2\), put \(m=s-1\), \(P=p^m\), and write
\(x=X_0\), \(y=Y_0\). For \(\tau\in k\) let
\(A(\tau)=(0,\ldots,0,\tau)\) have length \(s\). Choose a
nonempty finite set \(\Gamma\subset k\). In the chart
\((U_\tau,Y)\), where \(U_\tau=X+A(\tau)Y\), prescribe
a nonnegative integer order \(t_\tau\) in the first vector.

For \(\alpha\in\mathbb Z_{\ge0}^m\) write
\[
   X_{<m}^{\alpha}=\prod_{i=0}^{m-1}X_i^{\alpha_i},
   \qquad j(\alpha)=\sum_{i=0}^{m-1}p^i\alpha_i .
\]
For nonnegative integers \(j\) put
\[
  d_\tau(j)=\max\{0,\lceil(t_\tau-j)/P\rceil\},\qquad
  Q_j=\prod_{\tau\in\Gamma}(X_m+\tau y^P)^{d_\tau(j)},
  \qquad b(j)=P\sum_{\tau\in\Gamma}d_\tau(j).
\]
Finally let \(c_s(n)\) be zero for \(n<0\) and otherwise the
coefficient of \(T^n\) in
\[
       \frac{1}{1-T^{P}}\prod_{i=0}^{s-1}\frac{1}{1-T^{p^i}} .
\]

\begin{theorem}[Different lifts in the final slot]\label{thm:lift-dim}
Write a weight-\(D\) form uniquely as
\(F=\sum_\alpha X_{<m}^{\alpha} H_\alpha(X_m,Y)\).
The prescribed orders hold if and only if
\(Q_{j(\alpha)}\mid H_\alpha\) for every \(\alpha\).
The dimension of the solution space is
\[
   \sum_{\alpha:\,j(\alpha)\le D}
         c_s\big(D-j(\alpha)-b(j(\alpha))\big).
\]
If all orders equal \(t\ge1\), the least weight of a solution
having some nonzero \(H_\alpha\) with \(j(\alpha)<t\) is
\[
                       t-\min(t,P)+P\,|\Gamma|.
\]
\end{theorem}
\begin{proof}
The coordinates of \(A(\tau)Y\) below index \(m\) vanish.
In the universal ghost equations its last coordinate before
reduction is \(\tau \mathsf w_m(Y)\), since the ghost coordinate
of \(A(\tau)\) there is \(p^m\tau\) and that of the product
is \(p^m\) times the last slot. Reduction gives \(\tau y^P\).
Adding a vector with all lower coordinates zero leaves the earlier
slots unchanged and adds the last slots, again by the ghost equations.
Thus \((U_\tau)_m=X_m+\tau y^P\).

For a fixed lower monomial, the expansion of its coefficient in
powers of \((U_\tau)_m\) must start at exponent at least
\(d_\tau(j(\alpha))\), since each such power contributes \(P\)
per unit of exponent. Distinct lower monomials are independent.
The factors \(X_m+\tau y^P\) are distinct monic irreducibles
in the polynomial ring \(k[Y,X_m]\), since the quotient by each
is \(k[Y]\). Unique factorization makes the separate divisibilities
equivalent to divisibility by their indicated product. After division
the remaining coefficient has weight \(D-j(\alpha)-b(j(\alpha))\).
The generating function counts its monomials in \(X_m,Y\), proving
the formula.

For the last claim put \(a=t-j\) with \(1\le a\le t\).
The least possible weight at this \(j\) is
\(t-a+P|\Gamma|\lceil a/P\rceil\), attained by \(x^j Q_j\).
When \(t<P\) it is minimized at \(a=t\). When \(t\ge P\), put
\(l=\lceil a/P\rceil\). Then \(a\le Pl\), and the weight is
at least \(t+Pl(|\Gamma|-1)\ge t+P(|\Gamma|-1)\), with equality
at \(a=P\). This proves the assertion.
\end{proof}

\begin{corollary}\label{cor:one-truncation}
The dimension formula of \namedref{Theorem}{thm:lift-dim} applies to
any finite nonempty list of primitive Witt rows whose truncations
to length \(s-1\) agree up to unit multiples. Here primitive means
that at least one coefficient is a unit. Repeated directions up to
units are counted once with the largest prescribed order.
\end{corollary}
\begin{proof}
Use one row as the first new coordinate \(X\). Since it has a unit
entry, one of the original coordinate rows completes it to an
invertible matrix. Call the complementary coordinate \(Y\).
In this basis each row has the form \(aX+bY\), with \(a\) a unit
and \(b\) having zero truncation to length \(s-1\). Indeed,
reducing the basis change preserves invertibility, and the reduced
row is a unit multiple of \((1,0)\). A Witt vector is a unit if
and only if its first slot is nonzero. By
\namedref{Lemma}{lem:directions} we can divide by \(a\) and use \(Y\)
as complement. The ratio \(b/a\) has zero truncation and so equals
\(A(\tau)\) for a unique \(\tau\in k\). These changes
preserve total weight and identify the order constraints with those
of the theorem, combining equal directions by the maximum order.
\end{proof}

\subsection{When a finite family forces ordinary divisibility}

Let \(C\ge0\) be an integer. Here the bound \(C\) applies to the
upper slots of \(X\) alone. The upper slots of \(Y\) are unrestricted.
Define
\[
 \mathcal I_C=\left\{\alpha\in\mathbb Z_{\ge0}^{s-1}:
                      \sum_{i=1}^{s-1}p^i\alpha_i\le C\right\}.
\]
For \(a=(a_1,\ldots,a_{s-1})\in k^{s-1}\), set
\(A_a=(0,a_1,\ldots,a_{s-1})\) and \(U_a=X+A_aY\).
Let \(\mathcal A\subset k^{s-1}\) be a nonempty finite set.
Write \(a^\alpha=\prod_{i=1}^{s-1}a_i^{\alpha_i}\) and define
the evaluation matrix
\[
           M_C(\mathcal A)=(a^\alpha)_{a\in\mathcal A,\,\alpha\in\mathcal I_C}.
\]

\begin{theorem}[Separation of the lifts]\label{thm:separate-lifts}
Fix any \(t\ge1\). The following two statements are equivalent.
\begin{enumerate}
\item The matrix \(M_C(\mathcal A)\) has full column rank over \(k\).
\item For every homogeneous form \(F\) of arbitrary weight in which
each monomial has upper \(X\)-weight at most \(C\), order at least
\(t\) in every chart \((U_a,Y)\), \(a\in\mathcal A\), is equivalent
to \(x^t\mid F\).
\end{enumerate}
If \(|k|\ge1+\lfloor C/p\rfloor\), the least size of a family with
this property is \(|\mathcal I_C|\). If \(k\) is finite and
\(|k|\le\lfloor C/p\rfloor\), no such family exists.
\end{theorem}

\begin{proof}
First test order one. For each chart it is equivalent to vanishing
after setting every slot of \(U_a\) to zero. Thus put \(X=-A_aY\).
In particular \(x=0\). Over the field \(K=k(Y_0,\ldots,Y_{s-1})\)
the vector \(Y\) is a unit. Multiplication by \(-Y\) restricts to
a polynomial automorphism of vectors with zero first slot, with
inverse multiplication by \(-Y^{-1}\). These maps preserve the
weights in the variable vector. Indeed, over a universal integral
ring the ghost product identity and induction on the slot index
show that the output slot of index \(i\) is homogeneous of weight
\(p^i\) in the input vector. The assertion survives reduction
modulo \(p\), specialization of the multiplier and setting the
first input slot to zero. Consequently substitution by this
automorphism acts invertibly on the \(K\)-space with monomial
basis indexed by \(\mathcal I_C\). Evaluation of a polynomial in
the upper slots of \(X\) at the upper slots of \(-A_aY\) has the
same rank over \(K\) as \(M_C(\mathcal A)\), whose rank does not
change over \(K\) by the minor criterion.

Assume full rank. If every chart has order at least one, evaluate
\(F|_{x=0}\) at those upper slots. All values vanish, so the
polynomial is zero over \(K\). It is already zero over \(k[Y]\)
by injectivity into \(K\). Hence \(x\mid F\). The first slot
of every \(U_a\) is \(x\), so division by \(x\) decreases each
order by exactly one for a nonzero polynomial, leaving its upper
\(X\)-weight bound unchanged. Induction proves divisibility by
\(x^t\). Conversely \(x^t\) itself has order \(t\) in each
chart, so every multiple satisfies the prescribed inequalities.

If rank fails, take a nonzero polynomial in the kernel of the
evaluation map at the upper slots of \(-A_aY\) over \(K\).
Clear denominators in \(Y\). The result is independent of \(x\),
has upper \(X\)-weight at most \(C\), and vanishes at every
substitution \(X=-A_aY\). Each substitution is homogeneous in
\(Y\), so the same vanishing holds for each homogeneous component
of the result. Choose a nonzero component \(G\). Then
\(x^{t-1}G\) has order at least \(t\) in all the charts, while
\(x^t\) does not divide it. This proves the equivalence.

Full column rank requires at least \(|\mathcal I_C|\) rows.
For attainability we use Newton interpolation on a lower set,
as surveyed in \cite[\S\S3.2 and~4]{Neidinger}. In detail, for each \(i\) choose distinct elements
\(c_{i,0},\ldots,c_{i,\lfloor C/p^i\rfloor}\) of \(k\).
Use the points \((c_{i,\beta_i})_{i=1}^{s-1}\) for
\(\beta\in\mathcal I_C\). Replace the monomial basis in variables
\(Z_i\) by the polynomials
\[
             N_\alpha(Z)=\prod_{i=1}^{s-1}
                        \prod_{j=0}^{\alpha_i-1}(Z_i-c_{i,j}).
\]
Their leading monomials are \(Z^\alpha\), and every other monomial
has componentwise smaller or equal exponents, with at least one
strict inequality. Ordering by total exponent sum makes the change
of basis triangular with diagonal one. The evaluation of
\(N_\alpha\) at the point indexed by \(\beta\) vanishes unless
\(\beta_i\ge\alpha_i\) for every \(i\), and is nonzero at
\(\beta=\alpha\). In the same order the evaluation matrix is
triangular with nonzero diagonal. This proves attainability.
Finally, for a finite field of size \(q\le\lfloor C/p\rfloor\),
the nonzero polynomial \(Z_1^q-Z_1\) has allowed weight and
vanishes on every possible point. Full column rank is impossible.
\end{proof}

\section{Simultaneous power conditions at length three}
\label{sec:three-powers}
The auxiliary polynomial of \cite[Proposition~3.1]{OpenAI} must
have large order, acquire powers of a divisor under substitution,
retain divisibility under small increments and take a nonzero value
at a prescribed point. We now impose conditions for all exponents
in each of three charts. \namedref{Theorem}{thm:joint3} and
\namedref{Proposition}{prop:block-rank} use the invariant presentation
of \namedref{Theorem}{thm:triple-ring}. \namedref{Corollary}{cor:joint3-jets}
also uses the high-index estimate of \cite[Lemma~3.4, p.~15]{OpenAI}.
Yao's count \cite[Prop.~3.1, pp.~6--9]{Yao} motivates keeping
track of each multiplicity. \namedref{Theorem}{th:main} below counts
positions in a system of equations. Here polynomial divisibility
determines the rank within each invariant block.

Theorems~\ref{thm:unequal-detector-pair} and
\ref{thm:profile-jets} give a separate construction, with no
exceptional ordinary targets, in the three specific directions
of a sum. \namedref{Proposition}{prop:profile-balance} compares the
leading divisor and degree contributions. The comparison leaves
further costs for the arithmetic argument, addressed in \namedref{Section}{sec:consequences}. Parameters in the two
constructions are local to their respective sections.

Recall that the base of a Witt vector is its slot of index zero.
A unit has nonzero base and the multiplicative identity is
\(1=(1,0,\ldots,0)\). Multiplication in slot \(j\) is homogeneous
of weight \(p^j\) separately in each vector by induction in the
ghost identities. Degree means weighted degree. A target is a pair
of geometric points of the Witt scheme. A jet through weight \(r\)
consists of the coefficients of increment monomials of weight at
most \(r\) under Witt addition. Every finite decimal denotes its
exact rational value.

Throughout the section \(p\) is odd, \(P=p^2\), \(K\) is an
algebraically closed field of characteristic \(p\) and we use length-three Witt vectors over \(K\).
A chart is an invertible linear Witt change of two vector variables,
with the first new variable denoted by \(X\) and the second by \(Y\).
Slot \(i\) has weight \(p^i\). The first-variable order in a chart is
the least \(X\)-weight in the corresponding polynomial. For a
polynomial \(F\) expressed in this chart write
\[
 v_e(F)=v_{G_0}\big(F(G^e Z,Y)\big)
\]
for the divisibility order in the base slot of an independent Witt
variable \(G\), with \(Z,Y\) also independent. We put the valuation
of zero equal to \(+\infty\). All powers and products of vectors in
substitutions use Witt operations.

\begin{theorem}[Three charts and every power]\label{thm:joint3}
For every sufficiently large \(D/P\), uniformly over odd primes
and triples of charts, there exists a nonzero homogeneous form
of weight \(D\) satisfying
\[
  \operatorname{ord}_X F\ge 0.41D,\qquad
  v_e(F)\ge 0.41(e-1)D\quad(e\ge1)
\]
in each chart. There also exists a possibly different nonzero
homogeneous form of the same weight satisfying, in each chart,
\[
 \begin{aligned}
  \operatorname{ord}_X F&\ge 0.42418D,\\
  v_2(F)&\ge 0.197159D,\\
  v_e(F)&\ge (0.42418e-2/3)D\quad(e\ge3).
 \end{aligned}
\]
\end{theorem}

The first estimate imposes the same saving per unit of excess
multiplicity \(e-1\) for all powers. It exceeds the limiting
directional ratio \(1/\sqrt6\) at length two from
\namedref{Theorem}{thm:diophantine-rate}. The second estimate allows the loss in the
power condition to grow with \(e\), as in
\cite[Proposition~3.1]{OpenAI}.

\subsection{A one-variable polynomial for each block}
Use the subspace of forms invariant under simultaneous multiplication
by all principal units \((1,\alpha,\beta)\), with formal parameters
\(\alpha,\beta\). This space is preserved by every chart because
scalar multiplication commutes with the linear changes. Write
\(x=X_0,\ y=Y_0\). By \namedref{Theorem}{thm:triple-ring} a basis in weight
\(D\) consists of
\[
 x^i y^j L^h A^a B^b,\qquad
 L=y^pX_1-x^pY_1,\qquad A=y^{3P}(X/Y)_2,\qquad B=x^{3P}(Y/X)_2,
\]
where the exponents are nonnegative integers,
\(h<2p\) and \(i+j+2ph+3P(a+b)=D\).
The two rational expressions for \(A,B\) are polynomials and
\(x^P A+y^P B=L^{2p}\). These statements follow as well by
localizing at \(x\) and \(y\), expressing the invariants through
\(X/Y\) and \(Y/X\) respectively, and using the monic relation
for \(L\) to intersect the two free modules, as proved in the
cited theorem.

On the open set \(y\ne0\) an invariant homogeneous form satisfies
\[
                      F(X,Y)=y^D F(X/Y,1).
\]
Indeed \(Y\) is the product of its Teichm\"uller factor \([y]\)
and a principal unit. Multiplication by \([y]\) scales slot \(i\)
by \(y^{p^i}\). Thus we may set \(Y=1\), the Witt unit, for both
the order and power tests. For the order, after rescaling, the map
\(X\mapsto X/Y\) preserves \(X\)-weights and is invertible over
the function field in \(Y\). For the power test replace \(Z\) by
\(Z/Y\), also an invertible change over that field independent of \(G\).

At \(Y=1\) put \(X=(x,l,c)\), so that \(L=l\), \(A=c\),
\(B=l^{2p}-x^Pc\). Group the basis by
\[
 m=i+ph+P(a+2b),\qquad h,\qquad n=a+b.
\]
The \(X\)-weight is \(m\). Write \(w=ph+2Pn\).
The block with these three indices has the expression
\begin{equation}\label{eq:joint-block}
           x^{m-w} l^{h+2pn} Q(T),\qquad
           T=\frac{x^P c}{l^{2p}}.
\end{equation}
Here \(Q\) ranges over the polynomials of degree at most \(n\)
divisible by \(T^{a_0}(1-T)^{b_0}\), where
\[
 a_0=\max\{0,\lceil(w-m)/P\rceil\},\qquad
 b_0=\max\{0,\lceil(w-D+m)/P\rceil\}.
\]
Indeed \(i=m-w+Pa\), \(j=D-m-w+Pb\), so the allowed coefficients
are those of \(T^a(1-T)^{n-a}\) with \(a_0\le a\le n-b_0\).
After removal of the two common factors the remaining polynomials
are independent by their distinct orders at zero, and their number
is \(n-a_0-b_0+1\) when \(a_0+b_0\le n\). This proves the assertion,
also explaining the apparent denominators in \eqref{eq:joint-block}.
An empty block has dimension zero.

\begin{lemma}[Power valuation of a block]\label{lem:joint3}
For \(p\nmid e\), set \(d_e=(e-1)/(2e)\) in \(K\) and let
\(\nu_{d_e}(Q)\) be the order at \(d_e\). For a nonzero invariant
homogeneous form,
\[
 v_e(F)=\min_{m,h,n:\,Q\ne0}
         \bigl(em-w+P\nu_{d_e}(Q)\bigr).
\]
For every \(e\ge1\) one has
\(v_e(F)\ge\min_{Q\ne0}(em-w)\). When \(p\mid e\) one also has
\(v_e(F)\ge(e-1)\operatorname{ord}_X F\).
\end{lemma}
\begin{proof}
For \(G=(g,u,v)\), the formula in characteristic \(p\) is
\[
 G^e=\left(g^e,\ e g^{p(e-1)}u,\
    g^{P(e-1)}(ev-C_e u^p)+
       \binom e2 g^{P(e-2)}u^{2p}\right),\qquad
 C_e=\frac{e^p-e}{p}\bmod p .
\]
For \(e=1\) the term with zero binomial coefficient is omitted.
To derive the formula, first factor out \([g]\) after inverting
\(g\). For the remaining principal unit \((1,U,V)\), multiplication
by \((1,U',V')\) adds the first positive slots and gives in the
last slot
\[
 V+V'+U^p(U')^p-\frac{(U+U')^p-U^p-(U')^p}{p},
\]
where the polynomial division precedes reduction. This is the
length-three product formula in \eqref{eq:triple-product}.
At the step from \(j\) to \(j+1\) the first positive slots
are \(jU,U\). Their mixed product equals \(jU^{2p}\) because
\(j^p=j\) in \(K\), giving \(\sum_{j=1}^{e-1}j=\binom e2\).
The carry is \(B_p(j,1)U^p\). Evaluate its coefficient over the
integers before reduction to obtain
\[
 \sum_{j=1}^{e-1}B_p(j,1)
   =\frac1p\sum_{j=1}^{e-1}\big((j+1)^p-j^p-1\big)
   =\frac{e^p-e}p .
\]
The ordinary last slots contribute \(eV\). Substituting
\(U=u/g^p,\ V=v/g^P\) and multiplying the last slot by
\(g^{Pe}\) proves the formula.

For \(p\nmid e\) the power map on Witt units is surjective over
\(K\). Choose a root of the base slot and solve the displayed two
triangular equations in turn, whose diagonal coefficients are units.
For this reason the valuation at \(Z=1\) is the valuation with
arbitrary \(Z\). In detail, replacing \(Z\) by \(R^e\) with \(R\)
independent preserves nonzero polynomial coefficients by density,
and \(G^eR^e=(GR)^e\). Over the function field in \(R\), the
invertible linear Witt change \(G\mapsto GR\) multiplies \(g\)
by the unit \(R_0\), preserving its divisibility order.

Now \(T\) in \eqref{eq:joint-block} becomes
\[
             d_e+g^P\frac{ev-C_e u^p}{e^{2p}u^{2p}}.
\]
Indeed the constant contribution to the quotient is
\(\binom e2/e^{2p}=(e-1)/(2e)\) in \(K\). For the prefactor,
\(p(h+2pn)=w\), so its \(g\)-order is
\[
       e(m-w)+p(e-1)(h+2pn)=e(m-w)+(e-1)w=em-w .
\] For
\(r=\nu_{d_e}(Q)\) the coefficient of its first surviving power
after multiplying by \(Q\) is a nonzero constant times
\[
               u^{h+2pn-2pr}(ev-C_eu^p)^r .
\]
At a common \(g\)-order, different \(m\)'s have distinct total
\(G\)-weights \(em\). At fixed \(m\), choose the largest \(r\)
among the terms of that order. Then \(w\) is determined, and
\(w/p=h+2pn\) determines \(h,n\) because \(0\le h<2p\).
Consequently the term of degree \(r\) in \(v\) is unique and
cannot cancel. This proves the exact formula.

When \(p\mid e\), both \(e\) and \(\binom e2\) vanish in \(K\).
The first two positive slots of \(G^e\) are therefore divisible
by \(g^{p(e-1)}\) and \(g^{P(e-1)}\), respectively. The same
bounds hold after multiplication by \(Z\), by homogeneity in each
input, so \(v_e(F)\ge(e-1)\operatorname{ord}_X F\). For the
separate bound \(em-w\), the first positive slot of \(G^e Z\)
has order at least \(p(e-1)\) and the second at least \(P(e-2)\)
whenever \(e\ge2\). Thus the factors \(L,A,B\) at \(Y=1\) have
orders at least \(p(e-1),P(e-2),2P(e-1)\), respectively.
For the last of these bounds use \(B=L^{2p}-x^P A\), since both
\(2p\cdot p(e-1)\) and \(Pe+P(e-2)\) equal \(2P(e-1)\).
For a basis monomial the resulting bound is
\[
 ei+ph(e-1)+Pa(e-2)+2Pb(e-1)
    =e\big(i+ph+P(a+2b)\big)-ph-2P(a+b)=em-w .
\]
This estimate survives summation within each block.
\end{proof}

\begin{proposition}[Exact dimensions in one chart]\label{prop:block-rank}
Fix a nonnegative integer \(t\). In the invariant space impose
order at least \(t\) and \(v_e\ge(e-1)t\) for all positive integers
\(e\). Blocks of weight \(m<t\) contribute zero. For each remaining
block start with \(c_0=a_0,\ c_1=b_0\) and all other \(c_d=0\),
indexed by \(d\in\mathbb F_p\). For \(2\le e\le p-1\) replace
\[
           c_{d_e}\ \text{by}\quad
           \max\left\{c_{d_e},
               \left\lceil\frac{(e-1)t-em+w}{P}\right\rceil\right\}.
\]
The exact dimension contributed by the block is
\[
                     \max\{0,n+1-\sum_{d\in\mathbb F_p}c_d\}.
\]
For several charts, existence of a nonzero homogeneous solution
to these orders and power tests is equivalent to existence of an
invariant one. Dimensions in different charts need not add.
\end{proposition}
\begin{proof}
By \namedref{Lemma}{lem:joint3}, multiples of \(p\) cost nothing once
\(m\ge t\). Replacing \(e\) prime to \(p\) by \(e+p\) leaves
the root \(d_e\) fixed and decreases the numerator in the
required multiplicity by \(p(m-t)\). The residue class of \(1\)
is already covered by polynomiality at \(e=1\). This leaves
exactly the replacements in the statement. At each root the
largest exponent includes all smaller ones, and different
linear factors are relatively prime. The polynomial \(Q\) must
therefore be divisible by \(\prod_d(T-d)^{c_d}\). After division
the degree bound is \(n-\sum c_d\). The basis
\(1,T,\ldots,T^{n-\sum c_d}\) for the quotient when this is
nonnegative proves the formula.

For the assertion on existence, write \(U=(1,\alpha,\beta)\)
with independent parameters. Expand a nonzero solution
\(F(UX,UY)\) as a polynomial in \(\alpha,\beta\).
Every coefficient satisfies the same conditions in every chart.
Indeed scalar multiplication commutes with the changes of chart,
preserves weights, and replaces \(G^e Z\) by \(G^e(UZ)\),
introducing no negative powers of \(G_0\). Let \(B_*\) be the
largest exponent of \(\beta\) occurring, and \(A_*\) the largest
exponent of \(\alpha\) in this top coefficient. The coefficient
of \(\alpha^{A_*}\beta^{B_*}\) is nonzero. For another principal
unit \(U'=(1,\alpha',\beta')\), the positive slots of \(UU'\)
are \(\alpha+\alpha'\) and \(\beta+\beta'\) plus a polynomial
in \(\alpha,\alpha'\) in the latter slot. In
\(F(UU'X,UU'Y)\) the selected coefficient is therefore unchanged.
Equivalently it is invariant under \(U'\). Conversely every
invariant solution belongs to the full space.
\end{proof}

The same calculation permits different thresholds in each
chart. One first forms the exact linear restriction map in each
chart, then takes the common kernel after changing bases.
For a uniform existence theorem it suffices to sum upper bounds
on their codimensions.

\subsection{The number of independent restrictions}
Set \(N=D/P\), \(\xi=m/D\) and \(u=n/N\). The normalized
dimension of a block is
\[
 \frac{(n-a_0-b_0+1)_+}{N}
       =\ell(\xi,u)+O(1/N),\qquad
 \ell(\xi,u)=\big(u-(2u-\xi)_+-(2u-1+\xi)_+\big)_+ ,
\]
where \(z_+=\max(z,0)\). The error is uniform since
\(0\le ph/P<2\) and taking a ceiling adds less than one.
The parameters range over \(0\le \xi\le1,\ 0\le u\le1/3\).
For each of the \(2p\) choices of \(h\), the meshes are \(1/D\)
and \(1/N\). Riemann summation and the displayed uniform error
show that the dimension divided by \(2pDN^2\) tends uniformly
to \(\int\ell(\xi,u)\,d\xi\,du=1/54\). Indeed for each \(u\),
writing \(v=a/N\) in the limiting region gives
\(0\le v\le u\) and \(0\le \xi-2u+v\le1-3u\). The integral
in \(\xi\) is \(u(1-3u)\), giving the stated constant.

The proportion of conditions from \(\xi<q\), for \(1/3<q<1/2\),
tends to
\[
              J_3(q)=\frac{(3q)^3-3(3q-1)^3}{6}.
\]
For clarity, the four numbers
\(1-3u-(\xi-2u+v),\,3v,\,3(u-v),\,\xi-2u+v\)
are barycentric coordinates on a standard simplex. The affine
change has constant Jacobian and \(\xi\) is their weighted sum
with coefficients \(0,1/3,2/3,1\). Taking successive spacings
of three sorted uniform variables on the unit interval gives
uniform barycentric coordinates, since the sorting map has six
branches of determinant of absolute value one. In reverse order
of the spacings the weighted sum is the average of those three
variables. For their sum below \(3q\), inclusion-exclusion in
the positive octant removes three disjoint translated simplices
of side \(3q-1\), giving the formula.

For the remaining blocks, the condition \(v_e(F)\ge b_eD\)
with \(p\nmid e\) requires divisibility of \(Q\) by
\[
 (T-d_e)^{r_e},\qquad
 r_e=\max\{0,\lceil (b_eD-em+w)/P\rceil\}.
\]
For a set of exponents the additional codimension in the block
is bounded by its dimension and by \(\sum_e r_e\). This follows
by imposing the coefficient conditions at each root separately.
For instance coinciding roots can lower the count. In particular
for the first assertion of \namedref{Theorem}{thm:joint3} take
\(q=41/100,\ b_e=(e-1)q\). The primes dividing \(e\) give no
additional restriction by \namedref{Lemma}{lem:joint3}. The limiting
upper bound for the proportion of extra conditions in one chart is
\begin{equation}\label{eq:joint-extra}
 54\int_0^{1/3}\int_q^1\min\left\{\ell(\xi,u),
            \sum_{e\ge2}\big(2u-q-e(\xi-q)\big)_+\right\}
                    \,d\xi\,du .
\end{equation}
On the boundary \(\xi=q\), take the sum in \([0,+\infty]\),
with \(\min(\ell,+\infty)=\ell\). This convention has no effect
on the integral. The upper limit as \(N\to\infty\) is at most this
integral, uniformly in the odd prime. To see this, discard the
strip \(q\le \xi<q+\delta\), charging all its monomials for
any fixed \(\delta>0\). Their proportion is \(O(\delta+1/D)\)
since blocks have size at most \(1+N/3\). Elsewhere
\[
     (b_eD-em+w)/P
           \le N(2/3-q-e\delta)+2 ,
\]
so only finitely many \(e\), bounded in terms of \(\delta\)
alone, can contribute for \(N\ge1\). Include even the terms with
\(p\mid e\) in the upper estimate. For this finite set all errors
from the ceilings and \(ph/P\) after division by \(N\) are
\(O_\delta(1/N)\). The limiting functions are continuous away
from the strip boundary and the Riemann sums converge uniformly
because both meshes are at most \(1/N\). Letting \(\delta\)
decrease to zero proves \eqref{eq:joint-extra}.

\subsection{Integration of the power constraints}
Write \(a=2u-q\), \(z=(\xi-q)/a\) on the part where the
sum in \eqref{eq:joint-extra} can be positive. Up to sets of
measure zero the range is
\[
 0<a<2C/3,\qquad 0<z<1/2,\qquad
 C=1-3q/2,\qquad B_0=q/2.
\]
The Jacobian in absolute value is \(a/2\). On this range
\(2u-\xi=a(1-z)>0\), and hence
\[
 \ell=\min\{B_0-(1/2-z)a,\ C-3a/2\}.
\]
Both entries are nonnegative since \(B_0>C/3\).
Set \(R(z)=\sum_{e\ge2}(1-ez)_+\) and
\(\beta=1/2-z\). Thus \eqref{eq:joint-extra} equals
\[
 27\int_0^{1/2} I(z)\,dz,\qquad
 I(z)=\int_0^{2C/3}
 a\min\{B_0-\beta a,C-3a/2,aR(z)\}\,da .
\]
For \(1/5\le z\le1/2\) drop the first entry from the minimum.
Integrating the second over its full range and subtracting
the excess \((C-(3/2+R)a)_+\) gives
\[
 I(z)\le\frac16\left(\frac{4C^3}{9}
                         -\frac{C^3}{(3/2+R(z))^2}\right).
\]
For \(0<z\le1/5\) the intersection of the two decreasing lines
is at \(a_*=(C-B_0)/(1+z)\). The rising line meets the first
by this point, because
\[
        R(z)(C-B_0)\ge (6/5)(C-B_0)
                        \ge 3B_0/2-(3/10)C
                        \ge 3B_0/2-\beta C .
\]
Here \(C=77/200,\ B_0=41/200\) and \(R(1/5)=6/5\).
It follows that the minimum follows the rising line first,
then the first decreasing line, and finally the second decreasing
line. Equivalently, from \(C-3a/2\) subtract the two positive
parts \((C-B_0-(1+z)a)_+\) and \((B_0-(\beta+R)a)_+\).
Using
\(\int_0^\infty a(U-Va)_+\,da=U^3/(6V^2)\)
for \(U,V>0\), this gives
\[
 I(z)=\frac16\left(\frac{4C^3}{9}
             -\frac{(C-B_0)^3}{(1+z)^2}
             -\frac{B_0^3}{(\beta+R(z))^2}\right).
\]

On \(1/(j+1)\le z\le1/j\), \(j\ge2\), we have
\(R(z)=j-1-(j(j+1)/2-1)z\).
For a positive affine function \(f\) on \([a,b]\), differentiate
\((z-a)/f(z)\) to obtain \(f(a)/f(z)^2\). Integration gives
\(\int_a^b f(z)^{-2}\,dz=(b-a)/(f(a)f(b))\), also for a
constant \(f\). At an endpoint \(z=1/j\) the formulas become
\[
 R(1/j)=\frac{(j-1)(j-2)}{2j},\quad
 \frac32+R(1/j)=\frac{j^2+2}{2j},\quad
 \beta+R(1/j)=\frac{j-2}{2}.
\]
Using the interval length \(1/(j(j+1))\) gives
\[
 \begin{aligned}
 \int_{1/5}^{1/2}\frac{dz}{(3/2+R(z))^2}
 &=\sum_{j=2}^4\frac4{(j^2+2)((j+1)^2+2)},\\
 \int_0^{1/5}\frac{dz}{(\beta+R(z))^2}
 &=\sum_{j=5}^\infty\frac4{(j-2)(j-1)j(j+1)}
   =\frac1{45}.
 \end{aligned}
\]
The last sum telescopes by taking \(4/3\) times the difference
of the reciprocals of the first and last three consecutive factors.
Also \(\int_0^{1/5}(1+z)^{-2}\,dz=1/6\).
Together the order and all power conditions in one chart have
limiting upper proportion at most
\[
\begin{aligned}
 &J_3(q)+\frac92\left(
 \frac{2C^3}9-\frac{(C-B_0)^3}6-\frac{B_0^3}{45}
       -C^3\sum_{j=2}^4\frac4{(j^2+2)((j+1)^2+2)}\right)\\
 &\hspace{24mm}=\frac13-\frac{661607}{2160000000}.
\end{aligned}
\]
The sum of the three codimensions is therefore strictly smaller
than the dimension for every sufficiently large \(D/P\).
Intersecting the three subspaces proves the first assertion of
\namedref{Theorem}{thm:joint3}.

\subsection{A separate allowance for powers}
For the second assertion put \(q=0.42418\), \(b_2=0.197159\).
On a nonempty block \(3Pn+2ph\le D\), giving \(w\le2D/3\).
\namedref{Lemma}{lem:joint3} therefore supplies all the claimed inequalities
for \(e\ge3\) from \(\xi\ge q\). For \(e=2\) the analogue of
\eqref{eq:joint-extra} has just the expression
\((b_2-2\xi+2u)_+\) in place of the sum. With
\[
 H_0=\frac{b_2}{2}-q+\frac13,\qquad a=\xi-q,\quad b=1/3-u,
\]
the positive region is \(a,b\ge0,\ a+b<H_0<0.008\).
Here \(2u>\xi\) and \(2u>1-\xi\), since \(2u>2/3-0.016\),
\(\xi<0.433\) and \(1-\xi<0.576\). Thus \(\ell=3b\).
At fixed \(a\), put \(h=H_0-a\). The integral in \(b\) is
\[
 \int_0^{2h/5}3b\,db+\int_{2h/5}^h 2(h-b)\,db
                   =\frac35h^2 .
\]
Integration over \(0\le a\le H_0\) gives \(H_0^3/5\).
The total limiting upper proportion per chart is at most
\[
          J_3(q)+\frac{54}5H_0^3
                 <\frac13-\frac1{2000000}.
\]
For an exact check, \(H_0=46397/6000000\) and
\(J_3(q)=41665972384039/125000000000000\). Thus
\[
 \frac13-J_3(q)-\frac{54}5H_0^3
   =\frac{33621755441681}{60000000000000000000}
   >\frac{30000000000000}{60000000000000000000}
   =\frac1{2000000}.
\]
Summing over three charts proves the second
assertion of \namedref{Theorem}{thm:joint3}.

\subsection{Prescribed targets and truncated jets}
For a triple of charts fix a finite list of points
\((x_1,x_2)\) in the original variables \((\mathsf X,\mathsf Y)\) with \(x_2\) a unit and the bases of \(x_1/x_2\)
pairwise distinct. For a multi-index \(\alpha\) of nonnegative
integers write \(|\alpha|_p=\alpha_0+p\alpha_1+P\alpha_2\).
For a polynomial \(f\) in a chosen chart put
\[
 v_{e,\alpha}(f)=
 v_{G_0}\bigl([\Delta^\alpha]f(G^e Z+\Delta,Y)\bigr)
\]
using an independent Witt increment \(\Delta\).

\begin{corollary}\label{cor:joint3-jets}
For each sufficiently large integer \(T_0\) and every sufficiently
large prime depending on \(T_0\), one may discard at most
\((8T_0)^8\) members of the list so that for each remaining target
and every positive multiple \(T\) of \(T_0\) there exist two polynomials
of degree at most \(D=TP\), each nonzero at the target.
In all three charts the first polynomial \(f\) has
\[
 \operatorname{ord}_X f\ge0.409D,\qquad
 v_{e,\alpha}(f)\ge0.409(e-1)D
     \quad(e\ge1,\ |\alpha|_p\le D/12000).
\]
The second polynomial \(f'\), with \(\epsilon_*=0.0759\), has
\[
\begin{aligned}
 \operatorname{ord}_X f'&\ge(1/2-\epsilon_*)D,\\
 v_{e,\alpha}(f')&\ge\big((e-1)/2-2e\epsilon_*\big)D
         \quad(e\ge1,\ |\alpha|_p\le\epsilon_* D/1200).
\end{aligned}
\]
For either conclusion alone one may discard at most \(8^3T_0^4\)
points.
\end{corollary}
\begin{proof}
We use the two invariant forms of \namedref{Theorem}{thm:joint3}
with \(D_0=T_0P\). Work separately with each one, calling it
\(F\). Put \(\theta=1/12000\) for the first construction and
\(\theta=\epsilon_*/1200\) for the second. Scale each target by
the fixed unit \(u=1/x_2\) attached to it. Then its coordinates
are \((x_1/x_2,1)\). Invariance and homogeneity give
\(F(\,\cdot\,,1)\ne0\).

By \cite[Lemma~3.4 and eq.~(3.3), p.~15]{OpenAI}, points at which
the least weight in the Witt Taylor expansion of this univariate
polynomial is at least \(\theta D_0\) have a bounded number of
distinct bases. To see the numerical bound, in that lemma put
\(A_3=T_0,\ \delta_3=\theta T_0\ge1\) and
\(\delta_2=\delta_1=1\). Its two recursions give
\(A_{i-1}=\lceil4/\delta_i\rceil(1+A_i)A_i\le8A_i^2\),
so the number of excluded bases is at most
\(A_1\le8^3T_0^4\le(8T_0)^8\). The list has distinct bases.
For any remaining point choose a coefficient of an independent
increment \(U\) of weight \(r\le\theta D_0\) in
\[
                    F(u\mathsf X+U,u\mathsf Y)
\]
that is nonzero there. Denote this polynomial coefficient by
\(f_0\). It has degree at most \(D_0\). In a chosen chart the
same expression reads \(F(uX+cU,uY+c'U)\) with fixed Witt scalars
\(c,c'\). Each term of \(X\)-weight \(m\) before the change
has joint \(X,U\)-weight at least \(m\) after it. Consequently
\(\operatorname{ord}_X f_0\ge\operatorname{ord}_X F-r\).

For precision we prove the loss in the power condition. Over the
localization at \(g=G_0\) each slot \(j\) of \(G^{-1}\) has
\(g\)-valuation at least \(-(j+1)p^j\). Indeed the slots are
\(g^{-1},-G_1/g^{2p},-G_2/g^{2P}+G_1^{2p}/g^{3P}\) by the
product law for odd \(p\). Separate homogeneity of multiplication
in each input gives the lower bound \(-3ep^j\) for slot \(j\)
of \(G^{-e}\). For an independent increment \(\Delta\) in the
chosen direction, write
\[
 u(G^e Z+\Delta)+cU
       =G^e\big(uZ+G^{-e}(u\Delta+cU)\big).
\]
Slot \(j\) of \(G^{-e}(u\Delta+cU)\) is homogeneous of weight
\(p^j\) in the two increments and its coefficients have
valuation at least \(-3ep^j\). Expand \(F(G^e Z',Y')\) in
ordinary coordinate monomials before setting
\(Z'=uZ+G^{-e}(u\Delta+cU)\), \(Y'=uY+c'U\).
All original coefficients are divisible by \(g^{v_e(F)}\).
The Witt addition polynomials introduce no denominators and the
only negative valuations arise from the increment just bounded.
In extracting a term of joint increment weight \(r+w\), the total
weight contributed by that increment is at most \(r+w\).
Therefore
\[
           v_{e,\alpha}(f_0)\ge v_e(F)-3e(r+|\alpha|_p).
\]
For \(d=T/T_0\) take the polynomial \(f_0^d\). It remains nonzero
at the target and has degree at most \(D\). In an increment
coefficient of weight at most \(\theta D\) every product of
coefficients has valuation at least
\[
              d\,v_e(F)-3e(dr+\theta D)
                    \ge d\,v_e(F)-6e\theta D .
\]
The order after taking the power is at least
\(d\operatorname{ord}_X F-\theta D\).

For the first construction \(6e\theta=e/2000\le(e-1)/1000\)
for \(e\ge2\), while the case \(e=1\) follows by polynomiality.
Also \(0.41-\theta>0.409\). For the second, \(\theta=0.00006325\), whence
\(0.42418-\theta>0.4241=1/2-\epsilon_*\) and
\(0.197159-12\theta=1/2-4\epsilon_*\).
For \(e\ge3\) the excess over the stated normalized power bound
is at least
\[
       e(0.42418-6\theta-1/2+2\epsilon_*)-1/6
         =0.0756005e-1/6>0,
\]
since \(3\cdot0.0756005=0.2268015>1/6\). Again \(e=1\) follows by polynomiality. The union of the two
exceptional sets has size at most \(2\cdot8^3T_0^4\le(8T_0)^8\), as claimed.
\end{proof}

\subsection{Finite rank comparisons}\label{sec:three-ranks}
The accompanying reproducibility package tests the first type
of power condition with integer order \(t\) in place of \(0.41D\).
The pair \(D,t\) varies. The comparison concerns the invariant
subspace and uses the three charts with first variables
\(X,Y,X+Y\), respectively. With \(p\nmid e\), the condition
on a block is \(em-w+P\nu_{d_e}(Q)\ge(e-1)t\).
Once \(m\ge t\) is imposed, replacing \(e\) by \(e+p\) leaves
the root unchanged and increases the slack by \(p(m-t)\).
The residue class of \(1\) is automatic by polynomiality at
\(e=1\), and \namedref{Lemma}{lem:joint3} treats multiples of \(p\).
Thus testing \(2\le e\le p-1\) suffices for all positive integers.

The calculations use the multiplication and addition polynomials
to form the coefficient matrices, followed by exact elimination
over the prime field. There were \(72\) pairs in characteristic
three and \(81\) in characteristic five. Counting the original
order matrix and all successive prefixes of the power tests gives
\(72\cdot2+81\cdot4=468\) ranks. They agreed in the dense GPU
and sparse CPU eliminations. Two examples are
\[
\begin{array}{c|rr|rr}
 p &D&t&\text{orders alone}&\text{orders and powers}\\ \hline
 3&90&36&161&84\\
 5&142&57&93&34
\end{array}
\]
where the final columns give dimensions. For \(p=5,D=142,t=57\)
the numbers of rows at the four stages are \(473,557,620,674\)
with \(566\) columns. The ranks are \(473,532,532,532\).
The final two groups contribute \(117\) rows without changing
the rank. In particular the final matrix has more rows than
columns and still admits a \(34\)-dimensional kernel. The bounds in
\namedref{Theorem}{thm:joint3} follow from the integral estimates
independently of these computations.

\section{Prescribed targets for unequal multiplicities}
\label{sec:profiles}

Here the three directions may require different orders. We first
construct two explicit types of interpolating forms which together
cover every ordinary target. We then show how to select the orders
from the distribution of prime multiplicities in a triple.
The unequal-order dimension calculation in \namedref{Theorem}{thm:unequal}
and the equal-order detection argument in \namedref{Theorem}{thm:pointwise}
are antecedents of the construction. We give an independent short
proof of the rank statement needed here. It uses a derivative of
a rational function. The arithmetic comparison follows the local
divisor and archimedean terms of \cite[Section~4.3]{OpenAI}.

\subsection{An interpolation pair in the first two slots}
Let \(p\) be an odd prime and \(k\) a field of characteristic \(p\).
Write \(X=(x,u)\), \(Y=(y,v)\) for length-two Witt vectors,
set \(z=x+y\), and let \(X+Y=(z,w)\). The weights of \(x,y\)
are one and those of \(u,v\) are \(p\). Put
\[
 B(x,y)=\frac{(x+y)^p-x^p-y^p}{p}\pmod p,\qquad
 L=y^pu-x^pv .
\]
The quotient is taken over the integers before reduction. Then
\(w=u+v-B(x,y)\) and
\[
                    L=y^pw-z^pv+y^p B(x,y).
\]
The three charts are \((X,Y),(Y,X),(X+Y,Y)\), in that order.
The order of a nonzero form in a chart is the minimum total weight
in the first vector after collection of terms in that chart.
Orders add on products, since the product of two nonzero lowest
components is nonzero. A geometric target is called ordinary
when its first slots satisfy \(xyz\ne0\).

Fix integers \(0\le t_i\le p\) for \(1\le i\le3\) and put
\[
 U=t_1+t_2+t_3,\qquad
 d_-=\left\lfloor\frac{2p+U}{2}\right\rfloor,\quad
 d_+=\left\lceil\frac{2p+U}{2}\right\rceil.
\]
Let \(V_d\) consist of forms \(F=mL+P\) with \(m,P\) homogeneous
in \(x,y\) of degrees \(d-2p,d\), respectively. Require the form
\(F\) to have order at least \(t_i\) in chart \(i\) for each \(i\). Negative binary degrees
give the zero space.

\begin{theorem}\label{thm:unequal-detector-pair}
If \(U\ge2p+2\), there are \(F_-=m_-L+P_-\) in \(V_{d_-}\)
and \(F_+=m_+L+P_+\) in \(V_{d_+}\) satisfying
\[
                 m_- F_+-m_+F_-=x^{t_1}y^{t_2}z^{t_3}.
\]
Consequently the two forms \(y^{d_+-d_-}F_-\) and \(F_+\) of
weight \(d_+\) detect every ordinary geometric target. At each
target at least one of the two forms is nonzero.
\end{theorem}
\begin{proof}
The expressions in the charts show that the order conditions are
equivalent to
\[
 x^{t_1}\mid P,\qquad y^{t_2}\mid P,\qquad
 z^{t_3}\mid P+my^pB .
\]
Indeed all terms involving the nonbinary part of \(L\) in each
chart already have first-vector weight at least \(p\). Each
divisibility costs at most \(t_i\) scalar conditions, by writing
the homogeneous polynomial in coordinates adapted to the linear
factor. Thus for \(d\ge 2p\)
\[
                   \dim V_d\ge 2d-2p-U+2 .
\]

We show that \(V_d=0\) for \(d<d_-\). In fact, for a nonzero
\(F\in V_d\) with \(d<U\) the coefficient \(m\) is nonzero,
since otherwise the three coprime linear factors force
\(x^{t_1}y^{t_2}z^{t_3}\mid P\). Dehomogenize at \(y=1\) and
denote the resulting polynomials by the same letters. We have
\(\deg P\le d-t_2\), \(\deg m\le d-2p\). Consider
\[
          A=mP'-m'P-x^{p-1}m^2
            =m^2\big((P/m)'-x^{p-1}\big).
\]
This polynomial is nonzero. In the Laurent expansion of a rational
function at zero the derivative has zero coefficient at
\(x^{p-1}\), since the only possible contribution is multiplied
by \(p\). For the degree bound, differentiation lowers degree by
at least one, with the zero polynomial assigned degree \(-\infty\).
Thus
\begin{align*}
 \max\{\deg(mP'),\deg(m'P)\}
 &\le(d-2p)+(d-t_2)-1=2d-2p-t_2-1,\\
 \deg(x^{p-1}m^2)&\le p-1+2(d-2p)
       =2d-3p-1\le2d-2p-t_2-1,
\end{align*}
using \(t_2\le p\). Therefore \(\deg A\le2d-2p-t_2-1\). At zero,
\(x^{t_1-1}\mid A\) by \(x^{t_1}\mid P\) and \(t_1\le p\).
Here every \(t_i\ge2\) by \(U\ge2p+2\).
At \(-1\) put \(R=P+m B(x,1)\). Differentiating the integral
formula for the carry gives
\(B'(x,1)=(x+1)^{p-1}-x^{p-1}\), where the prime means
differentiation with respect to \(x\). Hence
\[
 A=mR'-m'R-(x+1)^{p-1}m^2
\]
is divisible by \((x+1)^{t_3-1}\). The two zeros force
\(t_1+t_3-2\le2d-2p-t_2-1\), or \(2d\ge2p+U-1\).
Therefore \(d\ge d_-\).

If \(d_-=d_+\), the dimension estimate gives two linearly independent
forms in that degree. If \(d_+=d_-+1\), take nonzero
\(F_-\in V_{d_-}\). Now \(\dim V_{d_+}\ge3\), so one can take
\(F_+\) outside the span of \(xF_-\) and \(yF_-\).
Both degrees are less than \(U\), so \(m_-m_+\ne0\).
Eliminating \(L\) gives the binary form
\(m_-F_+-m_+F_-\) of degree \(d_-+d_+-2p=U\).
The three divisibilities make it a scalar multiple of the product
in the assertion.

If the scalar were zero, divide the two coefficients \(m_\pm\)
by their greatest common divisor and denote the resulting coprime
forms by \(b_\pm\). The identity \(b_-F_+=b_+F_-\) gives
\(F_\pm=b_\pm F_0\) for the same \(F_0\) of the form \(m_0L+P_0\),
by comparing separately the binary terms and the coefficients of
\(L\). For each of \(x,y,z\) at least one \(b_\pm\) has order
zero in that direction. Additivity gives all three required orders
for \(F_0\). Its weight is at most \(d_-\) and so must equal \(d_-\).
Thus \(b_-\) is constant and \(F_+\) is a multiple of \(F_-\) by a
binary form of degree \(d_+-d_-\), contrary to our choices in
either parity. The scalar is nonzero. Rescale \(F_+\) to make
it one. At an ordinary target the right hand side is nonzero
and the factor \(y^{d_+-d_-}\) used to equalize weights is a unit.
\end{proof}

\subsection{A simultaneous jet estimate at every target}
Choose three real numbers \(r_i\in[0,1]\) with
\[
 \delta=1-\sum_{i=1}^3r_i>0,\qquad
 \lambda_i=1-r_i,\qquad B_*=2+\delta/2.
\]
For \(0<\omega\le\delta\) put
\[
 q_i=\lambda_i/B_*-\omega/50,\qquad
 b_i(n)=\left(\frac{\min(\lambda_i,1-1/n)}{B_*}
                       -\frac{\omega}{50}\right)_+
                    \quad(n\ge1),
 \qquad v_+=\max(v,0).
\]
In particular \(q_i>0\) because \(\lambda_i\ge\delta\).
All charts and targets in the next statement are the length-\(s\)
versions of the three charts and targets just defined.

\begin{theorem}\label{thm:profile-jets}
Let \(s\ge2\), \(p\ge1000/\omega\) prime and \(T\ge1000/\omega\)
integral. For \(D=Tp^{s-1}\) there is a pair of homogeneous forms of
weight \(D\) such that each has all three directional orders at
least \(q_iD\) and the pair detects every ordinary geometric target.
For each form, each chart \(i\), and every \(n\ge1\), replace the
first vector in that chart by \(G^nZ'+\Delta\), with independent
Witt variables. Every coefficient through weight \(\omega D/100\)
in \(\Delta\) is divisible by \(G_0^{\lceil nD b_i(n)\rceil}\).
\end{theorem}
\begin{proof}
Set \(t_i=\lfloor p\lambda_i\rfloor\). Then
\(U=\sum_i t_i\ge(2+\delta)p-3\ge2p+2\).
Take the pair in \namedref{Theorem}{thm:unequal-detector-pair} at
common weight \(d=d_+\). Each member, in each chart, is of degree
at most one in the second slot of the first vector. It uses no higher
slots, so truncation gives the same identities for all \(s\ge2\).
Put \(K=\lfloor D/d\rfloor\). Replace each member \(F\) by
\(y^{D-Kd}F^K\), retaining nonvanishing at the targets that \(F\)
detects. Its order in chart \(i\) is at least \(Kt_i\).
Since \(\sum_i\lambda_i=2+\delta\), we have
\[
 d=\left\lceil(2p+U)/2\right\rceil
 \le (2p+p(2+\delta)+1)/2=p B_*+1/2 .
\]
Now \(K\ge D/d-1\), \(p/D\le1/T\), and
\[
 \frac1{B_*}-\frac1{B_*+1/(2p)}
   =\frac1{2pB_*(B_*+1/(2p))}\le \frac1{8p}.
\]
Combining these inequalities gives
\[
 \frac{Kp}{D}\ge\frac1{B_*+1/(2p)}-\frac1T
 \ge\frac1{B_*}-\frac1{8p}-\frac1T .
\]
For \(v\in[0,1]\) with \(v\ge1/p\), this implies
\[
               \frac{Kp}{D}(v-1/p)\ge
                     \frac v{B_*}-\frac1p-\frac1T .
\]
Indeed the loss from \(v/B_*\) is at most
\(1/(pB_*)+1/(8p)+1/T\), and \(B_*\ge2\).
Taking \(v=\lambda_i\) proves the order estimate.

For the jet calculation let \(g=G_0\), and let \(z'_0,z'_1\)
be the first two slots of \(Z'\). Before translation by \(\Delta\)
the two relevant slots are
\[
 T_0'=g^n z'_0,\qquad
 T_1'=g^{pn}z'_1+n g^{p(n-1)}(z'_0)^pG_1.
\]
These follow by induction from Witt multiplication in length two.
For a monomial of the first vector in \(F\), the powers of its slots
are \((a,b)\) with \(b\in\{0,1\}\) and \(a+pb\ge t_i\).
For a jet of weight \(h\) the terms before the power substitution
have first-vector weight \(a+pb-h\), and the exponent of \(T_1'\)
is at most \(b\). If that exponent is zero, the order in \(g\) is
at least \(n(t_i-h)\). Otherwise \(b=1\), and the factor \(T_1'\)
contributes at least \(p(n-1)\). Thus the order is at least
\[
                    \min\{nt_i,p(n-1)\}-nh .
\]
The same argument works at arbitrarily high jet weights because a
negative lower bound is automatic. In a product of \(K\) factors
the jet weights add, and the padding factor has nonnegative order
in \(g\). The total lower bound at weight \(h\) is consequently
\(K\min\{nt_i,p(n-1)\}-nh\).
For \(n\ge2\) put \(v=\min(\lambda_i,1-1/n)\ge1/p\).
Dividing by \(nD\), the preceding estimates yield
\[
      \frac{v}{B_*}-\frac1p-\frac1T-\frac hD
          \ge\frac{v}{B_*}-\frac{\omega}{50}.
\]
The order is a nonnegative integer, which proves the claimed rounding
and positive part. At \(n=1\) the assertion is automatic.
\end{proof}

\subsection{Prime multiplicities and the balance of the two costs}
For coprime positive integers \(a_1+a_2=a_3\), order the summands
so that \(a_1\le a_2\), and put \(H=\log a_3\),
\(u_i=\log a_i\) and \(W=\log\operatorname{rad}(a_1a_2a_3)\).
Here \(\operatorname{rad}(m)\) denotes the product of the distinct
prime divisors of \(m\), and logarithms are natural.
For each prime \(\ell\mid a_i\) write \(e_{i,\ell}=v_\ell(a_i)\).
Define
\[
 R(\mathbf r)=\sum_{i=1}^3\sum_{\ell\mid a_i}
        (1-e_{i,\ell}r_i)_+\log\ell,\qquad
 \omega(\mathbf r)=1-\sum_{i=1}^3r_i-\frac{2R(\mathbf r)}H .
\]
For any \(\mathbf r\in[0,1]^3\) expansion of the positive part gives
\[
 \omega(\mathbf r)=1-\frac WH-
  \frac1H\sum_{i=1}^3\left((H-u_i)r_i+
       \sum_{\ell\mid a_i}|1-e_{i,\ell}r_i|\log\ell\right).
\]
Here we used \(2(1-er)_+=1-er+|1-er|\),
\(u_i=\sum_{\ell\mid a_i}e_{i,\ell}\log\ell\), and pairwise
coprimality. In particular the best \(\omega\) can be computed
by three independent weighted medians. For block \(i\) place mass
\(H-u_i\) at zero and mass \(e_{i,\ell}\log\ell\) at
\(1/e_{i,\ell}\) for each prime divisor. The bracket is the sum
of the weighted absolute distances to \(r_i\). Between successive
atoms its slope is the mass strictly to the left minus the mass
strictly to the right. Therefore it is minimized at a point with
at most half of the total mass strictly on either side.

Assume \(0<\omega\le\omega(\mathbf r)\), so \(\delta\ge\omega\).
Use \(q_i,b_i(n)\) as in \namedref{Theorem}{thm:profile-jets}. Set
\(N_*=\lceil1000/\omega\rceil\).
For each prime exponent \(e=e_{i,\ell}<N_*\) use the list
\(\mathcal B_{i,\ell}=(e)\). For \(e\ge N_*\) write \(e=jN_*+v\)
with \(j\ge1\) and \(0\le v<N_*\). Use \(j-1\) copies of \(N_*\)
and one copy of \(N_*+v\). Every list has sum \(e\) and entries
at most \(2N_*-1\). Define
\[
 \mathcal S=\sum_{i=1}^3\sum_{\ell\mid a_i}
    \sum_{n\in\mathcal B_{i,\ell}} n b_i(n)\log\ell,\qquad
 \mathcal C=H-q_1(H-u_1),
\]
counting all repetitions. The first expression measures the available
normalized exponents from the three separate divisors. The second is
the degree cost for the smaller summand that arises from using the
first direction to lower the substitution degree. Indeed, for
first-vector degree at least \(q_1D\), a monomial of bidegree
\((d,D-d)\) incurs cost
\((du_1+(D-d)H)/D\le\mathcal C\).

\begin{proposition}\label{prop:profile-balance}
If \(H\ge100/\omega\), then
\[
                         \mathcal S-\mathcal C>\omega H/8 .
\]
\end{proposition}
\begin{proof}
Using \(\lambda_i=1-r_i\) we obtain
\begin{align*}
 n\min(\lambda_i,1-1/n)
 &=\min(n\lambda_i,n-1)\\
 &=n\lambda_i-(n\lambda_i-n+1)_+
   =n\lambda_i-(1-nr_i)_+ .
\end{align*}
Since the positive part of a number dominates that number,
\(n b_i(n)\ge(n\lambda_i-(1-nr_i)_+)/B_*-n\omega/50\).
Each split list of size \(j\) contributes at most
\(j\le e/N_*\) to the sum of its positive parts.
Hence the total cost of the positive parts, weighted by \(\log\ell\),
is at most \(R(\mathbf r)+3H/N_*\), as \(\sum_i u_i\le3H\).
It follows that
\[
 \mathcal S-\mathcal C\ge
 \frac{\sum_i\lambda_i u_i+\lambda_1(H-u_1)
               -R(\mathbf r)-3H/N_*}{B_*}
 -H-\frac{\omega}{50}\left(\sum_i u_i+H-u_1\right).
\]
We have \(u_2\ge H-\log2\) and \(\sum_i\lambda_i=2+\delta\).
Thus the first two terms of the numerator sum to at least
\((2+\delta)H-\log2\). The final parenthesis is at most \(3H\).
Since \(2+\delta-B_*=\delta/2\), we obtain
\[
 \mathcal S-\mathcal C
 \ge \frac{\omega H/2-\log2-3H/N_*}{B_*}
                 -\frac{3\omega H}{50}.
\]
Here \(\log2\le\omega H/100\), \(3/N_*\le3\omega/1000\) and
\(B_*\le5/2\). Substitution gives the strict inequality, since
\((1/2-1/100-3/1000)/(5/2)-3/50>1/8\).
\end{proof}

\begin{corollary}\label{cor:full-powers-profile}
Suppose there are integers \(d_i\ge2\) such that every prime dividing
\(a_i\) occurs there to exponent at least \(d_i\), and
\(\sum_i 1/d_i<1\). Take \(r_i=1/d_i\) and \(\omega=1-\sum_i1/d_i\).
\namedref{Theorem}{thm:profile-jets} applies for \(s\ge2\) and
\(p,T\ge1000/\omega\) with \(p\) prime and \(T\) integral.
\namedref{Proposition}{prop:profile-balance} applies when \(H\ge100/\omega\). This includes
\(a_i=A_i^{d_i}\) with positive integers \(A_i\).
\end{corollary}
\begin{proof}
Every summand in \(R(\mathbf r)\) is zero by the lower bound
on the corresponding prime exponent.
\end{proof}

\begin{corollary}[Uniform local bounds for hyperbolic exponents]
\label{cor:uniform-hyperbolic}
Let \(a_1+a_2=a_3\) be a positive coprime sum with \(a_1\le a_2\)
and \(H=\log a_3\ge4200\). Suppose there are integers \(d_i\ge2\)
such that \(v_\ell(a_i)\ge d_i\) for every prime \(\ell\mid a_i\)
and \(\sum_i1/d_i<1\). Set \(r_i=1/d_i\), \(\omega=1/42\) and
use the thresholds \(q_i,b_i(n)\) of \namedref{Theorem}{thm:profile-jets}.
For every prime \(p\ge42000\) and every integer \(T\ge42000\)
the two forms of that theorem exist already at length two and
weight \(D=Tp\), with jet cutoff \(D/4200\) for all positive
exponents. Grouping the prime exponents as above uses only
\(1\le n\le83999\), and the normalized leading comparison satisfies
\(\mathcal S-\mathcal C>H/336\).
\end{corollary}
\begin{proof}
To bound the reciprocal sum alone, sort the three exponents as
\(d\le e\le f\). If \(d\ge3\), at least one exponent is at least
four, hence the sum is at most \(11/12\).
If \(d=2\), then \(e\ge3\). At \(e=3\) the strict inequality forces
\(f\ge7\), giving at most \(41/42\). At \(e=4\) it forces \(f\ge5\),
giving at most \(19/20\). For \(e\ge5\) the sum is at most \(9/10\).
Thus \(1/42\le\delta\), and \(R(\mathbf r)=0\) by the prime
exponent hypotheses. Hence \(\omega\le\omega(\mathbf r)\).
Now \(1000/\omega=42000\), \(100/\omega=4200\), and
\(2\lceil1000/\omega\rceil-1=83999\).
\namedref{Theorem}{thm:profile-jets} and
\namedref{Proposition}{prop:profile-balance} give the assertions.
\end{proof}

This comparison concerns the local arithmetic exponents and the
leading degree term at infinity. \namedref{Theorem}{thm:median-height} carries this margin through
the integer matrices and the jet estimates by using the external
obstruction of \namedref{Lemma}{lem:r4obstruction}. The homogeneous counting
hypothesis of \cite[Prop.~4.1, p.~9]{Yao} concerns its own common
thresholds. The unequal estimates above do not invoke that
proposition.

\section{The threshold for the common energy count}\label{sec:count}
We now vary the length. The counting parameters in this and the
following sections are independent of the parameters used in
Sections~\ref{sec:three-powers} and~\ref{sec:profiles}.
For coprime positive integers \(a,b\) let \(c=a+b\), let
\(H=\log c\), and let \(W=\log\operatorname{rad}(abc)\), where
the radical is the product of the distinct prime divisors.
All unmarked logarithms are natural. In the counting arguments,
\(\mathbf 1_{\mathcal E}\) is the indicator of a condition \(\mathcal E\),
\(x_+=\max\{x,0\}\), and \(\Pr,\mathbb E\) denote probability and
expectation under the specified law. Given \(0<\eta<1\), call
a nonnegative integer \(j\) exceptional if some such triple has
\(W\le(1-\eta)H\) and \(2^j\log 2\le H<2^{j+1}\log 2\).

An auxiliary polynomial on two Witt vectors occurs in the direct
argument of OpenAI \cite[Sections~3--4]{OpenAI}. To extract a
saving from a factor with multiplicity \(n\), the construction
imposes divisibility after a power substitution in a chosen
direction. We study a specific test for the existence of these
polynomials. It counts input coefficients and equations at the
same upper bound for a second grading. The energy and the method
of counting conditions come from \cite[Lemmas~2.2 and~3.2, pp.~11 and~13]{OpenAI}.
Yao \cite[Secs.~3--4, pp.~6--10]{Yao} introduced the particular homogeneous
test used here, with a common cutoff, an exponential weighting
and a joint estimate based on exponential spacings. Our question
is how far this test can be pushed by choosing the cutoff optimally.

\subsection{The precise count}
Fix integers \(s\ge2,\ p\ge1,\ D\ge s^6p^{s-1}\) and
\(0<\varepsilon\le1/22\). Here \(s\) is the length, \(p\) is the
base of the weights and \(D\) is total weight. Applications to
Witt vectors take \(p\) prime. Write \(m=s-1\),
\(A=0.992,\ B_0=1.242,\ t=\varepsilon D\), and
\[
  P=D/2-At,\qquad Q_n=(n-1)D/2-B_0nt .
\]
For \(u,v\in\mathbb Z_{\ge0}^{m}\) define the positive-slot
weights and their energy by
\[
 X=\sum_{j=1}^m p^ju_j,\quad Y=\sum_{j=1}^m p^jv_j,\quad
 E=\sum_{j=1}^m jp^j(u_j+v_j).
\]
An input has two further nonnegative integral exponents \(i,j_0\)
with \(i+X+j_0+Y=D\). A violation at \(n\ge1\) has instead
\begin{equation}\label{e:viol}
 i+X+n(j_0+Y)=nD,\qquad
 \begin{cases}
 i+X<P &(n=1),\\
 i+X\ge nP,\quad i<Q_n &(n\ge2).
 \end{cases}
\end{equation}
Each tuple counts once, with \(n\) included in the tuple.
These are exactly the inequalities in \cite[eq.~(3.1), p.~6]{Yao}.
In each count impose \(E\le L\) for a common integer \(L\ge0\).
It suffices to consider \(L\le mD\), since every input satisfies
this bound. Write \(I_k\) for the input count at \(k=i+X\)
and \(V_{n,k}\) for the violation count at
\(k=(i+X)/n=D-Y-j_0\). Thus \(k\) is always an integer in
\([0,D]\). For a positive integer \(R\) or \(R=\infty\), put
\[
 I=\sum_k I_k,\qquad V=\sum_{k,n} V_{n,k},\qquad
 V^{\rm cap}_R=\sum_k\min\left\{I_k,\sum_{1\le n\le R} V_{n,k}\right\}.
\]
All sums at a fixed cutoff are finite since a violation at \(n\ge2\)
requires
\[
 L\ge E\ge X=nk-i>nP-Q_n=D/2+(B_0-A)nt=D/2+nt/4 .
\]
In particular \(n<4(L-D/2)/t\) for every such violation. Lowering
\(L>mD\) to \(mD\) leaves each \(I_k\) fixed and can only reduce
the violation counts, including the capped counts. The ordinary test asks whether \(I>3V\)
for some \(L\). The relaxed test asks whether \(I>3V^{\rm cap}_R\)
for some \(L\). The cap allows the entire input dimension to be
charged whenever this is cheaper than counting the rows.
These tests concern the number of positions. They impose no lower
bound on the rank of the corresponding linear maps.

\begin{theorem}[Threshold]\label{th:main}
There is an absolute constant
\[
                    0.40385<\gamma_*<0.40386
\]
with the following properties along every sequence
\(s\to\infty,\ \varepsilon\to0\), uniformly in the permitted
\(p,D\).
\begin{enumerate}
\item If \(\liminf\varepsilon\log s>\gamma_*\), the ordinary
test succeeds eventually.
\item If \(\limsup\varepsilon\log s<\gamma_*\), even the relaxed
test fails eventually for every sequence \(R\to\infty\).
\end{enumerate}
Equation~\eqref{e:gamma} determines the constant without rounding.
\end{theorem}

Thus choosing \(s\) tending to infinity with polynomial growth in
\(1/\varepsilon\) cannot work by this count, even for
\(R=\lceil3/\varepsilon\rceil\). This conclusion concerns the
specific exponents, energy and charges in \eqref{e:viol}.
A construction using the rank of the equations can have a lower
cost. \namedref{Section}{sec:three-ranks} illustrates the difference
at length three. The directional conditions alone admit a length
of order \(\varepsilon^{-2}\) by \namedref{Theorem}{thm:length-lower}.

\subsection{Proof strategy and dependencies}
\namedref{Section}{ya:sec} gives a separate finite theorem. The first
pair of constants improves Yao's sufficient test at every
admissible length, and the second improves the asymptotic coefficient.
For the converse we must control every cutoff, including those to
which the exponential weighting gives negligible mass. In
\namedref{Section}{sec:cut} we pass from an energy simplex to two
ordered cubes. One coordinate controls the contribution of squares
at large cutoffs. At small cutoffs the first order alone is too
costly. For intermediate cutoffs the two maxima have an independent
Gumbel limit. \namedref{Section}{sec:limit} retains the integer degree in
both blocks, including the loss from power substitutions.
\namedref{Section}{sec:cert} proves the numerical enclosure by rational
inequalities. \namedref{Section}{sec:arith} discusses the transfer to
arithmetic. \namedref{Section}{sec:local} derives local polynomials
and jets. \namedref{Section}{sec:restricted-multiplicities} changes the
set of required exponents.

\section{A sharper joint count at a common energy cutoff}\label{ya:sec}
We use the homogeneous counting problem in \cite[Prop.~3.1, pp.~6--9]{Yao}.
The input equality, the violation equalities, the common energy
cutoff and the exponential weighting are due to Yao
\cite[eqs.~(3.1)--(3.3), p.~6]{Yao}. We change the
estimate of the signed count. We retain both coordinate constraints
when summing over higher exponents and use the finite distribution
of a maximum of exponentials on the central interval. This gives two
choices of constants. Every terminating decimal below is exact.

\begin{theorem}\label{ya:thm}
Let \(p,s,D\) be positive integers with \(s\ge2048\) and
\(D\ge s^6p^{s-1}\). Suppose \(0<\varepsilon\le1/22\) and
\[
   \varepsilon(\log s+\beta)\ge\gamma
   \qquad\text{for at least one pair}\qquad
   (\beta,\gamma)\in\{(2,0.4058),(1.85,0.40415)\}.
\]
Use the counts of \namedref{Section}{sec:count}. There exists an integer \(L\) in \([0,(s-1)D]\) such that the number of
inputs with \(E\le L\) exceeds three times the number of violations
with \(E\le L\).
\end{theorem}

For comparison, row J in \cite[eq.~(1.3), p.~3]{Yao} uses
\(\varepsilon(\log s+2)\ge0.41\). The first pair in
\namedref{Theorem}{ya:thm} weakens this hypothesis at every length.
The second pair decreases the coefficient of \(1/\varepsilon\) in the
sufficient lower bound on \(\log s\) as \(\varepsilon\) tends to zero.

\begin{proof}
\emph{Weighted count.}
Fix one of the pairs satisfying the hypothesis. In this counting
proof \(a\) denotes the endpoint of a central interval and \(c\)
will denote an exponential factor. The arithmetic triple is absent.
Set
\[
 B=\frac{D}{2(\log s+\beta)},\qquad
 \lambda=\frac{t}{B},\qquad
 \lambda_0=2\gamma,\qquad
 A=0.992,\qquad a=A\lambda_0,\qquad d=10^{-14}.
\]
In particular \(\lambda\ge\lambda_0\) and \(0.8<a<0.81\).
Choose independent exponential random variables \(Z_j,Z'_j\) of rate
\(j\) and let \(u_j=\lfloor BZ_j/p^j\rfloor\) and
\(v_j=\lfloor BZ'_j/p^j\rfloor\). The mass at each tuple \((u,v)\)
is a constant times \(\exp(-E/B)\). Indeed the probability of
\(u_j=b\) is
\((1-\exp(-jp^j/B))\exp(-bjp^j/B)\) for every integer \(b\ge0\),
and the formula for \(v_j\) is identical.

Within this proof only, write \(\widehat I,\widehat V_1,\widehat V_+\) for the expected counts, each divided by \(B\),
of input pairs \((i,j_0)\), violation pairs with \(n=1\), and
violation triples \((i,j_0,n)\) with \(n\ge2\), respectively. For each
fixed \((u,v)\) there are finitely many choices, because \(n\ge2\)
forces \(X>nP-Q_n=D/2+nt/4\). We will show
\begin{equation}\label{ya:goal}
             \widehat I-3\widehat V_1-3\widehat V_+>0.00011.
\end{equation}
To see sufficiency, all input energies are at most \(m_*=(s-1)D\).
Discarding violations above \(m_*\) can only increase the signed sum.
Let \(b_j\) be the unweighted signed count of energy exactly \(j\),
and let \(C_j=\sum_{i=0}^j b_i\). Put \(w_j=\exp(-j/B)\).
The tuple normalizer and the full weighted sum are
\[
 \mathcal Z_B=\prod_{j=1}^{m}(1-e^{-jp^j/B})^{-2},\qquad
 \widehat I-3\widehat V_1-3\widehat V_+
 =\frac{\sum_{\ell\ge0}e^{-\ell/B} b_\ell}{B\mathcal Z_B}.
\]
Indeed, at energy \(\ell\) there are at most \((\ell+1)^{2m}\)
tuples. Each admits at most \(D+1\) choices of \(k\) per order
and at most \(1+4\ell/t\) orders, so the series converges absolutely.
Putting \(C_{-1}=0\), inserting \(b_j=C_j-C_{j-1}\), and shifting
the second sum gives
\[
  \sum_{j=0}^{m_*}w_jb_j=w_{m_*} C_{m_*}+
       \sum_{j=0}^{m_*-1}(w_j-w_{j+1})C_j.
\]
The left-hand side is positive by \eqref{ya:goal}, after multiplying
by the positive normalizing factor and discarding those violations.
At least one \(C_j\) is positive, as required.

\emph{Distribution at finite length.}
We use the exponential spacings of R\'enyi
\cite[eqs.~(1.7)--(1.9), p.~194]{Renyi1953} as in
\cite[Sec.~3.3, row J, p.~7]{Yao}.
Let \(S=\sum_{j=1}^{s-1}Z_j\). The spacing from the origin to the
minimum of \(s-1\) independent rate-one exponentials has rate \(s-1\).
Conditional on that minimum and its index, the excesses of the
remaining variables are independent rate-one exponentials by
memorylessness. More explicitly, for a sample of size \(l\),
a fixed minimizing index, minimum \(x>0\), and positive excesses
\(y_i\), the density is \(e^{-lx}\prod_i e^{-y_i}\) by a
translation with determinant one. Summing over the \(l\) possible
indices gives \(le^{-lx}\prod_i e^{-y_i}\), so the remaining
sample is independent of the first spacing. Iteration shows that their maximum, including the
initial minimizing variable in the original sample, has the same
law as \(S\). Thus
\[
  F_s(x)=\Pr(S-\log s\le x)
        =\bigl(1-e^{-x}/s\bigr)_+^{s-1},
        \qquad F(x)=\exp(-e^{-x}),
\]
where \(r_+=\max(r,0)\). The rounding error is bounded by
\[
 0\le S-X/B\le \Delta=B^{-1}\sum_{j=1}^{s-1}p^j
      \le\frac{2(\log s+2)}{s^5}<d.
\]
The last function decreases for \(s\ge2048\) and
\(\log2048<8\). In particular \(B^{-1}\le d\).
The same inequalities hold for \(Y\) using the independent primed sum.

Let \(G(x)=\Pr(X/B-\log s\le x)\) and
\(r=(1-1/2048)e^{-d}\). Then
\begin{equation}\label{ya:cdf}
 G(x)\le \exp(-r e^{-x})\quad(x\in\mathbb R),\qquad
 G(x)\ge F(x)\quad(x\ge0).
\end{equation}
The upper bound follows from \(G(x)\le F_s(x+\Delta)\) and
\(1-z\le e^{-z}\) for \(0\le z\le1\), with a zero bound for the
positive part when \(z>1\). For the lower bound,
\(G(x)\ge F_s(x)\). Put \(z=e^{-x}\le1\). Integrating
\(1/(1-u)\) on \([0,z/s]\) gives
\[
      (s-1)\log(1-z/s)\ge-\frac{(s-1)z}{s-z}\ge-z.
\]
This proves \eqref{ya:cdf}.

\emph{The central interval.}
For \(k=0,\ldots,D\), put \(\omega_k=(k-D/2)/B\).
The expected number of inputs with \(i+X=k\) equals
\[
             G(\beta+\omega_k)G(\beta-\omega_k),
\]
since \(i=k-X\), \(j_0=D-k-Y\), and the two blocks are independent.
The product is symmetric under \(k\mapsto D-k\). The first-order
violations have \(\omega_k<-A\lambda\). Hence \(\widehat I-3\widehat V_1\) is the central
sum on \(|\omega_k|\le A\lambda\) minus the sum over \(\omega_k>A\lambda\),
both divided by \(B\). Replacing \(A\lambda\) by the smaller \(a\)
decreases this difference weakly.

Define for \(v\in\mathbb R\)
\[
 f(v)=\exp(-e^{-\beta-v}-e^{-\beta+v}),\qquad
 J=2\int_0^a f(v)\,dv-\int_a^\infty f(v)\,dv.
\]
On \(|v|\le a\), both arguments of \(G\) are positive, and
\eqref{ya:cdf} bounds the product below by \(f(v)\). On \(v\ge a\),
it bounds the product above by \(\exp(-2r e^{-\beta}\cosh v)\).
With \(h=0.0008\) one has
\[
 \frac{\cosh(v-h)}{\cosh v}
  =\cosh h-\tanh v\sinh h
  \le 1+h^2-0.65h<1-1/2048-d\le r .
\]
Here \(\cosh h\le1+h^2\) follows from its power series,
\(\sinh h\ge h\), and \(\tanh(0.8)>0.65\) follows by keeping
terms of degree at most four in the series for \(e^{1.6}\).
The product on the positive tail is thus at most \(f(v-h)\).

On each half of the central interval a lattice sum of this decreasing
function of \(|v|\), divided by \(B\), bounds its integral below up
to \(1/B\). Indeed, starting at the first strictly positive lattice
point misses at most \(1/B\) of the interval. Each subsequent cell of
length \(1/B\), truncated at \(a\) if needed, contributes at most its
left endpoint value times \(1/B\). Dropping the middle point when it
exists preserves the lower bound. For the tail, the first point costs
at most \(1/B\) and every subsequent term is bounded by the integral
over the preceding cell. Since \(f\le1\), the shift by \(h\) adds at
most \(h\) to the tail integral. We obtain
\begin{equation}\label{ya:central}
                   \widehat I-3\widehat V_1\ge J-h-3d.
\end{equation}

\emph{The two constraints at higher orders.}
Fix \(n\ge2\). The integer
\[
           U=\frac{X+i}{n}=D-j_0-Y\ge P
\]
determines \(i,j_0\) uniquely for given \(X,Y,n\). Put \(v=(U-P)/B\).
Since \(i<Q_n\) and \(j_0\ge0\), every possible violation satisfies
\[
 \begin{aligned}
 X&> nU-Q_n=D/2+n(t/4+Bv),\\
 Y&\le D-U=D/2+At-Bv .
 \end{aligned}
\]
We use both constraints with this same \(v\). Set
\[
 \mathfrak p(z)=z-z^2/2+z^3/6,\qquad
 z_n(v,\lambda)=e^{-\beta-n(\lambda/4+v)},\qquad
 c(\lambda)=r e^{-\beta-A\lambda}.
\]
The first bound on \(X\) requires \(X/B-\log s>\beta+n(\lambda/4+v)>0\).
Its probability is at most \(1-\exp(-z_n(v,\lambda))\) by
\eqref{ya:cdf}, hence is at most \(\mathfrak p(z_n(v,\lambda))\) by Taylor's
theorem. The probability of the second bound is at most
\(\exp(-c(\lambda)e^v)\) by the upper estimate in \eqref{ya:cdf}.
The two blocks are independent. Therefore the probability for any
given \(U,n\) is bounded by
\[
             \Phi_n(v,\lambda)=
              \mathfrak p(z_n(v,\lambda))\exp(-c(\lambda)e^v).
\]
The derivative \(\mathfrak p'(z)=1-z+z^2/2\) is positive. The bound decreases
in \(v\), so summing over integers \(U\ge P\), with mesh \(1/B\) in
\(v\), gives
\[
  \widehat V_+\le \sum_{n=2}^\infty\int_0^\infty\Phi_n(v,\lambda)\,dv
             +B^{-1}\sum_{n=2}^\infty\Phi_n(0,\lambda).
\]
All these sums are finite in value, since \(0\le\mathfrak p(z)\le z\)
for \(0\le z\le1\), \(e^{-\beta}<0.16\) and
\(e^{-\lambda/4}<0.82\). In particular the second term is at most
\(d\) since \(0.16\cdot0.82^2/(1-0.82)<1\).

We next prove that the integral for each fixed \(n\) decreases in
\(\lambda\). Write \(z=z_n(v,\lambda)\), \(z_0=z_n(0,\lambda)\)
and \(c=c(\lambda)\). Here \(z\le z_0<0.16\) and \(0<c<0.1\).
Differentiating under the integral is justified by the integrable
bound \(z_0((n/4)e^{-nv}+0.1e^{-(n-1)v})\) for the absolute value
of the differentiated integrand, with \(z_0\) replaced by \(0.16\)
to make the bound uniform. Since \(\mathfrak p'(z)\ge0.8\) and \(\mathfrak p(z)\le z\),
\[
\begin{aligned}
 \frac{\partial}{\partial\lambda}
             \int_0^\infty\Phi_n(v,\lambda)\,dv
 &=\int_0^\infty
   \left(-\frac n4 z\mathfrak p'(z)+Ac e^v\mathfrak p(z)\right)e^{-ce^v}\,dv\\
 &\le -\frac n5 z_0 \int_0^\infty
           e^{-nv}(1-ce^v)\,dv
       +c z_0\int_0^\infty e^{-(n-1)v}\,dv\\
 &= z_0\left[-\frac15\left(1-\frac{nc}{n-1}\right)
                              +\frac{c}{n-1}\right]<0 .
\end{aligned}
\]
The first inequality uses \(e^{-ce^v}\ge1-ce^v\) on the term with
a negative coefficient and \(e^{-ce^v}\le1\) on the positive term.
The last inequality follows from \(n/(n-1)\le2\) and \(c<0.1\).

For \(0<z<1\) put \(R(z)=z^2/(1-z)\) and let
\(x=e^{-\beta}\), \(w(v)=e^{-\lambda_0/4-v}\).
At \(\lambda=\lambda_0\), summing the three geometric series gives
\begin{equation}\label{ya:W}
\begin{aligned}
 \mathcal W&=\int_0^\infty e^{-c(\lambda_0)e^v}
 \left(xR(w(v))-\frac{x^2}{2}R(w(v)^2)
                       +\frac{x^3}{6}R(w(v)^3)\right)\,dv ,\\
 \widehat V_+&\le \mathcal W+d.
\end{aligned}
\end{equation}
The integrand of \(\mathcal W\) is a sum of nonnegative decreasing functions,
so it is itself nonnegative and decreasing.

\emph{Evaluation of the margin.}
The rational enclosures proved below give
\[
\begin{array}{c|c|r|r|r}
 \beta&\gamma&10^9J\ \text{at least}
       &10^9\mathcal W\ \text{at most}&10^9(J-3\mathcal W-h-10d)\ \text{at least}\\ \hline
 2&0.4058&320875173&106653256&115404\\
 1.85&0.40415&367746287&122174354&423224
\end{array}
\]
For the last column we have rounded down once more after using the
two preceding integer bounds. Combining \eqref{ya:central}
and \eqref{ya:W} proves \eqref{ya:goal}.

Here are the details of the rational enclosures. Write \(M=16384\)
and \(m_0=\lfloor Ma\rfloor\). Monotonicity on the positive
half-line gives
\[
  J\ge\frac{2}{M}\sum_{i=1}^{m_0} f(i/M)
       -\frac1M\sum_{i=m_0}^{6M-1} f(i/M)-10^{-20}.
\]
Indeed for \(v\ge6\), \(e^{v-\beta}\ge e^4 e^{v-6}>50+(v-6)\),
so that the last omitted integral is at most \(e^{-50}<10^{-20}\).
For \(\mathcal W\), use the sum of the left endpoint values for
\(i=0,\ldots,6M-1\), divided by \(M\), plus \(10^{-6}\).
To check the tail, \(w(v)\le e^{-v}\) and the sum of the
\(\mathfrak p(z_n)\) is at most \(\sum_{n\ge2}z_n\), so the omitted integral
is bounded above by
\[
        \int_6^\infty \frac{0.16e^{-2v}}{1-e^{-6}}\,dv
            =\frac{0.08e^{-12}}{1-e^{-6}}<10^{-6}.
\]
For example the elementary inequalities \(e>2.7\) and
\(2.7^6>380\) suffice for the last bound.

To verify the sums use the lattice \(10^{-30}\mathbb Z\) and
round every operation outwards. Enclose exponentials by
\[
 \left(1+\frac{u}{2^{36}}\right)^{2^{36}}
       \le e^u\le
 \left(1-\frac{u}{2^{36}}\right)^{-2^{36}}
               \qquad (|u|\le200).
\]
Both inequalities follow from \(1+y\le e^y\). Round the first
base downwards, the reciprocal of the second base upwards, then
square thirty-six times with the same directed rounding. For an
interval argument, use the lower endpoint for the lower bound and
the upper endpoint for the upper bound. Positive products and
\(R\) are increasing in their arguments on the domains used.
In the expression for \(\mathcal W\) the subtracted term uses lower bounds
on \(x\) and \(w\), and the other terms use upper bounds. The
integer-arithmetic verification is included in the reproducibility
archive.
\end{proof}

\section{The distribution at a fixed energy cutoff}\label{sec:cut}
We now work at an individual \(L\), without exponential weighting.
Let \(C(x,y)\) count pairs \((u,v)\) with \(X\le x,\ Y\le y\)
and \(E\le L\). It is zero if a bound is negative. Put
\(C_\infty=C(+\infty,+\infty)\). The equalities defining the
base exponents give the exact identities
\begin{align}
 I_k&= C(k,D-k),\qquad V_{1,k}=\mathbf1_{k<P} I_k,\label{e:slice}\\
 V_{n,k}&=\mathbf1_{k\ge P}
 \{C(nk,D-k)-C(nk-Q_n,D-k)\}\quad(n\ge2).\label{e:slicep}
\end{align}
Indeed \(i=nk-X\), \(j_0=D-k-Y\) are then unique.
The endpoint in the subtracted term is included since a violation
requires \(i<Q_n\), even when \(Q_n\) is integral.

\subsection{Cells and ordered coordinates}
Suppose \(0<L\le mD\), and put
\[
 B=\frac{L}{2m},\qquad d=\frac{D}{2B}\ge1,\qquad a=d-\log s,
 \qquad \lambda=\frac{t}{B}=2\varepsilon d.
\]
These are local parameters, with \(a\) now a shift. Write
\[
 K_m(q,r)=\operatorname{vol}\left\{(x,y)\in[0,q]^m\times[0,r]^m:
                  \sum_{j=1}^m(x_j+y_j)\le2m\right\}.
\]
Infinite endpoints remove their corresponding bounds, with \(w/\infty=0\) for any finite \(w\). Let \(C_{\mathbb R}(x,y)\)
be the volume in the real, nonnegative exponent variables in
the definition of \(C(x,y)\). Then
\begin{equation}\label{e:cube}
 C_{\mathbb R}(Bq,Br)=
   \frac{B^{2m}}{(m!)^2\prod_{j=1}^m p^{2j}}K_m(q,r).
\end{equation}
In fact put \(z_j=p^j u_j/B\) and
\(x_i=\sum_{j=i}^m z_j\), and do the same for \(v,y\).
The tail-sum matrix has determinant one,
\(x_1=X/B,\ y_1=Y/B\), and the total of all \(x_i,y_i\)
is \(E/B\). These are decreasing vectors within each block.
Permuting within each block gives \((m!)^2\) disjoint regions
up to measure zero. The initial scaling gives the remaining
Jacobian in \eqref{e:cube}.

Set \(w=\sum_{j=1}^m p^j,\ \mu=2\sum_{j=1}^m jp^j\).
For positive \(x,y\) one has
\begin{equation}\label{e:cells}
 C_{\mathbb R}(x,y)\le C(x,y)\le
 (1+\max\{w/x,w/y,\mu/L\})^{2m} C_{\mathbb R}(x,y).
\end{equation}
Rounding down real exponents proves coverage by the unit cells.
Each such cell raises the two weights by at most \(w\) and
the energy by at most \(\mu\). Dilate all variables by the
displayed factor before taking volume. This proves the upper
bound. If \(d=O(\log s)\) and both endpoints are at least
a fixed positive multiple of \(D\), including infinite endpoints,
the factor is \(1+o(1)\) uniformly, since \(w/D\le s^{-5}\)
and \(\mu/L\le2dw/D\).

\begin{lemma}[Two maxima]\label{lem:max}
On the \(C_\infty\) pairs with equal masses, if \(d=O(\log s)\),
\[
              (X/B-\log s,\ Y/B-\log s)
              \ \Longrightarrow\ (G_1,G_2)
\]
where the variables on the right are independent, each with
distribution function \(F(z)=\exp(-e^{-z})\). On this range
the centered coordinates have uniformly bounded second moments
as \(s\to\infty\).
\end{lemma}
\begin{proof}
For real volume the law of the two maxima in \eqref{e:cube}
is obtained by taking \(2m+1\) independent rate-one exponentials,
dividing the first \(2m\) by the sum of all \(2m+1\), and
multiplying them by \(2m\). Indeed, in the variables given by
the sum \(S\) and the first \(2m\) proportions, the joint density
is \(e^{-S}S^{2m}\) on the product of the positive axis with
the unit simplex. Integration in \(S\) gives constant density.
Before the common scaling the two maxima have independent laws
\((1-e^{-z}/s)_+^m\) after centering at \(\log s\). The laws
converge to \(F\). The scaling \(2m/S\) differs from one by
\(O_{\mathbb P}(m^{-1/2})\) by the mean and variance of \(S\).
Here \(O_{\mathbb P}(1)\) means bounded in probability. As each maximum is
\(\log s+O_{\mathbb P}(1)\), the additional error is
\(O_{\mathbb P}((\log s)/\sqrt m)\), tending to zero in probability.
The notation \(O_{\mathbb P}(b_m)\) for \(b_m>0\) means that
division by \(b_m\) gives a sequence bounded in probability.

For the moment assertion, a centered unscaled maximum \(M\)
has tails
\(\Pr(M>v)\le e^{-v}\) and
\(\Pr(M<-v)\le\exp(-e^v/2)\) for \(v\ge0\) by a union bound
and the exact distribution. Integration of the fourth moment
therefore bounds it uniformly. Moreover
\(\mathbb E(2m/S-1)^4=O(m^{-2})\). Indeed integrating the
density of \(S\) gives
\(\mathbb E S^{-j}=\int_0^\infty x^{2m-j} e^{-x}\,dx/(2m)!
=(2m-j)!/(2m)!\) for \(j\le 2m\). Consequently
\(\mathbb E(2m/S)^j=(2m)^j/\prod_{i=0}^{j-1}(2m-i)
=1+j(j-1)/(4m)+O(m^{-2})\) for \(0\le j\le4\).
The constant and linear terms cancel in the fourth difference.
Cauchy--Schwarz shows that the squared scaling error has mean
\(O((1+\log^2 s)/m)\).

Finally the union of the unit cells of the discrete region lies
between the real simplices of energies \(L\) and \(L+\mu\).
Their volume ratio tends to one by \eqref{e:cells}. Sampling
uniformly from the cell union and rounding down realizes exactly
the discrete distribution. The change per normalized block is
at most \(w/B\le2d s^{-5}\). This proves convergence. For a
nonnegative integrand, its average over the union is bounded by
its average over the larger simplex times the volume ratio. The
extra dilation there is \(1+\mu/L\) and
\((\mu/L)\log s=o(1)\), so the same second moment bound holds
after rounding.
\end{proof}

\subsection{Cutoffs away from the transition}
For the rest of the converse assume that \(\varepsilon\log s\)
is bounded. A central input has \(P\le k\le D-P\).
Write \(I_{\rm mid}\) for their number. By the symmetry \(k\mapsto D-k\),
exactly \((I-I_{\rm mid})/2\) inputs are first-order violations.
These costs are unaffected by the cap.

\begin{lemma}\label{lem:escape}
If \(a\to+\infty\) or \(a\to-\infty\), then the relaxed test
fails eventually, even at \(R=2\). The same holds at \(L=0\).
\end{lemma}
\begin{proof}
If \(0\le L\le D/4\), then \(X+Y\le D/4\), so
\(I\ge(3D/4) C_\infty\) while
\(I_{\rm mid}\le(2At+1)C_\infty\). Their ratio tends to zero.

For \(L>D/4\) we have \(d<4m\). Suppose first that
\(a\to+\infty\). For real volume the mean of \(X/B\) is
\(\frac{2m}{2m+1}\sum_{j=1}^m 1/j\), by the uniform simplex
in the coordinates \(jp^j u_j\) and \(jp^j v_j\) divided by
\(L\). The unit cells and the larger simplex bound the discrete
mean above by this number times \((1+\mu/L)^{2m+1}\).
For \(d<4m\) the extra error is \(o(1)\) even after multiplication
by \(\log s\). Given \(X,Y\), the allowed input values of
\(k\) are the integers in \([X,D-Y]\). Thus, using the harmonic
sum bound \(\sum_{j=1}^m 1/j\le1+\log m\),
\[
 I/C_\infty=\mathbb E[(D-X-Y+1)_+]
 \ge D+1-2\mathbb E X\ge 2B(a-O(1)).
\]
Dividing the bound for \(I_{\rm mid}\) by this lower estimate
gives a ratio tending to zero, since
\(\varepsilon d/a=\varepsilon+\varepsilon\log s/a\to0\)
and \(B\to\infty\). First-order violations suffice in both cases.

Suppose next that \(a\to-\infty\). Here \(1\le d\le\log s\).
We compare each central slice to its square substitutions.
Set \(q=k/B,\ r=(D-k)/B,\ b=(2k-Q_2)/B\). Then
\[
 q=d+O(\varepsilon d),\quad r=d+O(\varepsilon d),\quad
 0<b-q=O(\varepsilon d),\quad 2q-b=Q_2/B\ge 0.7
\]
eventually, uniformly in that slice. The strict sign follows since
\(P-Q_2=(2B_0-A)t>0\). In particular \(b\le d+O(1)\).

For fixed \(r\) write \(K(x)=K_m(x,r)\). Denote by \(f_x(v)\)
its cross-section with the first coordinate fixed to \(v\),
retaining the cap \(x\) on the other first-block coordinates.
By symmetry and differentiation of the \(m\) upper endpoints,
\(K'(x)=m f_x(x)\) almost everywhere. The function \(K\) is
locally absolutely continuous by the volume bound on added
slabs. Shrinking the other \(2m-1\) coordinates by
\(1-x/(2m)\) sends the slice at zero into the slice at \(x\).
Thus \(f_x(x)\ge (1-x/(2m))^{2m-1}f_x(0)\) for \(0<x<2m\).
The mean of the first coordinate is at most two by symmetry
and the bound on the sum. At least half of \(K(x)\) lies in
the first four units of this coordinate by Markov's inequality.
As \(f_x(v)\le f_x(0)\), this gives \(K(x)\le8 f_x(0)\). Hence
\[
  (\log K)'(x)\ge \frac{m}{8}(1-x/(2m))^{2m-1}.
\]
On \([b,b+1/2]\) the right side tends uniformly to infinity.
Indeed \((2m-1)\log(1-x/(2m))=-x+O((x+x^2)/m)\)
there and \(\log m-b\to+\infty\).
This interval lies in \([b,2q]\). Integration yields
\[
 \frac{K_m(b,r)}{K_m(2q,r)}
 \le\exp\left[-\frac{m}{16}
 \left(1-\frac{b+1/2}{2m}\right)^{2m-1}\right]\longrightarrow0 .
\] All three bounds \(B b,2Bq,Br\)
are bounded below by fixed positive multiples of \(D\).
Applying \eqref{e:cube} and \eqref{e:cells} proves
\[
 C(2k-Q_2,D-k)=o(C(2k,D-k)).
\]
The left side majorizes \(I_k\). By \eqref{e:slicep} the second
order alone costs at least \(I_k\) on each central slice for large
\(s\). Together with the first-order cost this gives
\(V^{\rm cap}_2\ge I_{\rm mid}+(I-I_{\rm mid})/2\ge I/2\).
\end{proof}

\section{The critical constant}\label{sec:limit}
Write \(F(x)=\exp(-e^{-x})\) as before. In this section \(a\)
is a limiting shift as in \namedref{Section}{sec:cut}. For real \(a\) and
\(\lambda>0\), put \(h=A\lambda,\ z=e^{-a}\) and define
\begin{align*}
 f_a(u)&=F(a+u)F(a-u)=\exp(-2z\cosh u),\\
 J(a,\lambda)&=3\int_0^h f_a(u)\,du-\int_0^\infty f_a(u)\,du,\\
 S(a,v,\lambda)&=\sum_{n=2}^\infty
 \left(1-\exp\{-z e^{-n(v+\lambda/4)}\}\right),\qquad v\ge0,\\
 \mathcal W(a,\lambda)&=\int_0^\infty F(a+h-v) S(a,v,\lambda)\,dv,\\
 \mathcal W_c(a,\lambda)&=\int_0^\infty F(a+h-v)
       \min\{F(a+v-h),S(a,v,\lambda)\}\,dv .
\end{align*}
Set \(M=J-3\mathcal W,\ M_c=J-3\mathcal W_c\) as functions of \(a,\lambda\).
For positive \(\lambda\) all integrals are finite and continuous,
since the series is bounded by \(z w^2/(1-w)\) with
\(w=\exp(-v-\lambda/4)\), uniformly integrable on compact
parameter sets. At \(\lambda=0\) we use only \(M_c\), with the
minimum taken as its first entry at \(v=0\). Continuity there
follows by dominated convergence, using \(f_a(v-h)\).

\begin{lemma}[Limit for the necessary test]\label{lem:nec}
Suppose that along a sequence \(s\to\infty\) the shifts
\(d-\log s\to a\in\mathbb R\) and that
\(\varepsilon\log s\to\lambda/2<\infty\). If \(R\to\infty\),
then
\[
     \limsup\frac{I-3V^{\rm cap}_R}{BC_\infty}
                     \le M_c(a,\lambda).
\]
\end{lemma}
\begin{proof}
Write \(u=(k-D/2)/B\), with mesh \(1/B\to0\).
By \namedref{Lemma}{lem:max} and \eqref{e:slice} the normalized count
\(I_k/C_\infty\) at any sequence of mesh points tending to \(u\)
converges to \(f_a(u)\). Extend the counts to constant functions
on intervals of width \(1/B\) beginning at each mesh point and
to zero elsewhere. The first-order cost is the same function
cut off to the left of \(-h\) in the limit since
\(2\varepsilon d\to\lambda\). On compact intervals the functions
are bounded by one and convergence holds almost everywhere.
The tails in these integrals are uniformly negligible. For
\(u>0\) the condition on \(Y/B-\log s\) has upper endpoint
\(d-\log s-u\), and the analogous statement holds for \(X\) when
\(u<0\). \namedref{Lemma}{lem:max} and Markov's inequality give a
bound \(O((1+|u|)^{-2})\) for both tails.
The first-order cost is unchanged by the cap, since there
are no higher orders at \(k<P\). By evenness of \(f_a\) the
limit of the signed input and first-order terms is therefore
\[
 2\int_0^\infty f_a(u)\,du-3\int_h^\infty f_a(u)\,du
 =3\int_0^h f_a(u)\,du-\int_0^\infty f_a(u)\,du=J(a,\lambda).
\]

At \(u>-h\), use \eqref{e:slicep} for each fixed \(n\ge2\).
In the first term \(nk/B-\log s\to+\infty\).
In the subtracted term
\[
       (nk-Q_n)/B-\log s=d-\log s+n(u+B_0t/B).
\]
The upper endpoint for the other coordinate tends to \(a-u\).
Thus the limiting fraction at this \(n\) is
\[
       F(a-u)\{1-F(a+n(u+B_0\lambda))\}.
\]
For a fixed finite list of orders the cap can only decrease the
cost relative to the full list, and the capped functions are bounded
by the input function. Apply dominated convergence for that list.
Let its endpoint increase to infinity and use monotone convergence.
In the resulting integral on \((-h,\infty)\) set \(v=u+h\).
Then \(u+B_0\lambda=v+\lambda/4\) and \(F(a-u)\) is a common
factor of the input and violation fractions. The remaining two
entries in the minimum are \(F(a+v-h)\) and \(S(a,v,\lambda)\).
Their minimum gives precisely the integrand of \(\mathcal W_c\)
after restoring the factor. For \(\lambda=0\) the series is still
finite at every \(v>0\), and the value at zero does not affect
the integral.
This proves the asserted inequality, also when \(\lambda=0\).
\end{proof}

\begin{lemma}[Sufficiency]\label{lem:suff}
If \(\varepsilon\log s\to\lambda/2\) with \(0<\lambda<\infty\)
and \(M(a,\lambda)>0\) for some fixed \(a\), the ordinary test
succeeds eventually.
\end{lemma}
\begin{proof}
Use the independent geometric variables of \namedref{Section}{ya:sec}
with \(B=D/(2(\log s+a))\). This scale is positive eventually.
The two centered variables again converge to independent Gumbel
variables by the spacing argument there, since
\(w/B=O(s^{-5}\log s)\), with \(w=\sum p^j\). Their centered
second moments are bounded by the exponential maximum tails in
\namedref{Lemma}{lem:max}. Apply the same mesh argument as in
\namedref{Lemma}{lem:nec}, now with probabilities instead of volume
fractions and without the cap. To control the infinite sum note
that for \(v=(k-P)/B\ge0\) the probability of an order \(n\)
violation at this \(k\) is at most
\[
    e^{-a}\exp\{-n(v+t/(4B))\}.
\]
Indeed \(X/B\) is bounded by the exponential maximum in the
coupling, whereas a violation requires
\(X/B>(nk-Q_n)/B=\log s+a+n(v+t/(4B))\).
Each exponential exceeds that threshold with probability at most
\(s^{-1}e^{-a-n(v+t/(4B))}\). Sum over \(s-1\) variables.
The sum over \(k\), divided by \(B\), is at most
\(e^{-a}e^{-nt/(4B)}(1/B+1/n)\) by integration of the decreasing
exponential. As \(t/B\to\lambda>0\), these estimates are summable
uniformly in all sufficiently large lengths. The normalized
weighted difference therefore tends to \(M(a,\lambda)\).
Summation by parts as in \namedref{Section}{ya:sec} supplies an integer
cutoff with positive difference.
\end{proof}

\subsection{A variational formula}
Let \(\lambda_-=0.80770,\ \lambda_+=0.80772\) and
\(K=[7/4,2]\). \namedref{Section}{sec:cert} establishes
\begin{equation}\label{e:numerical}
\begin{aligned}
 M_c(a,\lambda_-)&<0 &&(-1\le a\le4),\\
 M_c(a,\lambda_+)&<0 &&(-1\le a\le4,\ a\notin K),\\
 M(1.85,\lambda_+)&>0 .
\end{aligned}
\end{equation}
We first explain why these inequalities suffice.

At a fixed centered weight \(u\), the capped cost is \(f_a(u)\)
if \(u<-A\lambda\). Otherwise it is
\[
 F(a-u)\min\left\{F(a+u),
        \sum_{n\ge2}\big(1-F(a+n(u+B_0\lambda))\big)\right\}.
\]
It is nonincreasing in \(\lambda\), since the first branch can
only change to the second and each summand in the latter decreases.
Thus \(M_c(a,\lambda)\) is nondecreasing for fixed \(a\).

For \(a\le-1,\ 0<\lambda\le\lambda_+\), take \(-h\le u\le0\).
The ratio of the square cost to \(f_a(u)\) is at least
\[
 e^z\left(1-\exp(-z e^{-2 B_0\lambda_+})\right)>1 .
\]
Indeed \(z\ge e>2.7\), \(2B_0\lambda_+<2.01\) and
\(e^{-2.01}>1/8\). The cap is saturated throughout the negative
half of the real line. Thus \(M_c\le-\int_0^\infty f_a<0\).
For \(a\ge4\), \(J\le2h-\int_h^{3.5} f_a\).
On \([h,2.5]\) the function is at least \(0.79\), and on
\([2.5,3.5]\) it is at least \(0.53\), by substitution of
\(a=4\) and the respective right endpoints. Since \(h<0.802\),
the integral exceeds \(2h\), so \(M_c<0\).

For \(a\in K,\ \lambda_-\le\lambda\le\lambda_+\), the cap is
inactive on \(v\ge0\). Indeed \(z<0.174\),
\(e^{-\lambda/4}<0.818\), and
\[
 S(a,v,\lambda)\le0.174\frac{0.818^2}{1-0.818}
      <0.65<\exp(-0.174 e^{0.802})\le F(a+v-h).
\]
In this rectangle \(M=M_c\). All elementary exponential bounds
in this paragraph and the preceding one follow, for example, by
bounding \(\exp x\) for \(0\le x\le 6\) by its Taylor polynomial
through degree 40 with remainder at most
\(x^{41}/(41!(1-x/42))\), and using reciprocals.

For these \(a\), \(M(a,\lambda)\) is strictly increasing for
every \(\lambda\ge\lambda_-\). The function \(J\) increases
strictly. For the \(n\)-th term of \(\mathcal W\) put
\(x_0=z e^{-n\lambda/4},\ x=x_0e^{-nv},\ c=z e^{-A\lambda}\).
Here \(x_0<0.174,\ c<0.1\). Differentiation in \(\lambda\)
of \(e^{-c e^v}(1-e^{-x})\) gives
\[
 e^{-c e^v}\left(Ace^v(1-e^{-x})-\frac n4 x e^{-x}\right).
\]
Its absolute value is bounded by
\(0.174(0.1e^{-(n-1)v}+(n/4)e^{-nv})\).
Use \(e^{-x}>0.8\) and \(1-e^{-x}\le x\).
The integral of the derivative is at most
\[
 x_0\left\{\frac{c}{n-1}
             -\frac15\left(1-\frac{nc}{n-1}\right)\right\}<0,
\]
using \(e^{-ce^v}\ge 1-ce^v\) in the negative term.
This proves the assertion by termwise comparison.

Define \(\gamma_*\) by
\begin{equation}\label{e:gamma}
  \max_{a\in K} M(a,2\gamma_*)=0,\qquad
                   \lambda_-<2\gamma_*<\lambda_+ .
\end{equation}
The maximum is continuous by uniform continuity on the compact
rectangle, and strictly increasing by evaluating at a maximizer
of the smaller parameter. Its endpoint signs follow from
\eqref{e:numerical}. This proves existence and uniqueness.

\begin{proof}[Proof of \namedref{Theorem}{th:main}]
If the first assertion fails, pass to a subsequence of failures
on which \(\varepsilon\log s\) has a limit in
\((\gamma_*,+\infty]\). For a finite limit choose \(a\) maximizing
\eqref{e:gamma}. Strict increase and \namedref{Lemma}{lem:suff}
give a contradiction. For an infinite limit use
\namedref{Theorem}{ya:thm}. For the second assertion, suppose there
is a sequence of successful cutoffs. We may pass to a subsequence
on which \(\varepsilon\log s\to\lambda/2<\gamma_*\).
\namedref{Lemma}{lem:escape} excludes zero cutoffs and unbounded shifts
after passage to a subsequence. Extract a convergent subsequence
of shifts with limit \(a\). If \(\lambda\le\lambda_-\), monotonicity
and the first bound of \eqref{e:numerical}, with the two exterior
estimates, give \(M_c(a,\lambda)<0\). For larger \(\lambda\)
use the second bound outside \(K\) and strict increase on \(K\).
This contradicts \namedref{Lemma}{lem:nec}.
\end{proof}

\section{Rational bounds for the variational formula}\label{sec:cert}
Here we prove \eqref{e:numerical}. We give both the analytic error
bounds and an integer procedure for checking the finite inequalities.
Write \(w=\exp(-v-\lambda/4)\). In this section
\(-1\le a\le4\) and \(\lambda\in\{\lambda_-,\lambda_+\}\).
Thus \(w\le e^{-\lambda_-/4}<5/6\).

\subsection{Truncation and pointwise estimates}
Define \(U\) by replacing the two infinite integration limits in
\(M_c\) by 8. Both tails have negative sign, so \(M_c\le U\).
For a lower bound on \(M\) at \(a=1.85,\lambda=\lambda_+\)
we truncate in the same way and subtract \(10^{-6}\).
Indeed, with \(z=e^{-1.85}\) between \(0.15\) and \(0.16\), the
omitted positive mass before subtraction is at most
\[
 \frac{\exp(-z e^8)}{z e^8}
       +\frac{3z e^{-16}}{2(1-e^{-8})}<10^{-6}.
\]
For the first term use \(e^u\ge e^8(1+u-8)\) on \(u\ge8\).
For the second, use the geometric bound for \(S\).

At a quadrature node use
\[
 S_4\le S\le S_5,\qquad
 S_k=\sum_{j=1}^k\frac{(-1)^{j-1}z^j}{j!}
                         \frac{w^{2j}}{1-w^j}.
\]
Taylor's theorem for \(1-e^{-x}\) gives the alternating upper and
lower bounds for every \(x\ge0\), and summing each power of
\(x=zw^n\) gives the fraction displayed. For a lower estimate on
the capped cost take the larger of zero and the minimum of
\(F(a+v-h)\) and \(S_4\), multiplied by \(F(a+h-v)\).
For the upper estimate on the ordinary cost use \(S_5\).

\subsection{One-sided interpolation bounds}
If a function \(b\) on an interval of length \(l\) has second
derivative bounded above by \(g\ge0\), its chord integral exceeds
its integral by at most \(l^2\int g/8\). Indeed the kernel of the
difference on \([0,l]\) is \(K(x)=x(l-x)/2\). As
\(K(0)=K(l)=0,\ K''=-1,\ K'(0)=-K'(l)=l/2\), two integrations
by parts give
\[
 \int_0^l K b''=-[K'b]_0^l+\int_0^l K'' b
 =\frac l2(b(0)+b(l))-\int_0^l b \le \frac{l^2}{8}\int_0^l g .
\]
This upper estimate holds for a minimum of two such functions
with the same upper bound. Subtract a double primitive of \(g\)
from both functions. Their minimum is then concave, as its
hypograph is an intersection of convex sets. Its chord lies below
it, which proves the estimate without differentiating at a corner.
For lower second derivative bounds use the negative function.

For \(b(x)=e^{-x}\), \(x>0\), the derivatives with respect to
\(\log x\) of orders one and two are \(-xe^{-x}\) and
\((x^2-x)e^{-x}\). Both have absolute value at most one and at
most \(x\), by the maxima of \(xe^{-x}\) and \(x^2e^{-x}\)
and by \(|x-1|\le e^x\). Thus \(f_a\) has absolute second
derivative at most four in \(u\) by the product rule, and at
most one in \(a\) by its single exponential expression. For
\(J\) truncated at 8 the integrated absolute second derivative in
the quadrature variable, counting both terms, is below
\(4(3h+8)<44\).

For the \(n\)-th summand of \(F(a+h-v)S\) the product rule gives
absolute second derivative bounds
\[
                 (n+1)^2zw^n\quad\text{in }v,\qquad
                 4zw^n\quad\text{in }a .
\]
The series of bounds converge uniformly. The integral in \(v\)
of the first sum is bounded by
\(z\sum_{n\ge2}(n+1)^2(5/6)^n/n<50z\), by the geometric series
and its derivative. Explicitly, at \(r=5/6\),
\[
 \sum_{n\ge2}(n+2+1/n)r^n
 \le\frac{r}{(1-r)^2}-r+\frac{5r^2}{2(1-r)}<50,\qquad
 \sum_{n\ge2}\frac{r^n}{n}\le\frac{r^2}{2(1-r)}<6 .
\]
The other branch of the minimum after
multiplication is \(f_a(v-h)\), giving an additional bound 32.
The composite trapezoidal rule with intervals of length \(1/N\)
and a shorter final interval as needed thus gives a valid upper
estimate on \(U\) after adding
\begin{equation}\label{e:traperr}
                   \frac{44+3(32+50z)}{8N^2}.
\end{equation}
For the lower estimate on the uncapped expression we subtract
the same error. These are interpolation bounds on the true
integrands. The Taylor estimates apply only at the nodes.

It remains to cover a continuum of shifts. On any interval
\([l,r]\) in \(a\), the truncated \(J\) has second derivative
at least \(-11\). For the two branches of the cost a common
upper bound integrated in \(v\) is
\(8+4e^{-l}\sum_{n\ge2}(5/6)^n/n<8+24e^{-l}\).
The same concavity argument, integrated in \(v\), gives
\[
 U(a,\lambda)\le
  \max\{U(l,\lambda),U(r,\lambda)\}
    +(36+72e^{-l})(r-l)^2/8.
\]
Indeed adding \((36+72e^{-l})a^2/2\) to \(U\) gives a convex
function, and the quadratic interpolation error is bounded by
the term displayed.

\subsection{The finite inequalities}
Start with the five unit intervals from \(-1\) to 4 at depth
\(j=0\). For \(\lambda_+\) skip intervals contained in \(K\).
At depth \(j\) use \(N=2^{\max(6,j+3)}\) at both endpoints.
Include \eqref{e:traperr} and the shift interpolation error.
Accept the interval when the resulting upper bound is negative.
Otherwise bisect, increasing \(j\) by one. For the single lower
bound use \(N=4096\). The resulting strict bounds are
\[
\begin{array}{c|r|r|r|r}
 &\text{accepted}&\text{evaluations}&\max j&\text{upper bound}\\ \hline
 \lambda_-&118&210&9&-0.000004\\
 \lambda_+\text{ off }K&77&130&6&-0.00039
\end{array}
\qquad
\begin{gathered}
 M(1.85,\lambda_+)\\ >0.000014 .
\end{gathered}
\]
Repeated pairs of endpoint and mesh are evaluated once. The
following rounding rules specify the finite verification.
Use the lattice \(10^{-26}\mathbb Z\), rounding products and
quotients outwards. At negative arguments below \(-80\) use
\([0,10^{-26}]\) for the exponential. For all other arguments
\(-80\le x\le10\) use
\[
 (1+x/2^{38})^{2^{38}}\le e^x\le(1-x/2^{38})^{-2^{38}} .
\]
Round the two positive bases outwards after the reciprocal in
the upper bound. Square 38 times with directed rounding.
Use monotonicity for interval arguments. The factors
\(w^j\mapsto w^{2j}/(1-w^j)\) increase on \([0,1)\).
For subtractions interchange the two endpoints of the subtracted
interval. Accumulate the node sums as integers before the division
by twice the lattice scale. These operations give the displayed
bounds, proving \eqref{e:numerical}.

\subsection{A consequence independent of the finite verification}
\begin{corollary}\label{cor:two}
Suppose \(s\to\infty,\ \varepsilon\to0\) and
\(\varepsilon\log s\to0\). Even the relaxed test retaining just
\(n=1,2\) fails eventually at every cutoff.
\end{corollary}
\begin{proof}
Suppose there were successful cutoffs along a subsequence.
\namedref{Lemma}{lem:escape} leaves only a bounded shift, which we may
assume tends to \(a\). By \namedref{Lemma}{lem:max} and the input
part of the mesh argument in \namedref{Lemma}{lem:nec},
\(I/(BC_\infty)\to\int_{\mathbb R} f_a(u)\,du>0\).
But \(I_{\rm mid}/(BC_\infty)\le 2At/B+1/B\to0\).
By symmetry the first order alone then costs
\((1/2+o(1))I\), contradicting success.
\end{proof}

\section{What the count implies for heights}\label{sec:arith}
\subsection{The existing bound on the last exceptional range}
Define \(T_0(x)=x\), \(T_{i+1}(x)=2^{T_i(x)}\). We first
record two implications of external statements, for comparison.
Take an exceptional \(j\) as in \namedref{Section}{sec:count}. Put
\(\delta=\min(\eta,1/3)\), \(n=\lceil64000/\delta\rceil\),
\(u=2^n\), \(k=2^{u^{50}}\).
We use the statement of OpenAI's logarithmic radical inequality
in Sutherland's transcription \cite[effective \(abc\) challenge]{MIT}.
In the namespace \texttt{OAI.NumberTheory.ABC.Effective},
the definitions \texttt{wittLength}, \texttt{digitCount} and
\texttt{heightThreshold} give \(u,k,2^{k^3}\), respectively.
The statement \texttt{log\_radical\_bound} gives
\(H<2^{k^3}\), by contraposition since \(W\le(1-\delta)H\).
If \(j\ge k^3+1\) we would have
\(H\ge 2^j\log2\ge 2^{k^3}(2\log2)>2^{k^3}\). Thus
\[
                 j\le k^3=2^{3\cdot 2^{50n}}.
\]
In particular the number of exceptional indices is at most
\(1+k^3\). The argument takes the stated logarithmic inequality
as an external input.

Alternatively use Yao's row J with
\[
 \delta=\min(\eta,19/55),\qquad
 e=\max\left\{11,\left\lceil
     \frac{3.116/\delta-2}{0.6931471803}\right\rceil\right\}.
\]
Yao \cite[Prop.~2.1, p.~4]{Yao} gives \(c<T_4(90e+5)\), since
\(W\le(1-\delta)H\). Taking two binary logarithms and using
\(2^{2^j}\le c\) gives \(j<T_2(90e+5)\).
Thus a doubly exponential bound on the number of ranges is
already available from either statement, even for the larger
quantity one plus the last index when there is an exception.
We make no priority claim for this deduction.

\subsection{The extra implication required for new constants}
Put \(k_s=2^{2s^{90}}\) and \(L_s=\exp(1000k_s^{10})\), following
\cite[eq.~(1.2), p.~3]{Yao}. In this subsection \(L_s\) is an arithmetic
threshold, distinct from the integer energy cutoff \(L\).
The transfer in \cite[Prop.~4.1, p.~9]{Yao} is formulated for the two rows in
that paper. Yao \cite[Sec.~20, pp.~52--53]{Yao} describes a separate formal source archive
excluded from the manuscript sources. We have not rebuilt that
archive. In particular we cannot infer the following uniform
statement by merely changing the numbers in those two rows.
\namedref{Theorem}{thm:UR} proves the following implication separately,
using the generic span lemma and the external inputs specified
there. Its use below is a forward reference to that mathematical
argument.

\medskip
\noindent\textbf{Hypothesis U.}
Let \(s\ge2048,\ 0<\varepsilon\le1/22,\ s\varepsilon\ge80\).
If for every prime \(p\) and every integer \(D\ge s^6p^{s-1}\)
the ordinary test of \namedref{Section}{sec:count} succeeds at these \(s,\varepsilon\),
then for each positive coprime sum one has
\[
                      W\le(1-7.6\varepsilon)H
                           \ \Longrightarrow\ H<L_s .
\]
\medskip

\begin{proposition}\label{prop:conditional}
Assume Hypothesis U. For either pair \((\beta,\gamma)\) of
\namedref{Theorem}{ya:thm} and any \(0<\delta\le19/55\), let \(e\ge11\)
be an integer such that
\[
                    7.6\gamma\le\delta(0.6931471803 e+\beta).
\]
Then \(W\le(1-\delta)H\) implies \(c<T_4(90e+5)\).
\end{proposition}
\begin{proof}
Set \(s=2^e,\ \varepsilon=\delta/7.6\). Then
\(\varepsilon\le1/22\), and \(\log 2>0.6931471803\) gives the
condition in \namedref{Theorem}{ya:thm}. For instance the logarithm bound
follows by summing \(2\sum_{j=0}^{10}3^{-2j-1}/(2j+1)\).
The function \(s/(\log s+2)\) is increasing for \(s\ge2048\).
Consequently \(s\varepsilon\ge0.40415\cdot2048/(\log2048+2)>80\).
The theorem and Hypothesis U give \(H<L_s\).
Writing \(m=90e+5\), we have \(2^m=32s^{90}\), and hence
\[
   \log_2\log_2 c=\log_2 H-\log_2(\log 2)
   <2000\cdot 2^{20s^{90}}+1<2^{32s^{90}}=T_2(m),
\]
using \(1/2<\log2<1\). Exponentiating twice proves the claim.
\end{proof}

For comparison the three coefficients \(7.6\gamma\) are
\(3.116\) in row J, then \(3.08408\) and \(3.07154\) here.
At \(\delta=1/42\) set \(q=(42\cdot7.6\gamma-\beta)/0.6931471803\).
Direct multiplication by the positive denominator gives
\[
 \begin{array}{c|c|c|r|r}
 \beta&\gamma&\text{bounds on }q&e=\lceil q\rceil&90e+5\\\hline
 2&0.41&185<q<186&186&16745\\
 2&0.4058&183<q<184&184&16565\\
 1.85&0.40415&183<q<184&184&16565
 \end{array}
\] The latter two use U, proved in \namedref{Theorem}{thm:UR}. \namedref{Theorem}{th:main} puts the limiting coefficient
\(7.6\gamma_*\) strictly between \(3.06926\) and \(3.069336\) for
this count. It places no such restriction on other auxiliary
constructions or on the best height bound.

\section{From a successful count to local polynomials}\label{sec:local}
Use the parameters of \namedref{Section}{sec:count}, with \(L\) a successful cutoff. Here \(p\) is prime, \(K=\overline{\mathbb F}_p\), and \(W_s(K)\)
is the ring of length-\(s\) \(p\)-typical Witt vectors. Its sum and
product are given by reducing the universal integral polynomials
characterized by addition and multiplication of the ghost components
\(\sum_{i=0}^j p^i X_i^{p^{j-i}}\), \(0\le j<s\).
Use weight \(p^j\) and energy \(jp^j\) on slot \(j\) and extend
both additively on monomials. Degree and energy bounds apply to
every monomial. A chart is an invertible linear Witt change on a
pair of vectors with constant coefficients. The first-variable
order is the smallest weight in the first vector among monomials
in this chart. We set the order of zero to infinity. In a given
chart use \(X,Y\) for the vectors, replacing the numerical weights
of \namedref{Section}{sec:count}. For a multi-index \(\alpha\) set
\(|\alpha|_p=\sum_{j=0}^{s-1}p^j\alpha_j\).
We use the substitution, translation and index lemmas of
\cite[Lemmas~2.2, 3.3 and~3.4, pp.~11 and~15]{OpenAI}. We give the details of
their application because the constants and homogeneity matter.

\begin{proposition}\label{prop:poly}
For any three charts, success of the ordinary test gives a
nonzero homogeneous form \(F\) of weight \(D\), energy at most
\(L\), and first order at least \(P\) in each chart. In every
chart, with \(G,Y\) independent Witt variables,
\[
          v_{G_0} F(G^n,Y)\ge Q_n\qquad(n\ge2),
\]
where \(v_{G_0}\) is divisibility order in slot zero of \(G\).
\end{proposition}
\begin{proof}
The input monomials span a space of dimension \(I\). Witt
multiplication is separately homogeneous in each vector, and
addition is jointly homogeneous, by the triangular ghost
identities. A chart and its inverse preserve exact total weight
and do not increase the energy bound by the substitution lemma.
In one chart first eliminate the monomials of first weight
below \(P\). This costs the \(n=1\) count. A surviving monomial
of first weight \(k\) has weight \(nk\) in \(G\) and \(D-k\)
in \(Y\) after the power substitution. Its energy remains at
most \(L\) by the same lemma. Thus every possible offending
coefficient is among the rows \eqref{e:viol}, for \(i\) now
the exponent of \(G_0\). All coefficients are linear in the
original unknowns. The resulting subspace in each chart has
codimension at most \(V\). The intersection has dimension at
least \(I-3V>0\).
\end{proof}

\begin{theorem}[Evaluation and jets]\label{th:jets}
Assume the numerical hypotheses of \namedref{Theorem}{ya:thm} on
\(s,\varepsilon\). Fix an integer \(T_0\ge s^6\).
For every sufficiently large prime \(p\), let three charts be
given, and take any finite list of pairs \((x_1,x_2)\) with
\(x_2\) a unit and the bases of \(x_1/x_2\) distinct.
One may remove at most \((8T_0)^{2^s}\) pairs. For each remaining
pair and each positive multiple \(T\) of \(T_0\) there is a form
\(f\) of weight at most \(D=Tp^{s-1}\) nonzero there, with
first order at least \((1/2-\varepsilon)D\) in all three charts.
Put \(\rho=\varepsilon/(400s)\). In each chart, for independent
Witt variables \(G,Z,\Delta,Y\), one has
\[
 v_{G_0}\big([\Delta^\alpha]f(G^n Z+\Delta,Y)\big)
 \ge \big((n-1)/2-1.247n\varepsilon\big)D
 \quad(n\ge1,\ |\alpha|_p\le\rho D).
\]
Brackets extract the indicated monomial after Witt operations.
\end{theorem}
\begin{proof}
Take \(p>5s/\varepsilon\) and large enough for the index lemma
below. Apply \namedref{Theorem}{ya:thm} and \namedref{Proposition}{prop:poly}
at \(D_0=T_0p^{s-1}\). Write \(F\) in the original pair of
variables \(\mathcal X,\mathcal Y\), to distinguish the vectors
from their slots. Choose a unit \(y\) with
\(F(\,\cdot\,,y)\ne0\) by density of the open set of units.
For each target put \(u=y/x_2\). The bases of \(ux_1\) remain
pairwise distinct because they are the given bases times \(y_0\).

The index of a univariate form at a point is the least weight of
a nonzero coefficient in its expansion under a Witt increment.
In \cite[Lemma~3.4 and eq.~(3.3), p.~15]{OpenAI} take \(A_s=T_0\),
\(\delta_s=\rho T_0\). We have \(\delta_s\ge1\) by the elementary estimate \(s\varepsilon\ge80\) in the proof of
\namedref{Proposition}{prop:conditional}. This estimate precedes the use of Hypothesis U. The recursion sets
\(\delta_j=1\) for \(j<s\) and
\[
 A_{j-1}=\lceil4/\delta_j\rceil(1+A_j)A_j\le8A_j^2 .
\]
Here each \(A_j\) is integral by downward induction, so that
\(\lfloor A_j\rfloor=A_j\), and \(\lceil4/\delta_j\rceil\le4\).
Iterating \(8A_{j-1}\le(8A_j)^2\) gives \(8A_1\le(8T_0)^{2^{s-1}}\). The number of distinct
bases of points of index at least \(\rho D_0\) is at most
\(\lfloor A_1/\delta_1\rfloor\). Remove the corresponding
targets. At any remaining one choose a coefficient
\[
         F_1(\mathcal X,\mathcal Y)
         =[B^\beta]F(u\mathcal X+B,u\mathcal Y),
         \qquad r=|\beta|_p<\rho D_0,
\]
nonzero there, using an independent Witt increment \(B\).
In a chart the arguments become \(uX+cB,uY+c'B\) for fixed
Witt scalars \(c,c'\). A monomial of first weight \(k\) has
joint weight at least \(k\) in \(X,B\) after this substitution.
Consequently \(F_1\) has degree at most \(D_0\) and first order
at least \((1/2-0.992\varepsilon)D_0-r\).

For \(p\nmid n\), put \(b=((n-1)/2-1.242n\varepsilon)D_0\).
The translation lemma \cite[Lemma~3.3, p.~15]{OpenAI} applied with
integer exponent \(\max(0,\lceil b\rceil)\), justified by
\namedref{Proposition}{prop:poly} for \(n\ge2\) and by \(b<0\) for \(n=1\),
gives valuation at
least \(b-(n+s-1)w\) at increment weight \(w\) in
\(F(G^n Z'+\Delta',Y')\). Substitute \(Z'=u,\ \Delta'=cB\)
and \(Y'=uY+c'B\). The new arguments introduce no \(G\),
and only \(w\le r\) can contribute. Thus \(F_1(G^n,Y)\)
has valuation at least \(b-(n+s-1)r\).
Take \(l=T/T_0\) and \(f=F_1^l\), so \(lD_0=D\).
The degree is at most \(lD_0\), the value is a power of a nonzero
field element, and the first order is at least
\((1/2-0.992\varepsilon-\rho)D\ge(1/2-\varepsilon)D\).
The initial valuation at \(G^n\) is at least \(l(b-(n+s-1)r)\)
by additivity under multiplication. The same translation lemma applied
to \(f\), with its lower valuation bound rounded up to a
nonnegative integer, now gives
\[
 \frac1D v_{G_0}\big([\Delta^\alpha]f(G^nZ+\Delta,Y)\big)
 \ge (n-1)/2-1.242n\varepsilon-2(n+s-1)\rho.
\]
Since \(n+s-1\le ns\), this proves the desired bound.

For \(p\mid n\), before substituting \(G^nZ\), each coefficient
of the increment of weight at most \(\rho D\) has first order
at least \((1/2-\varepsilon-\rho)D\), by joint homogeneity.
Its energy is at most \((s-1)D\) and remains so under the
substitution lemma. The resulting \(G\)-weight is at least
\(n(1/2-\varepsilon-\rho)D\). All positive \(G\)-slots together
account for at most \((s-1)D\) of it. Hence the base exponent
divided by \(D\) is at least
\(n(1/2-\varepsilon-\rho)-(s-1)\).
Subtracting the desired bound leaves
\(n(0.247\varepsilon-\rho)-s+3/2\).
Since \(n\ge p>5s/\varepsilon\) and
\(\rho\le0.0025\varepsilon\), this difference exceeds
\((5\cdot0.2445-1)s+3/2>0\).
The removed targets were fixed before the choice of \(T\).
\end{proof}

\section{A polynomial length for restricted multiplicities}
\label{sec:restricted-multiplicities}

We consider a variant of the count in \cite[Sec.~3, pp.~6--9]{Yao}.
The set of exponents in the divisibility tests will be part of the
data. This variant is applicable when each arithmetically significant
exponent can be taken large. It also identifies a separate
single-target assertion needed for an implication about heights.

\subsection{The restricted count}
Let \(0<\varepsilon\le 1/40\), \(s\ge 2/\varepsilon^2\) integral,
and let \(p\) be prime. Set
\[
 M=\left\lceil\frac{4s}{\varepsilon}\right\rceil,\qquad
 \mathcal N=\{1\}\cup\{M,M+1,\ldots,2M-1\}.
\]
We have \(s\ge3200\), \(s\varepsilon\ge80\), and \(2M-1\le s^2\)
because \(2M-1\le 8s/\varepsilon+1\le s^2/10+1\).
Take an integer \(D\ge s^6p^{s-1}\) and put
\[
 P_*=(1/2-0.992\varepsilon)D,\qquad
 Q_n=\big((n-1)/2-1.242n\varepsilon\big)D,\qquad
 L=(s-1)D .
\]
For nonnegative integers \(u_j,v_j\), \(1\le j<s\), write
\[
 X_+=\sum_{j=1}^{s-1}p^j u_j,\qquad
 Y_+=\sum_{j=1}^{s-1}p^j v_j,\qquad
 \mathcal E=\sum_{j=1}^{s-1}jp^j(u_j+v_j).
\]
An input consists of these exponents and nonnegative integers \(i,h\)
such that \(i+X_++h+Y_+=D\) and \(\mathcal E\le L\).
A violation of order \(n\) has \(\mathcal E\le L\) and
\(i+X_++n(h+Y_+)=nD\). At \(n=1\) we further require
\(i+X_+<P_*\). At \(n\ge2\) we require \(i+X_+\ge nP_*\) and
\(i<Q_n\). The latter restrictions are those of
\cite[eq.~(3.1), p.~6]{Yao}. Write \(N\) for the number of inputs and
\(V_n\) for the number of violations at order \(n\).

\begin{proposition}\label{prop:restricted-pack}
One has \(V_1<N/15\) and \(V_n=0\) for every \(n\ge M\).
In particular \(3\sum_{n\in\mathcal N}V_n<N/5\).
\end{proposition}
\begin{proof}
Suppose \(n\ge M\). A violation would imply
\[
 X_+>nP_*-Q_n=(1/2+n\varepsilon/4)D
       \ge (s+1/2)D>(s-1)D\ge\mathcal E\ge X_+ .
\]
For \(n=1\) the energy constraint holds for every input since
\(\mathcal E\le(s-1)(X_++Y_+)\). We may omit \(h\), which is
uniquely determined by the other exponents. The remaining lattice
coordinates are \(i,p^ju_j,p^jv_j\) for \(1\le j<s\), with the initial
coordinate \(i\) occurring once. Their number is \(d=2s-1\).
Put \(A_{\rm mesh}=\sum_{j=0}^{s-1}p^j\), \(W_{\rm mesh}=2A_{\rm mesh}-1\) and
\(V_{\rm mesh}=\prod_{j=1}^{s-1}p^{2j}\). Attach to each lattice point the
half-open rectangle extending to the next mesh point in each coordinate.
Its volume is \(V_{\rm mesh}\). Rounding down in all coordinates shows that
the cells of the inputs cover the nonnegative simplex of size \(D\),
so \(NV_{\rm mesh}\ge D^d/d!\). The cells of violations lie in the simplex of
size \(D+W_{\rm mesh}\), and in each such cell the sum of the \(s\) coordinates
from the first block is less than \(P_*+A_{\rm mesh}\).
After division by \(D+W_{\rm mesh}\) the latter threshold is at most
\[
 \frac{P_*+A_{\rm mesh}}{D+W_{\rm mesh}}\le\frac12-0.992\varepsilon+s^{-5}
              \le\frac12-0.99\varepsilon .
\]
Here \(A_{\rm mesh}/D\le s^{-5}\) and \(s\varepsilon\ge80\).

For normalized Lebesgue measure on the unit simplex the sum \(Z\)
of the first block has density
\[
 \frac{(2s-1)!}{((s-1)!)^2}z^{s-1}(1-z)^{s-1}\quad(0<z<1).
\]
Indeed the slice of the first block has density
\(z^{s-1}/(s-1)!\) in its total, and the remaining \(s-1\)
coordinates have available volume \((1-z)^{s-1}/(s-1)!\).
The normalizing simplex volume is \(1/(2s-1)!\).
By symmetry the mean is \(1/2\), and integrating \(z^2\) against
this density gives \(s(s+1)/((2s)(2s+1))\). Hence the variance is
\(1/(4(2s+1))\). The cell bounds and Chebyshev's inequality now give
\[
 \frac{V_1}{N}\le
 \left(1+\frac{W_{\rm mesh}}{D}\right)^d
 \Pr(Z\le1/2-0.99\varepsilon)
 \le \frac{\exp(4/s^4)}{4(2s+1)(0.99\varepsilon)^2}
 < \frac{1.01}{16(0.99)^2}<\frac1{15}.
\]
This proves the assertion.
\end{proof}

\subsection{Power substitutions and jets}
A slot of index \(j\) has weight \(p^j\). All coordinates of each
independent Witt vector are indeterminates. The order in a direction
is the least weight in the first vector of a Witt coordinate system
among the monomials of the expanded polynomial.

\begin{corollary}\label{cor:restricted-jet}
In any three invertible linear Witt coordinate systems on a pair of
length-\(s\) Witt vectors over a field of characteristic \(p\), a
subspace of dimension greater than \(4N/5\) of the homogeneous
forms of weight \(D\) has order at least \(P_*\) in every system.
For every such form \(F\), in any of the three systems, put
\(X=G^nZ'+\Delta\), holding the second variable \(Y\) fixed.
Whenever \(n=1\) or \(n\ge M\), every coefficient in the increment
\(\Delta\) through weight \(\varepsilon D/(400s)\) is divisible by
\(G_0^{\max(0,\lceil Q_n\rceil)}\).
\end{corollary}
\begin{proof}
In each chart the monomials of weight \(D\) are a basis because Witt
linear changes and their inverses preserve weight. Each order
condition therefore costs \(V_1\) linear equations. Their ranks
add to at most \(3V_1<N/5\).

Write \(F(T+\Delta,Y)=\sum_\alpha F_\alpha(T,Y)\Delta^\alpha\)
in each chart, where \(r(\alpha)=\sum_{j=0}^{s-1}p^j\alpha_j\).
Homogeneity of Witt addition implies every monomial of \(F_\alpha\)
has \(T\)-weight at least \(P_*-r(\alpha)\).
Write \([a]=(a,0,\ldots,0)\) for the Teichm\"uller representative.
The ideal \(I\) of vectors with zero first slot has \(I^s=0\)
over any characteristic-\(p\) algebra, by the Witt product
filtration \cite[eq.~(2.3), p.~11]{OpenAI}. Indeed the product
of vectors with at least \(i,j\) initial zero slots has at least
\(\min\{i+j,s\}\) such slots. Put \(U=G-[G_0]\in I\).
For \(n\ge M>s\) the binomial formula therefore gives
\[
 G^n=[G_0]^{n-s+1}\sum_{j=0}^{s-1}\binom nj[G_0]^{s-1-j}U^j .
\]
Multiplication by \([a]\) scales slot \(j\) by \(a^{p^j}\).
The factor persists after multiplication by \(Z'\). Every
monomial of \(T\)-weight \(k\) thus contributes at least
\((n-s+1)k\) to the order in \(G_0\). Since
\(r(\alpha)\le\varepsilon D/(400s)\le0.001\varepsilon D\),
the resulting order is at least
\[
 (n-s+1)(P_*-r(\alpha))
 \ge \big(n/2-0.993n\varepsilon-(s-1)/2\big)D.
\]
Subtracting \(Q_n\) gives a lower bound
\((0.249n\varepsilon-(s-2)/2)D>0\) for the difference.
The case \(n=1\) is vacuous since \(Q_1<0\).
\end{proof}

\subsection{The arithmetic input and its consequence}
Write \(a_0=a,a_1=b,a_2=c\) for positive integers with \(a+b=c\)
and \(\gcd(a,b)=1\). Let \(H=\log c\) and
\(W=\log\operatorname{rad}(abc)\), where the radical is the
product of the distinct prime divisors. For a prime \(\ell\) write
\(e_\ell=v_\ell(abc)\), the exponent of \(\ell\) in \(abc\).
Define the intermediate contribution by
\[
 B_M(a,b,c)=\sum_{2\le e_\ell<M}(e_\ell-1)\log\ell .
\]
The next assertion specifies a version of the arithmetic implication
used here. \namedref{Theorem}{thm:UR} establishes it under the external
inputs stated there. The count in
\cite[Prop.~4.1, p.~9]{Yao} has all exponents and its proof uses a
grouping at \(\lceil80/\varepsilon\rceil\). The numerical parameters
\(k_s=2^{2s^{90}}\), \(L_s=\exp(1000k_s^{10})\) and \(7.6\)
below are from \cite[eqs.~(1.2) and (4.1), pp.~3 and~9]{Yao}.

\medskip
\noindent\textbf{Hypothesis R.}
For the parameters of this section, suppose a finite set
\(\mathcal A\subseteq\{1,\ldots,s^2\}\) contains \(1\) and
there are positive integers \(g_{i,n}\) with
\[
 a_i=\prod_{n\in\mathcal A}g_{i,n}^{\,n}\quad(0\le i\le2),
 \qquad W_*=\sum_{i=0}^2\sum_{n\in\mathcal A}\log g_{i,n}
       \le(1-7.6\varepsilon)H .
\]
The factors for one \(i\) may share prime divisors.
Suppose further that for each prime \(p\) and each integer
\(D\ge s^6p^{s-1}\) one has \(3\sum_{n\in\mathcal A}V_n<N\)
at the cutoff \(L=(s-1)D\).
Then \(H<L_s\).
\medskip

The proof of R in \namedref{Theorem}{thm:UR} works with the indicated
factorization and only its specified power tests. The digit and
matrix estimates there allow the exponent bound \(s^2\).
A separate argument supplies nonvanishing at the prescribed
target under this restricted count. The dimension of
the kernel in \namedref{Corollary}{cor:restricted-jet} alone does not
imply nonvanishing at that target.

\begin{proposition}\label{prop:restricted-transfer}
Fix \(0<\eta\le1/2\), and take
\[
 \varepsilon=\eta/20,\qquad s=\lceil800/\eta^2\rceil,\qquad
 M=\lceil4s/\varepsilon\rceil.
\]
Whenever \(W+B_M(a,b,c)\le(1-\eta/2)H\), the factorization and
counting premises of Hypothesis R hold with \(\mathcal A=\mathcal N\).
Consequently, by Hypothesis R as proved in \namedref{Theorem}{thm:UR}, such triples satisfy
\[
        c<T_3\big(21(801/\eta^2)^{90}\big),\qquad
        T_0(x)=x,\quad T_{j+1}(x)=2^{T_j(x)}.
\]
In particular this applies if \(W\le(1-\eta)H\) and
\(B_M(a,b,c)\le\eta H/2\).
\end{proposition}
\begin{proof}
The length is \(\lceil2/\varepsilon^2\rceil\), so
\namedref{Proposition}{prop:restricted-pack} proves the count.
Start all \(g_{i,n}\) at one. Each prime dividing \(abc\) divides
exactly one \(a_i\), by coprimality and the additive relation.
For \(1\le e_\ell<M\) put \(\ell^{e_\ell}\) into \(g_{i,1}\).
For \(e_\ell\ge M\), write \(e_\ell=qM+r\) with \(q\ge1\)
and \(0\le r<M\). Multiply \(g_{i,M}\) by \(\ell^{q-1}\)
and \(g_{i,M+r}\) by \(\ell\), combining the operations if \(r=0\).
The exponent supplied is \((q-1)M+(M+r)=e_\ell\).
The charge in \(W_*\) is \(q\log\ell\le e_\ell(\log\ell)/M\)
for these large exponents. The smaller exponents cost their radical
contribution plus the corresponding terms of \(B_M\). Thus
\[
 W_*\le W+B_M+\frac{\log(abc)}{M}
     \le \left(1-\frac{\eta}{2}+\frac{3}{M}\right)H
     \le (1-7.6\varepsilon)H ,
\]
since \(3/M\le3\varepsilon/(4s)\) and
\(\eta/2=10\varepsilon\). This proves the factorization and count without external height inputs.

Under Hypothesis R we have \(H<\exp(1000\cdot 2^{20s^{90}})\).
As \(\log_2 e<2\), taking logarithms twice gives
\[
 \log_2\log_2 c
  = \log_2 H+\log_2(\log_2 e)
  < 2000\cdot2^{20s^{90}}+1
  < 2^{21s^{90}} .
\]
The inequalities \(s\le801/\eta^2\) and
\(\log_2\log_2 T_3(u)=2^u\) finish the proof.
\end{proof}

\section{Cancellations in a single direction at arbitrary length}
\label{sec:power-syzygies}

The energy bound for Witt powers admits cancellations which persist
for every exponent. We give explicit relations between consecutive
slots and two applications to dimension estimates. All assertions
in this section concern a single direction, with the complementary
variable free to occur as a coefficient. The construction of the
forms and the count are independent of the numerical experiments.

Let \(s\ge4\), let \(k\) be a field of characteristic \(p>0\),
and work with \(p\)-typical Witt vectors of length \(s\). For
\(X=(x,X_1,\ldots,X_{s-1})\), write
\[
 X=[x]U,\qquad [x]=(x,0,\ldots,0),\qquad
 U=(1,u_1,\ldots,u_{s-1}),\qquad u_i=X_i/x^{p^i}
\]
after inverting \(x\). This identity follows from the Teichm\"uller
scaling rule, which multiplies slot \(i\) by \(x^{p^i}\).
For a monomial \(u^\alpha\) put
\[
 w(\alpha)=\sum_{i=1}^{s-1}p^i\alpha_i,\qquad
 E(\alpha)=\sum_{i=1}^{s-1}ip^i\alpha_i .
\]
We use \(w(f)\) and \(E(f)\) for the maximum of the respective
quantities over the support of a polynomial \(f\), with value
\(-\infty\) for zero. A form of \(X\)-weight \(m\) is uniquely
\(x^m f(U)\) with \(w(f)\le m\). Indeed the power of \(x\)
associated with \(u^\alpha\) after clearing denominators is
\(m-w(\alpha)\).

For an integer \(e\ge1\), let \(V\) be another principal unit
independent of \(U\). Write \(v_g\) for the least exponent of \(g\)
in a polynomial, with \(v_g(0)=+\infty\). In
expressions involving \(U^eV\), the weight \(w\) will count only
the variables of \(U\). For independent Witt variables \(G,Z\)
with bases \(g,z\), respectively, normalizing each vector as above
gives
\begin{equation}\label{eq:syzygy-norm}
 v_g\bigl(F(G^e Z)\bigr)
       =em-w\bigl(f(U^e V)\bigr),\qquad F(X)=x^m f(U).
\end{equation}
To verify this identity, first expand \(f(U^eV)\) with coefficients
in the variables of \(V\). Upon substituting \(u_i=G_i/g^{p^i}\)
and \(V_i=Z_i/z^{p^i}\) the coefficient of \(u^\alpha\) gains
the factor \(g^{em-w(\alpha)}z^m\) in \(F(G^e Z)\).
The distinct monomials in \(G_1,\ldots,G_{s-1}\) remain independent
over the function field in \(Z\). The same identity holds with
\(Z=1\) and \(V=1\) by the identical argument.

\subsection{The terms of largest weight}
For \(1\le i<s\) the integral ghost polynomial of a principal unit is
\[
  W_i(U)=1+\sum_{h=1}^i p^h u_h^{p^{i-h}} .
\]
Let \(A_i=(U^e V)_i\), using the same symbol for the integral
coordinate polynomial and its reduction modulo \(p\).
We claim the identity in characteristic \(p\)
\begin{equation}\label{eq:syzygy-leading}
 A_i=\binom ei u_1^{ip^{i-1}}+R_i,\qquad
                         w(R_i)\le(i-1)p^i.
\end{equation}
Here the binomial coefficient is reduced after its evaluation over
the integers. Work modulo \(p^{i+1}\) in the integral identity
\[
 p^i A_i=W_i(U)^e W_i(V)-1-
                    \sum_{h=1}^{i-1}p^h A_h^{p^{i-h}}.
\]
A term with \(b\) factors from \(W_i(U)-1\) has weight \(bp^i\)
and is divisible by \(p^b\). For \(h<i\), assume by induction that
\eqref{eq:syzygy-leading} holds for \(A_h\), so that we can
write \(A_h=B_h+pC\) over the integers with \(w(B_h)\le hp^h\).
This step is vacuous at \(i=1\). In the expansion of
\((B_h+pC)^{p^{i-h}}\), consider a term with \(t\ge1\)
factors of \(pC\). The valuation of
\(\binom{p^{i-h}}t\) is at least \(i-h-v_p(t)\), since
\(t\binom{p^{i-h}}t=p^{i-h}\binom{p^{i-h}-1}{t-1}\).
As \(t-v_p(t)\ge1\), every such contribution after multiplying
by \(p^h\) vanishes modulo \(p^{i+1}\).
The remaining term with \(B_h\) alone has weight at most
\(hp^i\le(i-1)p^i\). In \(W_i(U)^e W_i(V)\), terms of weight
\(ip^i\) require \(i\) factors from \(W_i(U)-1\). To survive
modulo \(p^{i+1}\) all \(i\) must be \(p u_1^{p^{i-1}}\)
and the constant term \(1\) must be taken from \(W_i(V)\).
This proves \eqref{eq:syzygy-leading}.

\subsection{An explicit family of relations}
For \(2\le j\le s-2\) put
\begin{equation}\label{eq:syzygy-family}
 C_j=j^2u_j^{2p}-(j^2-1)u_{j-1}^{p^2}u_{j+1}
             -u_1^{p^j}u_j^p u_{j-1}^{p^2}.
\end{equation}
For \(j=2\) the last term is \(-u_1^{2p^2}u_2^p\).
Divide the energies by \(p^{j+1}\). The first gives \(2j\),
the second gives \((j-1)+(j+1)\), and the third gives
\(1+j+(j-1)\). Thus every displayed monomial has energy
\(2jp^{j+1}\). Their respective weights are \(2p^{j+1},2p^{j+1},3p^{j+1}\).

\begin{proposition}\label{prop:syzygy-powers}
For all \(e\ge1\) and all \(2\le j\le s-2\) one has
\[
                    w(C_j(U^e V))\le(2j-1)p^{j+1}.
\]
In particular for \(m=(2j-1)p^{j+1}\) the nonzero form
\(x^m C_j(U)\) satisfies \(v_g(F(G^e Z))\ge(e-1)m\)
for every \(e\), although each monomial has energy greater than \(m\).
\end{proposition}
\begin{proof}
Write \(b_i=\binom ei\). In the products of
\eqref{eq:syzygy-family}, the substitution of the leading parts of
\eqref{eq:syzygy-leading} gives the common monomial
\(u_1^{2jp^j}\). Since the \(b_i\) reduce to elements of the prime
field its coefficient is
\[
            j^2 b_j^2-(j^2-1)b_{j-1}b_{j+1}
                                -e b_j b_{j-1}=0.
\]
Indeed \(j b_j=(e-j+1)b_{j-1}\) and
\((j+1)b_{j+1}=(e-j)b_j\) reduce the left side over the integers
to \([j(e-j+1)-(j-1)(e-j)-e]b_jb_{j-1}\).
Every remaining term loses weight at least \(p^{j+1}\).
In detail, \(A_j^p\), \(A_{j-1}^{p^2}\) and \(A_{j+1}\) each
lose this amount when their corresponding remainder is selected,
by Frobenius and \eqref{eq:syzygy-leading}. The same applies
to \(A_1^{p^j}\). In \(A_j^{2p}\) first take the \(p\)-th
power and then square. Thus the only candidate of weight
\(2jp^{j+1}\) cancels and all remaining terms have weight
at most \(2jp^{j+1}-p^{j+1}\). The original polynomial
\(C_j\) is nonzero in every characteristic since the third
monomial is distinct from the others with coefficient \(-1\).
Since \(2j-1\ge3\), clearing denominators at weight \(m\) is
permitted, and \eqref{eq:syzygy-norm} proves the valuation assertion.
\end{proof}

\subsection{Dimension gain and a basis preserving an energy cutoff}
Denote by \(N_s^{\rm mon}(m)\) the number of monomials in the \(u_i\) with
\(E(\alpha)\le m\), and by \(A_s(m)\) the dimension of the space of
forms \(F\) of \(X\)-weight \(m\) satisfying
\(v_g(F(G^e Z))\ge(e-1)m\) for all \(e\ge1\).
The usual sufficient monomial condition gives \(A_s(m)\ge N_s^{\rm mon}(m)\)
by \eqref{eq:syzygy-leading} and \eqref{eq:syzygy-norm}.

In fact \(N_s^{\rm mon}(m)\) counts precisely the individually admissible
monomials. Choose \(e=p^r-1\) with \(p^r\ge s\).
In characteristic \(p\) the equality
\((1+T)^e=(1+T^{p^r})/(1+T)\) gives
\(\binom ei=(-1)^i\) for all \(1\le i<s\). Hence every leading
term in \eqref{eq:syzygy-leading} survives, so the product attached
to \(u^\alpha\) has weight exactly \(E(\alpha)\) after this
substitution. By \eqref{eq:syzygy-norm} admissibility of this
monomial forces \(E(\alpha)\le m\).

\begin{theorem}\label{thm:syzygy-dimension}
For \(p>s-2\), at fixed \(p,s\), one has
\[
 \liminf_{m\to\infty}\frac{A_s(m)}{N_s^{\rm mon}(m)}
 \ \ge\ \prod_{j=2}^{s-2}\frac{2j}{2j-1}
 \ =\ \frac{4^{s-2}}{2\binom{2s-4}{s-2}}
 \ \sim\ \frac{\sqrt{\pi(s-2)}}2 ,
\]
where the final equivalence concerns the displayed product as
\(s\to\infty\).
\end{theorem}
\begin{proof}
Give \(u_i\) the auxiliary score \(p^i\sqrt{i-1}\) and extend the
score additively to products. Break ties by total degree and
then lexicographically. In \(C_j\) the first monomial has strictly
largest score. Indeed after division by \(p^{j+1}\) the scores are
\(2\sqrt{j-1}\), \(\sqrt{j-2}+\sqrt j\) and
\(\sqrt{j-1}+\sqrt{j-2}\). Strict concavity proves both strict
inequalities and \(j^2\) is nonzero by hypothesis. Consider
the products
\[
 u_1^{a_1}u_{s-1}^{a_{s-1}}
       \prod_{j=2}^{s-2}u_j^{r_j}C_j^{b_j},
 \quad a_1,a_{s-1},b_j\ge0,\qquad 0\le r_j<2p
\]
with integral exponents. Their leading monomials are distinct,
since the exponent \(2pb_j+r_j\) determines \(b_j,r_j\).
Thus these products are linearly independent. Count those with
\[
 p a_1+(s-1)p^{s-1}a_{s-1}
       +\sum_{j=2}^{s-2}\big(jp^j r_j+(2j-1)p^{j+1}b_j\big)
          \le m .
\]
The left side bounds their weight after every substitution \(U^eV\)
by \namedref{Proposition}{prop:syzygy-powers}, since weights add on
products. It also bounds their original weight by specializing
\(e=1,V=1\). They therefore give independent admissible forms
of weight \(m\) after multiplication by \(x^m\).

For positive weights \(d_1,\ldots,d_b\), the number of nonnegative
integer vectors with \(\sum_i d_i n_i\le m\) is
\(m^b/(b!\prod_i d_i)+O_d(m^{b-1})\). Indeed the unit cells from
the admitted lattice points contain this simplex and are contained
in the simplex obtained by replacing \(m\) by \(m+\sum_i d_i\).
Use \(b=s-1\) and sum over the \((2p)^{s-3}\) residue choices,
whose shifts are bounded for fixed \(p,s\).
Relative to the count \(N_s^{\rm mon}(m)\), each intermediate index \(j\)
multiplies the leading coefficient by
\((2p)jp^j/((2j-1)p^{j+1})\). Taking the product proves the
claim. The central binomial formula follows by separating the
even and odd factors in \((2s-4)!\), and the asymptotic follows
from Stirling's formula \cite[eqs.~(1)--(2), p.~26]{Robbins}.
Indeed for \(l=s-2\),
\[
 \prod_{j=2}^{l}\frac{2j}{2j-1}
 =\frac12\frac{(2^l l!)^2}{(2l)!},\qquad
 \frac{(l!)^2}{(2l)!}\sim
 \frac{2\pi l}{\sqrt{4\pi l}}\,2^{-2l}.
\]
\end{proof}

A different choice of leading term gives a bound inside a common
energy cutoff, now for every prime. For \(2\le j\le s-2\) put
\(M_j=u_1^{p^j}u_j^p u_{j-1}^{p^2}\). For each monomial \(u^\alpha\)
choose nonnegative integers \(b_j\) maximizing \(\sum_j p^{j+1}b_j\)
subject to \(\prod_j M_j^{b_j}\mid u^\alpha\), and call the maximum
\(S(\alpha)\). The feasible set is finite and contains zero.
For each monomial with \(w(\alpha)\le m,\ E(\alpha)\le L\)
replace it by the polynomial
\[
        f_\alpha=
          \frac{u^\alpha}{\prod_j M_j^{b_j}}
                         \prod_j(-C_j)^{b_j}.
\]
All its terms have energy \(E(\alpha)\), and its unique highest
ordinary weighted term is \(u^\alpha\) with coefficient one.
Every other term has strictly lower weight, by the three weights
in \eqref{eq:syzygy-family}. These polynomials therefore form a
triangular basis for the identical truncated space, by ordering
its monomials by increasing \(w\). \namedref{Proposition}{prop:syzygy-powers}
and \eqref{eq:syzygy-leading} give
\[
 w(f_\alpha(U^e V))
 \le E(\alpha)-\sum_j2jp^{j+1}b_j+\sum_j(2j-1)p^{j+1}b_j
 = E(\alpha)-S(\alpha).
\]
In particular for all \(e\) simultaneously the rank of the
conditions \(v_g(F(G^e Z))\ge(e-1)m\) on this space is at most
the number of its monomials with \(E(\alpha)-S(\alpha)>m\).
One may apply the same construction at fixed complementary
monomial in a two-variable chart by deducting its energy from
\(L\). A useful limitation of this estimate is
\(S(\alpha)\le p\alpha_1\), since each \(M_j\) spends at least
\(p^j\) copies of \(u_1\). The gain in
\namedref{Theorem}{thm:syzygy-dimension} is a dimension ratio for a
single direction and concerns a limit at fixed length and prime.

\subsection{Finite comparisons at increasing lengths}
The accompanying computations test the specialization \(Z=1\)
on the full truncated space. This is the direct power test before
passing to jets. For \(p\mid e\) this specialization merits an
explicit distinction from the multiplier present in the theorem.
For \(Q=p^{s-1}\), every principal unit satisfies \(U^Q=1\).
Indeed the ideal of vectors with zero first slot has \(s\)-th
power zero and contains the Witt integer \(p\). In the expansion
of \((1+N)^Q\) with \(N\) in that ideal, the term with \(t>0\)
copies of \(N\) belongs to its power \(t+s-1-v_p(t)\ge s\)
by the binomial estimate above. Thus it suffices to test
\(2\le e<Q\), since residues zero and one give constants and the
original polynomial. The program computes each normalized power by
the integral ghost identity modulo \(p^s\), recovering slot \(i\)
modulo \(p^{s-i}\) after division by \(p^i\). This precision suffices
because the term in a higher ghost involving this slot has factor
\(p^i\). For each power we collect the coefficients of monomials
of output weight greater than \(m\) as linear equations.

The table gives examples from the \(24\) systems in the accompanying
records. Here \(L=(s-1)m\) makes the input energy constraint
automatic. The columns give the total dimension, the number
admitted by \(E\le m\), and the exact joint dimension for \(Z=1\).
\[
\begin{array}{c|r|r|r|r|r}
 p&s&m&\text{total}&E\le m&\text{joint}\\ \hline
 2&4&32&165&51&71\\
 2&5&32&201&51&71\\
 2&6&44&524&99&149\\
 3&4&81&238&81&98\\
 3&5&102&435&130&158\\
 5&4&225&290&130&136\\
 5&4&250&368&156&166\\
 7&4&392&270&145&145
\end{array}
\]
Sparse CPU and dense CUDA elimination agreed on \(99\) ranks,
including the partial systems with smaller upper limits on \(e\).
A separate calculation expanded all three monomials of
\eqref{eq:syzygy-family} before cancellation, again at \(V=1\).
It used \(1\le e\le125\) for \((p,j)=(5,2)\),
\(1\le e\le343\) for \((7,2)\) and \(1\le e\le20\) for \((5,3)\).
In each case the equations above weight \((2j-1)p^{j+1}\)
on the three coefficients have rank two, and the indicated
combination annihilates all of them. For instance the family at
\(p=5,\ j=2\) has coefficient vector \((4,-3,-1)\), reduced
modulo \(5\) to \((4,2,4)\). This verifies \(488\)
individual substitutions and three further ranks.

\section{Power tests and finite covers of the two inputs}
\label{sec:power-cover}

We give a rank bound in the full space of principal-unit invariants
and a numerical obstruction that does not require invariance.
Throughout, \(s\ge1\), the ground field has characteristic \(p\)
and all Witt vectors have length \(s\). Write \(x=X_0,\ y=Y_0\),
and take \(D\) a nonnegative integer. Write \(\mathcal I_{s,D}\)
for the forms of weight \(D\) fixed by simultaneous multiplication
by a formal principal unit. Put
\[
   N_s(D)=\dim\mathcal I_{s,D},\qquad
   C_{s,p}=\frac{1}{s^s p^{s(s-1)/2}} .
\]
We use \(N_s(D)=0\) for \(D<0\).
For independent vectors \(G,Z\) and a positive integer \(e\), set
\[
 v_{e,X}(F)=v_{G_0}\bigl(F(G^e Z,Y)\bigr),\qquad
 v_{e,Y}(F)=v_{G_0}\bigl(F(X,G^e Z)\bigr).
\]
The valuation is the order of ordinary polynomial divisibility,
with value \(+\infty\) on zero. In any other chart we take the
same tests after rewriting \(F\) in that chart.

\subsection{Two opposite tests and a residue class}

We will use that over an algebraically closed field every Witt
unit has an \(e\)th root when \(p\nmid e\). Indeed, solve first
for a nonzero base \(g\). In slot \(j>0\) the coefficient of the
unknown \(G_j\) in \(G^e\) is \(e g^{(e-1)p^j}\). This follows
by successively multiplying by \(G\) and using the two top-slot
coefficients of the product in \namedref{Lemma}{lem:last-ring}.
More explicitly, if the coefficient in \((G^l)_j\) is
\(l g^{(l-1)p^j}\), then in \((G^{l+1})_j\) it is
\[
 g^{p^j}l g^{(l-1)p^j}+(g^l)^{p^j}=(l+1)g^{lp^j}.
\]
The induction starts at \(l=1\) with coefficient one.
All other terms involve only lower slots, so this coefficient
allows a unique solution for each new slot. In particular
substitution of \(X^e,Y^e\) for \(X,Y\) is injective on polynomials.
One may take roots of the generic inputs in an algebraic closure
of the rational function field in their slots.

\begin{theorem}[Opposite power tests]\label{thm:opposite-power}
Let \(e\ge2\) be prime to \(p\) and \(b\ge0\) an integer.
In \(\mathcal I_{s,D}\) let \(M\) be the subspace with
\(v_{e,X},v_{e,Y}\ge b\), and \(c_e(D,b)\) the codimension of
the condition \(v_{e,X}\ge b\) alone. Put \(R=eD-2b\).
If \(R<0\) then \(M=0\). For \(R\ge0\) one has
\begin{equation}\label{eq:opposite-bound}
  e\dim M\le N_s(R+e-1),\qquad
  2c_e(D,b)\ge N_s(D)-\frac{N_s(R+e-1)}{e}.
\end{equation}
If the two directional orders in \(X,Y\) are also at least
an integer \(t\ge0\), the right hand side of the first inequality
can be replaced by the dimension in weight \(R+e-1\) with both
orders at least \(\max(0,et-b)\).
\end{theorem}

\begin{proof}
Taking \(Z=1\) in each identity and substituting the opposite
power shows that \(F(X^e,Y^e)\) is divisible separately by \(x^b\)
and \(y^b\), hence by their product. Thus
\[
     F\longmapsto H_F=(xy)^{-b} F(X^e,Y^e)
\]
is a polynomial-valued injection on \(M\). The weight is \(R\)
since the slots of \(X^e\) have weights \(ep^j\).
Negative weight forces the image to vanish.
If the two inputs are multiplied by a principal unit \(U\), the
two powered inputs are multiplied by \(U^e\), again a principal
unit, while \(x,y\) are unchanged. Thus for \(R\ge0\) the image
lies in \(\mathcal I_{s,R}\).

A component of \(X\)-weight \(k\) maps to \(X\)-weight \(ek-b\).
Indeed distinct components have distinct weights after substitution,
so division by the base monomial is possible component by component.
All image weights in the first input are therefore congruent to
\(-b\) modulo \(e\). For \(0\le i<e\), multiply the image by
\(x^i y^{e-1-i}\). These \(e\) maps are injective, take values in
\(\mathcal I_{s,R+e-1}\) and have disjoint sets of first-input
weights. Their images form a direct sum. Each of the two original
orders at least \(t\) gives an order at least \(et-b\) after
division, which the final multiplications preserve.
This proves the first bound and its refinement.

Interchanging \(X,Y\) is an automorphism of \(\mathcal I_{s,D}\),
so both individual tests have codimension \(c_e(D,b)\).
The map from \(\mathcal I_{s,D}/M\) into the direct sum of the
two individual quotients is injective, as an element representing
zero in both quotients lies in \(M\). Consequently
\(N_s(D)-\dim M\le2c_e(D,b)\), giving the second bound.
\end{proof}

\begin{corollary}[A necessary length for a dimension argument]
\label{cor:opposite-length}
Fix \(s,p,e\) with \(e>3,\ p\nmid e\), and real numbers
\(B,\varepsilon>0\). Set
\[
 b=\max\bigl(0,\lceil ((e-1)/2-eB\varepsilon)D\rceil\bigr).
\]
Consider three invertible Witt-linear charts. In each chart
require at least the test \(v_{e,X}\ge b\) in its first input.
If subtracting the sum of the three individual codimensions
in \(\mathcal I_{s,D}\) from \(N_s(D)\) gives a positive number
for arbitrarily large \(D\), then
\begin{equation}\label{eq:opposite-length}
     s\ \ge\ \frac{\log(e/3)}{\log(1+2eB\varepsilon)} .
\end{equation}
In particular, if \(p\) is odd and the test at \(e=8\) is
required, this argument needs
\[
       s\ge\frac{\log(8/3)}{\log(1+16B\varepsilon)}
        \ge\frac{\log(8/3)}{16B\varepsilon}.
\]
This is a limitation of summing codimensions in the invariant
space. It does not preclude simultaneous solutions at smaller lengths.
\end{corollary}
\begin{proof}
Every chart preserves the invariant space, by commutation with
scalar multiplication. Thus each imposed codimension is at least
\(c_e(D,b)\). Positivity implies \(3c_e(D,b)<N_s(D)\).
Consequently \(R\ge0\), since otherwise the two individual
quotients in the proof of \namedref{Theorem}{thm:opposite-power}
would give \(N_s(D)\le2c_e(D,b)\). By \eqref{eq:opposite-bound},
\[
    \frac{N_s(D)}{3}<\frac{N_s(R+e-1)}{e},\qquad
    R+e-1\le(1+2eB\varepsilon)D+e-1 .
\]
Multiplication by \(y\) makes \(N_s\) nondecreasing.
Use \namedref{Corollary}{cor:all-distribution}, which gives
\(N_s(d)=C_{s,p}d^s+O_{s,p}(d^{s-1})\) as \(d\to\infty\).
Dividing by \(C_{s,p}D^s\) and taking the limit along the given
weights gives \(1/3\le (1+2eB\varepsilon)^s/e\).
Taking logarithms proves \eqref{eq:opposite-length}. The last
estimate uses \(\log(1+u)\le u\) for \(u\ge0\).

For completeness, the integer \(8\) maximizes the coefficient
\(\log(e/3)/(2eB)\) of \(1/\varepsilon\) in this last, simplified
bound over integers \(e>3\). Indeed the derivative of
\(\log(z/3)/z\) has the sign of \(1-\log(z/3)\), so the maximum
over the integers is at \(8\) or \(9\), since
\(8<3\exp(1)<9\). The comparison reduces to \(8^9>3^{17}\).
This optimization concerns the simplified coefficient only.
\end{proof}

At the exact threshold \(b=\lceil(e-1)D/2\rceil\),
\eqref{eq:opposite-bound} gives
\[
   \liminf_{D\to\infty}\frac{c_e(D,b)}{N_s(D)}
                  \ \ge\ \frac{1-1/e}{2}
\]
for fixed \(s,p,e\) with \(p\nmid e\). Indeed \(R=D\) or
\(R=D-1\) according to the parity of \((e-1)D\). In either
case \(N_s(R+e-1)/N_s(D)\to1\), so division of the second
inequality in \eqref{eq:opposite-bound} by \(2N_s(D)\) gives
this lower limit.
No directional orders are used in this inequality.

\subsection{A dihedral cover and a sharp inequality}

Assume \(p\) is odd and fix \(n\ge2\) prime to \(p\).
For independent vectors \(U,V\) with bases \(u,v\), consider
the Witt polynomials
\[
 A=(U^n-V^n)^2,\qquad B=4U^n V^n,\qquad A+B=(U^n+V^n)^2.
\]
They are homogeneous of degree \(2n\) in the sense that their
slots of index \(j\) have weight \(2np^j\). The integers in these
formulas are Witt integers. Work over an algebraic closure, which
does not change ranks of linear conditions defined over the
original field. Besides \(U,V\), use the \(2n\) directions
\(L_\zeta=U-[\zeta]V\) for \(\zeta^{2n}=1\).
Here \([\zeta]\) denotes a Teichm\"uller vector.
These directions have pairwise invertible row determinants, as
one sees after taking the base slots. In the Witt polynomial ring
one has
\[
 U^n-V^n=\prod_{\zeta^n=1}L_\zeta,\qquad
 U^n+V^n=\prod_{\zeta^n=-1}L_\zeta .
\]
Indeed the displayed linear factors give distinct roots modulo the
ideal of base zero, their differences are units in the coefficient
ring, and each indicated lift is a root of the corresponding monic
polynomial in one variable. For the second family use \([-1]=-1\),
which follows from \([-1]^2=1\) and invertibility of \([-1]-1\).
Successive monic divisions and homogenization give the identities.

\begin{theorem}[Orders after the cover]\label{thm:dihedral-orders}
Suppose a nonzero form \(F\) of weight \(D>0\) has directional
orders at least \(t\) in \(X,Y,S=X+Y\). Impose the square test
at level \(b_2\) in \(X,S\) and the \(n\)th power test at level
\(b_n\) in \(Y\), with the directions taken first in their
respective charts. Here \(t,b_2,b_n\) are nonnegative integers,
with the two levels equal when \(n=2\).
Set
\[
 R=2nD-2nb_2-2b_n,\qquad
 a=\max(0,nt-b_n),\qquad c=\max(0,2t-b_2).
\]
Then \(R\ge0\), and
\begin{equation}\label{eq:dihedral-form}
        H(U,V)=
        \frac{F(A,B)}
        {(uv)^{b_n}(u^{2n}-v^{2n})^{b_2}}
\end{equation}
is a nonzero polynomial of weight \(R\) with orders at least
\(a\) in \(U,V\) and at least \(c\) in every \(L_\zeta\).
For any three distinct directions from this list with assigned
lower bounds \(d_1,d_2,d_3\) one has
\begin{equation}\label{eq:dihedral-ineq}
 d_1+d_2\le (2-\eta_s(p))(R-d_3),
\end{equation}
where \(\eta_s(p)\) is defined in \namedref{Theorem}{thm:fixed-length}.
\end{theorem}
\begin{proof}
The substitution \((X,Y)=(A,B)\) is injective on polynomials.
In fact, for generic \(X,Y\), take square roots \(P^2=X\) and
\(Q^2=X+Y\) over an algebraic closure of their function field.
Both \(Q+P\) and \(Q-P\) are units since their product is \(Y\).
Take \(n\)th roots \(U^n=(Q+P)/2,\ V^n=(Q-P)/2\), using the
root construction above. This recovers \(X=A\) and \(Y=B\).

For a direction \(L\) in the list, let \(T\) be the corresponding
one of \(X,Y,S\), so that \(T(A,B)=L^e Z_L\) for a polynomial
vector \(Z_L\). Here \(e=n\) for \(U,V\), and \(e=2\) for
the other directions. In detail \(Z_U=4V^n,\ Z_V=4U^n\).
For \(L_\zeta\) the corresponding vector is
\[
 Z_{L_\zeta}=\left(\prod_{\substack{\xi^n=\zeta^n\\ \xi\ne\zeta}}
 L_\xi\right)^2 ,
\]
with \(T=X\) if \(\zeta^n=1\) and \(T=S\) if \(\zeta^n=-1\). In the power identity for \(T\), specialize
\(G=L,\ Z=Z_L\) and the complementary vector to its value on
\((A,B)\). The result shows divisibility by \(L_0^{b_e}\).
The bases of the directions are pairwise relatively prime linear
polynomials. Their product with the prescribed exponents is the
denominator in \eqref{eq:dihedral-form}. Division gives a nonzero
polynomial of the indicated weight, in particular \(R\ge0\).

Complete \(L\) to a coordinate system. Slot \(j\) of \(L^e Z_L\)
has \(L\)-order at least \(ep^j\) by separate homogeneity before
substituting \(Z_L\). All complementary slots have nonnegative
order. Consequently \(\ord_L F(A,B)\ge et\). The denominator
has exact \(L\)-order \(b_e\) because every other base factor
restricts to a nonzero linear form at \(L=0\). The lowest
homogeneous parts multiply without cancellation in a polynomial
ring over a field. Subtracting the denominator order gives the
claimed lower bounds. If \(R=0\), all assigned lower bounds
must be zero. Otherwise apply \namedref{Lemma}{lem:directions} and
\namedref{Theorem}{thm:fixed-length} to \(H\) in the chosen three
directions to get \eqref{eq:dihedral-ineq}.
\end{proof}

\begin{corollary}[Three square tests]\label{cor:sharp-square}
If the three orders are at least \(t\) and the three square
tests have level \(b_2\), then
\[
 b_2+t\le D,\qquad
 2t-b_2\le\frac{2-\eta_s(p)}{4-\eta_s(p)}(4D-6b_2).
\]
The first bound is sharp. Equality forces \(t=D/3\) and
\(b_2=2D/3\), and at those values every nonzero solution is a
scalar multiple of \(\bigl(xy(x+y)\bigr)^{D/3}\).
\end{corollary}
\begin{proof}
Take \(n=2\). The degree is \(R=4D-6b_2\), and all six lower
bounds are \(c=\max(0,2t-b_2)\). The three-direction inequality
gives \(2c\le(2-\eta_s(p))(R-c)\), hence the second bound with
\(c\) on its left. Since \((2-\eta_s(p))/(4-\eta_s(p))<1/2\),
we obtain \(2t-b_2\le R/2\), strictly if \(R>0\).
Substitution of \(R=4D-6b_2\) gives
\(2t-b_2\le2D-3b_2\), equivalently \(t+b_2\le D\). Equality thus forces
\(R=0,\ b_2=2D/3,\ t=D/3\).
The polynomial \(H\) in \eqref{eq:dihedral-form} is then constant.
The candidate \(\bigl(xy(x+y)\bigr)^{D/3}\) has the stated
orders and levels by direct substitution of the base slots.
It also maps to a nonzero constant under \eqref{eq:dihedral-form},
since \(A_0B_0(A_0+B_0)=4(uv)^2(u^4-v^4)^2\).
Injectivity of the substitution proves uniqueness up to scalars.
\end{proof}

\begin{proposition}[Dimension after the dihedral cover]
\label{prop:dihedral-dimension}
Restrict the conditions of \namedref{Theorem}{thm:dihedral-orders}
to \(\mathcal I_{s,D}\), and denote their common solution space
by \(M_n\). For \(R\ge0\) and fixed \(s,p,n\), as \(D\to\infty\),
\[
         \dim M_n\le \frac{C_{s,p}R^s}{2n}
                            +O_{s,p,n}(D^{s-1}).
\]
\end{proposition}
\begin{proof}
Multiplication of \(U,V\) by a common principal unit \(W\)
multiplies \(A,B\) by \(W^{2n}\), so the map in
\eqref{eq:dihedral-form} embeds \(M_n\) into
\(\mathcal I_{s,R}\). For \(\zeta^n=1\), the substitution
\(U\mapsto[\zeta]U\) preserves \(A,B\) and multiplies the
denominator by \(\zeta^{b_n}\). Hence only \(U\)-weights
\(k\equiv-b_n\pmod n\) occur. These weights are preserved
as a set by \(k\mapsto R-k\) because \(R\equiv-2b_n\pmod n\).
Write \(E\) for their full direct sum in \(\mathcal I_{s,R}\).
By the disjoint shifts used in \namedref{Theorem}{thm:opposite-power},
\(n\dim E\le N_s(R+n-1)\).

The swap of \(U,V\) preserves \(A,B\) and multiplies the
denominator by \((-1)^{b_2}\). Thus each image is determined
by its pieces of weights \(k<R/2\) and its possible middle
piece. The two members of each pair \(k,R-k\) have equal
dimensions in \(E\) by the same swap. The middle piece has
dimension \(O_{s,p}((1+R)^{s-1})\). Indeed for positive even
\(R\) it is bounded by the difference of the two order
codimensions at \(R/2+1\) and \(R/2\) in
\namedref{Corollary}{cor:all-distribution}, using the Lipschitz
bound there. The cases of odd \(R\) and \(R=0\) are immediate.
Write \(d_*\) for the dimension of the middle piece, zero
when it is absent. Since the smaller weights contribute exactly
\((\dim E-d_*)/2\), we obtain
\[
   \dim M_n\le \frac{\dim E+d_*}{2}
     \le\frac{N_s(R+n-1)}{2n}+O_{s,p}((1+R)^{s-1}).
\]
Applying the same corollary to \(N_s(R+n-1)\), and using
\(0\le R\le2nD\), proves the result.
\end{proof}

\subsection{Limits of specialization in the normalized filtration}

Let \(W=(1,w_1,\ldots,w_{s-1})\) be a principal unit and
write \(A_j\) for the space of polynomials in the \(w_i\) of
weighted degree at most \(j\), with weights \(p^i\). Put
\(A_j=0\) for \(j<0\). For a nonzero polynomial \(f\) and
\(h=-1\) or a positive integer prime to \(p\), set
\[
       H_h(f)=\deg_w f(W^h).
\]
The inverse is polynomial since \(W-1\) lies in the nilpotent
ideal of vectors of base zero, as in \namedref{Proposition}{prop:finite-jets}.

\begin{lemma}\label{lem:normalized-power}
A principal-unit invariant of bidegree \((k,l)\) in \(X,Y\)
is uniquely of the form
\[
 F(X,Y)=x^k y^l f\bigl([y/x]X/Y\bigr),\qquad
 f(W)\in A_k,\qquad f(W^{-1})\in A_l ,
\]
where an argument of base one means evaluation on its positive
slots. This expression is initially written on \(xy\ne0\).
For \(p\nmid e\) and nonzero \(F\),
\[
                   v_{e,X}(F)=ek-H_e(f).
\]
\end{lemma}
\begin{proof}
On the open set \(xy\ne0\), divide the arguments separately by
\([x]\) and \([y]\). Bihomogeneity supplies the factor \(x^k y^l\).
Divide both normalized inputs by the second, which is a principal
unit. This yields the formula with \(f(W)=F(W,1)\). The conditions
on \(f\) and \(f(W^{-1})=F(1,W)\) follow from the bidegree.

Conversely on \(y\ne0\) write \(T=X/Y\), whose slots are regular
there. The expression equals
\(y^{k+l} T_0^k f([T_0^{-1}]T)\).
The bound \(f\in A_k\) clears every power of \(T_0\) in the
denominator by Teichm\"uller scaling. Interchanging \(X,Y\) and
using the bound on \(f(W^{-1})\) gives regularity on \(x\ne0\).
Indeed a reduced denominator must divide a power of \(x\) and a
power of \(y\) by these two expressions. Coprimality makes it a
unit in the polynomial ring.
The displayed formula gives its invariance and bidegree directly.

For the valuation, work over the rational function field in
\(Z,Y\) and an algebraic closure thereof. Write \(g=G_0\).
Choose an \(e\)th root \(C\) of the generic unit \(Z/Y\).
For \(T=GC\), the formula on \(y\ne0\) gives
\[
      F(G^e Z,Y)=y^{k+l}T_0^{ek}
              f\bigl(([T_0^{-1}]T)^e\bigr).
\]
The change \(G\mapsto T\) is a polynomial automorphism taking
the ideal of \(g\) to that of \(T_0\), since \(C_0\ne0\).
Expanding \(f(W^e)\), each positive-slot monomial of weight \(d\)
contributes the power \(T_0^{ek-d}\) times the corresponding
monomial in the positive slots of \(T\). Distinct such monomials
cannot cancel, so the least power is \(ek-H_e(f)\).
Extending the coefficient field did not change divisibility.
\end{proof}

\begin{example}\label{ex:square-inverse}
An inverse-power test cannot in general replace the square test
to give a lower bound on its rank. Take \(s=4\), \(p\) odd,
\(P=p^3\), \(k=P+1,\ l=3P\) and square level \(b=1\).
Every \(f\in A_k\) has degree at most \(P\), since all positive
weights are multiples of \(p\). Separate homogeneity of the Witt
product gives \(H_2(f)\le2P\) for \(f\ne0\), so the square
condition \(H_2(f)\le 2k-b=2P+1\) has rank zero.
On the same normalized space the proposed replacement
\(H_{-1}(f)\le2P+1\) has positive rank.

Indeed take \(f(W)=w_3\) and put \(T=W-1=(0,w_1,w_2,w_3)\).
The last equality follows by the ghost identities for the sum
of two vectors with disjoint slot supports. Since \(T^4=0\),
\[
                 W^{-1}=1-T+T^2-T^3 .
\]
The first three slots of \(T^3\) vanish and its last slot is
\(w_1^{3p^2}\). To verify the latter identity, work before
reduction modulo \(p\). Its third ghost, indexed from zero,
is \((p w_1^{p^2}+p^2w_2^p+p^3w_3)^3\).
The lower slots of the cube in indices \(i<3\) are divisible
by \(p^{3-i}\), by the ghost induction in the proof of
\namedref{Proposition}{prop:finite-jets}. Their contributions to this
third ghost are divisible by \(p^4\) because
\(i+(3-i)p^{3-i}\ge4\). Division by \(p^3\) now gives the
claimed last slot after reduction. Slot \(j\) of \(1-T+T^2\)
has degree at most \(2p^j\) by homogeneity. Subtracting \(T^3\)
therefore introduces a unique term of degree \(3P\) in the
last slot. Hence \(H_{-1}(w_3)=3P\), which is allowed by \(l\)
but exceeds \(2P+1\). This example concerns the rank comparison
at an identical cutoff, with both input restrictions retained.
\end{example}

\section{An obstruction using the true rank of the square substitution}
\label{sec:square-rank}

Fix real constants \(A,B_0>0\). For an odd prime \(p\), a field
\(K\) of characteristic \(p\), an integer \(s=m+1\ge 2\), a positive
integer \(D\ge s^6p^m\) and \(0\le L\le mD\), consider two Witt
vectors \(X,Y\) of length \(s\) with independent coordinate variables.
Use weight \(p^j\) and energy \(jp^j\) on slot \(j\).
Let \(\mathcal V\) be the span over \(K\) of the monomials of
weight \(D\) and energy at most \(L\), and let \(I=\dim\mathcal V\).
Given \(\varepsilon>0\), put
\[
 P=(1/2-A\varepsilon)D,\qquad Q_2=(1/2-2B_0\varepsilon)D.
\]
In the chart \((X,Y)\), let \(\mathcal S\subseteq\mathcal V\) be
the subspace satisfying
\begin{equation}\label{eq:sr-two}
       \ord_X F\ge P,\qquad v_{G_0} F(G^2,Y)\ge Q_2 .
\end{equation}
Here \(\ord_X\) is the minimum weight in the first vector,
\(G\) is an independent Witt vector, \(G^2\) is its Witt square
and \(v_{G_0}\) is ordinary polynomial divisibility order.
Both orders of zero are infinite.

\begin{theorem}[Rank obstruction]\label{th:sr-main}
Along any sequence with \(s\to\infty\) and
\(\varepsilon\log s\to0\),
\[
           \liminf\frac{\operatorname{codim}_{\mathcal V}\mathcal S}{I}
                       \ \ge\ \frac12 .
\]
The prime \(p\), field \(K\), weight \(D\) and cutoff \(L\) can
vary arbitrarily within the stated ranges. In particular, when
\(s\) tends to infinity with at most polynomial growth in
\(1/\varepsilon\), summing the actual one-chart codimensions for
three charts cannot certify existence by a positive dimension
remainder.
\end{theorem}

Invertible Witt-linear changes of coordinates preserve \(\mathcal V\)
by homogeneity and the energy estimate of
\cite[Lemma~2.2, p.~11]{OpenAI}, applied also to the inverse. Thus each
of the three one-chart codimensions is the same. The theorem leaves
open the dimension of the simultaneous kernel. Its proof studies
the rank inside a single chart by taking a degeneration of the
power map.

\subsection{Independent shears and opposite orders}
Let \(I_k\) be the dimension of the block with \(X\)-weight \(k\).
The two tests in \eqref{eq:sr-two} respect these blocks, since
the \(Y\)-weight is \(D-k\) in the input and the output.
For vectors \(u,v\) of \(m\) nonnegative integers put
\[
 X_+(u)=\sum_{j=1}^m p^ju_j,\quad
 Y_+(v)=\sum_{j=1}^m p^jv_j,\quad
 E(u,v)=\sum_{j=1}^m jp^j(u_j+v_j).
\]
A basis of the block is indexed by
\begin{equation}\label{eq:sr-points}
       X_+(u)\le k,\qquad Y_+(v)\le D-k,\qquad E(u,v)\le L .
\end{equation}
Indeed the base exponents are the two respective remainders.

\begin{lemma}[Reflected weight]\label{lem:sr-reflect}
Let \(J\subset\{1,\ldots,m\}\) be a nonempty interval of integers
with \(\max J<2\min J\) and \(2\max J\le m\).
The dimension of the block surviving the square test is at most
the number of inputs \eqref{eq:sr-points} satisfying
\begin{equation}\label{eq:sr-reflected}
 X_+(u)+
 \sum_{i\in J}p^{2i}
       \left(u_{2i}-\left\lfloor\frac{u_i}{2p^i}\right\rfloor\right)
                    \le 2k-Q_2.
\end{equation}
\end{lemma}

\begin{proof}
Normalize by \(U_j=X_j/X_0^{p^j}\) for \(j\ge1\), and similarly
use \(V_j\) for \(Y\). In these coordinates the input is
\(X_0^kY_0^{D-k} f(U,V)\). For \(G\) put \(Z_j=G_j/G_0^{p^j}\)
and let \(\psi_j(Z)\) be slot \(j\) of the Witt square of
\((1,Z_1,\ldots,Z_m)\). The output is
\(G_0^{2k}Y_0^{D-k} f(\psi(Z),V)\).
Distinct normalized monomials remain distinct after restoring
the base powers, so the square test bounds the positive \(Z\)-weight
of the resulting polynomial by \(2k-Q_2\).

Filter first by energy. The top energy part of \(\psi_j\) is
\[
 2Z_j+\sum_{\substack{a+b=j\\a,b>0}} Z_a^{p^b} Z_b^{p^a}.
\]
Indeed the pure-slot product formula
\cite[eq.~(2.3), p.~11]{OpenAI} gives these terms, and a carry from any
strictly lower product slot \(l\) has energy at most \(lp^j\)
if that is the highest slot entering it. In detail a product
contribution at level \(l\) is a monomial of energy \(lp^l\),
since \(ap^ap^b+bp^bp^a=(a+b)p^{a+b}\) for \(a+b=l\).
Homogeneity of the addition law forces the multiplicities \(t_l\)
of lower levels in a carry to satisfy \(\sum_{l<j} t_l p^l=p^j\).
Its energy is therefore at most
\(\sum_{l<j}t_l l p^l\le(j-1)p^j<jp^j\).

Break energy ties by the additive secondary weight \(p^jw_j\)
on a positive slot \(j\), using the same weights for input and
output. Set \(b_*=\max J\), \(\zeta=1/(10m^2)\), and \(M=10\), and put
\[
 w_j=\begin{cases}
 -1-\zeta j^2&j\in J,\\
 -2-\zeta j^2/2&2\min J\le j\le 2b_*,\\
 -M&j\le 2b_*\ \text{otherwise},\\
 j^2&j>2b_* .
 \end{cases}
\]
For \(a,b>0\) with \(a+b=j\) we have \(w_j\ge w_a+w_b\),
with equality precisely for \(a=b\in J\). For \(j>2b_*\)
use \((a+b)^2>a^2+b^2\). For \(j\le 2b_*\), an index with
weight \(-M\) forces strict inequality. If both indices have
weight greater than \(-M\) and one is at least \(2\min J\),
then \(w_a+w_b\le-3\) while \(w_j\ge-2-1/20\).
In the remaining case \(a,b\in J\) use
\(a^2+b^2\ge(a+b)^2/2\). Consequently the map on the leading
parts for this ordered pair of weights is
\[
 U_i\longmapsto 2Z_i,\qquad
 U_{2i}\longmapsto 2Z_{2i}+Z_i^{2p^i}\quad(i\in J),
\]
with the other \(U_j\) mapping to \(2Z_j\) and \(V\) unchanged.
It is a triangular automorphism because \(p\) is odd. The inverse
recovers each unpaired coordinate and each \(Z_i\) for \(i\in J\)
by division by \(2\), then recovers each \(Z_{2i}\) by subtracting
\(Z_i^{2p^i}\) and dividing by \(2\).
The associated graded space of the subspace of solutions therefore
injects into the solution space for this new map with the same
support bounds. Explicitly, take a basis of solutions adapted to
the filtration. Their leading parts are independent, and the
leading part of each image is the displayed map applied to its
leading part. In particular the \(Z\)-weight bound still holds.

Fix the \(V\)-monomial, all unpaired \(U\)-exponents, and the
numbers \(R_i=p^iu_i+2p^{2i}u_{2i}\) for \(i\in J\).
The displayed map preserves these data, and \(E\) is constant
on this block. Write
\[
 T_i=U_{2i}/U_i^{2p^i},\qquad
 M_i=\left\lfloor R_i/(2p^{2i})\right\rfloor .
\]
After factoring out \(\prod_{i\in J}U_i^{R_i/p^i}\) and the
fixed monomials, the remaining polynomial in \(T_i\) has
degree at most \(M_i\) in each variable. Restoring the factors
clears the displayed denominators. Let \(C\) be the fixed
unpaired positive \(U\)-weight plus \(\sum_{i\in J}R_i\).
For an exponent vector \(h\), the monomial \(T^h\) after
restoring the factors has weight \(C-\sum_{i\in J}p^{2i}h_i\).
Indeed each \(T_i\) contributes \(p^{2i}-2p^ip^i=-p^{2i}\).
Thus the input condition is weighted order at least \(C-k\) at
the origin in the \(T_i\), using weights \(p^{2i}\).
As \(2^{p^i}=2\) in the prime field the new map sends \(T_i\) to
\[
 \frac{2Z_{2i}+Z_i^{2p^i}}{(2Z_i)^{2p^i}}
 =\frac14+\frac{Z_{2i}}{2 Z_i^{2p^i}}.
\]
The second term again has weight \(-p^{2i}\), so the output condition is
weighted order at least \(C-(2k-Q_2)\) at \(T_i=1/4\) for all \(i\).

A basis exhibiting both orders is
\[
 \prod_{i\in J}T_i^{h_i}(T_i-1/4)^{M_i-h_i},
                     \qquad 0\le h_i\le M_i .
\]
At zero the lowest monomials have distinct exponent vectors \(h\),
and at the second point they have distinct exponent vectors \(M-h\).
In particular these elements are independent and give a basis by
counting. For either condition one keeps precisely the basis
elements meeting the bound, since among terms of least order no
cancellation is possible. Identify \(h_i=u_{2i}\). The corresponding
input weight is \(C-\sum p^{2i}h_i=X_+(u)\), and the output
weight is \(C-\sum p^{2i}(M_i-h_i)\). Their difference is
\(\sum p^{2i}(2h_i-M_i)\). As
\(M_i=\lfloor u_i/(2p^i)+u_{2i}\rfloor
=u_{2i}+\lfloor u_i/(2p^i)\rfloor\), the additional term is
exactly that of \eqref{eq:sr-reflected}. Distinct blocks have
disjoint monomial supports in the graded target, so the resulting
bounds add over all blocks.
\end{proof}

\subsection{A comparison of distributions on two truncated cubes}
We give the probability estimate used to evaluate the reflected
weight. For \(q,r>0\), consider uniform volume on
\begin{equation}\label{eq:sr-cubes}
 [0,q]^m\times[0,r]^m,\qquad
 \sum_{j=1}^m(x_j+y_j)\le 2m .
\end{equation}
In the following statements \(q,r\) may vary with \(m\), with
\(1/2\le q/r\le2\). Let \(0\le\beta\le1\) be zero when
\(q+r\le4\). Otherwise choose \(\beta\) so that independent
coordinates with densities proportional to \(e^{-\beta x}\) on
their respective intervals have mean total sum \(2m\).
At \(\beta=0\) the mean exceeds \(2m\) in this case. At \(\beta=1\)
each mean is less than one by integration. Differentiating the mean
of each truncated variable with respect to \(\beta\) gives minus
its variance, proving existence and uniqueness. Set
\[
 h=\int_0^q e^{-\beta x}\,dx,\qquad h'=\int_0^r e^{-\beta y}\,dy .
\]
Then \(1/2\le h'/h\le2\) by monotonicity and concavity of the
integral in the endpoint.

\begin{lemma}\label{lem:sr-tilt}
The probability of an event depending only on the first \(m\)
coordinates in \eqref{eq:sr-cubes} is at most an absolute constant
times its probability for \(m\) independent coordinates with
density \(e^{-\beta x}/h\) on \([0,q]\), for all sufficiently
large \(m\).
\end{lemma}

\begin{proof}
For \(\beta=0\) the sum of the independent variables has a
distribution symmetric about its mean, so conditioning costs at
most a factor of two. Suppose \(\beta>0\). Write \(S_x,S_y\)
for the two sums under the independent law. For any variable
\(T\) with density denote that density by \(f_T\). We first justify
the density estimates
\[
 \sup_z f_{S_y}(z)\le\frac{C_1}{h\sqrt m},\qquad
 \inf_{-1\le u\le0}f_{S_x+S_y}(2m+uh\sqrt m)
                        \ge\frac{c_1}{h\sqrt m}
\]
with positive absolute constants.

Indeed a single first coordinate divided by \(h\) has density
\[
    e^{-a z}\mathbf 1_{[0,\ell(a)]}(z),\qquad
    a=\beta h,\quad \ell(a)=-\log(1-a)/a ,
\]
with the limiting values \(\ell(0)=1,\ell(1)=\infty\).
The analogous formula holds with \(h'\) in the second group.
Include dilations by factors in \([1/2,2]\), so that both groups
can be scaled by \(h\). This is a compact family in \(L^1\) with
continuous moments through order three and uniformly bounded
third absolute moments. Indeed for \(a\le1/2\) the supports are
uniformly bounded, and otherwise there is a common exponential
majorant. Each variance is positive, hence they are bounded away
from zero. For a variable \(Z\) in this family let
\(\phi(t)=\mathbb E[\exp(\mathrm i t(Z-\mathbb E Z))]\), where
\(\mathrm i^2=-1\). Uniformly in the family,
\[
 \phi(t)=1-\tfrac12\operatorname{Var}(Z)t^2+O(|t|^3),\quad
 |\phi(t)|\le e^{-c_2t^2}\ \ (|t|\le t_0),\quad
 |\phi(t)|\le4/|t|\ \ (t\ne0)
\]
for some \(c_2,t_0>0\). The first two bounds follow by the Taylor
estimate and the variance bounds. For a dilation factor
\(b\in[1/2,2]\) the modulus away from zero equals
\[
 \left|\frac{1-\exp((-a+\mathrm i bt)\ell(a))}
                 {a-\mathrm i bt}\right|\le\frac{2}{b|t|}
 \le \frac4{|t|},
\]
where the exponential at the infinite endpoint is read as zero. On each closed bounded frequency interval avoiding
zero the modulus is uniformly below one by compactness, since a
variable having a density on an interval cannot have a constant
phase at nonzero frequency.

For either centered sum divided by \(h\sqrt m\), the characteristic
function is a product of \(m\) or \(2m\) such functions evaluated
at \(t/\sqrt m\). Its difference from
\(\exp(-v_m t^2/2)\), with \(v_m\) the variance of that scaled sum,
tends to zero in \(L^1(dt)\). On bounded sets this follows by
taking logarithms in the Taylor estimate, with total error
\(O(|t|^3/\sqrt m)\). On \(|t|\le t_0\sqrt m\) use the integrable
majorant \(e^{-c_2t^2}\) for the product. For
\(t_0\sqrt m\le |t|\le 8\sqrt m\) use the compact frequency bound
raised to power \(m\), reducing \(t_0\) if necessary. Beyond this
the integral of \((4\sqrt m/|t|)^m\) is \(O(2^{-m}/\sqrt m)\).
Since \(v_m\) lies in a compact subinterval of \((0,\infty)\),
the Gaussian densities of variance \(v_m\) are uniformly bounded
above on the line and bounded below by a positive constant on
\([-1,0]\). By Fourier inversion the uniform error in each
scaled density is bounded by \(1/(2\pi)\) times the \(L^1\)
error of its characteristic function. Undoing the centering
and scaling multiplies each density by \(1/(h\sqrt m)\), proving
both estimates.

To recover \eqref{eq:sr-cubes}, weight the independent law by
\[
 R=e^{\beta(S_x+S_y-2m)}\mathbf 1_{\{S_x+S_y\le 2m\}}
\]
and divide by its mean. Put \(v=2m-S_x-S_y\). Conditional on
the first block, the density in \(v\) is bounded above by
\(C_1/(h\sqrt m)\). Since \(0\le R\le1\),
\[
 \mathbb E(R\mid x_1,\ldots,x_m)
 \le\min\left\{1,\frac{C_1}{h\sqrt m}
                     \int_0^\infty e^{-\beta v}\,dv\right\}
 =\min\{1,C_1/(\beta h\sqrt m)\}.
\]
For the lower bound restrict the unconditional integral to
\(0\le v\le\min(h\sqrt m,1/\beta)\). There \(e^{-\beta v}\ge e^{-1}\)
and the density of \(v\) is at least \(c_1/(h\sqrt m)\). Hence
\[
 \mathbb ER\ge\frac{c_1e^{-1}}{h\sqrt m}\min(h\sqrt m,1/\beta)
 =c_1 e^{-1}\min\{1,1/(\beta h\sqrt m)\}.
\]
Dividing gives an upper bound \(e\max\{1,C_1\}/c_1\) for the ratio.
\end{proof}

\begin{lemma}[Spacing gain]\label{lem:sr-spacing}
Let \(x_{[1]}\ge\cdots\ge x_{[m]}\) be the decreasing rearrangement
of the first group in \eqref{eq:sr-cubes}, with \(x_{[m+1]}=0\),
and set \(d_i=x_{[i]}-x_{[i+1]}\).
Put \(\delta=e^{-\beta q}\), \(N=m\delta\), \(a=1-\delta\) and
\[
 c=\begin{cases}1/2&\delta\le1/2,\\1/4&\delta>1/2,\end{cases}
 \qquad J=[cN,2cN)\cap\mathbb Z.
\]
Write \(o_{\mathbb P}(1)\) for a quantity tending to zero in
probability. If \(N\to\infty\), then
\begin{align}
  (q-x_{[1]})/h&=o_{\mathbb P}(1),\label{eq:sr-max}\\
  \frac1h\sum_{i\in J}(d_{2i}-d_i/2)
   &=\int_c^{2c}\frac{dt}{2(1+2at)(1+at)}+o_{\mathbb P}(1).
       \label{eq:sr-gain}
\end{align}
\end{lemma}
\begin{proof}
By \namedref{Lemma}{lem:sr-tilt} it suffices to work under the independent
tilted law. Its decreasing order statistics satisfy
\[
    q-x_{[i]}=h\,g_a(U_{(i)}/\delta),\qquad
    g_a(t)=\log(1+at)/a,\quad g_0(t)=t ,
\]
where \(a=\beta h=1-\delta\) and \(U_{(i)}\) are the increasing
order statistics of \(m\) independent uniform variables on \([0,1]\).
Indeed, for \(\beta>0\) the tail probability at \(x\) is
\[
 \int_x^q e^{-\beta y}\frac{dy}{h}
 =\frac{\delta}{a}(e^{\beta(q-x)}-1).
\]
Setting the right side equal to \(U_{(i)}\) and dividing its
inverted logarithm by \(\beta=a/h\) gives the formula. At
\(\beta=0\) the tail is \((q-x)/q\) and \(h=q\).
Use independent exponential variables \(E_j\) of mean one and
\(S_i'=\sum_{j=1}^i E_j\). The vector
\((S_i'/S_{m+1}')_{1\le i\le m}\) has the indicated uniform
order-statistic law. To see this, writing \(E_j=t v_j\) with
\(\sum v_j=1\) gives density \(t^m e^{-t}\) on the positive
simplex times \(dt\). Integrating in \(t\) gives the constant
\(m!\), preserved by passing to partial sums.

Set \(U_{(m+1)}=1\), consistent with \(x_{[m+1]}=0\).
By the law of large numbers, \(S_{m+1}'/m\to1\) in probability.
Furthermore
\[
  \max_{1\le i\le \min(m+1,\lceil 2N\rceil+1)}
       |S_i'-i|/N=o_{\mathbb P}(1).
\]
Indeed the partial sums can be coupled using one infinite sequence
of independent exponentials. On the event of probability one where
\(S_i'/i\to1\), the finitely many initial errors divided by \(N\)
tend to zero and every later error is bounded by an arbitrarily
small multiple of \(i\). Thus over this same range,
\(U_{(i)}/\delta=i/N+o_{\mathbb P}(1)\) uniformly.
As \(g_a(t)\le t\), this proves \eqref{eq:sr-max}.

For \(\ell=1,2\), the mean-value theorem and the uniform Lipschitz
bound one on \(g_a'(t)=1/(1+at)\) give
\[
 \frac1h\sum_{i\in J}d_{\ell i}
 =\sum_{i\in J}\frac{E_{\ell i+1}}{\delta S'_{m+1}}
        \left(\frac1{1+a\ell i/N}+o_{\mathbb P}(1)\right).
\]
Here \(2\max J\le m\) by the choice of \(c\).
The errors inside parentheses are uniformly small in probability.
For fixed \(\ell\) the summands \(E_{\ell i+1}\) have distinct
indices. Their sum divided by \(N\) has mean
\(|J|/N=c+O(1/N)\) and variance \(|J|/N^2=O(1/N)\).
Since \(\delta S'_{m+1}/N=S'_{m+1}/m\to1\) in probability,
the prefactors sum to \(c+o_{\mathbb P}(1)\). Multiplying this
sum by the maximum absolute error controls the total error.
Replacing \(\delta S'_{m+1}\) by \(N\) incurs a further
\(o_{\mathbb P}(1)\) error. The remaining expression differs from
its expectation by \(o_{\mathbb P}(1)\), since its variance is at
most \(|J|/N^2\). The expectation is a Riemann sum for
\(\int_c^{2c}(1+a\ell t)^{-1}\,dt\) with error \(O(1/N)\) by
the uniform derivative bound. Taking the difference with coefficients
\(1,-1/2\) for \(\ell=2,1\) proves \eqref{eq:sr-gain}.
\end{proof}

\subsection{The central weights at a large energy cutoff}
Call a weight \(k\) central if \(P\le k\le D-P\).
For \(L>0\) set
\[
       B=L/(2m),\qquad d=D/(2B),\qquad a_*=d-\log m .
\]
Since \(L\le mD\), we have \(d\ge1\).

\begin{lemma}[Negative drift]\label{lem:sr-drift}
Suppose \(m\to\infty,\ a_*\to-\infty\), and
\[
         \limsup (A+2B_0)\varepsilon\log s<\tfrac14\log(9/8).
\]
Uniformly in central \(k\), the subspace satisfying the square
condition has dimension \(o(I_k)\) in the block of weight \(k\).
This applies in particular to \(A=0.992,\ B_0=1.242\) and
\(\limsup\varepsilon\log s\le 0.006\).
\end{lemma}

\begin{proof}
Take any sequence of central weights. Set \(q=k/B,\ r=(D-k)/B\).
Then \(q,r=d+O(\varepsilon d)\), since each differs from \(d\)
by at most \(2A\varepsilon d\). In particular \(q/r\to1\) and
\(q-\log m\to-\infty\). In positive-slot coordinates
\(z_i=p^i u_i/B,\ z_i'=p^iv_i/B\), the continuous region corresponding
to \eqref{eq:sr-points} is
\[
 \mathcal C=\left\{z,z'\ge0:\ 
    \sum z_i\le q,\ \sum z_i'\le r,\ 
    \sum i(z_i+z_i')\le2m\right\}.
\]
The tail sums \(x_{[i]}=\sum_{j=i}^m z_j\) and the analogous
\(y_{[i]}\) give a change of determinant one onto the region
\eqref{eq:sr-cubes} with both groups sorted in decreasing order.
Indeed their two maxima are the first two sums, and the sum of
all the tails equals the last weighted sum. Permuting coordinates
within each group preserves the unsorted region, so uniform volume
on \(\mathcal C\) gives exactly the law of the sorted vectors.
The gaps \(d_i\) in \namedref{Lemma}{lem:sr-spacing} are \(z_i\).

Use the parameters \(\beta,h,a,c,N,J\) of that lemma. We have
\(N\ge m e^{-q}\to\infty\), and \(J\) satisfies the hypotheses of
\namedref{Lemma}{lem:sr-reflect} for all large \(m\). Also
\(h\ge1-e^{-q}\), bounded away from zero. Define
\[
     R_J(z)=\sum_{i=1}^m z_i+\sum_{i\in J}(z_{2i}-z_i/2),
     \qquad \Delta=(k-Q_2)/B .
\]
By \eqref{eq:sr-max} and \eqref{eq:sr-gain},
\[
  R_J(z)=q+h\left(\int_c^{2c}
       \frac{dt}{2(1+2at)(1+at)}+o_{\mathbb P}(1)\right),
 \qquad \Delta\le 2(A+2B_0)\varepsilon d .
\]
If \(d\) remains bounded, \(\Delta\to0\), while the integral is
bounded below by \(1/48\) since \(0\le a\le1\) and \(c\ge1/4\).
If \(d\to\infty\), then \(q,r\to\infty\) and \(\beta\to1\).
Indeed at every fixed rate \(0<b<1\) the mean of each truncated
exponential tends to \(1/b>1\), forcing \(\beta>b\) eventually.
It follows that \(h\to1,\ a\to1,\ c=1/2\) eventually for the last
equality. The integral tends to
\[
      \int_{1/2}^1\left(\frac1{1+2t}
                     -\frac1{2(1+t)}\right)\,dt=\tfrac12\log(9/8).
\]
Since \(d\le\log m\) eventually, the assumed strict inequality
makes \(\limsup\Delta\) strictly less than this limit.
In both cases the probability that \(R_J(z)\le q+\Delta+o(1)\)
tends to zero, for any deterministic error tending to zero.
These alternatives suffice by passing to subsequences.

We transfer the conclusion to the lattice. With \(w=\sum_{j=1}^m p^j\),
\(\mu=2\sum_{j=1}^m jp^j\), attach to each grid point its
half-open box of side lengths \(p^i/B\) extending in the
positive coordinate directions, and let \(v_*\) be the common
box volume. The boxes of all inputs cover \(\mathcal C\) by
rounding down, so \(I_k v_*\ge\operatorname{vol}(\mathcal C)\).
Their union lies in \((1+\lambda)\mathcal C\), where
\[
 \lambda=\max\{ w/k,\ w/(D-k),\ \mu/L\}
     =O(m^{-5}\log m).
\]
Indeed \(w\le mp^m,\ \mu\le 2m^2p^m,\ L=mD/d\) and
\(D\ge (m+1)^6p^m\).
At an input satisfying \eqref{eq:sr-reflected}, replacing each
floor by its argument gives \(R_J(z)\le q+\Delta\).
Throughout the corresponding box \(R_J(z)\) increases by at most
\(2w/B=o(1)\), since every coefficient lies in \([0,2]\).
Contracting that box by \(1/(1+\lambda)\) only lowers this
nonnegative linear form. The contracted boxes therefore occupy
a vanishing proportion of \(\mathcal C\), and their volume factor
\((1+\lambda)^{-2m}\) tends to one. This proves that the number
of inputs in \eqref{eq:sr-reflected} is \(o(I_k)\), as required.
\end{proof}

\subsection{The other cutoffs}
\begin{proof}[Proof of \namedref{Theorem}{th:sr-main}]
Let \(I_{\rm cen}\) denote the sum of \(I_k\) over the central
weights. Interchanging the two vectors gives \(I_k=I_{D-k}\).
The first test kills all blocks below \(P\), accounting for
\((I-I_{\rm cen})/2\) dimensions. If \(a_*\to-\infty\),
\namedref{Lemma}{lem:sr-drift} also removes \(I_{\rm cen}-o(I)\)
dimensions, which suffices.

For the other cases we show \(I_{\rm cen}=o(I)\).
If \(L<D/4\), the two positive-weight caps are automatic for
\(D/4\le k\le3D/4\), since \(X_+(u),Y_+(v)\le E(u,v)\).
Thus \(I_k\) is constant over that range, while the number of
central weights is at most \(2A\varepsilon D+1=o(D)\).

Suppose \(L\ge D/4\) and \(d\ge\log m-C_0\) for a fixed \(C_0>0\).
Put \(q=k/B,\ r=(D-k)/B\) as in the preceding proof.
For \(|k-D/2|\le D/(4\log m)\) we have
\[
 \min(q,r)=d-\frac{|k-D/2|}{B}
 \ge d\left(1-\frac{1}{2\log m}\right)\ge \log m-C_0-1
\]
for all large \(m\). Remove both caps to form the positive
simplex \(\mathcal C_0\) given by the energy bound alone in the
normalized coordinates of the preceding proof. Uniformly in this
window, \(\operatorname{vol}(\mathcal C)\ge c_0
\operatorname{vol}(\mathcal C_0)\) for some \(c_0>0\).
Indeed, by the same tail sums and permutations, the volume ratio
is the probability of the two maximum bounds on a uniform
\(2m\)-dimensional simplex of coordinate sum at most \(2m\).
Use \(2m+1\) independent mean-one exponentials, scale the first
\(2m\) by \(2m\) divided by the sum of all \(2m+1\), and use the
last as slack. The simplex law follows by the density calculation
in \namedref{Lemma}{lem:sr-spacing}. The probability that the first
\(2m\) unscaled exponentials are at most
\(\log m-C_0-2\) is
\[
                 (1-e^{C_0+2}/m)^{2m}\longrightarrow e^{-2e^{C_0+2}}>0.
\]
By Chebyshev's inequality, the scaling factor is at most
\(1+1/(2\log m)\) with probability tending to one, proving the
volume bound.

Rounding down again gives \(I_k v_*\ge c_0\operatorname{vol}(\mathcal C_0)\)
in the window. For all \(k\), the upper box bound without either
cap gives
\[
       I_k v_*\le (1+\mu/L)^{2m}\operatorname{vol}(\mathcal C_0)
                 =(1+o(1))\operatorname{vol}(\mathcal C_0),
\]
since \(\mu/L\le8m^2p^m/D\). Comparing the number of central weights
to the window size now gives \(I_{\rm cen}/I=O(\varepsilon\log m+
(\log m)/D)=o(1)\). Every sequence has a subsequence on which
one of these cases applies, and the same holds for every subsequence.
This proves the asserted lower limit.
\end{proof}

\section{An explicit exponential obstruction for actual ranks}
\label{sec:bridge}
Use \(\mathcal V,\mathcal S,I\) of \namedref{Section}{sec:square-rank}
with \(A=0.992,\ B_0=1.242\). Put \(\mathcal S_X=\mathcal S\)
and write \(\mathcal S_Y\) for the exchanged conditions.
\begin{theorem}\label{th:rank-explicit}
For \(s\to\infty\), odd \(p\), \(D\ge s^6p^{s-1}\) and any
common cutoff \(0\le L\le(s-1)D\) one has
\begin{align}
 \limsup\varepsilon\log s\le0.00846
 &\ \Longrightarrow\
 \liminf \frac{\operatorname{codim}_{\mathcal V}\mathcal S_X}{I}
       \ge 0.35,\label{eq:rank-035}\\
 \varepsilon\log s\to0
 &\ \Longrightarrow\
 \frac{\dim(\mathcal S_X\cap\mathcal S_Y)}{I}\to0 .
 \label{eq:rank-two}
\end{align}
In \eqref{eq:rank-two} the square condition in the \(Y\)-chart
may be dropped. The parameters \(p,D,L\) may depend on \(s\).
\end{theorem}
Write \(m=s-1,\ B=L/(2m),\ d=D/(2B)\) for \(L>0\). Suppose
\(d-\log m\to a\) finite. For independent exponentials \(Z_i\)
of rates \(i\) put
\[
 G=\lim_{m\to\infty}\Big(\sum_{i=1}^m Z_i-\log m\Big),\qquad
 G_J=G+\sum_{i\in J}(Z_{2i}-Z_i/2)
\]
where \(J\) is a fixed integer interval with \(1\le\min J\)
and \(\max J<2\min J\). The first limit exists in mean square
by summability of the variances and convergence of the centered
harmonic sums. Its distribution is \(F(b)=\exp(-e^{-b})\) by the
exponential spacing calculation of \namedref{Section}{ya:sec}
\cite[eqs.~(1.7)--(1.9), p.~194]{Renyi1953}. More
explicitly, \(\mathbb E Z_i=1/i\) and
\(\operatorname{Var}(Z_i)=1/i^2\). The squared \(L^2\) distance
between two centered partial sums with endpoints \(m<l\) is
\(\sum_{i=m+1}^l i^{-2}\), which tends to zero uniformly in \(l\).
Adding back \(\sum_{i=1}^m1/i-\log m\) preserves convergence.
The distribution function of the shifted sum is
\((1-e^{-b}/m)_+^m\to F(b)\).
For uniform lattice points with only the energy bound, the first
positive weight and its reflection in \eqref{eq:sr-reflected},
both divided by \(B\) and centered at \(\log m\), converge jointly
to \((G,G_J)\), with the second positive weight giving an
independent copy of \(G\) in the limit. Indeed the decreasing
gaps in the first group of \namedref{Lemma}{lem:max}, before the
common scaling, are independent of rates \(i\). The scaling has
error \(O_{\mathbb P}(m^{-1/2})\), negligible on the maxima and
finitely many gaps. Use the unit cells in that lemma and observe
that replacing each floor by its argument incurs total error at
most \(\sum_{i\in J}p^{2i}/B\le mp^m/B=O(s^{-5}\log s)=o(1)\).
After this replacement the added normalized term is a fixed linear
combination of gaps, with coefficients \(1,-1/2\), so the same
coupling proves the asserted joint limit.
All limiting marginals are continuous by retaining one independent
exponential outside the changed set.
\begin{lemma}\label{lem:couple}
For \(R=e^{-b}\ge200,\ r=\lfloor R\rfloor,\ J=[r/2,r)\cap\mathbb Z\)
and \(c\le4B_0\cdot0.00846\), one has
\[
 \Pr(G\le b,\ G_J\le b+c)/F(b)\le 1.1\,e^{-0.00099R}.
\]
\end{lemma}
\begin{proof}
Multiply the first inequality of the event by \(7/8\) and the
second by \(1/8\). Their sum gives \(V=(7G+G_J)/8\le b+c/8\).
In \(V\) the coefficients of \(Z_i,Z_{2i}\) on \(J\)
are \(15/16,9/8\). Integration gives
\(\mathbb E e^{-rG}=\int_0^\infty z^r e^{-z}\,dz=r!\)
by \(z=e^{-G}\). For any finite set of indices the remainder,
obtained by subtracting their \(Z_i\) from \(G\), is independent of
them, since it is an \(L^2\) limit of functions of the other
coordinates. The pairs \(i,2i\) are disjoint by the choice of \(J\).
The Laplace transform of \(\lambda Z_j\) at \(r\) is
\(j/(j+r\lambda)\) for \(\lambda>0\). Replacing the two factors of
each pair by their new transforms therefore yields
\[
 \mathbb E e^{-rV}
 =r!\prod_{i\in J}\frac{(i+r)(i+r/2)}{(i+15r/16)(i+9r/16)}
 \le r!\prod_{i\in J}\left(1-\frac{7r^2}{256(i+3r/4)^2}\right).
\]
The two denominator factors have average \(i+3r/4\) and their
product exceeds the numerator by \(7r^2/256\).
The decreasing function \(g(x)=7/(256(x+3/4)^2)\) has integral
\(1/160\) on \([1/2,1]\) and maximum \(0.0175\) there.
Left rectangles from \(\lceil r/2\rceil/r\) give
\(\sum_{i\in J}g(i/r)\ge r/160-0.0175\).
Hence the product is at most \(\exp(0.0175-r/160)\).

Weight the law by \(e^{-rV}/\mathbb E e^{-rV}\).
Write \(\lambda_i\) for the coefficient of \(Z_i\) in \(V\).
For every finite set of indices the variables \(\lambda_i Z_i\)
are now independent exponentials of rates \(r+i/\lambda_i\),
independent of the remainder, by factorization of the density.
Let \(a_i=(1+i/(r\lambda_i))^{-2}\). The absolute value of the
characteristic function at \(t\) is bounded by the product over
any finite initial interval of \((1+a_i t^2/r^2)^{-1/2}\).
By concavity, \(\log(1+a_i u)\ge a_i\log(1+u)\) for \(u\ge0\).
Passing to the limit gives the bound \((1+t^2/r^2)^{-S/2}\), where
\[
 S=\sum_{i\ge1}a_i\ge\int_1^\infty(1+16x/(15r))^{-2}\,dx
                 \ge15r/16-1.
\]
Fourier inversion therefore bounds the density by
\[
 \frac r{2\pi}\int_{\mathbb R}(1+x^2)^{-S/2}\,dx
 =\frac{r\Gamma((S-1)/2)}{2\sqrt\pi\Gamma(S/2)}
 \le \frac{r}{\sqrt{2\pi(S-2)}} .
\]
Here \(\Gamma(v)=\int_0^\infty y^{v-1}e^{-y}\,dy\) for \(v>0\).
In fact, by symmetry and \(x^2=u/(1-u)\), the integral on the
line is
\[
 \int_0^1 u^{-1/2}(1-u)^{(S-3)/2}\,du
 =\frac{\Gamma(1/2)\Gamma((S-1)/2)}{\Gamma(S/2)}.
\]
The last equality follows by changing variables in the product
of the two gamma integrals to the sum and the first proportion.
The inequality follows by Cauchy--Schwarz in the gamma integral,
using \(\Gamma((S-1)/2)^2\le\Gamma(S/2)\Gamma((S-2)/2)\).

Write \(f_r\) for the tilted density and \(B_*=b+c/8\).
Undoing the tilt gives
\[
 \frac{\Pr(V\le B_*)}{F(b)}
 =e^R\mathbb E[e^{-rV}]\int_{-\infty}^{B_*} e^{rv} f_r(v)\,dv
 \le \frac{\exp(R+rB_*)\mathbb E[e^{-rV}]}
             {\sqrt{2\pi(S-2)}} .
\]
Here \(rB_*=-r\log R+rc/8\).
Using \(r!\le\sqrt{2\pi r}(r/e)^r e^{1/(12r)}\)
from \cite[eqs.~(1)--(2), p.~26]{Robbins} gives at most
\[
 \sqrt{\frac r{S-2}}
 \exp\left(0.0175+\frac{1}{12r}+R-r+r\log(r/R)
                    -r(1/160-c/8)\right).
\]
Here \(R-r+r\log(r/R)\le1/(2r)\) by
\(\log(1+x)\ge x-x^2/2\) for \(x\ge0\).
Since \(1/160-B_0\cdot0.00846/2>0.00099\), \(r\ge200\) and
\(r>R-1\), the prefactor after extracting \(e^{-0.00099 R}\)
is at most \(\exp(0.0175+7/2400+0.00099)/\sqrt{15/16-3/200}<1.1\).
\end{proof}

\begin{proof}[Proof of \namedref{Theorem}{th:rank-explicit}]
Pass to subsequences so that \(\varepsilon\log s\to\gamma\)
and the shift has an extended real limit.
At \(L=0\) and for shift tending to \(+\infty\), the central
proportion \(I_{\rm mid}/I\to0\) by the proof of
\namedref{Lemma}{lem:escape}. The first order costs half the
noncentral inputs and the two orders together exclude all of them.
For shift tending to \(-\infty\), \namedref{Lemma}{lem:sr-drift}
applies since \(2(A+2B_0)0.00846=0.05881392<\log(9/8)/2\).
For the last inequality use the first four terms of the alternating
series for \(\log(1+x)\) at \(x=1/8\), a strict lower bound.
The square test leaves \(o(I_{\rm mid})\) dimensions centrally.
This proves both conclusions in these cases.

For finite shift \(a\), put \(z=e^{-a}\) and \(h=2A\gamma\).
By \namedref{Lemma}{lem:nec} and its proof, the weights \(u=(k-D/2)/B\)
have limiting density proportional to \(f_a(u)=e^{-2z\cosh u}\);
the central band tends to \([-h,h]\). If \(\gamma=0\) its share
tends to zero, giving \eqref{eq:rank-two}. Write
\[
 \pi_z=\frac{\int_{-h}^h e^{-2z(\cosh u-1)}\,du}
             {\int_{\mathbb R}e^{-2z(\cosh u-1)}\,du},
       \qquad h_0=2A\cdot0.00846 .
\]
Then \(\pi_z\le 2h_0\sqrt{\max(100,z)}/1.7\).
Indeed the denominator decreases in \(z\). For \(z\ge100\)
restrict to \(|u|\le3/\sqrt z\), where
\(\cosh u-1\le0.51u^2\) by the power series at \(0.3\).
The remaining integral in \(v=\sqrt z\,u\) exceeds \(1.7\),
since the integral of \(e^{-1.02v^2}\) on the line is
\(\sqrt{\pi/1.02}\) and the two tails beyond 3 total at most
\(e^{-9.18}/3.06\).

The first order excludes limiting fraction \((1-\pi_z)/2\).
For \(z\ge200\) charge the square also on the left half of
the central band. At any fixed \(-h<u<0\) choose
\(b=a+u,\ R=e^{-b}\ge z\) and the corresponding \(J\)
of \namedref{Lemma}{lem:couple}. Along any sequence of mesh points
tending to \(u\), the two allowed first-block weights, after
centering and normalization, have endpoints \(b\) and \(b+c\)
where \(c=u+4B_0\gamma\). Indeed \(k/B=d+u\), while the
reflected endpoint is
\((2k-Q_2)/B=d+2u+4B_0\varepsilon d\). After subtracting
\(\log m\), the difference tends to \(u+4B_0\gamma\), which is
at most \(4B_0\cdot0.00846\) on this half of the band.
\namedref{Lemma}{lem:sr-reflect} and joint convergence show that the
surviving proportion of this slice has upper limit at most
\(1.1e^{-0.00099z}\). The independent second factor \(F(a-u)>0\)
cancels. The set \(J\) need only be fixed for this limit point.
Integrating this upper limit by the reverse Fatou inequality
for bounded step functions on the compact band, as in the mesh
argument of \namedref{Lemma}{lem:nec}, charges an additional fraction
at least \((\pi_z/2)(1-1.1e^{-0.00099z})\) for \(z\ge200\).
Indeed the left central half has limiting mass \(\pi_z/2\)
by evenness. Adding this to the first-order contribution gives
\[
 \liminf\frac{\operatorname{codim}\mathcal S_X}{I}
 \ge\frac12-\frac{\pi_z}{2}
 \begin{cases}
  1&z<200,\\
  1.1e^{-0.00099z}&z\ge200 .
 \end{cases}
\]
For \(z<200\), \(\sqrt{200}<15\). On the other range the maximum
of \(1.1\sqrt z\,e^{-0.00099z}\) is \(1.1/\sqrt{0.00198e}<15.1\).
Finally \(2h_0\cdot15.1/1.7<0.30\). This proves
\eqref{eq:rank-035} and finishes the subsequence argument.
\end{proof}

\section{Using the complementary order before counting powers}
\label{sec:window}
Fix integers \(s\ge2048,\ p\ge1,\ D\ge s^6p^{s-1}\), and let
\(0<\varepsilon\le1/22\). We use the homogeneous count
of \cite[eq.~(3.1), p.~6]{Yao}. Write \(t=\varepsilon D\),
\(A=0.992\), \(P=D/2-At\), \(Q_n=(n-1)D/2-1.242nt\).
For nonnegative integer tuples \(u,v\) indexed by \(1\le j<s\), put
\[
 X=\sum_jp^ju_j,\qquad Y=\sum_jp^jv_j,\qquad
 E=\sum_jjp^j(u_j+v_j).
\]
An input adds two nonnegative integers \(i,j_0\) with
\(i+X+j_0+Y=D\). A violation adds \(i,j_0\) and a positive integer
\(n\) with
\begin{equation}\label{win:eq}
 i+X+n(j_0+Y)=nD,\qquad
 \begin{cases}
 i+X<P & (n=1),\\
 nP\le i+X\le n(D-P),\quad i<Q_n & (n\ge2).
 \end{cases}
\end{equation}
The upper bound \(i+X\le n(D-P)\) is the new restriction.
The order-one rows use the original count.

\begin{theorem}\label{win:thm}
Suppose that
\[
 \varepsilon(\log s+\beta)\ge\gamma,\qquad
 (\beta,\gamma)\in\{(2,0.4049),(1.85,0.40305)\}
\]
for at least one of the two choices. For some integer
\(0\le L\le(s-1)D\), the number of inputs of energy at most \(L\)
exceeds three times the number of violations \eqref{win:eq}
of energy at most \(L\).
\end{theorem}

\begin{proof}
\emph{The weighted comparison.}
The exponential sampling and the common cutoff argument are due
to \cite[Sec.~3, pp.~6--9]{Yao}. For the selected pair put
\[
 B=\frac{D}{2(\log s+\beta)},\quad
 \lambda=\frac tB,\quad \lambda_0=2\gamma,\quad
 a=A\lambda,\quad a_0=A\lambda_0,\quad d=10^{-14}.
\]
Here \(\lambda\ge\lambda_0\). When \(\lambda\ge0.82\), the
unrestricted result for row J of \cite[Prop.~3.1, pp.~6--9]{Yao}
applies directly since \(\beta\le2\). We may therefore assume
\(\lambda_0\le\lambda\le0.82\). In particular \(0.799<a_0\le a<0.814\).

Take independent exponentials \(Z_j,Z'_j\) of rate \(j\) and set
\(u_j=\lfloor B Z_j/p^j\rfloor,\ v_j=\lfloor B Z'_j/p^j\rfloor\).
The mass of each tuple is proportional to \(e^{-E/B}\) since
\(\Pr(u_j=b)=(1-e^{-jp^j/B})e^{-bjp^j/B}\).
Use hats to distinguish the normalized counts. Write \(\widehat I,\widehat V_1,\widehat V_+\) for the expected numbers of inputs,
order-one violations, and violations at orders \(n\ge2\) respectively,
each divided by \(B\). These count all extensions of a sampled tuple.
It suffices to prove \(\widehat I-3\widehat V_1-3\widehat V_+>0\). Indeed every input has
\(E\le m=(s-1)D\). Discarding violations above \(m\) can only
increase the difference. If \(b_j\) is the signed number of tuples
at energy \(j\), \(C_j=\sum_{i\le j}b_i\), \(w_j=e^{-j/B}\),
then
\[
 0<\sum_{j=0}^m b_jw_j = C_m w_m+
                \sum_{j=0}^{m-1}C_j(w_j-w_{j+1}).
\]
Thus some \(C_j\) is positive. The sums are well defined since
\(n\ge2\) forces \(X>nP-Q_n=D/2+nt/4\).

\emph{Finite distribution estimates.}
Put \(G(x)=\Pr(X/B-\log s\le x)\) and \(z=e^{-x}\).
The sum of the \(Z_j\) has the law of the maximum of \(s-1\)
independent rate-one exponentials. Indeed the first spacing
has rate \(s-1\), and by memorylessness the excesses of the
other exponentials over that first value are independent
rate-one exponentials. Iteration gives the asserted sum of independent
spacings. The total rounding error satisfies
\[
  B^{-1}\le\Delta=B^{-1}\sum_{1\le j<s}p^j
       \le 2(\log s+2)/s^5<d,\qquad s\Delta<10^{-6}.
\]
Both estimates follow by monotonicity from \(s=2048\). Consequently
\begin{equation}\label{win:cdf}
 (1-z/s)_+^{s-1}\le G(x)
     \le (1-e^{-\Delta}z/s)_+^{s-1}
     \le \exp(-r z),\quad r=(2047/2048)e^{-d}.
\end{equation}
Here \(u_+=\max\{u,0\}\). For \(0\le z\le1\) we have
\[
 \log G(x)\ge -z+(z-z^2/2)/s ,
\]
because for \(0\le u<1\) one has
\(-\log(1-u)=u+\sum_{j\ge2}u^j/j\le u+u^2/(2(1-u))\).
In detail the lower estimate at \(u=z/s\) is
\[
 (s-1)\log(1-z/s)\ge -z+\frac zs
 -\frac{z^2}{2s}\frac{s-1}{s-z}\ge -z+\frac{z-z^2/2}{s}.
\] In the opposite direction, for all \(z\)
with \(G(x)>0\), the bound
\(\log(1-u)\le-u-u^2/2\) on the same domain gives
\begin{equation}\label{win:upper}
 \log G(x)\le -z+\frac{1.000001z-0.499z^2}{s}.
\end{equation}
Indeed \(1-(1-1/s)e^{-\Delta}\le 1/s+\Delta\) and
\((1-1/s)e^{-2\Delta}/2\ge0.499\).

\emph{Cancellation at order one.}
For each \(0\le k\le D\), the expected number of input pairs
with \(i+X=k\) equals
\(G(\beta+\omega_k)G(\beta-\omega_k)\), where \(\omega_k=(k-D/2)/B\).
This follows by solving for both remaining exponents and using
independence. Reflection \(k\mapsto D-k\) exchanges the two tails.
Hence \(\widehat I-3\widehat V_1\) is the central sum on \(|\omega_k|\le a\) minus
the sum on \(\omega_k>a\), divided by \(B\). Define
\[
 f(v)=\exp(-e^{-\beta+v}-e^{-\beta-v}),\qquad
 J(a)=2\int_0^a f(v)\,dv-\int_a^\infty f(v)\,dv.
\]
For \(|v|\le a\) the two values \(z_\pm=e^{-\beta\pm v}\)
are at most \(0.356\) and sum to at least \(0.270\).
The lower estimate after \eqref{win:cdf} thus gives
\[
 G(\beta+v)G(\beta-v)\ge f(v)(1+0.22/s),
\]
using \((1-0.356/2)0.270>0.22\). On \(v\ge a\) we have
\(z_-<0.073\). In \eqref{win:upper} bound the quadratic at
\(z_-\) by \(1.000001\cdot0.073\), and at \(z_+\) by its
maximum \(1.000001^2/(4\cdot0.499)\). Thus
\[
 G(\beta+v)G(\beta-v)\le f(v)e^{0.575/s}
                               \le f(v)(1+0.576/s).
\]
A zero factor makes this upper estimate automatic.

The function \(f\) decreases for \(v\ge0\), so the positive central
lattice sum divided by \(B\) is at least \(\int_0^a f-1/B\).
Indeed the initial missed interval has length at most \(1/B\),
and the cells starting at subsequent lattice points are bounded
by their left endpoint values. Reflection gives the same estimate
on the negative side. For the tail the first point contributes
at most \(1/B\) and each later term is bounded by the preceding
cell integral. Since \(f(v)\ge0.65\) on the central interval
by \(2e^{-1.85}\cosh(0.814)<0.43\), we have
\(2\int_0^a f\ge2\cdot0.799\cdot0.65\).
On the tail \(e^{a-\beta}>0.3\), hence, with \(u=e^{v-\beta}\),
\[
 \int_a^\infty f(v)\,dv
 \le\int_{0.3}^1(1-u+u^2/2)\frac{du}{u}
           +\int_1^\infty e^{-u}\,du<1.11.
\]
The sum of integrals evaluates to
\(\log(10/3)-0.7+(1-0.3^2)/4+e^{-1}\).
Use \(\log(10/3)<1.205\) and \(e^{-1}<0.368\), both obtained
from the positive exponential series through degree seven.
Combining the estimates gives
\begin{equation}\label{win:first}
 \widehat I-3\widehat V_1\ge J(a)-
 \frac{0.576\cdot1.11-0.22\cdot2\cdot0.799\cdot0.65}{s}
          -4d\ge J(a)-0.000231-4d .
\end{equation}

\emph{Integrated power restrictions.}
For \(n\ge2\) set \(U=(X+i)/n=D-j_0-Y\). This integer determines
\(i,j_0\) at fixed \(u,v,n\). Put \(w=(U-P)/B\). The new restriction
in \eqref{win:eq} implies \(0\le w\le 2a\). Since \(i<Q_n\) and
\(j_0\ge0\), the two independent blocks satisfy
\[
 X>D/2+n(t/4+Bw),\qquad Y\le D/2+At-Bw.
\]
Define
\[
 \mathfrak p(z)=z-z^2/2+z^3/6,\quad
 z_n=e^{-\beta-n(\lambda/4+w)},\quad
 c=r e^{-\beta-A\lambda},\quad
 \Phi_n(w,\lambda)=\mathfrak p(z_n)e^{-c e^w}.
\]
The lower bound for \(G\) at \(z_n<1\) gives a first-block
probability at most \(1-e^{-z_n}\le\mathfrak p(z_n)\). The second-block
probability is at most \(\exp(-ce^w)\) by \eqref{win:cdf}.
The product bound decreases in \(w\), as \(\mathfrak p'(z)>0\).
The lattice sum of mesh \(1/B\) is thus at most the integral
plus \(B^{-1}\Phi_n(0,\lambda)\). Summing over \(n\) gives
\begin{equation}\label{win:high}
 \widehat V_+\le W(\lambda)+d,\qquad
 W(\lambda)=\sum_{n=2}^\infty\int_0^{2A\lambda}
                          \Phi_n(w,\lambda)\,dw,
\end{equation}
because \(\mathfrak p(z)\le z\) for \(0\le z\le1\) and
\(\sum_{n\ge2}z_n(0,\lambda)\le0.16\cdot0.82^2/(1-0.82)<1\).

Here \(W(\lambda)\) is the integrated cost over the restricted
interval. The moving endpoint requires an estimate in \(\lambda\).
For each \(w\le 2A\lambda\) we have
\(ce^w\le e^{-\beta+A\lambda}<0.356\), \(z_n<0.16\),
and \(\mathfrak p'(z_n)\ge0.84\). Therefore
\[
 \partial_\lambda\Phi_n
  =e^{-ce^w}\left(-\frac n4 z_n\mathfrak p'(z_n)+A ce^w\mathfrak p(z_n)\right)
  \le z_ne^{-ce^w}(-0.42+0.356)<0 .
\]
At the endpoint, \(e^{-\lambda/4-2A\lambda}<0.17\), so
\[
   \sum_{n\ge2}\Phi_n(2A\lambda,\lambda)
         \le 0.16\cdot\frac{0.17^2}{1-0.17}<0.006.
\]
For each term Leibniz's rule gives derivative
\[
  2A\Phi_n(2A\lambda,\lambda)+
  \int_0^{2A\lambda}\partial_\lambda\Phi_n(w,\lambda)\,dw.
\]
The integral is nonpositive. Summation thus gives
\(W'(\lambda)\le2A\cdot0.006\).
Termwise differentiation follows by uniform geometric domination
of the terms and their derivatives by a constant times
\((1+n)0.82^n\) on the compact rectangle
\(0\le w\le1.628,\ \lambda_0\le\lambda\le0.82\).
Since \(J'(a)=3f(a)\ge1.95\), the derivative of the signed
expression is at least \(A(1.95-6\cdot0.006)>0\). Hence
\[
 J(A\lambda)-3W(\lambda)\ge J(a_0)-3W(\lambda_0).
\]

\emph{Rational inequalities.}
Write \(x=e^{-\beta}\), \(q=e^{-\lambda_0/4-w}\),
\(R(q)=q^2/(1-q)\) and \(c_0=r e^{-\beta-a_0}\).
The integrand for \(W(\lambda_0)\), summed using geometric series, is
\[
 \phi(w)= e^{-c_0e^w}
  \left(xR(q)-\frac{x^2}{2}R(q^2)+\frac{x^3}{6}R(q^3)\right).
\]
It decreases since each \(\Phi_n\) does. The following one-sided
integer bounds suffice.
\[
\begin{array}{c|c|r|r}
 \beta&\gamma &10^9J(a_0)\ \text{at least}
                       &10^9W(\lambda_0)\ \text{at most}\\ \hline
 2&0.4049&317257972&105594637\\
 1.85&0.40305&363430862&121061640
\end{array}
\]
Subtracting three times the fourth column and \(231000\)
from the third gives \(243061\) and \(14942\), respectively.
Thus \eqref{win:first} and \eqref{win:high} give in both cases
\[
 \widehat I-3\widehat V_1-3\widehat V_+\ge J(a_0)-3W(\lambda_0)-0.000231-7d
                      >10^{-5}.
\]

For reproducibility take \(M=32768\), \(b=\lfloor Ma_0\rfloor\)
and \(l=\lceil 2Ma_0\rceil\). Use
\[
\begin{aligned}
 J(a_0)&\ge\frac2M\sum_{i=1}^b f(i/M)
          -\frac1M\sum_{i=b}^{6M-1} f(i/M)-10^{-20},\\
 W(\lambda_0)&\le\frac1M\sum_{i=0}^{l-1}\phi(i/M).
\end{aligned}
\]
These follow by monotonicity. For \(v\ge6\),
\(e^{v-\beta}\ge e^4e^{v-6}>50+v-6\), so
\(\int_6^\infty f(v)\,dv\le e^{-50}<10^{-20}\).
Round outwards to multiples of \(10^{-25}\).
For \(|u|\le200\) use
\[
 (1+u/2^{30})^{2^{30}}\le e^u
                  \le(1-u/2^{30})^{-2^{30}},
\]
rounding the first base down and the reciprocal of the second
base up, followed by thirty directed squarings. For interval arguments
use monotonicity of the exponential. The upper bound for \(\phi\)
uses the lower bound for the subtracted term since \(R\) is increasing
on \((0,1)\). The integer certificate in the reproducibility archive
implements these inequalities.
\end{proof}

\begin{corollary}\label{win:forms}
Suppose \(p\) is prime and the hypotheses of \namedref{Theorem}{win:thm}
hold. Take three invertible linear Witt charts over an algebraically
closed field \(K\) of characteristic \(p\). Assume their first rows
give at least two distinct lines on reduction to slot zero.
There is a nonzero homogeneous form of weight \(D\), of
first-variable order at least \(P\) in all three charts, satisfying
in each chart \((X,Y)\) the divisibility
\[
                   v_{G_0}F(G^n,Y)\ge Q_n\qquad(n\ge2).
\]
Here \(G\) is an independent Witt vector and the valuation is
divisibility in its first slot.
\end{corollary}
\begin{proof}
For each first row \(X\), choose as complement \(Y'\) another
one of the three first rows whose reduction is linearly independent
of that of \(X\). The determinant has invertible base slot and
so is a Witt unit. This gives \(Y'=bX+cY\) with \(c\) a unit.
Replacing \(Y\) by this expression preserves every lower bound
on \(X\)-order since the entries of the substitution are
polynomials in the slots and \(X\) stays fixed. The inverse is
of the same type, giving equivalence. Under \(X=G^n\) the map
\(Y\mapsto bG^n+cY\) is a polynomial automorphism over the
coefficient ring in the slots of \(G\). Thus it preserves divisibility
by every power of \(G_0\).

Use the common cutoff \(L\) and the input space from
\namedref{Theorem}{win:thm}. By \cite[Lemma~2.2, p.~11]{OpenAI} each chart and
its inverse preserve the weight and energy bounds. Impose all
three order-one restrictions first. In the chart \((X,Y')\),
both orders are now at least \(P\), because these are two of
the original directions. Each surviving monomial has first weight
\(U\in[P,D-P]\). On substitution \(X=G^n\) its \(G\)-weight is
\(nU\), its complementary weight is \(D-U\), and its energy is
at most \(L\) by the same substitution lemma. All output coefficients
with base exponent below \(Q_n\) therefore occur among
\eqref{win:eq}. The order-one equations and the higher-order
equations restricted to their common kernel cost at most three
times the count of violations. This is strictly less than the
input dimension, proving the claim.
\end{proof}

\section{A further restriction when two directions coincide on specialization}
\label{sec:collision}
We retain the notation of \namedref{Section}{sec:window}. The reduced
directions are now pairwise distinct. For a power \(2\le n<s\),
set \(G_0=0\) after the substitution \(X=G^n\). After rescaling,
the two complementary directions agree in their first \(n\) slots. This produces a
linear dependence among the output coefficients. We prove a rank
bound before applying the counting argument.

\begin{proposition}\label{col:rank}
Let \(p\) be prime, let \(K\) be an algebraically closed field of
characteristic \(p\), and let the three first rows of the Witt
charts have pairwise distinct reductions as lines. Fix a common
energy cutoff \(L\), and let \(F\) vary over homogeneous forms of
weight \(D\) and energy at most \(L\) having all three orders
at least \(P\). Fix \(2\le n<s\). In any selected direction
use another one of the three rows as complement.
Then for the divisibility at power \(n\) it suffices to set to zero
the coefficients counted in \eqref{win:eq} with \(E\le L\) satisfying
the additional restriction
\begin{equation}\label{col:rule}
                p^n v_n\le 2(j_0+Y-P).
\end{equation}
Here \(v_n\) denotes the exponent of slot \(n\) of the complementary
vector, and \(Y=\sum_{j=1}^{s-1}p^jv_j\) denotes its positive-slot
weight in the row count. The expenditure of linear conditions can therefore be reduced
by deleting higher-order rows violating \eqref{col:rule} at this power.
\end{proposition}

\begin{proof}
In this proof \(X,Y\) denote the selected vector and its complement.
Write \(Y_+=\sum_{j=1}^{s-1}p^j v_j\) for the numerical weight
denoted by \(Y\) in \eqref{col:rule}.
The third row is \(\alpha X+\beta Y\), with both coefficients
Witt units by the independence of each pair on reduction.
Rescale the third row by \(\beta^{-1}\) to obtain \(Y+bX\),
where \(b=\alpha/\beta\) is a unit. This operation preserves order,
since multiplication by a fixed unit and by its inverse preserve
slot weight in the variable being scaled. Changing the complementary
vector preserves order by the polynomial substitution argument of
\namedref{Corollary}{win:forms}.

Write \(G=(g_0,g_1,\ldots,g_{s-1})\). The vector
\(V=bG^n|_{g_0=0}\) has its first \(n\) slots zero and
\[
                    V_n=b_0^{p^n}g_1^{np^{n-1}}\ne0 .
\]
To see this, compute \(G^n\) at \(g_0=0\) over the integral
polynomial ring with slots \(H_i\) before reduction. Then \(H_0=0\)
and for \(j\ge1\) the ghost equations read
\[
 \sum_{i=0}^j p^i H_i^{p^{j-i}}
      =p^n(g_1^{p^{j-1}}+pg_2^{p^{j-2}}+\cdots+p^{j-1}g_j)^n,
\]
where for \(j=1\) the parenthesis is \(g_1\).
Inductively \(p^{n-j}\mid H_j\) for \(j<n\), because for
\(i<j\le n\) the earlier terms have divisibility exponent at least
\(i+(n-i)p^{j-i}\ge n+1\). At \(j=n\) division by \(p^n\)
and reduction modulo \(p\) give the asserted formula before
multiplication by \(b\). In a product, when the first \(n\) slots
of the second factor vanish, its slot \(n\) is multiplied by
\(b_0^{p^n}\) in characteristic \(p\), again by the ghost equation.

Expand
\[
         F(G^n,Y)=\sum_{i\ge0}g_0^i P_i(g_1,\ldots,g_{s-1},Y).
\]
Suppose the projected coefficients of \eqref{col:rule} vanish
and there is a least \(i<Q_n\) with \(P_i\ne0\).
Over the field \(K(g_1,\ldots,g_{s-1})\), the polynomial \(P_i(Y)\)
has order at least \(P\) in \(Y\). It also has order at least \(P\)
in \(Z=Y+V\). Indeed \(F(G^n,Z-bG^n)\) has the required order
in \(Z\) by the third condition on \(F\). Its coefficient at
\(g_0^i\) equals \(P_i(Z-V)\), since all the earlier coefficients
vanish identically and the substitution is polynomial in \(g_0\).

Select the largest monomial in
\((Y_{s-1},\ldots,Y_{n+1})\) in lexicographic order occurring in
\(P_i\). This list may be empty. Translation \(Y=Z-V\) is monic
triangular, so this monomial in the corresponding \(Z\)-slots has
coefficient equal to the old coefficient translated in slots
\(0,\ldots,n\). Indeed replacing an upper slot by any term other
than the slot itself strictly decreases this lexicographic order.
The lower slots before \(n\) are unchanged and \(Y_n=Z_n-V_n\).
Choose any monomial in slots \(0,\ldots,n-1\) with nonzero
coefficient in this leading block, and let \(w_*\) be the combined
weight of the chosen upper and lower monomials. Denote the remaining
nonzero coefficient polynomial in \(Y_n\) by \(R(Y_n)\).

Put \(\ell=\max\{0,\lceil(P-w_*)/p^n\rceil\}\).
The two orders just proved imply \(T^\ell\mid R(T)\) and
\(T^\ell\mid R(T-V_n)\). Equivalently,
\(T^\ell(T+V_n)^\ell\mid R(T)\) because \(V_n\ne0\).
Indeed \(T\) and \(T+V_n\) are relatively prime in the indicated
coefficient field. Writing \(h=\deg R\), we have
\(p^n h\ge 2p^n\ell\ge2(P-w_*)\). Adding \(2p^nh\) to the
rearranged inequality \(-p^nh\le2(w_*-P)\) gives
\[
            p^n h\le 2(w_*+p^n h-P).
\]
Select a nonzero monomial in the \(g_1,\ldots,g_{s-1}\) of the
coefficient of \(Y_n^h\). The resulting row lies in \eqref{win:eq},
as shown in \namedref{Corollary}{win:forms}, has energy at most \(L\),
and satisfies \eqref{col:rule} with \(j_0+Y_+=w_*+p^nh\).
Its nonzero coefficient contradicts the imposed equations.
This proves sufficiency simultaneously for all \(i<Q_n\).
\end{proof}

\begin{theorem}\label{col:thm}
Suppose \(s\ge2048\), \(D\ge s^6p^{s-1}\),
\(0<\varepsilon\le1/22\), and
\[
 \varepsilon(\log s+\beta)\ge\gamma,\qquad
 (\beta,\gamma)\in\{(2,0.4042),(1.85,0.40225)\}
\]
for at least one of the two choices. If one imposes
\eqref{col:rule} at \(n=2,3\) in the count \eqref{win:eq},
there is a common cutoff \(L\) at which the input count exceeds
three times the remaining violation count.
Consequently the conclusion of \namedref{Corollary}{win:forms} holds for
these constants when \(p\) is prime and the three reduced lines are pairwise distinct.
\end{theorem}

\begin{proof}
Choose \(\gamma_1=0.4049\) at \(\beta=2\), and
\(\gamma_1=0.40305\) at \(\beta=1.85\).
For \(\varepsilon(\log s+\beta)\ge\gamma_1\) use
\namedref{Theorem}{win:thm}. Otherwise keep
\(\lambda=2\varepsilon(\log s+\beta)\), \(a=A\lambda\),
\(\lambda_0=2\gamma\), \(a_0=A\lambda_0\), and put
\(\lambda_1=2\gamma_1,\ a_1=A\lambda_1\).
Thus \(0.798<a_0\le a\le a_1<0.804\).
All estimates through \eqref{win:high} still hold.
Indeed \(e^{0.798-2}>0.3\) and replacing \(0.799\) by \(0.798\)
in \eqref{win:first} gives the same final bound. The estimates
\(e^{-\lambda/4}<0.82\), \(e^{-\lambda/4-2A\lambda}<0.17\)
are valid for \(\lambda\ge0.8045\), so the monotonicity of
\(J(A\lambda)-3W(\lambda)\) also holds. Here \(W\) is the integral
for the count before applying \eqref{col:rule}.

For \(n=2,3\) write \(U=(i+X)/n,\ w=(U-P)/B\) as before.
In the numerical count \(Y\) is again the weight in the positive
slots of the second block. Since \(j_0+Y=D-U\), the extra condition
is
\[
                h_n v_n\le 4a-2w,\qquad h_n=p^n/B\le d .
\]
We use the improvement only on \(0.56\le w\le1.596\), which lies
inside \([0,2a]\). Define
\[
       b_n=h_n\left(1+\left\lfloor(4a-2w)/h_n\right\rfloor\right).
\]
The probability of the discarded part of the second-block event is
\[
 \Pr\left(Y/B-\log s\le\beta+a-w,\ h_n v_n\ge b_n\right)
      =e^{-nb_n}G(\beta+a-w-b_n).
\]
Indeed \(v_n\) has mass proportional to \(\exp(-nh_n v_n)\).
Subtracting \(b_n/h_n\) from that exponent variable leaves its
original distribution after conditioning, and subtracts \(b_n\)
from \(Y/B\). Since
\[
   \beta+a-w-b_n\ge \beta-3a_1+w-d
                  \ge 1.85-3(0.992)(0.8098)+0.56-d>0,
\]
the lower estimate following \eqref{win:cdf} bounds this discarded
probability below by
\[
       \exp\left(-n(4a_1-2w+d)\right)
       \exp\left(-\exp(-\beta+3a_1-w+d)\right).
\]

Write \(\widehat V_+^{\rm new}\) for the expected count at
orders \(n\ge2\) after both deletions, divided by \(B\).
For the first block continue to use the upper probability bound
\(\mathfrak p(z_n)\) from \eqref{win:high}. Independence permits
multiplication of that upper bound by the \emph{remaining}
second-block bound. Thus we may subtract from \(\Phi_n(w,\lambda)\)
the last displayed lower estimate times \(\mathfrak p(z_n)\).
Writing \(\xi_n(w)=\exp(-\beta-n(\lambda_1/4+w))\),
we have \(\mathfrak p(z_n)\ge \xi_n(w)(1-\xi_n(w)/2)\) by monotonicity.
Accordingly define
\[
 \begin{aligned}
  \psi_n(w)={}&\exp\left(-n(4a_1-2w+d)\right)
         \exp\left(-\exp(-\beta+3a_1-w+d)\right)\\
        &{}\cdot \xi_n(w)(1-\xi_n(w)/2),\\
  S_n={}&\int_{0.56}^{1.596}\psi_n(w)\,dw .
 \end{aligned}
\]
The product of the first exponential and \(\xi_n(w)\) is a positive
constant times \(e^{nw}\). The factor \(\exp(-\exp(-\beta+3a_1-w+d))\) increases as its
inner positive exponential decreases. The factor \(1-\xi_n(w)/2\)
increases because \(\xi_n\) decreases. Thus \(\psi_n\) is increasing. It is bounded by one on the integration
interval. The normalized lattice sum of the subtractions is at least
\(S_n-d\), by using each lattice value as an upper bound on the
preceding cell integral and allowing a final missed interval of
length at most \(1/B\). For the modified count it follows that
\[
  \widehat I-3\widehat V_1-3\widehat V_+^{\rm new}
  \ge J(a_0)-3W(\lambda_0)+3(S_2+S_3)-0.000231-20d.
\]

The following bounds use a common scale of \(10^9\). The columns
for \(J,S_2,S_3\) are lower bounds and the column for \(W\) is
an upper bound.
\[
 \begin{array}{c|c|r|r|r|r}
 \beta&\gamma&J(a_0)& W(\lambda_0)&S_2&S_3\\ \hline
 2&0.4042&314327491&105727322&993811&121234\\
 1.85&0.40225&360303656&121233457&1116043&138911
 \end{array}
\]
For \(J,W\) use the sums and rounding rules of
\namedref{Theorem}{win:thm}. For \(S_n\) use the left endpoint sum
on \(4096\) equal subintervals. In each summand replace \(\xi_n\)
by its lower bound in the increasing function \(x(1-x/2)\)
on \([0,1]\), rounding the subtracted square up and all positive
products down. For clarity, the lower bounds on the signed
margin in units of \(10^{-9}\), before subtracting \(20d\cdot10^9\),
are
\[
 \begin{aligned}
 314327491-3(105727322)+3(993811+121234)-231000&=259660,\\
 360303656-3(121233457)+3(1116043+138911)-231000&=137147 .
 \end{aligned}
\]
Since \(20d\cdot10^9<1\), both margins exceed \(0.00013\). The common cutoff follows by the previous
summation by parts. Applying \namedref{Proposition}{col:rank} for the
two indicated powers and the original window for larger powers
proves the assertion on forms.
\end{proof}

\section{Simultaneous jets and optimized restricted lengths}\label{sec:optimized}
\subsection{Crossing the threshold of the count}
Take a prime \(p\) and the Witt charts of \namedref{Section}{sec:local}.
In the notation of \namedref{Section}{sec:count}, assume \(s\ge2048\),
\(0<\varepsilon\le1/22\) and
\(\varepsilon(\log s+\beta)\ge\gamma\).
For three first rows containing two distinct reduced lines one may
take \((\beta,\gamma)=(2,0.4049)\) or \((1.85,0.40305)\).
For three pairwise distinct reduced lines the respective pairs
improve to \((2,0.4042)\) and \((1.85,0.40225)\).

\begin{corollary}\label{cor:joint-sharp}
Under the indicated hypotheses all conclusions of
\namedref{Theorem}{th:jets} hold for these charts. In particular,
with \(D=Tp^{s-1}\), the orders are at least
\((1/2-\varepsilon)D\), and in each chart the coefficients through
weight \(\varepsilon D/(400s)\) in the increment after substituting
\(G^n Z+\Delta\) have divisibility order at least
\(((n-1)/2-1.247n\varepsilon)D\) in \(G_0\) for every \(n\ge1\).
The same exceptional set works for all admissible \(T\).
\end{corollary}
\begin{proof}
At \(D_0=T_0 p^{s-1}\) take the initial form from
\namedref{Corollary}{win:forms} or \namedref{Theorem}{col:thm}.
The inequality \(s\varepsilon\ge80\) still holds since
\(0.40225\cdot2048/(\log2048+2)>80\).
Thus the hypotheses used in the proof of \namedref{Theorem}{th:jets}
after choosing the form are preserved. The common energy bound
is only needed there in the weak form \((s-1)D\), automatic for a
polynomial of degree at most \(D\).
\end{proof}

For example, set \(\varepsilon=0.403/\log s\) and take the three
directions of the sum. Eventually \namedref{Theorem}{col:thm} supplies
the forms while the relaxed count in \namedref{Theorem}{th:main}
fails for every cutoff, even with the powers truncated at any
endpoint tending to infinity. Together with
\namedref{Theorem}{th:rank-explicit}, this example distinguishes the
cost of counting positions, the sum of separate ranks, and the
rank after restricting to the common directional kernel.
The example compares existence with the count of positions.
It leaves the separate ranks at this particular parameter undetermined.

\subsection{Restricted multiplicities}
For a prescribed set of exponents a shorter construction is possible.
The count in \namedref{Proposition}{prop:restricted-pack} required an
especially large kernel. Here we optimize for a positive dimension.

\begin{theorem}\label{th:quad-tight}
Let \(p\) be prime, \(s,D\) integers with \(s\ge2048,\ D\ge s^6p^{s-1}\),
and assume \(0<\varepsilon\le1/22\)
and \(s\varepsilon^2\ge0.0238\). In any three charts there is
a nonzero homogeneous form of weight \(D\) with first orders
at least \((1/2-0.992\varepsilon)D\). For every such form in
each chart, all \(n\ge M=\lceil 2s/\varepsilon\rceil\) and
all increments through weight \(\varepsilon D/(400s)\), one has
\[
 v_{G_0}\!\left([\Delta^\alpha]F(G^n Z+\Delta,Y)\right)
        \ge ((n-1)/2-1.242n\varepsilon)D .
\]
The bound also holds trivially at \(n=1\).
\end{theorem}
\begin{proof}
Use the full space of weight \(D\). The cell estimate in
\namedref{Proposition}{prop:restricted-pack}, up to its application
of Chebyshev's inequality, bounds the proportion lost to one
directional test by
\[
             e^{4/s^4}\Pr(Z\le1/2-0.991\varepsilon)
\]
for \(Z\) with the beta density of parameters \(s,s\).
Indeed \(s^{-5}\le0.001\varepsilon\) in this range. Put
\(x=0.991\sqrt{0.0238}\) and \(d=x/\sqrt s\).
Then \(d\le0.991\varepsilon\).
At \(1/2+u\) the density is
\(2s\binom{2s}{s}4^{-s}(1-4u^2)^{s-1}\).
Apply Robbins' bounds \cite[eqs.~(1)--(2), p.~26]{Robbins}
to the numerator and denominator separately. Dropping the positive
remainder in the numerator yields
\[
 \binom{2s}{s}4^{-s}\ge
 \frac{\sqrt{4\pi s}\,(2s/e)^{2s}}
      {4^s\,2\pi s\,(s/e)^{2s}\exp(2/(12s))}
 =\frac{e^{-1/(6s)}}{\sqrt{\pi s}}.
\]
On \([-d,d]\) use
\((1-4u^2)^{s-1}\ge1-4(s-1)u^2\). Integration yields
\[
 \Pr(|Z-1/2|\le d)
 \ge\frac{4x}{\sqrt\pi} e^{-1/(6s)}
             \left(1-\frac{4x^2}3\right)>0.334 .
\]
In fact the integral of the quadratic lower bound is
\(2d(1-4(s-1)d^2/3)\ge2d(1-4x^2/3)\).
For the last numerical inequality use \(\pi<22/7\) and
\(e^{-1/(6s)}\ge1-1/12288\), then square both positive sides.
With \(y=x^2=(991/1000)^2(238/10000)\) the rational comparison is
\[
 \frac{112}{22}y\left(1-\frac1{12288}\right)^2
 \left(1-\frac{4y}3\right)^2>\left(\frac{334}{1000}\right)^2 .
\] By symmetry the fraction lost
in each chart is at most \(0.333e^{4/s^4}<1/3\).
The intersection of the three kernels is therefore nonzero.

For the jet assertion use the nilpotent-ideal argument of
\namedref{Corollary}{cor:restricted-jet} without rounding the directional
coefficient. The divisibility order divided by \(D\) is at least
\[
 (n-s+1)(1/2-0.992\varepsilon-\varepsilon/(400s)).
\]
After subtracting the required exponent divided by \(D\) the
difference is at least
\(n\varepsilon(1/4-1/(400s))-(s-2)/2\ge1-1/200>0\).
\end{proof}

\section{A prescribed target with an arbitrary set of powers}
\label{sec:active-target}

The generic span theorem in the effective proof of OpenAI concerns a
single nonzero polynomial. It contains no logarithmic lower bound on
the length, no list of powers and no counting hypothesis. We specify
the specialization since the tolerances and the set of powers change.

\subsection{Conventions and the external result}
Let \(s\ge 2\) be an integer, \(p\) a prime and \(K\) a perfect
field of characteristic \(p\). Use the coordinate polynomial ring
\[
  R=K[Z_{ij}:i=0,1,\ 0\le j<s],\qquad
  x=Z_{00},\quad y=Z_{10},\quad B=K[x,y],\quad
  \Pi=p^{s-1}.
\]
Write \(Z=(Z_0,Z_1)\), where
\(Z_i=(Z_{i0},\ldots,Z_{i,s-1})\in \W_s(R)\) in the ring of
length-\(s\), \(p\)-typical Witt vectors.
Each slot \(j\) has weight \(p^j\). A multi-index \(\alpha\) on
one or both vectors has weight \(|\alpha|_p\) given by the sum of
its entries times the corresponding slot weights. Write
\(\partial^{[\alpha]}F=[U^\alpha]F(Z+U)\), where \(U\) consists
of independent Witt vectors and the addition is Witt addition.
The weight of a nonzero polynomial is the largest weight of a
monomial with nonzero coefficient. The zero polynomial satisfies
every upper weight bound. We use identities of coordinate rings,
including over finite fields.

\begin{lemma}[Generic span, OpenAI]\label{lem:generic-span}
For fixed \(s\) and positive integer \(U_0\), the following
holds for all sufficiently large primes \(p\), uniformly in \(K\).
Suppose \(0\ne F\in R\) has weight at most \(U_0\Pi\).
Let \(\mathcal G\subset R\) contain, for every
\(|\alpha|_p\le\Pi\) and every \((i,j)\), a polynomial
\[
              y^a Z_{ij}^{p^{s-1-j}}\partial^{[\alpha]}F
              \quad\text{for some integer }a\ge0 .
\]
For each integer \(S\ge1\) there is an integer \(r\ge0\) such
that the \(B\)-span of the following products contains a nonzero
element of \(B\). Take products of \(l\) elements of \(\mathcal G\),
with repetitions allowed. The length \(l\) may vary from product
to product, with the same \(r\) throughout, subject to
\[
              p^r\le l,\qquad Sl\le(S+1)p^r.
\]
\end{lemma}

For the implementation \cite{OAICode}, all relative source paths
in this section start at \path{lean/OAI/NumberTheory/ABC} in
\href{https://github.com/openai/math/tree/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC}{OpenAI's repository at commit \texttt{0a7d702ba75d}}.
The declaration \texttt{Span.Identity} in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Effective/Line/GenericSpan.lean#L25}{\nolinkurl{Effective/Line/GenericSpan.lean}}, lines 25--34, gives the
statement above upon specialization to two variables.
The proof in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Effective/Line/Nonvanishing.lean#L24}{\nolinkurl{Effective/Line/Nonvanishing.lean}},
lines 24--26, applies \texttt{Valued.estimate} to
\texttt{Root.comparison}. The result feeds into
\texttt{derivativeBound}, followed by \texttt{Span.identity}.
The count supplied by \texttt{ABC.Count.auxBound} on line 23
is a separate input to the final nonvanishing theorem.
We use \namedref{Lemma}{lem:generic-span} as an external theorem.
Our division and descent adapt OpenAI's arguments in the files
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Effective/Line/Specialization.lean#L179}{\nolinkurl{Specialization.lean}}, line 179 (\texttt{reduction}),
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Effective/Line/Division.lean#L213}{\nolinkurl{Division.lean}}, line 213 (\texttt{specialization}), and
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Effective/Line/DegreeRestoration.lean#L118}{\nolinkurl{DegreeRestoration.lean}}, line 118 (\texttt{restore}), in the same
directory. Here we start from one specified nonzero form and retain
only the powers requested by the finite list.

\subsection{Orders and differentiation}
A chart is an invertible matrix \(C\) over \(W_s(K)\). Put
\(f_C(X,Y)=f(C(X,Y)^{\mathsf t})\) for independent Witt vectors
\(X,Y\), interpreting the result as substitution in both
arguments. Write \(o_C(f)\) for the least weight in \(X\)
in this expression, and for integers \(n\ge1\) put
\[
           v_{C,n}(f)=v_{G_0}\big(f_C(G^n,Y)\big)
\]
with an independent Witt vector \(G\). Here \(v_{G_0}\) is the
least exponent of its base coordinate in the resulting polynomial. The orders of zero are
infinite. All these functions are additive on products and are
at least the minimum on sums. Indeed the product of the two initial
polynomials of least weight is nonzero whenever both are nonzero,
since the coordinate ring is a domain.

\begin{lemma}[Translation loss]\label{lem:active-loss}
If \(w=|\alpha|_p\) and \(1\le n<p\), then
\[
 o_C(\partial^{[\alpha]}f)\ge o_C(f)-w,\qquad
 v_{C,n}(\partial^{[\alpha]}f)\ge v_{C,n}(f)-nsw.
\]
More precisely, if \(v_{C,n}(f)\ge b\), coefficients of increment
weight \(w\) in \(f_C(G^n V+\Delta,Y)\), for independent Witt
vectors \(V,\Delta\), have \(G_0\)-order at least
\(b-(n+s-1)w\).
\end{lemma}
\begin{proof}
This is the translation principle of \cite[Lemma~3.3, p.~15]{OpenAI}.
We recall the argument in the range needed here.
The increments in the chart are the two components of \(C^{-1}U\).
Each slot \(j\) is homogeneous of weight \(p^j\) in \(U\).
Substituting the first shifted vector preserves joint weight in
\(X,U\), and substituting the second can only increase that weight.
Indeed a monomial of \(X\)-weight \(t\) gives terms
\(X^\lambda U^\mu\) with coefficients in the \(Y\)-coordinates
and \(|\lambda|_p+|\mu|_p\ge t\). Setting \(\mu=\alpha\) leaves
\(|\lambda|_p\ge t-w\ge o_C(f)-w\).

For the more precise claim we may replace \(b\) by
\(\max(0,\lceil b\rceil)\). Extend the field to an algebraic
closure, which preserves coefficient divisibilities. First take
\(V=1\). In the Witt ring put \(A=[G_0]\), the Teichm\"uller
representative, and \(N=G-A\). The ideal of zero-base Witt vectors
has \(s\)-th power zero over any characteristic-\(p\) algebra,
so \(N^s=0\). For a direct verification take \(s\) universal
vectors of base zero over a polynomial algebra over \(\mathbb F_p\).
In its perfect closure each such vector belongs to \(p\W_s\),
since multiplication by \(p\) shifts the coordinates once and
raises them to the \(p\)-th power. Their product vanishes by
\(p^s\W_s=0\). Injectivity on coordinates and specialization
prove the identity over the original algebra and then every
characteristic-\(p\) algebra. By the binomial expansion of \((G-N)^{n+s-1}\),
each surviving term contains at least \(n\) copies of \(G\). Thus
\(A^{n+s-1}=G^n D_1\) for a Witt polynomial vector \(D_1\).
Consequently
\[
          G^n+A^{n+s-1}\Delta=G^n(1+D_1\Delta).
\]
Modulo any positive power of the ideal of increment coordinates,
the vector \(1+D_1\Delta\) has an \(n\)-th root congruent to
one modulo those coordinates. Indeed the kernel of reduction on
Witt vectors is nilpotent, since its image in the base ring is
nilpotent and the zero-base ideal has \(s\)-th power zero.
Starting at \(u=1\), the correction
\(u\mapsto u-(u^n-1-D_1\Delta)/(nu^{n-1})\)
squares the error ideal. In detail, truncate modulo
\((\Delta_0,\ldots,\Delta_{s-1})^q\), \(q=w+1\), and let \(I\)
be the Witt kernel of setting all increments to zero. Then \(I^q\)
has zero base, hence \(I^{qs}=0\). If \(u\equiv1\bmod I\) and
\(e=u^n-1-D_1\Delta\in I^h\), the correction
\(t=-e/(nu^{n-1})\) belongs to \(I^h\), since \(p\nmid n\)
and \(u\) is a unit. Thus
\[
 (u+t)^n-1-D_1\Delta=e+nu^{n-1}t+
 \sum_{j=2}^n\binom nj u^{n-j}t^j\in I^{2h}.
\]
After at most \(\lceil\log_2(qs)\rceil\) iterations the error vanishes.
The original divisibility for \(f_C(G^n,Y)\) now applies with
\(G\) multiplied by this root. Its base is still divisible by
\(G_0\). The monomial of weight \(w\) has ordinary degree at
most \(w<q\), so its coefficient survives the truncation unchanged.
Multiplication by \(A^{n+s-1}\) scales slot \(j\) by
\(G_0^{(n+s-1)p^j}\). Removing that factor costs \((n+s-1)w\).

For each constant unit \(V\) take an \(n\)-th root of its base
in the algebraic closure, then lift it by the same correction
in the nilpotent zero-base ideal. Replacing \(G\) by
\(G V^{1/n}\) proves the estimate for this \(V\).
Units are Zariski dense, so the estimate holds with \(V\)
indeterminate. Finally, with \(V=1\) substitute the components
of \(C^{-1}U\) for the increment and the shift of \(Y\).
There is no \(G\) in these components. Only increment weights
at most \(w\) contribute, and \(n+s-1\le ns\).
\end{proof}

\subsection{The specialization}
For \(z=(z_0,z_1)\in \W_s(K)^2\) with \(z_{10}\ne0\)
write \(a=z_{00}/z_{10}\). Here \(z_{ij}\) is slot \(j\) of
\(z_i\). A pair is admissible for a chart \(C\) if
\[
                 (C_{01})_0-a(C_{11})_0\ne0.
\]
The subscript on a matrix entry denotes its base slot.

\begin{theorem}[Prescribed target]\label{thm:one-target}
Let \(T\ge3\) be an integer. For all sufficiently large primes
\(p\), depending only on \(s,T\), the following assertion holds.
Take any finite collection of charts and any set
\(\mathcal A\subseteq\{1,\ldots,p-1\}\). Suppose a nonzero
homogeneous \(F\) of weight \(D_-=(T-2)\Pi\) satisfies
\[
 o_C(F)\ge u_C D_-,\qquad v_{C,n}(F)\ge b_{C,n} D_-
 \quad(C\text{ in the collection},\ n\in\mathcal A)
\]
for real numbers \(u_C\le1/2\), \(b_{C,n}\le n/2\).
For every pair \(z\) admissible for all charts there is a
polynomial \(f\) of weight at most \(D=T\Pi\), with \(f(z)\ne0\),
such that
\[
       o_C(f)\ge u_CD-6\Pi,\qquad
       v_{C,n}(f)\ge b_{C,n}D-6ns\Pi
       \quad(n\in\mathcal A).
\]
The polynomial can depend on the target. The conclusion makes
no assertion about exponents outside \(\mathcal A\).
\end{theorem}
\begin{proof}
For \(d,L\ge0\) write \(\mathcal V(d,L)\) for the space of
homogeneous forms of weight \(d\) satisfying all lower bounds
\(u_Cd-L\) and \(b_{C,n}d-nsL\), respectively.
In what follows degree in the coordinate ring means weighted degree.
We will also apply these order inequalities to polynomials of
degree at most \(d\) without requiring homogeneity.

\smallskip
\noindent\emph{Step 1. A nonzero base polynomial.}
Use \namedref{Lemma}{lem:generic-span} with \(U_0=T-2\) and
\(S=T-1\), taking exactly the generators
\[
             y^{|\alpha|_p}Z_{ij}^{p^{s-1-j}}
                         \partial^{[\alpha]}F .
\]
Each is homogeneous of weight \((T-1)\Pi\), by joint homogeneity
of Witt addition. Raising the reference degree from \(D_-\) to
\(D\) costs at most \(\Pi\) and \(n\Pi\) in the two orders.
Differentiation costs at most \(\Pi\) and \(ns\Pi\)
by \namedref{Lemma}{lem:active-loss}. Multiplication introduces no
negative orders. Thus each generator satisfies the inequalities
for \(d=D,L=2\Pi\).

Put \(N=p^r\), with \(r\) from the span lemma.
In each product use the inequalities for the first \(N\) factors
and nonnegativity for all others. This gives the bounds for
\(d=ND,L=2N\Pi\), even if some thresholds are negative.
The product has weight \(d'=l(T-1)\Pi\le ND\).
Multiplying by \(y^{ND-d'}\) therefore puts the product in
\(V_*=\mathcal V(ND,2N\Pi)\). The same product multiplied by
\(y^{ND}\) belongs to \(BV_*\), the \(B\)-module generated by
\(V_*\). Apply this common multiplier to the base polynomial
of the lemma. Explicitly, if \(0\ne h_*=\sum_t c_t P_t\in B\)
with \(c_t\in B\) and products \(P_t\) of weights \(d'_t\), then
\[
  0\ne y^{ND}h_*=\sum_t(c_t y^{d'_t})(y^{ND-d'_t}P_t)\in B\cap BV_*.
\]

\smallskip
\noindent\emph{Step 2. Division at the chosen ratio.}
Set \(L_z=x-ay\). The implication
\[
                      L_z h\in V_*\quad\Longrightarrow\quad yh\in V_*
\]
holds. Indeed homogeneity is preserved because \(L_z,y\) both
have weight one. In a chart the first factor becomes
\(cX_0+dY_0\), with \(d\ne0\) by admissibility. It has
first order zero and still has order zero in \(G_0\) after
\(X=G^n\), since \(n\ge1\). Division therefore costs no order.

Assume that every element of \(V_*\) vanishes at \(z\). Both
\(B\) and \(BV_*\) are graded. Choose a nonzero homogeneous
\(h\in B\cap BV_*\) with minimal degree in \(x\).
It vanishes at \(z\), hence is divisible by \(L_z\) because
\(z_{10}\ne0\) and \(h\) is a homogeneous binary form.
Writing its degree as \(ND+m\), we have \(m\ge0\) and
\[
               h=\sum_{j=0}^m L_z^j y^{m-j}v_j,\qquad v_j\in V_*.
\]
Indeed, take only coefficients of base degree \(m\) in a
representation over \(B\), and expand those in \(L_z,y\).
Reduction modulo \(L_z\) gives \(L_z\mid v_0\), as the quotient
ring is a domain and \(y\) remains nonzero. The above implication
gives \(yv_0/L_z\in V_*\). Consequently
\[
  \frac{yh}{L_z}=y^m\frac{yv_0}{L_z}
                +\sum_{j=1}^m L_z^{j-1}y^{m-j+1}v_j\in B\cap BV_* .
\] This is nonzero with strictly smaller
degree in \(x\), a contradiction. Thus some \(h\in V_*\) has
\(h(z)\ne0\).

\smallskip
\noindent\emph{Step 3. Removing the power of Frobenius.}
Suppose \(h\) has degree at most \(pd\), satisfies the inequalities
at \((pd,L)\), and is nonzero at \(z\). Perfection gives the
unique decomposition
\[
             h(Z)=\sum_{0\le I_{ij}<p} Z^I h_I(Z)^p .
\]
Each \(h_I\) has degree at most \(d\) by disjointness of the
monomial supports, and some \(h_I(z)\ne0\).
We claim that each \(h_I^p\) is an \(R\)-linear combination
of \(\partial^{[\alpha]}h\) with all \(\alpha_{ij}<p\).
Indeed, in \(R[U]/(U_{ij}^p:i,j)\), write \(A_{ij}\)
for the coordinate of \(Z+U\). The difference \(A_{ij}-Z_{ij}\) belongs
to the ideal generated by all \(U_{ij}\), whose elements have
zero \(p\)-th power. Thus \(A_{ij}^p=Z_{ij}^p\)
and
\[
     \sum_{\alpha_{ij}<p}\partial^{[\alpha]}h\,U^\alpha
           =\sum_{I_{ij}<p}A^I h_I(Z)^p .
\]
The \(A^I\) form an \(R\)-basis. To see this, the map from
\(R[V_{ij}]/(V_{ij}^p-Z_{ij}^p:i,j)\) sending \(V\) to
\(Z+U\) is invertible by Witt subtraction \(U=V-Z\).
This inverse respects the relations by taking \(p\)-th
powers in coordinates. Inverting the basis change proves the claim.

All derivatives used have weight at most
\(2(p-1)\sum_{j=0}^{s-1}p^j=2(p^s-1)<2p\Pi\).
\namedref{Lemma}{lem:active-loss} gives the lower bounds on each
derivative. Multiplication by a polynomial can only raise the two
orders, and summing preserves the common lower bounds. This gives
the order inequalities at \((pd,L+2p\Pi)\)
for \(h_I^p\). Both orders multiply by \(p\) under the
\(p\)-th power. The selected \(h_I\) therefore satisfies
them at \((d,L/p+2\Pi)\).
Repeat \(r\) times starting with \((ND,2N\Pi)\).
After \(j\) steps the reference degree is \(p^{r-j}D\).
The loss satisfies \(L_0=2N\Pi\) and \(L_{j+1}=L_j/p+2\Pi\).
Substitution gives \(L_j=2p^{r-j}\Pi+2\Pi\sum_{a=0}^{j-1}p^{-a}\).
The final loss is at most
\[
             2\Pi+2\Pi\sum_{j=0}^{r-1}p^{-j}\le6\Pi .
\]
Nonvanishing has been preserved throughout.
\end{proof}

\begin{corollary}[Numerical margin]\label{cor:active-jet}
Let \(s\ge2048\), \(s\varepsilon\ge1\),
\(0<\varepsilon\le1/22\), \(T\ge s^6+2\).
In \namedref{Theorem}{thm:one-target} take
\[
 u_C=1/2-0.992\varepsilon,\qquad
 b_{C,n}=(n-1)/2-1.242n\varepsilon .
\]
Then \(o_C(f)\ge(1/2-\varepsilon)D\), and for
\(\rho=\min\{s^{-3},\varepsilon/(2\cdot10^6s)\}\),
\(n\in\mathcal A\), \(|\alpha|_p\le\rho D\),
\[
 v_{G_0}\big([\Delta^\alpha]f_C(G^n V+\Delta,Y)\big)
       \ge \big((n-1)/2-1.242001n\varepsilon\big)D.
\]
\end{corollary}
\begin{proof}
For the first assertion, \(6/T\le6/s^6<0.008\varepsilon\).
For the second, use \namedref{Lemma}{lem:active-loss} and
\(n+s-1\le ns\). The additional loss divided by
\(n\varepsilon D\) is at most
\[
       \frac{6s}{\varepsilon T}+\frac{s\rho}{\varepsilon}
       \le \frac{6}{s^4}+\frac{1}{2\cdot10^6}<10^{-6}.
\]
In particular \(\rho=s^{-3}\) if \(\varepsilon s^2\ge2\cdot10^6\).
\end{proof}

\begin{proof}[Proof of \namedref{Theorem}{thm:bridge} and the prescribed-point assertion]
The reduced rows of the three coordinate systems are
\((1,0),(0,1),(1,1)\). They are pairwise independent in every
characteristic. Use \namedref{Theorem}{col:thm} with \(\beta=1.85\)
for part (1) and \namedref{Theorem}{th:quad-tight} at zero increment
and multiplier one for part (2). The power \(1\) has negative
threshold. For part (3), the three systems give isomorphic tests
on the same vector space by the energy lemma of
\cite[Lemma~2.2, p.~11]{OpenAI}. Apply Theorems~\ref{th:rank-explicit}
and~\ref{th:sr-main}.

For the last assertion take \(p\) larger than every selected power
and large enough in \namedref{Lemma}{lem:generic-span} for \(U_0=T-2\).
In case (1), the function \(s/(\log s+1.85)\) is increasing
here since its derivative has numerator \(\log s+0.85>0\). Thus
\[
 s\varepsilon\ge\frac{0.40225s}{\log s+1.85}
       \ge\frac{0.40225\cdot2048}{\log2048+1.85}>80.
\]
In case (2) we have \(s\varepsilon\ge\sqrt{0.0238s}>1\).
Use the forms just obtained at \(D_-=(T-2)\Pi\).
The three matrices \(C\) expressing the old coordinates in the new
ones have second columns \((0,1),(1,0),(-1,1)\), respectively.
Admissibility in \namedref{Theorem}{thm:one-target} is precisely
\(X_0Y_0(X_0+Y_0)\ne0\). That theorem and the numerical margin
give the stated bounds.
\end{proof}

\section{Integral probes for the height argument}
\subsection{Integral probes with a variable set of powers}
\label{sec:r4gain}
We give the integer estimates needed for the transfer. The construction
is due to OpenAI \cite[Section~4]{OpenAI}. More precisely, we follow the
\href{https://github.com/openai/math/tree/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC}{Lean sources for the \(abc\) argument},
of \cite{OAICode} in the directories \texttt{Rational} and \texttt{Effective/Rational}.
We specify the changes because the original parameter records include
\(40\le\varepsilon\log s\) and the choice
\(E=\lceil3/\varepsilon\rceil\). The estimates here allow any
\(1\le E\le s^2\). They keep the logarithmic cost of the smaller
summand and the actual cost of the grouped factors until the final
comparison.

In the integral construction \(K\) will denote a degree bound,
\(B\) the integer digit base, and \(Z\) a tuple of ordinary variables.
The Witt coordinate ring of the preceding section is used again
only after these polynomials have been specified.

Let \(a_0+a_1=a_2\) be a sum of positive integers with
\(\gcd(a_0,a_1)=1\) and \(a_0\le a_1\). Put
\(u_i=\log a_i\) and \(H=u_2\). Assume that \(s,k,T,E\) are positive
integers and that
\[
\begin{gathered}
 s\ge10^{10},\quad 0<\varepsilon\le1/22,\quad
 \varepsilon s\ge10^6,\quad k\ge s^{10},\\
 H\ge k^3,\quad T\ge k^2,\quad 1\le E\le s^2,\quad
 1.242001\le\lambda_0\le2 .
\end{gathered}
\]
Choose \(\mathcal A\subseteq\{1,\ldots,E\}\) containing \(1\).
For \(i=0,1,2\) let \(g_{i,n}\) be positive integers satisfying
\[
 a_i=\prod_{n=1}^E g_{i,n}^{\,n},\qquad
 g_{i,n}=1\quad(n\notin\mathcal A).
\]
Define the grouped cost, the Taylor order and the quotas by
\[
 \begin{aligned}
 W_*&=\sum_{i=0}^2\sum_{n=1}^E\log g_{i,n},
 &\rho&=s^{-3},\qquad J=\lfloor\rho T\rfloor,\\
 q_n&=\max\{0,\lfloor T((n-1)/2-\lambda_0\varepsilon n)\rfloor\},
 &q'_n&=\max\{0,q_n-2J\}.
 \end{aligned}
\]
The quota on an inactive factor has no effect, as its polynomial is
the constant \(1\) and its degree budget is zero. Thus one can
equivalently use zero quotas there.

\subsubsection*{Encoding by digits}
Set \(w=H/k\) and \(B=\lceil\exp(w)\rceil\). For \(n\in\mathcal A\)
use \(d_{i,n}=1+\lfloor(\log g_{i,n})/w\rfloor\) digits. Then
\[
 1\le d_{i,n}\le k+1,\qquad
 d_{i,n}w\le \log g_{i,n}+w,\qquad
 g_{i,n}<\exp(d_{i,n}w)\le B^{d_{i,n}} .
\]
Indeed \(0\le\log g_{i,n}\le H=kw\), and the strict inequality
uses \(\lfloor x\rfloor+1>x\). With one common variable \(Z_*\)
and separate digit variables \(Z_{i,n,j}\), put
\[
 G_{i,n}(Z)=\sum_{j=0}^{d_{i,n}-1} Z_{i,n,j} Z_*^j .
\]
For \(n\notin\mathcal A\) set \(G_{i,n}=1\) and \(d_{i,n}=0\).
In particular the factor at \(n=1\) always has a digit variable,
even when its value is one. This will allow us to correct the sum
after changing a label.

Let \(m\) be the total number of variables. The integer point \(z\)
with base coordinate \(B\) and the base-\(B\) digits of the \(g_{i,n}\)
in the remaining coordinates satisfies
\[
 G_{i,n}(z)=g_{i,n},\qquad
 \|z\|_\infty\le \exp(w)+1\le\exp(2H/k).
\]
The last bound follows from \(w\ge k^2\ge1\).
For the polynomial entries and their degree bounds put
\[
 A_i(Z)=\prod_nG_{i,n}(Z)^n,\qquad
 K_i=\sum_n n d_{i,n},\qquad K=\max_i K_i .
\]
An integer point \(y\) is called a label if all \(A_i(y)\) are
nonzero and \(A_0(y)+A_1(y)=A_2(y)\). In particular \(z\) is a
label. Since \(\sum_{n=1}^E n\le E^2\le s^4\),
\begin{equation}\label{eq:r4digit}
 K_iw\le u_i+s^4w,\qquad K\le k+s^4,\qquad
 K+3\le k^2,\qquad 1\le m\le1+3s^2(k+1)\le k^2 .
\end{equation}
For the first inequality multiply the digit inequalities by \(n\)
and sum. For the others use \(u_i\le H\), \(s^4\le k\),
\(k\ge 10\) and \(7s^2\le k\). This replaces the estimate
\(\sum_n n\le s^2\) in \texttt{ProbesCodes} and \texttt{ProbesArch}.
The argument uses no upper bound for \(W_*\) until the saving
estimate.

\subsubsection*{The matrices}
Write
\[
\begin{aligned}
 \mu_0&=(1/2+\varepsilon)K+(1/2-\varepsilon)K_0,
 &\mu_1&=\mu_2=K,\\
 B_i(Z)&=\prod_n G_{i,n}(Z)^{q'_n},
 &b_i&=\sum_n q'_n d_{i,n},\\
 L_i&=\lceil\mu_iT-b_i\rceil+T .
\end{aligned}
\]
In these formulas \(B\) is the integer digit base and \(B_i\) is
a polynomial. Since \(0\le q'_n\le nT\) and \(K_i\le\mu_i\le K\),
\[
 b_i\le K_iT\le\mu_iT,\qquad
 T\le L_i,\qquad b_i+L_i\le(\mu_i+2)T .
\]
The last inequality pays one for the ceiling and uses \(T\ge1\).
For a multi-index \(\alpha\in\mathbb Z_{\ge0}^m\) set
\(|\alpha|=\sum_j\alpha_j\). Rows are indexed by
\((h,\alpha)\), \(0\le h\le2,\ |\alpha|\le L_h\).
Columns are indexed by \(\beta\) with \(|\beta|\le J\). For any
integer label \(y\) define three integer matrices by
\[
 S_i(y)_{(h,\alpha),\beta}
  =\mathbf 1_{h=i}\,[U^\beta]\big(B_i(y+U)(y+U)^\alpha\big).
\]
Here \(U\) is a tuple of \(m\) independent variables and addition
is ordinary coordinatewise addition. Write \(N_r,N_c\) for the
row and column counts and \(\|S\|_{\max}\) for the largest
absolute value of an entry.

\begin{proposition}[Saving at the original label]\label{prop:r4gain}
The row supports of the three matrices are disjoint. Their sizes
and dimensions satisfy
\[
 \|S_i(z)\|_{\max}\le\exp(3TH),\qquad
 N_r,N_c\le T^{k^5},\qquad
 \log N_r\le k^5+\log N_c .
\]
Suppose in addition that
\begin{equation}\label{eq:r4grouped}
                 W_*\le(1-(6\lambda_0+0.001)\varepsilon)H .
\end{equation}
There are pairwise coprime positive integers \(D_i\) dividing every
entry of the corresponding \(S_i(z)\) and satisfying
\[
       \|S_0(z)\|_{\max}\le
       \exp\left(\sum_{i=0}^2\log D_i-TH/s\right).
\]
\end{proposition}

\begin{proof}
\emph{Coefficient estimates.}
The disjointness follows from the indicator in the definition.
Write \(\|P\|_1\) for the sum of the absolute values of the
coefficients of a polynomial. This norm is submultiplicative by
the coefficient convolution formula. Thus
\(\|G_{i,n}\|_1\le\exp(d_{i,n})\), also for the constant \(1\),
and \(\|B_i\|_1\le\exp(b_i)\).
Suppose \(\|y\|_\infty\le\exp(v)+1\) with \(v\ge0\).
Each translated variable has coefficient norm at most
\(\exp(v)+2\le\exp(v+2)\). Expanding the untranslated polynomial
monomial by monomial bounds each entry in its translation by
\[
 \exp\big(b_i+(v+2)(b_i+L_i)\big)
 \le \exp\big((v+3)(\mu_i+2)T\big).
\]
With \(v=w\), \(\mu_i+2\le k+s^4+2\le2k\) and
\(w+3\le3w/2\), this gives the stated general bound.
For the first block retain the separate term \(u_0\).
Equation~\eqref{eq:r4digit} yields
\[
 \mu_0w\le (H+u_0)/2+\varepsilon(H-u_0)+s^4w .
\]
Consequently \(\|S_0(z)\|_{\max}\le\exp(TC_{\rm arch})\), where
\[
 C_{\rm arch}=(H+u_0)/2+\varepsilon(H-u_0)
                    +(s^4+2)H/k+3(K+2).
\]

\emph{Divisibility.}
Put \(r_n=\max(0,q'_n-J)\) and \(D_i=\prod_n g_{i,n}^{r_n}\).
In a coefficient of total degree at most \(J\), at most \(J\)
of the \(q'_n\) copies of \(G_{i,n}(z+U)\) can contribute
positive degree. All other copies contribute the integer
\(g_{i,n}\). Hence \(D_i\) divides each summand in the expansion.
Also \(r_n\le nT\), so \(D_i\mid a_i^T\). The three \(a_i\)
are pairwise coprime by the sum relation and the hypothesis on
\(a_0,a_1\). This proves the required coprimality.

For each active \(n\), the floor and the two subtractions give
\[
 r_n\ge T((n-1)/2-\lambda_0\varepsilon n)-1-3J .
\]
Multiply by \(\log g_{i,n}\) and sum over \(i,n\).
Inactive logarithms vanish. With \(U_0=u_0+u_1+H\) we have
\[
 \sum_{i,n}n\log g_{i,n}=\sum_i\log\prod_n g_{i,n}^n=U_0,\qquad
 \sum_{i,n}(n-1)\log g_{i,n}=U_0-W_* .
\]
In particular
\[
 T^{-1}\sum_i\log D_i
 \ge (U_0-W_*)/2-\lambda_0\varepsilon U_0
                         -(T^{-1}+3\rho)W_* .
\]
Since \(u_1\ge H-\log 2\), \(U_0\le u_0+2H\) and
\(0\le W_*\le H\) under \eqref{eq:r4grouped}, subtraction gives
\[
 T^{-1}\sum_i\log D_i-C_{\rm arch}
 \ge (H-W_*)/2-
   \varepsilon\big((1+2\lambda_0)H+(\lambda_0-1)u_0\big)-H\mathcal E ,
\]
where
\[
 \mathcal E=
 \frac{\log 2}{2H}+\frac1T+\frac3{s^3}
 +\frac{s^4+2}{k}+\frac{3(K+2)}{H}.
\]
The coefficient of \(u_0\) inside the parentheses is nonnegative.
Thus the parentheses are at most \(3\lambda_0H\).
This is where retaining the dependence on the smaller summand
removes an additional loss. Using \(K+2\le2k\), \(H\ge k^3\),
\(T\ge k^2\) and \(k\ge s^{10}\) gives
\[
 \mathcal E\le k^{-3}+7k^{-2}+3s^{-3}+2s^{-6}\le4s^{-3}.
\]
In particular \(\mathcal E+1/s\le2/s\le2\cdot10^{-6}\varepsilon\).
Equation~\eqref{eq:r4grouped} leaves
\(0.0005\varepsilon H\) before these errors. This proves the
saving.

\emph{Dimensions.}
Counting multi-indices by adjoining a slack variable gives
\[
 N_c=\binom{J+m}{m},\qquad N_r=\sum_i\binom{L_i+m}{m}.
\]
We have \(L_i+1\le(K+3)T\le k^2T\) and
\(T\le s^3(J+1)\le k(J+1)\). Therefore
\(L_i+j\le k^3(J+1)+(j-1)\le k^3(J+j)\) for every \(j\ge1\). Multiplying for
\(1\le j\le m\) gives \(N_r\le3k^{3m}N_c\le k^{1+3m}N_c\).
Furthermore \(N_c\le(J+1)^m\le T^{2m}\) since \(J\le T\)
and \(T\ge2\). As \(k\le T,\ m\le k^2\) and \(k\ge10\),
both dimensions are at most \(T^{1+5m}\le T^{k^5}\).
Finally \((1+3m)\log k\le(1+3k^2)k\le k^5\), proving the
aspect bound.
\end{proof}

\begin{lemma}[Congruent replacement labels]\label{lem:r4replace}
Retain the parameters above and put \(X=H^{1/1000}\). Assume
\(X\ge\exp(k^{10})\) and \(T\le H^5\). Then
\(\log N_r,\log N_c\le X^5\).
For every prime \(\ell\) in \([H^{50},H^{100}]\) there is a label
\(y_\ell\) satisfying, for every \(i\),
\[
\begin{aligned}
 y_\ell&\equiv z\pmod{\ell^s},&
 \|y_\ell\|_\infty&\le\exp(X^5),\\
 S_i(y_\ell)&\equiv S_i(z)\pmod{\ell^s},&
 \|S_i(y_\ell)\|_{\max}&\le\exp(3TX^{995}).
\end{aligned}
\]
All congruences are entrywise.
\end{lemma}
\begin{proof}
Since \(10000\log k\le k^{10}\), we have \(k^{10000}\le X\), \(X\ge10^{10}\) and
\(\log H=1000\log X\le X\). For the last inequality use
\(\log X=2\log\sqrt X\le2\sqrt X\) and \(\sqrt X\ge2000\).
The dimension bounds already proved yield
\(k^5\log T\le5k^5\log H\le5X^2\le X^5\).

Set \(M=\ell^s\), \(V=X^4\). Since \(s\le k\le X\),
\(\log M\le100s\log H\le100X^2\le V-1\).
Lift each coordinate of \(z\bmod M\) to an integer in \([1,M]\),
obtaining \(y'\). Every \(A_i'=A_i(y')\) is positive, since each
active digit polynomial has positive terms at \(y'\), and every
other factor is \(1\). Also
\[
 A_i'\equiv a_i\pmod M,\qquad
 A_i'\le\exp(K_i)M^{K_i}\le\exp(k^2 V).
\]
The second estimate follows from the coefficient norm bound on
each factor and its degree. Choose \(v_0,v_1\in[1,M]\) representing
B\'ezout coefficients for the coprime pair \(a_0,a_1\) modulo \(M\).
Put \(v_2=0\) and
\[
 U'=v_0 A_0'+v_1 A_1',\qquad
 \Delta'=A_0'+A_1'-A_2',\qquad t_i=U'-v_i\Delta'.
\]
Then \(t_i\equiv1\pmod M\), hence \(t_i\ne0\), and
\[
 t_0 A_0'+t_1 A_1'-t_2 A_2'=U'\Delta'-\Delta'U'=0.
\]
The bounds \(|U'|\le2M\exp(k^2V)\) and
\(|\Delta'|\le3\exp(k^2V)\) imply
\(|t_i|\le|U'|+M|\Delta'|\le5M\exp(k^2V)\). Multiply just the digits of
\(G_{i,1}\) by \(t_i\), for each \(i\), leaving the common base
unchanged. The resulting \(y_\ell\) is congruent to \(z\) and
satisfies \(A_i(y_\ell)=t_i A_i'\), since that factor is linear
in its digits and occurs to the first power. Thus it is a label.
Its largest coordinate in absolute value is bounded by
\[
 5M^2\exp(k^2V)\le\exp((k^2+6)V)
 \le\exp(k^3 V)\le\exp(X^5).
\]
Each matrix entry is an integer polynomial in the label coordinates,
so the congruence persists. Apply the translation estimate in
\namedref{Proposition}{prop:r4gain} with \(v=X^5\). Since
\(\mu_i+2\le k^2\le X\), the exponent is at most
\(3X^6T\le3TX^{995}\), as claimed.
\end{proof}

\paragraph{Range of the estimates independent of the saving.}
The size and dimension estimates of \namedref{Proposition}{prop:r4gain}
and the replacement argument in \namedref{Lemma}{lem:r4replace} apply
already for
\[
 s\ge2048,\quad k\ge s^{10},\quad H\ge k^3,\quad T\ge k^2,\quad
 1\le E\le s^2,\qquad s^{-3}\le\rho\le1 .
\]
Keep the extra hypotheses on \(X,T\) in the replacement lemma.
One may take block-dependent quotas \(0\le q'_{i,n}\le nT\)
and \(K_i\le\mu_i\le K\). Indeed, \eqref{eq:r4digit} needs only
\(s^4+2\le k,\ 7s^2\le k\) and \(k\ge10\). The coefficient
argument uses \(b_i\le K_iT\) and \(w\ge k^2\). The dimension
argument uses \(J\le T\) and \(T\le s^3(J+1)\). The replacement
uses the digit bounds, the free exponent-one factor, and the
size assumptions on \(X,T\). The same divisibility argument gives
\[
 D_i=\prod_n g_{i,n}^{\,\max(0,q'_{i,n}-J)}\mid a_i^T .
\]
The saving requires a separate comparison for each choice of quotas.

\section{Transfer to an effective bound with restricted multiplicities}
\label{sec:r4transfer}

We use the notation of \namedref{Section}{sec:r4gain}, including the digit
polynomials \(G_{i,n}\), degree bounds \(d_{i,n}\), quotas \(q_n,q'_n\)
and probe matrices \(S_i(y)\). In particular \(K\) now denotes the
integer degree budget. All coordinate rings in the local construction
below are over \(\mathbb F_p\). We use OpenAI's generic span theorem
and its effective one-target obstruction as external mathematical
inputs. The intermediate argument is given explicitly for the new
quotas and the restricted set. We have not compiled a Lean proof of
the modified assertions.

\begin{theorem}[Height bound for a specified factorization]
\label{thm:active-height}
Let \(a_0+a_1=a_2\) be a positive integral sum,
\(a_0\le a_1\), \(\gcd(a_0,a_1)=1\), and set \(H=\log a_2\).
Let \(s,E\) be integers and \(\varepsilon,\lambda_0\) real numbers
satisfying
\[
 \begin{gathered}
 s\ge10^{10},\quad 1\le E\le s^2,\qquad 1\in\mathcal A
       \subseteq\{1,\ldots,E\},\\
 0<\varepsilon\le1/22,\quad \varepsilon s\ge10^6,\quad
                         1.242001\le\lambda_0\le2 .
 \end{gathered}
\]
Suppose there are positive integers \(g_{i,n}\) with
\[
   a_i=\prod_{n\in\mathcal A}g_{i,n}^{\,n},
   \qquad W_*=\sum_{i=0}^2\sum_{n\in\mathcal A}\log g_{i,n}
       \le\big(1-(6\lambda_0+0.001)\varepsilon\big)H.
\]
No coprimality is required between factors of the same entry.
Use the three charts mapping \((X,Y)\), respectively, to
\[
 C_0(X,Y)=(X,Y),\qquad C_1(X,Y)=(Y,X),\qquad
 C_2(X,Y)=(X-Y,Y).
\]
Assume the following local condition. For each integer \(U\ge s^6\)
and all sufficiently large primes \(p\) there is a nonzero homogeneous
form \(F\) over \(\mathbb F_p\) of weight \(D_0=Up^{s-1}\) satisfying,
in each of these charts,
\begin{equation}\label{eq:r4local}
 \begin{aligned}
 o_{C_i}(F)&\ge(1/2-0.992\varepsilon)D_0,\\
 v_{C_i,n}(F)&\ge\big((n-1)/2-1.242n\varepsilon\big)D_0
                                    &&(n\in\mathcal A).
 \end{aligned}
\end{equation}
Then
\[
 H<\exp\!\big(1000\cdot 2^{20000s^{300}}\big),
 \qquad a_2<2^{\,2^{\,2^{20001s^{300}}}}.
\]
\end{theorem}

We first construct the certificate required by the obstruction.
This also specifies the local input in the theorem. In particular it
is enough to find a form at each weight in \eqref{eq:r4local}
without prescribing its value.

\subsection{From local forms to certificates}
Let \(k,T\) be as in \namedref{Section}{sec:r4gain}, so in particular
\(T\ge k^2\ge s^6+2\). For a finite family of integer labels
\(y\), view each as an \(m\)-tuple of Witt vectors
\(\widehat y\) by applying the ring map
\(\mathbb Z\to \W_s(\mathbb F_p)\) coordinatewise.
Write
\[
 \Pi=p^{s-1},\qquad D=T\Pi,\qquad d=\rho D,\qquad
 \rho=s^{-3},\qquad J=\lfloor\rho T\rfloor .
\]
For Witt coordinate polynomials \(P,Q\) write \(P\equiv_y Q\)
when the expansion of \(P-Q\) at \(\widehat y\) under Witt
addition has zero coefficients through increment weight \(d\),
inclusively. This is a congruence since the discarded monomials
span an ideal in the increment variables. For matrices it is
understood entrywise. A bar on an ordinary integer polynomial,
matrix or vector denotes reduction modulo \(p\).

\begin{proposition}[Certificates at all labels]\label{prop:r4cert}
Assume \eqref{eq:r4local}. For every fixed finite family of labels,
every sufficiently large prime \(p\) and every chosen label
\(y_*\) in the family there is an \(N_c\times N_r\) matrix
\(\mathcal P\) of Witt coordinate polynomials of weight at most
\(s^2D\), on \(m\) independent Witt vectors, such that
\begin{align*}
 \mathcal P\,\overline{S_0(y)}
    &\equiv_y \mathcal P\,\overline{S_i(y)}
                        &&\text{for each label \(y\) and \(i=0,1,2\)},\\
 \mathcal P\,\overline{S_0(y_*)}
    &\equiv_{y_*} I_{N_c}.
\end{align*}
\end{proposition}
\begin{proof}
We follow the residual construction of OpenAI \cite{OAICode} in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Rational/Agreement.lean}{\nolinkurl{Rational/Agreement.lean}}, \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Rational/ResidualBounds.lean}{\nolinkurl{Rational/ResidualBounds.lean}}
and \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Residual/Extract.lean}{\nolinkurl{Residual/Extract.lean}}, and the separation of variables
in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Split/Encode.lean}{\nolinkurl{Split/Encode.lean}}, \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Split/Pairing.lean}{\nolinkurl{Split/Pairing.lean}} and
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Rational/Split.lean}{\nolinkurl{Rational/Split.lean}}. We give the steps because the source
definition of \texttt{quota} in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Rational/Form.lean#L35}{\nolinkurl{Rational/Form.lean}}, lines 35--38, has
coefficient \(2\), and the unmodified final line theorem in the
source uses all powers below \(p\).

\smallskip
\noindent\emph{Step 1. Common polynomial at the prescribed label.}
Take \(p>E\), large enough for \eqref{eq:r4local} at \(U=T-2\),
for \namedref{Theorem}{thm:one-target}, and not dividing any of the
finitely many nonzero integers \(A_i(y)\). Write \(\mathcal Z\)
for the \(m\) independent Witt vectors. For an integer polynomial
\(P\) in the digit variables, \(P^W(\mathcal Z)\) denotes evaluation
by Witt ring operations, with integer coefficients mapped into
the Witt ring. Its base slot is \(\overline P(\mathcal Z_0)\),
where \(\mathcal Z_0\) denotes the tuple of base slots.
The chosen pair consists of the Witt images of
\(A_0(y_*),A_1(y_*)\). Its base ratio \(a\) exists, is nonzero,
and differs from \(-1\) because the sum is \(A_2(y_*)\).
The three admissibility tests give \(-a,1,-1-a\), respectively.
\namedref{Theorem}{thm:one-target} and \namedref{Corollary}{cor:active-jet}
give \(f\) of degree at most \(D\), nonzero at this pair, with
the required orders and jets. Indeed
\(\varepsilon s^2\ge2\cdot10^6\), so the jet radius there is
exactly \(d\). Set
\[
                \Phi(\mathcal Z)=f(A_0^W(\mathcal Z),
                                       A_1^W(\mathcal Z)).
\]
Compatibility with evaluation gives \(\Phi(\widehat y_*)\ne0\).

\smallskip
\noindent\emph{Step 2. Extraction for active powers only.}
For each \(i\) write \(f_i=f_{C_i}\). With independent Witt
vectors \(U_n\) for \(n\in\mathcal A\), and \(\Delta,Y\), expand
\[
                 f_i\left(\prod_{n\in\mathcal A} U_n^n+\Delta,Y\right).
\]
Keep exactly the terms of increment weight at most \(d\) in
\(\Delta\). For any fixed \(n\in\mathcal A\), apply
\namedref{Corollary}{cor:active-jet} with \(G=U_n\) and
\(V=\prod_{j\in\mathcal A,\ j\ne n}U_j^j\). If \(q_n>0\), then
\[
 \Pi q_n\le D\big((n-1)/2-\lambda_0\varepsilon n\big)
        \le D\big((n-1)/2-1.242001\varepsilon n\big).
\]
If \(q_n=0\), divisibility is automatic. The retained terms
are therefore divisible by \(U_{n,0}^{\Pi q_n}\). These are
powers of distinct coordinate variables, hence their product
divides every retained monomial. Divide it out before substituting
any digit polynomials. No variable for an inactive index has
been introduced.

Put \(j(0)=1,\ j(1)=0,\ j(2)=1\) and
\(\mathfrak d_0=\mathfrak d_1=0,\ \mathfrak d_2=A_0+A_1-A_2\), the last
being an ordinary integer polynomial. In the quotient substitute
\[
      U_n=G_{i,n}^W(\mathcal Z),\qquad
      \Delta=\mathfrak d_i^W(\mathcal Z),\qquad
      Y=A_{j(i)}^W(\mathcal Z)
\]
and denote the result by \(R_i\). Before truncation the indicated
substitution gives \(\Phi\), since the third chart subtracts
\(A_1^W\) from \(A_2^W+\mathfrak d_2^W\).
Let \(\mathcal U\) denote \(m\) independent Witt increments.
For every label \(y\), each \(\mathfrak d_i(y)\) vanishes.
Consequently slot \(j\) of \(\mathfrak d_i^W(\widehat y+\mathcal U)\)
has increment order at least \(p^j\). Indeed expand the
integer polynomial about \(y\) first. Each remaining term
has an increment factor, and Witt multiplication is separately
homogeneous in each vector while Witt addition is jointly
homogeneous. Thus terms discarded at increment weight above
\(d\) vanish on every required jet.
With \(P_i=\prod_{n\in\mathcal A}\overline G_{i,n}^{\,q_n}\)
and \(\mathcal U_0'=(\mathcal Z_{j,0}^{\Pi})_{j=1}^m\),
the Frobenius identity over \(\mathbb F_p\) yields
\begin{equation}\label{eq:r4res}
                   \Phi\equiv_y P_i(\mathcal U_0')R_i .
\end{equation}
After substitution an inactive factor would have polynomial
\(1\) and degree budget zero, so it affects neither side.

\smallskip
\noindent\emph{Step 3. Degree and energy of the residual.}
Write \(c_i=\sum_{n\in\mathcal A}q_n d_{i,n}\).
Give slot \(j\) of \(U_n\) cost \(d_{i,n}p^j\), slot \(j\)
of \(Y\) cost \(Kp^j\), and slot \(j\) of \(\Delta\) cost
\(h_ip^j\), with \(h_0=K_0,\ h_1=h_2=K\).
These upper bound the weights after substitution since
\(G_{i,n}, A_{j(i)},\mathfrak d_i\) have ordinary degrees bounded by
the respective rates. The product of powers of the \(U_n\)
has rate \(K_i\le h_i\) by separate homogeneity.
For a monomial of \(f_i\) with first weight \(t\), the resulting
cost is at most
\[
      h_it+K(D-t)
       \le KD-(K-h_i)(1/2-\varepsilon)D=\mu_i D.
\]
The inequality uses the first order in the target theorem.
Dividing by the extracted product lowers the cost by \(\Pi c_i\).
Hence
\[
         \deg_{\rm wt} R_i\le(\mu_i T-c_i)\Pi,\qquad
         \deg_{\rm en} R_i\le(s-1)D .
\]
For the second inequality, energy means the grading with slot
weights \(jp^j\). Every term of \(f_i\) has energy at most
\((s-1)D\). The energy substitution lemma of OpenAI
\cite[Lemma~2.2, p.~11]{OpenAI} applies to the Witt operations both
before and after truncation. The extracted product has energy
zero.

For detail, let \(\mathsf V\) denote Verschiebung, the right
shift with an initial zero, with vectors truncated to length \(s\).
For coordinate elements \(x,y\) in a characteristic-\(p\) algebra,
\[
 X=\sum_{a=0}^{s-1}\mathsf V^a[X_a],\qquad
 (\mathsf V^a[x])(\mathsf V^b[y])
       =\mathsf V^{a+b}[x^{p^b}y^{p^a}],
\]
with zero on the right for \(a+b\ge s\). The first identity
follows by taking ghost components over the torsion-free universal
integer polynomial ring, where the ghost map is injective by
triangularity. The second may be checked over the perfect closure
of \(\mathbb F_p[x,y]\), using
\(\mathsf V^a[x]=p^a[x^{1/p^a}]\) and multiplicativity of
Teichm\"uller representatives. The coordinate inclusion into that
closure is injective and the resulting polynomial identity specializes
to every characteristic-\(p\) algebra. Each displayed product has
energy \(a p^a p^b+b p^b p^a=(a+b)p^{a+b}\) in slot \(a+b\).
A slot-\(j\) addition or negation polynomial uses only slots
\(a\le j\), of total weight \(p^j\). Its energy is thus at most
\(jp^j\). Summing the digit products proves the same bound for
multiplication. Iteration proves it for integer polynomial evaluation
and for charts with constant coefficients. Deletion of terms cannot
raise a monomial bound. This proves the asserted substitution estimate.

Equivalently these estimates use
\texttt{deg\_residual\_cheaper} and \texttt{deg\_residual\_energy}
in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Residual/Budget.lean}{\nolinkurl{Residual/Budget.lean}}, whose index type and extraction
powers are arbitrary.

\smallskip
\noindent\emph{Step 4. Separating ordinary and Witt increments.}
Introduce independent ordinary variables \(V=(V_1,\ldots,V_m)\).
A product jet at \(y\) retains terms of Witt increment weight
at most \(d\) about \(\widehat y\) and ordinary increment degree
at most \(J\) about \(\overline y\), simultaneously.
Precisely, set \(\mathcal Z=\widehat y+\mathcal U\) by Witt addition,
\(V=\overline y+W\) by ordinary addition, and work modulo the ideal
\[
  (\mathcal U^\alpha:|\alpha|_p>d)+(W^\nu:|\nu|>J)
        \ \subseteq\ \mathbb F_p[\mathcal U,W].
\]
We claim
there is a mixed polynomial \(M_i(\mathcal Z,V)\) such that
\[
 \begin{gathered}
 \deg_{\rm wt,\mathcal Z} M_i\le(s+2)D,\qquad
 \deg_V M_i\le\lceil\mu_i T-b_i\rceil,\\
 \overline B_i(V)M_i(\mathcal Z,V)
      \quad\text{and}\quad\Phi(\mathcal Z)
      \quad\text{agree on every product jet.}
 \end{gathered}
\]
To prove this, separate each monomial of \(R_i\) as
\(r(\mathcal Z)(\mathcal U_0')^\gamma\) by dividing each base
exponent by \(\Pi\) with remainder. Then
\[
           |\gamma|\le\mu_i T-c_i,\qquad
           \deg_{\rm wt} r\le(s-1)D+m\Pi.
\]
Indeed positive-slot weight is bounded by energy, and base remainders
are all below \(\Pi\). The corresponding term in
\eqref{eq:r4res} has the form \(r(\mathcal Z)Q(\mathcal U_0')\)
with \(Q(V)=P_i(V)V^\gamma\). Use the polynomial identity
\[
 Q(\mathcal U_0')=\sum_\nu
     [W^\nu]Q(V+W)\,(\mathcal U_0'-V)^\nu ,
\]
where \([W^\nu]\) applies only to \(Q(V+W)\). In a product jet
each displacement coordinate becomes a Witt base increment to
power \(\Pi\) minus an ordinary increment. This follows from
\(\overline y_j^\Pi=\overline y_j\). A term with \(|\nu|>2J\)
vanishes, since more than \(J\) of the chosen factors are then
ordinary or more than \(J\) are Witt, and \(d<\Pi(J+1)\).

For \(|\nu|\le2J\), in each summand of the coefficient
\([W^\nu]Q(V+W)\) at most \(|\nu|\) copies of any given
\(\overline G_{i,n}\) contribute positive degree in \(W\).
Hence that coefficient is divisible by \(\overline B_i(V)\).
Moreover, after removing the \(q'_n\) untouched copies for each
\(n\), the quotient has ordinary degree at most
\(c_i-b_i+|\gamma|-|\nu|\). This follows term by term from
the original budgets, since choosing degree \(j\) in the increment
of a factor of degree at most \(b\) leaves degree at most \(b-j\)
in \(V\). The displacement restores at most \(|\nu|\) ordinary
degrees. The resulting degree is bounded by \(\mu_iT-b_i\).
Its Witt weight is at most
\[
             (s-1)D+m\Pi+2J\Pi\le(s+2)D
\]
because \(m,J\le T\). In particular the required polynomial is
\[
 M_i(\mathcal Z,V)=\sum_{(r,\gamma)}r(\mathcal Z)
    \sum_{|\nu|\le2J}
      \frac{[W^\nu]\big(P_i(V+W)(V+W)^\gamma\big)}{\overline B_i(V)}
      (\mathcal U_0'-V)^\nu ,
\]
where the outer sum runs over the monomial splitting of \(R_i\),
including scalar coefficients in \(r\). All quotients are taken
in the polynomial ring before evaluation. Each active digit
polynomial has a term with coefficient one, so the divisor is nonzero.

\smallskip
\noindent\emph{Step 5. Normalization and the matrix.}
There is a Witt polynomial \(A\) of weight at most \(d\) such
that \(A\Phi\equiv_{y_*}1\). To construct it, expand at the
chosen label and divide by the nonzero constant coefficient.
The positive-weight remainder is nilpotent in the jet ring.
Explicitly set \(c_*=\Phi(\widehat y_*)\) and
\(N(\mathcal U)=c_*^{-1}\Phi(\widehat y_*+\mathcal U)-1\).
If \(\tau_d\) deletes terms of weight above \(d\), put
\[
 A_*=\tau_d\left(c_*^{-1}\sum_{j=0}^{\lfloor d\rfloor}(-N)^j\right),
 \qquad A(\mathcal Z)=A_*(\mathcal Z-\widehat y_*).
\]
The error before truncating the inverse is a signed power
\(N^{\lfloor d\rfloor+1}\) of weight strictly above \(d\) in
every monomial. Truncating adds only terms in the same jet ideal. Witt translation by a constant
does not increase weight. For \(|\beta|\le J\) define
\[
       \mathcal L_\beta(\mathcal Z,V)=A(\mathcal Z)(V-\overline y_*)^\beta,
 \qquad \mathcal P_{\beta,(i,\alpha)}
                   =[V^\alpha](M_i \mathcal L_\beta).
\]
The degree in \(V\) is at most
\(\lceil\mu_i T-b_i\rceil+J\le L_i\).
The coefficient polynomials have Witt degree at most
\((s+2)D+d\le s^2D\).
For \(|\gamma|\le J\), multiplying the row by the \(\gamma\)-th
column of \(\overline{S_i(y)}\) gives the sum
\[
 \sum_{|\alpha|\le L_i}\mathcal P_{\beta,(i,\alpha)}
 [W^\gamma]\bigl(\overline B_i(\overline y+W)(\overline y+W)^\alpha\bigr).
\]
Pulling coefficient extraction outside the sum and reassembling the
ordinary polynomial gives
\[
 [W^\gamma]\left(\overline B_i(\overline y+W)
           (M_i \mathcal L_\beta)(\mathcal Z,\overline y+W)\right)
 \equiv_y [W^\gamma]\left(\Phi(\mathcal Z)
                  \mathcal L_\beta(\mathcal Z,\overline y+W)\right).
\]
The right side is independent of \(i\), and at \(y_*\) it is
congruent to the coefficient of \(W^\gamma\) in \(W^\beta\).
This proves both required identities.
\end{proof}

\subsection{The obstruction and its parameters}

\begin{lemma}[One-target obstruction, OpenAI, integral specialization]
\label{lem:r4obstruction}
Let \(s,k,q,T\) be positive integers, \(X,H\) positive reals and
\[
 \begin{gathered}
 s\ge10^{10},\quad k\text{ a power of two},\qquad
 k\ge\exp(s^{300}),\qquad X\ge\exp(k^{10000}),\\
 H=X^{1000},\qquad H^3\le q\le H^4,\qquad T=k^6q/s^3 .
 \end{gathered}
\]
Index a finite family by one distinguished index and one index for
each prime \(\ell\in[H^{50},H^{100}]\). Assign to each index an
integer vector with \(1\le m\le k^3\) coordinates, and three
integer matrices of common positive dimensions \(N_r,N_c\)
with
\[
 \log N_r,\log N_c\le X^5,\qquad \log N_r\le k^6+\log N_c .
\]
The following conditions cannot all hold.
\begin{enumerate}
\item The distinguished vector has maximum norm at most
\(\exp(2H/k)\), all others at most \(\exp(X^5)\).
At the index \(\ell\) both vector and matrices are congruent
to their distinguished counterparts modulo \(\ell^s\).
\item At every index the first matrix has row support disjoint
from each other matrix. Each matrix has maximum entry in absolute
value at most \(\exp(3TH)\) at the distinguished index and
\(\exp(3TX^{995})\) at all other indices.
\item At the distinguished index there are three positive
pairwise coprime integers dividing the corresponding matrices
entrywise, whose product is at least \(\exp(TH/s)\) times
the maximum absolute entry of the first matrix.
\item For all sufficiently large primes \(p\), every choice of
one index as the point of normalization has a certificate as in
\namedref{Proposition}{prop:r4cert}, with degree bound \(s^2Tp^{s-1}\)
and inclusive jet radius \(s^{-3}Tp^{s-1}\).
\end{enumerate}
\end{lemma}

We use this external theorem in precisely the form obtained by
combining \texttt{one\_target} in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Effective/OneTarget.lean#L10}{\nolinkurl{Effective/OneTarget.lean}}, lines 10--12,
and the integral specialization \texttt{from\_integers} in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Effective/Rational/Deduction.lean#L31}{\nolinkurl{Effective/Rational/Deduction.lean}}, lines 31--99.
For clarity, \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Effective/Params.lean#L15}{\nolinkurl{Effective/Params.lean}}, lines 15--35, 61--64 and 93--95, specifies the scales
above with dimension bound \(k^3\), number of channels \(k^6\)
and label heights \(TH,TX^{995}\).
The degree, radius and saving factors \(s^2,s^{-3},s^{-1}\)
are \texttt{Cstar}, \texttt{rho} and \texttt{zeta} in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Scale.lean#L32}{\nolinkurl{Scale.lean}}, lines 32--39, of \cite{OAICode}.
The three divisors give \texttt{Saving} of size \(TH/s\) in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Rational/Saving.lean}{\nolinkurl{Rational/Saving.lean}}. The jet assertion is
\texttt{HasCert} in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Certificate.lean}{\nolinkurl{Certificate.lean}}.
The integral specialization uses reduction of \(\mathcal O_{\mathbb Q}\)
modulo \(p\), and infinitely many sufficiently large primes.
It thus constructs an \texttt{Example} over \(\mathbb Q\) in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Effective/Criterion.lean#L23}{\nolinkurl{Effective/Criterion.lean}}, lines 23--49, ruled out by \texttt{one\_target}.
Neither the hypotheses of \texttt{from\_integers} nor those of
\texttt{one\_target} refer to \(\varepsilon\), the multiplicities
or the digit grouping. In particular we bypass the parameter
record \texttt{Case} in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Effective/Rational/Case.lean}{\nolinkurl{Effective/Rational/Case.lean}}
and the downstream lemma \texttt{build} which uses that record.

\begin{proof}[Proof of \namedref{Theorem}{thm:active-height}]
Choose the power of two \(k=2^{2s^{300}}\). Since
\(2\log2>1\) and \(s^{300}\ge10\log s\), we have
\(k\ge\exp(s^{300})\ge s^{10}\).
Suppose \(H\ge\exp(1000k^{10000})\). Set
\[
       X=H^{1/1000},\qquad h=\lceil H^3\rceil,\qquad
                        q=s^3h,\qquad T=k^6h .
\]
Then \(X\ge\exp(k^{10000})\) and \(H\ge k^6\ge2s^3\).
Since \(H^3\le h\le2H^3\), we have
\(H^3\le q\le H^4,\ T=k^6q/s^3,\ k^2\le T\le H^5\).
Extend the given factorization by \(g_{i,n}=1\) at inactive
indices. The hypotheses of \namedref{Proposition}{prop:r4gain} and
\namedref{Lemma}{lem:r4replace} hold. They give the distinguished
label \(z\), the labels \(y_\ell\), and all matrix and vector
bounds in \namedref{Lemma}{lem:r4obstruction}. In particular
\(m\le k^2\le k^3\), and the aspect allowance \(k^5\) fits
inside \(k^6\). The rows and columns indexed by the constant
monomial are present. The saving is exactly condition (3)
of that lemma. \namedref{Proposition}{prop:r4cert} applies to this
fixed finite family, giving condition (4). This is a contradiction.

Finally \(k^{10000}=2^{20000s^{300}}\).
Using \(1/2<\log 2<1\), the strict bound on \(H\) gives
\[
 \log_2\log_2 a_2=\log_2 H-\log_2(\log 2)
 <2000\cdot2^{20000s^{300}}+1<2^{20001s^{300}}.
\]
Exponentiating twice proves the asserted bound on \(a_2\).
\end{proof}

\begin{remark}[Different orders in different charts]\label{rem:r4profiles}
Here is the exact flexibility in \namedref{Proposition}{prop:r4cert}.
Choose a first-order fraction \(0\le\theta\le1/2\) for chart zero
and fractions \(0\le\beta_{i,n}\le1/2\) for the powers. Set
\[
 \mu_0=K-(K-K_0)\theta,\qquad
 q_{i,n}=\lfloor nT\beta_{i,n}\rfloor,\qquad
 q'_{i,n}=\max(0,q_{i,n}-2J).
\]
In each block replace \(q_n,q'_n\) by these quotas throughout,
including the polynomials and the bounds \(b_i,L_i\).
The conclusion of \namedref{Proposition}{prop:r4cert} still holds if
the prescribed-target polynomial satisfies first order at least
\(\theta D\) in chart zero and jet divisibility of order at least
\(n\beta_{i,n}D\) for \(n\in\mathcal A\) through weight \(d\) in
chart \(i\). In Step 2 this pays \(\Pi q_{i,n}\) directly.
Step 3 uses the first order only in chart zero because \(h_1=h_2=K\).
In Step 4 the product is divided separately in each chart,
leaving the stated degree bound with its own \(b_i\).
Step 5 merely pairs coefficients within each block.
In particular there is no requirement that the three quotas for a
given exponent agree.

For unprescribed forms in \namedref{Theorem}{thm:one-target}, sufficient
margins are
\[
 u_{C_0}\ge\theta+6/T,\qquad
 b_{C_i,n}\ge n\beta_{i,n}+6ns/T+ns\rho
\]
by that theorem and \namedref{Lemma}{lem:active-loss}. For a zero requested
order the corresponding hypothesis can be omitted.
The general size, dimension and replacement estimates still hold
since \(0\le q'_{i,n}\le nT\) and \(K_i\le\mu_i\le K\).
The saving at the distinguished label must be checked anew for
these fractions.

More generally, if the target has energy at most \(e_*D\), the
proof of Step 3 carries that bound to the residuals. Step 4 then
gives weight at most \(e_*D+m\Pi+2J\Pi\). Step 5 adds at most
\(\rho D\), hence
\[
  \deg_{\rm wt}\mathcal P\le(e_*+m/T+2J/T+\rho)D.
\]
This calculation and the product jet identities use only
\(0<\rho\le1,\ J=\lfloor\rho T\rfloor\) and the indicated target
bounds, independently of the particular \(\varepsilon,s\) in
\namedref{Theorem}{thm:active-height}.
\end{remark}

\section{Height bounds from multiplicity profiles}\label{sec:consequences}
In this section \(a_0+a_1=a_2\) is a positive coprime sum,
\(a_0\le a_1\), \(H=\log a_2\), \(u_i=\log a_i\),
\(W=\log\operatorname{rad}(a_0a_1a_2)\). Put
\(T_0(x)=x,\ T_{j+1}(x)=2^{T_j(x)}\) and
\(\mathcal H(s)=T_3(20001s^{300})\).
The conclusions in this section use \namedref{Lemma}{lem:r4obstruction}
as an external input. We indicate where \namedref{Lemma}{lem:generic-span}
is also used. Neither Hypothesis U nor Hypothesis R is needed for
these bounds. \namedref{Theorem}{thm:UR} below addresses their numerical scales.

\subsection{An inequality for arbitrary quotas}
Let \(s\ge10^{10}\) be an integer. Keep any factorization
\(a_i=\prod_{n\in\mathcal A}g_{i,n}^n\) with
\(1\in\mathcal A\subseteq\{1,\ldots,s^2\}\). Choose real numbers
\(0\le\theta,\beta_{i,n}\le1/2\). Set
\[
 \mathcal G=\sum_{i=0}^2\sum_{n\in\mathcal A}
          n\beta_{i,n}\log g_{i,n}-H+\theta(H-u_0).
\]
A prescribed-point condition will mean the following. For each
integer \(T\ge s^6+2\) and all sufficiently large primes \(p\),
for every ordinary pair \((X,Y)\in \W_s(\mathbb F_p)^2\), meaning
\(X_0Y_0(X_0+Y_0)\ne0\), there is a polynomial
over \(\mathbb F_p\) of weight at most \(D=Tp^{s-1}\) nonzero at
that pair, with order at least \(\theta D\) in direction zero.
Use the charts \(C_i\) of \namedref{Theorem}{thm:active-height}.
In chart \(i\) the coefficients of increments through weight
\(D/s^3\) after substitution of \(G^nV+\Delta\) for the first
variable must have \(G_0\)-order at least \(n\beta_{i,n}D\)
for each \(n\in\mathcal A\).

\begin{theorem}[Transfer with unequal quotas]\label{thm:quota}
Assume the prescribed-point condition. If
\[
                   \mathcal G\ge(1/s+12/s^3)H ,
\]
then \(a_2<\mathcal H(s)\). It suffices to verify the prescribed-point
condition when \(H\ge\exp(1000\cdot 2^{20000s^{300}})\).
\end{theorem}
\begin{proof}
Assume this lower bound on \(H\). Use the choices of \(k,X,h,q,T\)
in the proof of \namedref{Theorem}{thm:active-height}. Adopt the changed
budgets and quotas of \namedref{Remark}{rem:r4profiles}. In particular
\(\mu_0=K-(K-K_0)\theta\). The coefficient norm argument and
\eqref{eq:r4digit} give
\[
 \frac{\log\|S_0(z)\|_{\max}}{T}
 \le H-\theta(H-u_0)+(s^4+2)H/k+3(K+2).
\]
In fact \(\mu_0 w\le(1-\theta)H+\theta u_0+s^4w\), and the
translation costs \((w+3)(\mu_0+2)\). The constant coefficient
in the row for the monomial \(1\) ensures that this norm is positive.

Now put \(D_i=\prod_n g_{i,n}^{\max(0,q_{i,n}-3J)}\).
The argument of \namedref{Proposition}{prop:r4gain} gives coprimality
and entrywise divisibility without any relation among the quotas.
By rounding down once per factor,
\[
 \frac1T\sum_i\log D_i\ge
 \sum_{i,n} n\beta_{i,n}\log g_{i,n}
                   -(1/T+3/s^3)\sum_{i,n}\log g_{i,n}.
\]
Here \(\max(0,q_{i,n}-3J)\ge nT\beta_{i,n}-1-3J\).
The final sum is at most \(\sum_{i,n}n\log g_{i,n}=\sum_i u_i\le3H\). Consequently the
loss relative to \(\mathcal G\), divided by \(H\), is at most
\[
    3/k^2+9/s^3+(s^4+2)/k+6/k^2\le 12/s^3
\]
since \(k\ge s^{10},\ K+2\le2k,\ H\ge k^3\). The required saving
of \(TH/s\) follows. The digit, matrix size, dimension and
replacement estimates use only \(0\le q'_{i,n}\le nT\),
\(K_i\le\mu_i\le K\) and the unchanged size parameters.
\namedref{Proposition}{prop:r4cert} in the form of
\namedref{Remark}{rem:r4profiles} gives the certificates directly.
\namedref{Lemma}{lem:r4obstruction} gives the contradiction. The last
two logarithms in the proof of \namedref{Theorem}{thm:active-height}
give the claimed bound.
\end{proof}

\subsection{An application involving only two local slots}
For \(0\le r_i\le1\) put
\[
 \Omega(\mathbf r)=1-\sum_{i=0}^2r_i-
 \frac2H\sum_{i=0}^2\sum_{\ell\mid a_i}(1-v_\ell(a_i)r_i)_+\log\ell,
 \qquad \Omega_*=\max_{\mathbf r\in[0,1]^3}\Omega(\mathbf r),
\]
where \(\ell\) runs over primes and \(x_+=\max(0,x)\).
The maximum exists by continuity. This is the quantity of
\namedref{Section}{sec:profiles} after shifting the indices by one.

\begin{theorem}[Multiplicity profile]\label{thm:median-height}
If \(0<\omega\le\Omega_*\), then
\[
             a_2<\mathcal H\big(\max\{10^{10},
                              \lceil 8.01/\omega\rceil\}\big).
\]
Only the first two slots of the local form are needed.
\end{theorem}
\begin{proof}
Choose a maximizing \(\mathbf r\) by the weighted medians in
\namedref{Section}{sec:profiles}. For the length take
\[
             s=\max\{10^{10},\lceil8.01/\omega\rceil\}.
\]
As \(s\omega\ge8.01\), we have \(2\lceil1000/\omega\rceil-1\le s^2\),
\(s^{-3}\le\omega/100\) and \(s^6\ge1000/\omega\).
Use the lists \(\mathcal B_{i,\ell}\) in that section.
Each occurrence of \(n\) in a list puts one factor \(\ell\)
in \(g_{i,n}\). Thus \(a_i=\prod_n g_{i,n}^n\). Include \(1\)
in the set of indices even if unused.

Use \(\theta=q_1\) and \(\beta_{i,n}=b_{i+1}(n)\) in the notation
of \namedref{Theorem}{thm:profile-jets}. All these numbers lie in
\([0,1/2]\). That theorem gives the prescribed-point condition
by choosing the member of the pair nonzero at the given target.
It works over \(\mathbb F_p\) for large primes. Alternatively,
for a rational target one can apply an \(\mathbb F_p\)-linear
functional to the span of the coefficients which is nonzero
on the value of the form. This preserves all the linear conditions
since the charts are defined over the prime field.

We may suppose \(H\ge\exp(1000\cdot 2^{20000s^{300}})\), hence
\(H\ge100/\omega\) as \(1/\omega\le s/8.01\).
By \namedref{Proposition}{prop:profile-balance},
\[
       \mathcal G=\mathcal S-\mathcal C>\omega H/8
             \ge (8.01/8)H/s>(1/s+12/s^3)H .
\]
Apply \namedref{Theorem}{thm:quota}. This proof uses no generic span
input, since the interpolation pair supplies the required value.
\end{proof}

For integral \(m\ge2\) define the truncated radical cost by
\[
 W_m=\sum_{\ell\mid a_0a_1a_2}\min\{e_\ell,m-1\}\log\ell,
 \qquad e_\ell=v_\ell(a_0a_1a_2).
\]
\begin{example}
For \(2^5+7^2=3^4\), each of the three nonzero atoms in
the corresponding blocks has more than half the mass of its
block, since \(32,49,81>\sqrt{81}\). The maximizing triple is
therefore \((1/5,1/2,1/4)\), giving \(\Omega_*=1/20\).
On the other hand, the truncated radical charges
all three entries in full at every \(m\ge6\), giving
\(W_m=\log(32\cdot49\cdot81)>H\). This illustrates the difference
between the two hypotheses.
\end{example}

\begin{corollary}\label{cor:hyperbolic-height}
Suppose that for integers \(d_i\ge2\), every prime exponent
of \(a_i\) is at least \(d_i\), and \(\sum_i1/d_i<1\).
Then \(a_2<T_3(20001\cdot10^{3000})\).
\end{corollary}
\begin{proof}
Take \(r_i=1/d_i\). Each positive part vanishes, and the reciprocal
sum estimate of \namedref{Corollary}{cor:uniform-hyperbolic} gives
\(\Omega_*\ge1/42\). Use \namedref{Theorem}{thm:median-height} with
\(\omega=1/42\).
\end{proof}

This result allows the exponents on each entry to vary from prime
to prime. The conclusion is a height bound. It gives neither an
enumeration of the solutions nor a claim of optimality for perfect
powers. The fixed lower limit \(10^{10}\) on \(s\) is inherited
from the external obstruction, even though the local interpolation
uses length two.

\subsection{A truncated radical and the two length parameters}
We can use the local length \(m\) independently of the larger
length \(s\) needed by the external obstruction. The key point
is to evaluate first and then raise to a power of Frobenius.
Here \(m\) is unrelated to the number of digit variables.

\begin{theorem}[Truncated radical]\label{thm:trunc-height}
Fix \(0<\delta\le1/2\) and put
\[
 m=\max\left\{2048,\left\lceil
             0.09406\frac{(2+\delta)^2}{\delta^2}\right\rceil\right\},
 \qquad
 s=\max\{10^{10},m,\lceil10000/\delta\rceil\}.
\]
If \(W_m\le(1-\delta)H\), then \(a_2<\mathcal H(s)\).
\end{theorem}
\begin{proof}
Write \(x=0.992\sqrt{0.0238/m}\). The choice of \(m\) gives
\(x\le0.499\delta/(2+\delta)\), since
\(0.0238(0.992/0.499)^2<0.09406\).
Take any \(T\ge s^6+2\). At length \(m\) apply
\namedref{Theorem}{th:quad-tight} with \(\varepsilon=\sqrt{0.0238/m}\)
and weight \((T-2)p^{m-1}\). This parameter is at most \(1/22\).
We use only the three directional orders. Over the prime field
the same linear system has the same rank. Apply
\namedref{Theorem}{thm:one-target} at length \(m\) with only exponent
\(1\) and power threshold zero. For all sufficiently large \(p\)
this gives a polynomial nonzero at the truncated target of weight
at most \(D'=Tp^{m-1}\) and orders at least
\((1/2-x-6/T)D'\). The threshold on \(p\) here depends on the
fixed \(m,T\).

Regard this polynomial as a polynomial at length \(s\) by
truncation, and raise it to the \(p^{s-m}\)-th power.
Nonvanishing persists. Weight and all orders scale by
\(p^{s-m}\), so the weight is at most \(D=Tp^{s-1}\).
In a translated power substitution the coefficient of a monomial
in the increment is zero unless every exponent is divisible by
\(p^{s-m}\), and otherwise it is the corresponding shorter
coefficient raised to that power. At length \(m\), \(G^n\)
is divisible by \([G_0]^{(n-m+1)_+}\) by the zero-base ideal
argument of \namedref{Corollary}{cor:restricted-jet}. Indeed
\[
 G^n=\sum_{j=0}^{\min(n,m-1)}\binom nj [G_0]^{n-j}(G-[G_0])^j,
\]
and \(n-j\ge(n-m+1)_+\). The same factor divides \(G^nV\).
In slot \(b\) it contributes at least \((n-m+1)_+p^b\)
to the base order. For a term of first weight \(t\), Witt
addition leaves weight \(t-w\) in \(G^nV\) after extracting
an increment of weight \(w\) whenever the coefficient is nonzero.
Thus the order after an increment of weight at most \(D'/s^3\) is therefore at least
\[
        (n-m+1)_+(1/2-x-6/T-s^{-3})D'.
\]
This holds also for a nonhomogeneous form, by applying
homogeneity of addition to each monomial separately.
Hence the prescribed-point condition holds with
\[
       d=1/2-x-2/s^3,\qquad
       \theta=d,\qquad \beta_{i,n}=d(1-(m-1)/n)_+ ,
\]
since \(6/T\le s^{-3}\).

To group the primes let \(N=\lfloor s^2/2\rfloor\).
Use \(e_\ell\) itself below \(N\), and for \(e_\ell=jN+v\)
with \(j\ge1,\ 0\le v<N\) take \(j-1\) copies of \(N\) and
one of \(N+v\). Each copy contributes one prime to its factor
as before. All powers are below \(s^2\), and we add \(1\) to
the index set if necessary. Since \(N\ge m\), the increase in
the truncated cost of a split exponent is
\((j-1)(m-1)\log\ell\). Thus
\[
  \sum_{i,n}\min(n,m-1)\log g_{i,n}
       \le W_m+3(m-1)H/N\le W_m+7H/s .
\]
Indeed \(j-1\le e_\ell/N\), the sum of \(e_\ell\log\ell\)
is at most \(3H\), and
\[
  \frac{3(m-1)}N\le\frac{6(s-1)}{s^2-1}=\frac{6}{s+1}<\frac7s .
\]
Using \(n\beta_{i,n}=d(n-\min(n,m-1))\) and
\(u_1\ge H-\log2\) gives
\[
 \begin{aligned}
 \mathcal G
 &\ge d\big(u_0+u_1+H-W_m-7H/s+H-u_0\big)-H\\
 &\ge \big(d(2+\delta)-1\big)H-d(7H/s+\log2).
 \end{aligned}
\]
For \(H<s\), \(a_2<e^s<\mathcal H(s)\), so assume \(H\ge s\).
Then
\[
 d(2+\delta)-1=\delta/2-x(2+\delta)-2(2+\delta)/s^3
             \ge0.001\delta-5/s^3 ,
\] and the last loss is at most \(4H/s\).
Since \(\delta s\ge10000\), this leaves more than
\((1/s+12/s^3)H\). Apply \namedref{Theorem}{thm:quota}.
\end{proof}

\begin{corollary}\label{cor:intermediate-height}
For \(0<\eta\le1/2\) take \(m,s\) as in
\namedref{Theorem}{thm:trunc-height} with \(\delta=\eta/2\).
Let \(M=\lceil12m/\eta\rceil\). If
\[
 W+B_M(a_0,a_1,a_2)\le(1-3\eta/4)H ,
\]
then \(a_2<\mathcal H(s)\). In particular this applies when
\(W\le(1-\eta)H\) and \(B_M\le\eta H/4\).
\end{corollary}
\begin{proof}
Below \(M\) the full prime powers are charged by \(W+B_M\).
At and above \(M\) the excess charge of \(W_m\) over the
radical is at most \(m\log\ell\le(m/M)e_\ell\log\ell\).
Thus \(W_m\le W+B_M+3mH/M\le(1-\eta/2)H\).
\end{proof}

\subsection{The ordinary radical}
Without a restriction on the multiplicities the argument gives a
different scale. The following conclusion keeps track of the
length explicitly, including the dependence of the effective
obstruction on it.

\begin{theorem}\label{thm:ordinary-height}
Fix \(0<\delta\le1/3\). Set \(\varepsilon=\delta/7.45201\) and
\[
 s=\left\lceil\max\{10^{10},10^6/\varepsilon,
                   \exp(0.40225/\varepsilon-1.85)\}\right\rceil .
\]
If \(W\le(1-\delta)H\), then \(a_2<\mathcal H(s)\).
\end{theorem}
\begin{proof}
We have \(0<\varepsilon\le1/22\). Apply the first part of
\namedref{Theorem}{thm:bridge}, including its prescribed-point assertion.
The first-order fraction and the power fractions are
\[
 \theta=1/2-\varepsilon,\qquad
 \beta_{i,n}=\left(\frac{n-1}{2n}-1.242001\varepsilon\right)_+ .
\]
Indeed \(s\varepsilon\ge10^6\) gives the required radius.
The prime-field claim follows by the linear functional argument in
\namedref{Theorem}{thm:median-height}. Use the grouping at
\(N=\lfloor s^2/2\rfloor\) from \namedref{Theorem}{thm:trunc-height}.
The cost \(W_*=\sum_{i,n}\log g_{i,n}\) satisfies
\(W_*\le W+3H/N\le W+7H/s^2\). Write \(\lambda=1.242001\).
Dropping the positive part can only decrease the power contribution.
As in the proof of \namedref{Proposition}{prop:r4gain}, this gives
\[
 \begin{aligned}
 \mathcal G
 &\ge (H-W_*)/2-\varepsilon
        \big((1+2\lambda)H+(\lambda-1)u_0\big)-(\log2)/2\\
 &\ge \left((\delta-6\lambda\varepsilon)/2-3.5/s^2\right)H
                                                -(\log2)/2 .
 \end{aligned}
\]
Here \(6\lambda=7.452006\), so the first term before the two
losses is \(0.000002\varepsilon H\ge2H/s\).
Assuming \(H\ge s\), the result exceeds \((1/s+12/s^3)H\).
Use \namedref{Theorem}{thm:quota}.
\end{proof}

For small \(\delta\) the exponential part of the length now has
coefficient \(7.45201\cdot0.40225=2.9975710225\) in \(1/\delta\).
This improves the local length comparison with the coefficient
\(3.116\) of \namedref{Section}{sec:arith}. The final exponent \(300\)
in the obstruction used here is larger than \(90\) in
\cite[Theorem~1.2 and eq.~(1.3), p.~3]{Yao}. Consequently this argument does not improve that
paper's unrestricted height bound as \(\delta\) tends to zero.
Theorems~\ref{thm:median-height} and~\ref{thm:trunc-height} instead
give triple exponential bounds with polynomial arguments in
\(1/\omega\) and \(1/\delta\), respectively, for the specified
multiplicity classes.

\subsection{Optimizing the charge of each prime}
We can retain both lower bounds on the same powers. We also
optimize over all groupings, including those that split a prime
among different factors. The resulting criterion handles
intermediate multiplicities individually.

\begin{theorem}[An optimized charge for mixed multiplicities]
\label{thm:optimized-charge}
Choose integers \(s\ge10^{10}\), \(2048\le m\le s\), and
\[
 0<\varepsilon\le1/22,\qquad
          \varepsilon(\log m+1.85)\ge0.40225.
\]
Let \(E=s^2,\ \xi=0.992\varepsilon+2/s^3\). For \(1\le n\le E\) put
\[
 L(n)=\min\{n,\ 1+2.484\varepsilon n+4n/s^2,\
                       2\xi n+(1-2\xi)(m-1)\}.
\]
Use \(L(0)=0\), and for an integer \(e\ge0\) define
\[
          L_E(e)=\lfloor e/E\rfloor L(E)+L(e\bmod E).
\]
If
\[
 \sum_{\ell\mid a_0a_1a_2} L_E(e_\ell)\log\ell+
 2\xi(H-u_0)+(2/s+24/s^3)H+\log 2\ \le\ H ,
\]
then \(a_2<\mathcal H(s)\). For this choice of local estimates,
the charge on the left is minimal among all groupings with
indices at most \(E\).
\end{theorem}
\begin{proof}
First fix \(T\ge s^6+2\). At length \(m\) use the first part
of \namedref{Theorem}{thm:bridge} at the smaller weight
\((T-2)p^{m-1}\), with all powers through \(E\) and \(p>E\)
sufficiently large. Apply \namedref{Theorem}{thm:one-target}.
The resulting polynomial of weight at most \(D'=Tp^{m-1}\)
has first orders divided by \(D'\) at least
\(1/2-0.992\varepsilon-6/T\). By \namedref{Lemma}{lem:active-loss}
its increment coefficients through weight \(D'/s^3\) have
divisibility orders divided by \(nD'\) at least
\[
 \frac{n-1}{2n}-1.242\varepsilon-\frac{6m}{T}-\frac{m}{s^3}
 \ge \frac{n-1}{2n}-1.242\varepsilon-\frac{2}{s^2}.
\]
The same coefficients also satisfy the bound
\((1-(m-1)/n)_+(1/2-\xi)\), by the nilpotent ideal calculation in
\namedref{Theorem}{thm:trunc-height}. Thus, after applying the same
Frobenius power as there, the prescribed-point condition holds
with \(\theta=1/2-\xi\) and
\(\beta_{i,n}=(1-L(n)/n)/2\). Nonnegativity of the order accounts
for the first entry in the minimum. In fact
\[
 \frac{1-L(n)/n}{2}=
 \max\left\{0,\frac{n-1}{2n}-1.242\varepsilon-\frac{2}{s^2},
  (1/2-\xi)\left(1-\frac{m-1}{n}\right)\right\}.
\]

The minimum of the three affine functions is concave on
\([0,E]\), including its value zero at zero. Hence its integer
first differences are nonincreasing. If a grouping of one prime
contains parts \(1\le a\le b<E\), replacing these by \(a-1,b+1\)
and deleting a zero part changes the cost, in units of \(\log\ell\), by
\[
 [L(b+1)-L(b)]-[L(a)-L(a-1)]\le0 .
\] The sum of
squares of the parts strictly increases and is bounded by the
square of their sum, so the procedure terminates. It leaves
copies of \(E\) and at most one remainder. The costs are
additive over primes even when a factor contains several primes.
The resulting grouping therefore has minimal cost, and any list
of parts can be realized by putting one copy of the prime in
the factor for each part.

For this grouping we have the exact identity
\[
 2\mathcal G=u_1-\sum_{\ell}L_E(e_\ell)\log\ell-2\xi(H-u_0).
\]
Indeed the chosen grouping gives
\(\sum_{i,n}L(n)\log g_{i,n}=\sum_\ell L_E(e_\ell)\log\ell\).
After subtracting this sum from \(\sum_{i,n}n\log g_{i,n}\),
the remaining terms combine as
\[
 u_0+u_1+H-2H+(1-2\xi)(H-u_0)=u_1-2\xi(H-u_0).
\]
As \(u_1\ge H-\log2\), the assumed inequality implies the
hypothesis of \namedref{Theorem}{thm:quota}.
\end{proof}

For \(n=1\) the charge is exactly one. For \(n\) in the middle
range the second entry of the minimum replaces the full exponent
by an affine charge with small slope. For large \(n\) the third
entry has slope \(1.984\varepsilon+4/s^3\), which is strictly
smaller than \(2.484\varepsilon+4/s^2\). The lower envelope
can be used because both estimates hold for the same polynomial.
Taking the best bound separately at each prime from unrelated
polynomials would require an additional simultaneous existence
argument.

\section{A lower bound on the length forced by three directions}
\label{sec:r5descent}

Fix a prime \(p\) and put \(k=\overline{\mathbb F}_p\).
In length \(i\), use two independent \(p\)-typical Witt vectors
\(X=(x,X_1,\ldots,X_{i-1})\) and \(Y=(y,Y_1,\ldots,Y_{i-1})\).
Slot \(h\), starting at zero, has weight \(p^h\).
For a nonzero homogeneous polynomial \(F\) of total weight \(D\), let
\(\tau(F)\) be the least of its three orders. These are the least
weights in the first vector after expressing the polynomial in
the charts \((X,Y),(Y,X),(S,Y)\), where \(S=X+Y\) is the Witt sum.
Write
\[
 \rho_i(p)=\sup_{D>0,F}\frac{\tau(F)}{D},
 \qquad \delta_i(p)=\frac12-\rho_i(p).
\]
The first two orders sum to at most \(D\), so \(\delta_i(p)\ge0\).
We omit \(p\) when fixed. A constant polynomial has order zero
and satisfies \(\tau(F)\le \rho_i D\) even at \(D=0\).
The reciprocals used below exist. In length one the three distinct
linear factors \(x,y,x+y\) must each divide \(F\) to order at
least \(\tau(F)\), whence \(3\tau(F)\le D\). Their product
attains equality and \(\delta_1=1/2-1/3=1/6\). At every length
\(i\ge2\), \namedref{Theorem}{thm:fixed-length} gives \(\delta_i>0\).

\begin{theorem}[Descent of the gap]\label{thm:r5descent}
For every \(s\ge j\ge2\) one has
\begin{equation}\label{eq:r5gap}
 s\delta_s\ \ge\
 \frac{2(j-1)}{\delta_j^{-1}+\delta_{j-1}^{-1}}
 \ \ge\ (j-1)\delta_j .
\end{equation}
In particular, for \(s\ge2\),
\[
 \delta_s\ge \frac{2\delta_2}{s(1+6\delta_2)}
        \ge\frac{1}{10s}.
\]
The extended limit \(\lim_{s\to\infty}s\delta_s\) exists and equals
\(\sup_{j\ge2}(j-1)\delta_j\). It may be infinite.
\end{theorem}

We give the argument using the projective tower of
\namedref{Section}{sec:tower}. The key point is that the first \(j-1\)
line bundle exponents remain unchanged throughout the descent to
length \(j\).

\subsection{Removing the highest slots}
A principal unit is a Witt vector \(U=(1,c_1,\ldots,c_{i-1})\).
Invariance means the polynomial identity \(F(UX,UY)=F(X,Y)\)
in independent parameters \(c_h\).
For existence questions one may assume invariance by
\namedref{Proposition}{prop:all-reduction}. Indeed, expand \(F(UX,UY)\) in
the \(c_h\). All nonzero coefficients have the same weight \(D\)
and at least the original three orders, since simultaneous scalar
multiplication commutes with every chart and preserves each separate
weight. The expansion is nonzero by setting \(U=1\).
Its leading coefficient in lexicographic order starting with the
last parameter is invariant. To see this, multiply \(U\) by an
independent principal unit \(U'\). Each slot \(c_h\) changes by the
addition of a polynomial independent of \(c_h,\ldots,c_{i-1}\).
Thus the leading coefficient is preserved, and associativity identifies
the resulting coefficient with the transform of the original one
by \(U'\). The same argument preserves any collection of lower
bounds on the order in \(G_0\) after replacing the first vector in
a chart by \(G^e Z\), with \(G,Z\) independent Witt vectors.
Indeed the scalar acts on \(Z\) and on the second vector, leaving
\(G\) unchanged.

On \(y\ne0\) each invariant of weight \(D\) has the expression
\begin{equation}\label{eq:r5normalize}
 F(X,Y)=y^D f(Q),\qquad Q=X/Y=(q_0,\ldots,q_{i-1}),\qquad
 f(Q)=F(Q,1).
\end{equation}
This follows by writing \(Y=[y]U\), since multiplication by the
Teichm\"uller lift \([y]\) scales slot \(h\) by \(y^{p^h}\).
In particular a nonzero invariant has nonzero normalization.

\begin{lemma}\label{lem:r5leading}
Let \(i\ge2\), \(P=p^{i-1}\), and let \(F_i\) be a nonzero
invariant of weight \(D_i\). Let \(r_i\) be its highest ordinary
total degree in the last two variables \(X_{i-1},Y_{i-1}\).
Its homogeneous part of that degree equals
\[
  F_{i-1}(X_{<},Y_{<})
          (y^P X_{i-1}-x^P Y_{i-1})^{r_i},
\]
where \(X_{<},Y_{<}\) denote truncation by one slot.
Here \(F_{i-1}\) is a nonzero invariant of length \(i-1\) with
\[
 D_{i-1}=D_i-2P r_i,\qquad
 \tau(F_{i-1})\ge \tau(F_i)-P r_i.
\]
Moreover, \(F_i(Q,1)\) has degree \(r_i\) in \(q_{i-1}\), with
leading coefficient \(F_{i-1}(Q_{<},1)\).
\end{lemma}
\begin{proof}
Multiplication by \((1,0,\ldots,0,c)\) adds \(x^P c,y^P c\)
to the two last slots while fixing all earlier ones.
Over the fraction field of the earlier slots use coordinates
\(L=y^P X_{i-1}-x^P Y_{i-1}\) and \(T=Y_{i-1}/y^P\).
The formal translation \(T\mapsto T+c\) fixes the whole polynomial.
Setting \(c=-T\) shows independence of \(T\). Its part of highest
degree is therefore a scalar times \(L^{r_i}\) over this field.
The two endpoint coefficients are the scalar multiplied by
\(y^{Pr_i}\) and by \((-x^P)^{r_i}\). These factors are coprime
in the polynomial ring of the earlier slots, so the scalar is
a polynomial there. Denote it by \(F_{i-1}\).

For any principal unit, each last slot changes by addition of a
polynomial in earlier input slots and the unit parameters.
This follows from the last-slot multiplication formula, whose
coefficient on the last input slot is \(1^P\).
The leading part in the last two slots consequently transforms only
through its scalar coefficient, proving invariance of \(F_{i-1}\).
The weight of \(L\) is \(2P\), giving the asserted weight identity.
After interchanging \(X,Y\), the expression \(L\) changes sign.
In the third chart \(X=S-Y\), the last slot is
\(S_{i-1}-Y_{i-1}\) plus a polynomial in lower slots.
The degree-one part of \(L\) becomes
\(y^P S_{i-1}-S_0^P Y_{i-1}\), since \((S_0-y)^P=S_0^P-y^P\).
Thus the leading part survives in all three charts, and the linear
factor has weight \(P\) in the first vector in each. Selecting a
homogeneous part cannot decrease the least weight of the first vector.
That weight is additive on products because the associated graded
polynomial ring is a domain. Subtraction of \(Pr_i\) proves the
three order bounds. Finally at \(Y=1\) the linear factor becomes
\(q_{i-1}\), and its coefficient is nonzero by
\eqref{eq:r5normalize} applied to \(F_{i-1}\).
\end{proof}

\subsection{Keeping track of the exponents on the tower}
We recall the specific facts from \namedref{Section}{sec:tower} that we use.
Starting with \(B_0=\operatorname{Spec} k\) and \(E_0=k^2\),
one has projective bundles of one-dimensional quotients
\(\pi_i:B_i=\mathbb P(E_{i-1})\to B_{i-1}\) and exact sequences
\[
\begin{split}
 0&\longrightarrow K_i\longrightarrow \pi_i^*E_{i-1}
       \longrightarrow\mathcal L_i\longrightarrow0,\\
 0&\longrightarrow\mathcal L_i^{\otimes p}\longrightarrow E_i
       \longrightarrow K_i^{\otimes p}\longrightarrow0 .
\end{split}
\]
Pullbacks are suppressed below. Taking determinants inductively
trivializes all \(\det E_i\), hence \(K_i\simeq\mathcal L_i^{-1}\).
Use the cyclic affine charts of \namedref{Lemma}{lem:tower-embed}.
At the first stage the quotient takes the ordered basis \(e_y,e_x\)
to \(1,q_0\). At each subsequent stage the induced frame has first
vector spanning the subline in the second sequence. The quotient
takes the frame to \(1,q_{i-1}\). The kernel generator is the
second vector minus \(q_{i-1}\) times the first. Its identification
with the dual of the quotient generator under the determinant
trivialization has constant factor. Indeed these subtractions
have determinant one, and the next determinant trivialization
is the \(p\)-th power of the preceding one. One may start with
\(e_y\wedge e_x\) for the trivialization at stage zero.

\begin{lemma}\label{lem:r5bundle}
Let \(i\ge2\) and let a nonzero global section of
\(\bigotimes_{h=1}^{i}\mathcal L_h^{d_h}\) have degree \(r\) in
\(q_{i-1}\) on the cyclic chart. Then \(0\le r\le d_i\).
Its leading coefficient there gives, up to a constant factor,
a nonzero global section on \(B_{i-1}\) with exponents
\[
 d_1,\ldots,d_{i-2},\quad d_{i-1}+p d_i-2p r .
\]
\end{lemma}
\begin{proof}
On a general fibre the section is nonzero, since it is nonzero
over the generic point of the base. The fibre bundle restricts
to \(\mathcal O_{\mathbb P^1}(d_i)\), giving the degree bound.
Put \(A=\mathcal L_{i-1}^{p}\), \(B=K_{i-1}^{p}\) and
\(T=\bigotimes_{h<i}\mathcal L_h^{d_h}\).
Using the quotient convention and the formula for sections on a
projective line, the section corresponds over the base to a
section of \(T\otimes\operatorname{Sym}^{d_i}E_{i-1}\).
In a frame \(v,w\) with \(v\) generating \(A\), write the latter
as a sum of \(v^{d_i-\ell}w^\ell\) with local coefficients.
Upon evaluating at \(v\mapsto1,w\mapsto q_{i-1}\), these are the
coefficients of the chart polynomial.
The terms with \(\ell\le r\) span the subbundle
\[
 T\otimes A^{d_i-r}\otimes\operatorname{Sym}^r E_{i-1}.
\]
Indeed multiplication by \(v^{d_i-r}\) embeds the indicated
symmetric power with precisely those local basis elements, leaving
a locally free quotient. The image in this quotient vanishes on the
dense chart, hence everywhere on the integral base. Projecting the
remaining symmetric power to \(B^r\) sends all terms with
\(\ell<r\) to zero and retains exactly the nonzero coefficient
of degree \(r\). Its line bundle is \(T\otimes A^{d_i-r}\otimes B^r\).
Substitute \(K_{i-1}\simeq\mathcal L_{i-1}^{-1}\) to obtain the
claimed exponents. The constant factor in the chart expressions
is justified by the determinant calculation above.
\end{proof}

\begin{proof}[Proof of \namedref{Theorem}{thm:r5descent}]
Start with a nonzero invariant \(F_s\) of weight \(D>0\)
and order at least \(t\). Repeatedly apply
\namedref{Lemma}{lem:r5leading} down to length one, writing \(D_s=D\),
\(t_s=t\) and \(t_{i-1}=t_i-p^{i-1}r_i\).
The resulting polynomials satisfy \(\tau(F_i)\ge t_i\), even if
some \(t_i\) are negative. Consequently
\begin{equation}\label{eq:r5defect}
 \Delta:=D/2-t=D_i/2-t_i\ge \delta_i D_i
                 \qquad(1\le i\le s).
\end{equation}

Set \(a=D/s\) and \(N=s p^{s-1}\). By
\namedref{Lemma}{lem:tower-embed} and \namedref{Theorem}{thm:all-sections}, the invariant \(F_s^N\)
gives a global section on \(B_s\) with exponents
\(d_h=Na/p^{h-1}\) for \(1\le h\le s\). In fact \(Na\) is an
integer divisible by \(p^{s-1}\) and \(ND=sNa\), as required there.
On the cyclic chart the section is \(F_s(Q,1)^N\).
At level \(i\), suppose the chart expression is a nonzero constant
times \(F_i(Q,1)^N\). Its degree in \(q_{i-1}\) is \(Nr_i\) and its
leading coefficient is a nonzero constant times \(F_{i-1}(Q_{<},1)^N\)
by \namedref{Lemma}{lem:r5leading}. Thus \namedref{Lemma}{lem:r5bundle} applies
successively, with \(r=Nr_i\) at that step.

At stage \(i\), all exponents except the last are still
\(Na/p^{h-1}\). Denote the last by \(d_i^{(i)}\), and write
\(M_i=p^{i-1}d_i^{(i)}/N\).
For \(i\ge2\) the degree bound and the update in
\namedref{Lemma}{lem:r5bundle} give
\[
  M_i\ge p^{i-1}r_i,\qquad
  M_{i-1}=a+M_i-2p^{i-1}r_i .
\]
Since \(M_s=a\), the weight recursion of
\namedref{Lemma}{lem:r5leading} gives \(D_i=(i-1)a+M_i\).
Indeed \(D_s=sa\), and one step of the induction gives
\[
 D_{i-1}=D_i-2p^{i-1}r_i
       =(i-1)a+M_i-2p^{i-1}r_i=(i-2)a+M_{i-1}.
\]
Adding the identities at the adjacent levels \(j,j-1\) now gives
\[
 D_j+D_{j-1}=2(j-1)a+2(M_j-p^{j-1}r_j)\ \ge\ 2(j-1)a .
\]
By positivity, \eqref{eq:r5defect} yields \(D_i\le\Delta/\delta_i\)
at each level. Hence
\[
 \Delta(\delta_j^{-1}+\delta_{j-1}^{-1})\ge 2(j-1)D/s.
\]
Divide by \(D\) and take the infimum over all forms with
\(t=\tau(F_s)\). Passage to invariants preserves this infimum by
the initial leading coefficient argument. Pullback along Witt
truncation preserves weight and order, so \(\delta_{j-1}\ge\delta_j\).
Thus \(\delta_j^{-1}+\delta_{j-1}^{-1}\le2/\delta_j\),
giving the second inequality in \eqref{eq:r5gap}. For \(j=2\)
use \(\delta_2\ge1/14\) from \namedref{Theorem}{thm:summary}. The function
\(2u/(1+6u)\) has derivative \(2/(1+6u)^2>0\) for \(u\ge0\).
Its value at \(1/14\) is \(1/10\), giving the claimed constant.

Finally \(\delta_s\to0\) by the lower bounds on \(\rho_s\)
in \namedref{Theorem}{thm:summary}. For each fixed \(j\), inequality \eqref{eq:r5gap}
holds for every \(s\ge j\). Therefore
\[
 \liminf_{s\to\infty}s\delta_s
   \ \ge\ \sup_{j\ge2}(j-1)\delta_j
   \ \ge\ \limsup_{s\to\infty}(s-1)\delta_s
   \ =\ \limsup_{s\to\infty}s\delta_s ,
\]
including the possibility of an infinite limit.
\end{proof}

\begin{corollary}[When a new slot can first matter]\label{cor:r5stable}
If \(s\ge2\) and \(D<s p^{s-1}\), all invariant forms of weight
\(D\) come from length \(s-1\). Existence of a nonzero form of
this weight with prescribed three orders and any family of the
power divisibilities with independent multiplier \(Z\) is equivalent
at the two lengths.
\end{corollary}
\begin{proof}
At the initial stage the degree estimate above reads
\(p^{s-1}r_s\le D/s\), forcing the nonnegative integer \(r_s\)
to be zero. Thus the invariant is independent of both last slots.
Principal units lift along truncation, so it is invariant at length
\(s-1\). Conversely every lower invariant pulls back.
For arbitrary forms first pass to invariants as proved above.
All the substitutions commute with truncation and a polynomial
in the truncated variables has unchanged orders in the larger ring.
\end{proof}

Consequently, an order ratio at least \(1/2-\varepsilon\) for
\(0<\varepsilon<1/6\) requires length at least
\(1/(10\varepsilon)\). If the length is chosen minimal for such a
form at its given weight, it also requires \(D\ge s p^{s-1}\).
The same necessary conditions hold with the additional power tests.
This gives no sufficiency statement for those tests.

\section{Exact computations with the three directions together}
\label{sec:r5exp}
Fix a length \(s\ge2\), prime \(p\), total weight \(D>0\)
and a real threshold \(t\ge0\). All vector operations in this
section are Witt operations in characteristic \(p\).
For each of the three charts in \namedref{Section}{sec:r5descent},
write \(A,B\) for its ordered pair, and \(F^{(A,B)}\) for the
polynomial expressed in that chart. Here the extra conditions are
\begin{equation}\label{eq:r5power}
 v_g\big(F^{(A,B)}(G^e Z,B)\big)\ge (e-1)t
           \qquad(e\ge2),
\end{equation}
where \(G,Z,B\) have independent slots, \(g=G_0\), and \(v_g\)
is divisibility order in the indeterminate \(g\).
We also require all three directional orders to be at least \(t\).
We compute dimensions in the principal-unit invariant space. For
nonvanishing, the initial argument of \namedref{Section}{sec:r5descent}
shows that this suffices also for the unrestricted polynomial space.

\subsection{A basis adapted to both coordinate orders}
In the chart \((X,Y)\), set \(Q=X/Y\), \(z=q_0\), and put
\(U=[z]^{-1}Q=(1,u_1,\ldots,u_{s-1})\) on \(xy\ne0\).
Define \(w(u^\alpha)=\sum_{h=1}^{s-1}p^h\alpha_h\), extend by
maximum over nonzero terms, and set \(w(0)=-\infty\).
By \eqref{eq:r5normalize} a normalized polynomial takes the form
\[
 f(Q)=\sum_m z^m f_m(U).
\]
Indeed \(q_h=z^{p^h}u_h\) for \(h>0\). A term \(z^m u^\alpha\)
becomes \(z^{m-w(u^\alpha)}\prod_h q_h^{\alpha_h}\).
Therefore regularity of \(f\) means \(w(f_m)\le m\) for every \(m\).
In the opposite chart the normalized polynomial has terms
\(\widetilde z^{D-m}f_m(\widetilde U^{-1})\), where
\(\widetilde Q=Q^{-1}\), \(\widetilde z=1/z\) and
\(\widetilde U=U^{-1}\). Indeed the normalization changes from
\(y^{-D}F\) to \(x^{-D}F=z^{-D}y^{-D}F\), so that
\(z^m\) becomes \(z^{m-D}=\widetilde z^{D-m}\).
Regularity there means
\(w(f_m(U^{-1}))\le D-m\).
These two requirements are sufficient. The common rational form
is polynomial after inverting \(y\) and after inverting \(x\), hence
polynomial by coprimality of \(x,y\). Conversely for an invariant
form both normalizations are polynomials by evaluation at the
constant vector \(1\). Scaling the first input by a Teichm\"uller
scalar scales \(z\) by that scalar and leaves \(U\) unchanged.
The two directional order bounds thus keep exactly the nonzero
blocks with \(t\le m\le D-t\).

To implement both regularity requirements, enumerate all monomials
of weight at most \(D-t\) in increasing weight, breaking ties by
a fixed order. For each monomial keep also its inverse substitution.
In this second polynomial cancel previous leading terms, starting
with the largest weight and breaking ties by a fixed monomial order.
Apply every subtraction to the input polynomial as well. The
result cannot vanish because inversion is an involution and the
input monomials are independent. Each new input is its initial
monomial plus earlier terms. Its weight is therefore unchanged.
The transformed outputs have distinct leading monomials. In a
nonzero linear combination the largest output leading monomial
with nonzero coefficient survives. Consequently the new inputs of
weight at most \(m\) give a basis of the first cutoff, and retaining
from these exactly the outputs of weight at most \(D-m\) gives
a basis satisfying both. Each retained pair for each \(m\)
supplies one column of the matrix.

\subsection{The third order and the power rows}
In the chart \((S,Y)\) normalize by \(Y\) and put \(R=S/Y\).
The chart polynomial is \(f(R-1)\) with Witt subtraction. Expand
it again in blocks as above. All coefficients in blocks \(m<t\)
must vanish. Those are the rows for the third order.

For any chart use \(f_m,U\) for its normalized blocks and variables.
On the locus where the first slots of \(Z\) and \(B\) are invertible,
the substitution \(A=G^e Z\) gives
\[
 B_0^D\sum_m g^{em}(Z_0/B_0)^m f_m(U_G^e V),
 \quad U_G=[g]^{-1}G,\quad
 V=([Z_0]^{-1}Z)([B_0]^{-1}B)^{-1}.
\]
The coordinates of \(V\) are independent of \(G\). They may be
treated as indeterminates because the change from the normalized
\(Z\) to \(V\) is invertible at fixed \(B\).
A monomial in \(U_G\) of weight \(b\) contributes the power
\(g^{em-b}\) times the corresponding monomial in positive slots
of \(G\). Distinct \(m\) give distinct exponents of \(g\) for
that same monomial. Localization away from \(Z_0 B_0=0\) preserves
divisibility by \(g\). Thus \eqref{eq:r5power} is equivalent for
each block \(m\ge t\) to
\[
   w_{U_G}\big(f_m(U_G^e V)\big)\le t+e(m-t),
\]
where the slots of \(V\) have weight zero. In fact
\(em-b\ge(e-1)t\) is precisely \(b\le t+e(m-t)\).
The lower blocks already
vanish by the order equations.

Put \(P=p^{s-1}\). The group of principal units has exponent
dividing \(P\). To see this, let \(I\) be the kernel of the first
slot. Then \(I^s=0\) by the Verschiebung filtration and \(p\in I\).
For \(N\in I\) the term \(\binom{P}{h}N^h\) for \(1\le h\le P\)
belongs to \(I^{s-1-v_p(h)+h}\) since
\(h\binom{P}{h}=P\binom{P-1}{h-1}\). This ideal is zero since
\(h-v_p(h)\ge1\). Hence \(U_G^P=1\).
The cutoff is nondecreasing in \(e\) for \(m\ge t\).
Hence for each residue \(r\in\{2,\ldots,P-1\}\) the test at
\(e=r\) implies all those at \(e=r+jP\), \(j\ge0\).
The polynomial in the positive slots is the same, while the
threshold increases by \(jP(m-t)\).
Residue zero is automatic, as is residue one, since multiplication
by a fixed principal unit does not increase weight in the moving
vector. This last assertion follows from separate homogeneity of
Witt multiplication before the first slot is set to one. We need
only \(2\le e<P\). If \(p\nmid e\), choose \(d\) with
\(ed\equiv1\bmod P\). Then \(U_G^e V=(U_G V^d)^e\).
Translation by \(V^d\) and its inverse both preserve the weight
filtration. It is therefore sufficient to test \(V=1\) for such
\(e\). For \(p\mid e\) the computation expands the independent
multiplier as well.

The expansions use integral ghost identities modulo \(p^s\).
For slot \(h\) the previously computed terms in the ghost are
subtracted before division by \(p^h\), leaving precision
\(p^{s-h}\) in the slot. This suffices for each later ghost since
the slot then carries the factor \(p^h\). The program checks
divisibility before each division. It also checks that the
substituted \(h\)-th slot has energy at most \(hp^h\), where
energy assigns \(j p^j\) to \(u_j\) and zero to the multiplier.
This bounds the output weight of every product by the corresponding
input energy, justifying the omission of rows above that bound.

\subsection{Selected dimensions}
In the table \(n\) is the number of columns after the first two
orders. The dimensions \(d_1,d_2,d_{\rm all}\) impose respectively
all three orders, then also \(e=2\) in all three charts, then all
powers in all three charts.
\[
\begin{array}{cc|rr|r|rrr}
 p&s&D&t&n&d_1&d_2&d_{\rm all}\\ \hline
 2&4&32&13&109&24&18&10\\
 2&4&51&22&376&2&0&0\\
 2&4&60&25&728&142&46&10\\
 2&4&63&27&740&20&0&0\\
 2&4&64&26&989&321&177&91\\
 2&4&64&27&845&105&8&0\\
 3&4&108&44&918&169&61&61\\
 3&4&108&46&750&1&1&1\\
 3&4&111&47&838&5&3&3\\
 3&4&112&48&810&1&1&1\\
 2&5&80&35&1518&0&0&0
\end{array}
\]
For example, at \(p=2,s=4,D=64\) the largest feasible integer
threshold with all powers is exactly \(26\), since the systems
are nested in \(t\). At \(t=27\), the eight dimensions remaining
after the square test disappear under the cube test. This
distinction cannot be read off from a single direction.

The accompanying records contain twenty systems. Sparse elimination
on the CPU computed all recorded ranks. Dense CUDA elimination
on an NVIDIA GeForce RTX 3050 Laptop GPU with 6 GB of memory
independently computed the initial and final ranks on the same
matrices. All forty comparisons agreed. Matrix generation was
shared by the two elimination procedures. The finite calculations
make no assertion about asymptotic attainment and use no jet
conditions beyond the displayed divisibilities.

\subsection{Additional endpoint systems}
\label{sec:gpu6}
The same procedure was run on 45 additional systems. The program
\texttt{newtests.py} supplies their parameters. The two ranks
computed independently for each matrix family are the rank after
the three directional orders and the rank after all powers.
Both procedures use the same coefficient generator. The 90
endpoint comparisons agree. Of the sixteen tests with
\((p,s)=(2,4)\), eleven leave a nonzero space after all powers.
None of the sixteen tests with \((p,s)=(2,5)\) do. These are
different lists of weights and orders. They give no comparison
of the two suprema.

\begin{proposition}\label{prop:gpu6}
At \(s=p=3\) there is no form with common directional order
strictly greater than \(3D/7\) at any weight \(1\le D\le153\).
\end{proposition}
\begin{proof}
For \(D\le126\) use \namedref{Proposition}{prop:three-test} below.
For \(D>126\) the required integer order \(t\) is at least 55,
since \(7t>3D\ge381\). For a fixed integer \(t\), the strict
inequality is equivalent to \(3D\le7t-1\).
For each \(55\le t\le66\) increase the weight, if necessary,
to \(D_t=\lfloor(7t-1)/3\rfloor\) by multiplication by a power
of \(y\). This preserves the three lower bounds since all three
orders of \(y\) are nonnegative. For \(t>66\) retain only the
order 66 and use \(D_{66}=153\). We include \(t=54\) as a
common check. It suffices to work with invariants by the
principal-unit reduction of \namedref{Section}{sec:r5descent}.
The following are the column counts \(n\) and directional ranks
\(r\) before imposing any additional power test.
\[
\begin{array}{c|rrrrrrr}
 t&54&55&56&57&58&59&60\\\hline
 D_t&125&128&130&132&135&137&139\\
 n&1044&1148&1178&1213&1324&1360&1402\\
 r&1044&1148&1178&1213&1324&1360&1402\\[4pt]
 t&61&62&63&64&65&66\\\hline
 D_t&142&144&146&149&151&153\\
 n&1530&1572&1614&1754&1796&1844\\
 r&1530&1572&1614&1754&1796&1844
\end{array}
\]
The total is \(18779\) columns. In each case full column rank
leaves only the zero vector. This remains true after extending
scalars to the algebraic closure, since a nonzero maximal minor
over the prime field stays nonzero there. The records allow reconstruction
by modular elimination without CUDA. An additional calculation
in \texttt{strict153.py} uses the independent invariant ring
presentation and ghost equations of
\namedref{Proposition}{prop:three-test}, with exponents of each of
the two weight-27 generators through five. It reproduces
both rows of counts at all thirteen weights.
\end{proof}

\section{Descent with all power conditions}
\label{sec:r5powerdescent}

An extraction from a lower slot of \(G\) handles the exponents
divisible by the characteristic. In this section
\(\rho_i^{\rm pow}\) denotes the supremum of \(t/D\) over nonzero
forms of weight \(D>0\) with all three orders at least \(t\ge0\) and
all tests \eqref{eq:r5power}. Put
\(\delta_i^{\rm pow}=1/2-\rho_i^{\rm pow}\).

\begin{lemma}\label{lem:r5powdesc}
In \namedref{Lemma}{lem:r5leading}, assume \(F_i\) has the three orders
at least \(t_i\). For each tested exponent \(e\ge2\), if \(F_i\)
satisfies \eqref{eq:r5power} at threshold \(t_i\) in a given
chart, then \(F_{i-1}\) satisfies it in the corresponding truncated
chart at threshold \(t_{i-1}=t_i-p^{i-1}r_i\).
\end{lemma}
\begin{proof}
Write \(P=p^{i-1}\), \(r=r_i\), \(e=p^v d\) with \(p\nmid d\),
and \(z=Z_0\), \(b=B_0\). Work first on \(g\ne0\), so
\(G=[g]U\) with \(U=(1,u_1,\ldots,u_{i-1})\),
\(u_h=G_h/g^{p^h}\).
If \(v\ge i-2\), the principal unit in length \(i-1\) satisfies
\(U^e=1\) after truncation, by the exponent bound proved above.
The substituted first vector in that length is therefore
\([g^e]Z\). Each first-vector weight \(m\) of \(F_{i-1}\) gives
a factor \(g^{em}\), with
\(m\ge\max(0,t_{i-1})\) by \namedref{Lemma}{lem:r5leading}.
Thus \(em\ge(e-1)t_{i-1}\), as required.

Suppose \(v<i-2\) and put \(j=i-1-v\), so \(j\ge2\).
We show that the slots of \(U^e\) below \(i-1\) are independent
of \(u_j\), and that its last slot is
\begin{equation}\label{eq:r5ram}
 (U^e)_{i-1}=\left.(U^e)_{i-1}\right|_{u_j=0}
                         +\overline d\,u_j^{p^v},
\end{equation}
with \(\overline d\) the image of \(d\) in \(k\).
Let \(I_h\) be the ideal of vectors with slots below \(h\) zero,
with \(I_h=0\) for \(h\ge i\).
We use \(I_h I_\ell\subset I_{h+\ell}\) and
\(pN=V(\Phi N)\), where \(V\) shifts a vector by one slot
and \(\Phi\) raises the slots to the \(p\)-th power.
These filtration identities can be checked over the perfect
closure of the fraction field of the slot variables. There
\(I_h=p^h\mathrm W_i\) by the shift identity and bijectivity of
Frobenius, and the inclusion of the original domain induces an
injection on Witt vectors by coordinates.

Set \(U'=U|_{u_j=0}\) and \(U/U'=1+N\).
Then \(N\in I_j\) and \(N_j=u_j\), since multiplication by
a principal unit acts trivially on \(I_j/I_{j+1}\).
The binomial expansion yields
\((1+N)^d\equiv1+dN\bmod I_{j+1}\).
For \(M\in I_h\), \(h\ge2\), all terms involving \(M^2\) or
higher powers lie in \(I_{2h}\subset I_{h+2}\), hence
\[
 (1+M)^p\equiv1+pM\pmod {I_{h+2}}.
\]
The shift identity carries the slot \(M_h\) to \(M_h^p\) at
index \(h+1\). Starting at \(h=j\) and iterating \(v\) times
shows that \((U/U')^e\) differs from \(1\) only in the last
slot, by \((\overline d\,u_j)^{p^v}=\overline d\,u_j^{p^v}\).
Multiplying back by \((U')^e\) proves \eqref{eq:r5ram}.

It follows that \(A=G^e Z\) has earlier slots independent of
\(G_j\), and the term of positive \(G_j\)-degree in its last slot is
\[
 z^P g^{eP}\overline d\,(G_j/g^{p^j})^{p^v}
          =\overline d\,z^P g^{(e-1)P}G_j^{p^v}.
\]
Here \(p^{j+v}=P\). These equalities of polynomial coefficients,
obtained after inverting \(g\), hold in the original polynomial
ring by injectivity. In the chosen chart the degree-\(r\) part
in the last slots of \(A,B\) is, up to sign,
\[
 F_{i-1}^{(A,B)}(A_{<},B_{<})
                 (b^P A_{i-1}-A_0^P B_{i-1})^r
\]
by \namedref{Lemma}{lem:r5leading}. Thus the coefficient of
\(G_j^{r p^v}\) after substitution is, up to sign,
\[
 F_{i-1}^{(A,B)}((G^e Z)_{<},B_{<})
             \big(\overline d\,b^P z^P g^{(e-1)P}\big)^r.
\]
Indeed \(B_{i-1}\) and all earlier slots in the substituted
pair are independent of \(G_j\). A lower-degree monomial has
\(A_{i-1}\)-degree at most \(r-1\) and hence \(G_j\)-degree
at most \((r-1)p^v\). Only the term \(b^{Pr}A_{i-1}^r\) of
the displayed power can supply the required degree.
If \(t_{i-1}>0\), then \(t_i=t_{i-1}+Pr>0\). Divisibility by
\(g^{\lceil(e-1)t_i\rceil}\) holds coefficient by coefficient
in the independent variable \(G_j\). Since \(\overline d\,b^Pz^P\)
has \(g\)-order zero, the coefficient formula gives
\[
 v_g\!\left(F_{i-1}^{(A,B)}((G^e Z)_{<},B_{<})\right)
 \ge\lceil(e-1)t_i\rceil-(e-1)Pr
 =\lceil(e-1)t_{i-1}\rceil.
\]
A nonpositive target follows from polynomiality.
\end{proof}

\begin{corollary}\label{cor:r5powgap}
\namedref{Theorem}{thm:r5descent}, including its extended limit formula,
holds with every \(\delta_i\) replaced by \(\delta_i^{\rm pow}\).
The same conclusion holds for any fixed subset of the tested
exponents, used at all lengths.
\end{corollary}
\begin{proof}
Pass to an invariant as in \namedref{Section}{sec:r5descent}.
\namedref{Lemma}{lem:r5powdesc} yields the same descending thresholds
with every specified power condition. Hence \eqref{eq:r5defect}
holds with the new gaps. Explicitly, at \(D_i>0\) and \(t_i\ge0\)
we have \(t_i/D_i\le\rho_i^{\rm pow}\) by definition. If \(t_i<0\),
the inequality \(t_i\le\rho_i^{\rm pow}D_i\) is automatic, and
when \(D_i=0\) it follows from \(t_i\le\tau(F_i)=0\).
The bundle estimates depend only on the
invariant and are unchanged. At length one the power tests follow
from the ordinary orders by Teichm\"uller scaling. At length two
they are also automatic, since \(U_G^e V\) has positive slot
\(\overline e\,u_1+V_1\), which does not increase the input weight.
In particular the first two gaps agree with the ordinary ones.
All gaps are positive by comparison with the ordinary problem and
are nonincreasing by pullback along truncation. This proves the
inequalities by the same two-level estimate. If the gaps tend to
zero, the limit argument of \namedref{Theorem}{thm:r5descent} applies
unchanged. If their limit is positive, both the asserted limit
and the supremum are infinite.
\end{proof}

\section{Two square conditions in the full weight space}
\label{sec:joint-sparsity}

Keep the notation of \namedref{Section}{sec:square-rank}. Here \(p\) is
an odd prime, \(m=s-1\ge1\), \(D\ge s^6p^m\) an integer,
\(B_0>0\) fixed and \(\varepsilon>0\). The asymptotic statements
below are for \(s\to\infty\). Write \(\mathcal H_D\) for the entire
space of slot polynomials of weight \(D\), corresponding to
\(L=mD\), and put \(Q_2=(1/2-2B_0\varepsilon)D\) as before.
Let \(\mathcal Z_D\subseteq\mathcal H_D\) consist of the forms with
\[
 v_{G_0}F(G^2,Y)\ge Q_2,\qquad v_{G_0}F(X,G^2)\ge Q_2 .
\]
The square is a Witt square in both expressions. We estimate the
joint rank using two independent changes of basis in each block.
This estimate requires neither a directional order nor a bound on
the energy.

Define
\[
 \mathcal J_m=\{1\le i\le m/2:
                 \lfloor\log_2(m/i)\rfloor\text{ is odd}\},
 \qquad w=\sum_{j=1}^m p^j .
\]
Thus \(\mathcal J_m\) is the union, over \(h\ge0\), of the
integer points of \((m/4^{h+1},m/(2\cdot4^h)]\).
In particular \(|\mathcal J_m|=m/3+O(\log(m+1))\) by summing
the interval lengths and allowing one rounding error per nonempty
scale.

\begin{theorem}[Exponential sparsity at full weight]\label{thm:full-sh}
For every \(0\le\theta\le1\),
\[
 \frac{\dim\mathcal Z_D}{\dim\mathcal H_D}
 \le(2m+1)(1+1/D)
 \frac{(1+4\theta B_0\varepsilon+4w/D)^{2m}}
      {((1-\theta/2)(1+\theta))^{2|\mathcal J_m|}} .
\]
In particular, if \(D\ge s^6p^m\) and \(\varepsilon\to0\), then
\[
 \frac{\dim\mathcal Z_D}{\dim\mathcal H_D}
 \le \exp\bigl(-(\tfrac23\log(9/8)-o(1))m\bigr).
\]
There is still exponential decay whenever
\(\limsup \varepsilon<1/(24B_0)\).
\end{theorem}

\begin{proof}
We first explain how to use all the dyadic intervals at once in
\namedref{Lemma}{lem:sr-reflect}. For each integer \(1\le j\le m\)
let \(h(j)\ge0\) be the unique integer satisfying
\(m/4^{h(j)+1}<j\le m/4^{h(j)}\).
Put \(\zeta=1/(10m^2)\) and use secondary weights
\(p^j w_j\) with
\[
   w_j=-4h(j)j+
    \begin{cases}
       -1-\zeta j^2&j\in\mathcal J_m,\\
       -2-\zeta j^2/2&j\notin\mathcal J_m .
    \end{cases}
\]
For \(a+b=j\), \(a,b>0\), the difference
\(w_j-w_a-w_b\) is strictly positive if either summand lies
in a different interval \((m/4^{h+1},m/4^h]\) from \(j\).
Indeed the linear terms contribute at least four, and the
remaining terms contribute at least \(-2.05+2\).
If both summands belong to the interval of \(j\), then \(j\)
lies in its upper half. If at least one summand also belongs to
the upper half, its two constant terms together with the other
summand contribute at most \(-3\). Thus \(w_j>w_a+w_b\).
Otherwise the difference is \(\zeta(a-b)^2/2\).
We have equality precisely when \(a=b\in\mathcal J_m\).
For \(i\in\mathcal J_m\), doubling moves \(i\) from the lower
half of its interval to the upper half of the same interval,
so \(2i\notin\mathcal J_m\). Thus the pairs \((i,2i)\) are
disjoint.

Use this same filtration, energy first and secondary weight
second, on the positive slots of both normalized vectors.
The two associated graded maps are respectively the shear map
of \namedref{Lemma}{lem:sr-reflect} on the first vector and the identity
on the second, and the same two maps in the opposite order.
They are injective on the ambient polynomial ring. A basis of
joint solutions adapted to this one filtration therefore gives
independent leading parts meeting both graded requirements.
Fixing both sets of pair degrees and unpaired exponents as in
that lemma, take the tensor product of the two bases there.
Each pair of opposite orders in the first vector is tested using
the basis in that vector, with coefficients in the second basis.
There is no cancellation since the coefficients in the latter
basis are independent. The same argument applies with the vectors
exchanged. Hence all four bounds are coordinate subspaces in one
basis. In the block of first weight \(k\), the dimension is
bounded by the number of pairs \((u,v)\) with
\[
   X_+(u)\le k,\quad Y_+(v)\le D-k,\quad
   R(u)\le2k-Q_2,\quad R(v)\le2(D-k)-Q_2,
\]
where
\[
 R(u)= X_+(u)+\sum_{i\in\mathcal J_m}p^{2i}
              \left(u_{2i}-\left\lfloor u_i/(2p^i)\right\rfloor\right)
\]
and \(R(v)\) is the same expression with \(v\) in place of \(u\).
Weight the two original inequalities by \(1-\theta\) and the
two reflected inequalities by \(\theta\), sum, and replace each
floor by its argument. This weakens the inequalities because
the floors are subtracted. For each pair the correction is
\(\theta(p^{2i}u_{2i}-p^iu_i/2)\) in the first vector and
the same expression in \(v\) in the second. The combined right
side is \((1-\theta)D+\theta(2D-2Q_2)\). We obtain
\[
 \sum_{j=1}^m c_jp^j(u_j+v_j)\le(1+4\theta B_0\varepsilon)D,
 \qquad
 c_j=\begin{cases}
 1-\theta/2 & j\in\mathcal J_m,\\
 1+\theta & j\in 2\mathcal J_m,\\
 1 & \text{otherwise}.
 \end{cases}
\]
Here \(2\mathcal J_m=\{2i:i\in\mathcal J_m\}\).

The boxes starting at the indicated positive exponent vectors
in the rescaled coordinates \(p^ju_j,p^jv_j\) have side lengths
\(p^j\) and common volume \(V_*=\prod_{j=1}^m p^{2j}\).
Each box increases the last linear form by at most \(4w\).
All boxes are disjoint if half-open, and dilation of each
coordinate by \(c_j\) computes the volume of the enlarged simplex.
There are at most \(D+1\) blocks. This gives
\[
 \dim\mathcal Z_D\le
 \frac{(D+1)((1+4\theta B_0\varepsilon)D+4w)^{2m}}
      {(2m)!\,V_*\,\prod_{j=1}^m c_j^2}.
\]
For all forms, omit the exponent of \(Y_0\) and include that of
\(X_0\) with side length one. Rounding down shows that the boxes
cover the simplex of dimension \(2m+1\) and size \(D\), whence
\(\dim\mathcal H_D\ge D^{2m+1}/((2m+1)!\,V_*)\).
Since each pair contributes \((1-\theta/2)^2(1+\theta)^2\)
to \(\prod_jc_j^2\), division proves the finite inequality.
Now \(w/D\le mp^m/D\le s^{-5}\). At \(\theta=1/2\) the
product \((1-\theta/2)(1+\theta)\) equals \(9/8\).
The logarithm of the upper bound is
\[
 O(\log m)+2m\log(1+2B_0\varepsilon+4w/D)
     -2|\mathcal J_m|\log(9/8)
 =-\tfrac23 m\log(9/8)+o(m)
\]
when \(\varepsilon\to0\). Finally for
any \(\varepsilon_0<1/(24B_0)\) the derivative at \(\theta=0\) of
\[
 \log(1+4\theta B_0\varepsilon_0)
    -\tfrac13\log((1-\theta/2)(1+\theta))
\]
is \(4B_0\varepsilon_0-1/6<0\). Choose \(\varepsilon_0\) above
the limit superior, and take \(\theta>0\) fixed sufficiently
small. The last assertion follows.
\end{proof}

\section{Many powers on the same diagonal}
\label{sec:many-diagonal}

The reflected bound uses two points on each of several lines.
For many powers we will obtain a single exact formula on a larger
box, and two bounds on the original graded box. The argument works
in positive characteristic. It uses restriction to a diagonal
and division by its equation.

\subsection{Ordinary orders on a box}

For nonnegative integers \(N_1,\ldots,N_l\), \(l\ge1\), let
\(\mathcal B(N)\) be the polynomials over a field \(K\) in
\(t_1,\ldots,t_l\) of degree at most \(N_i\) in \(t_i\).
Fix distinct \(c_1,\dots,c_q\in K\). Write \(\mathcal B(N;b)\)
for the subspace having ordinary order at least \(b_j\) at
\((c_j,\ldots,c_j)\), for each \(j\). Here the \(b_j\) are
nonnegative integers, and order means least total degree in the
translated variables. Put \(x_+=\max(x,0)\), and define
\[
 T=\sum_i N_i,\qquad
 a_e=[z^e]\prod_i(1+z+\cdots+z^{N_i}),\qquad a_{-1}=0 .
\]
\begin{lemma}[Diagonal orders]\label{lem:many-formula}
The numbers \(a_h-a_{h-1}\) are nonnegative for \(0\le h\le T/2\),
and
\begin{equation}\label{eq:many-formula}
 \dim\mathcal B(N;b)=\Phi_N(b):=
 \sum_{0\le h\le T/2}(a_h-a_{h-1})
 \left(T-2h+1-\sum_{j=1}^q(b_j-h)_+\right)_+ .
\end{equation}
\end{lemma}

\begin{proof}
We also prove that the space is spanned by products of factors
\(t_i-t_{i'}\) for \(i\ne i'\), \(t_i-c_j\), and \(t_i\).
Each product respects the degree bounds. At each point it has
at least the required number of vanishing factors, counting
only differences and factors centered at that point. For \(l=1\)
this follows by dividing by \(\prod_j(t_1-c_j)^{b_j}\) and using
the monomial basis for the quotient. This gives the formula too.

Assume the spanning claim and formula for \(l-1\) variables
with arbitrary capacities. For \(l\ge2\), restrict to
\(t_1=t_2\), thereby replacing the
first two bounds by \(N_1+N_2\). The image lies in the space with
these merged bounds and the same required orders. It is the entire
space by induction on the number of variables. Indeed, in each
spanning product there, distribute all occurrences of the merged
variable between \(t_1\) and \(t_2\) within their two capacities.
No difference in that product involves the merged variable twice,
so this lifts the product and preserves its indicated vanishing
factors. The kernel consists of \(t_1-t_2\) times the space with
the first two bounds reduced by one and orders \((b_j-1)_+\).
Indeed the kernel of substitution \(t_1=t_2\) in the full
polynomial ring is the principal ideal \((t_1-t_2)\).
Divisibility follows from polynomial division. Multiplication
increases both individual degrees and each order by exactly one,
since leading homogeneous parts multiply without zero divisors.
The kernel is zero when either bound is zero.

Repeating on the kernel terminates since at every step
\(\min(N_1,N_2)\) decreases by one. At each step the dimension
is the dimension of the image plus that of the kernel. Lifting the
spanning products in the successive images and multiplying by the
extracted powers of \(t_1-t_2\) proves the spanning assertion and gives
a sum of dimensions in \(l-1\) variables. Its summands are indexed
by \(0\le u\le\min(N_1,N_2)\), with merged bound
\(N_1+N_2-2u\) and required orders \((b_j-u)_+\). After all
merges, a path with sum of indices \(h\) contributes the univariate
dimension in parentheses in \eqref{eq:many-formula}, truncated
at zero. To count paths, write \(P_d(z)=1+\cdots+z^d\). We have
\[
 P_v(z)P_w(z)=\sum_{u=0}^{\min(v,w)}z^u P_{v+w-2u}(z).
\]
Both sides have coefficient \(\min(e,v,w,v+w-e)+1\) for
\(0\le e\le v+w\). Iterating the identity gives one
\(z^h P_{T-2h}(z)\) per path. Taking the difference of coefficients
at \(h,h-1\) for \(0\le h\le T/2\) proves the path multiplicity
and the formula.
\end{proof}

\subsection{Weighted orders and Frobenius}

In characteristic \(p\), suppose \(c_j\in\mathbb F_p\) and
\(w_i\) are powers of \(p\), allowing one. Let
\(\mathcal B_w(M;b)\) impose the same conditions on variables
\(T_i\) with bounds \(M_i\), using least weighted degree with
weights \(w_i\) at each translated point. Define
\[
 N_i=w_i(M_i+1)-1,\qquad W=\prod_i w_i,\qquad
 \omega=\sum_i(w_i-1),\qquad N_* =\max_i N_i .
\]
\begin{lemma}[Frobenius comparison]\label{lem:many-frob}
Writing \(b+\omega\) for componentwise addition,
\begin{align}
 \Phi_N(b+\omega)&\le W\dim\mathcal B_w(M;b)\le\Phi_N(b),\label{eq:many-sandwich}\\
 \frac{\Phi_N(b)-\Phi_N(b+\omega)}{\prod_i(N_i+1)}
     &\le \frac{q\omega}{N_*+1}.\label{eq:many-loss}
\end{align}
\end{lemma}
\begin{proof}
Every polynomial in \(\mathcal B(N)\) has a unique expansion
\[
 \sum_{0\le e_i<w_i}\left(\prod_i t_i^{e_i}\right)
     f_e(t_1^{w_1},\ldots,t_l^{w_l}),\qquad f_e\in\mathcal B(M).
\]
At any indicated point \(t_i^{w_i}-c_j=(t_i-c_j)^{w_i}\).
If every \(f_e\) meets the weighted orders, the polynomial meets
the ordinary orders. Conversely, if it meets the orders raised
by \(\omega\), change the residue basis from \(\prod_i t_i^{e_i}\)
to \(\prod_i(t_i-c_j)^{e_i}\). This uses an invertible scalar
matrix. Distinct residues then have disjoint monomial supports
in the translated variables. Thus each new coefficient has
weighted order at least \(b_j+\omega-\sum_i e_i\ge b_j\).
Changing back preserves this bound, separately for each \(j\).
This proves \eqref{eq:many-sandwich}. Each path contribution
changes by at most \(q\omega\), and the number of paths is
\(a_{\lfloor T/2\rfloor}\le\prod_i(N_i+1)/(N_*+1)\), since
fixing all exponents except one of largest capacity determines
the remaining exponent at a given total degree.
\end{proof}

\subsection{Application to powers}

Use the notation of \namedref{Lemma}{lem:sr-reflect} with \(p\) odd.
Let \(J\) be either a nonempty interval as in that lemma or
the nonempty union \(\mathcal J_m\) of
\namedref{Section}{sec:joint-sparsity}. Write \(2J=\{2i:i\in J\}\).
For \(n>1\), \(Q_n\) denotes the required \(G_0\)-order after
substitution of \(G^n\). In the example at the end of this section
we use \(Q_n=((n-1)/2-B_0n\varepsilon)D\). In a block
of first weight \(k\), test the first vector against a finite set
\(\mathcal N\) of positive integers prime to \(p\), including
\(1\). Let \(H_1=k\) and let \(H_n=\lfloor nk-Q_n\rfloor\)
for \(n>1\), so \(H_n\) bounds the positive weight after the
substitution. A directional order is imposed separately by
discarding any forbidden \(k\). For \(i\in J\) fix the numbers
\(R_i=p^iu_i+2p^{2i}u_{2i}\) and all unpaired exponents, as
in that lemma. Let \(C\) be the unpaired positive weight plus
\(\sum_i R_i\), and put
\[
 M_i=\lfloor R_i/(2p^{2i})\rfloor,\qquad
 g=\min_{i\in J}p^{2i},\qquad w_i=p^{2i}/g .
\]
For each distinct value \(c\) attained by
\(c(n)=(n-1)/(2n)\in\mathbb F_p\), set
\[
 b_c=\max_{n\in\mathcal N:\ c(n)=c}
                  \left(\left\lceil (C-H_n)/g\right\rceil\right)_+ .
\]
\begin{theorem}[Joint power bound]\label{thm:many-powers}
On the associated graded block the simultaneous dimension in
the first vector is exactly \(\dim\mathcal B_w(M;b)\). In
particular it is at most \(\Phi_N(b)/W\), with error bounded
by \eqref{eq:many-loss} as a fraction of the unrestricted
box size. When both vectors are tested, multiply their two
bounds for each pair of blocks. Sum over all admissible
blocks to obtain an upper bound for the original simultaneous
dimension. The energy cutoff may be arbitrary.
\end{theorem}
\begin{proof}
Under the filtration used for the squares, the top of the
normalized \(n\)-th power sends
\[
 U_{2i}\longmapsto n Z_{2i}+\binom n2 Z_i^{2p^i}\quad(i\in J),
 \qquad U_j\longmapsto nZ_j\quad(j\notin 2J).
\]
Indeed multiply successively by the normalized input. The top
of each product is the sum over slot decompositions, by the
carry estimate in \namedref{Lemma}{lem:sr-reflect}. An equality of
secondary weights in a nontrivial split requires \(i+i=2i\),
and \(i\) itself has no such split. Thus only one or two factors
can contribute positive slots. This gives the displayed
coefficients by counting choices. The maps are injective
because \(p\nmid n\). A basis adapted to the common filtration
therefore gives independent leading parts meeting every test.

For a fixed \(R_i\), the integer \(u_{2i}\) varies from \(0\)
through \(M_i\), with \(u_i=R_i/p^i-2p^iu_{2i}\). Factoring
\[
 U_i^{u_i}U_{2i}^{u_{2i}}=U_i^{R_i/p^i}T_i^{u_{2i}},
 \qquad T_i=U_{2i}/U_i^{2p^i},
\]
identifies the free coefficients with those of the entire box.
For the transformed ratio the denominator is
\(n^{2p^i}Z_i^{2p^i}=n^2 Z_i^{2p^i}\), so that
\[
       T_i\longmapsto c(n)+\frac{Z_{2i}}{nZ_i^{2p^i}} .
\]
Consequently a translated exponent vector \(e\) gives positive
weight \(C-\sum_i p^{2i}e_i\), with no cancellation between
distinct vectors. In particular the bound on this weight is
equivalent to
\[
 \sum_i w_i e_i\ \ge\ \left\lceil(C-H_n)/g\right\rceil ,
\]
which is automatic for a nonpositive right side. This proves
the asserted description, including
the maximum when centers coincide. The two vectors have separate
variables and separate conditions. Choosing a basis adapted to
the solution space in each factor shows that their joint space
is the tensor product of those solutions. The energy is fixed on
each such block and the maps preserve these blocks. The dimension
bound follows from \namedref{Lemma}{lem:many-frob}.
\end{proof}

\subsection{The loss from many distinct centers}

For a common order \(b\), let \(\Phi_N^{(q)}(b)\) denote the
right side of \eqref{eq:many-formula} with \(q\) identical
entries. Define
\[
 U_N(b)=\sum_{b\le h\le T/2}(a_h-a_{h-1})(T-2h+1).
\]
For \(0\le b\le T/2\), telescoping gives
\[
 U_N(b)=\sum_{e=b}^{T-b}a_e-(T-2b+1)a_{b-1},
 \qquad \Phi_N^{(2)}(b)=\sum_{e=b}^{T-b}a_e .
\]
To verify the identities, a path of index \(h\) contributes one
coefficient in every degree \(h,\ldots,T-h\). Its contribution
to the central sum is its full length if \(h\ge b\), and
\(T-2b+1\) otherwise. This also equals its contribution with
two orders \(b\). The number of paths with \(h<b\) is
\(\sum_{h=0}^{b-1}(a_h-a_{h-1})=a_{b-1}\).
In particular the subtracted term is exactly the limiting loss
from adding centers to the two-point test on the ordinary
box. More precisely, for every \(b\ge0\) and \(q\ge1\),
\begin{equation}\label{eq:many-limit}
 U_N(b)\le\Phi_N^{(q)}(b)\le
 U_N\big((b-\lfloor T/q\rfloor)_+\big).
\end{equation}
Indeed all paths with \(h\ge b\) contribute their full length,
and a positive contribution from \(h<b\) requires
\(q(b-h)\le T-2h\le T\). For unequal orders use their minimum
for the upper bound and their maximum for the lower bound.

For instance, suppose there are two pairs with \(N_1=N_2=H\)
tending to infinity, \(\omega=o(H)\), the number of distinct
centers tends to infinity, and all the orders equal
\((\alpha+o(1))H\) uniformly for \(0<\alpha<1\).
Then the weighted graded fraction tends to \((1-\alpha)^2\),
whereas with just two such centers it tends to \(1-\alpha^2\).
In fact \(a_h=h+1\) for \(0\le h\le H\), whence
\(U_N(b)=(H-b+1)^2\) and
\(\Phi_N^{(2)}(b)=(H+1)^2-b(b+1)\) for \(0\le b\le H\).
Apply \eqref{eq:many-sandwich} and \eqref{eq:many-limit}
and divide by \((H+1)^2\).

These parameters occur in the Witt blocks. Fix \(m\ge6\),
take \(p\to\infty\), \(J=\{2,3\}\), \(M_3=p^m\),
\(M_2=H=p^2(M_3+1)-1\) and \(R_i=2p^{2i}M_i\).
Take all unpaired positive exponents zero and a pure base
power in the second vector. Put
\[
 C=R_2+R_3,\quad k=C-\lfloor\alpha p^4H\rfloor,\quad
 D=2k,\quad L=mD,\quad \varepsilon=p^{-2}.
\]
Here \(D\asymp p^4H\) meets the required size for large \(p\).
Here \(N_2=N_3=H\), since \(w_2=1\) and \(w_3=p^2\).
The powers \(1,\ldots,p-1\) give distinct centers, since
\(c(n)=(1-n^{-1})/2\) is injective on \(\mathbb F_p^\times\). For
\(2\le n\le p-1\) we have
\(H_n-k=\lfloor B_0 n\varepsilon D\rfloor=o(p^4H)\)
uniformly. Since \(g=p^4\) and \(\omega=p^2-1=o(H)\),
the preceding calculation applies.

With just one pair the graded
dimension is exactly \((M_i+1-\sum_c b_c)_+\), which vanishes
as soon as the sum exceeds \(M_i\). Distinct centers require
distinct nonzero residues of the powers modulo \(p\), so their
number is at most \(p-1\). These computations bound dimensions
after degeneration and give no lifting assertion for the original
Witt conditions.

\section{Sharp order of the joint density for two charts}
\label{sec:joint-density}

We now allow the energy cutoff to vary. In the notation of
\namedref{Section}{sec:square-rank}, fix \(B_0>A>0\), take
\(s=m+1\), \(P=(1/2-A\varepsilon)D\) and write
\(\mathcal V_L=\mathcal V,\ I(L)=\dim\mathcal V_L\).
For \(R\in\{2,3,\ldots\}\cup\{\infty\}\), let
\(\mathcal K_R(L)\) consist of those \(F\in\mathcal V_L\) with
\(\ord_X F,\ord_Y F\ge P\) and
\[
     v_{G_0}F(G^n,Y),\ v_{G_0}F(X,G^n)\ \ge\
       Q_n=\big((n-1)/2-B_0 n\varepsilon\big)D
                 \qquad(2\le n\le R).
\]
Set
\[
  \mathfrak d_R=\sup_{0\le L\le mD}
           \frac{\dim\mathcal K_R(L)}{I(L)},\qquad
  \ell_D=\#([P,D-P]\cap\mathbb Z),\qquad
  \tau_D=(\ell_D/D)\log m .
\]
The use of \(\ell_D\) handles arbitrarily narrow bands of allowed
weights, including an empty band.

\begin{theorem}[Two-chart density]\label{thm:joint-density}
Suppose \(s\to\infty,\ \varepsilon\log s\to0\), with odd primes
\(p\) and integers \(D\ge s^6p^{s-1}\). For every fixed finite integer \(R\ge2\),
\[
                     \mathfrak d_R\asymp_{A,B_0,R}\tau_D .
\]
For \(\ell_D>0\) we also have
\[
    \max\left\{\frac{\ell_D}{D},
           \frac{\tau_D}{1+\log(1/\tau_D)}\right\}
       \ll_{A,B_0}\mathfrak d_\infty
       \ll_{A,B_0}\tau_D .
\]
If \(\ell_D=0\) then all these spaces are zero.
The upper estimates require just the two directional orders
and the square condition in the first chart.
\end{theorem}

\subsection{The upper estimate}

\noindent\emph{Proof of the upper bounds in \namedref{Theorem}{thm:joint-density}.}
Let \(I_k\) denote the input dimension at \(X\)-weight \(k\),
so that \(I(L)=\sum_{k=0}^D I_k\). Call \(k\) central when
\(P\le k\le D-P\). For central \(k\) write \(K_k\) for the dimension surviving the
square in the first chart at weight \(k\). We show
\begin{equation}\label{eq:joint-slice}
                 K_k/I(L)\ll_{A,B_0}(\log m)/D
\end{equation}
uniformly in \(L,k\). For \(L\le D/4\), \(I_k\) is constant on
\([D/4,3D/4]\), which contains the central band eventually.
Indeed each of \(X_+(u),Y_+(v)\) is at most the energy
\(E(u,v)\le D/4\), so neither weight cap cuts the region on
that interval. The interval contains at least \(D/2-1\)
integer weights, whence \(K_k\le I_k\le I(L)/(D/2-1)\).
Write \(B=L/(2m)\),
\(d=D/(2B)\) for the other cutoffs. For \(d\ge\log m\), the proof
of \namedref{Theorem}{th:sr-main} in the case \(C_0=0\) gives that
\(I_k\) is at most a constant times every \(I_{k'}\) with
\(|k'-D/2|\le D/(4\log m)\). The bound follows by summation.

It remains to consider \(1\le d<\log m\). Use the notation of
\namedref{Lemma}{lem:sr-drift} for the caps \(q=k/B,\ r=(D-k)/B\),
the continuous region \(\mathcal C\) and the tilted variables.
Here \(|q-d|,|r-d|\le2A\varepsilon d=o(1)\) uniformly.
Let \(\beta\in[0,1]\) be the tilt in \namedref{Lemma}{lem:sr-tilt},
and put \(h=\int_0^q e^{-\beta x}dx\),
\(\delta=e^{-\beta q}\), \(a=1-\delta\), \(N=m\delta\).
Thus \(h\ge1-e^{-q}\gg1\), and \(N\ge m e^{-q}\gg1\)
since \(q\le\log m+o(1)\).
Let \(v_*\) be the box volume in that proof. We claim that
there are constants \(c_1,c_2>0\) such that
\begin{equation}\label{eq:joint-match}
 \frac{I(L)v_*}{\operatorname{vol}(\mathcal C)}
     \ge c_1 B/N,\qquad
 \frac{K_k v_*}{\operatorname{vol}(\mathcal C)}
     \ll \exp(-c_2 N).
\end{equation}

For the first inequality decrease \(k\) by a nonnegative integer
\(j\le c_3B/N\), with \(c_3\) a sufficiently small constant.
The new second cap is larger and the first loses at most \(c_3/N\).
Under the tilted independent law, the probability that the first
maximum is in \((q-c_3/N,q]\) is at most
\[
               m(c_3/N)e^{-\beta q+\beta c_3/N}/h
                        =c_3e^{\beta c_3/N}/h.
\]
By \namedref{Lemma}{lem:sr-tilt}, we can make this loss at most \(1/2\)
under uniform volume in \(\mathcal C\). Thus rounding down gives
\(I_{k-j}v_*\ge\operatorname{vol}(\mathcal C)/2\) for every such
\(j\). Summing proves the first bound.

For the second inequality take \(J=[N/5,N/4]\cap\mathbb Z\) when
\(N\) exceeds a sufficiently large absolute constant. The smaller
values of \(N\) are covered by enlarging the implicit constant,
using the box upper estimate of \namedref{Lemma}{lem:sr-drift}.
We strengthen the spacing estimate for this choice to
\[
 \Pr_{\mathcal C}\left(
    \sum_j z_j+\sum_{i\in J}(z_{2i}-z_i/2)
                     \le q+h/500\right)\ll e^{-c_2N}.
\]
Indeed, by \namedref{Lemma}{lem:sr-tilt} we may prove the estimate in
the independent tilted law. Use the exponential representation
of \namedref{Lemma}{lem:sr-spacing}. Explicitly, let \(E_j\) be
independent exponential variables of mean one and set
\(S'_j=\sum_{\ell=1}^j E_\ell\), \(v_j=S'_j/(\delta S'_{m+1})\).
For \(g_a(t)=\log(1+at)/a\), with \(g_0(t)=t\), the spacings are
\(z_j=h(g_a(v_{j+1})-g_a(v_j))\) and the maximum is
\(\sum_j z_j=q-hg_a(v_1)\). Outside a set of probability
\(O(e^{-c_2 N})\), we have
\[
 \begin{gathered}
 0.98m\le S'_{m+1}\le1.02m,\qquad
 E_1\le N/2000,\qquad S'_{\lfloor N/2\rfloor+1}\le0.56N,\\
 \sum_{i\in J}E_{2i+1}\ge0.98|J|,\qquad
 \sum_{i\in J}E_{i+1}\le1.02|J| .
 \end{gathered}
\]
For each sum of \(l\) independent mean-one exponentials, the
probability of exceeding \((1+\delta)l\) is at most
\(\exp(-l(\delta-\log(1+\delta)))\), by applying Markov's
inequality to the exponential of the sum with parameter
\(\delta/(1+\delta)\). The same bound for the lower tail holds
with \(-1<\delta<0\), by the identical argument. Together with
\(\Pr(E_1>x)=e^{-x}\) and \(|J|\ge0.045N\) for \(N\) large,
these estimates give the assertion by a union bound.

On this event the arguments of \(g_a\) used in the selected
spacings are at most \(0.56/0.98<3/5\), so \(5/8\le g_a'\le1\).
Since \(g_a(t)\le t\) and
\(v_1\le 1/(2000\cdot0.98)<1/1000\), the first maximum
exceeds \(q-h/1000\). Also
\(v_{j+1}-v_j=E_{j+1}/(\delta S'_{m+1})\), so the mean value
theorem gives
\[
 \sum_{i\in J}(z_{2i}-z_i/2)\ge
 h\frac{((5/8)0.98-0.51)|J|}{1.02N}>h/250 .
\]
This proves the claimed probability estimate. For the grid,
\namedref{Lemma}{lem:sr-reflect} gives the same reflected linear bound
with upper endpoint \(q+(k-Q_2)/B\), after dropping the floors.
Here \((k-Q_2)/B\le2(A+2B_0)\varepsilon d=o(1)\). The boxes
and subsequent contraction in \namedref{Lemma}{lem:sr-drift} increase
the endpoint by at most \(2w/B=o(1)\), and their volume factor
tends to one. Since \(h\gg1\), the enlarged endpoint is eventually
at most \(q+h/500\), as needed in \eqref{eq:joint-match}.

Dividing the two bounds in \eqref{eq:joint-match} gives
\(K_k/I(L)\ll N e^{-c_2 N}/B\ll(\log m)/D\).
This proves \eqref{eq:joint-slice}. Both directional orders
restrict the input to the central band, so summing proves the
upper estimates of \namedref{Theorem}{thm:joint-density}.
\hfill\(\square\)

\subsection{The lower estimates}

\noindent\emph{Proof of the lower bounds in \namedref{Theorem}{thm:joint-density}.}
We use the common energy count of OpenAI
\cite[Lemma~3.2, p.~13]{OpenAI} in its homogeneous form for an
individual first weight as in Yao \cite[Prop.~3.1, pp.~6--9]{Yao}. For a positive parameter \(b=O(\log m)\),
take
\[
         d=\log m+b,\qquad L=mD/d,\qquad B=L/(2m).
\]
Write \(C_\infty\) for the number of pairs \(u,v\) of positive-slot
exponent vectors with \(E(u,v)\le L\), before either cap is imposed.
For their uniform law,
\begin{equation}\label{eq:joint-tail}
        \Pr(X_+(u)>Bz)\le 2m e^{-z}\qquad(z\ge0)
\end{equation}
for all large \(m\), and similarly for \(Y_+\).
Indeed on the energy simplex a single unsorted coordinate in the
two-cube description has tail \((1-z/(2m))_+^{2m}\).
The maximum of the first \(m\) such coordinates gives the first
normalized weight. For the lattice upper bound take the boxes
of \namedref{Section}{sec:cut} and increase the energy bound by
\(\mu=2\sum_{i=1}^m ip^i\). With \(\lambda=\mu/L=O(m^{-5}\log m)\),
the ratio is bounded by
\[
 (1+\lambda)^{2m}m\left(1-\frac{z}{2m(1+\lambda)}\right)_+^{2m}
 \le (1+\lambda)^{2m}m e^{-z/(1+\lambda)}.
\]
It suffices to take \(z\le2m\), since the actual event is empty
above this value. On this interval the ratio of the last bound
to \(m e^{-z}\) is at most
\(\exp(2m\lambda+z\lambda/(1+\lambda))\le\exp(4m\lambda)\le2\)
for large \(m\). This gives \eqref{eq:joint-tail}.
The second moment estimate in \namedref{Lemma}{lem:max} yields
\[
 I(L)/C_\infty=\mathbb E(D-X_+-Y_++1)_+
             \ll B(1+b).
\]
Indeed divide by \(B\) and bound the positive part by
\(2b+|X_+/B-\log m|+|Y_+/B-\log m|+1/B\).

At each central \(k\) both caps are at least \(B(d-2A\varepsilon d)\).
Thus \(I_k\ge C_\infty(1-4e^{-b+2A\varepsilon d})\).
After substituting the \(n\)-th power in the first vector,
a violating monomial of positive weight \(X_+\) in that vector
must have
\[
 X_+> nk-Q_n\ge D/2+(B_0-A)n\varepsilon D .
\]
The energy bound is preserved, and the two base powers are
uniquely determined by the remaining exponents because the two
weights are fixed at \(nk,D-k\). The same statement holds in
the second vector. Thus by \eqref{eq:joint-tail}, summing the
possible coefficients in the two tests costs at most
\[
          4C_\infty e^{-b}
           \sum_{n=2}^{R} e^{-2(B_0-A)n\varepsilon d}.
\]
Each condition is linear and blocks for different \(k\) are
independent. For fixed \(R\), take \(b=\log(32R)\).
As \(\varepsilon d\to0\), the two cap losses together cost
at most \(8e^{-b}C_\infty\), and the power tests cost at most
\(4(R-1)e^{-b}C_\infty\). Their sum is at most
\((4R+4)C_\infty/(32R)< C_\infty/2\), so at least
\(C_\infty/2\) dimensions survive in every central block. Dividing the sum by \(I(L)\)
gives the lower bound \(\gg \ell_D/B\gg\tau_D\).

For all powers the binary subspace at \(L=0\) already gives
\(\mathfrak d_\infty\ge\ell_D/(D+1)\), since \(nk\) and
\(n(D-k)\) are both above \(Q_n\) centrally. This suffices also
for the logarithmic lower bound if \(\varepsilon\le m^{-2}\),
because \(\ell_D/D\le 2A\varepsilon+1/D\) then implies
\(\log(1/\tau_D)\gg\log m\) whenever \(\ell_D>0\).
Otherwise \(\ell_D/D\sim2A\varepsilon\), and we can take
\[
       b=\log\left(\frac{32(1+(B_0-A)^{-1})}
                               {\varepsilon\log m}\right)
                       =O(\log m).
\]
Now the sum over all \(n\ge2\) is at most
\(1/(2(B_0-A)\varepsilon d)\) by comparison with the integral
from zero to infinity. Write \(\Delta=B_0-A>0\).
The relative cost of these equations is therefore bounded by
\[
 \frac{2e^{-b}}{\Delta\varepsilon d}
   =\frac{\log m}{16(1+\Delta)d}\le\frac1{16}.
\]
The cap losses are \(o(1)\) since \(b\to\infty\) and
\(\varepsilon d=o(1)\), again leaving at least \(C_\infty/2\)
dimensions per central block. Since
\(\tau_D\sim2A\varepsilon\log m\), we have
\(b=\log(1/\tau_D)+O_{A,B_0}(1)\). Dividing by the estimate
for \(I(L)\) and using \(\ell_D/B=2d\ell_D/D\ge2\tau_D\) gives
\(\mathfrak d_\infty\gg\tau_D/(1+\log(1/\tau_D))\).
An empty central band leaves no possible first weight.
\hfill\(\square\)

\section{The exact limiting profile at length two}
\label{sec:gini}

The different powers of a prime can be assigned different quotas
in each chart. We solve the resulting weighted optimization at
length two. The local argument is elementary. Its height application
uses \namedref{Theorem}{thm:quota}, hence the external one-target
obstruction. We give a two-slot argument for prescribed values
independent of the external generic span lemma.

\subsection{A support function for simultaneous power orders}
Use the three charts \(C_0,C_1,C_2\) of
\namedref{Theorem}{thm:active-height} at length two. In chart \(i\)
write \(F_i(U,V)=F(C_i(U,V))\), and for a nonzero polynomial
over a field \(k\) of characteristic \(p\) set
\[
 \nu_{i,1-1/e}(F)=e^{-1}v_{G_0}\big(F_i(G^e,V)\big)
       \quad(1\le e<p),\qquad
 \nu_{i,1}(F)=\ord_U F_i.
\]
Here \(G,V\) are independent Witt vectors. For \(e<p\) the
substitution is injective, since its first two slots are
\(G_0^e,eG_0^{p(e-1)}G_1\) and are algebraically independent.
The orders are additive on products.

For each \(i\) choose a probability distribution on
\(\Lambda_p=\{1\}\cup\{1-1/e:1\le e<p\}\). Write \(\lambda_i\)
for a variable with this distribution and \(\lambda_i'\) for
an independent copy. Put
\[
 h_i(t)=\Pr(\lambda_i\ge t),\qquad
 M=\sum_{i=0}^2\int_0^1 h_i(t)^2\,dt
   =\sum_{i=0}^2\mathbb E\min(\lambda_i,\lambda_i').
\]
Indeed the event that both variables are at least \(t\) has probability
\(h_i(t)^2\). Integrating the indicator gives their minimum.
Define
\[
 \mathcal P_p=\sup_{D,F}\frac1D
                     \sum_{i=0}^2\mathbb E\,\nu_{i,\lambda_i}(F),
\]
over nonzero homogeneous two-slot forms of positive weight \(D\).

\begin{theorem}[Weighted power orders]\label{thm:gini-support}
For all such distributions and all primes,
\[
 \max\{1,\sqrt{M/2}\}\le\mathcal P_p
 \le\max\{1,\sqrt{(1/2+1/(4p))M}\}.
\]
In particular \(\mathcal P_p\) tends to \(\max\{1,\sqrt{M/2}\}\)
for fixed distributions as \(p\to\infty\).
The bounds also hold for distributions depending on \(p\).
\end{theorem}

\subsection{A family of local weights and a resultant inequality}

We can restrict the supremum to the ring
\(R=k[x,y,L]\) of \namedref{Lemma}{lem:global-invariants},
where \(X=(x,u)\), \(Y=(y,v)\), \(L=y^pu-x^pv\) and
\(\mathrm{wt}(L)=2p\). Indeed the formal translation in that
lemma is simultaneous multiplication by the principal unit
\((1,\alpha)\). In every chart multiplication commutes with the
coordinate change. In the test at \(e<p\), replacing \(G\) by
\(G(1,\alpha/e)\) and \(V\) by \(V(1,\alpha)\) gives precisely
the translated test, since \((1,\alpha/e)^e=(1,\alpha)\).
The base \(G_0\) does not change. Each coefficient in \(\alpha\)
therefore retains all tested divisibilities. The highest nonzero
coefficient is invariant, has the original weight and retains the
ordinary orders as well.

Write \(\ell_0=x,\ell_1=y,\ell_2=x+y\),
\(L_0=L_1=L,\ L_2=L-y^pB_p(x,y)\), as in
\namedref{Lemma}{lem:global-orders}. For \(F\in R\) write
\(F=\sum_j c_{i,j}(x,y)L_i^j\) and extend the orders to
\(0\le t\le1\) by
\begin{equation}\label{eq:gini-order}
             \nu_{i,t}(F)=\min_j\{v_{\ell_i}(c_{i,j})+ptj\}.
\end{equation}
Here \(v_{\ell_i}\) counts factors of \(\ell_i\), with value
infinity at zero. At \(t=1\) the formula follows from the cited
lemma. At \(t=1-1/e\), the lowest term of \(L_i\) after substitution
is, up to sign, \(eV_0^pG_0^{p(e-1)}G_1\).
Distinct \(j\) give distinct powers of \(G_1\) at the least order.
This proves agreement with the power definitions. At intermediate
weights these are still additive orders, by multiplication of
the nonzero initial forms in the independent variables of each chart.

For any such nonzero \(F\) let
\(m_{i,F}(t)=p^{-1}(d/dt)\nu_{i,t}(F)\) off the finitely many
breakpoints. Values at breakpoints do not matter. By
\eqref{eq:gini-order} these are nonincreasing integer step
functions between zero and \(\deg_L F\).

\begin{lemma}[A resultant at all slopes]\label{lem:gini-resultant}
Let \(F,G\) be relatively prime homogeneous forms in \(R\)
of weights \(D,D'\) and fibre degrees \(n=\deg_L F>0\) and
\(m=\deg_L G\). Suppose \(F\) has no nonconstant binary factor.
Then
\[
 \sum_i\left(n\nu_{i,0}(G)
        +p\int_0^1 m_{i,F}(t)m_{i,G}(t)\,dt\right)
       \le mD+nD'-2pmn .
\]
\end{lemma}
\begin{proof}
The Sylvester resultant is a nonzero homogeneous binary form of
degree \(mD+nD'-2pmn\), unchanged up to sign by translation
from \(L\) to \(L_i\), as shown in
\namedref{Lemma}{lem:weighted-resultant}. Fix \(i\). For a coefficient
of index \(j\) in \(F\), its \(\ell_i\)-valuation is at least
\[
 \max_{0\le t\le1}\{\nu_{i,t}(F)-ptj\}
  =\nu_{i,0}(F)+p\int_0^1(m_{i,F}(t)-j)_+\,dt .
\]
Indeed the slope of the expression in braces decreases, so the
maximum accumulates exactly its positive slopes starting at zero.
The same holds for \(G\), and \(\nu_{i,0}(F)=0\) by primitivity.

In a determinant term, a row of shift \(r\) and column \(j\)
uses the coefficient of index \(j-r\). At each fixed \(t\)
write \(a=m_{i,F}(t)\), \(b=m_{i,G}(t)\) and \(q=a+b\).
The integrand contributed by an \(F\)-row is
\[
          (a+r-j)_+\ge (q-j)_+-(b-r)_+ .
\]
For a \(G\)-row interchange \(a,b\). The columns run through
\(0,\ldots,m+n-1\), the \(F\)-row shifts through \(0,\ldots,m-1\),
and the \(G\)-row shifts through \(0,\ldots,n-1\).
Since \(a\le n,\ b\le m\), summation gives at least
\[
           q(q+1)/2-b(b+1)/2-a(a+1)/2=ab.
\]
The constant contributions of the \(G\)-rows give \(n\nu_{i,0}(G)\).
Integrate, multiply the integral by \(p\), and take the minimum over
the determinant terms. This gives the asserted local lower bound for
the resultant valuation. Summing at the three relatively prime linear
factors proves the claim.
\end{proof}

\begin{proof}[Upper bound in \namedref{Theorem}{thm:gini-support}]
Factor over an algebraic closure. Each factor can be taken homogeneous
by comparing the smallest and largest weights of the factors of a
homogeneous product. Binary factors contribute at most their weight,
since their three orders merely count the distinct linear factors
\(\ell_i\) with multiplicity. For a nonbinary irreducible \(F\) of
weight \(D\) and fibre degree \(n\), take
\[
 G=x(x+y)\left(\frac{\partial}{\partial x}
                   -x^{p-1}y^p\frac{\partial}{\partial L}\right)F .
\]
By the derivation argument of \namedref{Theorem}{thm:vector}, \(G\ne0\)
is relatively prime to \(F\), has weight \(D+1\) and fibre degree
at most \(n\). In fact
\(\nu_{i,t}(G)\ge\nu_{i,t}(F)\) for every \(0\le t\le1\).
Differentiating a binary coefficient loses at most one at \(x,x+y\)
and nothing at \(y\). Differentiating \(L_i\) loses at most \(pt\)
and gains \(p-1\) at \(x,x+y\) and \(p\) at \(y\).
The prefactor restores the possible loss of one.

We explain how to compare the integrals even though the derivatives
need not be ordered. For \(a=m_{i,F}\) one has
\(a(t)=\sum_{j=1}^n\mathbf 1_{t<r_j}\) almost everywhere for
some \(r_j\in[0,1]\), since \(a\) is nonincreasing with integer
values. Integration gives
\[
 \begin{aligned}
 n\nu_{i,0}(G)+p\int_0^1 a(t)m_{i,G}(t)\,dt
   &=\sum_{j=1}^n\nu_{i,r_j}(G)
     \ge\sum_{j=1}^n\nu_{i,r_j}(F)
      =p\int_0^1a(t)^2\,dt .
 \end{aligned}
\]
Here \(\nu_{i,0}(F)=0\). As \(D\ge2pn\), the right side of the
resultant inequality is largest at \(m=n\). Thus
\[
 p^2\sum_i\int_0^1m_{i,F}^2
     \le 2pn(D-pn)+pn\le D^2/2+D/2 .
\]
The score of \(F\) is \(p\sum_i\int_0^1h_i m_{i,F}\) before
division by \(D\), by integration up to each random endpoint.
Indeed \(2pn(D-pn)=D^2/2-2(D/2-pn)^2\) and \(pn\le D/2\).
By Cauchy--Schwarz on the disjoint union of the three intervals,
\[
 \left(\frac{p}{D}\sum_i\int_0^1h_i m_{i,F}\right)^2
 \le M\frac{p^2}{D^2}\sum_i\int_0^1m_{i,F}^2
 \le M\left(\frac12+\frac1{2D}\right)
 \le M\left(\frac12+\frac1{4p}\right),
\]
since \(D\ge2p\). The normalized score of a product is the
average of the normalized scores of its positive-weight factors
with weights proportional to their degrees. Including the binary
factors therefore yields the claimed maximum.
\end{proof}

\subsection{The matching construction}

\begin{lemma}\label{lem:gini-fill}
Let \(0<d\le1/2\) and \(D\ge2p\) be such that
\[
              \frac14-\frac{d^2M}{2}>\frac{5p}{D}.
\]
Put \(\psi_i(t)=d\int_0^t h_i(v)\,dv\). There is a nonzero
homogeneous \(F\in R\) of weight \(D\) over the prime field with
\(\nu_{i,t}(F)\ge D\psi_i(t)\) for all three charts and
\(0\le t\le1\).
\end{lemma}
\begin{proof}
For \(r\ge0\) define
\[
 A_i(r)=\int_0^1(dh_i(v)-r)_+\,dv .
\]
Then \(\psi_i(t)\le A_i(r)+rt\), by integrating on \([0,t]\).
In \eqref{eq:gini-order} require the coefficient of \(L_i^j\)
to be divisible by \(\ell_i^{\lceil D A_i(pj/D)\rceil}\).
These conditions imply all desired inequalities and cost at most
\(\lceil D A_i(pj/D)\rceil\) linear equations per coefficient,
by expansion in a binary basis containing \(\ell_i\).

Write \(N=\lfloor D/(2p)\rfloor\). The dimension before imposing
the three sets of equations is
\[
 \sum_{j=0}^N(D-2pj+1)\ge\int_0^\infty(D-2px)_+\,dx
                         =D^2/(4p).
\]
The functions \(A_i\) decrease, \(A_i(0)\le1/2\), and
\(\int_0^\infty A_i(r)\,dr=(d^2/2)\int_0^1 h_i(v)^2\,dv\)
by integrating the positive part first in \(r\). Separate the
\(j=0\) term and use right endpoint rectangles for \(j>0\).
The total cost is at most
\[
      3(N+1)+3D/2+\frac{D^2}{p}\frac{d^2M}{2}
          \le5D+\frac{D^2}{p}\frac{d^2M}{2}.
\]
The hypothesis leaves a nonzero kernel. All linear equations are
over the prime field, regardless of the real thresholds.
\end{proof}

\begin{proof}[Lower bound in \namedref{Theorem}{thm:gini-support}]
The binary form \(x\) has score one. For \(M>2\) choose
\(0<d<1/\sqrt{2M}\) and take \(D\) sufficiently large in
\namedref{Lemma}{lem:gini-fill}. The normalized score is at least
\(\sum_i\mathbb E\psi_i(\lambda_i)=d\sum_i\int_0^1h_i^2=dM\).
Let \(d\) increase to \(1/\sqrt{2M}\).
\end{proof}

\subsection{Prescribing the value by binary elimination}
At length two the same differential also gives an elementary
replacement for the generic span lemma. We only need the three
charts of a sum. The use of a large characteristic relative to
\(T\) is harmless here because \(T\) is fixed before the prime
is chosen.

\begin{lemma}\label{lem:gini-target}
Let \(T\ge3\) and let \(p>T\) be prime. Suppose a nonzero
homogeneous two-slot polynomial \(F\) of weight \(D_-=(T-2)p\)
over the prime field has
\[
 \nu_{i,t}(F)\ge c_{i,t}D_-\qquad
 (i=0,1,2,\ t\in\Lambda_p),\qquad 0\le c_{i,t}\le1/2 .
\]
At each ordinary pair of Witt vectors over the prime field there
exists \(f\) over that field of weight at most \(D'=Tp\), nonzero
at the pair, with
\[
 o_{C_i}(f)\ge c_{i,1}D'-3p,\qquad
 v_{C_i,n}(f)\ge n c_{i,1-1/n}D'-6np
                       \quad(1\le n<p).
\]
\end{lemma}
\begin{proof}
Work first over an algebraic closure \(k\). The invariant reduction
above allows us to take \(F\in R\). Factor \(F\) there into a binary
part and nonbinary irreducibles counted with multiplicity. Write
\(b=\deg_L F\), so \(2pb\le D_-\).

For one nonbinary irreducible \(P\) let \(m=\deg_L P\).
Take \(Q=x(x+y)\partial P\) for the derivation used in the upper
bound in \namedref{Theorem}{thm:gini-support}. Thus \(P,Q\) are coprime,
\(Q\) has weight one greater than \(P\), and
\(\nu_{i,t}(Q)\ge\nu_{i,t}(P)\) at every slope.
Over \(k(x,y)\) homogenize both as ordinary binary forms of degree
\(m\) in \(L,Z\) using a new variable \(Z\), calling the forms
\(P^*,Q^*\). They remain coprime by Gauss's lemma, since \(P^*\)
does not vanish at \([1:0]\). Write \(V_j\) for the space of
degree \(j\) binary forms in \(L,Z\) over \(k(x,y)\). For every
integer \(N\ge1\) the map
\[
 (V_{m-1})^{N+1}\longrightarrow V_{Nm+m-1},\qquad
 (R_j)_{j=0}^N\longmapsto
      \sum_{j=0}^N R_j(P^*)^j(Q^*)^{N-j}
\]
is bijective. In a kernel relation \(P^*\) divides
\(R_0(Q^*)^N\), hence \(R_0\) by coprimality. Its degree forces
\(R_0=0\). Divide by \(P^*\) and repeat until every coefficient
vanishes. The dimensions are both \((N+1)m\).
Represent \(Z^{Nm+m-1}\) and set \(Z=1\). Thus \(1\) is a
\(k(x,y)\)-linear combination of \(L^aP^jQ^{N-j}\) with
\(0\le a<m\).

Use \(N=p\) for each irreducible. Multiply the resulting identities
and multiply also by the \(N\)-th power of the binary part of \(F\).
After clearing the binary denominators, we have a nonzero binary
polynomial expressed over \(k[x,y]\) as a sum of multiples of
homogeneous products \(P_\star\) in \(R\). Every such product has
orders at least \(N\nu_{i,t}(F)\), by the inequalities for \(Q\).
Its weight \(w_\star\) satisfies
\[
 w_\star\le ND_-+Nb+2pb=ND_-+3pb\le ND'.
\]
Indeed the number of irreducibles with multiplicity is at most
\(b\), the sum of the inserted exponents \(a\) is at most \(b\),
and \(b\le(T-2)/2<p/2\). The same argument covers purely binary
\(F\) by using the empty product.

Let \(\mathcal V_{\rm tar}\) consist of all homogeneous two-slot forms of weight
\(ND'\) satisfying the ordinary and normalized power bounds
\(N c_{i,t}D_-\). Then \(y^{ND'-w_\star}P_\star\in\mathcal V_{\rm tar}\).
Multiplying the cleared identity by \(y^{ND'}\) yields a
nonzero element of \(k[x,y]\cap k[x,y]\mathcal V_{\rm tar}\).
The division argument of Step~2 of \namedref{Theorem}{thm:one-target}
applies directly to this space. In fact division by \(x-ay\)
followed by multiplication by \(y\) preserves its inequalities
at every admissible ratio \(a\). It gives a form in \(\mathcal V_{\rm tar}\)
nonzero at the chosen pair.

To pass from \(ND'\) to \(D'\), use just one Frobenius extraction
as proved in Step~3 of that theorem. The original difference
between \(D_-\) and \(D'\) costs at most \(p\) in each normalized
order after division by \(N=p\). The extraction uses derivatives
of weight less than \(2p^2\), which by
\namedref{Lemma}{lem:active-loss} cost at most \(2p\) in the ordinary
order and \(4p\) in each normalized power order after division
by \(p\). This gives the stated bounds with room in the latter.
No generic span assertion enters either step.
Finally choose a prime-field linear functional on the finite
span of the coefficients which is nonzero on the value at the
pair. Applying it to the coefficients preserves every tested
inequality, since the substitutions have prime-field coefficients.
\end{proof}

\subsection{A height bound from the Gini mean differences}
Resume the notation \(a_i,u_i,H,W,\mathcal H(s)\) of
\namedref{Section}{sec:consequences}. For each \(i\) define a random
variable \(X_i\) by assigning mass
\(e\log\ell/H\) at \(1/e\) for each prime \(\ell\mid a_i\)
of exponent \(e=v_\ell(a_i)\), and mass \(1-u_i/H\) at zero.
These masses sum to one. Let \(X_i'\) be an independent copy.
Define
\[
 \Omega_{\rm G}=1-\frac WH
                 -\frac12\sum_{i=0}^2\mathbb E|X_i-X_i'| .
\]
All expectations here are finite sums. The last term is half the
sum of the three Gini mean differences.

\begin{theorem}[Pairwise dispersion criterion]\label{thm:gini-height}
If \(0<\omega\le\Omega_{\rm G}\), then
\[
  a_2<\mathcal H(s),\qquad
  s=\max\{10^{10},\lceil4/\omega\rceil+3\}.
\]
Only the first two slots are needed to construct the local forms.
\end{theorem}
\begin{proof}
We may assume \(H\ge s^2\), since otherwise the conclusion is
immediate. Temporarily use the three laws of \(\lambda_i=1-X_i\).
For these laws the sum of expected minima is \(2+\Omega_{\rm G}\).
Indeed the minimum of two numbers equals half their sum minus half
their absolute difference, and \(\sum_i\mathbb E X_i=W/H\).

Set \(E=s^2\). Split every exponent \(e\) into copies of \(E\)
and at most one positive remainder. For every part \(n\)
insert one copy of the prime in \(g_{i,n}\), starting all factors
at one. This gives \(a_i=\prod_{n=1}^E g_{i,n}^n\).
Change the three distributions as follows. Replace the mass for
\(e\) with a mass \(n\log\ell/H\) at \(1-1/n\) for each of
its parts \(n\). Keep the extra mass \(1-u_0/H\) at \(1\)
in chart zero. Move the extra mass \(1-u_1/H\) from \(1\) to
zero in chart one. Chart two has no extra mass.

Couple each new variable to its original by performing the indicated
splitting at its atom. The mean decrease contributed by a given prime
is \((\lceil e/E\rceil-1)\log\ell/H\le e\log\ell/(EH)\).
Summing over the three entries gives at most \(3/E\).
The extra change in chart one costs at most \((\log2)/H\)
since \(a_1\ge a_2/2\). The minimum of two numbers decreases
by at most the sum of their individual decreases. Use two
independent copies of the coupling to see that the new value \(M\)
satisfies
\[
 M\ge2+\omega-6/E-2(\log2)/H\ge2+\omega-8/s^2.
\]
In particular, since \(\omega\ge4/(s-3)\ge4/s+12/s^2\),
\begin{equation}\label{eq:gini-gap}
 M\ge 2+4/s+4/s^2>2(1+1/s+23/s^3)^2.
\end{equation}
In fact the rightmost square, including its factor two, equals
\[
 2+\frac4s+\frac2{s^2}+\frac{92}{s^3}+\frac{92}{s^4}
   +\frac{1058}{s^6}.
\]
The last three terms sum to less than \(2/s^2\) for \(s\ge10^{10}\).

Fix any integer \(T\ge s^6+2\) and take \(p>E\) sufficiently
large. For the modified laws set
\[
 d=(1-s^{-3})/\sqrt{2M},\qquad
 \psi_i(t)=d\int_0^t h_i(v)\,dv .
\]
Apply \namedref{Lemma}{lem:gini-fill} with weight \(D_-=(T-2)p\).
Indeed \(d<1/2\) and
\[
 \frac14-\frac{d^2M}{2}
     =\frac{2s^{-3}-s^{-6}}4>\frac{5}{T-2}.
\]
The constructed form has directional fractions \(\psi_i(1)\)
and normalized power orders at least \(\psi_i(1-1/n)\) for
every \(1\le n\le E\). Take \(p>T\) as well. Use
\namedref{Lemma}{lem:gini-target} with \(c_{i,t}=\psi_i(t)\), which
is at most \(d<1/2\). The form can be made nonzero at the
given ordinary truncated target over the prime field at weight
at most \(D'=Tp\), losing at most \(3/T\) in the directional
fractions and \(6/T\) in the normalized power orders. By
\namedref{Lemma}{lem:active-loss}, increments through weight \(D'/s^3\)
cost at most another \(2/s^3\) in the normalized power orders.

View this polynomial at length \(s\) by truncation and raise it
to the \(p^{s-2}\)-th power. The weight bound becomes
\(D=Tp^{s-1}\). Nonvanishing is preserved. All monomials in
each increment expansion have their exponents multiplied by
\(p^{s-2}\), so the same fractions hold through weight \(D/s^3\).
Since \(12/T\le s^{-3}\), the prescribed-point condition in
\namedref{Theorem}{thm:quota} holds with
\[
 \theta=(\psi_0(1)-3/s^3)_+,\qquad
 \beta_{i,n}=(\psi_i(1-1/n)-3/s^3)_+ .
\]
These numbers are between zero and \(1/2\).

The mass at \(1\) in chart zero accounts for
\(\theta(H-u_0)\). The extra mass in chart one contributes
nothing since \(\psi_1(0)=0\). The total mass is three, so
\[
 \begin{aligned}
 \mathcal G/H
 &\ge\sum_i\mathbb E\psi_i(\lambda_i)-1-9/s^3\\
 &= (1-s^{-3})\sqrt{M/2}-1-9/s^3
 > 1/s+12/s^3 .
 \end{aligned}
\]
For the last inequality use \eqref{eq:gini-gap} and
\(\sqrt{M/2}\le\sqrt{3/2}<2\). \namedref{Theorem}{thm:quota} proves
the assertion.
\end{proof}

\begin{remark}[Comparison with weighted medians]
The identity in \namedref{Section}{sec:profiles} gives
\[
       \Omega_*=1-W/H-\sum_i\min_r\mathbb E|X_i-r|.
\]
The triangle inequality yields
\(\mathbb E|X_i-X_i'|/2\le\mathbb E|X_i-r|\) for every \(r\),
so \(\Omega_{\rm G}\ge\Omega_*\). The improvement can cross the
threshold zero even with only two bounded exponents. For example,
consider formal limiting profiles with all three \(X_i\) having
mass \(9/50\) at \(1/2\) and \(41/50\) at \(1/4\). With
\(b=9/50\), the mean, minimum mean absolute loss
and half the mean pairwise difference are respectively
\((1+b)/4,\ b/4,\ b(1-b)/4\).
Thus the two margins are \(-0.02\) and \(0.0043\).

There is also a small coprime sum on opposite sides of the two
tests. For \(1+80=81\), write \(a=\log2/H,\ b=\log5/H\),
\(c=1-4a-b\). The middle law has masses \(c,4a,b\) at
\(0,1/4,1\) respectively, since \(80=2^4\cdot5\). The other
laws are constant at \(0\) and \(1/4\). Here
\[
 a<1/6,\qquad 1/3<b<3/8,\qquad 0<c<1/100
\]
by \(2^6<81<5^3,\ 5^8<81^3\) and
\((81/80)^{100}\le\exp(5/4)<81\).
Hence \(1/4\) is a median of the middle law. Its mean absolute
loss is \((c+3b)/4\), and half its mean pairwise difference
is \(ac+bc+3ab\), by summing the three unordered pairs.
Substitution gives
\[
 \Omega_*=(1-3b)/2<0,\qquad
 \Omega_{\rm G}=3/4-a-b-(a+b)c-3ab>1/100.
\]
For the last comparison the coarse upper bounds alone give
\(3/4-1/6-3/8-(1/6+3/8)/100-3(1/6)(3/8)=37/2400>1/100\).
The example concerns the sign of the criteria. The height bound
itself is far larger than this example.
\end{remark}

\subsection{A converse for all groupings at length two}
The following obstruction uses only the zero increment.
It applies even when the prescribed forms are allowed to vary
with the target and with the tested prime.

\begin{corollary}\label{cor:gini-obstruction}
Fix a positive coprime sum as above. If \(\Omega_{\rm G}\le0\),
no grouping of its prime exponents and no choice of quotas with
\(\mathcal G>0\) can satisfy the prescribed-point condition of
\namedref{Theorem}{thm:quota} using polynomials in the first two slots
alone. This holds at every ambient length \(s\).
\end{corollary}
\begin{proof}
In a grouping \(a_i=\prod_n g_{i,n}^n\), each prime of exponent
\(e\) splits into parts \(n\) with multiplicity \(v_\ell(g_{i,n})\).
Each part has \(n\le e\), so its value \(1-1/n\) cannot exceed
\(1-1/e\). Use the grouped distributions of the preceding proof
with these parts. The same coupling gives \(M\le2+\Omega_{\rm G}\le2\).

Take a fixed \(T\) and all sufficiently large primes \(p\).
Choose a required nonzero form \(F\) in the first two slots.
The ordinary order and the power inequalities with zero increment
and multiplier \(V=1\) already hold in the length-two ring, since
Witt truncation respects the substitutions. Every homogeneous
component retains the same absolute bounds. For the ordinary
order the chart change preserves weight. For the test at exponent
\(n\), give the slots of \(G\) their usual weights and the slots
of the second vector \(n\) times their usual weights. The component
of weight \(d\) then gives a polynomial homogeneous of weight
\(nd\), so distinct components cannot cancel.

Put \(D=Tp^{s-1}\). For any nonzero component \(F_d\), the required
bounds and the masses used above give
\[
 \sum_i\mathbb E\,\nu_{i,\lambda_i}(F_d)
 \ \ge\
 D\left(\sum_{i,n}\beta_{i,n}\frac{n\log g_{i,n}}H+
              \theta\frac{H-u_0}{H}\right)
 =D(1+\mathcal G/H).
\]
In particular \(d>0\). As \(d\le D\), this contradicts
\namedref{Theorem}{thm:gini-support} when \(p\) tends to infinity.
\end{proof}

For instance, if each formal law of \(X_i\) is equally supported
at \(1/2\) and \(1/8\), the radical fraction is \(15/16\), while
\(\Omega_{\rm G}=1-3(5/16+3/32)=-7/32\). Thus a positive radical
deficit alone does not force the sign needed by the two-slot
construction. The obstruction does not apply to forms involving
higher slots.

\section{Multiplicity estimates from principal units of arbitrary length}
\label{sec:simplex-quota}

We use the notation of \namedref{Section}{sec:consequences}.
For \(i=0,1,2\) and an integer \(n\ge1\), put
\[
 \alpha_{i,n}=\frac1H\sum_{\substack{\ell\mid a_i\\e_\ell=n}}
                       n\log\ell,\qquad e_\ell=v_\ell(a_i).
\]
Thus \(\sum_n\alpha_{i,n}=u_i/H\le1\) and
\(\sum_{i,n}\alpha_{i,n}/n=W/H\).
For a local length \(k\ge2\), let \((t_j)_{1\le j<k}\) have
uniform probability measure on the simplex \(t_j\ge0,\ \sum_j t_j\le1\).
Write
\[
 h_k=\sum_{j=1}^{k-1}\frac1j,\qquad
 Z=\sum_{j=1}^{k-1}t_j/j,\qquad \mu_k=\mathbb EZ=h_k/k.
\]
The last equality follows from symmetry including the slack coordinate.
For \(0\le a\le1\), let \(q_k(a)\in[0,1]\) satisfy
\(\Pr(Z\ge q_k(a))=a\). This is unique since every nonempty open
subinterval of \([0,1]\) has positive probability and level sets
have measure zero. Define
\[
 \Psi_k(a)=\frac{\mathbb E[Z\mathbf1_{\{Z\ge q_k(a)\}}]}{\mu_k},
 \qquad
 \delta_k=1-\sum_{i=0}^2\sum_{n\ge1}\frac{\Psi_k(\alpha_{i,n})}{n}.
\]
The sum is finite since \(\Psi_k(0)=0\). We give the local
construction and then specify when \(k\) can be polynomial in the
reciprocal of the radical saving.

\begin{theorem}\label{thm:simplex-quota}
If \(\delta_k>0\), then
\[
 a_2<\mathcal H(s),\qquad
 s=\max\left\{10^{10},k,\left\lceil\frac{11}{\mu_k\delta_k}\right\rceil\right\}.
\]
The construction uses the generic span input of
\namedref{Lemma}{lem:generic-span} and the external obstruction of
\namedref{Lemma}{lem:r4obstruction}.
\end{theorem}

\subsection{Binary coefficients and their three expansions}
\noindent\emph{Proof of \namedref{Theorem}{thm:simplex-quota}.}
We prove the theorem for any integer \(s\) at least the displayed
maximum. Fix \(T\ge s^6+2\) integral, a sufficiently large prime
\(p>s^2\), and put
\[
 \Pi=p^{k-1},\qquad D_-=(T-2)\Pi,\qquad A=1/10,\qquad N=s^2 .
\]
Work first over \(\mathbb F_p\) at length \(k\). Write
\(x=X_0,\ y=Y_0\), and on \(xy\ne0\) introduce the principal unit
\(U=[y/x]X/Y\). For a nonnegative integer vector \(b=(b_j)_{1\le j<k}\)
put
\[
 w(b)=\sum_{j=1}^{k-1}p^j b_j,\quad
 E(b)=\sum_{j=1}^{k-1}jp^j b_j,\quad
 \mathcal B=\{b:E(b)\le AD_-\},\quad R=|\mathcal B|.
\]
Use the rational forms
\begin{equation}\label{eq:simplex-input}
                F=\sum_{b\in\mathcal B} M_b(x,y) U^b,
          \qquad U^b=\prod_{j=1}^{k-1} U_j^{b_j},
\end{equation}
with arbitrary homogeneous binary coefficients of degree \(D_-\).
These give \(R(D_-+1)\) independent parameters. Indeed over the
field of the base slots and the positive slots of \(Y\), the change
from the positive slots of \(X\) to those of \(U\) is invertible
by \(X=[x/y]UY\). Inverting a Witt vector with base \(y\) only
introduces powers of \(y\) as denominators by the triangular product
equations. Hence only \(x,y\) can occur in denominators in
\eqref{eq:simplex-input}. For every common Witt unit \(J\)
with base \(j_0\), the quotient \(X/Y\) and scalar \(y/x\) are
unchanged by multiplication of both inputs by \(J\). Each
coefficient scales by \(j_0^{D_-}\). Thus
\(F(JX,JY)=j_0^{D_-}F(X,Y)\), including invariance for \(j_0=1\).

Use in succession the pairs \((C,V)=(X,Y),(Y,X),(X+Y,Y)\).
Set \(z=C_0/V_0\) and \(U'=[z^{-1}]C/V\).
In each chart there is a formal expansion
\begin{equation}\label{eq:simplex-expansion}
             V_0^{-D_-}F=\sum_{m\ge0}z^m f_m(U'),
 \qquad f_m\in\operatorname{span}\{(U')^b:b\in\mathcal B\}.
\end{equation}
In the first chart this just expands the binary coefficients.
In the second chart use \(U=(U')^{-1}\). Inversion of a principal
unit is a positive integral power by the proof of
\namedref{Proposition}{prop:finite-jets}. The energy bound is preserved
under powers by the substitution estimate of
\cite[Lemma~2.2, p.~11]{OpenAI}, with the base set to one.
In the third chart \(x/y=z-1\), and
\[
                    U=[(z-1)^{-1}]([z]U'-1).
\]
This expression is regular in the formal variable \(z\) at zero.
The same energy estimate for addition and multiplication by
constants applies over the field of rational functions in \(z\).
Furthermore each monomial \((U')^b\) in the third expansion has
coefficient divisible by \(z^{w(b)}\). Indeed each positive slot
of \([z]U'\) is \(z^{p^j}U'_j\), and the remaining operations
introduce no pole in \(z\).

Choose numbers \(q_{i,n}\in[0,1]\), for \(0\le i\le2,\ 1\le n\le N\),
and \(A<c<1/2\). Put
\[
                     B_{i,n}=c-Aq_{i,n}/n.
\]
In each expansion impose \(f_m=0\) for \(m<cD_-\).
The first two conditions clear the denominators at \(x=0,y=0\),
respectively. Indeed a term of weight \(w(b)\) in the normalized
variables has a factor \(z^{-w(b)}\) when written in the positive
slots of \(C/V\), and \(w(b)\le AD_-<cD_-\). Thus \(F\) is a
polynomial. Its weight is \(D_-\) by common Teichm\"uller scaling.
Its order in each of the three directions is at least \(cD_-\),
because each term indexed by \(m\) has \(C\)-weight \(m\) after
restoring the slots. More explicitly, set \(V=1\) and multiply
the \(j\)th slot of \(C\) by an indeterminate to the power \(p^j\).
This scales the \(m\)th term by the \(m\)th power of that
indeterminate and leaves the normalized principal unit fixed.
The same order holds with generic \(V\) by the invertible
weight-preserving change \(C\mapsto C/V\).

For \(m\ge cD_-\) require the coefficient of \((U')^b\) in
\(f_m((U')^n)\) to vanish whenever
\begin{equation}\label{eq:simplex-row}
             w(b)>A D_- q_{i,n}+n(m-cD_-).
\end{equation}
Only \(b\in\mathcal B\) can occur by energy preservation.
With \(V=1,\ C=G^n\) and \(g=G_0\), the term indexed by
\(m,b\) has base exponent \(nm-w(b)\), by normalizing \(G\) as
\([g]([g^{-1}]G)\). Thus all remaining exponents are at least
\(nB_{i,n}D_-\). The same estimate holds with generic \(V\).
Indeed \(F(X,Y)\) is principal-unit invariant, so dividing both
chart inputs by \(V\) costs only the factor \(V_0^{D_-}\).
Over an algebraic closure of the function field of \(V\), replace
\(G\) by \(G V^{-1/n}\). The root exists by \(p>n\), as in
\namedref{Section}{sec:power-cover}, and the change preserves the ideal
generated by \(g\).

Write \(\langle\cdot\rangle\) for the average over \(\mathcal B\)
and \(Z_b=w(b)/(AD_-)\). The first two charts each cost at
most \(R\lceil cD_-\rceil\) directional equations. In the third
chart the coefficients below \(w(b)\) already vanish, so the
combined directional cost is at most
\[
  2R\lceil cD_-\rceil+
  \sum_{b\in\mathcal B}(\lceil cD_-\rceil-w(b))_+
    =3R\lceil cD_-\rceil-\sum_{b\in\mathcal B}w(b),
\]
where \(w(b)\le AD_-<cD_-\). At fixed \(i,n,b\) the number of indices \(m\)
in \eqref{eq:simplex-row} is at most
\(1+AD_-(Z_b-q_{i,n})_+/n\). After division by \(RD_-\) the
total cost is therefore at most
\begin{equation}\label{eq:simplex-cost}
  3c-A\langle Z_b\rangle+
    A\sum_{i=0}^2\sum_{n=1}^N\frac{\langle(Z_b-q_{i,n})_+\rangle}{n}
       +\frac{3(1+N)}{D_-}.
\end{equation}

\subsection{Choosing the cutoffs and transferring the estimates}
Uniformly for \(0\le q\le1\) one has
\[
 \left|\langle(Z_b-q)_+\rangle-\mathbb E(Z-q)_+\right|
                 \le 50/s^3.
\]
In fact the mesh widths in the coordinates \(t_j\) are
\(jp^j/(AD_-)\) and their sum \(\Delta\) is at most
\(10k^2/(T-2)\le10/s^4\). Attach a half-open box extending
upward by each mesh width at every admitted point. Their union
contains the unit simplex up to its boundary and is contained in
the simplex dilated by \(1+\Delta\). Their common volume makes
the average over boxes with the value at the lower corner exactly
the discrete average. The function changes by at most \(\Delta\)
on a box and is between zero and \(1+\Delta\) on the union.
The fraction outside the unit simplex is at most
\[
 (1+\Delta)^{k-1}-1\le e^{(k-1)\Delta}-1
     \le2(k-1)\Delta\le20/s^3 ,
\]
using \(e^x-1\le2x\) on \([0,1]\). Replacing the box values
by their integrals costs at most \(\Delta\) after normalization.
Restricting the resulting probability measure to the simplex
and renormalizing costs at most its outside mass times the range
\(1+\Delta\). The total is at most
\(\Delta+(1+\Delta)20/s^3\le50/s^3\), also for \(q=0\).

Put \(q_{i,n}=q_k(\alpha_{i,n})\) and choose
\[
 3c=1+A\mu_k-A\sum_{i=0}^2\sum_{n=1}^N
           \frac{\mathbb E(Z-q_{i,n})_+}{n}-s^{-2}.
\]
Since \(\mathbb E(Z-q_{i,n})_+\le\alpha_{i,n}\) and
\(\sum_n\alpha_{i,n}\le1\), this gives \(0.23<c<0.37\).
By \(\sum_{n\le N}1/n\le1+2\log s\), the expression
\eqref{eq:simplex-cost} is at most
\[
  1-s^{-2}+\frac{5}{s^3}(4+6\log s)
                     +\frac{3(1+s^2)}{s^6}<1.
\]
There is consequently a nonzero \(F\) with all the stated orders.

Apply \namedref{Theorem}{thm:one-target} at length \(k\) with the three
charts, order coefficient \(c\), power coefficients \(nB_{i,n}\)
and \(1\le n\le N\). The admissibility condition is exactly
\(xy(x+y)\ne0\). At degree \(T\Pi\), the order coefficient loses
at most \(6/T\), and the power coefficients divided by \(n\)
lose at most \(6k/T\). By \namedref{Lemma}{lem:active-loss} the further
loss through increment weight \(T\Pi/s^3\), in the latter
normalization, is at most \(k/s^3\). Truncate the length-\(s\)
inputs to the first \(k\) slots and raise the polynomial to the
\(p^{s-k}\)th power. This preserves nonvanishing at the prescribed
point. Every nonzero increment term has its weight and its
valuation multiplied by \(p^{s-k}\), giving the required bounds
at degree \(Tp^{s-1}\). Thus \namedref{Theorem}{thm:quota} applies with
\[
       \theta=c-\xi,\qquad \beta_{i,n}=B_{i,n}-\xi,\qquad
       \xi=2/s^2 .
\]
Indeed \(6k/T+k/s^3\le\xi\), and all coefficients lie in \([0,1/2]\).

Keep each prime exponent \(e\le N\) intact and split every larger
one into \(\lceil e/N\rceil\le2e/N\) parts of size at most \(N\).
This gives the factors \(g_{i,n}\) by including the prime once for
each occurrence of \(n\). The contribution of the terms \(Aq_{i,n}\)
from all split primes is at most \(6AH/N\) since
\(\sum_i u_i\le3H\). The definition of \(\mathcal G\) gives
\[
 \frac{\mathcal G}{H}\ge
 3c-1-3\xi-\frac{\log2}{2H}
 -A\sum_{i=0}^2\sum_{n=1}^N \frac{\alpha_{i,n}q_{i,n}}{n}
 -\frac{6A}{N}.
\]
Here the common contribution is \((c-\xi)(2H+u_1)\) and
\(u_1\ge H-\log2\). By the definition of the quantiles,
\(\mathbb E(Z-q_{i,n})_++\alpha_{i,n}q_{i,n}
=\mu_k\Psi_k(\alpha_{i,n})\). Substituting \(3c\) therefore
leaves the leading term
\[
 A\mu_k\left(1-\sum_{i=0}^2\sum_{n=1}^N
              \frac{\Psi_k(\alpha_{i,n})}{n}\right)
     \ge A\mu_k\delta_k ,
\]
since every omitted summand is nonnegative. The other losses
apart from \((\log2)/(2H)\) sum to
\(s^{-2}+3\xi+6A/N=7.6/s^2\). We obtain
\[
 \frac{\mathcal G}{H}\ge
 A\mu_k\delta_k-\frac{7.6}{s^2}-\frac{\log2}{2H}.
\]
As in \namedref{Theorem}{thm:quota} we may assume
\(H\ge\exp(1000\cdot 2^{20000s^{300}})\). Since
\(A\mu_k\delta_k\ge1.1/s\), this lower bound exceeds
\(1/s+12/s^3\). The theorem follows from the quota transfer.
\hfill\(\square\)

\subsection{A class with polynomial length}

The exponent vectors \(b\) are no longer needed. For
\(a\in[0,1]\) define the scalar function
\[
 b(a)=\min\bigl\{a(\log(1/a)+2\sqrt{\log(1/a)}),
                 2(1-a)\sqrt{\log(1/(1-a))}\bigr\}
\]
by continuity at the endpoints.

\begin{lemma}\label{lem:simplex-tail}
For every \(k\ge2\) and \(a\in[0,1]\),
\[
                  a\le\Psi_k(a)\le a+\frac{b(a)}{h_k}.
\]
\end{lemma}
\begin{proof}
The lower bound follows because the mean in the upper fraction
\(a\) is at least the overall mean. For the upper bound take
independent exponential variables \(E_0,\ldots,E_{k-1}\) of
mean one. With \(S=\sum_jE_j\), the ratios \(t_j=E_j/S\),
\(1\le j<k\), are uniform on the simplex and independent of \(S\).
Indeed the density after the change of variables is
\(e^{-S}S^{k-1}\) on the product of the positive half-line
with the simplex. In particular \(\mathbb E(SZ\mid (t_j))=kZ\).
Conditional Jensen applied to the exponential gives for \(0<r<1\)
\[
 \log\mathbb E\exp(r(kZ-h_k))
 \le \sum_{j=1}^{k-1}\bigl(-r/j-\log(1-r/j)\bigr)
 \le \frac{r^2}{1-r}.
\]
The first bound uses \(SZ=\sum_{j=1}^{k-1} E_j/j\), and
the second uses the power series for the logarithm and
\(\sum_{j\ge1}1/j^2\le2\). For the negative sign and all
\(r>0\) the same proof gives
\(\log\mathbb E\exp(-r(kZ-h_k))\le r^2\) by
\(x-\log(1+x)\le x^2/2\) for \(x\ge0\).

Suppose \(0<a<1\) and put \(L=\log(1/a)\).
By Jensen on the upper event of probability \(a\), its conditional
mean of \(kZ-h_k\) is at most \(L/r+r/(1-r)\).
Choosing \(r=\sqrt L/(1+\sqrt L)\) gives \(L+2\sqrt L\).
On the complementary event the mean of \(h_k-kZ\) is at most
\(2\sqrt{\log(1/(1-a))}\) by the negative-sign bound with
\(r=\sqrt{\log(1/(1-a))}\). The two conditional means times
their respective probabilities both equal
\(h_k(\Psi_k(a)-a)\). This proves the assertion, including
the endpoints by continuity.
\end{proof}

\begin{corollary}\label{cor:simplex-polynomial}
Let \(\eta=1-W/H>0\), and put
\[
 B=\sum_{i,n}\frac{b(\alpha_{i,n})}{n},\qquad
 R_*=\sum_{i,n}\frac{\min\{\alpha_{i,n},1-\alpha_{i,n}\}}{n}.
\]
Then \(a_2<\mathcal H(s)\) with
\[
 k=\max\{2,\lceil\exp(2B/\eta)\rceil\},\qquad
 s=\max\{10^{10},k,\lceil22/(\mu_k\eta)\rceil\}.
\]
If \(R_*\le C\eta\) for a fixed positive constant \(C\), then
\(s=O_C(\eta^{-1-8C})\) as \(\eta\to0\).
\end{corollary}
\begin{proof}
Since \(h_k\ge\log k\), \namedref{Lemma}{lem:simplex-tail} gives
\(\delta_k\ge\eta-B/h_k\ge\eta/2\). Apply the proof of
\namedref{Theorem}{thm:simplex-quota} at this \(s\).

For the last assertion write
\(r_{i,n}=\min\{\alpha_{i,n},1-\alpha_{i,n}\}\).
The inequality \(2\sqrt x\le1+x\) gives
\(b(\alpha_{i,n})\le r_{i,n}(1+2\log(1/r_{i,n}))\)
where the right hand side is zero at zero. If \(R_*=0\)
then \(B=0\), \(k=2\) and \(s=O(\eta^{-1})\).
Assume now \(R_*>0\).
On the positive entries give \((i,n)\) probability
\(r_{i,n}/(nR_*)\) and write \(\mathbb E_*\) for expectation.
Then \(\mathbb E_* n\le3/R_*\) since \(\sum_{i,n}r_{i,n}\le3\),
and \(\mathbb E_*(1/(n r_{i,n}))\le6/R_*\) by summing \(1/n^2\).
Applying Jensen to the two logarithms gives
\[
 B\le R_*\left(1+2\mathbb E_*\log\frac1{r_{i,n}}\right)
      \le R_*\left(1+2\log\frac{18}{R_*^2}\right).
\]
This last function of \(R_*\) increases on \((0,1]\).
For sufficiently small \(\eta\), insert \(C\eta\) to obtain
\(k=O_C(\eta^{-8C})\). Since \(\mu_k\ge1/k\) the bound on
\(s\) follows.
\end{proof}

\begin{example}\label{ex:simplex-three}
At length two \(Z\) is uniform, giving \(\Psi_2(a)=2a-a^2\).
At length three \(Z=t_1+t_2/2\) has density \(4z\) below
\(1/2\) and \(4(1-z)\) above, by slicing the triangle.
For \(0\le a\le1/2\) integration of the upper density gives
\(a=2(1-q_3(a))^2\). Since \(\mu_3=1/2\), putting
\(u=1-z\) yields
\(\Psi_3(a)=8\int_0^{\sqrt{a/2}}(u-u^2)\,du\), hence
\[
                 \Psi_3(a)=2a-\frac{2\sqrt2}{3}a^{3/2}.
\]
For example the numerical profile with mass \(a=1/5\) at exponent
one in each block and the remaining mass at reciprocal exponent
zero has \(3\Psi_2(a)=1.08\) but
\(3\Psi_3(a)=1.2-2\sqrt2/(5\sqrt5)<1\).
The strict inequalities persist if the remaining mass is placed
at a sufficiently large finite exponent. This comparison concerns
the two criteria as functions of the input masses. It does not
assert existence of a coprime sum with any exact real profile.
\end{example}

\begin{example}[Bounded multiplicities near the radical boundary]
\label{ex:simplex-bounded}
Consider, in each of the three blocks, the probability profile
\[
       \alpha_2=\eta,\qquad \alpha_3=1-4\eta,\qquad
       \alpha_6=3\eta,\qquad 0<\eta<1/8 ,
\]
all other masses being zero. These are abstract distributions
for comparing the criteria. Write \(r\) for the reciprocal
exponent and \(r'\) for an independent copy. The three means of
\(r\) sum to \(1-\eta\). However
\[
  3\mathbb E\max(r,r')
   =1-\eta+3\left(\frac{\alpha_2\alpha_3}{6}
           +\frac{\alpha_2\alpha_6}{3}
           +\frac{\alpha_3\alpha_6}{6}\right)
   =1+\eta-5\eta^2>1 .
\]
The identity sums the excess of the maximum over the mean for
each unordered pair. By contrast, for these masses
\[
       B\le(3+o(1))\eta\log(1/\eta)
                      \qquad(\eta\to0).
\]
Indeed the terms for \(2,6\) use the first entry in the minimum
defining \(b\), giving leading coefficient
\(3(1/2+3/6)=3\), and the term for \(3\) is
\(O(\eta\sqrt{\log(1/\eta)})\) by the second entry.
For every fixed \(\tau>0\) choose
\(k=\lceil\eta^{-3-\tau}\rceil\).
\namedref{Lemma}{lem:simplex-tail} gives
\(\delta_k\ge(\tau/(3+\tau)-o(1))\eta\).
Thus the length parameter of \namedref{Theorem}{thm:simplex-quota}
is \(O_\tau(\eta^{-4-\tau})\) on this family, even though
all multiplicities are at most six.
\end{example}

\section{Exactly when the simplex test gives polynomial length}
\label{sec:gap-law}
We characterize the sufficient dimension estimate of
\namedref{Section}{sec:simplex-quota}. We also exhibit an obstruction to
extending that estimate to all multiplicities, even when prime
exponents can be partitioned.

Allow arbitrary nonnegative masses \(\alpha_{i,n}\).
In each block \(i=0,1,2\) require \(\sum_{n\ge1}\alpha_{i,n}\le1\).
This includes the arithmetic masses of the preceding section.
Use \(R_*\) as in \namedref{Corollary}{cor:simplex-polynomial} and write
\[
 \eta=1-\sum_{i,n}\alpha_{i,n}/n,\qquad
 \mathcal D_k=\sum_{i,n}\frac{h_k(\Psi_k(\alpha_{i,n})-\alpha_{i,n})}{n}.
\]
For fixed \(k\) all these sums converge absolutely, since
\(0\le\Psi_k(a)\le a/\mu_k\) and the total mass is at most three.
The definitions give \(h_k\delta_k=h_k\eta-\mathcal D_k\).
Thus the criterion is exactly \(h_k\eta>\mathcal D_k\).
Let \(\gamma_{\rm E}=\lim_{m\to\infty}(\sum_{j=1}^m 1/j-\log m)\)
and define, with endpoint values given by integration,
\[
 g(a)=\int_0^a\big(-\log(-\log(1-u))-\gamma_{\rm E}\big)\,du,
 \qquad
 \mathcal D=\sum_{i,n}\frac{g(\alpha_{i,n})}{n}.
\]

\begin{theorem}\label{thm:gap-law}
Uniformly in the masses,
\[
 0\le\mathcal D_k\le\mathcal D_{k+1}\le\mathcal D,\qquad
 \mathcal D-\mathcal D_k\le
 \pi\sqrt{3/2}\left(
      \frac{h_k^2+2}{k+1}+\frac1{k-1}\right)^{1/2}.
\]
For any family with \(\eta\downarrow0\) the following conditions
are equivalent.
\begin{enumerate}
 \item There are lengths \(k\) bounded by a fixed polynomial in
 \(1/\eta\) with \(\delta_k>0\).
 \item \(\mathcal D=O(\eta\log(1/\eta))\).
\end{enumerate}
If \(\mathcal D/\eta\le C\log(1/\eta)+L\) for constants \(C,L\ge0\),
one can achieve \(s=O_{C,L}(\eta^{-1-C})\) in
\namedref{Theorem}{thm:simplex-quota}.
\end{theorem}
\begin{proof}
For a centered integrable variable \(Y\) on a nonatomic space write
\(U_a(Y)=\sup_{\Pr(A)=a}\mathbb E[Y\mathbf1_A]\).
The upper fraction attains the supremum. Indeed if \(A_0\) consists
of values above a threshold \(b\), with a suitable part of the level
set included, then \((Y-b)(\mathbf1_{A_0}-\mathbf1_A)\ge0\).
Consequently \(U_a(Y)\ge0\) and
\[
     |U_a(Y)-U_a(Y')|\le\sqrt{a(1-a)}\,\|Y-Y'\|_2
\]
for two centered variables on the same space. Subtract \(a\) from
the indicator and apply Cauchy--Schwarz. Also
\(U_a(\mathbb E[Y\mid\mathcal F])\le U_a(Y)\), by using the
maximizing event for the conditional expectation, with independent
tie breaking when needed.

Take independent exponentials \(E_j\) of mean one indexed by
\(j\ge0\). For each \(k\ge2\) put
\[
 S_k=\sum_{0\le j<k}E_j,\quad
 Z_k=\sum_{j=1}^{k-1}\frac{E_j}{j S_k},\quad
 Y_k=kZ_k-h_k,\quad
 Y_\infty=\sum_{j=1}^\infty (E_j-1)/j .
\]
The series converges in mean square. The simplex change of variables
in \namedref{Lemma}{lem:simplex-tail} shows that \(S_k\) is independent
of the proportions, and \(Z_k\) has the required distribution.
Let \(\mathcal F_k\) be the sigma field of these proportions.
The partial sum through \(k-1\) equals \(S_k Z_k-h_k\), and the
remaining terms are independent of \(\mathcal F_k\) with mean zero.
Hence
\[
 \mathbb E[Y_\infty\mid\mathcal F_k]
    =Z_k\mathbb E[S_k\mid\mathcal F_k]-h_k=kZ_k-h_k=Y_k.
\]
The information in the proportions increases with \(k\), since
one recovers the earlier proportions by dropping the last
coordinate and renormalizing. Therefore \(U_a(Y_k)\) increases
with \(k\). By definition \(U_a(Y_k)=h_k(\Psi_k(a)-a)\).

The partial sum through \(k-1\) in \(Y_\infty\) has the law of
the maximum of \(k-1\) independent unit-rate exponentials minus
\(h_k\), by the spacing calculation in \namedref{Section}{sec:window}.
For fixed \(x\) its distribution function is
\((1-e^{-x-h_k})_+^{k-1}\). Since
\((k-1)e^{-x-h_k}\to e^{-x-\gamma_{\rm E}}\), the limit equals
\(\exp(-e^{-x-\gamma_{\rm E}})\). Mean-square convergence implies
convergence in law, so this is the distribution of \(Y_\infty\).
Solving \(\exp(-e^{-x-\gamma_{\rm E}})=1-u\) gives the upper
quantile \(-\log(-\log(1-u))-\gamma_{\rm E}\). Integrating over
\(0<u<a\) shows \(U_a(Y_\infty)=g(a)\). In particular
\(g(1)=\mathbb E Y_\infty=0\).
The difference \(Y_\infty-Y_k\) is the sum of
\((S_k-k)Z_k\) and the independent centered tail. Since
\(\mathbb E S_k^2=k(k+1)\) and
\(\mathbb E(S_k Z_k)^2=h_k^2+\sum_{j=1}^{k-1}j^{-2}\), we obtain
\[
 \begin{aligned}
 \mathbb E|Y_\infty-Y_k|^2
   &=\operatorname{Var}(S_k)\,\mathbb E Z_k^2+\sum_{j\ge k}j^{-2}\\
   &=\frac{h_k^2+\sum_{j<k,\,j\ge1}j^{-2}}{k+1}
         +\sum_{j\ge k}j^{-2}
   \le\frac{h_k^2+2}{k+1}+\frac1{k-1}.
 \end{aligned}
\]
Here \(\operatorname{Var}(S_k)=k\), the first sum is at most
\(1+\int_1^\infty x^{-2}dx=2\), and the tail is at most
\(\int_{k-1}^\infty x^{-2}dx\). Sum the upper-fraction
inequality using
\[
 \sum_{i,n}\frac{\sqrt{\alpha_{i,n}}}{n}
 \le\left(\sum_{i,n}\alpha_{i,n}\right)^{1/2}
       \left(\sum_{i,n}n^{-2}\right)^{1/2}
 \le\pi\sqrt{3/2}.
\]
The same estimate applied to \(Y_\infty\) and zero proves
convergence of \(\mathcal D\).

For sufficiency take \(k=\lceil\exp(1+\mathcal D/\eta)\rceil\).
Then \(h_k\ge\log k\) gives \(h_k\delta_k\ge\eta\), so
\(11/(\mu_k\delta_k)\le11k/\eta\). This proves the last
assertion. For necessity note the quantitative lower bounds
\[
 \mathcal D\ge \mathcal D_k\ge\mathcal D_2
 =\sum_{i,n}\alpha_{i,n}(1-\alpha_{i,n})/n
 \ge R_*/2 .
\]
If \(k\ge\eta^{-2}\) and \(k\) is polynomially bounded, the
uniform approximation gives \(\mathcal D\le
h_k\eta+O(\eta\log(1/\eta))\). For smaller \(k\), the error at
\(k\) itself need not be small. We give a bound which works
even for bounded \(k\).

Put \(r=\min(a,1-a)\). For \(0<a\le1/2\), the inequality
\(-\log(1-u)\ge u\) gives \(g(a)\le r(1+\log(1/r))\).
For \(1/2<a<1\), use \(g(1)=0\) and write
\[
 g(a)=\int_0^r(\log\log(1/u)+\gamma_{\rm E})\,du
 \le r\big(\log(1+\log(1/r))+\gamma_{\rm E}\big).
\]
This is Jensen's inequality for \(\log\). For the small-\(k\)
case we need control of \(g(a)\) in terms of \(U_a(Y_k)\)
when the mass is very small.

Let \(L=\log(1/\eta)\) and take \(L\) sufficiently large.
For \(r<\eta^3\) the preceding bounds give
\(g(a)\ll r^{3/4}\le\eta^{3/2}r^{1/4}\), also at the endpoints.
Their total contribution is \(O(\eta^{3/2})\), by H\"older with
exponents \(4,4/3\), since \(\sum_{i,n} r_{i,n}\le3\) and
\(\sum_{i,n}n^{-4/3}<\infty\).

For the other terms we show that, when \(2\le k<\eta^{-2}\),
\begin{equation}\label{eq:r5necessity}
              h_k g(a)\ll L\,U_a(Y_k).
\end{equation}
First let \(\eta^3\le a\le1/2\). Condition on
\(t_1=E_1/S_k\). The other \(k-1\) proportions have conditional
mean \((1-t_1)/(k-1)\) each, so the conditional mean of \(Y_k\)
is \((k-h_k)(kt_1-1)/(k-1)\). The upper fraction of size \(a\)
for \(t_1\) starts at \(1-a^{1/(k-1)}\), since
\(\Pr(t_1>x)=(1-x)^{k-1}\) by simplex dilation.
Write \(b=a^{1/(k-1)}\). Then
\[
 \mathbb E[1-t_1\mid t_1\ge1-b]
  =\frac1a\int_0^b(k-1)y^{k-1}\,dy
  =\frac{k-1}{k}b .
\]
This event is admissible for the supremum defining \(U_a\).
Substitution in the affine conditional mean gives
\[
 U_a(Y_k)\ge a(k-h_k)(1-a^{1/(k-1)})
          \gg a\min\{k,\log(1/a)\}.
\]
Indeed \(h_k\le k/2\) by induction and
\(1-e^{-x}\ge\min(1,x)/2\) for \(x\ge0\).
Thus \(g(a)/U_a(Y_k)\ll1+L/k\). Now \(h_k\le1+2L\)
and \(h_k/k\le1/2\), proving \eqref{eq:r5necessity}.

Suppose \(a>1/2\) and \(r=1-a\ge\eta^3\).
Here \(U_a(Y_k)\ge a(1-a)\ge r/2\). This gives
\eqref{eq:r5necessity} if \(\log(1/r)<5\), and also if
\(k\le(1+L)^{10}\), since in the latter case the product
\(h_k g(a)/r\) is \(O((1+\log(1+L))^2)\).
Otherwise put \(j=\lfloor\log(1/r)/5\rfloor\). We have
\(1\le j\le3L/5<k/2\).
Require \(E_i\le1/8\) for \(1\le i\le j\), and require the sum
of the remaining \(k-j\) exponentials among the first \(k\)
to be at least \((k-j)/2\). Call the intersection \(A\).
Independence and Chebyshev's inequality give
\[
 \Pr(A)\ge(1-e^{-1/8})^j(1-4/(k-j))
          \ge e^{-3j}/2\ge r .
\]
On \(A\) the first \(j\) terms in \(k Z_k\) sum to at most
\(k h_{j+1}/(4(k-j))\le h_{j+1}/2\). By exchangeability
each remaining proportion has conditional expectation at most
\(1/(k-j)\). Consequently
\[
 \mathbb E[-Y_k\mid A]\ge h_{j+1}/2-j h_k/(k-j)
                 \ge h_{j+1}/4 .
\]
The last inequality follows from \(j\le3L/5\),
\(h_k\le1+2L\), \(k>(1+L)^{10}\) and \(h_{j+1}\ge1\).
Take a fraction of \(A\) of probability \(r\) with at least this
average, or thin independently. Complementation yields
\(U_a(Y_k)=U_r(-Y_k)\ge r h_{j+1}/4\).
Since \(1+\log(1+\log(1/r))\ll h_{j+1}\), this proves
\eqref{eq:r5necessity} in the last case as well.
Summing \eqref{eq:r5necessity} with weights \(1/n\) gives
\(\mathcal D\ll \eta^{3/2}+ L\mathcal D_k/h_k
\ll\eta L\), as required.
\end{proof}

\begin{corollary}\label{cor:entropy5}
If \(0<R_*\le1\), then
\[
 \mathcal D\le R_*\left(4+\log(1/R_*)+
                              \log(3\log(2/R_*))\right).
\]
In particular \(R_*\le C\eta\) gives
\(s=O_C(\eta^{-1-C}(\log(1/\eta))^C)\) for fixed \(C>0\)
as \(\eta\downarrow0\).
\end{corollary}
\begin{proof}
Write \(R=R_*\) and \(r_{i,n}=\min(\alpha_{i,n},1-\alpha_{i,n})\).
Compare the probability weights \(r_{i,n}/(nR)\) with
\(e^{-Rn}/(n Z)\), where
\(Z=-3\log(1-e^{-R})\le3\log(2/R)\).
By concavity of \(\log\), the expectation under the first law of
the logarithm of the second weight divided by the first is at most
zero. Equivalently
\[
 \sum_{i,n}\frac{r_{i,n}}n\log(1/r_{i,n})
       \le R\log(Z/R)+R\sum_{i,n}r_{i,n}.
\]
Zero weights are omitted. This also follows for infinite support
by the same expectation inequality, since the positive part of
the log ratio is integrable and \(\sum r_{i,n}\le3\).
Use \(g(a)\le r(1+\log(1/r))\) on both halves of the interval.
The resulting bound increases for sufficiently small \(R\).
Insert \(C\eta\) and use \(s\ll\exp(\mathcal D/\eta)/\eta\)
from the proof of \namedref{Theorem}{thm:gap-law}. For \(R=0\)
all the terms in \(\mathcal D\) vanish directly.
\end{proof}

\begin{corollary}[Arbitrary partitions]\label{cor:split}
Let \(k_{\min}\) be the least successful simplex length, allowing
partitions of the integer exponents as described below.
Uniformly as the original gap \(\eta\downarrow0\),
\[
       \log k_{\min}=\mathcal D/\eta+O(\log(1/\eta)).
\]
In particular the equivalence in \namedref{Theorem}{thm:gap-law}
is unchanged by permitting such partitions.
\end{corollary}
\begin{proof}
Partition a mass \(m\) at exponent \(e\) into masses \(me_j/e\)
at positive exponents \(e_j\) summing to \(e\). Allow arbitrary
mixtures of these operations. Write primes on the resulting
profile and its associated quantities. Set
\(d_{i,n}=|\alpha'_{i,n}-\alpha_{i,n}|\).
A partition with \(b\ge2\) parts increases the reciprocal cost by
\((b-1)m/e\) and changes the weighted mass by at most
\((b+1)m/e\le3(b-1)m/e\). Thus
\[
       V=\sum d_{i,n}/n\le3(\eta-\eta'),\qquad
       \sum d_{i,n}\le6 .
\]
If the changed test succeeds then \(\eta'>0\).
For \(d=|x-y|\), concavity and the endpoint values of \(g\) give
\[
       |g(x)-g(y)|\le\max\{g(d),g(1-d)\}
                             \le d(1+\log(1/d)).
\]
Indeed increments of fixed length decrease with their left
endpoint. For the last inequality use the bounds in the proof of
\namedref{Theorem}{thm:gap-law} and monotonicity of \(x(1-\log x)\)
on \((0,1]\). As in \namedref{Corollary}{cor:entropy5}, compare
\(d_{i,n}/(nV)\) with the exponential weights there, using
\(\sum d_{i,n}\le6\). For \(0<V\le1\) this gives
\[
  |\mathcal D'-\mathcal D|\le
  V(7+\log(1/V)+\log(3\log(2/V)))=O(\eta\log(1/\eta)).
\]
The case \(V=0\) is immediate. For \(k<\eta^{-2}\) use
\(\mathcal D_k'<h_k\eta'\le h_k\eta\) in the necessity argument
of \namedref{Theorem}{thm:gap-law}, with the original \(\eta\) in all
cutoffs. Thus \(\mathcal D'=O(\eta\log(1/\eta))\).
For \(k\ge\eta^{-2}\), the uniform approximation gives
\(\mathcal D'\le h_k\eta+O(\eta\log(1/\eta))\) even for
superpolynomial \(k\), since \((1+\log k)/\sqrt k\) decreases
for \(k\ge3\). This proves the lower bound on \(\log k_{\min}\)
using \(h_k\le1+\log k\). The upper bound follows by taking
\(k=\lceil\exp(1+\mathcal D/\eta)\rceil\) without splitting.
\end{proof}

\begin{example}[An exponential requirement stable under splitting]
\label{ex:26}
Give each of the three blocks masses \(1/2-\eta\) at exponent
two and \(1/2+\eta\) at exponent six, with \(0<\eta<1/2\).
Their total reciprocal cost is
\(3((1/2-\eta)/2+(1/2+\eta)/6)=1-\eta\). Then
\[
  \mathcal D=3\left(\frac{g(1/2-\eta)}2+
               \frac{g(1/2+\eta)}6\right)\longrightarrow2g(1/2)>0 ,
\]
since \(g(1/2)\ge U_{1/2}(Y_2)=1/4\). Allow any amount of either mass
to be split by partitioning an exponent \(e\) into positive
integers \(e_1,\ldots,e_b\), redistributing a mass \(m\) in
proportions \(e_j/e\). For \(b\ge2\) the increase of the reciprocal
cost is \((b-1)m/e\ge m/6\). A positive remaining gap \(\eta'\)
requires total changed mass at most \(6\eta\). By continuity
on the finite support \(\{1,\ldots,6\}\), the changed
\(\mathcal D\) has the same limit. For any successful lengths
\(k\), the bound \(\mathcal D_2\le h_k\eta'\) first forces
\(k\to\infty\), since \(\mathcal D_2\to1/2\).
Uniform approximation and \(\eta'\le\eta\) then give
\[
        \liminf_{\eta\downarrow0}\eta\log k\ge2g(1/2).
\]
Equality in the limiting rate is achieved without splitting
by the choice \(k=\lceil\exp(1+\mathcal D/\eta)\rceil\).
This is an obstruction to the particular simplex estimate.
It neither realizes the profiles by integers nor excludes a
different simultaneous construction of forms.
\end{example}

\subsection{An exact finite calculation for a coprime sum}
\label{sec:finite5}
To distinguish the limiting obstruction from a calculation on
actual integer data we compute a minimum length without taking
a limit. Here \(k\) is the length of the local simplex test and
not the final arithmetic parameter \(s\).

\begin{lemma}\label{lem:finite5}
With the notation of \namedref{Section}{sec:simplex-quota} put
\(V_k=kZ\). For \(0\le x\le k\), write \(P_k(x)=\Pr(V_k>x)\)
and \(E_k(x)=\mathbb E(V_k-x)_+\). Then
\[
\begin{aligned}
 P_k(x)&=\sum_{j=1}^{k-1}(-1)^{j-1}\binom{k-1}{j}
                          (1-jx/k)_+^{k-1},\\
 E_k(x)&=\sum_{j=1}^{k-1}\frac{(-1)^{j-1}}j\binom{k-1}{j}
                          (1-jx/k)_+^k,\\
 h_k\Psi_k(a)&=\min_{0\le x\le k}\{ax+E_k(x)\}.
\end{aligned}
\]
In either sum, truncation after an even number of terms is a lower
bound, and truncation after an odd number is an upper bound.
\end{lemma}
\begin{proof}
We use the exponential spacings identity
\cite[eqs.~(1.7)--(1.9), p.~194]{Renyi1953}.
Order \(k-1\) independent exponentials of mean one as
\(b_1\ge\cdots\ge b_{k-1}\ge b_k=0\).
The ordered density is \((k-1)!\exp(-\sum_{j<k}b_j)\).
Set \(d_j=j(b_j-b_{j+1})\). The inverse Jacobian is \(1/(k-1)!\),
the image is the positive orthant up to null sets, and
\(\sum d_j=\sum_{j<k}b_j\). Hence the \(d_j\) are independent
exponentials of mean one. After adjoining an additional
independent exponential for the slack coordinate and dividing by
the common total, the sum \(\sum d_j/j=b_1\) divided by that
total has law \(Z\). It is also the maximum of the first \(k-1\)
coordinates of a uniform simplex point, since ordering does not
change the maximum or the total.

Use the union of the \(k-1\) events that a coordinate exceeds
\(x/k\). A prescribed intersection of \(j\) events has volume
fraction \((1-jx/k)_+^{k-1}\), by translation followed by dilation.
Inclusion and exclusion give the first formula. On a point
belonging to \(m\ge1\) events the partial sum through \(l\) is
\(1-(-1)^l\binom{m-1}{l}\), by Pascal's identity, with binomial
coefficient zero for \(l\ge m\). This proves the two bounds,
also valid when \(m=0\). Integrate from \(x\) to \(k\) to obtain
the second formula and its bounds. Finally,
\(\mathbb E[V_k\mathbf1_A]\le ax+E_k(x)\) for \(\Pr(A)=a\),
with equality at an upper quantile by continuity. This proves
the last identity, including the endpoints.
\end{proof}

\begin{proposition}[A finite minimum]\label{prop:finite5}
For the coprime sum
\[
           57^2+1624^2=1625^2
\]
the least \(k\ge2\) with \(\delta_k>0\) is \(909131792\),
even allowing partitions of whole prime exponents within the
three integers. This is a minimum for the stated test only.
\end{proposition}
\begin{proof}
We have \(57=3\cdot19,\ 1624=2^3\cdot7\cdot29\) and
\(1625=5^3\cdot13\). Their supports are disjoint and the
squares are \(3249,2637376,2640625\), respectively.
The radical is \(1504230\), strictly below \(1625^2\) and
strictly above \(1625^2/2\). Any nontrivial partition of even
one prime exponent multiplies the grouped radical by at least
two. Its gap would become negative, excluding success because
\(\Psi_k(a)\ge a\). In contrast to the preceding asymptotic
example we are considering genuine integer factorizations here.

Write \(l(v)=\log v/\log 1625\). The five nonzero pairs of
mass and exponent are
\[
 (l(57),2),\ (l(203),2),\ (3l(2),6),\
 (l(13),2),\ (3l(5),6).
\]
For this list define \(C_k=\sum_{(a,n)}h_k\Psi_k(a)/n\).
Then \(C_k=\mathcal D_k+(1-\eta)h_k\). For \(i\le k\le j\)
\namedref{Theorem}{thm:gap-law} gives
\[
 C_k-h_k=\mathcal D_k-\eta h_k\ge
      C_i-(1-\eta)h_i-\eta h_j .
\]
The table gives strict lower bounds for the right side. The final
row instead bounds \(h_k-C_k\) at the first success.
\[
\begin{array}{rrl}
 i&j&\text{lower bound}\\\hline
 2&9999&0.037\\
 10000&499999999&0.020\\
 500000000&909119999&3.90\cdot10^{-7}\\
 909120000&909131791&2.99\cdot10^{-11}\\\hline
 \multicolumn{2}{r}{k=909131792}&1.02\cdot10^{-11}
\end{array}
\]
For clarity we specify the entire interval calculation, implemented
in \texttt{simplex\_exact.py}.

\smallskip
\noindent\emph{Quantile brackets.}
At \(k=2\) use \(\Psi_2(a)=2a-a^2\). At each larger left
endpoint and the proposed successful length take, for each mass,
rational points \(u<v\) bracketing the minimizer of
\(f(x)=ax+E_k(x)\). The program searches for an approximate
point using bisection with the first 21 terms of \(P_k\) on
\([\log k-3,\log k+4]\), rounds the point to a multiple of
\(10^{-10}\), then adds and subtracts \(10^{-8}\).
The search needs no accuracy assumption. The actual checks are
\(P_k(u)>a>P_k(v)\) using 30 and 31 terms of
\namedref{Lemma}{lem:finite5}, and \(0<u<v<k\).
Convexity and \(f'(u)=a-P_k(u)<0\) give
\[
 au+E_k(u)+(a-P_k(u))(v-u)
          \le h_k\Psi_k(a)\le au+E_k(u).
\]
Use the upper tail bound in the lower estimate and bound the
expected excess in both directions. To evaluate the powers,
round the base down and up on the grid of step \(10^{-360}\).
Use repeated squaring and multiplication, rounding down at
each lower endpoint and up at each upper endpoint. All factors
are nonnegative. Multiply by the integer binomials, divide
outwards by \(j\) for the expected excess and interchange lower
and upper endpoints on subtraction. The final sums and rational
operations use exact fractions.

\smallskip
\noindent\emph{Logarithms and harmonic numbers.}
For comparison with the digamma expansion, see
\cite[eqs.~5.4.14, 5.11.2 and \S5.11(ii)]{DLMF}.
For each logarithm of \(x\ge1\) write \(x=2^b y\),
\(1\le y<2\). For \(y\) and for \(2\) put \(z=(y-1)/(y+1)\)
using the corresponding argument. Sum \(2z^{2j+1}/(2j+1)\)
for \(0\le j<40\), with remainder between zero and
\(2z^{81}/(81(1-z^2))\), by integrating the geometric series.
This is \texttt{log\_bounds} in \texttt{scale\_checks.py}.
Compute \(h_m\) exactly through \(m=1000\). For \(k\ge m=1000\)
set \(d_k=h_k-\log k+1/(2k)+1/(12k^2)\). Then
\[
      -1/(120(m-1)^4)\le d_k-d_m\le0 .
\]
Indeed \(d_{j+1}-d_j\), as a function of \(x=1/j\), equals
\(x-\log(1+x)-x^2/(2(1+x))-x^3(2+x)/(12(1+x)^2)\).
It vanishes at zero and has derivative \(-x^4/(6(1+x)^3)\).
Its absolute value is at most \(1/(30j^5)\).
Summing gives
\[
 0\le d_m-d_k\le \frac1{30}\sum_{j=m}^{k-1}j^{-5}
 \le\frac1{30}\int_{m-1}^\infty x^{-5}\,dx
 =\frac1{120(m-1)^4}.
\]
These enclosures prove the four failures and the success in
the table, completing the calculation.
\end{proof}

\section{Power tests with a charge proportional to the excess multiplicity}
\label{sec:overlap}

All notation in this section is local. For a length \(s\ge10^6\), prime \(p\), integer
\(D\ge s^6p^{s-1}\) and positive constants \(\beta,a,r\) with
\(r>a\), write
\[
 B=\frac{D}{2(\log s+\beta)},\qquad P=D/2-aB .
\]
For a fourth constant \(t\) define thresholds
\[
           Q_n=(n-1)D/2-(nr-t)B\qquad(n\ge2).
\]
The thresholds need not be integers. A lower bound on an order
is always interpreted by rounding up. The choice \(t=r\) makes
the loss from the ideal power order proportional to \(n-1\).
This removes the loss on the first copy of each prime.

\begin{theorem}\label{thm:overlap}
Over an algebraically closed field of characteristic \(p\), take
three invertible Witt-linear charts for which the first rows of the maps to the new coordinates give
pairwise distinct lines on reduction. In the convention
\(f_C=f\circ C\) these are the rows of \(C^{-1}\). For either of the following
choices, with \(g=0.40194\), there exists a nonzero homogeneous
polynomial \(F\) of weight \(D\) satisfying in each chart \((X,Y)\)
\[
       \ord_X F\ge P,\qquad v_{G_0} F(G^n,Y)\ge Q_n
                                      \quad\text{for all }n\ge2.
\]
Here \(G\) is an independent Witt vector and
\[
\begin{array}{c|rrrr}
 &\beta&a&r&t\\\hline
 \mathrm{I}&2.70&1.064&1.2681&1.2681\\
 \mathrm{II}&1.83&1.984g&2.484g&0 .
\end{array}
\]
In particular row II gives the directional and power thresholds
with coefficients \(0.992,1.242\) whenever
\(\varepsilon(\log s+1.83)\ge0.40194\).
\end{theorem}

\begin{proof}
We use the energy filtration of OpenAI
\cite[Lemma~2.2, p.~11]{OpenAI} and the exponential weighting
in Yao's homogeneous count \cite[Prop.~3.1, pp.~6--9]{Yao}.
There is an additional rank saving. After testing one direction
on every power, use that same direction as complement in each
remaining chart. The complementary coefficients then lie in a
smaller space. We keep track of its dimension at every energy.

\emph{Filtered one-variable spaces.}
For \(0\le k\le D\) let \(A_k\) be the space of forms of weight
\(k\) on one Witt vector, with energy \(jp^j\) on slot \(j\)
for \(0\le j<s\). Write \(A_{k,l}\) for the subspace of energy
at most \(l\), with the convention that negative bounds give
zero. For \(P\le k\le D-P\) set
\[
 K_k=\{f\in A_k:v_{G_0}f(G^n)\ge Q_n\ \text{for all }n\ge2\}.
\]
Give \(K_k\) its induced filtration and \(A_k/K_k\) the quotient
filtration. These are finite-dimensional spaces. The test may
be represented by the linear map taking a polynomial to its
coefficients below \(Q_n\) at every power. At fixed energy \(l\)
a nonzero such coefficient would require positive-slot weight
greater than
\[
                 nk-Q_n=D/2+B\{n(r-a+w)-t\},
                 \qquad w=(k-P)/B.
\]
The positive-slot weight is at most the output energy,
which is at most \(l\) by the substitution estimate. A violation
therefore requires \(D/2+B\{n(r-a+w)-t\}<l\). Since
\(r-a+w\ge r-a>0\), this excludes all sufficiently large \(n\).

For a filtered space \(M\) write
\[
    [M]=\sum_{l\ge0}e^{-l/B}
             (\dim M_l-\dim M_{l-1}).
\]
This is additive for a subspace and its quotient with the
indicated filtrations. It is multiplicative for tensor products
with the sum filtration. Indeed choose bases adapted to the
filtrations by extending bases one step at a time. Pairs of basis
vectors with sum of their first levels at most \(l\) form a basis of
the tensor filtration at level \(l\). A basis of a filtered subspace
can be included in such a basis of its ambient space by extending
first at each level in the subspace and then in the ambient space.
The resulting tensor bases also show that intersecting the ambient
filtration with a tensor product of subspaces gives the sum
filtration of their induced filtrations.

Define
\[
 C=\prod_{j=1}^{s-1}(1-e^{-jp^j/B})^{-1},\qquad
 f_k=[A_k]/C,\qquad c_k=[A_k/K_k]/C
 \quad(P\le k\le D-P),
\]
using \(f_k\) also for all other \(0\le k\le D\).
For later use, if \(b_l\) are the dimensions of any one of
these filtrations, then
\[
 [M]=(1-e^{-1/B})\sum_{l\ge0}e^{-l/B}b_l .
\]
Consequently an upper bound at each cumulative level gives an
upper bound after weighting. Also, the same identity may be
used for a signed sum of dimension bounds.

\emph{Testing in succession.}
Fix a common ambient cutoff \(l\). Impose the three directional
orders first. Each costs at most the sum over \(k<P\) of the
dimensions of the filtered spaces \(A_k\otimes A_{D-k}\) at level
\(l\). The chart maps and their inverses preserve this filtration.
As in \namedref{Corollary}{win:forms}, we may replace each complement
by any of the two other first rows, since the determinant is a
unit. Explicitly, with the first vector \(X\) fixed, a new
complement has the form \(Z=uX+vY\) with \(v\) invertible.
The forward and inverse substitutions preserve the filtration by
first-vector weight, as \(X\) is unchanged and all weights in
the substituted second vector are nonnegative. After \(X=G^n\)
the map
\[
 (G,Y)\longmapsto(G,uG^n+vY),\qquad
 (G,Z)\longmapsto(G,v^{-1}(Z-uG^n))
\]
and its displayed inverse fix \(G_0\). They preserve every
ideal \((G_0^m)\) and hence the exact power valuation.
Therefore, in any such chart, only the central blocks
\(P\le k\le D-P\) can remain.

Test the first direction at every power, using the second direction
as complement. Write \(h=D-k\). In a central block
\(A_k\otimes A_h\), this costs at most the level-\(l\) dimension
of \((A_k/K_k)\otimes A_h\). Indeed the complementary monomials
separate the tests coefficient by coefficient, and the filtered
quotient basis just constructed gives the bound.

Now test the second and third directions, each time using the
first as complement. In either chart the prior power conditions in
that complementary direction still hold. They imply that the
block lies in \(A_k\otimes K_h\). In detail, expand in the
monomials of the selected vector. They are independent after
substituting a power in the complementary vector, and tests in
that vector with this choice of complement are equivalent to
the original ones. Hence each coefficient is in \(K_h\).
The energy filtration is the induced one by the tensor basis
argument. The new cost is at most the level-\(l\) dimension of
\((A_k/K_k)\otimes K_h\). No independence between the three
charts is assumed.

Weight these inequalities and divide by \(BC^2\).
Subtracting three copies of the directional cost from the input
count leaves
\[
  J_D=\frac1B\left(
   \sum_{P\le k\le D-P} f_k f_{D-k}
              -\sum_{k>D-P}f_k f_{D-k}\right).
\]
Indeed the input has a central sum and two equal tails by
reflection \(k\mapsto D-k\). Each directional order costs at
most one tail. The net lower bound is therefore the central
sum minus one tail. For the power tests, the first chart costs
\(c_k f_h\) in normalized block units and each later chart costs
at most \(c_k(f_h-c_h)\). Thus the remaining power cost is at most
\begin{equation}\label{eq:overlap-cost}
  \frac1B\sum_{P\le k\le D-P}
              (3c_k f_{D-k}-2c_k c_{D-k}).
\end{equation}
If this quantity is smaller than \(J_D\), some common cutoff
has positive dimension left, by the cumulative identity for \([M]\).

\emph{Distribution bounds.}
Let \(\mathcal D\) denote the distribution function of
\(X_+/B-\log s\), where \(X_+=\sum_{j=1}^{s-1}p^ju_j\) with
\(u_j=\lfloor B Z_j/p^j\rfloor\) for independent exponentials
\(Z_j\) of rates \(j\). Each tuple has probability
\(C^{-1}\exp(-\sum_j jp^ju_j/B)\). Put
\[
 F_*(x)=\exp(-e^{-x}),\qquad
 H(w)=F_*(\beta-a+w),\qquad d=10^{-14}.
\]
The distribution estimates of \namedref{Section}{sec:window} give
\[
 \mathcal D(x)\ge F_*(x)\quad(x\ge0),\qquad
 \mathcal D(x)\le(1+1/s)F_*(x)\quad(x\in\mathbb R).
\]
For clarity, the rounding error is at most
\(2(\log s+2.70)/s^5<d\), and its product with \(s\) is less
than \(10^{-6}\). Thus the same bounds
\eqref{win:cdf}--\eqref{win:upper} apply. The quadratic in
\eqref{win:upper} has maximum less than \(0.502\), and
\(e^{0.502/s}\le1+1/s\).

Writing \(v=(k-D/2)/B\), one has \(f_k=\mathcal D(\beta+v)\) since
the base exponent is fixed by the positive slots. Define
\[
       f(v)=F_*(\beta+v)F_*(\beta-v),\qquad
       J=2\int_0^a f(v)\,dv-\int_a^\infty f(v)\,dv.
\]
As \(\beta-a>0\), the two lower bounds apply in the central
interval. The upper bound on the tail costs a factor at most
\(1+3/s\). The function \(f\) decreases on the positive axis.
Each half of the central lattice sum dominates the corresponding
integral except for an initial interval of length at most \(1/B\).
The positive tail sum is bounded by the corresponding integral
plus \(1/B\). Since \(\int_a^\infty f<8\), it follows that
\[
                        J_D\ge J-24/s-4d.
\]
Indeed \(f\le1\) and on \(v\ge7\),
\(e^{v-\beta}\ge e^{4.3}e^{v-7}>50+v-7\).

In a central block we have \(H(w)\le f_k\le(1+1/s)H(w)\).
For \(c_k\), count all possible output rows of the one-variable
map. At each cutoff its rank is bounded by the number of these
rows of energy at most that cutoff. At a fixed power and choice
of positive slots there is only one possible base exponent.
Dropping its nonnegativity gives
\[
 c_k\le\sum_{n\ge2}
       \{1-\mathcal D(\beta-t+n(r-a+w))\}.
\]
The cumulative identity justifies weighting this count, or
equivalently one may sum its nonnegative row contributions first.
All arguments are positive in the two rows of the theorem.
Set
\[
 x=e^{-\beta+t},\quad q=e^{-(r-a+w)},\quad
 R(y)=\frac{y^2}{1-y},\qquad
 S(w)=xR(q)-\frac{x^2}2R(q^2)+\frac{x^3}6R(q^3).
\]
The inequality \(1-e^{-z}\le z-z^2/2+z^3/6\) for \(z\ge0\),
summed with \(z=xq^n\), gives \(c_k\le S(w)\).
The cubic is increasing on the nonnegative axis, so \(S\)
is decreasing. In both rows \(S(0)<1\) and \(S(a)<0.20\),
as certified below. Also \(H(0)>0.65\).

\emph{A rank bound with both variables retained.}
The negative sign in \eqref{eq:overlap-cost} requires care.
Replacing its two factors by upper bounds in that term alone
would be invalid. Pair the summand for \(k\) with the one for
\(h=D-k\), taking \(0\le w\le a\), and write \(w'=2a-w\).
Their average equals
\[
 \tfrac32(c_k f_h+c_h f_k)-2c_k c_h .
\]
For a middle block this is its single summand. The expression
is affine in each of \(c_k,c_h\) separately. On the rectangle
\([0,S(w)]\times[0,S(w')]\) its maximum occurs at a corner,
by first maximizing one affine function and then the other.
Put \(S_1=S(w)\), \(S_2=S(w')\). Subtract the expression
from \(\tfrac32(S_1 f_h+S_2 f_k)\). At the four corners
\((0,0),(S_1,0),(0,S_2),(S_1,S_2)\) the differences are
respectively
\[
 \tfrac32(S_1 f_h+S_2 f_k),\qquad
 \tfrac32 S_2 f_k,\qquad \tfrac32 S_1 f_h,\qquad 2S_1S_2.
\]
Since \(S_2<0.20<3f_h/4\), the third difference is at least
the fourth. The first is at least the second and \(f_k\ge H(w)\).
Consequently the difference on the whole rectangle is at least
\[
        D_*(w)=S(2a-w)\min\{2S(w),\tfrac32 H(w)\}.
\]
Apply the same formula by reflection when \(w>a\).
Put
\[
    W=\int_0^{2a}S(w)H(2a-w)\,dw,\qquad
    C_*=2\int_0^a D_*(w)\,dw.
\]
The decreasing integrand of \(W\) is bounded by one. The
lattice sum for it is at most \(W+1/B\). For the correction,
the total variation of \(D_*\) on \([0,a]\) is at most
\(2+2+3/2<6\). Indeed the first factor increases and is at most
one. The second factor is at most two, and its variation is
at most the sum of the variations of the two entries of the
minimum. These statements follow by telescoping differences of
products, and by bounding a difference of minima by the sum of the
two absolute differences. Reflection doubles the variation.
Consequently the normalized lattice sum of the correction is at
least \(C_*-16/B\). To see this, on each full mesh interval the
error is bounded by the interval length times its variation, and
the two possible incomplete end intervals together cost at most
\(4/B\).

Thus the remaining power cost is bounded by
\[
        3(1+1/s)(W+1/B)-C_*+16/B.
\]
Since \(W\le2a<2.13\), \(s\ge10^6\) and \(1/B\le d\), the
combined loss is bounded by
\[
 \frac{24+3W}{s}+4d+\frac{3(1+1/s)+16}{B}
 \le \frac{30.39}{s}+24d <0.00004 .
\]
Thus the final signed dimension divided by \(BC^2\), after
weighting, is at least
\begin{equation}\label{eq:overlap-sign}
                   J-3W+C_*-0.00004 .
\end{equation}

\emph{Finite certificate.}
The entries in the following table are integers on a common
scale of \(10^9\). They bound \(J,C_*\) from below and
\(W\) from above.
\[
\begin{array}{c|rrr}
  &J&W&C_*\\\hline
 \mathrm{I}&580556650&194805958&3962166\\
 \mathrm{II}&365497290&123441418&4973788
\end{array}
\]
For reproducibility let \(M=80000\), \(b=\lfloor Ma\rfloor\),
\(d_0=\lceil2Ma\rceil\), \(v_i=i/M\). The sums used are
\begin{align*}
 J&\ge\frac2M\sum_{i=1}^{b} f(v_i)
      -\frac1M\sum_{i=b}^{7M-1} f(v_i)-10^{-20},\\
 W&\le\frac1M\sum_{i=0}^{d_0-1}S(v_i)H(2a-v_i),\\
 C_*&\ge\frac2M\sum_{i=0}^{b-1} S(2a-v_i)
                 \min\{2S(v_{i+1}),\tfrac32 H(v_i)\}.
\end{align*}
The first two follow from monotonicity and the tail estimate
\(\int_7^\infty f\le e^{-50}<10^{-20}\). For the last sum
take the smaller endpoint value of each factor or entry of the
minimum separately. Round outwards to the grid of step \(10^{-25}\)
using the thirty directed squarings in \namedref{Section}{sec:window}
for every exponential. All exponential arguments have absolute
value below \(200\). For \(S\), the upper bound uses the lower
bound for the subtracted term, and conversely. The file
\texttt{overlap.py} evaluates these rational inequalities.
In the same units the two lower bounds for
\eqref{eq:overlap-sign} are
\[
 \begin{aligned}
 580556650-3(194805958)+3962166-40000&=60942,\\
 365497290-3(123441418)+4973788-40000&=106824 .
 \end{aligned}
\]
Each exceeds \(10^4\) in these units, or \(10^{-5}\) after
rescaling. The program retains the finer endpoints in this
last subtraction and reports \(60945\) and \(106827\) after
rounding the final margins down. The inequalities above need
only the printed columns.
The positive weighted difference proves the existence assertion.
For row II, increasing \(\varepsilon\) beyond
\(g/(\log s+1.83)\) decreases both required lower bounds, as claimed.
\end{proof}

\subsection{What a uniform estimate on multiplicities can detect}
\label{sec:uniformdual}

The factor \(n-1\) in row I of \namedref{Theorem}{thm:overlap} has
a second explanation. We describe the information retained by
a purely numerical relaxation of the multiplicities. Here the
power quotas are the same in the three directions. The argument
uses only convexity in the plane.

Let \(E\ge2\) be an integer. For \(1\le n\le E\) let \(b_n\)
be the required order divided by \(nD\), with \(b_1=0\) and
\(0\le b_n\le 1/2\). In the notation of \namedref{Theorem}{thm:quota},
the quantities
\[
 m_n=\frac1H\sum_{i=0}^2\log g_{i,n}
\]
are nonnegative, with absent factors interpreted as one. The
test below relaxes them to arbitrary nonnegative real numbers,
keeping a fixed total mass \(U=\sum_n n m_n>0\) and an upper
bound \(R\) for \(\sum_n m_n\). It is a statement about this
relaxation. It does not assert that the extremal profiles are
realized by integer sums.

\begin{proposition}\label{prop:uniformdual}
For \(U/E\le R\le U\),
\[
 \min_{\substack{m_n\ge0,\ \sum_n n m_n=U\\\sum_n m_n\le R}}
        \sum_n n b_n m_n
 =
 \max_{\substack{z\ge0,\ y\in\mathbb R\\y-z/n\le b_n\ (1\le n\le E)}}
                       (Uy-Rz).
\]
Both extrema are attained, and a minimizing profile may be chosen
with at most two nonzero entries. In particular there is a quota
profile \(b'_n=(y-z/n)_+\) below the original one, with the same
minimum and with \(y\le z\).
\end{proposition}
\begin{proof}
Any displayed pair of feasible choices satisfies
\[
 \sum_n n b_n m_n\ge yU-z\sum_n m_n\ge yU-zR.
\]
To see that this can be sharp, write \(x_n=1/n\),
\(\mu_n=nm_n/U\), and \(r_*=R/U\). The \(\mu_n\) are
probabilities and their mean of \(x_n\) is at most \(r_*\).
The attainable pairs of means of \(x_n,b_n\) constitute the
convex hull of the finitely many points \((x_n,b_n)\). Its lower
boundary is the graph of a continuous piecewise affine convex
function \(h\) on \([1/E,1]\). Every point of the graph lies
on a segment between two given points, allowing a degenerate
segment at a vertex. Indeed each straight edge joins vertices
of the hull, which are among its generating points. This also
covers the case of collinear data.

As \(h(1)=0\) and \(h\ge0\), convexity implies that \(h\) is
nonincreasing. More explicitly, if \(x<x'\le1\), write
\(x'\) as a convex combination of \(x\) and \(1\) and use
\(h(1)=0\le h(x)\). Thus the constrained minimum of the
second mean is \(h(r_*)\), obtained using at most two indices.
Extend an adjacent edge at \(r_*\) to a supporting line
\(y-zx\), choosing the edge containing the point if it is in
the interior of one. Its slope is nonpositive, so \(z\ge0\).
The successive edge slopes of a convex graph are nondecreasing.
Hence this line lies below the graph on both sides and
\(y-zx_n\le b_n\) for every \(n\). Its value at \(r_*\) gives
\(Uy-Rz=Uh(r_*)\), proving equality.

At \(n=1\) the supporting inequality gives \(y\le z\).
Truncation at zero retains the pointwise upper bounds \(b_n\)
and still dominates the same supporting line. Therefore the
minimum for the truncated profile is both at most and at least
the former minimum.
\end{proof}

For a fixed directional requirement, passing to this lower
profile preserves the existence of any simultaneous polynomial
already obtained. In the relaxed calculation a nonlinear symmetric
sequence cannot provide a better guaranteed contribution than
all the truncated affine choices. The special case \(z=y\ge0\)
gives \(nb'_n=(n-1)y\), which is precisely the form of row I
before the small losses from changing the target and taking
increments. The proposition does not prove that the best local
construction has \(z=y\). It also leaves open improvements
from direction-dependent quotas or from arithmetic restrictions
on the possible profiles.

\section{A smaller scale in the one-target obstruction}\label{sec:r5scale}

We revisit the proof of \namedref{Lemma}{lem:r4obstruction} at the level
of the individual transport and tensor estimates. All paths in this
section are relative to
\href{https://github.com/openai/math/tree/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC}{OpenAI's \texttt{lean/OAI/NumberTheory/ABC} at revision
\texttt{0a7d702ba75d}}, accompanying \cite{OpenAI,OAICode}.
Names in typewriter font are declaration names, relative to the
module namespace. The argument is a mathematical adaptation of
the cited proofs. No verification by the Lean kernel is asserted for
the changes below.

Yao \cite[Sections~4 and~20]{Yao} already reduced the exponent
in the logarithm of the digit parameter from \(300\) to \(90\)
for two specified counting estimates. In particular Yao uses mask
budget \(s^{79}\), an intermediate logarithmic scale between
\(s^{90}/4\) and \(s^{90}/2\), and a price range of length at most
\(3k^6s^{21}\). Proposition~4.1 there is an arithmetic implication
for the two rows of that paper. Its statement does not give an
obstruction for arbitrary integral probes. The separate proof
archive mentioned in Section~20 is excluded from the manuscript
sources. We do not use any assertion about its internal interfaces.
Instead we vary the leakage from the common first transport, the
permitted fraction of exceptional channels and the geometry of the
four price sites together.

\subsection{Inputs and order of proof}
The input on equivariant polarization is from
\cite[Section~5]{OpenAI}. We use the orbit and packet constructions
of \cite[Sections~6 and~7]{OpenAI}, the elementary words and
interpolation of OpenAI and the price comparisons specified below.
First we verify the jet budget and construct a decoder. Next we
construct integer matrices independently of the decoding prime and
bound the ranks after reduction. Finally we fix the price over
\(\mathbb Q\), construct a marked tensor and only then select a
prime for its recovery. We do not instantiate
a statement requiring the original \texttt{Scale} at new parameters.
We give the decoding, integral transport and price argument below
to make explicit which inputs are applied, and in which order.
This is a proof on paper relying on the stated external results.
The modified argument has not been checked end to end by a formal
proof assistant.

\begin{theorem}[A smaller scale for a single distinguished label]\label{thm:r5scale}
In \namedref{Lemma}{lem:r4obstruction} make the following replacements,
\[
 s\ge2048,\qquad k\ge\exp(12\cdot10^{39}s^{72}\log s),
               \qquad X\ge\exp(k^{10}).
\]
For \(2048\le s<10000\) require the certificate degree at most
\((s+3)Tp^{s-1}\). For \(s\ge10000\) the original degree
\(s^2Tp^{s-1}\) suffices. Retain all other hypotheses, including
\(T=k^6q/s^3\) and the inclusive radius \(Tp^{s-1}/s^3\).
Then the data in that lemma cannot exist.
\end{theorem}

\subsection{Choice of parameters}
Assume that the data excluded by the theorem exist. Put
\(n=k^6\) for the number of channels, \(Q=k^3\) for the input
dimension bound and \(h_*=TH,\ h_\ell=TX^{995}\) for the
distinguished and replacement heights. Use the following notation
for the quantities of \texttt{Scale} in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Scale.lean}{\nolinkurl{Scale.lean}}
and \texttt{Scene} in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/Scene.lean}{\nolinkurl{Cost/Scene.lean}}.
Here \(B\) denotes the logarithmic budget for the first mask,
and \(g\) also plays the role of the output mask multiplier.
\[
 \begin{aligned}
  \rho&=s^{-3}, & \zeta&=s^{-1},\\
  \gamma&=s^{-3}, & a&=s^{-7}, &\beta&=1/(5s^8),\\
  B&=10^{33}s^{63}\log s, &\lambda&=1/(4096s^4), &\kappa&=11000s^8,\\
  g&=3\cdot10^7s^{12}, &t&=6\cdot10^{-13}s^{-24}, &\Delta&=nt^2B.
 \end{aligned}
\]
Let \(C_*=s+3\) below \(10000\) and \(C_*=s^2\) otherwise.
Thus \(\Delta=36\cdot10^7ns^{15}\log s\).
The conditions \texttt{Fits} in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Assembly/Plan.lean}{\nolinkurl{Assembly/Plan.lean}} are
\(2\le q\le T^2\) and \(\gamma nq\le T\le2\gamma nq\).
They hold since \(q\ge H^3\), \(n\ge s^3\) and \(\gamma nq=T\). The numbers of positions used in the
marked tensor and the full list, respectively, are
\[
             m_*=\lceil e^{100nB}\rceil,\qquad
             N_*=\lceil e^{1000nB}\rceil .
\]
In particular
\(100nB\le\log m_*\le101nB\) and
\(\log N_*\le1001nB\) since a ceiling costs at most a factor
two on numbers at least one. The two elementary bounds
\begin{equation}\label{eq:r5powers}
               s^{300}\le k,\qquad k^{10000}\le X
\end{equation}
still hold, by \(300\log s\le12\cdot10^{39}s^{72}\log s\) and
\(10000\log k\le k^{10}\). Thus \(k\ge s^{300}\) and \(\log X\ge k^{10}\ge s^{300}\).
Also \(q\le T\le H^5\) since \(1\le k^6/s^3\le H\),
and \(\log H=1000\log X\le X\) since \(X\ge10^{10}\).

\subsection{Decoding with the degree in the central variables}
\label{sec:r6decoder}

All paths in this subsection refer to the ABC development of
OpenAI at revision \texttt{0a7d702ba75d}. We adapt the coefficient
pairing of \texttt{inflate\_correct} in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Decoder/Inflate.lean}{\nolinkurl{Decoder/Inflate.lean}},
\texttt{readJets} in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Decoder/JetDecode.lean}{\nolinkurl{Decoder/JetDecode.lean}} and
\texttt{hasDecode\_frame} in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Decoder/Robust.lean}{\nolinkurl{Decoder/Robust.lean}}. The gain comes from retaining the
central substitution identity \texttt{combine\_subst} of
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Decoder/Transfer.lean}{\nolinkurl{Decoder/Transfer.lean}}
when handling unrestricted inputs. In the old joint budget
each exceptional channel was charged the entire ambient cutoff
\(4s^2q p^{s-1}\). We will charge only the degree of the polarized
residual in its central variable, at most \(sq p^{s-1}\).

\smallskip
\noindent\emph{Conventions.}
Throughout this subsection the Witt length \(s\ge2\), the packet
parameter \(q\ge s^3\) and the channel count \(n\ge1\) are integers.
Let \(0<a\le1/4\) be the aperture parameter, \(p\) a prime and
\(\Pi=p^{s-1}\). The slot numbered \(\nu\) of a Witt vector has
weight \(p^\nu\), \(0\le\nu<s\). In a polynomial the weight
of a monomial is the sum of variable weights with multiplicities.
An upper bound on weight applies to every nonzero coefficient.
The group \(\mathcal U\) consists of integral upper unitriangular
matrices of size \(s+1\), with rows indexed from zero.
Write \(c(y)=I+yE_{0s}\) for the central translation by
\(y\in\mathbb Z\), with \(E_{0s}\) the indicated matrix unit.
An axis is an input coordinate. Use \(m\ge1\) axes, a finite label
set \(\mathcal I\), and integer vectors \(z_i\in\mathbb Z^m\)
for \(i\in\mathcal I\). Fix positive dimensions \(N_r,N_c\) and
nonnegative degree and radius bounds \(d,r\), allowed to depend
on \(p\). For each \(i\) let \(S_{i,l}\), \(l\in\{0,1,2\}\),
be probe matrices of common shape
\(N_r\times N_c\) over \(\mathbb F_p\), with distinguished index
\(l=0\). A certificate at label \(i_0\) is a polynomial matrix
\(G\) of shape \(N_c\times N_r\) in the slots of \(m\) Witt
vectors, of entrywise weight at most \(d\), such that
\[
    G(S_{i,0}-S_{i,l})\equiv0\quad\text{at }z_i,\qquad
    G S_{i_0,0}\equiv I\quad\text{at }z_{i_0}.
\]
These congruences require equality of all Witt jets through weight
\(r\), inclusively. Integer coordinates are mapped by the ring
homomorphism \(\mathbb Z\to W_s(\mathbb F_p)\). More precisely,
subtract the two sides and substitute the Witt sum of the given
center and an independent generic increment in each axis.
Every coefficient of increment weight at most \(r\) must vanish.
In the application each \(S_{i,l}\) here is the reduction of
the correspondingly indexed integral probe. This is
\texttt{HasCert} of \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Certificate.lean}{\nolinkurl{Certificate.lean}}.

\smallskip
\noindent\emph{Signs and polarization.}
For an integral \(n\times m\) matrix \(\mathsf A\) call the following
the moment conditions, for every \(u\in\mathbb R^m\),
\[
  \sum_j(\mathsf Au)_j^2=n\sum_xu_x^2,\qquad
  \sum_j(\mathsf Au)_j^4\le3n\left(\sum_xu_x^2\right)^2 .
\]
In our application \(m\le Q\), \(Q\) is a power of two and \(n=Q^2\).
For completeness the construction in \texttt{Polar.signs}
of \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Polar/Signs.lean}{\nolinkurl{Polar/Signs.lean}} specializes as follows. Choose distinct
\(x_1,\ldots,x_m\in\mathbb F_Q\), a nontrivial additive character
\(\chi\) with values in \(\{1,-1\}\), and rows
\[
       \mathsf A_{(b,c),i}=\chi(bx_i+cx_i^3)
                      \quad((b,c)\in\mathbb F_Q^2).
\]
The average of a product of column entries vanishes unless both
the sum of the corresponding \(x_i\)'s and the sum of their cubes
vanish. This follows by summing over \(b,c\) separately and using
a translation on either nontrivial character sum. For two columns
this requires equality. Four distinct elements with zero sum
can be written \(x,y,z,x+y+z\), and their cubes sum to
\((x+y)(y+z)(z+x)\ne0\).
If a pair repeats, characteristic two cancels that pair and
the other two must be equal. Thus only the pairings contribute
to the fourth moment. Its average equals
\[
 \sum_i u_i^4+6\sum_{i<j}u_i^2u_j^2
 =3\left(\sum_i u_i^2\right)^2-2\sum_i u_i^4
 \le3\left(\sum_i u_i^2\right)^2.
\]

Let \(q_0\) be any integer with \(2\le q_0\le q\). We use
\texttt{Polar.polar} of \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Polar.lean}{\nolinkurl{Polar.lean}}, with its statement in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Polar/Statement.lean}{\nolinkurl{Polar/Statement.lean}} (\texttt{PolarStatement}, fields
\texttt{one}, \texttt{deg}, \texttt{jet} of \texttt{Polarization}).
Given the moment conditions it provides,
for all sufficiently large primes, an \(\mathbb F_p\)-linear map
\(\mathcal P\) from the input slot polynomials to the slot
polynomials on \(n\) channels. It fixes \(1\), has output
weight at most \(s q_0\Pi\) in each channel separately and
preserves every jet congruence of two input polynomials of
weights at most \(n q_0\Pi/10000\), taking a center \(z\) to
\(\mathsf Az\) by Witt arithmetic. Only the integer matrix \(\mathsf A\)
and the fixed quantities \(s,q_0\) enter this statement.
For \(y_{ij}=(\mathsf Az_i)_j\) we have \(|y_{ij}|\le Q\|z_i\|_\infty\)
for the signs above.
Moreover any congruence \(z_i\equiv z_{i'}\pmod{\ell^s}\) implies
\(y_{ij}\equiv y_{i'j}\pmod{\ell^s}\) for every \(j\), by linearity.

\smallskip
\noindent\emph{Orbit and frame inputs.}
Here are the exact parts of the two further external results
we use. Write \(\mathbf X\) for a block of variables \(X_{\alpha,\nu}\)
indexed by positions
\(\alpha=(i,j)\) with \(0\le i<j\le s\) and
\(0\le\nu<j-i\). Give such a variable small weight \(p^\nu\)
and Carnot weight \((j-i)p^\nu\). Both weights extend additively
to monomials. Write \(X_{\rm cen}\) for the Witt vector of \(s\)
variables with \(\alpha=(0,s)\).
Let \(\mathcal V\) index the monomials of Carnot weight at most
\(4s^2 q\Pi\) and \(\mathcal B\) those of small weight at most
\(a q\Pi\). The latter lie in \(\mathcal V\), since Carnot
weight is at most \(s\) times small weight.
Put \(v_0=|\mathcal V|\), \(b_0=|\mathcal B|\) and let
\(\pi\) be coordinate restriction from \(\mathcal V\) to
\(\mathcal B\).

\begin{enumerate}
\item \texttt{Decoder.orbitStatement}, in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Decoder/OrbitProof.lean}{\nolinkurl{Decoder/OrbitProof.lean}}, gives polynomial substitutions
\(\mathbf X\mapsto o_h(\mathbf X)\) for \(h\in\mathcal U\), preserving the upper
Carnot degree filtration. For each \(u\in\mathcal U\) there is a
Witt vector of polynomials \(\vartheta_u(\mathbf X)\), of Carnot degree
at most \(s p^\nu\) in slot \(\nu\), satisfying
\begin{equation}\label{eq:r6center}
     \vartheta_u(o_{u c(y)}(\mathbf X))=y+X_{\rm cen}
                              \qquad(y\in\mathbb Z).
\end{equation}
This is the \texttt{center} field of \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Decoder/Orbit.lean}{\nolinkurl{Decoder/Orbit.lean}}.
The equality is one of Witt vectors of polynomials.

\item By \texttt{Decoder.frame\_realize} in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Decoder/PacketRealize.lean}{\nolinkurl{Decoder/PacketRealize.lean}}, for this orbit there is a
family of \(v_0\times b_0\) matrices \(F(h)\) over \(\mathbb F_p\)
with \(\pi F(h)=I\) for every \(h\). Define
\[
      M_h(u,v)=[\mathbf X^v]\,o_h(\mathbf X)^u\qquad(u,v\in\mathcal V).
\]
Order both index sets by nondecreasing Carnot weight, breaking
ties in the same way on their intersection. By \texttt{Orbit.tri}
the matrix \(M_h\) is lower unitriangular, with identity blocks
on each weight. Its submatrix on \(\mathcal B\times\mathcal B\)
is therefore invertible as well. Write \(E_{\mathcal B}\)
for extension by zero from \(\mathcal B\) to \(\mathcal V\).
The section with columns in the span of these translated
coefficient columns is uniquely given by
\[
      F(h)=M_h E_{\mathcal B}(\pi M_h E_{\mathcal B})^{-1}.
\]
Indeed left multiplication by \(\pi\) gives the identity.
For any \(v_0\times b_0\) input \(P\) set \(Q'=M_h^{-1}P\).
Then \(P=M_h Q'\), and when \(P=F(h)\) the rows of \(Q'\)
outside \(\mathcal B\) vanish by the formula. These are the
properties \texttt{left\_inv} and \texttt{liftAmbient} of
\texttt{FrameData} in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Decoder/PacketFrame.lean}{\nolinkurl{Decoder/PacketFrame.lean}}.
We call the family comprising these matrices and their common
projection a packet. The cited frame theorem gives precisely
\texttt{Packet.Strong} in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Decoder/PacketStrong.lean}{\nolinkurl{Decoder/PacketStrong.lean}} for
this family, including the elementary-line interpolation
property used to construct the network. In particular
\[
  v_0\le(8s^2/a)^{s^3}b_0,\qquad
  v_0\le(4s^2q p^s+1)^{s^3}\le p^{(s+1)s^3}
                               \quad(p\ge4s^2q+1).
\]
Indeed the first two inequalities are \texttt{dim} and
\texttt{pop} of that file and the last follows by factoring out
\(p^s\). We retain the bound
\(\log v_0-\log b_0\le s^3\log(8s^2/a)\) throughout.
\end{enumerate}
The orbit and the strong frame exist for each prime. Choose
one such pair per prime before selecting the network. This
gives one packet system, common to all labels and channels.

\begin{lemma}[Decoding with unrestricted inputs]\label{lem:r6decoder}
Use the data above and let \(0\le\beta\le1\). Fix an integral
matrix \(\mathsf A\) satisfying the moment conditions. Suppose
that for every sufficiently large prime each label admits a
certificate with bounds \(d,r\) satisfying
\begin{equation}\label{eq:r6jetbudget}
       d\le\frac{n q_0\Pi}{10000},\qquad
       r\ge (a q+\beta s q_0)n\Pi .
\end{equation}
For every sufficiently large prime, target \(i_0\) and choice of
masks \(u_1,\ldots,u_n\in\mathcal U\), there is a single matrix
\(D_{\rm dec}\) with both of the following properties.
For every \(i\) take arbitrary \(v_0\times b_0\) matrices
\(P_j\) with \(P_j=F(u_j c(y_{ij}))\) off a set \(J\) of
size at most \(\beta n\). Write
\(\mathbf P=\bigotimes_{j=1}^n P_j\). Then
\[
\begin{aligned}
      D_{\rm dec}\big(\mathbf P\otimes(S_{i,0}-S_{i,l})\big)
           &=0 &&\text{for every } l,\\
      D_{\rm dec}\big(\mathbf P\otimes S_{i,0}\big)
           &=\left(\bigotimes_{j=1}^n\pi P_j\right)\otimes I_{N_c}
                   &&\text{if } i=i_0 .
\end{aligned}
\]
These are the identities of \texttt{HasDecode} in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Decoder/Decode.lean}{\nolinkurl{Decoder/Decode.lean}}.
\end{lemma}

\begin{proof}
Fix a certificate \(G\) at \(i_0\). Use a separate block \(\mathbf X_j\)
of orbit variables for each channel. Apply \(\mathcal P\)
entrywise to \(G\), and substitute \(\vartheta_{u_j}(\mathbf X_j)\)
in channel \(j\). Denote the resulting polynomial matrix by
\(\widetilde G\). For each row \((b,h)\in\mathcal B^n\times
\{1,\ldots,N_c\}\) and column \((v,t)\in\mathcal V^n\times
\{1,\ldots,N_r\}\) set
\[
 D_{\rm dec}((b,h),(v,t))=
 [\mathbf X^v]\big(\mathbf X^b\widetilde G_{ht}(\mathbf X)\big),\qquad
 \mathbf X^v=\prod_j \mathbf X_j^{v_j}.
\]
No choice of \(i,J\) or the \(P_j\)'s is involved here.

For the first identity let \(S=S_{i,0}-S_{i,l}\) and
\(Y=0\). For the second let \(i=i_0,\ S=S_{i,0}\) and
\(Y=I_{N_c}\). Take an entry \(f\) of \(GS-Y\).
Linearity and preservation of \(1\) imply that the corresponding
entry \(\tilde f\) of \(\widetilde G S-Y\) is obtained by the
same transfer. This uses only multiplication by constants.
The original \(f\) has weight at most \(d\) and vanishes through
radius \(r\) at \(z_i\). Thus \(\mathcal P f\) vanishes through
that radius at \(\mathsf Az_i\).

We claim that the coefficient row of \(\mathbf X^b\tilde f\), multiplied
by \(\mathbf P\), is zero. First, every monomial of this product
of polynomials has index in \(\mathcal V^n\). Indeed the Carnot
degree per channel of \(\tilde f\) is at most \(s^2q_0\Pi\),
by the slot bounds on \(\vartheta\). The test monomial adds at
most \(saq\Pi\). Their sum is at most \(4s^2q\Pi\).
Put \(h_j=u_jc(y_{ij})\) and factor \(P_j=M_{h_j}Q'_j\)
by the frame property. Multiplication of the coefficient row by
\(\bigotimes_j M_{h_j}\) yields the coefficients of the polynomial
after the block substitutions \(\mathbf X_j\mapsto o_{h_j}(\mathbf X_j)\).
Indeed expand the row in monomials and use the defining
coefficient of \(M_{h_j}\) separately in every block.

By \eqref{eq:r6center} the substituted polynomial is
\begin{equation}\label{eq:r6after}
  \left(\prod_j o_{h_j}(\mathbf X_j)^{b_j}\right)
  (\mathcal P f)\big((y_{ij}+(\mathbf X_j)_{\rm cen})_{j=1}^n\big).
\end{equation}
Every monomial of the second factor has total small weight
strictly greater than \(r\) by the polarized jet congruence.
The small weight in a single block of this same factor is at
most \(sq_0\Pi\), since it depends only on central coordinates
and Witt translation by a constant cannot increase the slot
weight. For the latter assertion, the addition polynomial in
slot \(\nu\) is homogeneous of weight \(p^\nu\) before fixing
one summand to be constant.

Suppose a coefficient indexed by \(v\) in \eqref{eq:r6after}
is nonzero and its row in \(\bigotimes_j Q'_j\) is nonzero.
In every channel outside \(J\), \(v_j\) must lie in \(\mathcal B\).
A nonzero coefficient of the product requires at least one
monomial of the second factor dividing \(\mathbf X^v\).
That monomial has small weight at most \(aq\Pi\) in each channel
outside \(J\) and at most \(sq_0\Pi\) in every channel in \(J\).
Its total small weight is at most
\[
      (n-|J|)aq\Pi+|J|sq_0\Pi
           \le (a q+\beta s q_0)n\Pi\le r ,
\]
a contradiction. In particular no degree from the first factor of
\eqref{eq:r6after} is charged to an unrestricted channel.
This proves the claim.

Finally expand the coefficient row in the claim using
\(\tilde f=(\widetilde G S-Y)_{hh'}\). The part with
\(\widetilde G S\) gives the \((b,h)\)-row of
\(D_{\rm dec}(\mathbf P\otimes S)\) at column index \(h'\)
of the probe. The constant part \(Y_{hh'}\) times the monomial
\(\mathbf X^b\) selects the \(b\)-row of
\(\bigotimes_j\pi P_j\), multiplied by \(Y_{hh'}\).
In entries, for every \(b'\in\mathcal B^n\) and
\(1\le h'\le N_c\) this reads
\[
 \sum_{v\in\mathcal V^n}\sum_{\tau=1}^{N_r}
 D_{\rm dec}((b,h),(v,\tau))\,\mathbf P_{v,b'} S_{\tau h'}
 =Y_{hh'}\prod_{j=1}^n(\pi P_j)_{b_j,b'_j}.
\]
Taking the two prescribed values of \(Y\) proves the identities.
\end{proof}

In particular, with \(q_0=q,\ T=\gamma nq,\ d=C_*T\Pi\) and
\(r=\rho T\Pi\), the sufficient inequalities become
\[
                 C_*\gamma\le1/10000,\qquad
                 a+s\beta\le\rho\gamma.
\]
This proof uses the unmodified orbit, frame and polarization
theorems. The strengthened exceptional fraction is derived here.
For the original decoder theorem see \texttt{Decoder.decoder}
in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Decoder/Main.lean}{\nolinkurl{Decoder/Main.lean}}.

\subsection{Common initial errors and pullback to a list}
\label{sec:r6split}

We give the scale-free part of the assembly argument, following
\texttt{split\_of\_composition} in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Assembly/Split.lean}{\nolinkurl{Assembly/Split.lean}}
and \texttt{decodable} in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Effective/Assembly.lean}{\nolinkurl{Effective/Assembly.lean}}.
Suppose the construction of the network gives the following data
for the strong packet system above. Fix a finite set of
\(D_{\rm tr}\ge1\) transport coordinates, a list \(x\) of input
masks and a list \(u\) of intermediate masks, both indexed by
these coordinates. Let \(U\) transport \(x\) to \(u\), and let
\(L_{ij}\) transport \(u\) to \(u c(y_{ij})\) for label \(i\)
and channel \(j\). The product in the last mask list is
coordinatewise. Here \(U,L_{ij}\) are integral square matrices
of size \(D_{\rm tr}\), with nonzero determinants.

For clarity, at a prime \(p\) put a bar over each reduced matrix.
For mask lists \(x,u\) let \(F_x,F_u\) be the block diagonal
matrices with blocks \(F(x_d),F(u_d)\), respectively. The
\texttt{discrepancy} of \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Transport/Core.lean}{\nolinkurl{Transport/Core.lean}} is
\[
  \mathcal E(x,u;U)=(\bar U\otimes I_{v_0})F_x
                        -F_u(\bar U\otimes I_{b_0}).
\]
Its block in row \(d\), column \(e\), is
\(\bar U_{de}(F(x_e)-F(u_d))\).
Let \(B,\lambda,\kappa\) be positive real numbers. Suppose for
all sufficiently large primes the rank bounds for \(U\) and
\(L_{ij}\) are, respectively,
\[
 \begin{aligned}
  \rk\mathcal E(x,u;U)&\le D_{\rm tr} b_0 e^{-\lambda B},\\
  \rk\mathcal E(u,u c(y_{ij});L_{ij})&\le D_{\rm tr} b_0 e^{-\kappa B}.
 \end{aligned}
\]
They are the unshifted instances of the good transport estimates
(\texttt{Leaks}, \texttt{Good} in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Transport/Defs.lean}{\nolinkurl{Transport/Defs.lean}}).

\begin{lemma}\label{lem:r6split}
Under these assumptions the products \(R_{ij}=L_{ij}U\) satisfy
the common-kernel requirement \texttt{HasSplit} of
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/TailSplit.lean}{\nolinkurl{Cost/TailSplit.lean}}, with the same two rank bounds,
after arbitrary repetition and reordering of the labels.
The same pullback preserves the decoder identities of
\namedref{Lemma}{lem:r6decoder}.
\end{lemma}
\begin{proof}
Fix \(j\). Put \(\delta=\mathcal E(x,u;U)\) and
\(\delta_i'=\mathcal E(u,u c(y_{ij});L_{ij})\).
Inserting and subtracting
\((\bar L_{ij}\otimes I_{v_0})F_u(\bar U\otimes I_{b_0})\)
gives
\[
 \mathcal E(x,u c(y_{ij});R_{ij})=
  (\bar L_{ij}\otimes I_{v_0})\delta
             +\delta'_i(\bar U\otimes I_{b_0}).
\]
Stack the first summands vertically in the order of the chosen
list. The result factors on the right through \(\delta\), hence
its rank is at most \(\rk\delta\), independently of the length
of the list. Each second summand has rank at most \(\rk\delta'_i\)
by right multiplication. This proves precisely the two bounds.

For a map \(f\) from positions to labels, pull back each probe,
vector and leg along \(f\). At position \(i'\) choose the certificate
for target \(f(i')\). Its equalities for differences hold at
every pulled-back label, and its normalization holds at \(i'\).
Repeated positions impose no new requirements. Apply
\namedref{Lemma}{lem:r6decoder} to the pullback. All choices of masks
are allowed, in particular the intermediate masks at the chosen
transport coordinates.
\end{proof}

The determinant of each product is nonzero. If the absolute row
sums of both factors at label \(i\) are at most
\(\exp(\zeta h_i/(8n))\) for a height \(h_i\) and saving factor
\(\zeta\), submultiplicativity gives the required entry bound
\(\exp(\zeta h_i/(4n))\). Congruence of the legs modulo an
auxiliary prime \(\ell\) implies the same congruence of the products
because the right factor \(U\) is fixed. The finite collection of
rank conditions can be enforced simultaneously at all sufficiently
large primes. Intersect this range with the polarization range,
the packet population bound and the primes admitting certificates.
We obtain residue data at arbitrarily large primes for each fixed
list, with polynomial packet growth as required by
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/Data.lean}{\nolinkurl{Cost/Data.lean}}. This step entails no appeal to
\texttt{Effective.Params} at the new scale.

\subsection{Simultaneous transport on products of boxes}
\label{sec:r6transport}

We give a version with free numerical parameters. The folded
congruence construction, Hermite interpolation and the common
discrepancy split are due to OpenAI, at the revision cited above.
In the language of that source the starting input here is the
\texttt{line} field of \texttt{Packet.Strong} in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Decoder/PacketStrong.lean}{\nolinkurl{Decoder/PacketStrong.lean}}. We give the intervening
estimates explicitly, since \texttt{simultaneous\_transport} in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Effective/Fold/SimultaneousTransport.lean}{\nolinkurl{Effective/Fold/SimultaneousTransport.lean}} has a fixed
\texttt{Params} argument. The variant with products of boxes
keeps the whole product until the terminal translation. It
replaces the last matching operation of every expansion step
by a single approximation of the distribution at the hub.

Throughout this subsection \(s,q,n\) are positive integers,
\(a>0\), and \(G\) denotes the upper unitriangular group of
size \(s+1\) over \(\mathbb Z\). We number rows and columns
from \(1\), so row \(i\) here is row \(i-1\) when the decoder
uses indices from \(0\). Thus \(G=\mathcal U\) with reindexed
entries. The symbols \(m,t\) in the interpolation argument denote
the node count and an integral shift, and \(w\) in this subsection
is the parameter in the transport table. Write \(e_{ij}\) for a matrix unit,
\(u_i(z)=1+ze_{i,i+1}\) for a simple translation and
\(Z(z)=1+ze_{1,s+1}\) for a central translation.
For a prime \(p\) the packet supplies matrices
\(F_p(x)\in\mathbb F_p^{v_0\times b_0}\) for \(x\in G\), with
a common left inverse \(\pi_p\). Here \(v_0,b_0>0\) may
depend on \(p\). We use the following line property. We take a Taylor coefficient of order \(h\) at \(z\) to mean
the coefficient of \(W^h\) after substitution of \(z+W\).
This convention requires no division by factorials.
Whenever
\[
  0<\sigma\le a/(2s^3),\qquad \sigma q\ge s^3,
\]
there are spaces \(U(x)\) containing the columns of \(F_p(x)\)
of dimension at most \((1+4s^3\sigma/a)b_0\).
For every \(x\in G\) and \(i\), each column of \(F_p(x)\)
is the value at zero of a vector polynomial of degree at most
\(4s^2q\). Its Taylor coefficients at every integer \(z\)
through all orders \(h\) with \(h+1\le \sigma q\) belong to
\(U(xu_i(z))\). The cited property gives this by choosing the
lifting point zero.

For lists \(x,y\) of masks of the same length \(D'\) and
a square integral matrix \(R'\) on the indices, use the block
matrix
\[
 \mathcal E_p(x,y;R')_{ij}=\overline{R'}_{ij}
                         (F_p(x_j)-F_p(y_i)).
\]
A transport of cost at most \(c'\) and leakage at most \(\epsilon'\)
has nonzero determinant, absolute row sums at most \(e^{c'}\),
and, for all sufficiently large primes \(p\), satisfies
\[
     \operatorname{rank}\mathcal E_p(ux,uy;R')
           \le \epsilon' D'b_0\qquad(u\in G).
\]
All matrices are chosen over \(\mathbb Z\) before taking \(p\)
large. A uniform list on a finite set has every element of the
set equally often.

\begin{theorem}[Two transport estimates]\label{thm:r6transport}
Assume the stated packet and line properties for every prime.
Suppose \(s\ge2048\), \(s^{-7}\le a\le1/4\),
\(k\ge s^{300}\), \(X\ge k^{10000}\), \(\log X\ge s^{300}\),
\(H=X^{1000}\), \(H^3\le q\le H^4\).
Take \(n\) channels, target \(*\) and one replacement for each
prime \(\ell\in[H^{50},H^{100}]\). For each channel \(j\)
take integer translations satisfying
\[
 |y_{*,j}|\le e^{3H/k},\qquad
 |y_{\ell,j}|\le e^{X^6},\qquad
 y_{\ell,j}\equiv y_{*,j}\pmod{\ell^s}.
\]
Let \(\gamma,\zeta>0\), \(T\ge\gamma nq\), \(\zeta\gamma\ge
\max(s^{-20},960/\sqrt k)\), \(0<\lambda\le\kappa\),
\(\kappa B\ge1\), and \(B,g>0\). Take
\(s^4\le A_0\le A_1\le s^{220}\), \(2A_1\le\log k\), with
\(A_1/A_0\) a nonnegative integral power of \(1+1/(8s)\).
Assume \(4s^3 A_0\le B\) and one of the following sets of bounds,
with \(w\) as indicated.
\[
\begin{array}{c|ccc}
 w & A_0\text{ at least}& A_1\text{ at least}&gB\text{ at least}\\\hline
 s&512s\lambda B&512s\kappa B&4s^3 A_1\\
 1&512\lambda B&512\kappa B&4s^3 A_1+\kappa B+10
\end{array}
\]
Put \(h_*=TH\), \(h_\ell=TX^{995}\) and
\(c_i=\zeta h_i/(8n)\). There exist input and output mask
label sets with log cardinalities at most \(B,gB\), respectively,
and uniform lists of those labels on the same \(D_{\rm tr}\)
positions, with \(\log D_{\rm tr}\le H^3\). Denote the associated
lists of group elements by \(\mathbf x_-,\mathbf x_+\). Then there are
\begin{enumerate}
\item one common transport \(R_0\) from \(\mathbf x_-\) to \(\mathbf x_+\)
of cost at most every \(c_i\), with leakage at most \(e^{-\lambda B}\),
\item transports \(R_{i,j}\) from \(\mathbf x_+\) to \(Z(y_{i,j})\mathbf x_+\)
of cost at most \(c_i\), with leakage at most \(e^{-\kappa B}\)
and \(R_{\ell,j}\equiv R_{*,j}\pmod\ell\).
\end{enumerate}
For each channel the discrepancies of \(R_{i,j}R_0\) split into
a term of relative rank at most \(e^{-\lambda B}\) after vertical
concatenation over the labels, and a term of relative rank at most
\(e^{-\kappa B}\) separately at each label. Both ranks are
normalized by \(D_{\rm tr} b_0\).
\end{theorem}

\begin{proof}
\emph{Rules for transport.}
For a second transport \(S'\) taking \(y\) to \(z\), block
multiplication gives
\begin{equation}\label{eq:r6composition}
\begin{aligned}
 \mathcal E_p(x,z;S'R')={}&
 (\overline{S'}\otimes I_{v_0})\mathcal E_p(x,y;R')\\
 &+\mathcal E_p(y,z;S')(\overline{R'}\otimes I_{b_0}).
\end{aligned}
\end{equation}
Costs and leakages thus add under composition by the row sum
inequality and subadditivity of rank. Determinants multiply.
Block sums with common bounds preserve both bounds, since
row sums stay within their blocks and the ranks add. Permuting
the two index sets independently preserves all bounds.
Every operation respects congruences if the permutations are
common to all scenarios. If a permutation matches two lists
except on a fraction \(d\), its matrix has cost zero and leakage
at most \(d\), since only the mismatches contribute block columns.
Applying any deterministic map to the two lists preserves the
same matches. See \texttt{trans}, \texttt{reindex},
\texttt{blockDiagonal} in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Transport/Good.lean}{\nolinkurl{Transport/Good.lean}} and
\texttt{trans}, \texttt{batch}, \texttt{of\_match} in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Effective/Fold/CongruentTransport.lean}{\nolinkurl{Effective/Fold/CongruentTransport.lean}}.

\smallskip
\noindent\emph{Hermite move.}
For \(X^{-510}\le\sigma\le a/(2s^3)\) set
\(m=\lceil 2/\sigma^2\rceil\), \(\nu=\lfloor\sigma q\rfloor\),
\(M=m\nu\). Then
\[
 \sigma q\ge X^{2490}\ge s^3,\qquad
 m\le 3/\sigma^2,\quad \sigma q/2\le\nu\le\sigma q,\quad
 q/\sigma\le M\le 3q/\sigma .
\]
Use \(m\) nodes \(0\le j<m\), each repeated \(\nu\) times.
For \(t\in\mathbb Z\) the integral matrix \(R(t)\)
(\texttt{fundamental} and \texttt{matrix} in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Transport/HermiteMatrix.lean}{\nolinkurl{Transport/HermiteMatrix.lean}}) takes the list \(xu_i(j)\) to \(xu_i(j+t)\).
Its column \((j,h)\), \(0\le h<\nu\), consists of the Taylor
coefficients of orders \(0,\ldots,\nu-1\) at all \(t+j'\)
of the polynomial
\[
     (z-j)^h\prod_{0\le l<m,\ l\ne j}(z-l)^\nu .
\]
All degrees are less than \(M\). At \(t=0\) this is block
triangular with nonzero diagonal within each node and zero blocks
between different nodes. The polynomials therefore form a basis
over any field with distinct nodes. Sampling at the translated
nodes remains invertible since a kernel polynomial would have
at least \(M\) zeros counted with multiplicity. This proves
nonvanishing of the determinant over \(\mathbb Q\) and modulo
all primes at least \(m\). The coefficient norm after translation
is at most \((2+m+|t|)^M\) by multiplication of the linear
factors, so the logarithmic row cost is at most
\(10M\log(2+m+|t|)\).

For the leakage estimate fix \(p\ge m\). We follow
\texttt{intersection\_lower} and \texttt{rank\_bound} in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Transport/HermiteLeakage.lean}{\nolinkurl{Transport/HermiteLeakage.lean}}. Put \(E=4s^2 q\), \(\xi=4s^3\sigma/a\).
Let \(U_0,U_t\) be the direct sums over slots at the respective
nodes of the enlarged spaces in the line property.
Write \(z_+=\max(z,0)\) for real \(z\).
Let \(J\) be the map from input to output samples on vector
polynomials of degree less than \(M\), which is an isomorphism
by interpolation. On the whole sample space,
\[
 J=\big(\overline{R(t)}\,\overline{R(0)}^{-1}\big)\otimes I_{v_0}.
\]
Indeed \(R(0)\) converts coordinates in the displayed polynomial
basis to their input samples, while \(R(t)\) gives output samples
in that same basis. The intersection \(J U_0\cap U_t\) has
dimension at least \((M-E)_+b_0\). If \(M\le E\) this is
automatic. Otherwise multiply each
of the \(b_0\) polynomial lifts at zero by \(z^r\) for
\(0\le r<M-E\). Indeed if \(f\) is a lift and \(z_0\) a node
at either end, for \(0\le h<\nu\) one has
\[
 [W^h](z_0+W)^r f(z_0+W)=
 \sum_{l=0}^{\min(r,h)}\binom rl z_0^{r-l}
                      [W^{h-l}]f(z_0+W).
\]
Since \(h-l+1\le\nu\le\sigma q\), all these samples belong to
the indicated enlarged spaces. These polynomials are
independent by the coefficient of the smallest power of \(z\)
in a relation, using \(\pi_p F_p(x)=I\). Output sampling is
injective. Hence
\[
 \dim(J U_0+U_t)\le(2M(1+\xi)-(M-E)_+)b_0 .
\]
A discrepancy column belongs to this sum. Its first term is
the output sample of a basis polynomial times a column of
\(F_p(xu_i(j))\), with input samples supported at node \(j\).
Its second term belongs to \(U_t\). Projection by \(\pi_p\)
on each slot annihilates the difference and surjects from
\(U_t\) onto a space of dimension \(Mb_0\). The normalized
rank is thus bounded by the dimension of the kernel on this
sum divided by \(Mb_0\), hence by
\[
 \frac{2M(1+\xi)-(M-E)_+-M}{M}
 \le 2\xi+\frac{E}{M}
 \le \frac{8s^3\sigma}{a}+4s^2\sigma
 \le \frac{10s^3\sigma}{a},
\]
where the last step uses \(a\le1/4\) and \(s\ge2048\).
This proof works for every left translate of \(x\).
Reversal uses the shift \(-t\) at the translated starting mask.

If \(m\le\ell\) and \(\ell\mid t\), then
\(R(t)\equiv R(0)\pmod\ell\). Lift the inverse of this block
diagonal reduction using representatives in \([0,\ell-1]\),
with zero entries between nodes. The lift is nonsingular and
has zero discrepancy on the destination list because all slots
in a node have the same mask. Multiplying it on the left gives
a matrix congruent to the identity, at additional cost at most
\(\log(1+\ell M)\). This is the correction \texttt{correct} used in
\texttt{hermite\_idTrip} of \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Effective/Fold/HermiteBridge.lean}{\nolinkurl{Effective/Fold/HermiteBridge.lean}}.

\smallskip
\noindent\emph{Three estimates on boxes.}
Let \(\Box_C\) consist of masks with entries on the
\(d\)-th superdiagonal in \([0,e^{dC})\). Here \(C\ge s^4\).
Each coordinate has at most \(2e^{dC}\) choices, giving
\(\log|\Box_C|\le4s^3 C\).
Suppose multiplication on either side displaces each entry
by at most \((s+1)e^{dC-\tau}\), \(0<\tau\le C\).
The image stays in the box except on a fraction at most
\(4(s+1)^3 e^{-\tau}\). Indeed on one coordinate the two
boundary strips contain at most twice the displacement bound
plus two integers. Divide by the number of choices and sum
over coordinates. Multiplication is injective, so the partial
matching extends to a permutation with this bound on the
fraction of failures.

First, for \(u\) with entries at most \(e^{C/2}\) in absolute
value, \(x\) and \(xu\), \(x\) uniform on \(\Box_C\),
match except on a fraction at most \(e^{-C/4}\). Use
\(\tau=C/2\) and \(xu-x=x(u-1)\). This applies in particular
to small central translations.

Second, if \(C'=(1+1/(8s))C\), \(x\in\Box_C\) is fixed and
\(y\) is uniform on \(\Box_{C'}\), then \(xy\) and \(y\) match
except on a fraction at most \(e^{-C/(16s)}\). Each summand
of \((x-1)y\) on the \(d\)-th superdiagonal is at most
\(e^{dC'-(C'-C)}\). Use the boundary count at \(C'\) with
\(\tau=C'-C\). This is used only when \(w=s\).

Third, every \(y\in\Box_{C'}\) is a word of length at most
\(N=(s+1)^3 2^{s+1}\le e^{s^2}\) in simple translations with
shifts of absolute value at most \(\lceil e^{C'}\rceil\).
To see this, multiply the individual root translations
\(1+ze_{ij}\) in order of decreasing row, so that cross
products vanish. For \(d=j-i\) write the entry in base
\(\lceil e^{C'}\rceil\) with \(d\) digits. Each summand is a
product of \(d\) bounded integers by padding with ones.
The identity
\[
 [1+x e_{ij},1+y e_{jl}]=1+xy e_{il}\qquad(i<j<l)
\]
with commutator \(aba^{-1}b^{-1}\) realizes such a product
by at most \(2^{d+1}\) simple letters, by induction on \(d\).
Sum over all entries and pad with zero shifts.

For any prefix \(P\) the entries at distance \(d\)
in \(P\) and \(P^{-1}\) are bounded by
\(\exp(d(C'+1+s^2))\). Each contributing term uses exactly
\(d\) letters and there are at most \(N^d\) terms. If
\(|v|\le e^{C/4}\), an entry of \(Pu_i(v)P^{-1}-1\)
at distance \(d\ge1\) is bounded by
\[
     e^{(d-1)(C'+1+s^2)+C/4}\le e^{dC-C/2}.
\]
It is a product of one entry of \(P\), one entry
of \(P^{-1}\) and \(v\), and
\(s(C'-C)+s(1+s^2)\le C/4\).
Consequently \(xP\) and \(xPu_i(v)\) for uniform
\(x\in\Box_C\) match except on a fraction at most \(e^{-C/4}\).
Use the boundary estimate for \(xPu_i(v)P^{-1}\), then multiply
both lists by \(P\). This retains the larger displacement
margin at every prefix of the word, following the strategy
of \texttt{bound\_prefix} and \texttt{node\_match} in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Transport/BoxMain.lean}{\nolinkurl{Transport/BoxMain.lean}}.

\smallskip
\noindent\emph{Repair on a repeated box.}
Use the increasing geometric grid with first term \(A_0\)
and ratio \(1+1/(8s)\), which includes \(A_1\) by hypothesis.
Let \(L\) be the first grid value at least \(X^{100}\)
starting at \(A_1\), so \(L\le2X^{100}\).
Take Hermite slots at \(\sigma=X^{-80}\), writing
\(m_0,\nu_0\) for their parameters. Both bounds on \(\sigma\)
hold since \(s\le X\). On
\(\Box_L\times\{0,\ldots,m_0-1\}\times\{0,\ldots,\nu_0-1\}\)
use the repeated box list \(b\).
For masks \(x,y\) with entries of size at most \(e^{X^{10}}\)
and equal modulo \(\ell^s\), we claim a transport
\[
 bx\longrightarrow by,\quad
 \text{cost}\le qX^{200},\quad
 \text{leakage}\le X^{-50},\quad
 \text{matrix}\equiv I\pmod\ell .
\]
Here multiplication on the right is entrywise on the mask list.
We adapt \texttt{letter} and \texttt{repair} of
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Effective/Fold/CongruenceBridge.lean}{\nolinkurl{Effective/Fold/CongruenceBridge.lean}}.

The entries of \(x^{-1}y\) have absolute value at most \(e^{X^{20}}\)
by expanding \(x^{-1}=\sum_{r=0}^s(1-x)^r\), then multiplying
by \(y\). For instance the maximum absolute row sum of the
product is at most \((s+1)((s+2)e^{X^{10}})^{s+1}\).
Each off-diagonal entry \(z\) at distance \(d\) is divisible
by \(\ell^d\). The word construction above applies with the
single product \((z/\ell^{d-1})\ell^{d-1}\) of \(d\) factors.
Omit zero entries. All shifts are divisible by \(\ell\)
and bounded by \(e^{X^{20}}\), and the length is at most \(N\le X\).

For one such shift, \(m_0\le3X^{160}\le H^{50}\le\ell\),
\(m_0\nu_0\le3qX^{80}\). The corrected Hermite move on each
box element has cost at most \(qX^{150}\) and leakage at most
\(X^{-70}\). Indeed \(10m_0\nu_0\log(2+m_0+e^{X^{20}})
\le60qX^{100}\), \(\log(1+\ell m_0\nu_0)\le X^2\) by
\(\ell\le H^{100},q\le H^4\), and
\(10s^3 X^{-80}/a\le X^{-70}\) by \(X\ge s^{300}\).
Node offsets match by the first box estimate, with mismatch
at most \(X^{-70}\).
If two lists match with error \(d'\), a transport from the
second to its image under a fixed map can be transferred to
the first and its corresponding image with additional leakage
\(2d'\). Permute both ends by the same matching permutation and
insert identities at both mismatches. Explicitly, if \(P\) is the permutation matrix carrying
the first ordering to the second and \(T'\) is the transport
on the second, the new matrix is \(P^{-1}T'P\). Both end
permutations have leakage at most \(d'\) since equality of
masks implies equality of their images. In particular
\(T'\equiv I\pmod\ell\) implies \(P^{-1}T'P\equiv I\pmod\ell\).
Use this to remove the offsets of a letter, giving
leakage at most \(3X^{-70}\). For a word beginning with a
letter \(u\), first transport \(b\) to \(bu\). Transfer the
transport for the rest of the word to \(bu\), by the same
operation and the match between \(b\) and \(bu\). Thus each
letter costs at most \(5X^{-70}\) in leakage. Finally transfer
the whole word from \(b\) to \(bx\), at cost \(2X^{-70}\)
in leakage. Its endpoint is \(bx(x^{-1}y)=by\). The
total cost is at most \(NqX^{150}\le qX^{151}\), and the
leakage is at most \((5N+2)X^{-70}\le X^{-50}\).

The claim and the match of \(b\) with \(bx\) hold also when
we prefix the box by arbitrary masks on additional independent
indices. For each fixed prefix translate the construction on
the left, then use a block sum. The auxiliary list used below,
called the pad, will have precisely this form. Its last box
and repair slots are always independent of the prefixes.

\smallskip
\noindent\emph{Simultaneous elementary moves.}
For a mask \(x\) let \(r_*(x)=x\), and let \(r_\ell(x)\)
be the mask formed with least nonnegative representatives of
the upper entries modulo \(\ell^s\). For each scenario \(i\)
encode \(x\) by the list \(b r_i(x)\), using the entire
pad \(b\). Reduction of masks is multiplicative modulo \(\ell^s\)
even though the chosen representatives need not respect products.
Since \(\ell^s\le e^{100s\log H}\le e^{X^2}\), all replacement
representatives are small enough for repair.
A move between two ordinary lists will carry both ordinary
transports and simultaneous transports between the encodings,
in both directions. In the encoded case we allow arbitrary
common left translation of the ordinary masks \emph{before}
encoding. The replacement matrices must agree with the target
matrix modulo the corresponding prime. This is the construction
of \texttt{encode} and \texttt{FoldRide} in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Effective/Fold/FoldableTransport.lean}{\nolinkurl{Effective/Fold/FoldableTransport.lean}}.
Block sums, matching, common reindexing and composition preserve
these requirements. A common left translation before a subsequent
encoding is absorbed by the arbitrary left translation in the
definition. For matching use the same permutation at every
scenario and pad index, since equal masks have equal encodings.

Let \(X^{-510}\le \sigma\le a/(2s^3)\) and consider the
Hermite move from \(xu_i(j)\) to \(xu_i(j+t)\).
At the target use \(R(t)\) and at a replacement use
\(R(t_\ell)\) with \(t_\ell\) the least residue of \(t\)
modulo \(\ell^s\). The matrix entries are integer polynomials
in the shift, giving the required congruence. At a fixed pad
index the input and output at the replacement are initially
taken as
\[
       b\,r_\ell(x)u_i(j),\qquad b\,r_\ell(x)u_i(j+t_\ell).
\]
They are left translates of the ordinary Hermite lists.
After removing the left factor \(b\), these masks reduce to
the required residues and have entries at most \(e^{X^{10}}\),
since \(j<m\le3X^{1020}\) and \(\ell^s\le e^{X^2}\).
Use the repair separately for each slot on both ends to pass
to the canonical encodings. At the target these two repairs
are identities. The congruences therefore survive. The same
construction works after replacing \(x\) by any left translate
and in reverse by changing the starting point and using \(-t\).
The resulting bounds are
\[
\begin{array}{ll}
 \text{ordinary and target cost}&10M\log(2+m+|t|),\\
 \text{replacement cost}&q X^{600},\\
 \text{leakage in any scenario}&10s^3\sigma/a+X^{-40}.
\end{array}
\]
Indeed \(M\le3qX^{510}\), \(\log(2+m+|t_\ell|)\le2X^2\)
and the repairs contribute at most \(2qX^{200}\) and \(2X^{-50}\).
There is no use of the size of the target shift in the folded
cost bound.

\smallskip
\noindent\emph{Two ways of expanding along the grid.}
For \(w=s\) take the list on a level to be the uniform box
on that level. For \(w=1\) take the ordered product, from
left to right, of independent uniform boxes at all successive
levels starting at \(A_0\) and ending at the current level.
Use the whole tuple as index, even when two products agree.
In particular the pad is now fixed. Use the list at \(L\)
repeated on the independent repair slots above.
If the number of grid steps to any scale at most \(H\) is \(J\),
then \(J\le X^2\), since
\[
 \log(1+1/(8s))\ge1/(8s+1)\ge X^{-1},
 \qquad \log H\le X.
\]
Thus for the pad index set \(I\),
\[
 \log|I|\le (X^2+1)4s^3 L+\log(3qX^{80})\le X^{200}.
\]

Consider consecutive levels \(C,C'\), and take an independent
uniform element \(u\in\Box_{C'}\).
At \(w=1\) fix the product of the boxes strictly preceding
\(C\) as an arbitrary left factor. At \(w=s\) this factor is
the identity. With \(x\) uniform on \(\Box_C\), transport
\(x\) to \(xu\) using the word for \(u\).
At a letter of the word insert the offsets \(j\) in that simple
direction by matching on the box variable \(x\), separately
for each Hermite slot. Use the Hermite matrix on the slots for
fixed \(x\) and remove the offsets by matching at the next prefix.
This requires \(m\le e^{C/4}\), checked below. The first
and last matches together cost at most \(2e^{-C/4}\) in leakage.
Take a block sum over the independent choices of \(u\) and
the preceding factors. At \(w=s\), removing \(x\) by the
second box estimate for each fixed \(x\) costs at most
\(e^{-C/(16s)}\) in leakage. At \(w=1\), the product with
\(x\) retained is exactly the required list at \(C'\).
This omission of the last match makes the stronger estimate
possible. The same operations apply to the encodings in both
directions and after arbitrary left translation.

For an expansion from \(A\) to \(Y\), with
\(s^4\le A\le s^{220}\) and \(Y\le H\), use the following
variation on \texttt{sum\_strip}, \texttt{sum\_sqrt} and
\texttt{schedule} in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Transport/ExpansionScheduleProof.lean}{\nolinkurl{Transport/ExpansionScheduleProof.lean}}.
For each initial level \(C\) of a step put
\[
  \sigma_C=e^{-C/(16w)}+e^{-A/(16w)}\sqrt{C/Y}.
\]
We have \(X^{-510}\le X^{-501}\le\sigma_C\) because
\(A\le\log X\) and \(Y\le X^{1000}\). Also
\(\sigma_C\le2e^{-s^3/16}\le a/(2s^3)\), and
\(m\le3e^{C/(8w)}\le e^{C/4}\).
The sum over the initial levels of \(\sqrt{C/Y}\) is at most
\(32s\) by the geometric series, since
\(\sqrt{1+1/(8s)}\ge1+1/(32s)\).
In detail, if the ratio is \(r_g=1+1/(8s)\), then the
last initial level is \(Y/r_g\) for a nonempty path, and
\[
 \sum_C \sqrt{C/Y}\le\sum_{j\ge1}r_g^{-j/2}
        =\frac{1}{\sqrt{r_g}-1}\le32s,\qquad
 \frac{C}{\sigma_C}\le e^{A/(16w)}Y\sqrt{C/Y}.
\]
The consecutive terms \(e^{-C/(16w)}\) decrease by a ratio at
most \(e^{-A/(128sw)}\le1/2\). Thus
\[
 \sum_C\sigma_C\le(2+32s)e^{-A/(16w)},\qquad
 \sum_C C/\sigma_C\le32s Y e^{A/(16w)} .
\]
For each letter \(|t|\le\lceil e^{C'}\rceil\le e^{2C}\), and
its ordinary row cost is at most \(90qC/\sigma_C\), since
\(M\le3q/\sigma_C\) and \(\log(2+m+|t|)\le3C\).
The two offset failures contribute at most \(2e^{-C/4}\).
The additional failure \(e^{-C/(16s)}\) occurs only for \(w=s\).
Thus the sum of the matching errors per step is at most
\(3N e^{-C/(16w)}\le 3N\sigma_C\).
Multiplying the second sum by \(90Nq\) gives at most
\(qYe^A\), since \(N\le e^{s^2}\) and \(A\ge s^4\).
The folded replacement cost is at most
\(X^2NqX^{600}\le qX^{610}\).
The total leakage at either type of expansion is at most
\[
 \begin{aligned}
   N(3+10s^3/a)(2+32s)e^{-A/(16w)}+X^2NX^{-40}
      &\le e^{-A/(64w)}+X^{-37}\\
      &\le 2e^{-A/(64w)} .
 \end{aligned}
\]
For the first inequality take logarithms of the prefactor,
bounded by \(s^2+\log(13s^{10}\cdot34s)\le3A/(64w)\).
For the second use \(A\le\log X\). We have therefore obtained
the ordinary or encoded target cost, encoded replacement cost,
and common leakage bounds
\begin{equation}\label{eq:r5path}
               qYe^A,\qquad qX^{610},\qquad 2e^{-A/(64w)}.
\end{equation}
These estimates apply to either direction, since the reverse
moves have the same bounds.

\smallskip
\noindent\emph{Synchronizing the lengths.}
Take the far scale \(A_f\) to be the first grid point from
\(A_1\) at least \(10H/k\), so \(10H/k\le A_f\le20H/k\le H\).
The pad and far scales exist above \(A_1\) since
\(A_1\le s^{220}\le X\le\min(X^{100},10H/k)\).
Use three expansions from \(A_0\) to \(A_1\), from \(A_1\)
to \(A_f\), and from \(A_1\) to \(L\).

For each expansion there is a positive integer \(d'\)
divisible by the two endpoint list lengths with the following
property. On every multiple of \(d'\) the ordinary transports
apply between arbitrary uniform repetitions of both lists.
The encoded transports have an additional independent factor
\(I\) at each position. To see this, take the product over steps
of the cardinalities of the step index sets, including the
auxiliary Hermite slots but excluding the separate factor \(I\).
Also multiply by the two endpoint lengths, covering the case of
no steps. Repeat each single step in blocks to the chosen
length. At consecutive endpoints the same tuple list occurs
uniformly, so it can be synchronized by a permutation. In
the encoded version use the same permutation on the tuple
index, leaving the pad index fixed. This is the reason for
keeping tuple identities until the last step.
Each step has at most \(X^2+2\) box factors of log size at
most \(4s^3 H\), and at most \(3qX^{510}\) slot choices.
Thus the log of a step size or endpoint length is at most
\(X^4 H\). In particular
\(\log d'\le(X^2+2)X^4H\le X^{1100}\).
Let \(d\) be the product of the three resulting integers, and
choose \(D_{\rm tr}=d|I|\). Then
\(\log D_{\rm tr}\le3X^{1100}+X^{200}\le H^3\).
We may arrange the pad endpoint of the ordinary expansion on
\(d|I|\) positions as the list \(b\) repeated \(d\) times.
The extra slots defining \(b\) are uniform repetitions of its
last box and preceding factors.

\smallskip
\noindent\emph{The hub and its labels.}
Write \(x\) for the uncompressed hub list at \(A_1\).
For \(w=s\), use its box elements as labels. For \(w=1\), let
\(r\) be the number of factors in a hub product. Because the
grid ratio has logarithm at least \(1/(8s+1)\), we have
\(r\le1+(8s+1)220\log s\le s^3\).
The entry at distance \(h\) in a product is at most
\(r^h e^{hA_1}\le e^{2hA_1}\). Indeed each summand corresponds
to assigning the \(h\) successive unit increases to a weakly
increasing sequence of factor indices. It follows that
every hub value has entries bounded by \(e^X\) and that the
number of distinct products is at most \(e^{4s^3A_1}\), by
multiplying the coordinate bounds \(1+e^{2hA_1}\).
The entry bound holds for \(w=s\) as well.

For \(w=1\) put \(K_+=\lceil e^{4s^3 A_1+\kappa B+5}\rceil\).
Then \(\log K_+\le gB\) and
\(\log K_+\le4s^3A_1+A_1/512+6\le X\).
Increase \(d\) by this factor, and correspondingly
\(D_{\rm tr}\), which still satisfies its log bound since
\(3X^{1100}+X^{200}+X\le H^3\).
For each distinct hub product \(z\) of frequency \(p_z\),
allocate \(\lfloor K_+p_z\rfloor\) of the \(K_+\) labels to
that product and distribute unused labels to products arbitrarily.
The new distribution of group elements with uniform labels
can be coupled to the old one except on a fraction at most
\[
 \epsilon_+= e^{4s^3A_1}/K_+\le e^{-\kappa B}/100 .
\]
Indeed at least \(\sum_z\lfloor K_+p_z\rfloor/K_+\) can be
paired at identical values. On the chosen length both
distributions have integral counts, so this pairing is a
permutation with the claimed error. Use this list of values
for \(\mathbf x_+\), with equal fibers over \emph{labels}.
Repeated values for different labels are permitted. In
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/Data.lean}{\nolinkurl{Cost/Data.lean}} the equal-fiber condition is on the map
to the finite set \texttt{Plus}. The sections in the residue use
the associated group values and need not distinguish the labels.
The same matching works after a common left translation of
both lists. For \(w=s\) set \(\epsilon_+=0\).
The input list \(\mathbf x_-\) is the uniform box at \(A_0\), of
log cardinality at most \(B\).

\smallskip
\noindent\emph{The common path and the legs.}
Use the ordinary expansion from input to hub followed by the
hub matching. This is a single matrix \(R_0\) for all scenarios
and channels. Its cost is at most
\[
 qA_1e^{A_0}\le q X^2\le q X^{995}\zeta\gamma/8\le c_i.
\]
Its leakage is at most
\(2e^{-A_0/(64w)}+\epsilon_+\le e^{-\lambda B}\),
since \(A_0/(64w)\ge8\lambda B\),
\(A_0/(64w)\ge s^3/64\), and \(\lambda\le\kappa\). Indeed
after division by \(e^{-\lambda B}\) the bound is at most
\(2e^{-7s^3/512}+1/100<1\), even when \(\lambda B<1\).

For a channel fix \(y_i=y_{i,j}\), \(Z_i=Z(y_i)\).
First take the path on \(d\) positions from the uncompressed
hub \(x\) to the far list. At the far endpoint match that list
to its left translate by \(Z_*\). Indeed \(|y_*|\le e^{A_f/2}\),
and, by centrality, for each fixed prefix one need only match
the last box to its central translate. This has leakage at most
\(e^{-A_f/4}\). Return along the reverse expansion translated
on the left by \(Z_*\). Use the encoded transports throughout.
They give, on \(d|I|\) positions, the family of paths
\[
       b\,r_i(x)\ \longrightarrow\ b\,r_i(Z_*x).
\]
The two ordinary endpoint lists \(x\) and \(Z_*x\) have the
same indexing, with the one hub mask on each position
independent of the pad index.

We connect these paths to the pad itself as in
\texttt{Pad.start}, \texttt{Pad.stop} and \texttt{Pad.wrap}
of \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Effective/Fold/PaddedPath.lean}{\nolinkurl{Effective/Fold/PaddedPath.lean}}.
First match \(b\) to \(bx\) for each fixed hub mask.
Then repair \(bx\) to \(b r_\ell(x)\) at each replacement,
using the identity at the target.
On the return side repair \(b r_\ell(Z_*x)\) to \(bZ_\ell x\).
Indeed \(Z_\ell x\equiv Z_*x\pmod{\ell^s}\) and
the replacement product has entries of size at most
\((s+1)e^{X^6+X}\le e^{X^{10}}\). At the target again use
the identity. Finally \(bZ_i x=Z_i b x\) matches \(Z_i b\)
by the same permutation at every scenario. Each of the two
connectors has cost zero at the target, at most \(qX^{200}\)
at the replacements, and leakage at most \(2X^{-50}\).
The resulting matrices from \(b\) to \(Z_i b\) are congruent
as required. In particular the central match itself is made
before encoding, so a single permutation suffices there too.

To get the entire leg, match \(\mathbf x_+\) to the uncompressed hub,
take the ordinary hub-to-pad expansion, perform the preceding
transport on the pad, reverse the ordinary hub-to-pad expansion
after translation by \(Z_i\), and restore the coded hub after
the same translation. These outer ordinary matrices can be used
unchanged at all labels because transport allows left translation.
This proves the claimed congruences.

Each of the four expansions and the two connectors fits into
\(c_i/6\) in its scenario. For the far expansion at the target
and the ordinary pad expansion use, respectively,
\[
 qA_f e^{A_1}\le20qH/\sqrt{k}\le c_*/6,\qquad
 qL e^{A_1}\le2qX^{101}\le c_i/6 .
\]
Each folded cost or connector cost is at most
\(qX^{610}\le c_i/6\), using \(\zeta\gamma\ge s^{-20}\).
The total leakage is bounded by
\[
      8e^{-A_1/(64w)}+e^{-A_f/4}+4X^{-50}+2\epsilon_+
        \le e^{-\kappa B}.
\]
In fact \(A_1/(64w)\ge8\kappa B\), \(A_f\ge A_1\),
\(\log X\ge A_1\) and \(\kappa B\ge1\). Dividing by
\(e^{-\kappa B}\) bounds the four terms in order by
\(8e^{-7}, e^{-127},4e^{-25599},2/100\), whose sum is below one.
This proves both asserted transport bounds.

\smallskip
\noindent\emph{The common rank bound.}
In \eqref{eq:r6composition} set \(R'=R_0\), \(S'=R_{i,j}\).
For fixed channel \(j\) the vertical concatenation of the
first terms factors on the right through the single matrix
\(\mathcal E_p(\mathbf x_-,\mathbf x_+;R_0)\), so its rank is at most
\(e^{-\lambda B}D_{\rm tr}b_0\).
Each second term has rank at most \(e^{-\kappa B}D_{\rm tr}b_0\).
All index sets and constructions are finite for fixed parameters,
so the lower threshold on \(p\) can be chosen simultaneously.
Repetitions of labels preserve the factorization.
This is the common split \texttt{Network.split} of
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Assembly/Split.lean}{\nolinkurl{Assembly/Split.lean}}.
\end{proof}

\subsection{Application of decoding and transport}
Use the sign matrix of \namedref{Section}{sec:r6decoder} with
\(m\le Q=k^3,\ n=Q^2\). The integral signed sums \(y_{i,j}\)
satisfy the same congruences modulo \(\ell^s\) as the inputs.
Their bounds are \(Qe^{2H/k}\le e^{3H/k}\) and
\(Qe^{X^5}\le e^{X^6}\), by \eqref{eq:r5powers}.
Choose \(q_0=q\). Then
\[
 C_*\gamma\le1/10000,\qquad
 a+s\beta\le a+4s^2\beta=s^{-7}+(4/5)s^{-6}\le s^{-6}=\rho\gamma
\]
by \((s+3)/s^3<1/10000\) for \(s\ge2048\), and
\(1/s\le1/10000\) when the larger degree is used.
Thus \namedref{Lemma}{lem:r6decoder} applies. The packet dimensions
satisfy \(\log v_0-\log b_0\le s^3\log(8s^9)\le10s^3\log s\).
Write \(v=n\log v_0,\ b=n\log b_0\).

For \namedref{Theorem}{thm:r6transport} use its first row.
Put \(A_0=B/(8s^3)\) and take \(A_1\) to be the first level
\(A_0(1+1/(8s))^j\), \(j\ge0\), at least
\(5.8\cdot10^6 B s^9\). The ratio gives
\(A_1\le6\cdot10^6 B s^9\le(\log k)/2\).
Since \(s^{63}\le B\le s^{74}\) for \(s\ge2048\),
these scales are between \(s^4\) and \(s^{220}\).
For the upper estimate on \(B\) use
\(10^{33}\log s\le s^{11}\), first at \(2048\) and then by
monotonicity. Also
\[
\begin{gathered}
 512s\lambda B=A_0,\qquad 512s\kappa B\le A_1,\\
 4s^3A_0=B/2,\qquad 4s^3 A_1\le24\cdot10^6 B s^{12}\le gB .
\end{gathered}
\]
Finally \(\zeta\gamma=s^{-4}\ge\max(s^{-20},960/\sqrt k)\).
The theorem gives common input and output mask labels with
uniform fibers and \(\log D_{\rm tr}\le H^3\).
Both allowances at \(i\) are \(c_i=\zeta h_i/(8n)\).
\namedref{Lemma}{lem:r6split} gives the split after repetition of labels.

\subsection{The numerical price estimates}
\paragraph{Price inputs and terminology.}
We use the price inputs of \cite[Sections~9--12]{OpenAI}.
A layout assigns each tensor index to a site in the Euclidean
plane. Its format size is the product of the index cardinalities,
including coordinates where the tensor vanishes. The width of
a set of sites is half the perimeter of its convex hull, with
the width of a segment equal to its length and that of a point
equal to zero. For the layouts below, group the input and output
indices at site \(z\) into tuples \(i_z,j_z\), using a singleton
for an absent tuple. A local restriction sends a tensor \(U\)
to a tensor with entries
\[
      \sum_{(i_z)_z}U((i_z)_z)\prod_z K_z(j_z,i_z)
\]
for local matrices \(K_z\) over the ground field. This includes
local changes of indices, projections and contractions.
A wire of positive size \(d\) is the
identity matrix on \(d\) indices, one at each of its two sites.
Take the price of \texttt{prices} in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/Main.lean#L23}{\nolinkurl{Cost/Main.lean}}, line 23, at
\(K=\mathbb Q\), and denote its value on a tensor \(U\) in its
specified layout by \(\Phi(U)\). The value on zero is
\(-\infty\). Its underlying plane price has the trivial absolute
value. A local restriction cannot increase price. Tensor products
add prices and wires cost distance times the logarithm of their
size. In particular \(\Phi(U^{\otimes m})=m\Phi(U)\) for
\(m\ge1\). For the restriction and power rules see
\texttt{FlexPrice.val\_le\_of\_res} and
\texttt{FlexPrice.val\_tpow} in the sibling module
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ExtendedRiemannHypothesis/Price/Basic.lean#L100}{\nolinkurl{../ExtendedRiemannHypothesis/Price/Basic.lean}}, lines 100 and 234.
We use the following two properties of this \emph{one} price.

\begin{enumerate}
\item The placewise rule \texttt{Menu} in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/HeightPrice/Spec.lean#L24}{\nolinkurl{HeightPrice/Spec.lean}}, lines 24--33, applies to a tensor with \(d\)
entries on sites of width \(w\), for \(0<\zeta\le1\),
\(16\le\zeta h\), \(\log d\le\zeta h/8\). Its entries must
have absolute value at most \(e^{10h}\) at infinity and at most
one at every finite place. At each place \(v'\) suppose there
is an approximant of price at most \(u'\) with entrywise error
at most \(\exp(f_{v'})\) there. For a finitely supported family
\(f\) with \(\sum_{v'} f_{v'}\le-\zeta h/2\), the price is then
at most \(u'+300(w+1)/\zeta\). We use the absolute values
normalized by \(|p|_p=p^{-1}\), so that the number-field mean
for \(\mathbb Q\) is this sum.
\item In \texttt{Recovery} in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/UpperDefs.lean}{\nolinkurl{Cost/UpperDefs.lean}}, fix
an integral tensor, its layout, a width budget \(w_0\) and
any nonnegative integer \(e_0\). At all sufficiently large
primes \(p\) there is a residue upper price which recovers this
tensor at width budget \(w_0\) and size budget \(p^{e_0}\).
An upper price assigns certificates of upper bounds. Its rules
include addition of costs under tensor product, the wire bound,
and monotonicity under restriction. The recovery witness
includes reduction of all integral upper bounds, the midpoint
rule up to these budgets and a reverse comparison for the fixed
tensor times a wire. Explicitly, let \(\mathcal S\) be a
nonempty containing set of sites of width \(w'\le w_0\).
We use the following rules from \texttt{UpperPrice.HasMid}
and \texttt{UpperPrice.Recovers} of that file.
\begin{itemize}
\item If the same residue tensor has upper costs \(u_1,u_2\)
at two placements, its format size is at most \(p^{e_0}\)
and the second placement lies in \(\mathcal S\), the placement
obtained by taking the midpoint for each index has upper cost
\((u_1+u_2+w'\log 2)/2\).
\item If the fixed tensor \(U\), reduced and tensored with
a wire of size \(d\) from \(z_1\) to \(z_2\), has upper cost
\(c\), all these sites lie in \(\mathcal S\), and the original
format size times \(d^2\) is at most \(p^{e_0}\), then
\[
       \Phi(U)+|z_1z_2|\log d\le c+w'\log 2+1.
\]
Here \(|z_1z_2|\) is Euclidean distance.
\end{itemize}
\end{enumerate}
These assertions put no dependence of \(\Phi\) on a list, a
tensor, a scene, a prime or a size budget. The tensor and budgets
are fixed \emph{after} choosing \(\Phi\), then the prime, and
only then the residue upper price.

\smallskip
\noindent\emph{Setup of the comparison.}
The numerical part of the tensor argument modifies the
estimates leading to \texttt{boundSpec} in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/StackBoundApply.lean}{\nolinkurl{Cost/StackBoundApply.lean}} and \texttt{tailSpec} in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/TailResult.lean}{\nolinkurl{Cost/TailResult.lean}}.
At label \(i\) the leg matrix times the common matrix is
integral with nonzero determinant. Its log row cost is at most
\(2c_i=\zeta h_i/(4n)\) by submultiplicativity of the row norm.
The congruences modulo \(\ell\) follow because the first matrix
is common. The maps to the two mask label sets have uniform
fibers. Use \texttt{Data} of \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/Data.lean}{\nolinkurl{Cost/Data.lean}} for an
arbitrary ordered list of \(N_*\) labels, allowing repetitions.
The matrices and masks restrict along the list. The congruences
and the certificates restrict as well, with the certificate for
a repeated label usable at each occurrence. The polarization,
decoding and common error split above give the residue witnesses
of that file as in \texttt{decodable} of
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Effective/Assembly.lean}{\nolinkurl{Effective/Assembly.lean}}. These witnesses exist for
arbitrarily large primes for each fixed list.

Let \(A=(-1,0), L=(0,t), M=(1,t), Z=(1+g,0)\) be the four
sites of \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/Scene.lean}{\nolinkurl{Cost/Scene.lean}}, with \(Z\) denoting the terminal
site to avoid confusion with the degree parameter \(T\).
Write \(|AB'|\) for Euclidean distance between two points
\(A,B'\), \(R=|AZ|=2+g\). Let \(w\) be the semiperimeter
of the four-site convex hull and \(w_3\) that of \(A,M,Z\).
These are the flat widths by \texttt{width\_eq\_perimeter}
and \texttt{width\_increment} in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/Geometry.lean}{\nolinkurl{Cost/Geometry.lean}}. Since
the boundary visits the four sites in the indicated order,
\[
 2(w-R)=(|AL|-1)+(|MZ|-g),\qquad
 2(w_3-R)=(|AM|-2)+(|MZ|-g).
\]
In particular
\[
 \begin{gathered}
 |AL|-1\le t^2/2,\qquad |MZ|-g\le t^2/(2g),\\
 w\le R+t^2,\qquad w_3\ge R+t^2/10,\qquad w+1\le s^{15}.
 \end{gathered}
\]
Indeed \(\sqrt{u^2+t^2}-u=t^2/(\sqrt{u^2+t^2}+u)\)
for \(u>0\). For \(u=1,g\) the denominator is at least \(2u\),
and for \(u=2\) it is at most \(5\) since \(0\le t\le1\).
Finally \(w+1\le g+4\le s^{15}\) for \(s\ge2048\).

\smallskip
\noindent\emph{The stack interval.}
Use \texttt{layout}, \texttt{stack} and \texttt{P} in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/Stack.lean}{\nolinkurl{Cost/Stack.lean}}. It places the input
mask at \(A\), the transport column at \(L\), the transport
row, position, alternative and probe column at \(M\), and the
output mask and probe row at \(Z\). On matching masks its entry
is the product of the \(n\) transport entries times the
corresponding probe contribution, and otherwise zero.
A prefix of length \(j\) uses the first probe minus each
alternative at positions up to \(j\), zero elsewhere. A spike
uses only the first probe at one position. Let \(x_-,x_+\)
be the logarithms of the cardinalities of the input and output
mask sets raised to the \(n\)-th power and put
\(x_D=n\log D_{\rm tr}\). The benchmark is
\[
             P=|AL|x_-+x_D+|MZ|(x_++\log N_r).
\]
It is independent of the list.

Use the single price satisfying both \texttt{Menu} and
\texttt{Recovery} provided by \texttt{prices} in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/Main.lean}{\nolinkurl{Cost/Main.lean}}, common to all lists and prefixes.
We retain this choice through the transfer argument.
The external \texttt{stackBound} comparison in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/StackBoundProof.lean}{\nolinkurl{Cost/StackBoundProof.lean}}, applied by reflection as in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/StackBoundApply.lean}{\nolinkurl{Cost/StackBoundApply.lean}}, bounds the price of each
nonempty prefix and each spike from above by \(P\) and the loss
from \(P\) by
\[
 2\big((|AL|-1)x_-+(|MZ|-g)x_+
                   + |MZ|(\log N_r-\log N_c)\big).
\]
Here the full transport block follows from the nonzero
determinants. The first probe has full column rank by evaluation
of its certificate at its target. Taking the constant jet gives
a left inverse modulo \(p\), and a maximal minor nonzero modulo
\(p\) is nonzero over \(\mathbb Q\). The differences from a different
alternative have full column rank by disjoint row supports and
restriction to the rows of the first probe. Thus the full blocks
needed by the comparison are present even for repeated labels.
Uniform fibers supply the balanced mask maps. Now \(x_-\le nB\),
\(x_+\le ngB\) and \(\log N_r-\log N_c\le n\).
Here \(t^2nB/2=t^2 ngB/(2g)=\Delta/2\) bounds each of
the first two terms inside parentheses. The third is at most
\(n(g+1)\), which is at most \(\Delta/2\) because
\(g+1\le 1.8\cdot10^8s^{15}\log s\).
The resulting interval is \([P-3\Delta,P]\).

\smallskip
\noindent\emph{The two cuts of the error tensor.}
For the tail threshold write \(r=\beta n/2=n/(10s^8)\), \(U_{\rm list}=1001nB\).
The horizontal rank estimate \texttt{rank\_hcut\_tail} in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/TailCuts.lean}{\nolinkurl{Cost/TailCuts.lean}} takes the common error split and
requires \(2r\le\beta n\) and
\(N_*e^{-r\kappa B}\le e^{-r\lambda B}\).
For the second inequality note
\[
       U_{\rm list}-r\kappa B=-99nB\le-r\lambda B,\qquad
       r\lambda B=\frac{nB}{40960s^{12}}.
\]
The horizontal and vertical rank estimates in the proof of
\texttt{tailSpec} therefore give upper bounds for the respective
log ranks of
\[
         x_D+b+2n-r\lambda B,\qquad U_{\rm list}+nB+ngB .
\]
These estimates apply to the tail selected by the robust decoder
with fraction \(\beta\). They depend on its value through the
threshold \(r\). In particular replacing the leakage in the
initial step is legitimate only because its contribution is
common to all labels.

The comparison \texttt{cheap\_rectangle} of
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/TailRectangle.lean}{\nolinkurl{Cost/TailRectangle.lean}}
charges the first bound with coefficient one, the second with
coefficient \(t\), and adds \(\log 2+b+gv\).
Since \(R=2+g\), the excess over \(x_D+Rb\) is at most
\[
         2n-r\lambda B+t(U_{\rm list}+nB+ngB)+\log 2+g(v-b).
\]
Divide by \(nB/s^{12}\) and use \(v-b\le ns^5\) here.
The result is at most
\[
 -\frac1{40960}+1.8\cdot10^{-5}+
 \frac{6012\cdot10^{-13}}{s^{12}}+
 \frac{(3+3\cdot10^7s^{17})s^{12}}{B}
 \le-\frac1{200000}.
\]
Indeed the last two terms are each less than \(10^{-7}\)
by \(B\ge s^{63}\). Define \(J_*=nB/(200000s^{12})\).
The tail therefore costs at most \(x_D+Rb-J_*\).
Before restricting to the two testing errors, the restoration
(\texttt{cheap\_error} of \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/RestoreResult.lean}{\nolinkurl{Cost/RestoreResult.lean}}) adds three connecting tensors
at total cost at most
\[
             |AL|x_-+|MZ|x_++|MZ|\log N_r=P-x_D .
\]
Adding this quantity and applying the two local restrictions
gives the following bound for each testing error,
\begin{equation}\label{eq:r5err}
                         P+Rb-J_* .
\end{equation}

\smallskip
\noindent\emph{Size and height needed for marking.}
Use \texttt{intercept}, \texttt{threshold} and
\texttt{markingCost} of \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/MarkedSpec.lean}{\nolinkurl{Cost/MarkedSpec.lean}} for the
dimension-independent intercept \(I\), tallness threshold \(Y\)
and marking cost \(F\).
\[
 \begin{aligned}
   I&=nB+\log N_*+\log s+ngB,\\
   Y&=s\big(16+8(\log m_*+m_*(I+2n))\big),\\
   F&=1+300s(w+1).
 \end{aligned}
\]
In particular \(F\le 1+300s^{16}\le2\Delta\), since
\(n=k^6\ge s\) and \(\log s\ge1\). We have \(m_*\le X\), since
\[
         \log m_*\le101k^6B\le101k^6s^{74}\le k^{10}\le\log X .
\]
Also \(I+2n\le 2ns^{90}\le X\) by \eqref{eq:r5powers}, and
\(Y\le X^4\). It follows that
\[
 \begin{aligned}
  Y(1+\log N_r+\log N_c+\log D_{\rm tr})
       &\le 4X^4H^3\le T X^{995},\\
       (1+64m_*s)TX^{995}&\le TH .
 \end{aligned}
\]
The first line uses \(T\ge q\ge H^3\), the second
\(1+64m_*s\le1+64X^2\le X^5\).
Thus the tallness requirement holds for every label. Insertion
of the distinguished label after any nonempty prefix of
replacements satisfies the required height separation.
The divisors at the distinguished label supply the saving
\(\zeta h_*\) by the same integral-to-place comparison as in
\namedref{Lemma}{lem:r4obstruction}.

\subsection{Numerical form of the price contradiction}

Here is the numerical comparison used in
\namedref{Lemma}{lem:r6-prices} below. We follow \texttt{Final.mismatch}
of \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/FinalNumbers.lean}{\nolinkurl{Cost/FinalNumbers.lean}} with the new error allowance
and packet dimensions. Suppose that a prefix has
price \(u\le P\) and adjoining the target increases its price by
at most \(1/m_*\). The price lemma gives a marked bound
\(ju+F\) at every length \(1\le j\le m_*\) under this
supposition, by Step 2 of its proof. The recovery, activation and transfer
hypotheses are checked there, without using the following
arithmetic comparison in their derivation.
The activation inequality of OpenAI
(\texttt{Activation} in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/FocusSpec.lean}{\nolinkurl{Cost/FocusSpec.lean}}, proved in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/FocusResult.lean}{\nolinkurl{Cost/FocusResult.lean}}) then reads
\[
\begin{aligned}
 P-3\Delta+w_3\log m_*+Rb
  \ \le\ &F+2w\log 2+1\\
 &+\max\left\{
 \begin{array}{l}
       u+R\log m_*+Rv,\\
       P+Rb-J_*+w(\log m_*+\log2)
 \end{array}\right\}.
\end{aligned}
\]
Here the spike lower bound is \(P-3\Delta\), the sites
have the required triangle bonus by \texttt{Scene.bonus} in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/Copy.lean}{\nolinkurl{Cost/Copy.lean}} and \texttt{width\_increment} in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/Geometry.lean}{\nolinkurl{Cost/Geometry.lean}},
and the layout has its final probe row at \(Z\).
The recovery and activation statements apply for arbitrary
finite dimensions and any scene satisfying these hypotheses.
In particular we are using their comparison before the
fixed-scale numerical contradiction in the original proof.

Set \(P'=P+Rb+R\log m_*\).
Since \(w_3-R\ge t^2/10\), the left side is at least
\(P'+7\Delta\). For the first entry of the maximum, \(u\le P\)
and \(R(v-b)\le(3\cdot10^7+2)10ns^{15}\log s\le\Delta\).
For the second,
\[
       (w-R)\log m_*\le101nt^2 B=101\Delta
                                      \le J_*,
       \qquad w\log2\le\Delta .
\]
Indeed \(101\Delta/J_*=101\cdot200000\,t^2s^{12}<1\).
Thus the maximum is at most \(P'+\Delta\).
Since \(F\le2\Delta\), \(2w\log2\le2\Delta\) and
\(1\le\Delta\), the right side is at most \(P'+6\Delta\).
The contradiction proves an increase strictly greater than
\(1/m_*\).

\smallskip
\noindent\emph{Returning to a list of replacements.}
There are at least \(H^{90}\) primes in the specified interval.
To see this, put \(m=\lfloor H^{100}/2\rfloor\). Then
\(2^m\le\binom{2m}{m}\le(2m)^{\pi_{\rm pr}(2m)}\), where \(\pi_{\rm pr}\)
counts primes. The first inequality follows by multiplying
\((m+i)/i\ge2\) for \(1\le i\le m\). For the second,
each power of a given prime contributes at most one to its
valuation. Indeed for any prime \(p\) that valuation is
\[
 \sum_{h\ge1}
  \left(\lfloor2m/p^h\rfloor-2\lfloor m/p^h\rfloor\right)
 \le \lfloor\log(2m)/\log p\rfloor
\]
by counting multiples of \(p^h\) in each factorial. Thus the
prime power dividing the binomial coefficient is at most \(2m\).
Hence
\(\pi_{\rm pr}(2m)\ge H^{100}/(600\log H)\), since
\(m\ge H^{100}/3\) and \(\log 2>1/2\). Even subtracting
\(H^{50}\) leaves at least \(H^{90}\) for \(H\ge10^4\).
In particular their number exceeds
\[
         \big(1+600(w+1)m_*\big)10TH
               \le (1+600s^{15}X)10H^6 < H^{90}.
\]
\subsection{Derivation of the price comparison from general inputs}
\label{subsec:r6-prices}
We justify the use of a common price and the change of numerical
parameters in the price argument. We work over \(\mathbb Q\).
The external results in this subsection are those of OpenAI at
the revision specified above. File names without a directory
refer to \path{Cost/}. We use the inputs to
\texttt{boundSpec}, \texttt{markedBound}, \texttt{tailSpec},
\texttt{testSpec} and \texttt{price\_jump} before specializing
the scale.
We give the intervening argument using the general statements
from which those specializations were obtained. We use the
notation of the four-site calculation in
\namedref{Section}{sec:r5scale}. In particular \(L\) is a site.
The letters \(U\) and \(m\) here denote a tensor and a marking
length, respectively. All numerical assumptions below are
inequalities on the parameters, independent of the formula used
to select them.

\begin{lemma}[Price comparison for decoded lists]\label{lem:r6-prices}
Assume the integral data and congruences of
\namedref{Theorem}{thm:r5scale}, the uniform fibers and entry bounds
from \namedref{Theorem}{thm:r6transport}, the common split of
\namedref{Lemma}{lem:r6split} and decoded residues as in
\namedref{Lemma}{lem:r6decoder} with the stated packet size bounds. Assume also the numerical inequalities
for the ranks, scene, heights and marking established above.
For a prefix of \(l\) replacements with \(1\le l<N_*\),
adjoining the distinguished
label increases price by more than \(1/m_*\). Replacing that
label by a suitable prime label retains an increase of more than
\(1/(2m_*)\) over the original prefix. Here the prices, rank
estimates and widths need no hypothesis that a theorem specialized
to the old scale extends to a new one.
\end{lemma}

\begin{proof}
\emph{1. The layout and the full block.}
Let \(\mathcal X\) be the single stack index set, including
its probe row. Write \(\iota(i)\) for the label at position
\(1\le i\le N_*\). In this proof \(S_{i,a'}\) denotes the
integral probe of label \(\iota(i)\) with alternative
\(a'=0,1,2\), and \(h_i\) denotes its height. Put
\(\widehat R_{i,j}=R_{\iota(i),j}R_0\) for the complete
transport in channel \(j\). Write \(m_-,m_+\) for the mask
label maps on the \(D_{\rm tr}\) transport coordinates and use
them componentwise on \(n\)-tuples. Given blocks \(Q_{i,a'}\)
of the probe shape, the entry at
\((\alpha,x,(i,a',y,c'),\delta',r')\) is
\[
 \mathbf1_{\{\alpha=m_-(x),\ \delta'=m_+(y)\}}
 \left(\prod_{j=1}^n \widehat R_{i,j}(y_j,x_j)\right)Q_{i,a'}(r',c').
\]
Here \(\alpha,x,(i,a',y,c'),(\delta',r')\) are held at
\(A,L,M,Z\), respectively. Thus \(x,y\) are \(n\)-tuples
of transport coordinates, \(\alpha,\delta'\) are \(n\)-tuples
of input and output labels, and \(r',c'\) are the probe row
and column. All these indices vary independently in
\(\mathcal X\) before enforcing the two displayed equalities. Let \(U\) be a prefix of length
\(l\ge1\) with \(l<N_*\). It uses
\(Q_{i,a'}=S_{i,0}-S_{i,a'}\) for \(i\le l\) and zero outside.
Put \(i_*=l+1\) and use the distinguished label there. Write
\(U^+\) for the enlarged prefix and \(C_{a'}\) for the spike
with only \(Q_{i_*,0}=S_{i_*,a'}\) nonzero as a block.
Set \(C=C_0\).

At a decoding prime, target any position \(i\), choose any output
mask tuple and feed the output sections without corruptions into
the decoder. By \texttt{HasDecode} in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Decoder/Decode.lean}{\nolinkurl{Decoder/Decode.lean}}
the product of the decoder with those sections tensored with
\(S_{i,0}\) is the identity on packet inputs and probe columns,
since each section projects to the identity. The packet input
space has positive dimension. Thus \(S_{i,0}\) has full column
rank in that residue field. A nonzero maximal minor lifts to a
nonzero integer minor. Disjoint row supports give the same rank
for \(S_{i,0}-S_{i,a'}\) when \(a'\ne0\), by taking the very
same rows of the first matrix. This proof also works for
repeated labels.

The transport tensor product is invertible in characteristic
zero since all its factors are. For each mask one can number
the elements in each fiber by a common index set because the
fibers have equal positive sizes. Taking products gives the
balanced maps required in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/StackBoundSpec.lean}{\nolinkurl{StackBoundSpec.lean}}.
Consequently each nonempty prefix and the first spike meet both
\texttt{Copied} and \texttt{Block} there. For the first property
a nonzero entry forces \(\alpha=m_-(x)\). For the second
restrict at \(M\) to a position and alternative with the full
block just exhibited. Reflection through the horizontal axis
and projection onto that axis give \texttt{Mirror}, as the
two projected sites subdivide the segment \(AZ\).
Apply \texttt{stackBound} of \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/StackBoundProof.lean}{\nolinkurl{StackBoundProof.lean}}
directly. The upper bound is \(P\). Its lower-bound loss is
twice the change of wire fee plus twice \(|MZ|\) times
the log row-to-column ratio. This is exactly the expression
estimated above by \(3\Delta\). In particular the prices are
finite and all these tensors are nonzero.

\smallskip
\noindent\emph{2. Marking directly by the placewise rule.}
Put \(h=h_*=TH\), \(u=\Phi(U)\) and suppose
\(\Phi(U^+)\le u+1/m_*\). For \(1\le m\le m_*\) define
\[
 \mathcal M_m(Q)(d,z_1,\ldots,z_m)=Q(z_d)\prod_{j\ne d}U(z_j)
 \quad (1\le d\le m,\ z_j\in\mathcal X),
\]
with \(d\) at \(M\). The tensor
\(\mathcal M_m(C-C_{a'})\) is obtained by local restriction
from \((U^+)^{\otimes m}\). In an unmarked factor keep all
alternative tags on the old positions and replace all others
by tag zero. In the marked factor use tag \(a'\) at
\((i_*,0)\) and tag zero everywhere else. Tag zero in a
difference block gives zero. These choices depend only on
indices at \(M\). In particular
\[
             \Phi(\mathcal M_m(C-C_{a'}))\le m\Phi(U^+).
\]
This is the restriction of \texttt{price\_difference} in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/MarkedResult.lean}{\nolinkurl{MarkedResult.lean}}.

Write \(L_0=\log N_r+\log N_c+\log D_{\rm tr}\).
Multiplying the cardinalities of the displayed indices gives
\[
 \log|\mathcal X|= x_-+x_++2x_D+\log N_*+\log3+
                    \log N_c+\log N_r\le I+2nL_0.
\]
Here \(I\) is the intercept above and \(3\le s\). Therefore
\[
 16+8\log(m|\mathcal X|^m)
 \le (16+8(\log m_*+m_*(I+2n)))(1+L_0)
 \le\zeta h
\]
by the tallness inequality. An old difference has size at most
\(e^{3h_i}\) at infinity by the disjointness of rows, and the
product of its \(n\) transport entries costs at most
\(\zeta h_i/4\) in log size. The entire old stack has log
size at most \(\max_{i\le l}4h_i\le\zeta h/(4m)\)
by separation. The transport of the spike has log size at most
\(\zeta h/4\). These entries are integral at every finite place.

Let \(d_0,d_1,d_2\) be the pairwise coprime positive divisors
at the distinguished position, and let \(M_0\) be the greatest
absolute entry of \(S_{i_*,0}\). It is positive by Step 1.
For the places of \(\mathbb Q\) take
\[
 f_\infty=\log M_0+\zeta h/2,\qquad
 f_p=-v_p(d_0d_1d_2)\log p .
\]
The saving gives \(\sum f_{v'}\le-\zeta h/2\).
At infinity choose \(a'=0\). At a prime dividing the product
choose the unique index whose divisor is divisible by the
prime. Else choose any index. The error in approximating
\(\mathcal M_m(C)\) by \(\mathcal M_m(C-C_{a'})\)
is \(\mathcal M_m(C_{a'})\). The preceding estimates bound
this error by \(e^{f_{v'}}\) entrywise at the chosen place.
The marked tensor itself has log size at infinity at most
\(3h+\zeta h/2\le10h\) and integral entries. The placewise
rule now gives
\[
 \Phi(\mathcal M_m(C))
   \le m\Phi(U^+)+300(w+1)/\zeta
   \le mu+F .
\]
We have also shown \(16+8\log|\mathcal X|\le h\) by taking
\(m=1\). Every entry of \(U^+\) is integral and bounded by
\(e^{4h}\) at infinity, since the new position has height
\(h\) and the earlier heights are smaller.

\smallskip
\noindent\emph{3. Choosing a residue with both budgets.}
The fixed tensor \texttt{focus} of \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/FocusDefs.lean#L33}{\nolinkurl{FocusDefs.lean}}, line 33, is
\(\mathcal M_{m_*}(C)\) with additional position indices at
\(A,Z\) and entries set to zero unless both equal the position
at \(M\). Its format size is \(d_f=m_*^3|\mathcal X|^{m_*}\).
For arbitrarily large decoding primes \(p\) let the ambient
index set \(\mathcal V\) have cardinality \(v_0\le p^{e_1}\)
with \(e_1\) a fixed nonnegative integer. The packet index set
\(\mathcal B\) has cardinality \(b_0\le v_0\) since its projection
\(\pi\) has a section. Choose \(w_0=\max(2,w)\) and \(e_0=1+2ne_1\)
in recovery for the focus tensor and its layout. Take a decoding
prime above the recovery threshold with
\(p\ge\max\{d_f,N_*D_{\rm tr}^{2n}\}\).
These lower bounds are independent of \(p\). The focus with its
packet wire has size \(d_f b_0^{2n}\le p^{e_0}\). The error
tensor before restoration has size
\(N_*D_{\rm tr}^{2n}b_0^n v_0^n\le p^{e_0}\).
Thus the same upper price supplies reduction, the midpoint rule
for the error tensor and recovery for the focus. This is the size
argument of \texttt{select\_residue} in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/FinalSelect.lean}{\nolinkurl{FinalSelect.lean}},
retaining the sharper
aspect bound on the packet. No bound on intermediate local
restriction sizes is required.

\smallskip
\noindent\emph{4. Rank bounds and restoration.}
For this prime reduce all transport and probe entries modulo
\(p\). Let \(a_-(\alpha_j)\) and \(a_+(\delta'_j)\) be the group
elements attached to the corresponding input and output labels.
Write \(Y_{ij}=y_{\iota(i),j}\) for the signed translation at
position \(i\). The packet sections are
\[
 F^-(\alpha_j)=F(a_-(\alpha_j)),\qquad
 F^+_{i,j}(\delta'_j)=F(a_+(\delta'_j)c(Y_{ij})).
\]
Their common left inverse is \(\pi\). For fixed \(i,x,y\) put
\[
  f_j=F^-(m_-(x_j)),\quad g_j=F^+_{i,j}(m_+(y_j)),\quad
  T_J=\bigotimes_{j=1}^n
   \begin{cases}f_j-g_j&j\in J,\\g_j&j\notin J.\end{cases}
\]
The sum over all \(J\subseteq\{1,\ldots,n\}\) equals
\(\bigotimes_j f_j\). Define the error tensor \(\mathcal E\)
by its slices
\[
 \mathcal E_{x,i,y}=
    \left(\prod_j \widehat R_{i,j}(y_j,x_j)\right)
                   \sum_{|J|>\beta n} T_J .
\]
This is \texttt{tailTensor} of \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/Tail.lean}{\nolinkurl{Tail.lean}}, with packet
input, \(x,(i,y)\) and ambient output at \(A,L,M,Z\) in order.
For each channel the matrix with blocks
\(\widehat R_{i,j}(y_j,x_j)(f_j-g_j)\) is the discrepancy of the
split hypothesis. Its input size is \(D_{\rm tr} b_0\).
The common part has stacked rank at most
\(e^{-\lambda B}D_{\rm tr}b_0\), and the other part has
rank at most \(e^{-\kappa B}D_{\rm tr}b_0\) per position.
Thus \texttt{rank\_hcut\_tail} of \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/TailCuts.lean}{\nolinkurl{TailCuts.lean}}
applies with \(r=\beta n/2\), since \(-\lambda B,-\kappa B\le0\)
and the required inequality with \(N_*\) was checked above.
For completeness, write \(d_b=D_{\rm tr}b_0\). In each term
expand the discrepancy at every \(j\in J\) into the common
and the individual parts. Each resulting pattern assigns one
of three choices to each channel, namely the good block,
the common part or the individual part. Thus at most \(3^n\)
patterns occur. At least one kind of error occurs more than
\(r\) times since \(|J|>2r\).
For a fixed pattern with \(c>r\) common parts, the row space
on the input side \(AL\), even after stacking all positions,
lies in the tensor product of the common row spans at those
\(c\) channels and the full input spaces at the others.
Its dimension is at most
\[
       (d_b e^{-\lambda B})^c d_b^{n-c}
              \le d_b^n e^{-r\lambda B}.
\]
With \(c'>r\) individual parts the corresponding bound
at each position is \(d_b^n e^{-c'\kappa B}\). Summing over
positions gives at most \(N_* d_b^n e^{-r\kappa B}\), again
at most \(d_b^n e^{-r\lambda B}\). Rank subadditivity and
\(3^n\le e^{2n}\) now give the claimed horizontal bound
\[
       \rk_{AL\mid MZ}\mathcal E
           \le e^{2n-r\lambda B}(D_{\rm tr}b_0)^n.
\]
For \(AZ\mid LM\), each row indexed by \(x,i,y\) is a scalar
multiple of a row determined by \(i,m_-(x),m_+(y)\). Thus the
rank is at most \(N_*\exp(x_-+x_+)\), as in
\texttt{rank\_vcut\_tail}. These statements concern the same
tensor. Neither estimate takes the logarithm of a zero rank.

The hypotheses of \texttt{cheap\_rectangle} of
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/TailRectangle.lean}{\nolinkurl{TailRectangle.lean}} are a scene with \(g\ge1\),
\(0\le t\le1\), the rank bounds and the midpoint rule at
width budget at least two and size budget at least the format
size of \(\mathcal E\). To see the coefficients, put the
four indices at \((0,0),(0,t),(1,t),(1,0)\) in order. The
placement is the pointwise midpoint of the maps
\((u',v')\mapsto(0,2v')\) and \((u',v')\mapsto(2u',0)\).
If \(h_{\rm v},h_{\rm h}\) are the vertical and horizontal
exponents bounding the ranks, the two collapsed matrices
have certificates of costs \(2t h_{\rm v},2 h_{\rm h}\),
by factoring each nonzero matrix through a wire of its rank.
The zero matrix admits any upper cost. The second placement
has width two. The midpoint bound is therefore
\(t h_{\rm v}+h_{\rm h}+\log 2\). Moving the two packet
indices outward to \(A,Z\) uses wires of sizes \(b_0^n,v_0^n\)
over distances \(1,g\), adding \(b+gv\). At the budgets from Step 3 this gives the bound
\[
   x_D+b+2n-r\lambda B
    +t(\log N_*+x_-+x_+)+\log 2+b+gv
    \le x_D+Rb-J_* .
\]

For each output mask tuple \(\delta'\), use the decoding matrix
targeting \(i_*\) with masks \(u_j=a_+(\delta'_j)\), and
postcompose its column output with \(S_{i_*,0}\).
Thus over the residue field the new map is
\(D_{\delta'}=(I_{b_0^n}\otimes S_{i_*,0})D_{\rm dec}\).
By \texttt{HasDecode},
if at most \(\beta n\) channel sections \(g_j\) are replaced
by arbitrary \(P_j\), then for the resulting channel matrices
\(P_j\) we have
\[
 D_{\delta'}\left(\left(\bigotimes_j P_j\right)\otimes Q_{i,a'}\right)
       =\left(\bigotimes_j(\pi P_j)\right)\otimes Q'_{i,a'} .
\]
Here the unchanged sections use masks \(\delta'\), and \(Q,Q'\)
are the blocks of \(U,0\) or of \(C,C\), respectively.
For a difference block this follows from annihilation of the
difference. For the nonzero spike block it follows from recovery
of the column followed by the postcomposition. It holds for zero
blocks by linearity. This is \texttt{restoring\_decoder} in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/RestoreDecoder.lean}{\nolinkurl{RestoreDecoder.lean}}. Take \(P_j=f_j-g_j\) on \(J\) and
\(P_j=g_j\) elsewhere, at matching masks.
The empty set contributes the identity packet wire times the
desired block. Every nonempty \(J\) of size at most \(\beta n\)
contributes zero since \(\pi(f_j-g_j)=0\) on \(J\).

Both errors are obtained from \(\mathcal E\) by local operations
and three wires. Indeed the test feeds
\(\bigotimes_j F^-(\alpha_j)\) at \(A\) and applies
\(D_{\delta'}\) to the ambient output and probe row at \(Z\).
The input mask wire \(AL\) checks \(\alpha=m_-(x)\), the
output mask wire \(MZ\) checks \(\delta'=m_+(y)\), and a
second \(MZ\) wire identifies the probe row selected at \(M\)
with the row contracted by \(D_{\delta'}\) at \(Z\).
At matching masks the resulting block is
\[
 D_{\delta'}(\mathcal E_{x,i,y}\otimes Q_{i,a'})
 =\left(\prod_j\widehat R_{i,j}(y_j,x_j)\right)
 \left[D_{\delta'}\left(
       \left(\bigotimes_j f_j\right)\otimes Q_{i,a'}\right)
       -I_{b_0^n}\otimes Q'_{i,a'}\right].
\]
Indeed subtracting the sum over \(|J|\le\beta n\) removes
exactly the empty-set contribution, by the preceding calculation. At unmatched masks it is zero.
This is the local restriction of \texttt{route\_res} in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/RestoreRoute.lean}{\nolinkurl{RestoreRoute.lean}}, with total wire cost \(P-x_D\).
The two tensors use the same test. The input kernel uses
only \(\alpha\) at \(A\). The output kernel uses \(\delta'\)
and the probe row at \(Z\), with the target \(i_*\) fixed in
advance. Neither needs the varying position or alternative
held at \(M\). This proves
\texttt{HasTest} of \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/FocusSpec.lean}{\nolinkurl{FocusSpec.lean}} with error budget
\(P+Rb-J_*\).

\smallskip
\noindent\emph{5. Activation and transfer.}
Apply \texttt{activation} of \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/FocusResult.lean#L93}{\nolinkurl{FocusResult.lean}}, line 93, with the
old prefix and the spike, \(m=m_*\ge2\), price \(u\) and spike
lower bound \(P-3\Delta\). The layout is a product with the
row index at \(Z\). For these sites \texttt{Scene.bonus} in
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Cost/Copy.lean}{\nolinkurl{Copy.lean}} applies to \(\{A,M,Z\}\), since inserting
\(L\) increases the width by \((|AL|+|LM|-|AM|)/2\).
The four-site and three-site widths are \(w,w_3\), the fee
\(F\) is nonnegative, and the marked bounds hold by Step 2.
Steps 3 and 4 verify recovery, format size and both tests, with
packet wire size \(b_0^n\) and ambient wire size \(v_0^n\).
The conclusion is exactly the activation inequality displayed
above. Its left side exceeds its upper bound by at least
\(\Delta>0\) by the arithmetic there. This contradicts
\(\Phi(U^+)\le u+1/m_*\).

Finally \texttt{transfer} in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Effective/Price/Transfer.lean}{\nolinkurl{Effective/Price/Transfer.lean}}
is stated for arbitrary finite layouts and a price satisfying
the placewise rule. Its nonzero tensor is \(U^+\) by Step 1,
and the required height and entry estimates at \(h=TH\) hold
by Step 2. Replacing the distinguished position by the label
of \(\ell\) preserves every entry modulo \(\ell\), by the stack
formula and the two given congruences for probes and transport.
With allowance \(1/(2m_*)\), the required prime count is
\((1+600(w+1)m_*)10h\), checked above.

Here is the amplification giving exactly that allowance.
Let \(\mathcal L\) be the replacement primes,
\(M_{\mathcal L}=\prod_{\ell\in\mathcal L}\ell\), and put
\[
       d'=\lfloor600(w+1)m_*\rfloor+1.
\]
Write \(V_\ell\) for the tensor after the replacement at \(\ell\).
Then \(10d'h\le|\mathcal L|\), so
\(\log M_{\mathcal L}\ge|\mathcal L|/2\ge5d'h\).
Suppose every \(V_\ell\) has price at most
\(\Phi(U^+)-1/(2m_*)\). Apply the placewise rule at
\(\zeta=1\), height \(d'h\), to \((U^+)^{\otimes d'}\).
The log format size is \(d'\log|\mathcal X|\le d'h/8\),
and the height is at least \(16\). Take
\[
  f_\infty=\log M_{\mathcal L}-d'h,\qquad
  f_p=-v_p(M_{\mathcal L})\log p.
\]
Their sum is \(-d'h\). At infinity the zero approximant works,
since the log entry bound \(4d'h\) is at most \(f_\infty\).
At \(p\in\mathcal L\) take \(V_p^{\otimes d'}\). The original
congruence persists under products, giving error at most
\(p^{-1}\). At other finite places take zero by integrality.
By additivity of the price, the resulting inequality is
\[
 d'\Phi(U^+)\le d'\big(\Phi(U^+)-1/(2m_*)\big)+300(w+1),
\]
contradicting \(d'>600(w+1)m_*\). Thus some replacement loses
less than \(1/(2m_*)\), proving the retained increase.
\end{proof}

The argument uses external price results in their original
general forms. It does not require an extension of the
fixed-scale numerical contradiction. This is a mathematical
derivation, with no assertion of kernel checking for its assembly.

\begin{proof}[Completion of the proof of \namedref{Theorem}{thm:r5scale}]
For \(1\le j\le N_*\) maximize the prefix price \(M_j\) over
lists of \(N_*\) replacement labels. This finite, nonempty set
allows repetitions. A prefix has the same tensor for every
completion since the remaining entries are zero.
Starting with a maximizing prefix, \namedref{Lemma}{lem:r6-prices} gives
\(M_{j+1}>M_j+1/(2m_*)\) for \(1\le j<N_*\).
Yet \(M_{N_*}-M_1\le3\Delta\).
For \(y=nB\ge1\) we have
\[
          N_*-1\ge e^{1000y}-1>12y e^{100y}\ge6m_*\Delta ,
\]
since \(e^{900y}\ge1+900y\) and \(\Delta\le y\).
This contradiction proves the theorem.
\end{proof}

\subsection{A limitation of the chosen estimates}
The power \(72\) admits a direct explanation. This subsection
concerns sufficient numerical requirements imposed by this proof
on its parameters. They are not necessary conditions for tensor
arguments in general.

\begin{proposition}\label{prop:scale-floor}
Keep \(a=s^{-7}\), and the degree and radius ratios above.
Let the positive parameters \(B,g,t,\beta,\lambda,\kappa,A_0,A_1\)
vary. Suppose the following budget inequalities are imposed on
those parameters and on \(z=r/n>0\),
\[
\begin{aligned}
 4s^2\beta&\le s^{-6}, & 2z&\le\beta, & z\kappa&\ge1000,\\
 4s^3 A_0&\le B, &\lambda B&\le A_0/(64s),
          & \kappa B&\le A_1/(64s),\\
 4s^3 A_1&\le gB, &tg&\le z\lambda, &2A_1&\le\log k,\\
 &&(2+g)s^3\log(8s^9)&\le t^2B .
\end{aligned}
\]
Then \(\log k\gg s^{72}\log s\) with an absolute positive
constant. Our parameters attain this order.
\end{proposition}
\begin{proof}
The first line implies \(z\le1/(8s^8)\) and
\(\kappa\ge8000s^8\). The second gives
\(\lambda\le1/(256s^4)\) and \(A_1\ge512000s^9B\).
Therefore \(g\ge2048000s^{12}\) and
\(t\le z\lambda/g\ll s^{-24}\).
By the last inequality
\(B\ge (2+g)s^3\log(8s^9)/t^2\gg s^{63}\log s\).
Inserting this into \(2A_1\le\log k\) proves the claim.
For the selected parameters take \(z=1/(10s^8)\). In particular
\(tg=1.8\cdot10^{-5}s^{-12}<z\lambda\) and the final line
holds by the packet calculation. The other inequalities were
checked above. Choosing \(k\) to be the first power of two at
least \(\exp(12\cdot10^{39}s^{72}\log s)\) costs less than
\(\log2\) in \(\log k\).
\end{proof}

The first line retains the coarser unrestricted-channel charge
\(4s^2\beta\) and payment for the full list. In particular
this proposition does not assert that \namedref{Lemma}{lem:r6decoder}
requires that charge. Its central-coordinate estimate only
charges \(s\beta\) when \(q_0=q\). The second line records
the box estimates and leakage tests.
The third keeps the output masks, the vertical rank term and
the original path cost within budget. The last line pays for
the full packet aspect bound at insertion. Gains beyond this
order require relaxing at least one of these numerical demands
or changing the fixed ratios.

\section{An unrestricted radical estimate and its scale}
\label{sec:global5}

We return to the notation of \namedref{Section}{sec:consequences}.
In particular \(H=\log a_2\), \(W=\log\operatorname{rad}(a_0a_1a_2)\),
and \(T_j\) is iteration of the base-two exponential, with \(T_0(x)=x\).
For integral \(s\ge10^{10}\) set
\[
  A(s)=12\cdot10^{39}s^{72}\log s,\qquad
  \mathcal H_5(s)=T_3(15A(s)).
\]
In this section the subscript distinguishes the smaller scale
from \(\mathcal H(s)=T_3(20001s^{300})\).

\begin{corollary}[Transfer at the smaller scale]\label{cor:sharptransfer}
Use the external inputs of \namedref{Section}{sec:r5scale}.
In \namedref{Theorem}{thm:quota} replace \(\mathcal H\) by
\(\mathcal H_5\) and the threshold for verifying the
prescribed-point condition by \(\exp(1000k^{10})\), where
\(k=2^{\lceil A(s)/\log 2\rceil}\).
\end{corollary}
\begin{proof}
We have \(k\ge e^{A(s)}\ge s^{10}\). If
\(H\ge\exp(1000k^{10})\), take
\[
 X=H^{1/1000},\qquad h=\lceil H^3\rceil,\qquad
 q=s^3h,\qquad T=k^6h .
\]
Then \(X\ge e^{k^{10}}\), \(H\ge k^6\ge2s^3\),
\(H^3\le q\le H^4\), \(k^2\le T\le H^5\), and \(T=k^6q/s^3\).
The digit, norm and divisor estimates in the proof of
\namedref{Theorem}{thm:quota} use only \(k\ge s^{10}, H\ge k^3\)
and the size inequalities just obtained. In particular their
combined relative error is still at most \(12/s^3\).
\namedref{Lemma}{lem:r4replace} applies at the smaller \(X\).
The certificates in \namedref{Proposition}{prop:r4cert} with the
changes in \namedref{Remark}{rem:r4profiles} have precisely the degree
and radius in \namedref{Theorem}{thm:r5scale}. Its contradiction gives
\(H<\exp(1000k^{10})\), which also covers the case when \(H\)
started below this threshold. Thus
\[
 \log_2\log_2 a_2<2000k^{10}+1<2^{15 A(s)} .
\]
Indeed \(\log_2 H<1000k^{10}/\log2\) and
\(-\log_2(\log2)<1\). For the second inequality,
\[
 \log_2(2000k^{10}+1)\le \log_2 2001+10\log_2 k
       <21+14.43A(s)<15A(s)
\]
by the ceiling in \(k\), \(10/\log2<14.43\) and \(A(s)>100\).
This proves the assertion.
\end{proof}

\begin{theorem}[Ordinary radical, with two choices of transfer]
\label{thm:global5}
Let \(a_0\le a_1\) be coprime positive integers,
\(a_2=a_0+a_1\), and fix \(0<\delta<1\). Put
\[
 s=s(\delta)=\left\lceil\max\{10^{10},
                      \exp(2.5362/\delta-1.4318)\}\right\rceil .
\]
Assume \(W\le(1-\delta)H\). There is no restriction on
the prime multiplicities. Both conclusions use the generic span
input in \namedref{Lemma}{lem:generic-span}.
\begin{enumerate}
 \item With the original one-target obstruction in
 \namedref{Lemma}{lem:r4obstruction} one has \(a_2<\mathcal H(s)\).
 \item With the reduced obstruction of \namedref{Theorem}{thm:r5scale},
 one has \(a_2<\mathcal H_5(s)\).
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{Grouping.}
Put \(N=s^2\). Split every prime exponent \(e\ge1\) in each
integer into \(\lceil e/N\rceil\) parts, taking as many \(N\)'s
as possible and then the positive remainder if present.
Multiply together the primes assigned to a part of size \(n\)
in block \(i\), with repetitions, to form \(g_{i,n}\).
Then \(a_i=\prod_{n=1}^N g_{i,n}^n\), and
\[
 W_*=\sum_{i,n}\log g_{i,n}
  \le W+\frac{u_0+u_1+H}{s^2}\le W+3H/s^2 .
\]
This uses \(\lceil e/N\rceil-1\le e/N\) for each prime.

\smallskip
\noindent\emph{Prescribing a point.}
Write \(L=\log s+2.70\), \(r=1.2681\),
\(d=1/2-r/(2L)\). Use the following fractions in
\namedref{Theorem}{thm:quota},
\[
 \theta=d,\qquad
 \beta_{i,n}=\max\{0,(1-1/n)d-2/s^2\}.
\]
Fix \(T\ge s^6+2\) integral and take \(p>s^2\) sufficiently
large for \namedref{Theorem}{thm:one-target}. Put \(\Pi=p^{s-1}\),
\(D=T\Pi\), \(D_-=(T-2)\Pi\). In the three standard charts
the first rows reduce to three distinct lines. Apply row I of
\namedref{Theorem}{thm:overlap} at \(D_-\ge s^6\Pi\). The first orders
are at least \((1/2-1.064/(2L))D_-\) and the orders for power
\(n\ge2\) are at least \((n-1)dD_-\). At \(n=1\) use zero.

Apply \namedref{Theorem}{thm:one-target} for \(1\le n\le N<p\).
Every ordinary pair is admissible. The resulting first order
divided by \(D\) is at least
\[
       1/2-1.064/(2L)-6/T\ge d,
\]
since \(6/T\le6/s^6\le0.2041/(2L)\).
After translation through weight \(D/s^3\), the power orders,
divided by \(nD\), are at least
\[
  (1-1/n)d-6s/T-(n+s-1)/(ns^3)
   \ge(1-1/n)d-2/s^2 .
\]
Here \namedref{Lemma}{lem:active-loss} supplies the multiplier and
the increment estimate, using \(p>n\) and \(n+s-1\le ns\).
Orders are nonnegative. To descend to the prime field, all
vanishing conditions on coefficients are homogeneous linear
equations over \(\mathbb F_p\). At an ordinary rational pair,
evaluation is a linear functional over the same field.
If it vanished on a basis of the kernel over \(\mathbb F_p\)
it would vanish after scalar extension, contradicting the chosen
polynomial. Thus the required polynomial exists over the prime
field and the prescribed-point condition holds.

\smallskip
\noindent\emph{Net saving.}
For either transfer it suffices to work with \(H\ge s\).
Dropping the positive part only lowers the gain, and
\(u_1\ge H-\log 2\). Hence
\[
\begin{aligned}
 \mathcal G
 &\ge d(u_0+u_1+H-W_*)-(2/s^2)(u_0+u_1+H)
               -H+d(H-u_0)\\
 &\ge \left(d(2+\delta)-1-\frac{3d+6}{s^2}\right)H-d\log 2.
\end{aligned}
\]
The cancellation of \(u_0\) uses the same \(d\) at first order
and on every excess copy of a prime. By the choice of \(s\),
\[
 d(2+\delta)-1
 =\frac{\delta(L-r)-2r}{2L}
 \ge\frac{0.0001\delta}{2L}>
       \frac{0.00012681}{L^2}.
\]
Indeed \(L-r\ge2.5362/\delta+0.0001\), so \(\delta>2.5362/L\).
As \(d(s/L^2)/ds=(L-2)/L^3>0\), the ratio \(s/L^2\)
increases for \(L>2\) and at \(10^{10}\)
exceeds \(1.5\cdot10^7\). The last displayed lower bound therefore
exceeds \(1000/s\). Subtracting \(7.5/s^2+1/(2s)\) still gives
more than \(1/s+12/s^3\). Apply \namedref{Theorem}{thm:quota} or
\namedref{Corollary}{cor:sharptransfer}, respectively.
\end{proof}

\begin{corollary}\label{cor:r5epsilon}
Let \(\varepsilon>0\), \(\delta=\varepsilon/(1+\varepsilon)\)
and \(s=s(\delta)\). Under the respective inputs of
\namedref{Theorem}{thm:global5},
\[
        a_2\le C_\varepsilon\operatorname{rad}(a_0a_1a_2)^{1+\varepsilon}
\]
with \(C_\varepsilon=\mathcal H(s)\) or
\(C_\varepsilon=\mathcal H_5(s)\), respectively.
\end{corollary}
\begin{proof}
If \(W>(1-\delta)H\), then \((1+\varepsilon)W>H\).
Exponentiating gives \(a_2<\exp((1+\varepsilon)W)\)
in that case. Otherwise use the theorem and
\(\operatorname{rad}(a_0a_1a_2)\ge1\). Both constants exceed one.
\end{proof}

\subsection{Comparison with the published numerical formula}
For row J of \cite[Theorem~1.2 and eq.~(1.3), p.~3]{Yao}, set
\[
 S=\left\lceil\max\{2048,\exp(3.116/\delta-2)\}\right\rceil .
\]
Then \(3.116/(\log S+2)\le\delta\), so that theorem yields
\(a_2<\exp(\exp(1000\cdot 2^{20 S^{90}}))\).
Only the second part of \namedref{Theorem}{thm:global5} is used for
the following improvement. The first part has exponent \(300\)
and yields no such asymptotic improvement.

\begin{proposition}\label{prop:compare5}
For \(0<\delta\le1/8\), the numerical cutoff \(\mathcal H_5(s)\)
is strictly smaller than the displayed row J cutoff. In the
argument of \(T_4\), the respective upper bounds as
\(\delta\downarrow0\) have leading coefficients
\[
       \frac{72\cdot2.5362}{\log 2}
       \quad\text{and}\quad
       \frac{90\cdot3.116}{\log 2}
\]
in \(1/\delta\). The first has an additional term
\(\log_2(1/\delta)+O(1)\).
\end{proposition}
\begin{proof}
It suffices that \(15A(s)<20 S^{90}\). Indeed for the row J
cutoff the second binary logarithm is
\((1000/\log 2)2^{20 S^{90}}-\log_2(\log 2)\).
Since \(\log s\le s\) it suffices in turn to prove
\[
 \log(18\cdot10^{40})+73\log s
          <\log20+90(3.116/\delta-2).
\]
If \(s=10^{10}\), the left side is less than \(1777\) and the
right side exceeds \(2066\). Otherwise use
\(\log s\le2.5362/\delta-1.4318+\log 2\).
The resulting difference, right minus left, increases with
\(1/\delta\), and exceeds \(500\) at \(1/\delta=8\).
For the asymptotic comparison retain the factor \(\log s\)
in \(A(s)\). Then
\[
 \log_2(15A(s))=\log_2(18\cdot10^{40})+
             72\log_2 s+\log_2\log s .
\]
Use \(\log s=2.5362/\delta-1.4318+o(1)\) and
\(\log S=3.116/\delta-2+o(1)\), then take two further
binary logarithms for the row J expression. Explicitly,
if \(Y_J\) denotes that cutoff, then
\[
 \log_2\log_2\log_2 Y_J
     =20S^{90}+\log_2(1000/\log2)+o(1),\qquad
 \log_2^{\circ4}Y_J=\log_2 20+90\log_2 S+o(1),
\]
where the superscript denotes iteration. This gives the
stated coefficients.
\end{proof}

For example, at \(\delta=1/42\), \(\log s\) lies between
\(105.0886\) and \(105.0886+10^{-40}\), by the ceiling bound.
Thus \(11059.73<\log_2(15A(s))<11059.75\). The reduced
cutoff is less than \(T_4(11060)\). The dyadic rounding in
\cite[Prop.~2.1, p.~4]{Yao} gives \(T_4(16745)\) since
\(\lceil128.872/0.6931471803\rceil=186\).
The comparison of the unrounded cutoffs was made separately
above. For other \(\delta\) one can take the smaller available
bound under the corresponding assumptions. The reduction in
the leading coefficient is about \(34.89\%\). This percentage
concerns the argument of the fourth exponential, not the height
itself. No optimality over other methods is asserted.

\section{Discharging the uniform and restricted implications}\label{sec:UR}
The smaller-scale obstruction suffices for the two implications
called U and R. We check the lower endpoint for the length.

\begin{theorem}\label{thm:UR}
With the generic span lemma and the external results used in
\namedref{Theorem}{thm:r5scale}, Hypotheses U and R hold throughout
their stated ranges. In fact in both implications one can
replace \(L_s\) by \(\exp(1000 k^{10})\), where
\[
 A=12\cdot10^{39}s^{72}\log s,\qquad k=2^{\lceil A/\log2\rceil}.
\]
In particular their height conclusions follow with \(c<T_3(15A)\).
\end{theorem}
\begin{proof}
Relabel the three integers in increasing order as \(a_0,a_1,a_2\),
and put \(u_i=\log a_i,\ H=u_2,\ c=a_2\). Both ranges give
\(s\ge2048,\ s\varepsilon\ge80\). For R this follows from
\(s\ge2/\varepsilon^2,\ \varepsilon\le1/40\).
We have \(s^{300}\le k\le 2^{2s^{90}}\). Indeed
\(A\ge300\log s\), and \(12\cdot10^{39}\log s\le s^{18}\)
at \(2048\) and thereafter because
\((s^{18}/\log s)'=s^{17}(18\log s-1)/(\log s)^2>0\).
Thus \(\log k<A+\log2\le s^{90}+\log2<2s^{90}\log2\).

\smallskip
\noindent\emph{Step 1. Forms and active indices.}
For R take the given factorization and \(\mathcal A\).
For U split at \(s^2\) as in \namedref{Theorem}{thm:global5}
and take \(\mathcal A=\{1,\ldots,s^2\}\). In either case
\[
 W_*=\sum_{i,n}\log g_{i,n}\le (1-7.6\varepsilon+3/s^2)H .
\]
For integral \(T\ge k^2\) and a sufficiently large prime
\(p>s^2\), put \(\Pi=p^{s-1}, D=T\Pi, D_-=(T-2)\Pi\).
Then \(D_-\ge s^6\Pi\). For U use \namedref{Proposition}{prop:poly}
at \(D_-\). For R begin with all monomials of weight \(D_-\).
In each standard chart discard first weights below
\((1/2-0.992\varepsilon)D_-\), using the \(n=1\) rows.
For each remaining first weight \(j\), the substitution
\(G^n\) gives weight \(nj\) in \(G\) and \(D_--j\) in
the other variable. Each coefficient below the prescribed
base order thus occurs among the \(V_n\) rows, by the same
energy estimate as in \namedref{Proposition}{prop:poly}.
The intersection loses at most \(3\sum_{n\in\mathcal A}V_n<N\)
dimensions. In either case there is a nonzero homogeneous
form with directional fraction \(1/2-0.992\varepsilon\) and
power fractions \((n-1)/2-1.242n\varepsilon\) for active \(n\).

\smallskip
\noindent\emph{Step 2. A point and its increments.}
Use \namedref{Theorem}{thm:one-target} at any ordinary pair.
The first loss divided by \(D\) is at most
\(6/T\le0.008\varepsilon\). By \namedref{Lemma}{lem:active-loss},
including increments of weight at most \(D/s^3\), the
additional loss divided by \(nD\) is at most
\[
   \frac{6s}T+\frac{n+s-1}{ns^3}
       \le\frac2{s^2}\le0.001\varepsilon .
\]
Here \(n+s-1\le ns\), and \(s\varepsilon\ge80\).
Prime-field descent follows by the evaluation argument of
\namedref{Theorem}{thm:global5}. Thus we may take
\[
 \theta=1/2-\varepsilon,\qquad
 \beta_{i,n}=\max\{0,(n-1)/(2n)-1.243\varepsilon\}.
\]

\smallskip
\noindent\emph{Step 3. Gain.}
Using \(u_1\ge H-\log2\), the definition of \(\mathcal G\)
in \namedref{Section}{sec:consequences} gives
\[
\begin{aligned}
\mathcal G
&\ge (u_1-W_*)/2-
  \varepsilon\big(1.243(u_0+u_1+H)+H-u_0\big)\\
&\ge (H-W_*)/2-(\log2)/2-3(1.243)\varepsilon H .
\end{aligned}
\]
For the second line the coefficient of \(u_0\) in parentheses
is positive. Explicitly the parentheses equal
\(0.243u_0+1.243u_1+2.243H\le3.729H\).
The factorization bound contributes \(7.6\varepsilon/2\)
before this subtraction, leaving \((3.8-3.729)\varepsilon\).
Assume \(H\ge\exp(1000k^{10})\). Then \(H\ge s\), so
\[
 \mathcal G/H\ge0.071\varepsilon-3/(2s^2)-(\log2)/(2H)
                 >1/s+12/s^3
\]
by \(0.071\cdot80=5.68\).

\smallskip
\noindent\emph{Step 4. Checking the transfer at the lower endpoint.}
Take \(X=H^{1/1000}\), \(h=\lceil H^3\rceil\),
\(q=s^3h,\ T=k^6h,\ J=\lfloor T/s^3\rfloor\).
Thus \(H^3\le q\le H^4,\ k^2\le T\le H^5,\ T=k^6q/s^3\)
and \(X\ge e^{k^{10}}\ge k^{10000}\).
We use the uniform estimates at the end of
\namedref{Section}{sec:r4gain} and the construction in
\namedref{Remark}{rem:r4profiles} directly. In particular the lower
restriction \(s\ge10^{10}\) of \namedref{Theorem}{thm:quota} is
not imposed on the following computation. The sum of the active indices is at most \(s^4\),
so the digit bound is \(K\le k+s^4\), and the variable count
is at most \(1+3s^2(k+1)\le k^2\). The row dimension estimate
uses \(T\le s^3(J+1)\le k(J+1)\). In the norm estimate
\(3(K+2)/H\le6/k^2\) since \(H\ge k^3,\ s^4+2\le k\).
Rounding and the three losses of \(J\) cost at most
\((1/T+3/s^3)W_*/H\le3/k^2+9/s^3\). Hence the total relative
error is at most \(9/k^2+9/s^3+(s^4+2)/k\le12/s^3\).
The remaining saving is at least \(1/s\).
\namedref{Lemma}{lem:r4replace} uses \(X\ge10^{10},\
X\ge k^{10000},\ T\le H^5\), all verified above.
In \namedref{Proposition}{prop:r4cert} the pre-normalization weight
is bounded by \((s-1)D+(k^2+2J)\Pi\le(s+2)D\).
Normalization adds at most \(D/s^3\), so the degree is at most
\((s+3)D\) even at the smaller lengths. This gives all the
data excluded by \namedref{Theorem}{thm:r5scale}, a contradiction.
The logarithm calculation in \namedref{Corollary}{cor:sharptransfer}
proves the last assertion.
\end{proof}

In particular \namedref{Proposition}{prop:restricted-transfer} now gives
\(c<T_3(18\cdot10^{40}s^{72}\log s)\) with
\(s=\lceil800/\eta^2\rceil\) under its indicated condition
on intermediate multiplicities. The unrestricted result below
uses a different length.

\section{A rank gain outside the central interval}
\label{sec:reflected6}

A test can be redundant once the orders in two other directions
hold, yet its rank can still improve a dimension estimate.
We apply this observation to the blocks of first weight \(k>D-P\).
We use the proof of \namedref{Lemma}{lem:sr-reflect} in the opposite
direction to its application to the obstruction. A lower bound
on the rank of the square test will now improve the existence
argument.

\begin{theorem}\label{thm:reflected6}
In the notation and chart convention of
\namedref{Theorem}{thm:overlap}, let \(s\ge10^{10}\), let \(p\) be
odd, and let \(D\ge s^6p^{s-1}\). For each of the following
rows, with \(g=0.40189\), there exists a nonzero homogeneous
form of weight \(D\) meeting all three directional orders \(P\)
and every power order \(Q_n\), \(n\ge2\), in each of the three
charts.
\[
\begin{array}{c|rrrr}
 &\beta&a&r&t\\\hline
 \mathrm{III}&2.70&1.0635&1.26792&1.26792\\
 \mathrm{IV}&1.83&1.984g&2.484g&0
\end{array}
\]
In particular row IV permits the coefficients \(0.992,1.242\)
for \(\varepsilon(\log s+1.83)\ge0.40189\).
\end{theorem}

\begin{proof}
\emph{Keeping the full spaces.}
Retain \(A_k,K_k,f_k,c_k,B,C\) from
\namedref{Section}{sec:overlap}. Extend \(K_k\) by zero for \(k<P\),
and define it by the very same power conditions as before for
\(k>D-P\). Thus \(c_k=f_k\) for \(k<P\).
Take any common energy cutoff \(l\). Let
\(M_i\) be the subspace satisfying
all the tests in just direction \(i\), including the directional
order. Its dimension \(m_l\) does not depend on \(i\). For
distinct \(i,j\), take those two rows as the two coordinates.
Independence of the complementary monomials gives
\[
 M_i=\bigoplus_{k+h=D}(K_k\otimes A_h)_l,\qquad
 M_i\cap M_j=\bigoplus_{k+h=D}(K_k\otimes K_h)_l.
\]
Here the subscript denotes the induced energy cutoff. For the
intersection, choose bases of the factors extending bases of
the subspaces, adapted to the filtrations, as in the proof of
\namedref{Theorem}{thm:overlap}. In particular the intersection has
a common dimension \(b_l\) for every pair. This is precisely
where one must allow the full range of \(k\) in \(M_i\).
The two spaces \(M_0\cap M_1\) and \(M_0\cap M_2\) are both in
\(M_0\). Their sum has dimension at most \(m_l\), and each
summand has dimension \(b_l\). The dimension formula for the
intersection gives
\[
 \dim(M_0\cap M_1\cap M_2)\ge2b_l-m_l.
\]
This inequality is valid even when the right hand side is
negative.

Weight the inequalities by \((1-e^{-1/B})e^{-l/B}\) and sum
over \(l\ge0\). Dividing by \(BC^2\), the resulting lower bound
is
\[
 \frac1B\sum_{k+h=D}
       \big(f_k f_h-3c_k f_h+2c_k c_h\big).
\]
Indeed the two weighted terms before expansion use respectively
\(2(f_k-c_k)(f_h-c_h)\) and \((f_k-c_k)f_h\). Now pair the
terms at \(k>D-P\) with the opposite terms at \(h=D-k<P\).
In the full sum the two mixed products can be combined by
exchanging \(k,h\). For a tail pair use \(c_h=f_h\) to obtain
\[
  (f_k f_h-3c_k f_h+2c_k f_h)
   +(f_h f_k-3f_h f_k+2f_h c_k)=-f_k f_h+c_k f_h .
\]
Thus the lower bound becomes
\begin{equation}\label{eq:reflected6}
 J_D-\frac1B\sum_{P\le k\le D-P}
                 (3c_k f_{D-k}-2c_k c_{D-k})+\mathcal A_D,
 \qquad
 \mathcal A_D=\frac1B\sum_{k>D-P}c_k f_{D-k}.
\end{equation}
We need a \emph{lower} bound on \(c_k\) in this last sum.

\smallskip
\noindent\emph{A reflected event.}
Set \(m=s-1\). Take independent exponential random variables
\(Z_j\) of rates \(j\), \(1\le j\le m\), and let
\(u_j=\lfloor B Z_j/p^j\rfloor\). Write
\(x_j=p^ju_j/B\), \(v=(k-D/2)/B\), and, with \(d\)
now a local threshold,
\[
     b=\beta+v,\qquad d=2r-t+v.
\]
For \(a<v\le\beta\) we have \(d>0\) and
\((2k-Q_2)/B=\log s+b+d\). \namedref{Lemma}{lem:sr-reflect},
with the single pair of slots \(1,2\), implies
\[
 c_k\ge\Pr\left(
 \sum_j x_j\le\log s+b,\quad
 \sum_j x_j+\frac{p^2}B
       \left(u_2-\left\lfloor\frac{u_1}{2p}\right\rfloor\right)
                       >\log s+b+d\right).
\]
To justify its use with this threshold, the proof of that lemma
uses \(Q_2\) only in the final bound on the image weight.
Take just the first vector, which is possible since the argument
is separate for each complementary monomial. At each cutoff the
number of inputs failing the reflected inequality is a lower
bound on the square rank, hence also on the rank of all the
tests. Weight and sum these inequalities. The probability of
each exponent vector is its exponential energy weight divided
by \(C\), giving the displayed bound.

Put \(\epsilon_0=10^{-14}\), \(V=Z_1/2\), \(U=Z_2\),
\(R=\sum_{j=3}^m Z_j-\log s\). The second sum in the event
is at least \(x_1/2+2x_2+\sum_{j=3}^m x_j\), and the total
rounding loss here is less than \(\epsilon_0\), since
\(2\sum_jp^j/B\le 4(\log s+2.70)/s^5\).
It suffices to require
\[
      2V+U\le b-R,\qquad
      V+2U>b+d+\epsilon_0-R.
\]
Given \(R\), write \(D_0=d+\epsilon_0\) and
\(z=b-D_0-R\). With \(T'=U-D_0\) the region is empty if
\(z\le0\). For \(z>0\) it is described up to boundaries by
\[
     0\le V<z/3,\qquad (z-V)/2<T'\le z-2V .
\]
Indeed the two inequalities give \(2V+T'\le z<V+2T'\).
Solving for \(T'\) requires \((z-V)/2<z-2V\), or \(3V<z\),
and then the lower endpoint is positive. The independent variables \(V,U\)
both have rate two. Integrating out \(U\) first gives conditional
probability
\[
 e^{-2D_0}\int_0^{z/3}2e^{-2y}
       (e^{-z+y}-e^{-2z+4y})\,dy
 =e^{-2D_0}G(z),\quad
 G(z)=2e^{-z}-3e^{-4z/3}+e^{-2z}.
\]
To evaluate the integral, the first term contributes
\(2e^{-z}(1-e^{-z/3})\), and the subtracted term contributes
\(e^{-2z}(e^{2z/3}-1)\). The nonnegative function \(G\) also equals
\(u^3(1-u)^2(2+u)\), \(u=e^{-z/3}\).

\smallskip
\noindent\emph{A uniform estimate for the other slots.}
The spacing argument of \namedref{Lemma}{lem:finite5} shows that
\(R+\log s\) has the law of the third largest of \(s-1\)
independent exponentials of rate one. Hence \(T=s e^{-(R+\log s)}
=e^{-R}\) has density
\[
    \frac{(s-1)(s-2)(s-3)}{2s^3}
               T^2(1-T/s)^{s-4},\qquad 0<T<s .
\]
Indeed \(T/s\) is the third smallest of \(s-1\) independent
uniforms, so two variables precede the one selected and \(s-4\)
follow it. On \(0\le z\le5\) put \(y=\exp(z-\beta+2r-t)\).
Then \(T=e^{\epsilon_0}y\) and \(dT=T\,dz\), independently of
\(v\). Here \(y<40\) for row III, whereas for row IV
\(y\le\exp(5-1.83+2\cdot0.999)<180\).
For \(T\le181,\ s\ge10^{10}\) we have
\[
 (1-T/s)^{s-4}\ge\exp(-T-T^2/s).
\]
This follows by the logarithmic series and \(T/s<1/2\).
Using \(T-y\le 400\epsilon_0\),
\(\prod_{j=1}^3(1-j/s)\ge1-6/s\), and \(e^{-u}\ge1-u\)
for \(u\ge0\), the resulting lower bound is
\[
   c_k\ge0.99999\,e^{-2d}\mathcal R,\qquad
   \mathcal R=\int_0^5 G(z)y^3e^{-y}\,\frac{dz}{2}.
\]
In detail \(T^3\ge y^3\), and the remaining factors, including
\(e^{-2\epsilon_0}\) from the conditional probability, contribute
relative to \(e^{-y}\) at least
\[
 (1-6/s)(1-181^2/s-400\epsilon_0)(1-2\epsilon_0)
 \ge 1-\frac{32767}{s}-402\epsilon_0>0.99999 .
\]
Discarding \(z>5\) is valid by nonnegativity.

The second-block factor \(f_{D-k}\) is at least
\(\exp(-\exp(-\beta+v))\) on \(a<v\le\beta\) by the
distribution bound in \namedref{Section}{sec:overlap}.
The integrand in the following integral is decreasing and
at most one, so the lattice sum misses at most \(1/B\).
Consequently
\begin{equation}\label{eq:reflected-gain6}
 \mathcal A_D\ge0.99999\,\mathcal R\mathcal L-10^{-12},
 \qquad
 \mathcal L=\int_a^\beta
       \exp(-2(2r-t+v)-\exp(-\beta+v))\,dv .
\end{equation}
Here \(\mathcal R\le1\), for \(G\le1\) by its probability
interpretation at \(D_0=0\), and \(y^2e^{-y}/2\) is a probability
density on \(y>0\).

\smallskip
\noindent\emph{Verifying the signed count.}
Use \(J,W,C_*,S,H\) from \namedref{Section}{sec:overlap}.
In both new rows \(\beta-a>0\),
\(\beta-t+2(r-a)>0\), \(H(0)>0.65\),
\(S(0)<1\), \(S(a)<0.20\), and \(2a<2.13\).
The same distribution and corner estimates therefore bound
\eqref{eq:reflected6} from below by
\[
                    J-3W+C_*+\mathcal A_D-10^{-8}.
\]
Indeed the errors before the last rounding in
\eqref{eq:overlap-sign} sum to at most
\((24+3\cdot2.13)/s+4\cdot10^{-14}+20/B<10^{-8}\).
Here are bounds in units of \(10^{-9}\), lower except for the
column \(W\), which gives upper bounds.
\[
\begin{array}{c|rrrrrr}
 &J&W&C_*&\mathcal R&\mathcal L&\mathcal A_D\\\hline
 \mathrm{III}&579356052&194507554&3961059&65339214&3311788&216387\\
 \mathrm{IV}&365330579&123449629&4976002&56391279&977561&55125
\end{array}
\]
The bound on \(\mathcal A_D\) uses \eqref{eq:reflected-gain6}
before rounding the columns to the displayed scale.

We detail the computation in \texttt{reflected.py}.
Partition each integration interval into \(20000\) equal parts.
For \(J\) use midpoint sums on \([0,a]\) and \([a,7]\),
subtract the tail bound \(10^{-20}\), and subtract another
\(2\cdot10^{-7}\) for the two midpoint errors including the
factor two. For \(W\) use the midpoint sum on \([0,2a]\) and
add \(6\cdot10^{-7}\).
The error for a function on an interval of length \(L\) with
second derivative bounded in absolute value by \(K\) is at most
\(KL^3/(24\cdot20000^2)\), by integrating the second-order
remainder about each midpoint. For \(J\), write the integrand
as \(e^{-x}\) with \(x=e^{-\beta-v}+e^{-\beta+v}\). Then
\(x''=x,\ |x'|\le x\), and \((x^2+x)e^{-x}\le2\).
Similarly \(|H'|\le1,\ |H''|\le2\).
For \(S\) each summand is \(z-z^2/2+z^3/6\), with
\(z=e^{-\beta+t}e^{-n(r-a+w)}\le0.24\cdot0.82^n\).
The first two derivatives have absolute values at most
\(nz,n^2z\), since \(1-z+z^2/2\) and \(1-2z+3z^2/2\)
are between zero and one. Thus \(|S'|\le7,\ |S''|\le62\)
because at \(\rho=0.82\) the sums, even starting at \(n=1\),
are bounded by
\[
 0.24\frac{\rho}{(1-\rho)^2}<7,\qquad
 0.24\frac{\rho(1+\rho)}{(1-\rho)^3}<62.
\]
The product in \(W\) has second derivative bounded by
\(62+14+2=78\). Accordingly the two midpoint errors are bounded by
\[
 \frac{2(2a^3+(7-a)^3)}{24\cdot20000^2}
 \le\frac{4\cdot7^3}{24\cdot20000^2}<2\cdot10^{-7},
 \qquad
 \frac{78(2.13)^3}{24\cdot20000^2}<6\cdot10^{-7}.
\]

For \(C_*\) use the lower endpoint bound on each factor or
entry of the minimum, choosing the end where that function is
smaller, as in \namedref{Section}{sec:overlap}. For \(\mathcal L\)
use the right endpoints. In the integral defining
\(\mathcal R\), use \(e^{-z}\), \(1-e^{-z/3}\), \(2+e^{-z/3}\)
at the right, left and right endpoints, respectively, in
the factored expression for \(G\). For \(y^3 e^{-y}\) use
the exponential of three times the left value of \(\log y\)
minus the right value of \(y\). These operations give lower
bounds term by term since all factors are nonnegative.
Use a grid of step \(10^{-30}\) and forty outward-rounded
squarings for each exponential, with starting bounds
\((1+x/2^{40})^{2^{40}}\le e^x\le(1-x/2^{40})^{-2^{40}}\)
for \(|x|\le200\). The argument bounds are checked in the
program. In particular all integer quantities and their
directions of rounding are specified independently of any
floating point implementation.

In units of \(10^{-9}\), including the allowance \(10\) for
the signed count, the two lower bounds are
\[
 \begin{aligned}
 579356052-3(194507554)+3961059+216387-10&=10826,\\
 365330579-3(123449629)+4976002+55125-10&=12809 .
 \end{aligned}
\]
Both exceed \(10^{-5}\) after rescaling. These are conservative
values from the printed columns. The program combines the
unrounded interval endpoints and then rounds down, yielding
\(10829\) and \(12812\) on the same scale. A positive dimension
therefore occurs at some common energy cutoff. The last
assertion follows from row IV by direct substitution.
\end{proof}

\section{Changing the certificate ratios and the packet aperture}
\label{sec:r6four}

Keep the notation for positive coprime sums of
\namedref{Section}{sec:global5}. The last weight estimate in
\namedref{Proposition}{prop:r4cert} gives \((s+3)D\). Its Taylor
order can be increased when the local forms have an adequate
reserve in their power orders. Both changes affect the numerical
constraints preceding the tensor comparison.

\subsection{Variable ratios at one target}
For \(s\ge2048\) and \(m\in\{36,42,48\}\), let \(\chi=4\) if \(m=48\) and \(\chi=1\) otherwise. Put
\[
 \begin{aligned}
 L&=\log s+2.70,& A_m(s)&=32\cdot10^{67}\chi^6s^m L^{12}\log s,\\
 C_*&=s+3,& \rho&=1/(16sL^2),\\
 \gamma&=1/(11000s),& \zeta&=1/s.
 \end{aligned}
\]
The integer \(m\) in this section indexes a row, separately
from the number \(m_{\rm var}\) of digit variables. Use the
following choices with auxiliary exponents \(e,f\).
\[
 \begin{array}{c|cc|cc}
 m&e&f&\text{cost per exceptional channel}&\text{transport}\\\hline
 48&4&4&4s^2&\text{geometric grid}\\
 42&3&4&s&\text{geometric grid}\\
 36&3&3&s&\text{refined transport}
 \end{array}
\]
In particular \(m=6(e+f)\).

\begin{theorem}[Variable ratios]\label{thm:r6obstruction}
Use the data excluded by \namedref{Lemma}{lem:r4obstruction}, with
the changes
\[
 \begin{gathered}
  k\ge \exp(A_m(s)),\qquad X\ge\exp(k^{10}),\qquad
  T=\gamma k^6 q,\\
  \text{certificate weight }\le C_*Tp^{s-1},\qquad
  \text{inclusive jet radius }\rho Tp^{s-1}.
 \end{gathered}
\]
Replace the original lower bound on \(s\) by \(s\ge2048\).
Under the inputs specified for the chosen row, such data
cannot exist. The grid rows use the case \(w=s\) of
\namedref{Theorem}{thm:r6transport} at aperture \(s^{-5}\).
The last row uses \(w=1\) in the same theorem.
We use \namedref{Lemma}{lem:r6decoder} in every row. The allowance
\(4s^2\) is a relaxation of its cost \(s\). All rows use the price comparison
of \namedref{Lemma}{lem:r6-prices}.
\end{theorem}

\begin{proof}
Put \(n=k^6\) and take \(Q=k^3\), \(h_*=TH\),
\(h_\ell=TX^{995}\) as in \namedref{Section}{sec:r5scale}. Since
\(A_m(s)>300\log s\) and \(k^{10}>10000\log k\), we have
\(s^{300}\le k,\ k^{10000}\le X\). Thus \(2\le q\le T\le H^5\),
as \(1\le\gamma k^6\le H\), and \(\log H=1000\log X\le X\)
as \(X\ge10^{10}\). The sign construction, size and
congruence argument in that section applies with this \(Q\)
and \(n\). More explicitly the sign matrix has
\(n=Q^2\) rows, with at most \(m_{\rm var}\le Q\) signed terms
per row. Thus the two translation bounds follow from
\[
 \log Q+2H/k\le 3H/k,\qquad
 \log Q+X^5\le X^6
\]
using \(\log Q=3\log k\le k\), \(H\ge k^2\) and \(X\ge k\).
Each signed sum preserves the congruence modulo \(\ell^s\).

\smallskip
\noindent\emph{Decoding.}
Define
\[
       a=s^{-5},\qquad b_*=200000\chi s^eL^2,\qquad
       \beta=b_*^{-1},\qquad \Lambda=b_*s^f .
\]
Here \(a\) is the aperture, and \(\beta\) bounds the fraction
of exceptional channels. The scalar \(\beta\) is independent of the
arithmetic quotas \(\beta_{i,j}\) used below. The degree condition follows from
\((s+3)/(11000s)\le1/10000\). Let \(d_{\rm bad}\) denote
the cost per exceptional channel in the table. As \(d_{\rm bad}=\chi s^{e-2}\), we obtain
\[
      a+d_{\rm bad}\beta
       =s^{-5}+\frac1{200000s^2L^2}
       \le\frac1{176000s^2L^2}=\rho\gamma .
\]
Indeed \(L^2/s^3\le11^2/2048^3<1/176000-1/200000\)
by monotonicity. Set \(q_0=q\) and \(\Pi=p^{s-1}\).
The two inequalities of \eqref{eq:r6jetbudget} follow explicitly,
\[
 C_*T\Pi=C_*\gamma nq\Pi\le nq\Pi/10000,\qquad
 (a q+\beta s q_0)n\Pi\le(a+\beta d_{\rm bad})nq\Pi\le\rho T\Pi .
\]
A strong packet satisfies
\(\log v_0-\log b_0\le s^3\log(8s^7)\le8s^3\log s\).
With \(v=n\log v_0,\ b=n\log b_0\) this yields
\(v-b\le8ns^3\log s\le ns^5\). Its polynomial size bound in
\(p\) uses only the original growth estimate for the strong
packet, at fixed \(s,q\).

\smallskip
\noindent\emph{Transport.}
Set
\[
 \begin{aligned}
 B&=10^{30}\Lambda^5 s^3\log s, &g&=10^7\Lambda,&
 t&=10^{-11}/\Lambda^2,\\
 \lambda&=1/(4096s^f),&\kappa&=4000b_*,&
 \Delta&=nt^2 B=10^8n\Lambda s^3\log s .
 \end{aligned}
\]
In the transport notation \(A_0,A_1\) are real levels and \(B\)
is the input logarithmic size budget. The digit polynomials and
base of \namedref{Section}{sec:r4gain} are absent from this calculation.
Set \(w_{\rm tr}=s^{f-3}\) and use the row \(w=w_{\rm tr}\)
of \namedref{Theorem}{thm:r6transport}. Start at
\(A_0=B/(8s^3)\) and choose \(A_1\) to be the first level on
the grid of ratio \(1+1/(8s)\) at or above
\(2.1\cdot10^6 b_* s^{f-3}B\). Then
\[
 \begin{aligned}
  A_0&=512s^{f-3}\lambda B,\qquad 4s^3 A_0=B/2,\\
 512s^{f-3}\kappa B&\le A_1\le2.2\cdot10^6 b_* s^{f-3}B,\\
 4s^3 A_1+\kappa B+10
 &\le 8.8\cdot10^6\Lambda B+4000 b_*B+10\le gB .
 \end{aligned}
\]
Indeed the first grid crossing overshoots the threshold by a
factor at most \(1+1/(8s)<2.2/2.1\), and
\(512\cdot4000=2048000<2.1\cdot10^6\).
For the last inequality divide by \(\Lambda B\) and use
\(b_*/\Lambda=s^{-f}\). In particular
\[
  2A_1\le5\cdot10^6 b_*s^{f-3}B
       =5\cdot10^{36}\Lambda^6\log s
       =A_m(s)\le\log k .
\]
In the last equality we used
\(\Lambda^6=200000^6\chi^6s^{6(e+f)}L^{12}\) and
\(5\cdot10^{36}\cdot200000^6=32\cdot10^{67}\).
Since \(800000 L^2\le s^3\) at \(2048\) and \(L/s\)
decreases, we have \(b_*\le s^7,\ s^6\le\Lambda\le s^{11}\),
\(B\le s^{69}\), \(A_0\ge s^4\), \(A_1\le s^{81}\).
For detail \(10^{30}\le s^{10}\), \(\log s\le s\),
and \(2.2\cdot10^6\le s^2\) give
\(B\le s^{10+55+3+1}\) and \(A_1\le s^{2+7+1+69}\).
The lower bound follows from \(A_0=10^{30}\Lambda^5\log s/8\).
Also \(\log X\ge k^{10}\ge s^{300}\),
\(\zeta\gamma=1/(11000s^2)\ge\max\{s^{-20},960/\sqrt k\}\),
\(0<\lambda\le\kappa\), \(\kappa B\ge1\).
The aperture lies in \([s^{-7},1/4]\).
This verifies \namedref{Theorem}{thm:r6transport} with the required
uniform fibers, congruences and the two leakage estimates.
For all three rows take the decoder just verified and apply
\namedref{Lemma}{lem:r6split} to the two transport matrices. Their
logarithmic row costs add to at most
\(2\zeta h_i/(8n)=\zeta h_i/(4n)\). Their product has nonzero
determinant and preserves the label congruences since the first
matrix is common. The two error ranks and the decoded identities
persist under restriction to any ordered list with repetitions.
In the first row the larger radius also pays the older cost
\(4s^2\) in \texttt{Packet.Robust} of \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Decoder/Spec.lean#L28}{\nolinkurl{Decoder/Spec.lean}}, lines 28--40
of \cite{OAICode}. In this row, alternatively, apply
\texttt{Decoder.Spec} there, lines 42--47, since
\(q\ge H^3\ge s^3\) and \(0<a\le1/4\). Its polarization
degree parameter is \(nq\Pi/10000\), which dominates \(C_*T\Pi\).

\smallskip
\noindent\emph{Pricing the tail.}
Keep the notation \(P,w,w_3,R,x_D\) of the price calculation
in \namedref{Section}{sec:r5scale}, with \(w\) now the width.
Again \(R=2+g\), \(w\le R+t^2,\ w_3\ge R+t^2/10\).
Set \(m_*=\lceil\exp(100nB)\rceil\) and
\(N_*=\lceil\exp(1000nB)\rceil\). The interval
\([P-3\Delta,P]\) for prefixes and spikes still follows from
the stack comparison. Indeed \(x_-\le nB,\ x_+\le ngB\).
For the sites \(A,L,M,Z\) of the price calculation (where the
site \(L\) is distinct from the scalar \(\log s+2.70\)),
\[
 \begin{aligned}
  (|AL|-1)x_-&=\frac{t^2x_-}{\sqrt{1+t^2}+1}\le\Delta/2,\\
  (|MZ|-g)x_+&=\frac{t^2x_+}{\sqrt{g^2+t^2}+g}\le\Delta/2,\\
  |MZ|(\log N_r-\log N_c)&\le(g+1)n\le\Delta/2 .
 \end{aligned}
\]
The last step uses \(t<1\), \(g=10^7\Lambda\) and
\(\Delta=10^8n\Lambda s^3\log s\). The stack bound doubles
the sum of these three terms.

Set \(r=\beta n/2\), \(U=1001nB\).
Then \(2r=\beta n\), and
\[
 U-r\kappa B=-999nB\le-r\lambda B,\qquad
 r\lambda B=\frac{nB}{8192\Lambda}.
\]
Here \(\log N_*\le1000nB+\log2\le U\) and \(r\kappa B=2000nB\),
so \(N_*e^{-r\kappa B}\le e^{-r\lambda B}\), as required
for the horizontal cut. By the horizontal and vertical comparisons the excess of the
tail cost over \(x_D+Rb\) is at most
\[
       2n-r\lambda B+t(U+nB+ngB)+\log2+g(v-b).
\]
In units of \(nB/\Lambda\), the term containing \(t\) becomes
\[
 t\Lambda(1002+g)=1002\cdot10^{-11}/\Lambda+10^{-4}.
\]
Using \(v-b\le ns^5\) and \(2n+\log2\le3n\), the normalized
excess is therefore at most
\[
 -\frac1{8192}+10^{-4}+
 \frac{1002\cdot10^{-11}}{\Lambda}
       +\frac{(3+10^7\Lambda s^5)\Lambda}{B}
              \le -\frac1{60000}.
\]
The two positive terms after \(10^{-4}\) are each below
\(10^{-6}\) by \(\Lambda\ge s^6\) and the formula for \(B\).
Restoring the three connections adds \(P-x_D\), so the error
bound is \(P+Rb-J_*\), with \(J_*=nB/(60000\Lambda)\).
In particular \(101\Delta/J_*=101\cdot60000\,t^2\Lambda<1\).

\smallskip
\noindent\emph{Heights and increments.}
We have \(w+1\le10^7\Lambda+4\le s^{14}\),
\(1+300s(w+1)\le2\Delta\) and \(2w\log2\le2\Delta\).
The packet term satisfies
\[
 R(v-b)\le(10^7\Lambda+2)\,8ns^3\log s\le\Delta .
\]
Further, \(\log m_*\le101k^6B\le k^{10}\le\log X\),
and the intercept
\(I=nB+\log N_*+\log s+ngB\) satisfies
\(I+2n\le 2ns^{85}\le X\).
Consequently
\[
  Y=s\big(16+8(\log m_*+m_*(I+2n))\big)\le X^4,
  \qquad 1+64m_*s\le X^5 .
\]
Indeed \(g+1\le s^{14}\) and \(\log N_*\le1001nB\)
give \(I+2n\le n(1002+g)B+\log s+2n\le2ns^{85}\).
Since \(X\ge k^{10000}\), \(n=k^6\) and \(s\le k\),
both \(I+2n\) and \(m_*\) are at most \(X\). Hence
\(Y\le X(16+8(X+X^2))\le X^4\) and
\(1+64m_*s\le1+64X^2\le X^5\).
As \(\log N_r,\log N_c\le X^5\),
\(\log D_{\rm tr}\le H^3,\ T\ge H^3\), we have
\[
 Y(1+\log N_r+\log N_c+\log D_{\rm tr})
 \le4X^4H^3\le TX^{995},\qquad
 (1+64m_*s)TX^{995}\le TH.
\]
Thus both the height and separation tests hold at the new
parameters. The prime count of \namedref{Section}{sec:r5scale}
again applies since
\((1+600(w+1)m_*)10TH\le(1+600s^{14}X)10H^6<H^{90}\).

These inequalities give all numerical hypotheses of
\namedref{Lemma}{lem:r6-prices}. In particular
\((w_3-R)\log m_*\ge10\Delta\), whereas
\((w-R)\log m_*\le101\Delta\le J_*\). Appending one replacement
to a maximizing prefix thus increases its price by more than
\(1/(2m_*)\) at each step. But
\(N_*-1>6m_*\Delta\) by \(\Delta\le nB\) and the two
ceilings. Indeed \(m_*\le2e^{100nB}\) and
\(N_*-1\ge e^{1000nB}/2\), while \(e^{900nB}>24nB\).
If \(P_j\) denotes the maximum price over the finite family
of length-\(j\) replacement prefixes, we obtain
\[
  3\Delta\ge P_{N_*}-P_1
    =\sum_{j=1}^{N_*-1}(P_{j+1}-P_j)
    >\frac{N_*-1}{2m_*}>3\Delta .
\] This proves the obstruction.
\end{proof}

\subsection{A quota transfer down to length 2048}
\begin{theorem}\label{thm:r6quota}
Use the inputs of \namedref{Theorem}{thm:r6obstruction} for the chosen
row. Let \(s\ge2048\) and put
\(k=2^{\lceil A_m(s)/\log 2\rceil}\).
Use the grouping, fractions and gain of
\namedref{Theorem}{thm:quota}. Suppose
\(\mathcal G/H\ge1/s+10\rho\).
Assume its prescribed-point condition for \(T\ge k^2\)
with inclusive radius \(\rho D\), where \(D=Tp^{s-1}\).
Then
\[
       H<\exp(1000k^{10}),\qquad a_2<T_3(15A_m(s)).
\]
It suffices to impose the local condition for
\(H\ge\exp(1000k^{10})\).
\end{theorem}
\begin{proof}
Assume \(H\ge\exp(1000k^{10})\) and set
\[
  X=H^{1/1000},\qquad h=\lceil H^3\rceil,\qquad
  q=11000s h,\qquad T=k^6h .
\]
Then \(T=\gamma k^6q\), \(H^3\le q\le H^4\),
\(q\le T\le H^5\), \(k^2\le T\), \(X\ge\exp(k^{10})\).
Indeed \(H\ge k^6\ge22000s\) and \(H^3\le h\le2H^3\).
Also \(k\ge s^{300}\), \(X\ge k^{10000}\), and
\(s^{-3}\le \rho<1/2\) since \(s\ge4L\).

Use \(J=\lfloor\rho T\rfloor\) throughout
Sections~\ref{sec:r4gain} and~\ref{sec:r4transfer}, with
\(q_{i,j}=\lfloor jT\beta_{i,j}\rfloor\),
\(q'_{i,j}=(q_{i,j}-2J)_+\) as in \namedref{Remark}{rem:r4profiles}.
We justify the smaller lower endpoint for \(s\), and the
changed ratios, directly.
\begin{enumerate}
\item The digit bounds use only \(\sum_{j\le s^2}j\le s^4\),
\(s^4\le k\), \(7s^2\le k\), \(k\ge10\) and \(H\ge k^3\).
The dimension estimate uses \(T\le s^3(J+1)\), which holds
since \(\rho\ge s^{-3}\). All upper bounds on row degrees use
\(0\le q'_{i,j}\le jT\) and \(K_i\le\mu_i\le K\). The
coefficient and size estimates therefore apply. In
\namedref{Lemma}{lem:r4replace} we still have \(X\ge10^{10}\),
\(k^{10000}\le X\), \(s\le k\), \(T\le H^5\). The
replacement labels and all congruences follow.

\item The extraction in \namedref{Proposition}{prop:r4cert} works up
to \(\rho D\) by the prescribed-point inequalities.
The displacement calculation discards every term of degree
greater than \(2J\) in the displacement since
\(\rho D<(J+1)\Pi\), with \(\Pi=p^{s-1}\).
The residual estimate is unchanged and the mixed polynomial
has Witt weight at most
\((s-1)D+(m_{\rm var}+2J)\Pi\le(s+2)D\)
because \(m_{\rm var}\le k^2\le T\) and \(J\le T\).
The inverse for the normalization costs at most \(\rho D\).
The certificate has weight at most \((s+3)D\) and
radius \(\rho D\). The argument at each label applies for all
sufficiently large primes since the family is fixed and finite.

\item By the proof of \namedref{Theorem}{thm:quota}, the relative
error from the quota floor and the three subtractions of \(J\)
is at most \((1/T+3\rho)W_*/H\le3/T+9\rho\).
The degree and coefficient error is at most
\((s^4+2)/k+6/k^2\). Since \(k\ge s^{300}\) and
\(T\ge k^2\), the combined error is at most
\(9\rho+s^{-3}\le10\rho\).
This leaves \(1/s\) as the relative saving. The divisors are
pairwise coprime since they divide the respective \(a_i^T\).
\end{enumerate}
\namedref{Theorem}{thm:r6obstruction} yields the contradiction.
Thus \(H<\exp(1000k^{10})\), and
\(\log_2\log_2 a_2<2000k^{10}+1<2^{15A_m(s)}\) since
\(10\log_2 k\le(10/\log 2)A_m(s)+10\),
\(10/\log 2<14.43\) and \(A_m(s)>100\).
\end{proof}

\subsection{Unrestricted application}

\begin{lemma}\label{lem:r6floor}
Row I of \namedref{Theorem}{thm:overlap} holds for all \(s\ge10^5\).
\end{lemma}
\begin{proof}
Use the notation of \namedref{Section}{sec:overlap} locally in this
proof. In particular \(W\) is its integral upper bound and \(C_*\)
its overlap correction. Neither denotes arithmetic data here. The rounding error
\(2(\log s+2.70)/s^5\) is less than \(d=10^{-14}\),
and its product with \(s\) is less than \(10^{-6}\).
Both bounds hold at \(10^5\) and decrease thereafter. Thus
\eqref{win:cdf}--\eqref{win:upper} and the factor \(1+1/s\)
still hold. On \(a\le v\le\beta\) bound \(f(v)\) by one,
and on \(v\ge\beta\) use \(f(v)\le\exp(-e^{v-\beta})\).
Substitution \(u=e^{v-\beta}\) gives
\[
 \int_a^\infty f(v)\,dv\le\beta-a+
            \int_1^\infty e^{-u}\frac{du}{u}
        \le2.70-1.064+e^{-1}<2.01 .
\]
Consequently \(J_D\ge J-6.03/s-4d\), using the same factor
\(1+3/s\) on the tail. The row I certificate gives \(W<0.195\) and, before
subtraction of the finite-length error,
\[
 J-3W+C_*\ge10^{-9}(580556650-3\cdot194805958+3962166)
          =0.000100942.
\] Since \(1/B\le d\), the total error is at most
\[
        (6.03+3\cdot0.195)/s+24d<0.000067 .
\]
This is smaller than the certified margin, proving the row.
\end{proof}

\begin{theorem}[Ordinary radical with variable ratios]\label{thm:r6four}
Let \(0<\delta<1\) and \(W\le(1-\delta)H\). Put
\[
 s=\left\lceil\max\{10^5,\exp(2.5362/\delta-1.26)\}\right\rceil .
\]
Use the generic span input of \namedref{Lemma}{lem:generic-span}
and the inputs of \namedref{Theorem}{thm:r6obstruction} for
the chosen row. Then \(a_2<T_3(15A_m(s))\) without any
condition on the prime multiplicities.
\end{theorem}

\begin{proof}
Take the grouping at \(s^2\) of \namedref{Theorem}{thm:global5},
so \(W_*\le W+3H/s^2\). Let \(k\) be as in
\namedref{Theorem}{thm:r6quota} and assume \(H\ge\exp(1000k^{10})\).
Set
\[
 r_0=1.2681,\quad d_0=\frac12-\frac{r_0}{2L},\quad
 \xi=\frac{1}{s^2}+s\rho,\quad
 \theta=d_0,\quad
 \beta_{i,j}=\big((1-1/j)d_0-\xi\big)_+ .
\]
For each \(T\ge k^2\) and sufficiently large prime \(p>s^2\)
put \(\Pi=p^{s-1}\), \(D=T\Pi\).
Apply row I of \namedref{Theorem}{thm:overlap}, extended by \namedref{Lemma}{lem:r6floor}, at \((T-2)\Pi\),
then \namedref{Theorem}{thm:one-target} at the prescribed ordinary
pair. The first order fraction in chart zero is at least
\(1/2-1.064/(2L)-6/T\ge d_0\), as \(T\ge s^6+2\).
By \namedref{Lemma}{lem:active-loss}, coefficients through increment
weight \(\rho D\), including the endpoint, have orders divided
by \(jD\) at least
\[
 (1-1/j)d_0-\frac{6s}T-\frac{j+s-1}{j}\rho
                 \ge(1-1/j)d_0-\xi
                 \qquad(1\le j\le s^2).
\]
Nonnegativity permits the positive part. Prime-field descent
holds by the evaluation-functional argument in
\namedref{Theorem}{thm:global5}.

Repeating the calculation of \namedref{Theorem}{thm:global5}
with this \(\xi\), first write
\[
 \begin{aligned}
 \mathcal G
 &\ge d_0(u_0+u_1+H-W_*)-\xi(u_0+u_1+H)-H+d_0(H-u_0)\\
 &=d_0(u_1+2H-W_*)-H-\xi(u_0+u_1+H).
 \end{aligned}
\]
Substituting \(u_1\ge H-\log2\), \(W_*\le(1-\delta+3/s^2)H\)
and \(u_0+u_1+H\le3H\) gives
\[
  \frac{\mathcal G}{H}\ge
  d_0(2+\delta)-1-\frac{3d_0}{s^2}-3\xi-\frac{d_0\log2}H .
\]
Since \(L-r_0\ge2r_0/\delta+0.1719\), we have
\(\delta>2r_0/L\). As \(0.1719r_0=0.21798639\),
\[
 d_0(2+\delta)-1\ge\frac{0.1719\delta}{2L}>
                   \frac{0.21798}{L^2}.
\]
Thus
\[
 \frac{\mathcal G}{H}\ge
 \frac{0.21798-3/16}{L^2}
  -\frac{4.5}{s^2}-\frac1{2H}
     >\frac1s+10\rho .
\]
For the last inequality \(s/L^2\) increases for \(L>2\)
and exceeds \(490\) at \(s=10^5\), while
\(4.5/s^2+1/(2H)+10\rho<2/s\).
\namedref{Theorem}{thm:r6quota} proves the assertion.
\end{proof}

\begin{proposition}\label{prop:r6compare}
At every \(0<\delta<1\) the numerical cutoff in the \(m=36\)
row is strictly smaller than the cutoff given by row J of
\cite[Theorem~1.2 and eq.~(1.3), p.~3]{Yao} with its minimum admissible integer length.
In the argument of \(T_4\) the leading coefficients of
\(1/\delta\) for \(m=36,42,48\) are
\(m\cdot2.5362/\log2\), each with the additional term
\(13\log_2(1/\delta)+O(1)\). The comparison of cutoff functions
uses no claim of optimality over all effective estimates.
\end{proposition}
\begin{proof}
Write \(S=\lceil\max\{2048,\exp(3.116/\delta-2)\}\rceil\).
As in \namedref{Proposition}{prop:compare5}, it suffices to show
\(15A_{36}(s)<20S^{90}\).
Since \(32\cdot10^{67}<s^{14}\),
\(L^{12}\le s^3\) and \(\log s\le s\), we have
\(A_{36}(s)\le s^{54}\). Indeed \(L\le s^{1/4}\)
at \(10^5\) and \(L/s^{1/4}\) decreases. If \(s=10^5\)
then \(54\log s<622<90\log2048\). Otherwise
\(1/\delta>(\log(10^5)+1.26)/2.5362>5\)
and \(\log s\le 2.5362/\delta-1.26+\log2<2.5362/\delta\).
It follows that
\[
        54\log s<54\cdot 2.5362/\delta
                  <90(3.116/\delta-2)\le90\log S .
\]
Taking binary logarithms of \(15A_m(s)\) gives the asserted
asymptotic expressions. More explicitly,
\[
 \log_2(15A_m(s))=\log_2(48\cdot10^{68}\chi^6)
           +m\log_2 s+12\log_2 L+\log_2\log s.
\]
Now \(\log s=2.5362/\delta-1.26+o(1)\) and both \(L\)
and \(\log s\) are asymptotic to \(2.5362/\delta\).
\end{proof}

At \(\delta=1/42\) one has
\(105.2604\le\log s\le105.2604+10^{-40}\).
For \(m=36,42,48\), respectively, the values of
\(\log_2(15A_m(s))\) lie in
\((5786.15,5786.16)\), \((6697.30,6697.32)\) and
\((7620.45,7620.47)\). The program \texttt{ratios.py}
checks these inequalities by the rational logarithm enclosures
of \namedref{Proposition}{prop:finite5}.
In particular \(m=36\) gives \(T_4(5787)\), compared with the
rounded \(T_4(16745)\) of row J. The asymptotic decrease of
about \(67.44\%\) concerns the leading coefficient in this
fourth argument, under the indicated dependencies of the theorem.

\section{Energy of the form at a prescribed point}
\label{sec:r6energy}

A positive weighted count need not be spent at the largest
available energy. We give a tail estimate and keep the smaller
energy through the specialization. This supplies a second use
of the exponential weighting of \cite[Prop.~3.1, pp.~6--9]{Yao}, this
time to reduce the weight of a certificate.

\begin{lemma}\label{lem:r6energy}
Take row I of \namedref{Lemma}{lem:r6floor} for \(s\ge10^5\), or
row III or IV of \namedref{Theorem}{thm:reflected6} with its stated
hypotheses. Set \(L=\log s+\beta\) for the selected row.
At weight \(D_-\ge s^6p^{s-1}\) the form meeting all the
orders in that row can be chosen with energy at most
\(1.019sD_-/L\).

In particular, put \(\Pi=p^{s-1}\), \(D_-= (T-2)\Pi\) and
\(D=T\Pi\), with \(T\ge s^6+2\) integral. Under the hypotheses
of \namedref{Theorem}{thm:one-target}, with the orders supplied by
the selected row at \(D_-\) and with order zero allowed at
power one, its conclusion holds with the additional bound
\[
                  \deg_{\rm en} f\le 1.02sD/L.
\]
The same restriction on \(f\) is available after descent for
the standard charts and ordinary rational pairs.
\end{lemma}
\begin{proof}
\emph{The weighted tail.}
At weight \(D_-\) the parameters of \namedref{Section}{sec:overlap} are
\[
  B=D_-/(2L),\qquad C=\prod_{j=1}^{s-1}(1-e^{-jp^j/B})^{-1}.
\]
Let \(\mathcal W\) be the subspace satisfying all the
orders in the row, with the filtration induced by energy on the
ambient space \(V\) of forms of weight \(D_-\) in two vectors.
The signed dimension bounds in the proofs of
\namedref{Lemma}{lem:r6floor} and \namedref{Theorem}{thm:reflected6} give
\[
                        [\mathcal W]>10^{-5}BC^2.
\]
Indeed, the bounds hold at each cumulative cutoff before summing
with the weights \((1-e^{-1/B})e^{-l/B}\). In row I the remaining
normalized margin exceeds \(0.0001009-0.000067>10^{-5}\).
For rows III and IV, using the displayed integer bounds in
the proof of \namedref{Theorem}{thm:reflected6}, the remaining margins
in units of \(10^{-9}\) are at least
\[
 \begin{aligned}
 579356052-3\cdot194507554+3961059+216387-10&=10826,\\
 365330579-3\cdot123449629+4976002+55125-10&=12809 .
 \end{aligned}
\]
Both exceed \(10000\) in those units.

For \(0<\tau<1\), let \([M]_\tau\) denote the same sum of
dimension increments as \([M]\) but with factor
\(e^{-(1-\tau)l/B}\) at energy \(l\).
Every increment for \(\mathcal W\) is bounded by the corresponding
increment for \(V\), because the inclusion induces an injection
on each successive quotient. Explicitly \(\mathcal W_l=\mathcal W\cap V_l\)
and the kernel of \(\mathcal W_l\to V_l/V_{l-1}\) is \(\mathcal W_{l-1}\).
For \(l>E\ge0\), \(e^{-l/B}=e^{-\tau l/B}e^{-(1-\tau)l/B}
\le e^{-\tau E/B}e^{-(1-\tau)l/B}\). Thus
\[
 \sum_{l>E}e^{-l/B}(\dim \mathcal W_l-\dim \mathcal W_{l-1})
          \le e^{-\tau E/B}[V]_\tau .
\]
For each first weight \(k\) the two base exponents are
determined by the positive slots. Dropping the nonnegativity
tests for those base exponents permits all nonnegative exponents
in slots \(j\ge1\). Each such slot, independently in each vector,
contributes the geometric sum
\(\sum_{h\ge0}e^{-(1-\tau)hjp^j/B}\).
There are \(D_-+1\) choices \(0\le k\le D_-\), giving
\[
 [V]_\tau\le (D_-+1)
  \prod_{j=1}^{s-1}\big(1-e^{-(1-\tau)jp^j/B}\big)^{-2}
          \le (D_-+1) C^2(1-\tau)^{-2(s-1)}.
\]
The last step uses
\(1-e^{-(1-\tau)x}\ge(1-\tau)(1-e^{-x})\), by concavity
of \(1-e^{-x}\) for \(x\ge0\).
Set \(E=1.019sD_-/L=2.038sB\), \(\tau=0.015\).
Using \(2\sum_{h\ge2}\tau^h/h\le\sum_{h\ge2}\tau^h
=\tau^2/(1-\tau)\) in the logarithmic series gives
\[
 2.038\tau+2\log(1-\tau)
 \ge 0.038\tau-\tau^2/(1-\tau)>0.00034 .
\]
As \(B\ge1\), the tail divided by \(BC^2\) is therefore at most
\[
 \frac{D_-+1}{B}\exp\big(-2.038\tau s-2(s-1)\log(1-\tau)\big)
       \le(2L+1)e^{-0.00034s}<10^{-10}.
\]
The upper bound has logarithmic derivative
\(2/(s(2L+1))-0.00034<0\), and at \(10^5\) is at most \(30e^{-34}\).
Subtracting this tail from \([\mathcal W]\) leaves positive weighted
dimension through \(E\), so \(\mathcal W_{\lfloor E\rfloor}\ne0\).

\smallskip
\noindent\emph{Specialization with the smaller budget.}
Put \(\eta=1.02s/L\). Use such a nonzero \(F\) in the proof of
\namedref{Theorem}{thm:one-target}. For every \(d\), additionally
restrict \(\mathcal V(d,\cdot)\) there to energy at most
\(\eta d\). We check the three steps of that proof.
\begin{enumerate}
\item In a generator
\(y^{|\alpha|_p}Z_{ij}^{p^{s-1-j}}\partial^{[\alpha]}F\),
the derivative has energy at most \(E\) by the Witt addition
estimate of \cite[Lemma~2.2, p.~11]{OpenAI} and coefficient extraction
in the increment. The first factor has energy zero, and the
middle factor has energy \(j\Pi\). Hence the generator has energy at most
\[
 E+(s-1)\Pi\le\eta(T-1)\Pi,
\]
since the difference between the right and left sides, divided
by \(\Pi\), is
\[
 \frac{s}{L}\big(0.001(T-2)+1.02\big)-(s-1)>0
\]
by \(T-2\ge s^6\) and \(0.001s^6\ge L\). In particular every product used
in the generic span argument has energy at most
\(\eta l(T-1)\Pi\le\eta ND\), where \(l\) is the number of
factors and \(N\) the Frobenius power there. All base
multipliers have energy zero. Thus the nonzero intersection
with the base ring still holds for the restricted space.
\item Multiplying a nonzero polynomial by either \(x-ay\)
or \(y\) leaves its energy unchanged. Indeed its top energy
part is multiplied by that nonzero base form in a polynomial
domain. Thus the division implication in Step~2 still holds.
\item In the decomposition \(h=\sum_I Z^I h_I^p\) the supports
indexed by \(I\) are disjoint. If \(h\) has energy at most
\(\eta pd\), every term of any \(h_I\) has energy at most
\(\eta d\) since \(Z^I\) has nonnegative energy. The use of
derivatives to check the orders does not change this bound
on the selected \(h_I\).
\end{enumerate}
After all divisions the resulting polynomial therefore has
energy at most \(\eta D\). For descent, the additional
restriction simply sets the coefficients of the monomials
of greater energy to zero. These linear equations are defined
over the prime field, so the evaluation argument of
\namedref{Theorem}{thm:global5} applies without change.
\end{proof}

\subsection{Three colours and a smaller mask space}
\label{sec:r6periodic}
\begin{theorem}\label{thm:r6periodic}
For the normal-form orbit of \namedref{Section}{sec:r6decoder},
choose the frame \(F\) constructed there. For \(w=1\)
in \namedref{Theorem}{thm:r6transport} one can replace
\(4s^3A_0\le B\) and \(4s^3A_1+\kappa B+10\le gB\) by
\[
       4s^2A_0\le B,\qquad 4s^2A_1+\kappa B+10\le gB.
\]
All other assumptions and conclusions remain unchanged.
\end{theorem}

\begin{proof}
\emph{Lines on several roots.}
The paths below use the same revision and base directory of
OpenAI \cite[Sections~6 and~7]{OpenAI} as \namedref{Section}{sec:r5scale}.
Use the indexing \(1,\ldots,s+1\) of
\namedref{Theorem}{thm:r6transport}. Let \(I_0\subseteq\{1,\ldots,s\}\)
have no two consecutive integers. For any scalar \(z\) put
\[
 V(z)=\prod_{i\in I_0}u_i(z)=1+z\sum_{i\in I_0}e_{i,i+1}.
\]
The matrix units have zero pairwise products, so \(V\) is additive
over any commutative ring. We extend the line argument of
OpenAI (\texttt{line} in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Decoder/OrbitProof.lean#L175}{\nolinkurl{Decoder/OrbitProof.lean}}, line 175,
\texttt{gen\_interpolates} and \texttt{packetSpan\_interpolate}
in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Decoder/PacketLine.lean#L80}{\nolinkurl{Decoder/PacketLine.lean}}, lines 80 and 121) to these directions.

Work over a polynomial ring over \(\mathbb F_p\), and take
unitriangular matrices over its ring of length \(s\) Witt
vectors. In this paragraph \(N\) is the normal form of
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Decoder/OrbitNormal.lean}{\nolinkurl{Decoder/OrbitNormal.lean}}. It is the low factor in the
unique factorization into a matrix supported in slots
\(\nu<d\) on the \(d\)-th superdiagonal and a right factor
supported in slots \(\nu\ge d\) there. We use
\texttt{factor}, \texttt{N\_unique}, \texttt{N\_mul\_right}
and \texttt{N\_mul\_N} of that file. For matrices \(G_1,G_2\) this gives
\(N(G_1 G_2)=N(G_1)\) when entries of \(G_2\) at distance \(d\)
vanish in slots below \(d\), and \(N(G_1 N(G_2))=N(G_1 G_2)\)
in general.
Let \(\mathcal D(\mathbf X)\) be the low matrix with the
decoder variables \(\mathbf X\) in those slots and zero in
the remaining slots. Abbreviate it to \(\mathcal D\). For a
starting mask \(g_0\in G\) the orbit coordinates \(o_{g_0}\)
are the low slots of \(N(g_0\mathcal D)\), using the integer map
into the Witt ring. By \texttt{HasDegree.mul} and
\texttt{HasDegree.normal} of \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Decoder/OrbitWeights.lean}{\nolinkurl{Decoder/OrbitWeights.lean}},
products and normalization preserve upper bounds \(dp^\nu\)
on Carnot degrees in slot \(\nu\) at distance \(d\).
By \texttt{IsSmall.mul} and \texttt{IsSmall.normal} there,
they also preserve lower bounds \(p^\nu\) on the small weights
of all monomials in that slot when these bounds hold on the
factors. The lower bounds are stable under conjugation by an
arbitrary matrix by \texttt{IsSmall.conj}, since weights are
nonnegative.

Let \(P(U,\mathbf X)\) consist of the low slots of
\(N(g_0V([U])\mathcal D)\), where brackets denote Teichm\"uller
lift and \(U\) has weight one. The nonzero off-diagonal slots
of \(V([U])\) are in distance one and slot zero. Hence the upper
bounds apply to the path, and \(P(0,\mathbf X)=o_{g_0}(\mathbf X)\).
At \(U=x+W\), \(x\in\mathbb Z\), put
\[
 h=V([x+W]-x-[W]),\qquad
 \mathcal D'=V([W])h\mathcal D h^{-1}.
\]
The argument of \(V\) in \(h\) has zero base slot. Thus \(h\)
is a permissible right factor. Additivity of \(V\) gives
\[
 \begin{aligned}
 g_0 V([x+W])\mathcal D
    &=g_0 V(x)V([W])h\mathcal D=g_0V(x)\mathcal D'h,\\
 N(g_0 V([x+W])\mathcal D)
    &=N(g_0V(x)\mathcal D')=N(g_0V(x)N(\mathcal D')).
 \end{aligned}
\]
Write \(\mathbf Y\) for the low slots of \(N(\mathcal D')\).
With \(W\) assigned weight one, the conjugation, product and
normalization bounds show that each \(Y_{\alpha,\nu}\)
contains only monomials of small weight at least \(p^\nu\).
Since \(\mathcal D(\mathbf Y)=N(\mathcal D')\), naturality
under coefficient substitution gives
\[
         P(x+W,\mathbf X)=o_{g_0 V(x)}(\mathbf Y).
\]
These last two identifications use \texttt{cell\_coords\_N}
and \texttt{map\_N} of \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Decoder/OrbitNormal.lean}{\nolinkurl{Decoder/OrbitNormal.lean}}.

Put \(\Pi=p^{s-1}\). For a multi-index \(\eta\) of small
weight \(\operatorname{wt}(\eta)\le aq\Pi\), define a vector
polynomial indexed by ambient monomials \(v\in\mathcal V\) by
\[
        f_v(U)=[\mathbf X^\eta]P(U,\mathbf X)^v.
\]
Its degree is at most \(4s^2q\Pi\) by the upper bounds, and
\(f(0)\) is column \(\eta\) of \(M_{g_0}\). For a nonnegative
integer \(D\), expanding in \(\mathbf Y\) gives
\[
 [W^D] f_v(x+W)=
  \sum_{\mu\in\mathcal V} M_{g_0V(x)}(v,\mu)
                     [\mathbf X^\eta W^D]\mathbf Y^\mu.
\]
The last coefficient vanishes if
\(\operatorname{wt}(\mu)>\operatorname{wt}(\eta)+D\), by
the lower bounds on \(\mathbf Y\). Hence the coefficient
vector is a linear combination of the translated columns
with small weight at most \(aq\Pi+D\).

We give the degree reduction explicitly. Define the vector
polynomial \(\widehat f(U)=\sum_{j\ge0}([U^{j\Pi}]f)U^j\).
Its degree is at most \(4s^2q\) and \(\widehat f(0)=f(0)\).
In the unique decomposition
\[
 U^{\Pi-1}f(U)=\sum_{\nu=0}^{\Pi-1} U^\nu f_\nu^*(U^\Pi)
\]
by residue classes of exponents, \(f_{\Pi-1}^*=\widehat f\).
After \(U=x+W\) one has \(U^\Pi=x+W^\Pi\) over \(\mathbb F_p\).
Only the term \(\nu=\Pi-1\), with the highest power of \(W\)
in \((x+W)^{\Pi-1}\), can contribute at an exponent congruent
to \(-1\) modulo \(\Pi\). Thus, for \(h'\ge0\),
\[
 [W^{h'}]\widehat f(x+W)=
 [W^{(h'+1)\Pi-1}](x+W)^{\Pi-1} f(x+W).
\]
For this reduction at zero, see \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Decoder/PacketCartier.lean}{\nolinkurl{Decoder/PacketCartier.lean}}.
The general coefficient assertion there is
\texttt{taylor\_coeff\_lower\_mem}. It uses the translation
formula \texttt{top\_taylor\_int} and the evaluation identity
\texttt{eval\_lower}. Every old coefficient
used here has \(D<(h'+1)\Pi\). When \(h'+1\le\sigma q\) this
implies \(aq\Pi+D\le(a+\sigma)q\Pi\).

Every frame column is a linear combination of the columns
\(f(0)\) above, by the explicit formula for \(F\) in
\namedref{Section}{sec:r6decoder}. Take the same linear combination
of the corresponding \(\widehat f\)'s. At any mask the enlarged
space is the span of the columns indexed by aperture \(a+\sigma\).
Its dimension is bounded by their count, which by
\texttt{Aperture.grow} in \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ABC/Decoder/Count.lean}{\nolinkurl{Decoder/Count.lean}} is at most
\((1+4s^3\sigma/a)b_0\) for the stated range of \(\sigma\).
This verifies the full line property used in transport for
every such simultaneous direction, with one enlarged space.

\smallskip
\noindent\emph{The auxiliary group.}
For \(i\in\mathbb Z/3\mathbb Z\) and \(1\le d\le s\) put
\(E_i(d)=\tau^d e_{i,i+d}\) in three by three matrices over
\(\mathbb Z[\tau]/(\tau^{s+1})\), reducing indices modulo three.
Use the group
\[
 \mathcal G_{3,s}=\left\{P=1+\sum_{d=1}^s\sum_i z_i(d)E_i(d)
                    \ \middle|\ \det P=1\right\}.
\]
Indeed \(E_i(d)E_j(e)\) vanishes unless \(j=i+d\), in which
case it equals \(E_i(d+e)\), interpreted as zero above
degree \(s\). Inverses use finite geometric series. Mapping
\(P\) to the matrix in \(G\) with entry \(z_{r-1\bmod3}(d)\)
in position \((r,r+d)\) is a homomorphism by the same rule.
Indeed the summand of the entry at \((r,r+d)\) coming from
a split at \(r+e\), \(0<e<d\), is
\(z_{r-1}(e)z'_{r+e-1}(d-e)\), exactly the summand for two
successive homogeneous terms in the auxiliary group. The
generators \(1+uE_i(1)\) project to the lines just proved,
with \(I_0=\{r\mid 1\le r\le s,\ r-1\equiv i\pmod3\}\).
Use the central elements
\[
 \widetilde Z(y)=
 \begin{cases}
 1+yE_0(s),&3\nmid s,\\
 1+y(E_0(s)-E_1(s)),&3\mid s.
 \end{cases}
\]
Their degree \(s\) coefficient is traceless and its product
with every positive-degree matrix vanishes. Hence these lifts
are central, have determinant one and obey the additive law.
Only the entry \((1,s+1)\) survives on projection of the
positive-degree term, so the image is \(Z(y)\).
Carry out all operations in \(\mathcal G_{3,s}\) and project only
to evaluate the packet.

All coordinates are independent except \(z_2(d)\) when
\(3\mid d\). Every determinant term has total degree divisible
by three by summing column minus row. At such a positive
degree the coefficient equals \(\sum_i z_i(d)\) plus a
polynomial \(H_d\) in lower degrees. Indeed a term using
a degree \(d\) entry must use two constant diagonal entries,
so each \(z_i(d)\) occurs once with coefficient one.
Thus set \(z_2(d)=-z_0(d)-z_1(d)-H_d\) at each such degree,
successively from low to high.
This integral recursion preserves congruences, so congruence
on independent coordinates implies full congruence.
If free coordinates satisfy \(|z_i(d)|\le e^{dC}\), all
coordinates are bounded by \(e^{dC}D_0^{d-1}\) with
\(D_0=12(s+1)^3\). Indeed the two free linear terms cost
\(2e^{dC}\), and at most \(6(s+1)^3\) nonlinear terms cost
at most \(e^{dC}D_0^{d-2}\) each by induction. Each is
a product of at least two positive-degree terms whose degrees
sum to \(d\), and \(2+6(s+1)^3\le D_0\).
As in the transport proof, take \(C\ge s^4\).
The box uses \([0,e^{dC})\) on free coordinates only and has
log size at most \(\sum_{d=1}^s3(dC+\log2)\le4s^2 C\).

\smallskip
\noindent\emph{Integral generation.}
Words equal to one below degree \(d\) can have degree \(d\)
term any of
\[
 E_i(d)\quad (3\nmid d),\qquad
 E_i(d)-E_{i+1}(d)\quad(3\mid d)
\]
multiplied by an arbitrary product of \(d\) integers. Length
is at most \(2^{d+1}\) in generators with shifts the factors
up to sign. At degree one use the generator. Commuting words
starting at degrees \(d-1\) and \(1\) gives their matrix bracket
at degree \(d\), since
\(aba^{-1}b^{-1}-1=(ab-ba)a^{-1}b^{-1}\).
For \(d\equiv2,0\pmod3\) bracket \(E_i(d-1)\) with
\(E_{i+d-1}(1)\). The reverse product vanishes in the first
case and gives \(E_{i-1}(d)\) in the second.
Relabel and reverse the sign to get the displayed difference.
For \(d>1\) congruent to one, bracket
\(E_i(d-1)-E_{i-1}(d-1)\) with \(E_i(1)\).
The reverse product vanishes because there are three colours.
In the latter case the forward product is \(E_i(d)\),
since only the diagonal entry at \(i\) contributes. Taking one
factor of the desired integer product in the second word and
the remaining \(d-1\) in the first realizes every coefficient.
The length recurrence \(l_d\le2l_{d-1}+2\), \(l_1=1\),
gives \(l_d+2\le3\cdot2^{d-1}\), hence \(l_d\le2^{d+1}\).

To generate a box element \(y\) of scale \(C'\), build a
word \(P\) from low to high degrees. At degree \(d\) correct
the difference \(y-P\) by right multiplication by the words
above. When \(3\mid d\) the difference has sum zero by
the determinant relation, so use \(E_i(d)-E_2(d)\),
\(i=0,1\), allowing a sign change. Write each integer coefficient
of absolute value less than \(b^d\) in base \(b\ge2\) as
\(\pm\sum_{h=0}^{d-1}c_h b^h\), \(0\le c_h<b\).
Each summand uses the signed digit, \(h\) copies of \(b\)
and \(d-h-1\) factors equal to one. Right multiplication by
the resulting words adds the intended coefficient at degree
\(d\) and leaves the lower degrees unchanged, because all
products with earlier positive-degree terms have degree \(>d\).
There are at most three corrections per degree and \(d\) terms
per correction. Hence the total length is at most
\[
 N'=\sum_{d=1}^s3d2^{d+1}
     \le 6s(2^{s+1}-2)\le e^{2s}.
\]
If earlier letters have size at most \(e^R\) with
\(R\ge C'+\log D_0\), the degree \(d\) entries of \(P\)
are at most \((N'e^R)^d\) by expansion. Indeed a term uses
\(d\) of the at most \(N'\) letters, and in any chosen product
each entry receives at most one summand by the matrix-unit
rule. Thus the correction has size at most
\(e^{dR}+(N'e^R)^d<(3N'e^R)^d\). The next base can
therefore be \(\lceil3N'e^R\rceil\), increasing \(R\) by
at most \(\log(4N')\le3s\) per layer. Starting at \(C'+\log D_0\)
gives shifts bounded by \(e^{C'+4s^2}\), and entries of
every prefix and its inverse bounded by \(e^{d(C'+5s^2)}\).

For repair take \(x,y\in\mathcal G_{3,s}\) congruent modulo
\(\ell^s\) with
all coordinates bounded by \(e^{X^{10}}\). The target
\(x^{-1}y\) has entries bounded by \(e^{X^{20}}\) by the
geometric inverse series. In fact each entry is a sum of at
most \((s+1)[3(s+1)]^{s+1}\) products with at most \(s+1\)
factors of size \(e^{X^{10}}\). The corrections at degree \(d\)
are divisible by \(\ell^d\), since this holds both for the
target and for any word with letters divisible by \(\ell\).
Apply the digit argument to the corrections divided by
\(\ell^d\), then multiply each factor by \(\ell\), including
padding factors. Starting at \(R=X^{20}\) the increase per
layer is at most \(3s+\log\ell\), so all shifts are bounded
by \(e^{X^{21}}\). The Hermite estimate \(60qX^{100}\)
becomes \(60qX^{101}\), still within the allowance
\(qX^{150}\) including correction.

\smallskip
\noindent\emph{Matching and counting.}
In the case \(w=1\) the product construction retains both
successive boxes. Write \(C'=(1+1/(8s))C\). For an offset \(|v|\le e^{C/4}\) conjugated
by a prefix \(P\) as above, displacement of a free degree
\(d\) entry of a box element \(x\) of scale \(C\) is at most
\[
 (s+1)^2 e^{(d-1)(C'+5s^2)+C/4}\le e^{dC-C/2}
\]
by expanding \(xP vE_i(1)P^{-1}\). Indeed the degrees from
\(x,P,P^{-1}\) sum to \(d-1\) and the number of choices is at
most \((s+1)^2\). The extra logarithmic cost over \((d-1)C\)
apart from the offset is at most
\[
     2\log(s+1)+s(C'-C+5s^2)
     \le 2\log(s+1)+C/8+5s^3\le C/4
\]
for \(C\ge s^4\), \(s\ge2048\).
For right multiplication by a mask of size at most \(e^{C/2}\)
on all coordinates use instead
\((s+1)e^{(d-1)(C+\log D_0)+C/2}\le e^{dC-C/3}\).
For either bound a free coordinate has at least \(e^{dC}\)
choices, of which at most \(2e^{dC-C/3}+2\) are in the two
boundary strips. Summing over at most \(3s\) free coordinates
gives mismatch at most \(12s e^{-C/3}\le e^{-C/4}\).
A match on the independent coordinates is equality in
\(\mathcal G_{3,s}\). This covers the far central match, the pad and
all offsets.

Canonical representatives reduce independent coordinates modulo
\(\ell^s\), then reconstruct the others. Their entries are bounded
by \(e^{s(X^2+\log D_0)}\le e^{X^4}\). Products with elementary
offsets and reduced shifts are thus within \(e^{X^{10}}\)
for repair. At the hub a product of \(r\le s^3\) boxes has
entries at degree \(d\) bounded by
\(r^d e^{d(A_1+\log D_0)}\le e^{2dA_1}\)
by the same weakly increasing index count as before. The number
of distinct products is at most
\(\prod_{d=1}^s(1+2e^{2dA_1})^3\), whose logarithm is at most
\[
      3s\log3+3s(s+1)A_1\le4s^2A_1.
\]
They still have size at most \(e^X\), and multiplying by
\(\widetilde Z(y_\ell)\) still gives size at most \(e^{X^{10}}\).

The projection may identify elements of the auxiliary group.
We keep their labels distinct. In the encoded construction
the arbitrary left translation before taking representatives
is needed only by elements of the auxiliary group, including
the indicated central lifts. After projection the ordinary
leakage bound holds under every left translation in the full
unitriangular group, since the line estimate was proved at
arbitrary starting masks and all matching equalities persist.

Use the proof of \namedref{Theorem}{thm:r6transport} with these
boxes, words and repairs. The schedule uses \(N'\le e^{s^2}\)
and \(C'+4s^2\le2C\), so the cost and leakage sums apply.
The length bounds apply by the smaller box count.
Round the hub distribution with
\(K_+=\lceil e^{4s^2A_1+\kappa B+5}\rceil\).
The label count has logarithm at most
\(4s^2A_1+\kappa B+6\le gB\). The matching error is bounded by
\(e^{4s^2A_1}/K_+\le e^{-\kappa B-5}<e^{-\kappa B}/100\).
The congruences of central translations hold in \(\mathcal G_{3,s}\)
and the projected endpoint is exactly \(Z(y)\).
All matched pairs remain matched after projection.
The common path, the legs and the rank split therefore
have the asserted bounds.
\end{proof}

\subsection{Combining the energy and transport improvements}
\label{sec:r6extra}

The two changes can be made independently. Keep
\(L=\log s+2.70\) and \(\rho=1/(16sL^2)\).
For \(f\in\{2,3\}\), \(j\in\{1,2\}\), write
\[
 \mathcal A_{f,j}(s)
       =32\cdot10^{67}s^{21+5f}L^{6j}\log s.
\]
Here \(f\) specifies a transport estimate and \(j\) specifies
an energy estimate. In particular \(\mathcal A_{3,2}=A_{36}\).

\begin{corollary}\label{cor:r6extra}
Under the hypotheses of \namedref{Theorem}{thm:r6four} for the row
\(m=36\), use the same \(s\) and the same arithmetic input.
For \(f=2\) use also \namedref{Theorem}{thm:r6periodic}.
For \(j=1\) use \namedref{Lemma}{lem:r6energy}.
Then
\[
                   a_2<T_3\big(15\mathcal A_{f,j}(s)\big).
\]
\end{corollary}
\begin{proof}
We record all changes in the obstruction and quota arguments.
Assume \(H\ge\exp(1000k^{10})\) with
\(k=2^{\lceil\mathcal A_{f,j}(s)/\log2\rceil}\).
In particular \(s^{300}\le k\). Put \(X=H^{1/1000}\),
so \(X\ge\exp(k^{10})\). Use \(\Pi=p^{s-1}\) at a test
prime \(p\). Set
\[
 (C_*,q_\flat)=
 \begin{cases}
  (1.02s/L+4,\ \lceil10500s/L\rceil)&j=1,\\
  (s+3,\ 11000s)&j=2.
 \end{cases}
\]
The integer \(q_\flat\) satisfies
\(10000C_*\le q_\flat\le11000s/L^{2-j}\). Indeed \(L/s\)
decreases and \(L<15\) at \(s=10^5\). For \(j=1\) this gives
\(300s/L\ge40000\) and \(500s/L\ge1\), so
\[
 10000(1.02s/L+4)\le10500s/L\le q_\flat
                      \le10500s/L+1\le11000s/L.
\]
For \(j=2\) the lower bound reduces to \(30000\le1000s\). Put
\(h=\lceil H^3\rceil,\ q=q_\flat h,\ T=k^6h,\ n=k^6\)
and \(\gamma=1/q_\flat\). Then \(T=\gamma nq\).
The bounds on \(q,T\) in \namedref{Theorem}{thm:r6quota} still hold
because \(1\le q_\flat\le11000s\).

\smallskip
\noindent\emph{Certificate weight.}
Use the same grouping, quotas and local orders as in
\namedref{Theorem}{thm:r6four}. At each prescribed pair the polynomial
of weight at most \(D=T\Pi\) can be required to have energy at
most \((C_*-4)D\). This follows from \namedref{Lemma}{lem:r6energy}
for \(j=1\) and follows termwise from the weight bound for \(j=2\).
For descent include the vanishing of every coefficient above
this energy among the homogeneous linear constraints.
Chart substitutions and the substitutions and divisions in
Step 3 of \namedref{Proposition}{prop:r4cert} preserve the energy
bound by the same substitution inequality, since extraction
uses only base slots. Consequently in Step 4 the mixed weight
is at most
\[
     (C_*-4)D+(m_{\rm var}+2J)\Pi\le(C_*-1)D
\]
by \(m_{\rm var}\le T\) and \(J=\lfloor\rho T\rfloor\le T\).
The inverse costs at most \(\rho D\). The resulting certificate
has weight at most \(C_*D\) and radius \(\rho D\). The relative
saving and the divisor and size estimates are unchanged.

\smallskip
\noindent\emph{Decoding and transport.}
Keep \(a=s^{-5}\) and \(\zeta=1/s\). Put
\[
 b_*=200000s^3 L^j,\quad \beta=b_*^{-1},\quad
 \Lambda=b_*s^f,\quad
 \lambda=1/(4096s^f),\quad\kappa=4000b_* .
\]
Then \(C_*\gamma\le1/10000\) and
\[
 a+s\beta=s^{-5}+\frac1{200000s^2 L^j}
      \le\frac1{176000s^2 L^j}\le\rho\gamma .
\]
Here \(L^j\le L^2\), so the earlier aperture calculation
suffices. For the last inequality, divide
\(\rho=1/(16sL^2)\) by \(q_\flat\le11000s/L^{2-j}\).
Thus \namedref{Lemma}{lem:r6decoder} applies with \(q_0=q\).
The transport hypothesis on \(\zeta\gamma\) follows from
\(\gamma\ge1/(11000s)\). Use
\[
 \begin{aligned}
 B&=10^{30}\Lambda^5 s^3\log s,& g&=10^7\Lambda,\\
 t&=10^{-11}\Lambda^{-2},&\Delta&=nt^2 B .
 \end{aligned}
\]
Start at \(A_0=B/(8s^f)\), and take \(A_1\) to be the first
grid level at least \(2.1\cdot10^6 b_*B\), with ratio
\(1+1/(8s)\). We have
\[
 \begin{aligned}
  512\lambda B&=A_0,& 4s^f A_0&=B/2,\\
  512\kappa B&\le A_1,& A_1&\le2.2\cdot10^6 b_*B,\\
 4s^f A_1+\kappa B+10&\le gB .
 \end{aligned}
\]
Moreover \(s^4\le A_0\le A_1\le s^{81}\) as before, and
\[
 2A_1\le5\cdot10^6 b_*B=5\cdot10^{36}
   \Lambda^6s^{3-f}\log s
  =\mathcal A_{f,j}(s)\le\log k .
\]
In this identity
\[
  \Lambda^6s^{3-f}=200000^6s^{6(3+f)+3-f}L^{6j}
                 =200000^6s^{21+5f}L^{6j}.
\]
Use \namedref{Theorem}{thm:r6transport} with \(w=1\) for \(f=3\),
or \namedref{Theorem}{thm:r6periodic} for \(f=2\). Both supply
the label bounds \(B,gB\) and leakages needed for the
price calculation. The power \(s^3\) in \(B\) is still
required by the packet estimate \(v-b\le8ns^3\log s\)
used here. This accounts for the extra \(s^{3-f}\) above.

\smallskip
\noindent\emph{The remaining inequalities.}
We now have \(s^5\le\Lambda\le s^{11}\) and \(B\le s^{69}\).
In the proof of \namedref{Theorem}{thm:r6obstruction} we still have
\(r\lambda B=nB/(8192\Lambda)\), where \(r=\beta n/2\),
and \(r\kappa B=2000nB\). In the normalized tail comparison
the last two positive terms are bounded respectively by
\[
  1002\cdot10^{-11}/s^5,\qquad
  (3+10^7s^5)/(10^{30}s^{18}),
\]
each less than \(10^{-6}\). The second bound follows by
dividing the numerator \(3\Lambda+10^7s^5\Lambda^2\)
by \(10^{30}\Lambda^5s^3\log s\). Also
\(101\Delta/J_*\le101\cdot60000/(10^{22}s^{15})<1\)
where \(J_*=nB/(60000\Lambda)\).
The formula \(\Delta=10^8n\Lambda s^3\log s\) still pays
\(R(v-b)\) since \(8(10^7+2)<10^8\).
The bounds on the widths, heights, intercept and list lengths
use only \(\Lambda\ge1,\ \Lambda\le s^{11},\ B\le s^{69}\),
the same formulas for \(B,g,t\) and the unchanged bounds
on \(q,T,k,X\). Thus the price contradiction holds.
This rules out the assumed lower bound on \(H\). The last
two logarithms as in \namedref{Theorem}{thm:r6quota} give the claim.
\end{proof}

Taking a binary logarithm of the third argument gives the fourth
argument
\[
 \frac{(21+5f)2.5362}{\log2}\frac1\delta
          +(6j+1)\log_2(1/\delta)+O(1)
               \qquad(\delta\downarrow0).
\]
At \(\delta=1/42\), the program \texttt{extra.py} gives the
following upper bounds, rounded up.
\[
\begin{array}{c|rr}
 &j=2&j=1\\\hline
 f=3&5787&5746\\
 f=2&5027&4987
\end{array}
\]
For \(f=2\) the leading coefficient is
\(43679/155800\) times that in Yao's row J, a reduction of
about \(71.96\%\). All four cutoffs are at most the one in
\namedref{Proposition}{prop:r6compare}, since \(s,L>1\).

\subsection{The resulting ordinary-radical cutoff}
\label{sec:best6}
Recall \(T_0(x)=x\) and \(T_{j+1}(x)=2^{T_j(x)}\).
For \(0<\delta<1\) write
\[
 \begin{aligned}
 s_1&=\left\lceil\max\{10^5,\exp(2.5362/\delta-1.28)\}\right\rceil,\\
 s_3&=\left\lceil\max\{10^{10},\exp(2.53584/\delta-1.28)\}\right\rceil,\\
 s_\delta&=\min\{s_1,s_3\},\qquad L(u)=\log u+2.70,\\
 B_{\rm ord}(u)&=48\cdot10^{68}u^{31}L(u)^6\log u .
 \end{aligned}
\]
Here \(B_{\rm ord}\) is the argument of the third exponential.

\begin{theorem}[Combined estimate]\label{thm:best6}
Use the OpenAI inputs of \namedref{Lemma}{lem:generic-span} and
\namedref{Section}{sec:r5scale}, including the normal-form packet.
Let \(a,b\) be coprime positive integers and \(c=a+b\).
If \(0<\delta<1\), then
\[
 \log\operatorname{rad}(abc)\le(1-\delta)\log c
             \quad\Longrightarrow\quad c<T_3(B_{\rm ord}(s_\delta)).
\]
For \(\epsilon>0\) this gives an effective constant
\(T_3(B_{\rm ord}(s_\delta))\) in \(c\le C_\epsilon
\operatorname{rad}(abc)^{1+\epsilon}\), taking
\(\delta=\epsilon/(1+\epsilon)\).
\end{theorem}
\begin{proof}
Set \(a_0=\min(a,b)\), \(a_1=\max(a,b)\), \(a_2=c\),
\(H=\log c\) and \(W=\log\operatorname{rad}(abc)\).
Assume \(W\le(1-\delta)H\). We prove the inequality separately
at \(s=s_1,s_3\).
For the former take row I of \namedref{Lemma}{lem:r6floor}, and for
the latter row III of \namedref{Theorem}{thm:reflected6}. All primes
used for specialization can be taken odd. Write \(r=1.2681\)
and \(1.26792\), respectively, \(L=L(s)\), \(d=1/2-r/(2L)\).
For each choice set \(A=\mathcal A_{2,1}(s)\),
\(k=2^{\lceil A/\log 2\rceil}\) and suppose
\(H\ge\exp(1000k^{10})\). Split the prime exponents at \(s^2\)
as in \namedref{Theorem}{thm:global5}, so \(W_*\le W+3H/s^2\).
Use the parameters of \namedref{Corollary}{cor:r6extra} for
\((f,j)=(2,1)\), in particular \(T=k^6\lceil H^3\rceil\),
\(\rho=1/(16sL^2)\) and \(D=Tp^{s-1}\). Set
\[
 \theta=d,\qquad \xi=s^{-2}+s\rho,\qquad
 \beta_{i,h}=\big((1-1/h)d-\xi\big)_+
                     \quad(1\le h\le s^2).
\]
The two directional parameters are \(1.064\) and \(1.0635\).
Their respective gaps from \(r\) are \(0.2041\) and \(0.20442\).
At a prescribed pair the directional fraction consequently exceeds
\(d\), since \(6/T<0.2041/(2L)\). For a sufficiently large
prime \(p>s^2\), the loss in power fraction at exponent \(h\)
is at most \(6s/T+(h+s-1)\rho/h\le\xi\), by
\namedref{Theorem}{thm:one-target} and \namedref{Lemma}{lem:active-loss}.
Both rows allow \namedref{Lemma}{lem:r6energy}. Thus the same
polynomial has energy at most \(1.02sD/L\) and meets the stated
quotas, including the zero quota at \(h=1\).

It remains to check the gain with the changed constant term.
The ceiling and maximum give \(L-r\ge2r/\delta+1.42-r\),
whence \(\delta>2r/L\). Consequently
\[
 d(2+\delta)-1=\frac{\delta(L-r)-2r}{2L}
    >\frac{(1.42-r)r}{L^2}>\frac{0.1926}{L^2}.
\]
The two products \((1.42-r)r\) are \(0.19262439\) and
\(0.1928252736\), respectively. The three power losses consume
\(3/(16L^2)+3/s^2\). Including grouping and the base
rounding, the argument for \namedref{Theorem}{thm:r6four} yields
\[
 \frac{\mathcal G}{H}>
     \frac{0.0051}{L^2}-\frac{4.5}{s^2}-\frac1{2H}
     >\frac1s+10\rho .
\]
Indeed we need only consider \(H\ge s\) in the contradiction.
Now \(s/L^2>490\), so \(0.0051s/L^2>2.49\), while
\(1+4.5/s+s/(2H)+10s\rho<1.51\) since \(L>14\).
The certificate, decoder, transport and price estimates in the
proof of \namedref{Corollary}{cor:r6extra} now apply with
\((f,j)=(2,1)\). Their only requirements on the arithmetic
construction are \(s\ge10^5\), the prescribed orders, the
energy estimate and the displayed gain. They contradict the
assumed lower bound on \(H\). Hence \(H<\exp(1000k^{10})\),
which gives \(c<T_3(15A)\) by the binary logarithm calculation
of \namedref{Corollary}{cor:sharptransfer}. Here \(15A=B_{\rm ord}(s)\).
All factors of \(B_{\rm ord}\) are positive and increasing for
\(s\ge10^5\), so taking the smaller length gives the stated cutoff.
The assertion for \(\epsilon\) follows by the two cases of
\namedref{Corollary}{cor:r5epsilon}.
\end{proof}

\begin{corollary}\label{cor:best6}
The displayed cutoff in \namedref{Theorem}{thm:best6} is smaller
than the one in row J of \cite[Theorem~1.2 and eq.~(1.3), p.~3]{Yao} at every
\(0<\delta<1\). Its fourth argument is
\[
 \log_2 B_{\rm ord}(s_\delta)=
 \frac{31\cdot2.53584}{\log2}\,\frac1\delta+
 7\log_2(1/\delta)+O(1) \qquad (\delta\downarrow0).
\]
For \(\delta=1/42\) the bound is \(c<T_4(4985)\).
\end{corollary}
\begin{proof}
Use \(s_\delta\le s_1\le s\) with \(s\) as in
\namedref{Theorem}{thm:r6four}, then
\(B_{\rm ord}(s_\delta)\le 15A_{36}(s)\). Apply
\namedref{Proposition}{prop:r6compare}. As \(\delta\) decreases to
zero the second row eventually supplies the minimum, and
\(\log s_3=2.53584/\delta-1.28+o(1)\).
In the binary logarithm of \(B_{\rm ord}\), the factor \(L^6\) contributes
six of the seven logarithmic terms and \(\log s_3\) supplies
the seventh. At \(1/42\) we have
\(105.22528\le\log s_3\le105.22528+10^{-40}\),
since \(0\le\log\lceil e^x\rceil-x\le\log(1+e^{-x})\le e^{-x}\)
at \(x=2.53584\cdot42-1.28\). Substitution in
\[
 \log_2 B_{\rm ord}(s_3)=
 \frac{\log(48\cdot10^{68})+31\log s_3+6\log L(s_3)+\log\log s_3}
      {\log2}
\]
gives \(4984.76<\log_2 B_{\rm ord}(s_3)<4984.77\) by the rational
enclosures in \texttt{final\_bounds.py}. The leading coefficient
is about \(113.412\), compared with \(404.589\) in row J.
The reduction of about \(71.97\%\) concerns this coefficient.
The tower still has four levels. This is a comparison of two
specified estimates and does not establish priority over every
other estimate.
\end{proof}

\subsection{A smaller cutoff for both implications}
\begin{corollary}\label{cor:r6ur37}
For \(f=3,2\) use the decoder and transport inputs of
\namedref{Corollary}{cor:r6extra} with \(j=2\), including
\namedref{Theorem}{thm:r6periodic} only for \(f=2\). Retain the
generic span input and set
\[
 A=32\cdot10^{67}s^{27+5f}\log s,\qquad
 k=2^{\lceil A/\log2\rceil}.
\]
Under the counting premises of U with \(W\le(1-7.6\varepsilon)H\),
or those of R with its specified factorization and
\(W_*\le(1-7.6\varepsilon)H\), in the respective original ranges,
\[
                  H<\exp(1000k^{10}),\qquad c<T_3(15A).
\]
Thus U uses the ordinary radical and R allows the smaller
family of tests at the expense of charging the given factors.
For \namedref{Proposition}{prop:restricted-transfer} the same bound
holds with \(s=\lceil800/\eta^2\rceil\).
\end{corollary}
\begin{proof}
Assume \(H\ge\exp(1000k^{10})\). Put \(X=H^{1/1000}\),
\(n=k^6\), \(\zeta=1/s\) and \(\Pi=p^{s-1}\) at a test prime \(p\).
We change only the following
estimates of \namedref{Theorem}{thm:UR}. Use
\[
 \rho=1/(16s^2),\quad q=11000s\lceil H^3\rceil,\quad
 T=k^6\lceil H^3\rceil,\quad \gamma=1/(11000s).
\]
Put \(D=T\Pi\). The same local quotas work through radius \(\rho D\), since
\(6s/T+s\rho\le0.08/s\le0.001\varepsilon\) by \(s\varepsilon\ge80\)
and \(T\ge k^2\ge s^{600}\). With \(J=\lfloor\rho T\rfloor\),
the rounding and norm errors divided by \(H\) total at most
\(9\rho+9/k^2+(s^4+2)/k\le10\rho\).
Step 3 there gives
\(\mathcal G/H\ge5.68/s-3/(2s^2)-(\log2)/(2H)>1/s+10\rho\).
Since \(\rho\ge s^{-3}\), the same dimension bound and the
certificate of weight \((s+3)D\) follow as in
\namedref{Theorem}{thm:r6quota}.

Use the proof of \namedref{Corollary}{cor:r6extra} with
\(a=s^{-6},\ b_*=200000s^4,\ \beta=1/b_*,\ \Lambda=b_*s^f\).
The decoder checks are \((s+3)\gamma\le1/10000\) and
\[
 a+s\beta=s^{-6}+\frac1{200000s^3}
       \le\frac1{176000s^3}=\rho\gamma
\]
because \(s\ge2048\). The aperture is in the transport range.
The same formulas for \(B,g,t,\lambda,\kappa,A_0,A_1\)
apply since \(s^6\le\Lambda\le s^{11}\), \(b_*\le s^7\), and
\[
 2A_1\le5\cdot10^{36}\Lambda^6s^{3-f}\log s=A\le\log k.
\]
The larger packet cost is bounded by
\(v-b\le ns^3\log(8s^8)\le9ns^3\log s\le ns^5\), so
\(R(v-b)\le\Delta\) by \(9(10^7+2)<10^8\).
Thus all price inequalities still hold down to \(s=2048\)
and give the contradiction. The final logarithms give
\(c<T_3(15A)\). For \(s\ge2048\) even the larger \(A\),
with exponent \(42\), is below \(12\cdot10^{39}s^{72}\log s\)
since \(32\cdot10^{67}<12\cdot10^{39}2048^{30}\).
The exponent \(37\) improves this \(42\) by a factor \(s^5\)
in the third argument for both U and R.
\end{proof}

\section{Limits of changing the monomial set in the principal-unit count}
\label{sec:stable6}

The simplex test uses a complete energy sublevel set. We now
allow an arbitrary finite set of monomials, chosen separately at
each prime, length and multiplicity profile. In this section we
keep the same set in the three expansions and estimate the
number of power equations by charging the possible output
monomials separately. The conclusions concern this method of
counting. They do not bound the dimension of the true kernel from
above.

Fix \(k\ge2\) and an odd prime \(p\). Over an algebraic closure
of \(\mathbb F_p\) let \(U=(1,u_1,\ldots,u_{k-1})\) be a
principal unit. The notation \([x]\) denotes the Teichm\"uller
representative of a scalar \(x\), and \(z\) is an indeterminate.
For a finite subset
\(\mathcal B\subset\mathbb Z_{\ge0}^{k-1}\) containing at least
one nonzero vector let \(M_{\mathcal B}\) be the span of the
monomials \(u^b\) for \(b\in\mathcal B\). Assume this span is
stable under substitution by the two coordinate changes
\begin{equation}\label{eq:stable6}
          U\longmapsto U^{-1},\qquad
          U\longmapsto [(z-1)^{-1}]([z]U-1).
\end{equation}
The second condition is taken over the rational function field
in \(z\). These are the changes in
\eqref{eq:simplex-expansion}. No condition on sizes, convexity or
downward closure of \(\mathcal B\) is imposed.

Take \(b\) uniformly in \(\mathcal B\), and write
\[
      X_j=p^j b_j,\qquad W_{\mathcal B}=\sum_{1\le j<k}X_j,
              \qquad h_k=\sum_{1\le j<k}1/j .
\]
For a nonnegative random variable \(V\) with positive finite mean
on the spaces below let
\[
     \mathcal U_a(V)=\sup_{\Pr(A)=a}\mathbb E[V\mathbf1_A],
     \qquad
     \Psi_V(a)=\mathcal U_a(V)/\mathbb EV
                      \quad (0\le a\le1).
\]
We adjoin an independent uniform variable on \([0,1]\) when
necessary to split atoms. Write
\(\Psi_{\mathcal B}=\Psi_{W_{\mathcal B}}\). Upper quantiles give
\[
       \mathcal U_a(V)=\min_{q\ge0}
                         \{a q+\mathbb E(V-q)_+\}
\]
for bounded \(V\). Indeed \(V\mathbf1_A\le q\mathbf1_A+(V-q)_+\)
pointwise. Choose \(q\) with \(\Pr(V>q)\le a\le\Pr(V\ge q)\)
and include all of \(\{V>q\}\) and exactly the required mass
of \(\{V=q\}\) in \(A\). The pointwise estimate becomes equality.
With an integer subscript, \(\Psi_k\) continues to denote the
simplex functional of \namedref{Section}{sec:simplex-quota}.
This explains the role of \(\Psi_{\mathcal B}\) in
\eqref{eq:simplex-cost}. If the expansions and power maps stay
in this same span, the main terms of that count, optimized over
the thresholds at each exponent, use exactly this upper-fraction
functional. One may also use it as an abstract numerical test
independently of the remaining conditions for transfer.

\begin{theorem}\label{thm:stable6}
For every \(\mathcal B\) satisfying \eqref{eq:stable6},
\[
    j\mathbb E X_j\le\mathbb E X_1\quad(1\le j<k),\qquad
    \Psi_{\mathcal B}(a)\ge a+\frac{a(1-a)}{h_k}
                                 \quad(0\le a\le1).
\]
In particular, for the masses of \namedref{Section}{sec:gap-law} with
\(\eta>0\), the test
\(\sum_{i,n}\Psi_{\mathcal B}(\alpha_{i,n})/n<1\)
requires
\[
     \eta h_k>
     \sum_{i,n}\frac{\alpha_{i,n}(1-\alpha_{i,n})}{n}
      =\mathcal D_2.
\]
The last conclusion applies without modification to any new
profile obtained by partitioning the exponents, using its new
values of \(\eta\) and \(\mathcal D_2\).
\end{theorem}

\begin{proof}
\emph{A fact about translation in positive characteristic.}
Let \(D=\{d_1<\cdots<d_l\}\) be a nonempty finite set of
nonnegative integers, and suppose the span of \(t^d\) for
\(d\in D\) is stable under \(t\mapsto t+1\).
For every \(1\le u\le l\) the span of its first \(u\) monomials
is also stable, since translation cannot raise degree.
It has a basis \((t+1)^{d_i}\), \(1\le i\le u\), by distinct
leading degrees. For \(1\le i\le u\) its subspaces of elements
vanishing to order at least \(d_i\) at zero and at least
\(d_{u+1-i}\) at \(-1\) have dimensions \(u+1-i\) and \(i\),
respectively. Their intersection contains a nonzero polynomial.
Its degree is at least the sum of the two orders, so
\[
      d_i+d_{u+1-i}\le d_u,\qquad
             2\sum_{i=1}^u d_i\le u d_u .
\]
In particular the uniform mean on \(D\) is at most half its
maximum. More precisely let \(Q(x)=d_i\) for
\((i-1)/l<x\le i/l\) and \(J(x)=\int_0^x Q(v)\,dv\).
The inequalities give \(2J(x)\le x Q(x)\) at each right
endpoint and throughout the corresponding interval since
\(2J(x)-x d_i\) is increasing there. Hence \(J(x)/x^2\) is
nondecreasing for \(x>0\), by differentiation between breakpoints
and continuity. Thus \(J(x)\le x^2 J(1)\).
For the uniform variable \(Y\) on \(D\), the upper fraction \(a\)
therefore has integral at least
\((2a-a^2)\mathbb E Y\), including when \(D=\{0\}\).
This proof does not require an interval of consecutive exponents.

\smallskip
\noindent\emph{The first-slot fibres.}
The second map in \eqref{eq:stable6} is triangular in the positive
slots, with coefficient \((z/(z-1))^{p^i}\) on \(u_i\). Its first
positive slot equals \(A u_1+C\), where
\[
 A=(z/(z-1))^p,\qquad
 C=\frac{z^p-1-(z-1)^p}{p(z-1)^p}
\]
with division by \(p\) performed in the numerator before reduction.
Here \([-1]=-1\) for odd \(p\). The coefficient of \(z\) in
the divided numerator is \(-1\), so \(AC\ne0\).
Fix all \(b_i\) except \(b_1\). In the transformed monomial,
retaining the given exponents of \(u_{k-1},\ldots,u_2\) forces
the diagonal term at every such slot, successively from the top.
Consequently the possible values of \(b_1\) in this fibre span
a translation-stable monomial space in one variable. Indeed the
coefficient of each power \(r\) of \(u_1\) in the remaining
factor is nonzero exactly when \(\binom{b_1}r\) is nonzero in
the field. Stability of a monomial span implies membership of
each occurring monomial separately.

\smallskip
\noindent\emph{The two-slot fibres.}
Write the \(j\)th slot of inversion as
\(-u_j+P_j(u_1,\dots,u_{j-1})\). For \(j\ge2\) the polynomial
\(P_j\) has a unique term of largest weight for the weights
\(p^i\) of \(u_i\), namely
\[
                    (-1)^j u_1^{j p^{j-1}} .
\]
In fact inversion is the positive power \(p^{k-1}-1\) on these
units. To see the exponent bound, work in the perfect closure
of the fraction field of the variables. A vector congruent to
one modulo \(p^d\), for \(d\ge1\), has \(p\)th power congruent
to one modulo \(p^{d+1}\), by the binomial formula. Iterate and
use injectivity of the slot extension. Apply
\eqref{eq:syzygy-leading} with multiplier one. In the prime field
the coefficient of \(x^j\) in
\((1+x)^{p^{k-1}-1}=(1+x^{p^{k-1}})/(1+x)\)
is \((-1)^j\), since \(j<p^{k-1}\).
The diagonal coefficient \(-1\) also follows from the triangular
product equation for inverse units.

Fix \(2\le j<k\). Every diagonal scaling of \(u_j\) preserves
the monomial span. Compose inversion, the scaling
\(u_j\mapsto\lambda u_j\) for \(\lambda\ne0,1\), and inversion
again. All slots below \(j\) are now unchanged, the \(j\)th slot
becomes
\[
                 \lambda u_j+(1-\lambda)P_j,
\]
and higher slots are triangular with diagonal one. The expression
for slot \(j\) uses \(P_j\) evaluated on the original lower
slots, since inversion is an involution.
Fix all exponents except \(b_1,b_j\) and also fix
\(C_*=b_1+jp^{j-1}b_j\). In the transformed monomial retain the
prescribed higher exponents, as in the first-slot argument.
For each \(r\) with \(\binom{b_j}r\ne0\), the term with exponent
\(r\) in \(u_j\) and the highest-weight term of
\(P_j^{b_j-r}\) then forces the exponent vector with
\[
               b_j'=r,\qquad b_1'=C_*-jp^{j-1}r
\]
and all other exponents unchanged to belong to \(\mathcal B\).
The highest-weight term is unique, so no cancellation occurs.
Thus the values of \(b_j\) on this fibre likewise form a
translation-stable exponent set. Its mean is at most half its
maximum and hence at most \(C_* /(2jp^{j-1})\).
Since \(pC_*=X_1+jX_j\), conditional expectation gives
\(j\mathbb E X_j\le\mathbb E X_1\) after averaging the fibres.

\smallskip
\noindent\emph{Averaging upper fractions.}
In each first-slot fibre choose the top fraction \(a\) of
the values of \(X_1\). Their union has mass \(a\) and integrates
\(X_1\) to at least \((2a-a^2)\mathbb E X_1\).
The other \(X_j\) are constant on each such fibre, so the
same union integrates their sum to precisely \(a\) times its
mean. Therefore
\[
 \mathcal U_a(W_{\mathcal B})\ge
     a\mathbb E W_{\mathcal B}+a(1-a)\mathbb E X_1 .
\]
Sum the two-slot bounds to get
\(\mathbb E W_{\mathcal B}\le h_k\mathbb E X_1\).
Since a nonzero exponent vector occurs, the mean in the
denominator is positive. Divide by this mean, then sum with
weights \(1/n\). Success therefore implies
\[
 1>\sum_{i,n}\frac{\Psi_{\mathcal B}(\alpha_{i,n})}{n}
   \ge1-\eta+\frac{\mathcal D_2}{h_k},
\]
which proves the assertion for the profile supplied to the test.
\end{proof}

\begin{corollary}\label{cor:stable6}
For the three-block profiles of \namedref{Example}{ex:26} every
successful test of \namedref{Theorem}{thm:stable6}, even with arbitrary
partitions of the exponents, satisfies
\[
             \liminf_{\eta\downarrow0}\eta\log k\ge 1/2 .
\]
\end{corollary}
\begin{proof}
For the unchanged profile
\(\mathcal D_2=2(1/4-\eta^2)\).
A successful partitioned profile has positive gap \(\eta'\le\eta\).
By the variation bound in \namedref{Corollary}{cor:split} and the
unit Lipschitz constant of \(x(1-x)\) on \([0,1]\), its
\(\mathcal D_2'\) differs by at most \(3\eta\) from
\(\mathcal D_2\). Apply
\(\eta(1+\log k)\ge\eta' h_k>\mathcal D_2'\).
\end{proof}

\subsection{Optimality among linear energy weights}
In the continuous simplex count the original energy coefficients
admit a stronger comparison. Let \(m=k-1\) and take positive
real numbers \(c_1,\ldots,c_m\), with
\[
                  c_{i+j}\ge c_i+c_j\quad(i,j\ge1,\ i+j\le m).
\]
The corresponding monomial energy is \(\sum_{j=1}^m c_j p^j b_j\).
This superadditivity is necessary if one requires that squaring
a principal unit preserve the energy filtration at every cutoff
in odd characteristic. Indeed slot \(i+j\) of its square contains
\(u_i^{p^j}u_j^{p^i}\) with coefficient two for \(i\ne j\) and
one for \(i=j\). To see this put \(l=i+j\) in the integral ghost
formula. The output term comes from the product of the two
positive ghost terms with indices \(i,j\). Contributions from
earlier slots have original energy, with coefficients \(1,2,\ldots\),
strictly less than \(l p^l\) modulo \(p^{l+1}\). This follows as
in the proof of \eqref{eq:syzygy-leading}, replacing weight by
original energy in the binomial reduction. More explicitly, lift
each reduced earlier slot \(h\) with energy at most \(hp^h\)
by the substitution estimate. Changing this lift by a multiple
of \(p\) does not affect its \(p^{l-h}\)th power times \(p^h\)
modulo \(p^{l+1}\). The energy of that contribution is at most
\(h p^l\). Thus the asserted monomial survives division by
\(p^l\) and reduction. Its new energy is \((c_i+c_j)p^l\).

Let \((t_1,\ldots,t_m)\) be uniform on the simplex of
\namedref{Section}{sec:simplex-quota}. Put
\[
                   Z_c=\sum_{j=1}^m t_j/c_j.
\]
The change of variables \(t_j=c_j p^j b_j/L\) in the continuous
region with energy at most \(L\) identifies \(Z_c\) with its
ordinary positive weight divided by \(L\).

\begin{theorem}\label{thm:linear6}
For every \(0\le a\le1\),
\[
                       \Psi_{Z_c}(a)\ge\Psi_k(a).
\]
Consequently changing the superadditive linear energy, even as
a function of the multiplicity profile, cannot reduce the least
successful length of the continuous simplex test. In particular
the sharp exponential rate \(2g(1/2)\) of \namedref{Example}{ex:26}
is unchanged when optimizing over these energies and partitions.
\end{theorem}

\begin{proof}
Put \(r_i=c_i/i\). For \(2\le j\le m\), adding the
superadditivity inequalities for \(i,j-i\) gives
\[
             2\sum_{i<j}i r_i\le(j-1)j r_j .
\]
The prefix means of \(r_i\) with weights \(i\) are therefore
nondecreasing, and every such mean through an index below \(j\)
is at most \(r_j\). Multiply the prefix inequalities
\(\sum_{i\le l}i(r_i-r_j)\le0\) by \(l^{-2}-(l+1)^{-2}\)
for \(l<j-1\), and the last by \((j-1)^{-2}\).
Summing yields \(\sum_{i<j}(r_i-r_j)/i\le0\).
By convexity of the reciprocal,
\[
     \frac{1}{r_j}\le
     \frac{\sum_{i<j}1/(i r_i)}{\sum_{i<j}1/i}.
\]
Thus the ratios \((\sum_{i\le l}1/c_i)/(\sum_{i\le l}1/i)\)
are nonincreasing with \(l\).
Normalize the vectors \((1/c_i)\) and \((1/i)\) separately
to have sum one, calling them \(v\) and \(w\), respectively.
We have \(\sum_{i\le l}(v_i-w_i)\ge0\) at every index,
with equality at \(l=m\).

Let \(A\) be an upper event of probability \(a\) for
\(\sum_i w_i t_i\) and put \(d_i=\mathbb E[t_i\mathbf1_A]\).
The \(d_i\) decrease weakly with \(i\). Indeed for \(i<j\)
interchange \(t_i,t_j\), writing \(A'\) for the resulting event.
Then \(2(d_i-d_j)=\mathbb E[(t_i-t_j)(\mathbf1_A-
\mathbf1_{A'})]\ge0\), since \(w_i\ge w_j\).
Partial summation now gives
\[
 \mathcal U_a\left(\sum_i v_i t_i\right)
    \ge\sum_i v_i d_i\ge\sum_i w_i d_i
    =\mathcal U_a\left(\sum_i w_i t_i\right).
\]
The two means are both \(1/k\). Dividing by them proves the
first claim, since normalizing the vectors has no effect on
the upper-fraction ratios. The original choice \(c_i=i\) is
admissible and the comparison holds profile by profile before
minimizing over partitions. This proves the remaining assertions.
\end{proof}

The two comparisons just proved leave open the effects of
nonmonomial coefficient spaces, joint rank estimates and
distinct choices of coefficients in the three charts.

\subsection{Arbitrary linear coefficient spaces stable under squaring}
\label{sec:linear6}

The monomial hypothesis can be removed if we require stability
also under the first nontrivial power substitution. This is
pertinent when the prime may be chosen arbitrarily large after
the length is fixed, as in \namedref{Theorem}{thm:quota}.

Fix \(p>k\ge2\), let \(K=\overline{\mathbb F}_p\), and let
\(M\subset K[u_1,\ldots,u_{k-1}]\) be a finite-dimensional
linear space containing a nonconstant polynomial. Assume that
\(M\) is stable under both substitutions in \eqref{eq:stable6}
and under \(U\mapsto U^2\). For an integer \(d\ge0\), let \(M_d\)
be its subspace of polynomials of weight at most \(d\) for the
weights \(p^j\) on \(u_j\). Define the nonnegative integer-valued
variable \(W_M\) by
\[
                 \Pr(W_M\le d)=\dim M_d/\dim M ,
                    \qquad \Pr(W_M\ge0)=1 .
\]
This is the weight distribution of a basis adapted to the
weight filtration. In fact the mass at \(d\) is
\((\dim M_d-\dim M_{d-1})/\dim M\), with \(M_{-1}=0\).
The mean is positive since \(M\) contains a nonconstant polynomial.

\begin{theorem}\label{thm:space6}
For every such linear space \(M\) and \(0\le a\le1\),
\[
                       \Psi_{W_M}(a)\ge a+\frac{a(1-a)}{h_k}.
\]
The numerical obstruction in \namedref{Theorem}{thm:stable6} and
the exponential lower bound in \namedref{Corollary}{cor:stable6}
therefore extend to the corresponding test with \(W_M\).
\end{theorem}

\begin{proof}
\emph{Translations and Teichm\"uller scalings.}
Put \(R=\mathrm W_k(K)\), \(I=pR\) and \(T=U-1\).
The positive slots of \(T\) are \(u_j\), since distinct
Teichm\"uller digits add without carries. Thus the coordinate
space is identified with \(I\) on \(K\)-points. All identities
of polynomial coordinates checked on this set hold identically,
as \(K\) is infinite. The transformations used below are
polynomial in these coordinates. In particular if a Witt
denominator has constant invertible base, inversion is polynomial
by the triangular multiplication formulas.

Whenever a bijection of \(I\) with polynomial inverse preserves
\(M\) by substitution, its inverse preserves \(M\) too. Indeed
the endomorphism on \(M\) is injective and hence surjective.
The second transformation of \eqref{eq:stable6} on \(T\)
is
\[
             g_a(T)=[a]T+[a]+[1-a]-1,\qquad a=z/(z-1).
\]
Stability holds for every \(a\ne0\) in \(K\), since the slots
are polynomial in \(a\), and the identity at \(a=1\) also
preserves \(M\). Each \(g_a\) is invertible. The composition
\(g_a\circ g_b\circ g_{ab}^{-1}\) is translation by
\[
                    [1-a]+[a(1-b)]-[1-ab].
\]
Fix \(a\ne0,1\) and write \(v=1-a\), \(q=a(1-b)\).
The first positive slot of this vector is
\((v^p+q^p-(v+q)^p)/p\), evaluated as a reduced integral
polynomial. Indeed the base of the first two terms is \(v+q\)
after addition, and subtracting its representative simply
removes that base. The displayed polynomial in \(q\) has
linear coefficient \(-v^{p-1}\ne0\). Since \(K\) is algebraically
closed and \(q\) omits at most one value, its image is cofinite.
Differences of elements in a cofinite subset of \(K\) fill \(K\).
It follows that the subgroup of translations preserving \(M\)
has representatives of every first positive slot.

Multiplying such a translation vector by \(p^e\) amounts to
repeating its translation \(p^e\) times. It shifts its first
positive slot to slot \(e+1\), raised to the \(p^e\)th power.
Since \(K\) is perfect, the subgroup thus realizes every desired
slot \(e+1\) with earlier slots zero. Successively correcting
slots in increasing order gives every translation
\(\tau_b(T)=T+b\), \(b\in I\). Subtracting the constant of
\(g_a\) now gives the scalings \(T\mapsto[a]T\).
Hence \(M\) is graded by weight. Indeed these scalings multiply
the component of weight \(d\) by \(a^d\), so coefficient extraction
over the infinite field separates the components.

\smallskip
\noindent\emph{Scalings by arbitrary units.}
Inversion of \(U\) acts as \(T\mapsto -T/(1+T)\).
Composing with the scaling by \([-1]=-1\) gives
\(\psi_1(T)=T/(1+T)\). Teichm\"uller scalings conjugate this
map to \(\psi_{[a]}\), where \(\psi_c(T)=T/(1+cT)\).
Since \(\psi_c\circ\psi_d=\psi_{c+d}\) and every element of
\(R\) is a sum of \(p^e[a_e]\) by perfection, all \(\psi_c\)
preserve \(M\). For \(b\in I\), \(c\in R\), and \(v=1+cb\),
the first two maps in order of application give
\[
  S=\tau_b\circ\psi_{-c/v}(T)
    =\frac{T+b(1-cT/v)}{1-cT/v}
    =\frac{b+T/v}{1-cT/v}.
\]
Now \(1+cS=v/(1-cT/v)\), so \(\psi_c(S)=b/v+T/v^2\).
Thus
\[
          \tau_{-b/v}\circ\psi_c\circ\tau_b\circ\psi_{-c/v}(T)
                       =v^{-2}T .
\]
Every element of \(1+I\) occurs as \(v^{-2}\), since \(c=1\)
allows arbitrary \(v\in1+I\) and this group has exponent
dividing the odd integer \(p^{k-1}\). Together with the
Teichm\"uller scalings this gives multiplication by all units
of \(R\).

\smallskip
\noindent\emph{Transformations starting at each slot.}
The square substitution gives \(T\mapsto 2T+T^2\).
Scaling its input by two and its output by \(1/4\) gives
\(h(T)=T+T^2\). All compositions below may be computed in
the ring \(R[x]/(x^k)\) with zero constant term as \(I^k=0\).
Series with invertible linear coefficient have a compositional
inverse by solving the coefficients in ascending order.

For every \(2\le j<k\) we can construct a map preserving \(M\)
of the form
\[
         f_j(T)=T+c_j T^j+O(T^{j+1}),\qquad c_j\in R^\times ,
\]
where the remainder denotes terms of the indicated degrees.
Take \(f_2=h\) and \(f_3=\psi_1\circ h\) whenever needed,
since \((T+T^2)/(1+T+T^2)=T-T^3+O(T^4)\).
For \(j\ge3\) and \(j+1<k\), denote the coefficient of \(T^{j+1}\)
in \(f_j\) by \(d_j\). Modulo \(T^{j+2}\) the two expansions are
\[
 \begin{aligned}
 h(f_j(T))&\equiv T+T^2+c_jT^j+(d_j+2c_j)T^{j+1},\\
 f_j(h(T))&\equiv T+T^2+c_jT^j+(d_j+jc_j)T^{j+1}.
 \end{aligned}
\]
Here \(2j\ge j+2\) and \((1+T)^j\equiv1+jT\bmod T^2\).
The difference starts with \((2-j)c_j T^{j+1}\).
Composing both on the right by \(h^{-1}\circ f_j^{-1}\)
gives a map with linear term \(T\) and this discrepancy at
degree \(j+1\). Its coefficient is a unit since \(p>k\).

The map \(f_j\) fixes slots below \(j\) and sends
\[
                  u_j\longmapsto
                   u_j+(c_j)_0^{p^j}u_1^{jp^{j-1}} .
\]
In fact \(T=pT'\) with \((T'_0)^p=u_1\). The slot of index
\(j\) of \(p^j c_j(T')^j\) is \(((c_j)_0(T'_0)^j)^{p^j}\);
terms of degree greater than \(j\) vanish through that slot.
Higher slots transform triangularly with diagonal one because
changing \(T\) by a vector in \(p^lR\) changes every term of
degree at least two by an element of \(p^{l+1}R\).
Conjugation by Teichm\"uller scalings multiplies the displayed
coefficient by \(a^{(j-1)p^j}\). Thus all coefficients
\(\lambda\in K\) occur in the shear at slot \(j\), including
zero by the identity map. The higher slots may depend on
\(\lambda\). Their exact formulas are not needed.

\smallskip
\noindent\emph{Leading monomials.}
Use lexicographic order on the tuple
\((b_{k-1},\ldots,b_1)\), and let \(\mathcal B\) be the set of
leading exponents of all nonzero elements of \(M\). Row reduction
in each homogeneous component gives exactly its dimension in
distinct leading monomials. The leading monomial of a sum of
components belongs to one of them. Thus \(W_M\) has exactly the
law of \(W_{\mathcal B}\) under the uniform choice of \(b\).

Take a polynomial in \(M\) with leading exponent \(b\), and
fix an index \(j\ge2\). In its transform by the preceding shear,
no term of exponent tuple strictly smaller than
\((b_{k-1},\ldots,b_{j+1})\) in higher slots can increase to
that tuple. The coefficient of that tuple is therefore obtained
by applying just \(u_j\mapsto u_j+\lambda u_1^{jp^{j-1}}\)
to the old coefficient polynomial in the first \(j\) slots.
If \(\binom{b_j}r\ne0\) in \(K\), take the coefficient of
\(\lambda^{b_j-r}\) in this polynomial. It is realized on the
specified higher tuple by a linear combination of transforms in
\(M\), using interpolation at \(b_j+1\) distinct values of
\(\lambda\). No larger higher tuple is introduced.
The leading exponent of this linear combination agrees with
\(b\) except that \(b_j\) becomes \(r\) and \(b_1\) increases
by \(jp^{j-1}(b_j-r)\). Indeed terms of smaller \(u_j\)-degree
give smaller new degree and the coefficient of the old highest
power of \(u_j\) is simply multiplied by the nonzero binomial
and the indicated power of \(u_1\).
The same extraction at \(j=1\) uses translations by vectors
with first positive slot \(\lambda\) to replace \(b_1\) by any
\(r\) with \(\binom{b_1}r\ne0\).

These two properties of the leading exponents give precisely
the translation-stable fibres used in the proof of
\namedref{Theorem}{thm:stable6}. The averaging part of that proof now
applies without requiring \(\mathcal B\) itself to be stable
under the original substitutions. This gives the stated bound.
\end{proof}

This obstruction still requires a common coefficient space and
a count in terms of its weight distribution. An estimate that
uses further dependencies among the actual equations need not
obey that count.

\subsection{Using the joint rank of the powers in each chart}
\label{sec:chart-rank6}
We next allow arbitrary dependencies among the power equations
inside each direction. We still add the codimensions of the
three single-chart systems. The resulting obstruction involves
the Gini mean differences of \namedref{Section}{sec:gini}.

Use the space \(M\) of \namedref{Theorem}{thm:space6},
\(r=\dim M\), \(V=W_M\), and \(w_*=\max\operatorname{supp}(V)\).
Fix an integer \(D\ge1\) with \(w_*\le D/2\).
In \eqref{eq:simplex-input} replace the monomials by any basis
of \(M\) and use independent binary coefficients of degree \(D\).
This space of rational forms has dimension \(r(D+1)\) by the
same independence argument as before. At each chart \(i=0,1,2\)
take \(0\le t_i,b_{i,n}\le D/2\), \(1\le n\le N<p\).
In the expansion \eqref{eq:simplex-expansion} at degree \(D\),
use the following equations for integers \(0\le m\le D\),
\[
 \begin{aligned}
   f_m&=0 &&\text{if }m<t_i,\\
   \deg_w f_m((U')^n)&\le n(m-b_{i,n})
                          &&\text{for }1\le n\le N .
 \end{aligned}
\]
Here \(\deg_w\) is the maximum positive-slot weight with the zero
polynomial of degree \(-\infty\). These conditions are necessary
for ordinary order \(t_i\) and power orders \(n b_{i,n}\)
in that chart. In particular \(n=1\) includes removal of poles.
Different \(m\) at a fixed power give terms of different total
first-vector weight \(nm\) after substitution, so there is no
cancellation between them. Discarding any additional equations
at \(m>D\) only decreases a codimension.
Let \(c_i\) be the codimension in the rational input space of
this whole system in chart \(i\), taken jointly for all \(m,n\).
Define
\[
      Y_i(v)=\max\{t_i,\ \max_{1\le n\le N}(b_{i,n}+v/n)\}.
\]

\begin{lemma}\label{lem:chart-rank6}
The three separate codimensions satisfy
\[
         \frac{c_0+c_1+c_2}{r}
                  \ge\sum_{i=0}^2\mathbb E\lceil Y_i(V)\rceil
                    -\mathbb E V .
\]
For \(L_i=\lceil Y_i(w_*)\rceil\), if \(L_i+L_j\le D+1\)
for distinct \(i,j\), the codimension of the combined equations
with \(m<L_i\) in chart \(i\) and \(m<L_j\) in chart \(j\)
is the sum of the two corresponding truncated codimensions.
Those truncated codimensions alone suffice for the lower bound.
\end{lemma}
\begin{proof}
First consider an unrestricted coefficient \(f_m\in M\).
For \(n<p\), taking the \(n\)th power of a principal unit is
an automorphism, since its inverse is another positive power
by the exponent bound. Each positive slot \(j\) of \((U')^n\)
has least weight at least \(p^j\). Indeed writing \(U'=1+T\)
gives \((1+T)^n-1=T B(T)\) for a polynomial in the Witt ring.
The slot \(j\) of a Witt product is separately homogeneous of
weight \(p^j\) in the first input by Teichm\"uller scaling.
Since \(T\) has zero base, each surviving term has at least
that positive weight after substituting \(B(T)\). Addition of
one leaves the positive slots unchanged. Thus the substitution
cannot lower the least weight of a polynomial, and it cannot
annihilate a nonzero polynomial.
The subspace consisting of weight components of \(M\) strictly
above \(n(m-b_{i,n})\) consequently meets the kernel of that
power test only at zero. Here we used the grading of \(M\)
proved in \namedref{Theorem}{thm:space6}.
It follows that the joint codimension at \(m\), divided by \(r\),
is at least the maximum of \(\mathbf1_{\{m<t_i\}}\) and
\(\Pr(V>n(m-b_{i,n}))\) over \(n\). The events are nested
since they involve only upper thresholds of \(V\).
This maximum equals \(\Pr(Y_i(V)>m)\).

In the first two charts the \(f_m\) for \(0\le m\le D\) range
independently over \(M\). In the second one this uses reversal
of binary coefficients and invertibility of inversion on \(M\).
For the third chart we verify that the \(f_m\) range independently
over \(M_m\) through the same index. Put \(a=z/(z-1)\).
The transformation \(g_a\) in \namedref{Theorem}{thm:space6}
is scaling by \([a]\) followed by translation by
\([a]+[1-a]-1\). On polynomials the substitution first translates
and then scales. Translation acts invertibly on \(M\) over
\(K[[z]]\). In fact its matrix entries are polynomial in the
slots of the translating vector, by stability for all constant
translations over the infinite field, and the inverse is also
regular at \(z=0\). Before substitution the binary coefficients
at \(x/y=z-1\) range freely modulo \(z^{D+1}\). Therefore they
still do so after the translation. On a homogeneous basis element
of weight \(w\), scaling contributes \(a^w=z^w(z-1)^{-w}\).
The last factor is a formal unit. Thus this basis element
can have any coefficient in \(z^w K[[z]]/(z^{D+1})\), independently
of the others. A basis element contributes to \(z^m\) precisely
when \(w\le m\). The image modulo \(z^{D+1}\) is therefore the
direct sum of \(z^m M_m\) over \(0\le m\le D\).

A complement to \(M_m\) in \(M\) has dimension \(r\Pr(V>m)\).
Restriction therefore loses at most this much rank. Within each
chart, surjectivity onto the direct sum justifies addition of
the ranks at distinct indices. Consequently
\[
 \frac{c_i}{r}\ \ge\
 \sum_{m=0}^D\left(\Pr(Y_i(V)>m)-\mathbf1_{\{i=2\}}\Pr(V>m)\right).
\]
For \(0\le x\le D\), the integers \(0\le m\le D\) satisfying
\(m<x\) are exactly \(\lceil x\rceil\) in number. Apply this
identity first to \(Y_i(V)\le D/2+w_*\le D\) and then to the
integer \(V\). Summing the three inequalities gives the claim.
Since \(V\le Y_i(V)\le L_i\) by \(n=1\) and monotonicity,
both tails vanish for \(m\ge L_i\). Hence the truncated systems
give the same lower bound.

Finally each truncated system uses only the initial \(L_i\)
binary Taylor coefficients at the corresponding point.
The map from binary forms of degree \(D\) to these Taylor
coefficients at two distinct points is surjective if
\(L_i+L_j\le D+1\). Its kernel consists of forms divisible by
the product of the two linear factors to the indicated powers
and hence has dimension \(D+1-L_i-L_j\). Apply this to each
basis element independently. Independence of the two coefficient
lists proves the pair assertion.
\end{proof}

Let \(\alpha_{i,n}\ge0\), \(1\le n\le N\), be masses summing
to at most one per block. Give \(R_i\) value \(1/n\) with mass
\(\alpha_{i,n}\) and value zero on the remaining mass.
Write \(R_i'\) for an independent copy, and set
\[
  \eta=1-\sum_i\mathbb E R_i,\qquad
  G=\frac12\sum_i\mathbb E|R_i-R_i'|,
  \qquad
  A_{i,j}=\sum_{n\le\min(j,N)}\alpha_{i,n}\quad(j\ge1).
\]
The numerical saving in weight units before jet losses is
\[
    B_*=\sum_i\left(\sum_n\alpha_{i,n} b_{i,n}
                      +(1-\sum_n\alpha_{i,n})t_i\right)-D .
\]
For arithmetic profiles this is generous to the count, since
the transfer in \namedref{Theorem}{thm:quota} only credits the unused
mass in chart zero. Its required positive margin before losses
exceeds one weight unit when \(D\ge s^6\) and \(s\ge10^{10}\).

\begin{theorem}\label{thm:joint-obstruction6}
Suppose \(B_*\ge1\) and the sum of the three exact single-chart
codimensions is strictly smaller than \(r(D+1)\).
Then
\[
     1>\sum_{i=0}^2\sum_{j=1}^\infty
                 \frac{\Psi_V(A_{i,j})}{j(j+1)}
             \ge1-\eta+\frac G{h_k}.
\]
In particular \(\eta h_k>G\). This necessary condition on the
original profile holds even if one first uses arbitrary partitions
of exponents in the sense of \namedref{Corollary}{cor:split}, with
quotas and mass data for the new profile and \(N<p\) covering
its support. For the family of \namedref{Example}{ex:26} one obtains
\[
                   \liminf_{\eta\downarrow0}\eta\log k\ge1/4.
\]
\end{theorem}
\begin{proof}
In each block, couple the largest \(V\) to the largest \(R_i\)
by using the increasing quantiles of both on the same uniform
variable. On an outcome with \(R_i=1/n\), use the term
\(b_{i,n}+V R_i\le Y_i(V)\), and at zero use \(t_i\).
The identity
\[
         R_i=\sum_{j\ge1}\frac{\mathbf1_{\{R_i\ge1/j\}}}{j(j+1)}
\]
and the quantile coupling show that
\(\mathbb E[V R_i]=\sum_{j\ge1}\mathcal U_{A_{i,j}}(V)/(j(j+1))\).
Indeed each event appearing in the sum selects an upper
fraction of \(V\). The identities also hold at ties by the
choice of a common uniform variable. Hence
\[
  D+1>\frac{\sum_i c_i}{r}\ge D+B_*+
      \mathbb E V\left(\sum_{i,j}\frac{\Psi_V(A_{i,j})}{j(j+1)}-1\right)
\]
by \namedref{Lemma}{lem:chart-rank6}. This proves the strict upper bound.
\namedref{Theorem}{thm:space6} gives the lower bound since
\[
 \sum_{j\ge1}\frac{A_{i,j}}{j(j+1)}=\mathbb E R_i,\qquad
 \sum_{j\ge1}\frac{A_{i,j}^2}{j(j+1)}=\mathbb E\min(R_i,R_i').
\]
Indeed the indicators in the expansion of \(R_i\) sum from
\(j=n\) onward at \(R_i=1/n\), with total coefficient
\(\sum_{j\ge n}(1/j-1/(j+1))=1/n\). For the minimum, both
independent copies must pass the same threshold, giving the
square of the probability. Finally
\(2\min(x,y)=x+y-|x-y|\), so the difference of the two sums
is half the mean absolute difference.
Splitting an exponent \(e\) replaces its reciprocal by reciprocals
at least \(1/e\), without changing total mass. Each \(A_{i,j}\)
can only increase, and \(\Psi_V\) is nondecreasing. The upper
bound for the partitioned profile therefore implies it for the
original one, using the same space \(M\). The second inequality
applies directly to that original profile.
Finally in \namedref{Example}{ex:26} the two reciprocals differ by
\(1/3\) in each of three blocks, so \(G=(1/2-\eta)(1/2+\eta)\).
Use \(h_k\le1+\log k\).
\end{proof}

The rank conclusion requires addition of the single-chart
codimensions. It does not rule out a genuinely joint estimate
across all three charts. Nor does it apply automatically to a
construction in which the coefficient spaces depend on the
binary index \(m\).

\subsection{Numerical consequences of the joint-rank obstruction}

For \(k\ge2\), the cumulative upper-fraction expression of
\namedref{Theorem}{thm:joint-obstruction6} in the continuous simplex
model is
\[
    P_k^*=\sum_{i=0}^2\sum_{j=1}^{\infty}
               \frac{\Psi_k(A_{i,j})}{j(j+1)}.
\]
For linear energies with superadditive weights, the analogous
expression is at least \(P_k^*\) by \namedref{Theorem}{thm:linear6}.
When passing from successful finite counts to a continuous limit,
only the weak inequality \(P_k^*\le1\) is necessary. For example
fix the length and positive weights and let all simplex mesh
sizes tend to zero. The box comparison of
\namedref{Section}{sec:simplex-quota} gives convergence of means and
upper fractions, using the minimum formula for \(\mathcal U_a\)
and uniform convergence of the positive-part averages in the
threshold. The infinite sums reduce to finite ones by combining
the equal terms \(A_{i,j}=A_{i,N}\) for \(j\ge N\).

\smallskip
\noindent\emph{Comparison of the tests.}
For a fixed profile the two continuous expressions satisfy
\[
 \begin{aligned}
 P_k^*&\le\sum_i\sum_{j\ge1}
              \frac{\sum_{n\le\min(j,N)}\Psi_k(\alpha_{i,n})}{j(j+1)}
       =\sum_{i,n}\frac{\Psi_k(\alpha_{i,n})}{n}=1-\delta_k .
 \end{aligned}
\]
Indeed split an upper event of mass \(A_{i,j}\) into pieces of
masses \(\alpha_{i,n}\) for \(n\le\min(j,N)\). Each piece integrates
at most the corresponding upper fraction times the mean. Sum
and use the telescoping identity above. Thus \(\delta_k>0\) is
sufficient for the strict cumulative inequality. The converse
need not hold. At \(k=2\), integrating the uniform variable on
\([0,1]\) gives \(\Psi_2(a)=2\int_{1-a}^1 x\,dx=2a-a^2\).
The two tail sums in the proof of \namedref{Theorem}{thm:joint-obstruction6}
then give
\[
        P_2^*=\sum_i\mathbb E R_i+G=1-\eta+G.
\]
For arithmetic masses, \(R_i\) has the law of \(X_i\) in
\namedref{Theorem}{thm:gini-height}, whence \(1-P_2^*=\Omega_{\rm G}\).

\begin{example}\label{ex:joint-six}
For \(57^2+1624^2=1625^2\) of \namedref{Proposition}{prop:finite5},
the inequality
\(\eta h_k>G\) requires \(k\ge624\). In the continuous simplex
model \(P_k^*\le1\) requires \(k\ge475548\). Both values are
the first lengths permitted by the respective numerical
inequalities. Neither asserts existence of forms at that length.
The first length satisfying the sufficient row count \(\delta_k>0\)
is \(909131792\) by \namedref{Proposition}{prop:finite5}.
\end{example}
\begin{proof}
Use \(l(v)=\log v/\log 1625\) as before. The cumulative masses
give
\[
 P_k^*=\frac{\Psi_k(l(57))}{2}
    +\frac{\Psi_k(l(203))+\Psi_k(l(13))}{3}
    +\frac{\Psi_k(l(1624))+1}{6}.
\]
Indeed in the second and third blocks the mass at exponent two
applies through indices \(2,\dots,5\), whose coefficients sum
to \(1/3\). The combined mass at exponents two and six applies
from index six onwards with coefficient \(1/6\). Replacing each
\(\Psi_k(x)\) by \(x(1-x)\), including \(x=1\), gives \(G\).
The rational logarithm bounds of \namedref{Proposition}{prop:finite5}
yield
\(h_{623}<7.0114<G/\eta<7.0115<h_{624}\).

Put \(C_k^*=h_k P_k^*\). By the upper-fraction monotonicity
proved in \namedref{Theorem}{thm:gap-law}, \(C_k^*-(1-\eta)h_k\)
is nondecreasing, term by term. Here are strict lower bounds
for \(C_i^*-(1-\eta)h_i-\eta h_j\) and, in the last row,
for \(h_k-C_k^*\).
\[
\begin{array}{rrl}
 i&j&\text{lower bound}\\\hline
 2&299&0.0279\\
 300&99999&0.0350\\
 100000&469999&2.47\cdot10^{-4}\\
 470000&475499&3.14\cdot10^{-6}\\
 475500&475547&3.01\cdot10^{-8}\\\hline
 \multicolumn{2}{r}{k=475548}&4.35\cdot10^{-8}
\end{array}
\]
The file \texttt{joint6.py} reproduces this table by the same
interval operations as in \namedref{Proposition}{prop:finite5}.
It uses 70 and 71 terms in the even and odd bounds and grid step
\(10^{-540}\). The preliminary bisection uses 66 terms, followed
by testing rational endpoints at distance \(10^{-6}\) from
the rounded approximation. The mass one is evaluated directly,
since \(\Psi_k(1)=1\). For every \(i\le k\le j\), monotonicity
and \(\eta>0\) give
\[
 C_k^*-h_k
   =C_k^*-(1-\eta)h_k-\eta h_k
   \ge C_i^*-(1-\eta)h_i-\eta h_j>0 .
\]
The five intervals exhaust \(2\le k<475548\), and the last
line gives \(P_{475548}^*<1\).
\end{proof}

The three thresholds concern the common coefficient space in
\eqref{eq:simplex-input}. The first two are necessary bounds
under the hypotheses of the respective tests. The third gives
a sufficient dimension estimate before transfer. In particular,
\(475548\) furnishes a strict cumulative inequality while
\(\delta_{475548}\le0\). These comparisons impose no lower bound
on the length in Theorems~\ref{thm:overlap} and~\ref{thm:reflected6}.
There the allowed coefficients depend on the block weight, and
the count uses intersections between charts. For example
\eqref{eq:reflected6} retains the positive tail term
\(\mathcal A_D\), whereas \namedref{Theorem}{thm:joint-obstruction6}
assumes a sum of the separate chart codimensions.

For the varying profiles of \namedref{Example}{ex:26} one has
\[
          P_k^*=3\left(\frac13\Psi_k(1/2-\eta)
                   +\frac16\Psi_k(1)\right)
               =\Psi_k(1/2-\eta)+1/2 .
\]
In fact the least \(k\) permitted by \(P_k^*\le1\) satisfies
\(\eta\log k\to g(1/2)\). To see necessity, the bound
\(\eta h_k\ge G=1/4-\eta^2\) first forces \(k\to\infty\).
The uniform convergence of
\(h_k(\Psi_k(a)-a)\) to \(g(a)\) in
\namedref{Theorem}{thm:gap-law}, at \(a=1/2-\eta\), then gives
\(\liminf\eta\log k\ge g(1/2)\). Conversely
\(h_k(\Psi_k(a)-a)\le g(a)\) allows
\(k=\lceil\exp(1+g(a)/\eta)\rceil\) for this numerical test.
Partitioning exponents cannot lower the expression by
\namedref{Theorem}{thm:joint-obstruction6}.

\section{Questions left by the bounds}\label{sec:questions}
The first prime left unresolved by our length-two table is \(17\).
\namedref{Theorem}{thm:procedure} makes the distinction between approximation
and exact determination particularly sharp. If
\(\rho_2(p)>1/\sqrt6\), a search for a strict improvement eventually
finds one. If \(\rho_2(p)=1/\sqrt6\), no positive weight can realize
the answer, since every single ratio is rational. Can equality be
proved for any prime, or must the special centres imposed by Witt
addition always admit an improvement? The finite search in
\namedref{Section}{sec:extremal} leaves both alternatives possible for
\(17,19,23\).

A second question is whether \(\rho_{s+1}(p)>\rho_s(p)\) for every
\(s,p\). \namedref{Theorem}{thm:summary} rules out eventual constancy for
any fixed prime. It does not rule out two consecutive equal values.
The first comparison left by \namedref{Corollary}{cor:length-separation}
is whether \(\rho_3(3)>3/7\). \namedref{Proposition}{prop:gpu6} requires weight at least \(154\) for any witness. More generally, it
would be useful to determine the decay rate of
\(1/2-\rho_s(p)\) and whether its order of magnitude can be made
independent of \(p\).

The middle column of the comparison in
\namedref{Section}{sec:full-detection} leaves the full detection threshold
undetermined at \(5,7,13\). At \(7,13\) ruling out attainment alone
does not produce a strict gap of suprema. Such a gap would require a
bound on forms of increasing weight. One possible approach is to quantify the
loss of order at a fixed target on the extremal curve.

For the auxiliary-polynomial application one can ask for the
power and jet bounds of \namedref{Section}{sec:local} at every ordinary
target, with length polynomial in the reciprocal of the tolerance.
The pair of \namedref{Section}{sec:profiles} covers every ordinary target
with a different set of exponents. \namedref{Theorem}{th:rank-explicit}
excludes a dimension argument adding three separate codimensions
at polynomial length for the common homogeneous energy spaces.
It also forces the simultaneous space to have vanishing relative
dimension. Does a nonzero subspace nevertheless survive all three
sets of power conditions? By \namedref{Theorem}{thm:one-target} a single
nonzero homogeneous form at the smaller weight would already
suffice for any one ordinary target and a fixed finite list of
powers below the characteristic, up to the losses stated there.

\namedref{Theorem}{thm:joint-obstruction6} permits arbitrary linear
dependencies among the powers within each chart, but still
charges the three chart ranks additively. A construction could
use dependencies across all three charts, spaces depending on
the binary index, or extra restrictions on the profiles of sums.
No bound in this paper excludes such a construction. Neither
the existence nor the impossibility of polynomial length for
all multiplicities follows from the current argument.

For the height application, outstanding verification work is
to audit the interfaces with the external source revision,
in particular central-variable decoding, the simultaneous
transport for the three-colour group and the price at the common
residue. The new parameters and these modifications are not
covered by external kernel checks. Quantitatively it remains
open here whether one can remove a level of the unrestricted
tower or determine an optimal leading coefficient.

\appendix

\section{The intersection estimate on a finite cover}\label{sec:cover}

\label{sec:local-bezout}

Fix an algebraically closed field \(k\) and a positive integer \(d\).
Give \(x,y,L\) weights \(1,1,d\), respectively.
On either chart \(y=1\) or \(x=1\) let \(s\) denote the remaining
base coordinate and let \(\ell\) denote the dehomogenization of \(L\).
Choose finitely many points \(P_i\) in these charts, with pairwise
distinct base points in \(\mathbb P^1\). In the chart of \(P_i\), let
\(a_i\) be its base coordinate and choose \(b_i(s)\in k[s]\) such that
the fibre coordinate of \(P_i\) is \(b_i(a_i)\). Define
\[
      r_i=s-a_i,\qquad t_i=\ell-b_i(s).
\]
For a positive integer \(q_i\) and a nonzero homogeneous polynomial
\(G\), let \(\mu_i(G)\) be the least \(j+q_i h\) among the nonzero
terms \(c_{jh}r_i^j t_i^h\) of its chart expression.

\begin{lemma}\label{lem:finite-cover-bound}
Let \(G,H\in k[x,y,L]\) be relatively prime and homogeneous of positive
weights \(D,E\), and let \(n=\deg_L G\) and \(m=\deg_L H\). Then
\[
 d\sum_i \frac{\mu_i(G)\mu_i(H)}{q_i}
 \le DE-(D-dn)(E-dm).
\]
There is no restriction on the characteristic relative to \(d\) or
the \(q_i\).
\end{lemma}

\begin{proof}
We use the ordinary plane intersection formula and the lower bound by
the product of ordinary multiplicities
\cite[\S 3.3, Theorem 3, property (5), and \S 5.3]{Fulton}.
For a common point, its local intersection number is the dimension
over \(k\) of the local ring modulo the two equations. At other
points it is zero.

First substitute \(L=h^d\), where \(h\) has ordinary degree one.
The map \(A=k[x,y,L]\to B=k[x,y,h]\) makes \(B\) free of rank
\(d\), with basis \(1,h,\dots,h^{d-1}\). The resulting ordinary
forms \(\widetilde G,\widetilde H\) have degrees \(D,E\) and are
still relatively prime. Indeed, if an irreducible polynomial \(U\)
in \(B\) divided both, the determinant \(N(U)\) of multiplication
by \(U\) on this free \(A\)-module would divide both \(G^d\) and
\(H^d\), by multiplicativity of determinants. This determinant is
nonzero because multiplication is injective and remains so after
localizing at the nonzero elements of \(A\). It is not a unit,
since otherwise the multiplication map would be surjective and
\(U\) would be invertible. This contradicts coprimality in \(A\).

The total intersection number of the ordinary plane forms is \(DE\)
by B\'ezout. At \([0:0:1]\), substitute \(h=1\). The coefficient
of \(L^j\) in \(G\) is homogeneous of ordinary degree \(D-dj\).
The smallest such degree with nonzero coefficient is \(D-dn\).
These degrees are distinct, so the multiplicity there is \(D-dn\).
The corresponding multiplicity for \(H\) is \(E-dm\).
Thus the contribution at this point is at least \((D-dn)(E-dm)\).

Fix \(i\) and write \(g,f\) for the two dehomogenized equations in
\(k[s,\ell]\). Set
\[
      C_i=k[s,\ell]_{(r_i,t_i)}/(g,f).
\]
This has finite length. Indeed the chart algebra modulo the equations
embeds into its free extension obtained by setting \(\ell=h^d\),
whose quotient is finite dimensional by the coprimality just proved.
After localization, the extension of \(C_i\) by the equation
\(h^d=\ell\) has dimension \(d\dim_k C_i\).
To identify the local factors, suppose \(C_i\ne0\). Its residue
field is \(k\) and the residue of \(\ell\) is \(b_i(a_i)\).
Modulo its maximal ideal the extension becomes
\(k[h]/(h^d-b_i(a_i))\). The maximal ideals of the extension thus
correspond to the distinct roots \(\alpha\) of
\(h^d=b_i(a_i)\), since the maximal ideal of \(C_i\) is nilpotent.
Localizing at such a root gives precisely
\[
 k[s,h]_{(s-a_i,h-\alpha)}
      /\big(g(s,h^d),f(s,h^d)\big).
\]
Its dimension is the ordinary intersection number at the point above
\(P_i\) with coordinate \(h=\alpha\). In the finite dimensional
extension the product of sufficiently high powers of all maximal
ideals is zero, since their intersection is the nilpotent radical
and they are pairwise comaximal. The Chinese remainder theorem
therefore decomposes the extension as the product of these local
factors. Their dimensions sum to \(d\dim_k C_i\), also when the
fibre is nonreduced. If \(C_i=0\), one equation is a unit at
\(P_i\), so all intersection numbers above it vanish.

To bound \(\dim_k C_i\), use a separate free extension
\(C_i[\eta]/(\eta^{q_i}-t_i)\). Its dimension is
\(q_i\dim_k C_i\). Unless the algebra is zero it is local, since
its reduction modulo the maximal ideal of \(C_i\) is
\(k[\eta]/(\eta^{q_i})\). In coordinates \((r_i,\eta)\) this is
the local intersection algebra obtained by replacing \(t_i\) by
\(\eta^{q_i}\). Distinct monomials remain distinct, so the ordinary
multiplicities now equal \(\mu_i(G)\) and \(\mu_i(H)\).
The local multiplicity inequality gives
\[
     q_i\dim_k C_i\ge \mu_i(G)\mu_i(H).
\]
If the algebra is zero one equation is a unit at the centre, and
the same inequality holds. Finally the fibres used for different
\(i\) are disjoint and all avoid \([0:0:1]\). Adding the lower
bounds for their contributions and for the latter point proves
the assertion.
\end{proof}

For the Witt application take \(d=2p\), \(q_i=p\) for all three
indices, and the charts \(y=1,x=1,y=1\), respectively. Take
\((a_i,b_i)=(0,0),(0,0),(-1,B_p(s,1))\), in that order.
The local fibre parameters are then the dehomogenizations of
\(L,L,L-y^pB_p(x,y)\). The three base points remain distinct in
characteristic two. We obtain
\[
  2\sum_{\ell\in\{x,y,x+y\}}\nu_\ell(G)\nu_\ell(H)
       \le DE-(D-2pn)(E-2pm).
\]

\section{An additional rank test at length three}
\label{sec:three-test}
At \(s=p=3\) the lower bound \(3/7\) inherited from length two
exceeds the cube threshold because \(J_3(3/7)>1/3\). Indeed
\(J_3(3/7)=((9/7)^3-3(2/7)^3)/6=705/2058\).
The following verification concerns only a bounded range.

\begin{proposition}\label{prop:three-test}
There is no strict improvement over \(3/7\) at \(s=p=3\)
in weights \(1\le D\le126\).
\end{proposition}
\begin{proof}
For each \(1\le t\le63\) take \(D=\min(126,\lfloor(7t-1)/3\rfloor)\).
Indeed, if \(D'\le126\) has common order \(t>3D'/7\), the
two input conditions imply \(2t\le D'\le126\), so \(1\le t\le63\).
The integer inequality \(3D'<7t\) is equivalent to \(3D'\le7t-1\).
Consequently \(D'\le D\) and \(y^{D-D'}\) raises the weight to \(D\)
without decreasing any order or killing the form. By
\namedref{Theorem}{thm:triple-ring} a nonzero solution would give a
nonzero invariant one. Its two input conditions can be imposed
directly on the basis because each basis element is bihomogeneous.
The surviving columns are indexed by
\[
 x^i y^j L^h A^a B^b,\quad
 i+j+6h+27(a+b)=D,\quad 0\le h<6,
\]
where all exponents are nonnegative and
\(i+3h+9a+18b\ge t,\ j+3h+18a+9b\ge t\).
Specialize \(Y=1=(1,0,0)\) and write \(S=(z,w,c)\). The order condition
in \(S\) still holds after this specialization, since the other
variable has been specialized to a constant. Only necessity is
needed for a full-column-rank test.

Here \(X=S-1\), so the defining formulas give \(L=X_1\),
\(A=X_2\). Solving the ghost equations over the integers gives
\[
 x=z-1,\qquad L=w+\frac{z^3-x^3-1}3,\qquad
 A=c+\frac{z^9-x^9-1+3(w^3-L^3)}9.
\]
Expand before reducing modulo three, and set \(B=L^6-x^9 A\)
using \eqref{eq:triple-relation}. The matrix entry of each column
is obtained by taking \([z^u w^v c^l]\) after substitution, for
\(u+3v+9l<t\). Eliminate the columns in increasing lexicographic
order of \((a,b,h,i)\). In each nonzero column take the least
row triple lexicographically. If its pivot is already stored, subtract
that pivot column times the quotient of the leading entries.
Repeat until a fresh pivot appears or the column is zero.
Each subtraction strictly increases the least row, and the
stored columns have distinct leading rows. Thus the number of
pivots is the rank. Over \(\mathbb F_3\) the inverse of either
nonzero element is itself.

The accompanying \texttt{strict126.py} records \(D,t\), column
count and rank for each test. The sums of the column counts and
ranks in the consecutive ranges are
\[
\begin{array}{c|rrrrr}
t&1\text{--}15&16\text{--}30&31\text{--}45&46\text{--}54&55\text{--}63\\ \hline
\text{columns}&193&1717&6250&7782&4806\\
\text{rank}&193&1717&6250&7782&4806
\end{array}
\]
No column reduces to zero. The largest matrix by column count has
\(1{,}044\) columns at \((D,t)=(125,54)\). This proves the stated
finite exclusion. \namedref{Proposition}{prop:gpu6} extends the test
to weight \(153\). The unrestricted value of \(\rho_3(3)\) remains
open.
\end{proof}

\section*{Exact computational checks and provenance}\label{sec:provenance}
\paragraph{Code and data.}
The software and reference data for this article are identified by
version \releaseversion\ and Zenodo DOI
\href{https://doi.org/\ZenodoDOI}{\texttt{\ZenodoDOI}} \cite{Companion}.
The archive \path{Witt_ABC_Zenodo_v1.0.0.zip} used for the computations
has SHA-256
\begin{center}\small\ttfamily\releasehash\end{center}
\noindent
The archive contains the matrix generators, finite witnesses, expected
outputs and verification programs. The archived rank records give the
parameters needed to regenerate the matrices. The file \path{README.md}
describes the individual experiments, and \path{REPLAY.md} records which
experiments were repeated for this release.

\paragraph{Running the verifier.}
Extract the ZIP and run the following commands from the directory that
contains \path{verify.py} and \path{SHA256SUMS}. Use Python 3.10 or
later with assertions enabled. The default run requires only the
standard library. It first checks the SHA-256 digests of the 110 files
listed in the manifest, then checks the recorded counts, finite
witnesses and selected numerical bounds.
\begin{quote}\small
\verb|python -B -X utf8 verify.py|
\end{quote}
For the full CPU run, install the pinned symbolic dependencies in the
Python environment used for the verifier. The reference run used
CPython 3.12.16, SymPy 1.14.0 and mpmath 1.3.0. The second command
allows up to four concurrent CPU jobs.
\begin{quote}\small
\verb|python -m pip install -r requirements-full.txt|\\
\verb|python -B -X utf8 verify.py --full --jobs 4|
\end{quote}
For the device comparisons, use an NVIDIA GPU with a CUDA driver and
the NVRTC runtime compiler. The recorded device was a GeForce RTX 3050
Laptop GPU with 6~GB of memory and CUDA driver API 13.0.
\begin{quote}\small
\verb|python -B -X utf8 verify.py --gpu|
\end{quote}
To verify the two printed coefficient tables, place the manuscript
source one directory above the extracted files, or substitute its
actual path in the following command.
\begin{quote}\small
\verb|python -B -X utf8 verify.py --paper ../Witt_ABC_R7.tex|
\end{quote}
Without this option the verifier reads the coefficient strings in
\path{directional/r2jets/detection_tables.txt}. A successful run exits
with status zero and prints a \texttt{PASS} line for each requested
program. A digest mismatch, failed assertion or output discrepancy
terminates the run with a nonzero status.

\paragraph{Directional dimensions and printed witnesses.}
At fixed weight \(D\), the two input orders select the columns of the
matrix. For each selected monomial, expand the first input as the Witt
sum minus the second input and collect the coefficients that violate
the order at the sum. Each such coefficient gives a row. The dimension
under all three conditions is the column count minus the rank over
\(\mathbb F_p\). At length two the CPU reference retains the four
coordinates. The device calculation sets \(y=1\), since the total
weight and the other three exponents determine the exponent of \(y\).
This gives a direct check of the interpolation formula.

The first weights and dimensions agreed for all 25 primes through 97.
The equal-order scan tested 5277 cases over primes through 31. The
ordered scan tested 75534 cases over primes through 13 and includes
diagonal triples. For a fixed prime the respective case counts are
\[
 \sum_{t=1}^{p}3t=\frac{3p(p+1)}2,\qquad
 \sum_{a,b,c=1}^{p}(a+b+c)=3p^2\sum_{a=1}^p a
                           =\frac{3p^3(p+1)}2 .
\]
The four-coordinate CPU calculation tested 7365 cases including zero
orders. Direct elimination agreed with \namedref{Theorem}{thm:lift-dim}
in 10384 bounded cases in characteristics two and three.
The programs for \namedref{Section}{sec:extremal} reconstruct 136
rank certificates and four orbit minors. On the printed tables,
\path{directional/r2jets/verify_targets.py} gives orders \((22,22,22)\)
for both weight-54 witnesses, in characteristics five and seven.
The program \path{directional/r2jets/verify_pseven.py} reconstructs
900 terms for the weight-120 witness in characteristic seven, obtains
orders \((49,49,49)\) and evaluates the form to one at the specified point.

\paragraph{Prime-field ranks on CPU and GPU.}
The CPU eliminates sparse rows and the GPU eliminates dense rows of
the same generated matrix. Thus agreement checks the elimination
algorithms on a common input. A \emph{prefix} consists of the rows
imposed through one stage of the power tests. For each system the
\emph{endpoint ranks} are the ranks of the first and last prefixes.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Program & Systems & CPU ranks & GPU ranks\\
\midrule
\path{ranks/joint.py}&153&468&468\\
\path{power_checks/powers.py}&24&99&99\\
\path{power_checks/syzygies.py}&3&3&3\\
\path{three_charts/three.py}&20&152&40\\
\path{three_charts/newtests.py}&45&353&90\\
\midrule
Total&245&1075&700\\
\bottomrule
\end{tabular}
\end{center}
All 700 device ranks agreed with their CPU counterparts. For the 65
three-chart systems the CPU checked all 505 prefixes, and the GPU
checked the 130 endpoints. The 488 explicit substitutions in
\namedref{Section}{sec:power-syzygies} use the unit multiplier.
The full CPU run also checks the 63 symbolic tests of
\namedref{Appendix}{sec:three-test} and the 13 additional tests through
weight 153. The three longer two-slot device scans are distributed
as historical records in \path{directional/r2gpu/}. The verifier
checks their recorded outcomes, including agreement on 3098 existence
tests between the unrestricted and invariant calculations.

\paragraph{Numerical certificates used in the proofs.}
Each path is relative to the root of the archive. At the steps
listed below, the verifier checks inequalities directly or compares
recomputed output with the accompanying reference log.
\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.42\linewidth}
                   >{\raggedright\arraybackslash}p{.52\linewidth}@{}}
\toprule
Programs & Mathematical step\\
\midrule
\path{threshold/barrier.py}, \path{finite_count/joint.py}
& Subdivision for \namedref{Theorem}{th:main} and finite margins
in \namedref{Theorem}{ya:thm}.\\
\path{cutoffs/window.py}, \path{cutoffs/collision.py}
& Complementary-order and collision bounds in
Sections~\ref{sec:window} and~\ref{sec:collision}.\\
\path{overlap/overlap.py}, \path{reflected.py}
& Interval margins for the two overlap rows and the two reflected
rows in Theorems~\ref{thm:overlap} and~\ref{thm:reflected6}.\\
\path{simplex_exact.py}, \path{joint6.py}
& For \(57^2+1624^2=1625^2\), the simplex minimum \(909131792\)
(\namedref{Proposition}{prop:finite5}), joint threshold \(475548\)
and harmonic threshold \(624\) (\namedref{Example}{ex:joint-six}).\\
\path{bounds.py}, \path{scale_checks.py}, \path{ratios.py},
\path{extra.py}, \path{final_bounds.py}
& Partition examples, scale inequalities and the fourth argument
\(4985\) for \(\delta=1/42\) in \namedref{Corollary}{cor:best6}.\\
\bottomrule
\end{tabular}
\end{center}
The simplex programs use floating-point proposals to select trial
points and integer or rational inequalities to certify the reported
decisions. The program \path{periodic.py} checks the leading terms
of 510 brackets or generators over lengths 2 through 18, together with
the determinant constraints, central projection and coordinate
reconstruction in finite examples of \namedref{Theorem}{thm:r6periodic}.
The directory \path{exploration/} contains the numerical searches that
led to the parameters, alternative witnesses and a C++17 program that
finds the integer example used in \namedref{Proposition}{prop:finite5}.

\paragraph{External sources and provenance.}
The file \path{SOURCES.tsv} gives paths, working-text digests and
permanent links for 147 Lean source files of \cite{OAICode}.
The indexes \path{CITED_PATHS.tsv} and \path{DECLARATIONS.tsv} locate
the cited modules and declaration starts at the pinned revision.
For the manuscript's own arithmetic checks, \path{Margins.lean} and
\path{Margins.log} give four statements and their archived Lean
4.33.1 axiom reports. They cover the integer activation inequality,
telescoping of increments, comparison of gain terms and a numerical
tail margin. Sutherland's checks concern the external development
\cite[effective \(abc\) challenge]{MIT}. The modified tensor transfer
in \namedref{Theorem}{thm:best6} is justified by the mathematical
argument in this article and remains open to independent review
and end-to-end formal verification.

ChatGPT and Codex assisted with mathematical exploration, development
and review of proofs, literature retrieval, programming, computational
checks and manuscript preparation.

\end{document}